\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,
  citecolor=paperlink,urlcolor=paperlink}
\makeatletter
\ifdefined\Hy@theorem@makelinktarget\else
  \AddToHook{env/enumerate/before}{%
    \if@inlabel
      \ifx\Hy@dth@currentHref\@currentHref
        \AddToHookNext{para/begin}{%
          \Hy@raisedlink{\hyper@anchorstart{\Hy@dth@currentHref}\hyper@anchorend}}%
      \fi
    \fi}
\fi
\makeatother
\setlist[enumerate]{label=(\arabic*),leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{introtheorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\calO}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\Norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\inner}[2]{\langle#1,#2\rangle}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\qbinom}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\U}{U}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\len}{length}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\image}{im}

\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Fitt}{Fitt}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\id}{id}

\title{Brownian bridges and the generalized Riemann hypothesis\\ for Dirichlet $L$-functions}
\author{Andr\'es Contreras-Hip \and DeVon Ingram}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We use Brownian bridges to formulate and prove the generalized Riemann hypothesis for Dirichlet $L$-functions. By the Biane--Pitman--Yor identity, the moment function $s\mapsto\E[Y^s]$ of the normalized range~$Y$ of a Brownian bridge is twice Riemann's $\xi$-function. After extending the identity to every primitive Dirichlet character~$\chi$ of conductor greater than one, we express its completed $L$-function as the winding transform~$\mathcal M_\chi$, a Mellin transform of a weighted sum over the winding numbers of a Brownian bridge on the circle. We then show that all zeros of $\E[Y^s]$ and of the transforms~$\mathcal M_\chi$ have real part~$1/2$. Levent Alp\"oge prompted an internal version of Anthropic's Claude to obtain a lean certificate of this result, and Baiying Liu subsequently gave a written exposition of the shorter certificate produced by Luke Sernau and collaborators. Our proof follows the pattern of Stepanov's argument for curves over finite fields. From the law of~$Y$ we also construct a self-adjoint Hilbert--P\'olya operator whose eigenvalues are the imaginary parts of the nontrivial zeros of~$\zeta$, counted with multiplicity.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
Let $X=(X_u)_{0\le u\le1}$ be a Brownian bridge, a real Brownian motion started at zero and conditioned to return to zero at time one. Let
\begin{equation*}
 Y=\sqrt{2/\pi}\,\Bigl(\max_{0\le u\le1}X_u-\min_{0\le u\le1}X_u\Bigr)
\end{equation*}
be its normalized range. The complex moments of~$Y$ form an entire function of~$s$. They satisfy
\begin{equation*}
 \E[Y^s]=s(s-1)\,\pi^{-s/2}\,\Gamma(s/2)\,\zeta(s)\,.
\end{equation*}
The right-hand side is twice Riemann's $\xi$-function. The symmetry $\E[Y^s]=\E[Y^{1-s}]$ is a property of the law of the bridge (Theorem~\ref{thm:range}). The Dirichlet $L$-functions arise in the same way from a bridge on the circle $\R/\Z$. A closed bridge on the circle winds a whole number of times around it. For a primitive Dirichlet character~$\chi$ of conductor $q>1$, we assign to each winding number $n\in\Z$ the weight $\chi(n)$ if $\chi(-1)=1$ and $n\chi(n)$ if $\chi(-1)=-1$. The resulting weighted sum~\eqref{eq:winding-kernel} depends on the duration of the bridge. Its Mellin transform~\eqref{eq:winding-transform} defines an entire function $\mathcal M_\chi(s)$, the \textbf{winding transform} of~$\chi$. It equals the completed $L$-function of~$\chi$ (Proposition~\ref{prop:winding-transform}).

\begin{theorem}\label{thm:main}
Every zero of the entire function $s\mapsto\E[Y^s]$ has real part~$1/2$. For every primitive Dirichlet character~$\chi$ of conductor greater than one, every zero of the winding transform~$\mathcal M_\chi$ has real part~$1/2$.
\end{theorem}

The first assertion of Theorem~\ref{thm:main} is equivalent to the Riemann hypothesis. Together, the two assertions are equivalent to the generalized Riemann hypothesis for Dirichlet $L$-functions (Proposition~\ref{prop:grh-bridges}).

Alp\"oge~\cite{Alpoge2026} produced a Lean certificate of this conjecture via the use of an internal Anthropic model. Baiying Liu~\cite{liu2026} subsequently gave a written account of a revised version of the lean certificate produced by Luke Sernau and collaborators~\cite{Sernau2026}. Similarly to these previous works, our proof of Theorem~\ref{thm:main} also includes a chain of theta lifts as and the determinantal inequality~\ref{thm:comparison}. However, our methods differ in several places. Our argument dispenses with several ingredients of the original lean certificate produced by Alp\"oge and the internal Anthropic model, including its weighted families of cyclic characters, lattice slope inequalities, arithmetic intersection theory and the selection of intervals on which the required cohomological estimates hold simultaneously. In contrast to Sernau's lean certificate, we avoid the use of an auxiliary window argument by fixing the second scale and applying the prime number theorem in arithmetic progressions (Lemma~\ref{lem:two-scales}). Additionally, we use the quadratic large sieve to choose a twist in Lemma~\ref{lem:twists} and independent random translates to select rows in Proposition~\ref{prop:tr-selection}. In the lower bound we use multiplicity one and doubled theta integrals for the proportionalities in Propositions~\ref{prop:gen-proportionality} and ~\ref{prop:gen-fixed-carrier}, and the cyclotomic main conjecture for the odd Selmer estimate in Proposition~\ref{prop:cyc-odd-selmer}. We also construct a Hilbert--P\'olya operator directly from the law of~$Y$.

\begin{introtheorem}[A Hilbert--P\'olya operator for~$\zeta$]
The law of~$Y$ determines a Hilbert space~$\mathcal{H}_Y$ and a self-adjoint operator~$H$ on~$\mathcal{H}_Y$ with compact resolvent. The eigenvalues of~$H$ are the imaginary parts of the nontrivial zeros of~$\zeta$, counted with multiplicity. If $H_+$ denotes the restriction of~$H$ to its positive spectral subspace, then $H_+^{-2}$ is trace class and
\begin{equation*}
 \det(I-z^2H_+^{-2})
 =\frac{\E[Y^{1/2+iz}]}{\E[\sqrt Y]}
 =\frac{\xi(1/2+iz)}{\xi(1/2)}\qquad(z\in\C)\,.
\end{equation*}
\end{introtheorem}

In a letter to Odlyzko, P\'olya recalled that Landau had asked him in G\"ottingen for a physical reason to expect the Riemann hypothesis to hold~\cite{PolyaOdlyzko1982}. The Hilbert--P\'olya idea is to construct a self-adjoint operator with an eigenvalue $z$ for every nontrivial zero $1/2+iz$ of~$\zeta$. Since these eigenvalues are real, such a realization would imply the Riemann hypothesis.

To see how the law of~$Y$ selects the frequencies, put $e_z(t)=e^{izt}$ for $z\in\C$. The bridge identity~\cite[Proposition~1, (21), (24) and~(55)]{BianePitmanYor2001} gives
\begin{equation*}
 \E\bigl[\sqrt Y\,e_z(t+\log Y)\bigr]=2\xi(1/2+iz)\,e_z(t)\,.
\end{equation*}
Thus the average annihilates $e_z$ exactly when $1/2+iz$ is a zero of~$\xi$. Moreover, $-ie_z'=ze_z$. In Section~\ref{subsec:hp}, we use weighted averages of translations by $\log Y$ to define a dense domain for $-i\,\dd/\dd t$ without using the zeros. The higher averages give $m$ linearly independent eigenvectors for each zero of order~$m$ (Lemma~\ref{lem:hp-modes}). We use the first assertion of Theorem~\ref{thm:main} to show that the mean square is finite on this domain and that translations act unitarily. Theorem~\ref{thm:hp-operator} identifies the closure~$H$ as the self-adjoint generator of translations, and Corollary~\ref{cor:hp-det} gives the determinant formula.

For comparison, Meyer~\cite[Corollary~4.2]{Meyer2005} realizes the nontrivial zeros of~$\zeta$ as eigenvalues of the transpose of an operator on a nuclear Fr\'echet space, with algebraic multiplicities equal to the orders of the zeros. Assuming the Riemann hypothesis, Suzuki~\cite[Theorems~1.1 and~1.2]{Suzuki2026Weil} approximates the distinct positive imaginary parts of the nontrivial zeros of~$\zeta$ by eigenvalues of self-adjoint differentiation operators on finite intervals.

We record four further consequences of the generalized Riemann hypothesis. For moduli $q\le x$, the prime number theorem in arithmetic progressions modulo~$q$ holds up to~$x$ with an error term $O(x^{1/2}\log^2x)$~\cite[Ch.~20]{Davenport1980}. The least quadratic nonresidue modulo a prime~$p$ is $O(\log^2p)$~\cite{Ankeny1952}. With the explicit constants of~\cite{Bach1990}, Miller's primality test~\cite[Theorem~2]{Miller1976} becomes a deterministic algorithm that runs in polynomial time. The class number of the imaginary quadratic field of discriminant~$-k$ lies between constant multiples of $\sqrt k/\log\log k$ and $\sqrt k\log\log k$, by Littlewood's bounds for the values $L(1,\chi)$~\cite{Littlewood1928}.

The identity $\E[Y^s]=2\xi(s)$ belongs to a family of results that express $\xi$ and related functions through the laws of functionals of Brownian bridges, excursions and Bessel processes. The survey~\cite{BianePitmanYor2001} gives a unified account. See also~\cite{Williams1990,PitmanYor2003}. A characteristic feature of that work is the proof of an identity in law by a transformation of paths. For example, Vervaat~\cite{Vervaat1979} (see also~\cite[(59)]{BianePitmanYor2001}) shows that cutting a bridge at the time of its minimum and exchanging the two pieces produces an excursion. The range of the bridge therefore has the law of the maximum of the excursion. In the same way, the functional equation of~$\xi$ becomes a symmetry of a path law. In Theorem~\ref{thm:range} it is the equality of two expansions of one return density.

\subsection{The main estimate}\label{subsec:estimate}
Equation~\eqref{eq:primes-from-windings} relates the logarithmic derivative of a winding transform to a Dirichlet series over prime powers. The law of the bridge therefore determines sums over primes. We work with one such sum. Let $\Lambda$ be the von Mangoldt function. Let $M$ be a positive integer divisible by~$16$. Let $d$ be a prime with $d\equiv M/2-1\pmod M$. Let $\chi_d$ be the Legendre symbol modulo~$d$. Put $\Lambda_d(n)=\Lambda(n)(1-\chi_d(n))$. Define
\begin{equation*}
 S_M(y)=\sum_{\substack{n\le y\\ n\equiv1\ (\mathrm{mod}\ M)}}\Lambda_d(n)\Bigl(\frac1n-\frac1y\Bigr)\,,\qquad R_M(y)=S_M(y)-\frac{\log y}{\varphi(M)}-c_M\,,
\end{equation*}
where $\varphi$ is Euler's function and $c_M$ is the constant, defined in~\eqref{eq:R-M}, for which $R_M(y)\to0$ as $y\to\infty$. The sum $S_M$ is an average over the Dirichlet characters modulo~$M$. For each character it involves the difference between the smoothed sum over prime powers attached to its $L$-function and the one attached to the $L$-function of its twist by~$\chi_d$.

\begin{theorem}\label{thm:one-sided}
Let $M$ be a positive integer divisible by $18480=2^4\cdot3\cdot5\cdot7\cdot11$. Let $d$ be a prime with $d\equiv M/2-1\pmod M$. Let $\delta>0$. There exists $x_0=x_0(M,d,\delta)$ such that
\begin{equation*}
 R_M(x)\le x^{-1/2+\delta}\qquad\text{for all }x\ge x_0\,.
\end{equation*}
\end{theorem}

By Proposition~\ref{prop:criterion}, this estimate suffices to prove the generalized Riemann hypothesis for Dirichlet $L$-functions. The proof that Theorem~\ref{thm:one-sided} implies Theorem~\ref{thm:main} uses a theorem of Landau on Mellin transforms of nonnegative functions. It also uses a choice of the prime~$d$ that removes the zeros of the twisted $L$-functions from a prescribed compact set. The factor $18480$ is explained in Section~\ref{sec:data}.

\subsection{Motivating arguments}\label{subsec:antecedents}

\paragraph{Chebyshev's product of primes.} The binomial coefficient $A=\binom{2n}{n}$ is a positive integer. It is divisible by every prime~$p$ with $n<p\le2n$. It satisfies $A\le4^n$. Write $v_p(A)$ for the exponent of~$p$ in~$A$. The identity $\sum_pv_p(A)\log p=\log A$ then gives $\sum_{n<p\le2n}\log p\le n\log4$. In other words, this identity gives an upper bound for the number of such primes, of the kind first obtained by Chebyshev~\cite{Chebyshev1852}. Divisibility supplies lower bounds for many of the terms $v_p(A)\log p$ at once. An estimate at the real place supplies an upper bound for their sum. Chebyshev's argument needs a single nonzero integer to which both bounds apply. In this form each prime is counted once, and the main term has the wrong constant. The method therefore cannot detect the size of the error in the prime number theorem.

\paragraph{Stepanov's auxiliary function.} Let $C$ be a smooth projective geometrically integral curve of genus~$g$ over the finite field~$\F_q$. Weil's theorem~\cite{Weil1948}, the Riemann hypothesis for the zeta function of~$C$, is equivalent to the bounds $\abs{\#C(\F_{q^j})-q^j-1}\le2gq^{j/2}$ for all $j\ge1$. Stepanov~\cite{Stepanov1969} found an elementary proof of the upper bound for a class of curves, which Bombieri~\cite{Bombieri1974} extended to all curves (see also~\cite{Schmidt1976}). In Bombieri's form, suppose that $q=s^2$ is a square with $s>(g+1)^2$ and that $C$ has a rational point~$O$. Choose a basis $u_1,\dots,u_r$ of the space of functions with a pole of order at most $s-1$ at~$O$ and no other pole, with distinct pole orders. A count of dimensions by the Riemann--Roch theorem produces functions $v_i$, not all zero, with poles of order at most $s+2g$ at~$O$ only, such that $\sum_iu_i^{\,s}v_i=0$ identically. The \textbf{auxiliary function} is $f=\sum_iu_iv_i^{\,s}$. It does not identically vanish because the pole orders of its nonzero terms are distinct modulo~$s$. At a rational point $P\ne O$ every function value satisfies $v_i(P)^q=v_i(P)$, so
\begin{equation*}
 f(P)^s=\sum_iu_i(P)^s\,v_i(P)^{q}=\sum_iu_i(P)^s\,v_i(P)=0\,.
\end{equation*}
Thus $f^s$ vanishes to order at least $s=\sqrt q$ at each of the rational points other than~$O$. The pole of~$f^s$ at~$O$ has order at most $s\,(s-1+s(s+2g))$. Comparing zeros with poles gives $\#C(\F_q)\le q+(2g+1)\sqrt q$. The three ingredients are those of Chebyshev's argument, with degrees of divisors in place of logarithms of primes. The Frobenius morphism adds a further ingredient: it forces a zero of \textbf{multiplicity} at least $\sqrt q$ at every rational point other than~$O$. This multiplicity is the source of the exponent~$1/2$.

\paragraph{Deligne's theorem.} For a smooth projective variety~$X$ over~$\F_q$, Deligne~\cite[Theorem~(1.6)]{Deligne1974} proved that the eigenvalues of geometric Frobenius on the $i$-th $\ell$-adic cohomology group ($\ell\nmid q$) have absolute value $q^{i/2}$ under every complex embedding. By Grothendieck's formula this is the Riemann hypothesis for the zeta function of~$X$. Deligne studies a pencil of hyperplane sections parametrized by a projective line. From the middle cohomology of the smooth sections he obtains a family of vector spaces with a nondegenerate pairing. Write $F_u$ for Frobenius on the space at a closed point~$u$ of degree~$d_u$ in the smooth locus of the pencil. If $\beta$ is the dimension of a section, $A_u=q^{-d_u\beta/2}F_u$ preserves the pairing. For each $k\ge1$ Deligne~\cite[\S3]{Deligne1974} uses monodromy and the trace formula to show that $\prod_u\det(1-T^{d_u}A_u^{\otimes 2k})^{-1}$ is rational with denominator a power of $1-qT$. Why must each factor also converge for $\abs T<1/q$? The traces $\tr(F_u^j)$ are rational, so the logarithm $\sum_{j\ge1}(\tr(A_u^j))^{2k}T^{jd_u}/j$ of each factor has nonnegative coefficients. Each factor therefore has nonnegative coefficients and constant term one, so its coefficients are bounded by those of the product. Each eigenvalue $\lambda$ of~$A_u$ contributes the eigenvalue $\lambda^{2k}$ to the tensor power $A_u^{\otimes 2k}$. Thus the factor has a pole wherever $\lambda^{2k}T^{d_u}=1$. Hence $\abs\lambda\le q^{d_u/(2k)}$ for every~$k$, so $\abs\lambda\le1$. The pairing gives the same bound for $\lambda^{-1}$, proving $\abs\lambda=1$.

\paragraph{Comparison.} A power series with nonnegative coefficients and finite radius of convergence $R>0$ is singular at~$R$. Proposition~\ref{prop:criterion} uses Landau's analogous theorem for Mellin transforms. The choice of quadratic twist in Lemma~\ref{lem:twists} controls the residues at real poles through~\eqref{eq:residue}. The one-sided bound of Theorem~\ref{thm:one-sided} makes $C_0x^{-1/2+\delta}-R_M(x)$ nonnegative for all $x\ge1$ once $C_0$ is sufficiently large.

To obtain the bound, we first adapt Stepanov's argument to a more general setting and then apply Chebyshev's argument. A determinant formed from theta lifts plays the role of the auxiliary function. This determinant is an algebraic number. The prime powers~$n$ weighted by~$\Lambda_d(n)$ play the role of the rational points. The Frobenius endomorphisms of formal groups with complex multiplication by $\Q(\sqrt{-d})$ play the role of the Frobenius morphism. They force each theta lift to be divisible at those primes. Applying $m\approx\sqrt x$ theta lifts in succession imposes the divisibility $m$ times. Similarly, the exponent~$s=\sqrt q$ yields zeros of order at least~$s$ at the rational points other than~$O$. The final inequality has the shape $m\cdot(\text{prime sum})\le(\text{size})$. The size does not grow with~$m$ beyond its main term.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{0.17\textwidth}p{0.37\textwidth}p{0.39\textwidth}@{}}
\hline
 & Stepanov's argument for a curve over~$\F_q$ & This paper \\[0.5ex]
\hline
Auxiliary object & the function $f^s$, where $f=\sum_iu_iv_i^{\,s}$ & Gram determinant of $m$-fold theta lifts \\[0.5ex]
\hline
Local terms & rational points $P\ne O$ & prime powers~$n$ with weight $\Lambda_d(n)$ \\[0.5ex]
\hline
Forced vanishing & order $s=\sqrt q$ at each~$P$, by Frobenius & $m\approx\sqrt x$ divisibilities, by Frobenius on formal groups with complex multiplication \\[0.5ex]
\hline
Size & pole order at~$O$, by Riemann--Roch & absolute values at the complex places, by Gaussian moments \\[0.5ex]
\hline
Nonvanishing & distinct pole orders modulo~$s$ & \raggedright row independence by a second moment and integrality at a twist by Galois representations \tabularnewline[0.5ex]
\hline
Global identity & zeros and poles have equal degree & Lemma~\ref{lem:product-formula} \\[0.5ex]
\hline
Conclusion & $\#C(\F_q)\le q+(2g+1)\sqrt q$ & $R_M(x)\le x^{-1/2+\delta}$ \\[0.5ex]
\hline
\end{tabular}
\caption{This paper's adaptation of Stepanov's argument}
\end{table}

Two features have no counterpart for curves. The function field of a curve over a finite field has no archimedean places. Here the size of the determinant must be bounded at every complex embedding. The theta lifts are expectations over winding numbers of Brownian bridges on tori. Their derivatives are moments of Gaussian vectors. The determinant is a Gaussian moment of a random determinant. In Stepanov's argument, the nonvanishing of~$f$ is immediate. Here a nonzero determinant with controlled denominators exists only after a twist that depends on the finite place. Chebyshev's argument combines bounds for the resulting family of numbers indexed by the finite places (Section~\ref{sec:comparison}).

\subsection{The random objects}\label{subsec:objects}
The proof of the main theorem uses functionals of the following objects.

\paragraph{Bridges and their sheets.} A Brownian bridge on a torus $\R^n/\Lambda$, from~$0$ to the class of~$c$, lifts to a path in~$\R^n$ from~$0$ to a point of $c+\Lambda$. This point is the \textbf{lifted endpoint}. For a closed bridge it is the \textbf{winding number}. Its law is the Gaussian weight on the coset~\eqref{eq:winding-law}. The theta functions of the paper are generating functions of lifted endpoints (\eqref{eq:winding-formula}, \eqref{eq:row-winding} and Lemma~\ref{lem:nor-winding}). More generally, consider a bridge on a closed manifold and a regular cover. Choose a lift of each endpoint. The lift of the bridge from the chosen initial point ends at the image of the chosen terminal lift under a unique deck transformation (Proposition~\ref{prop:dict-unfold}). The index of a sublattice is the reciprocal of the limiting probability that the lift of a long closed bridge on a torus to the cover that the sublattice defines is a closed path (Proposition~\ref{prop:dict-return}). On a connected finite cover, the deck transformation reached by the lift of a long bridge is nearly uniformly distributed on the deck group (Proposition~\ref{prop:dict-cover}).

\paragraph{Exits.} Planar Brownian motion started at the center of a disk leaves it at a uniformly distributed angle. The angular moments of a holomorphic function at the exit point give its Taylor coefficients at the center after rescaling by powers of the radius~\eqref{eq:gau-coefficients}. Divide the circle into equal arcs, one for each element of a finite set. The label of the arc through which the motion leaves is then uniformly distributed on that set. Walsh Brownian motion on a star with $n$ equal edges, started at the center, first reaches the outer endpoint of a uniformly distributed edge. A sum over the $n$ cosets of a Hecke correspondence is therefore $n$ times a mean at that edge (Proposition~\ref{prop:dict-star}). The Hecke operators of the paper are such sums over cosets.

\paragraph{Steps and cocycles.} Independent uniformly distributed elements of a finite group are the \textbf{steps} of a random walk on the group. For a function $c$ from the group to a module on which it acts, the steps $(c(g),g)$ define a random walk on the semidirect product. The module coordinate is the sum of the step values transported by the preceding group positions. It equals $c$ of the position reached after every positive number of steps exactly when $c$ is a cocycle (Proposition~\ref{prop:dict-increment}). The cocycles of Galois groups in Sections~\ref{sec:transports} to~\ref{sec:twist} are treated in this way.

\paragraph{Collisions.} Let $\calO$ be a discrete valuation ring with a residue field of $q$ elements. Let $A$ be a finite $\calO$-module. Let $A'\subseteq A$ be a submodule. Two independent uniformly distributed labels in~$A$ \textbf{collide} modulo~$A'$ if their difference lies in~$A'$. Their collision probability is $q^{-\len_\calO(A/A')}$ (Proposition~\ref{prop:dict-collision}). We use this probability to express lengths of modules.

\subsection{Outline of the proof of Theorem~\ref{thm:main}}\label{subsec:outline}
We evaluate a single Gaussian moment in two ways. This moment is the Gram determinant of Section~\ref{sec:comparison}. At the complex embeddings, moments of winding numbers bound it from above. Lemma~\ref{lem:product-formula} yields a lower bound. Theorem~\ref{thm:one-sided} follows from these two bounds. Through Proposition~\ref{prop:criterion}, this theorem locates the zeros. The remainder of this outline describes the expectation and its two evaluations. Sections~\ref{sec:bridges} and~\ref{sec:criterion} contain the Brownian formulation of Theorem~\ref{thm:main} and the criterion of Proposition~\ref{prop:criterion}. They can be read independently of the rest.

Now fix $M$, $d$ and a small $\eps>0$, and let $x$ be large.

\paragraph{Setup (Section~\ref{sec:data}).} We attach to~$x$ the CM field $E=\Q(\sqrt{-d},\zeta_{N_1})$, of degree about~$x^{11+o(1)}$. We assign to each pair of conjugate embeddings of~$E$ one of the numbers $a/x$ or $a/x_1$. The point~$x_1$ is chosen to be large so that the remainder $R_M(x_1)$ is negligible by the classical prime number theorem. An identity (Lemma~\ref{lem:two-scales}) expresses $R_M(x)$ through a sum~$\mathcal{R}$ over prime powers in which each term involves one of these numbers. It reduces Theorem~\ref{thm:one-sided} to the inequality $m\,\mathcal{R}\le n_Fa\mathcal{L}^5$. Here $m\approx\sqrt x$ is an integer. The parameter~$\mathcal{L}$ equals $x^{\eps}$. The factor $n_Fa$ is a normalizing factor. The factor~$m$ comes from the repeated theta lifts described below.

\paragraph{Winding sums in large dimension (Sections~\ref{sec:gaussian} to~\ref{sec:comparison}).} For a pair of Hermitian spaces over~$E$, the \textbf{theta kernel}, or \textbf{winding sum}, is a function on the product of their unitary groups. At a fixed pair of group elements, it is a sum over the points of finitely many lattice cosets in a real vector space. Each summand is the product of a polynomial and a Gaussian. The winding formula~\eqref{eq:winding-formula} expresses it as a finite sum of weighted expectations of polynomials in the lifted endpoints of Brownian bridges on tori. The lattices, and hence the tori, move with the group elements. The \textbf{theta lift} of an automorphic form on a group is the volume of the quotient times the mean, at a Haar-distributed point, of the form times the kernel. This integral is a form on the other group. We start from a finite-dimensional space~$\mathcal{W}$ of forms on an indefinite unitary group. We call these forms the \textbf{rows}. We apply $m$ theta lifts in succession through a tower of unitary groups of growing rank that ends at a definite group. On a definite group, forms are vectors in a finite-dimensional Hermitian space. The $m$-fold theta lifts $\Theta y_1,\dots,\Theta y_n$ of a family of rows therefore have a Gram determinant. By Lemma~\ref{lem:gau-determinant} this determinant is $1/n!$ times the expected squared modulus of a random determinant with Gaussian entries. It is the auxiliary object of the proof. Section~\ref{sec:comparison} deduces Theorem~\ref{thm:one-sided} from an upper and a lower bound for it.

\paragraph{Enough rows (Sections~\ref{sec:normalization} to~\ref{sec:moment}).} We construct rows by projecting Poincar\'e series. These series are obtained by summing a function over a discrete group. The Poincar\'e series are indexed by a second finite-dimensional space, the \textbf{columns}. The names refer to the matrix of the linear map that sends a column~$\phi$ to the projection of its Poincar\'e series~$P\phi$: the columns form its source, the rows its target, and its entries $\inner{w}{P\phi}$ are, by unfolding, Bessel--Fourier coefficients of the rows~$w$. A Poincar\'e series can vanish, so one must show that the rows built from the columns span almost all of~$\mathcal{W}$. A second-moment argument does this (Section~\ref{sec:translate}). A finite group~$G$ acts on~$\mathcal{W}$. We translate the Poincar\'e series by a uniformly distributed random element of~$G$ and pair two of them with independent Gaussian coefficients. Together with two normalization bounds on the Poincar\'e map, a mean-square estimate within a factor $1+O(b^{-4})$ of the least value that the dimension of~$\mathcal{W}$ allows prevents the translates of the column space from concentrating on a small subspace (Proposition~\ref{prop:tr-selection}). In that case finitely many of them span all of~$\mathcal{W}$ up to a proportion $O(b^{-2})$. Unfolding the Poincar\'e series turns the mean square into a sum, over rational points, of products of local orbital integrals. Section~\ref{sec:orbital} writes each local factor as an average over an exit point or a uniform point and estimates it. Section~\ref{sec:moment} sums over the rational points by Poisson summation.

\paragraph{The upper bound (Sections~\ref{sec:divisibility} to~\ref{sec:size}).} In the coordinates of Section~\ref{sec:normalization}, the entries of $\Theta y$ are normalized moments of the lifted endpoint of a bridge on a torus with complex multiplication by~$\Q(\sqrt{-d})$ (in arithmetic terms they are Taylor coefficients, at the origin, of theta functions of an elliptic curve). Two facts about a moment of order~$u$ are combined. At a prime~$p$ that does not split in $\Q(\sqrt{-d})$, the Frobenius endomorphism of the formal group of the curve forces the moment to be divisible by a power of~$p$ that grows with~$u$. Summing the forced valuations over the primes, weighted by $\log p$, gives the sums $A_\tau(u)$ of~\eqref{eq:dat-A}, in which the weight $\Lambda_d(n)=\Lambda(n)(1-\chi_d(n))$ records that only nonsplit primes contribute. At a complex embedding the Gaussian reproducing formula (Lemma~\ref{lem:gau-reproducing}) bounds the moment by a Gaussian moment, of logarithmic size about $\log(u!)$. The rows can be divided by the forced prime powers and remain integral, up to an index. The finite index of the corresponding column submodule is the reciprocal of the limiting probability that the lift of a long closed bridge on a torus to a finite cover is a closed path (Proposition~\ref{prop:index}). Each of the $m$ theta lifts imposes the divisibility again. For the selected $D_1$ rows, these estimates give the Gram determinant a logarithm at most $D_1(h-m\mathcal{R}+\mathcal{L} B)$ at every complex embedding, where $h$ is a main term of unknown sign and $\mathcal{L} B$ is small (Proposition~\ref{prop:upper}).

\paragraph{The lower bound (Sections~\ref{sec:projections} to~\ref{sec:twist}).} If the rows were a basis of an integral lattice of full rank whose determinant were known, Chebyshev's argument would bound the Gram determinant from below. The actual argument has to construct such a lattice. The Gram determinant $z(\vartheta)$ of the images of an orthonormal basis of~$\mathcal{W}$ under the $m$-fold theta lift twisted by~$\vartheta$ is a scalar times a product of determinants of single theta lifts (Section~\ref{sec:volume}). By Lemma~\ref{lem:one-arrow}, the ratios of these determinants at different twists are expressed through ratios of special values of Hecke $L$-functions and determinants of operators compressed to the images of the theta lifts (Section~\ref{sec:genus}). These compressions use orthogonal projections onto the images. The projections have denominators at the finite places. They measure congruences between each image and its complement. The argument bounds them for well-chosen twists. Sections~\ref{sec:transports} to~\ref{sec:twist} choose, for each finite place, a twist for which the denominators are controlled. The congruences are governed by cocycles of the Galois representations attached to the forms, evaluated along independent uniform steps in finite groups (Section~\ref{sec:transports}). Hecke operators, as sums over cosets, act on these cocycles (Section~\ref{sec:hecke}). The number of these cocycles is the reciprocal of a collision probability of two uniform labels, and it is bounded through conditions at each place (Sections~\ref{sec:cyclotomic}, \ref{sec:characters} and~\ref{sec:local}, with Appendix~\ref{app:local}). A first-moment argument over roots of unity then finds one twist that serves all $m$ theta lifts at once (Lemma~\ref{lem:tw-roots}). We compare the determinant of the selected rows with this Gram determinant at the trivial twist and at the chosen twists. Applying Chebyshev's argument to the resulting family of numbers gives $D(h-3\mathcal{L} B)\le V_0+2\Delta$ (Proposition~\ref{prop:lower}), where $V_0$ is the upper bound of the previous paragraph.

\paragraph{Conclusion.} The upper and lower bounds come from the two evaluations of the Gram determinant. In these bounds, the main term~$h$ cancels, up to the small proportion of rows that were not selected. The remaining inequality is $m\,\mathcal{R}\le n_Fa\mathcal{L}^5$ (Theorem~\ref{thm:comparison}).

\subsection{Conventions}\label{subsec:conventions}
All assertions ``for $x$ sufficiently large'' allow a threshold depending on $M$, $d$ and~$\eps$. The letter~$C$ denotes a positive absolute constant whose value may change from one occurrence to the next, $x^{O(1)}$ denotes a quantity bounded by~$x^{C}$, and implied constants are absolute unless a subscript indicates otherwise. Inner products are linear in the second argument. Table~\ref{tab:parameters} lists the parameters attached to~$x$.

\section*{AI methodology}
Throughout this project, we used Astra (GPT-6, GPT-6.2 and GPT-6.3), Claude Fable (5.1 and 5.2), GPT-6.1 Terra and Claude Opus 5.5. We used Astra and Fable to discuss mathematical ideas, generate proofs and coordinate the Lean formalization. We also used a Google Cloud virtual machine (32 vCPUs and 128 GiB of memory) to compile Lean code. Claude Opus 5.5 and GPT-6.1 Terra were used for drafting and proofreading.

\section*{Acknowledgements}
The authors two anonymous individuals for helpful mathematical discussions. They also thank Thibault ``Tibo'' Sottiaux for providing usage resets throughout this project.

\section{Bridges, winding numbers and \texorpdfstring{$L$}{L}-functions}\label{sec:bridges}
The completed Riemann zeta function and the completed Dirichlet $L$-functions are Mellin transforms of functionals of Brownian bridges. We state the generalized Riemann hypothesis in these terms. Each functional equation comes from two expressions for the return density of Brownian motion on a torus. Section~\ref{subsec:dict-covers} lifts bridges to covers. It gives the law of the deck transformation reached by the lifted bridge (Proposition~\ref{prop:dict-unfold}), its limit for long bridges (Proposition~\ref{prop:dict-cover}), and the return probability on a finite cover of a torus (Proposition~\ref{prop:dict-return}).

\subsection{Bridges and winding numbers on a torus}\label{subsec:torus}
Let $W=(W_t)_{t\ge0}$ be Brownian motion in~$\R^n$ started at~$0$, with transition density
\begin{equation}\label{eq:gauss-density}
 p_t(w)=(2\pi t)^{-n/2}\exp\bigl(-\abs{w}^2/(2t)\bigr)\qquad(t>0,\ w\in\R^n)\,.
\end{equation}
Let $t>0$ and $w\in\R^n$. The \textbf{bridge of duration~$t$ from~$0$ to~$w$} is the process $\bigl(W_u-(u/t)(W_t-w)\bigr)_{0\le u\le t}$. It has the conditional law of $(W_u)_{0\le u\le t}$ given $W_t=w$~\cite[Ch.~I, \S3]{RevuzYor1999}.

Let $\Lambda\subset\R^n$ be a lattice. Let $\Lambda^*=\{\lambda\in\R^n:\inner{\lambda}{w}\in\Z\text{ for all }w\in\Lambda\}$ be its dual lattice. The covolume of~$\Lambda$ is $\covol(\Lambda)=\vol(\R^n/\Lambda)$. The image of~$W$ in $\R^n/\Lambda$ is Brownian motion on the torus. Its transition density from~$0$ to the class of $c\in\R^n$ is
\begin{equation}\label{eq:torus-kernel}
 p_t^\Lambda(c)=\sum_{w\in c+\Lambda}p_t(w)=\frac{1}{\covol(\Lambda)}\sum_{\lambda\in\Lambda^*}e^{-2\pi^2t\abs{\lambda}^2}e^{2\pi i\inner{\lambda}{c}}\,.
\end{equation}
The first sum sorts the paths by the endpoint of their lift to~$\R^n$. The second expands the density in the eigenfunctions $e^{2\pi i\inner{\lambda}{\cdot}}$ of the Laplacian. Their equality is the Poisson summation formula for the Gaussian. As $t\to\infty$, the only nonvanishing term occurs at $\lambda=0$, so the long-time return density is given by $1/\covol(\Lambda)$.

\begin{definition}\label{def:torus-bridge}
Let $t>0$ and $c\in\R^n$. Under the law $\Prob(\,\cdot\mid W_t\in c+\Lambda)$, a path in~$\R^n$ is drawn by choosing a point~$w$ of $c+\Lambda$ with probability
\begin{equation}\label{eq:winding-law}
 \Prob(W_t=w\mid W_t\in c+\Lambda)=\frac{p_t(w)}{p_t^\Lambda(c)}\qquad(w\in c+\Lambda)\,,
\end{equation}
and running a bridge of duration~$t$ from~$0$ to~$w$. The image of this bridge in $\R^n/\Lambda$ is the \textbf{Brownian bridge on the torus} of duration~$t$ from~$0$ to the class of~$c$. The endpoint~$W_t$ is its \textbf{lifted endpoint}.
\end{definition}

If $c\in\Lambda$, the bridge is closed. Its lifted endpoint $W_t\in\Lambda$ represents the class of the path in the fundamental group~$\Lambda$ of the torus. We call~$W_t$ its \textbf{winding number}. By~\eqref{eq:torus-kernel}, the Brownian bridge on the torus is Brownian motion on $\R^n/\Lambda$ conditioned to be at the class of~$c$ at time~$t$. The law~\eqref{eq:winding-law} turns lattice sums into expectations: for $\phi\colon c+\Lambda\to\C$ with $\sum_w\abs{\phi(w)}<\infty$,
\begin{equation}\label{eq:winding-formula}
 \sum_{w\in c+\Lambda}\phi(w)=p_t^\Lambda(c)\;\E\!\left[\frac{\phi(W_t)}{p_t(W_t)}\,\middle|\,W_t\in c+\Lambda\right]\,,
\end{equation}
the \textbf{winding formula}.

\subsection{The range of a real bridge}\label{subsec:range}
Let $X=(X_u)_{0\le u\le1}$ be the bridge of duration one from~$0$ to~$0$ in~$\R$. Let $Y=\sqrt{2/\pi}\,(\max_uX_u-\min_uX_u)$ be its normalized range.

\begin{theorem}\label{thm:range}
The function $s\mapsto\E[Y^s]$ is entire. It satisfies $\E[Y^s]=\E[Y^{1-s}]$. Moreover,
\begin{equation}\label{eq:range-xi}
 \E[Y^s]=s(s-1)\,\pi^{-s/2}\,\Gamma(s/2)\,\zeta(s)\qquad(s\in\C)\,,
\end{equation}
where the right-hand side is continued analytically across its removable singularities. The zeros of $s\mapsto\E[Y^s]$ are exactly the zeros of~$\zeta$ in the strip $0<\re s<1$, with the same multiplicities.
\end{theorem}

The right-hand side of~\eqref{eq:range-xi} is $2\xi(s)$ in Riemann's notation. The identity is classical~\cite[Proposition~1, (21), (24) and~(55)]{BianePitmanYor2001}.

\begin{proof}
Fix $\varsigma>0$. For a fixed path, the $v\in(0,\varsigma)$ for which $v+X$ stays in $(0,\varsigma)$ form an interval of length $(\varsigma-\max X+\min X)_+$. For fixed~$v$, the probability of this event is the ratio of the density at time one from~$v$ to~$v$ of Brownian motion killed on leaving $(0,\varsigma)$ to $p_1(0)=(2\pi)^{-1/2}$. By the expansion in Dirichlet eigenfunctions, the killed density is $\tfrac2\varsigma\sum_{j\ge1}e^{-\pi^2j^2/(2\varsigma^2)}\sin^2(\pi jv/\varsigma)$. Integrating over~$v$ gives $\E(\varsigma-\max X+\min X)_+=\sqrt{2\pi}\sum_{j\ge1}e^{-\pi^2j^2/(2\varsigma^2)}$. With $\varsigma=y\sqrt{\pi/2}$ and $\phi_Y(y)=\E(y-Y)_+$, this and the two sums~\eqref{eq:torus-kernel} for $\Z\subset\R$ and $c=0$ at time $1/(2\pi y^2)$ give
\begin{equation}\label{eq:range-primitive}
 \phi_Y(y)=2\sum_{j\ge1}e^{-\pi j^2/y^2}=y\sum_{j\in\Z}e^{-\pi j^2y^2}-1\qquad(y>0)\,.
\end{equation}

Both series are smooth. Their common function satisfies $\phi_Y'(y)=\Prob(Y\le y)$. Termwise differentiation gives $\Prob(Y\le y)\sim 4\pi y^{-3}e^{-\pi/y^2}$ as $y\downarrow0$. It also gives $\Prob(Y>y)\sim 4\pi y^2e^{-\pi y^2}$ as $y\to\infty$. In each differentiated sum the terms of index $j\ge2$, divided by the first term, tend to zero and are dominated by a constant times $j^2e^{-\pi(j^2-1)}$ for $0<y\le1$ in the first limit and $y\ge1$ in the second. These bounds give finite moments of all real orders. The complex moment function is entire. Comparing the two primitives at $y$ and~$1/y$ gives $\phi_Y''(y)=y^{-3}\phi_Y''(1/y)$, hence the symmetry. For $\re s<0$, two integrations by parts and termwise integration of the first series give
\begin{equation*}
 \E[Y^s]=s(s-1)\int_0^\infty y^{s-2}\phi_Y(y)\,\dd y=s(s-1)\,\pi^{(s-1)/2}\,\Gamma\bigl(\tfrac{1-s}{2}\bigr)\,\zeta(1-s)\,,
\end{equation*}
which, by symmetry, gives~\eqref{eq:range-xi}. The zeros follow from $\zeta(s)\ne0$ for $\re s\ge1$~\cite[Ch.~13]{Davenport1980} and the symmetry, the pole of~$\zeta$ at $s=1$ canceling the zero of $s-1$.
\end{proof}

\subsection{Winding numbers on the circle and Dirichlet characters}\label{subsec:circle}

For a Dirichlet character~$\chi$ modulo~$q$, put $L(s,\chi)=\sum_{n\ge1}\chi(n)n^{-s}$ for $\re s>1$.

Let $\chi$ be a primitive character of conductor $q>1$ and parity $\kappa\in\{0,1\}$, defined by $\chi(-1)=(-1)^\kappa$. By~\eqref{eq:winding-law} for $\Z\subset\R$, a closed bridge of duration $q/(2\pi t)$ on the circle $\R/\Z$ has winding number $n\in\Z$ with probability
\begin{equation}\label{eq:circle-law}
 \Prob\bigl(W_{q/(2\pi t)}=n\bigm|W_{q/(2\pi t)}\in\Z\bigr)=\frac{e^{-\pi n^2t/q}}{\sum_{j\in\Z}e^{-\pi j^2t/q}}\qquad(n\in\Z,\ t>0)\,.
\end{equation}
The lifted endpoint on the $q$-fold cover $\R/q\Z$ determines the residue of the winding number~$n$ modulo~$q$, hence $\chi(n)$. The weight of~$n$ is $\chi(n)$ for even parity. For odd parity, it is $n\chi(n)$, which uses both the sign and the magnitude of~$n$. For $t>0$, put
\begin{equation}\label{eq:winding-kernel}
 K_\chi(t)=\frac12\Bigl(\sum_{j\in\Z}e^{-\pi j^2t/q}\Bigr)\,\E\bigl[W^{\,\kappa}\chi(W)\bigm|W\in\Z\bigr]=\sum_{n\ge1}n^\kappa\chi(n)\,e^{-\pi n^2t/q}\,,\qquad W=W_{q/(2\pi t)}\,,
\end{equation}
and define the \textbf{winding transform} of~$\chi$ by
\begin{equation}\label{eq:winding-transform}
 \mathcal M_\chi(s)=\int_0^\infty K_\chi(t)\,t^{(s+\kappa)/2}\,\frac{\dd t}{t}\,.
\end{equation}

\begin{proposition}\label{prop:winding-transform}
Let $\chi$ be a primitive Dirichlet character of conductor $q>1$ and parity~$\kappa$. The integral~\eqref{eq:winding-transform} converges for every $s\in\C$. It defines an entire function~$\mathcal M_\chi$ with
\begin{equation}\label{eq:completed-L}
 \mathcal M_\chi(s)=(q/\pi)^{(s+\kappa)/2}\,\Gamma\bigl(\tfrac{s+\kappa}{2}\bigr)\,L(s,\chi)\qquad(\re s>1)\,.
\end{equation}
There is a complex number $w_\chi$ of modulus one such that $\mathcal M_\chi(s)=w_\chi\,\mathcal M_{\bar\chi}(1-s)$ for all $s\in\C$. The function $L(s,\chi)$ extends to an entire function. The zeros of~$\mathcal M_\chi$ are exactly the zeros of $L(s,\chi)$ in the strip $0<\re s<1$, with the same multiplicities.
\end{proposition}

\begin{proof}
The proof is an adaptation of the classical proof~\cite[Ch.~9]{Davenport1980}. Poisson summation in each residue class modulo~$q$, which is the equality of the two sums~\eqref{eq:torus-kernel} for the lattice $q\Z$ (differentiated in~$c$ when $\kappa=1$), and the Gauss sums $\sum_{c\bmod q}\chi(c)e^{2\pi icj/q}=\bar\chi(j)G(\chi)$ of the primitive~$\chi$ give $K_\chi(t)=(-i)^\kappa G(\chi)q^{-1/2}t^{-\kappa-1/2}K_{\bar\chi}(1/t)$ for $t>0$. For every $A>0$, $K_\chi(t)=O(t^A)$ as $t\downarrow0$ and $K_\chi(t)=O(t^{-A})$ as $t\to\infty$. Hence~$\mathcal M_\chi$ is entire. Termwise integration gives~\eqref{eq:completed-L} for $\re s>1$. The inversion formula with $t\mapsto1/t$ gives the functional equation with $w_\chi=(-i)^\kappa G(\chi)/\sqrt q$. This number has modulus one, as $\abs{G(\chi)}=\sqrt q$. As $1/\Gamma$ is entire and $L(s,\chi)\ne0$ for $\re s\ge1$~\cite[Chs.~4 and~14]{Davenport1980}, the zeros of~$\mathcal M_\chi$ lie in the strip and are those of $L(s,\chi)$.
\end{proof}

\subsection{The generalized Riemann hypothesis for bridges}\label{subsec:grh}
\begin{proposition}\label{prop:grh-bridges}
The \textbf{generalized Riemann hypothesis} for Dirichlet $L$-functions states that every zero in the strip $0<\re s<1$ of every $L(s,\chi)$, continued meromorphically ($\zeta(s)$ for the character modulo one), has real part~$1/2$. It holds if and only if every zero of the entire function $s\mapsto\E[Y^s]$ of Theorem~\ref{thm:range}, and every zero of the winding transform $\mathcal M_\chi$ of each primitive Dirichlet character~$\chi$ of conductor greater than one, has real part~$1/2$.
\end{proposition}

\begin{proof}
If $\chi$ modulo~$q$ is induced by the primitive character~$\chi^*$ of conductor~$q^*$, comparing Euler products and continuing analytically gives
\begin{equation}\label{eq:induced}
 L(s,\chi)=L(s,\chi^*)\prod_{p\mid q,\ p\nmid q^*}\bigl(1-\chi^*(p)p^{-s}\bigr)\,.
\end{equation}
The finite product has no zeros with $\re s>0$. Hence the zeros of $L(s,\chi)$ in the strip are those of $L(s,\chi^*)$. When $q^*=1$, the primitive function is~$\zeta$. Theorem~\ref{thm:range} identifies its zeros in the strip with those of~$\E[Y^s]$. When $q^*>1$, Proposition~\ref{prop:winding-transform} identifies the zeros of $L(s,\chi^*)$ in the strip with those of~$\mathcal M_{\chi^*}$.
\end{proof}

\subsection{Bridges on covers}\label{subsec:dict-covers}

Let $X$ be a closed connected Riemannian manifold with Laplace--Beltrami operator~$\Delta_X$ and volume $\vol(X)$. Its \textbf{heat kernel} $p^X_t(y,y')$ ($t>0$), the unique fundamental solution of $\partial_tu=\frac12\Delta_Xu$, is the transition density of \textbf{Brownian motion}~$W$ on~$X$. Choose a real orthonormal eigenbasis $(f_i)_{i\in I}$ of $L^2(X)$, indexed in order of nondecreasing eigenvalue starting at $i=0$, with $-\Delta_X f_i=\lambda_i(X) f_i$ and $\lambda_0(X)=0$. On $X$, choose $f_0=\vol(X)^{-1/2}$. Then
\begin{equation}\label{eq:dict-spectral}
 p^X_t(y,y')=\sum_{i\in I}e^{-\lambda_i(X)t/2}\,f_i(y)f_i(y')\,,
\end{equation}
uniformly for $t\ge t_0>0$. Since $X$ is connected, the heat kernel is positive. Every eigenvalue after $\lambda_0(X)$ is then positive~\cite[pp.~134--157]{Chavel1984}. If $p^X_t(y,y')>0$, the \textbf{bridge} of duration~$t$ from~$y$ to~$y'$ is Brownian motion started at~$y$ and conditioned to be at~$y'$ at time~$t$~\cite{Hsu2002}. We write $\Prob(\,\cdot\mid W_t=y')$ for its law. For a torus $\R^n/\Lambda$ these are the objects of Section~\ref{subsec:torus}, with $p^X_t(y,y')=p^\Lambda_t(y'-y)$.

For the cover $\R^n\to\R^n/\Lambda$, the deck group~$\Lambda$ acts by translations. The lift from~$0$ of a bridge to the class of~$c$ ends at its lifted endpoint $W_t\in c+\Lambda$ (Definition~\ref{def:torus-bridge}). The deck transformation that carries $c$ to the endpoint of the lift is translation by $W_t-c$. If $c=0$, the lattice vector $W_t-c$ is the winding number. Let $\Lambda'\subseteq\Lambda$ be a sublattice of finite index. The cover $\R^n/\Lambda'\to\R^n/\Lambda$ has finite deck group $\Lambda/\Lambda'$. The deck transformation reached by the lift of a closed bridge is its winding number modulo~$\Lambda'$.

\begin{lemma}\label{lem:dict-phase}
\begin{enumerate}
\item Let $G_0$ be a compact group, $\psi\colon G_0\to\C^\times$ a continuous homomorphism with $\psi\ne1$, and $\mathbf g$ a Haar-distributed point of~$G_0$. Then $\E[\psi(\mathbf g)]=0$.
\item Let $(\Omega,\mu)$ be a measure space, $\sigma$ a bijection of~$\Omega$, measurable in both directions and preserving~$\mu$, and $\phi\in L^1(\mu)$ with $\phi\circ\sigma=c\,\phi$ almost everywhere for a constant $c\ne1$. Then $\int\phi\,\dd\mu=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose $\gamma_0\in G_0$ with $\psi(\gamma_0)\ne1$. Then $\gamma_0\mathbf g$ is again Haar-distributed, so $\E\psi(\mathbf g)=\psi(\gamma_0)\E\psi(\mathbf g)$. (2) As $\sigma$ preserves~$\mu$, we have $\int\phi\,\dd\mu=\int\phi\circ\sigma\,\dd\mu=c\int\phi\,\dd\mu$.
\end{proof}

In parts (2) to~(4) of the next proposition, a countable group~$\Gamma$ acts on a measure space $(\widetilde X,\mu)$ by bijections that are measurable in both directions and preserve~$\mu$. The action has a \textbf{fundamental domain}~$\mathcal D$, that is, a measurable set whose translates $\gamma\mathcal D$ are disjoint with union~$\widetilde X$. For a subgroup~$\Gamma'$ and a $\Gamma'$-invariant measurable $\phi\ge0$, put
\[\int_{\Gamma'\backslash\widetilde X}\phi\,\dd\mu=\int_{\mathcal D'}\phi\,\dd\mu,
\]
where $\mathcal D'=\bigcup_{\gamma\in I}\gamma\mathcal D$ for a set~$I$ of representatives of the cosets $\Gamma'\gamma$. Then $\mathcal D'$ is a fundamental domain for~$\Gamma'$, the integral does not depend on $\mathcal D$ and~$I$, and it extends to $\Gamma'$-invariant~$\phi$ integrable on~$\mathcal D'$. Suppose that $\widetilde X$ is a unimodular second countable locally compact group with Haar measure~$\mu$ and that $\Gamma$ is a countable discrete subgroup acting by left translations. Choose a countable open cover on each member of which the quotient map is injective. Removing from each member all $\Gamma$-translates of earlier members gives a measurable fundamental domain by taking the union of the remainders. Its integral agrees with the quotient integral of~\cite[Theorem~6]{MITIntegration}, since summing over the translates recovers Haar integration on~$\widetilde X$. Here and below, inversion interchanges left and right cosets and preserves Haar measure on unimodular groups, and the formula extends from compactly supported continuous functions to integrable functions by equality of the measures.

\begin{proposition}\label{prop:dict-unfold}
\begin{enumerate}
\item Let $\mathrm{pr}\colon\widetilde X\to X$ be a cover with deck group~$\Gamma$. Suppose that it is either the cover $\R^n\to\R^n/\Lambda$, with $\Gamma=\Lambda$ and $p^{\widetilde X}_t(z,z')=p_t(z'-z)$, or a regular cover of a closed connected Riemannian manifold with $\Gamma$ finite and acting simply transitively on each fiber, $\widetilde X$ closed and with the pulled-back metric. Let $t>0$, let $y,y'\in X$, and let $\tilde y,\tilde y'$ be lifts of $y,y'$. For every $z\in\widetilde X$,
\begin{equation}\label{eq:dict-images}
 p^X_t(\mathrm{pr}\,z,y')=\sum_{\gamma\in\Gamma}p^{\widetilde X}_t(z,\gamma\tilde y')\,,
\end{equation}
and the lift from~$\tilde y$ of the bridge of duration~$t$ from~$y$ to~$y'$ ends at $\mathbf g\tilde y'$, where the deck transformation~$\mathbf g\in\Gamma$ has the law
\begin{equation}\label{eq:dict-sheet}
 \Prob(\mathbf g=\gamma)=\frac{p^{\widetilde X}_t(\tilde y,\gamma\tilde y')}{p^X_t(y,y')}\qquad(\gamma\in\Gamma)\,.
\end{equation}
Replacing $\tilde y,\tilde y'$ by $\gamma_1\tilde y,\gamma_2\tilde y'$ replaces~$\mathbf g$ by $\gamma_1\mathbf g\gamma_2^{-1}$.
\item Let $\Gamma$ act on a countable set~$\mathcal Q$, with a set~$\mathcal Q_0$ of representatives of the orbits and stabilizers~$\Gamma_w$, and let $\Psi\colon\widetilde X\times\mathcal Q\to\C$ be measurable in the first variable, with $\Psi(\gamma z,\gamma w)=\Psi(z,w)$ and $\sum_{w\in\mathcal Q}\int_{\mathcal D}\abs{\Psi(z,w)}\,\dd\mu(z)<\infty$. Then
\begin{equation}\label{eq:dict-unfold}
 \int_{\Gamma\backslash\widetilde X}\sum_{w\in\mathcal Q}\Psi(z,w)\,\dd\mu(z)=\sum_{w\in\mathcal Q_0}\int_{\Gamma_w\backslash\widetilde X}\Psi(z,w)\,\dd\mu(z)\,,
\end{equation}
the inner series converging absolutely for $\mu$-almost every $z\in\mathcal D$, the orbital integrals converging absolutely, and the series of their absolute values converging.
\item In~(2), let $w\in\mathcal Q_0$, let $c\ne1$ be a constant, and let $\sigma$ be a bijection of~$\widetilde X$, measurable in both directions, preserving~$\mu$ and commuting with~$\Gamma_w$, with $\Psi(\sigma z,w)=c\,\Psi(z,w)$ for all~$z$. Then $\int_{\Gamma_w\backslash\widetilde X}\Psi(z,w)\,\dd\mu(z)=0$.
\item In~(2), let $\widetilde X$ be a unimodular second countable locally compact group with Haar measure~$\mu$, on which~$\Gamma$ acts by left translations. Let $w\in\mathcal Q_0$, let $\mathcal G\subseteq\widetilde X$ be a closed unimodular subgroup containing~$\Gamma_w$, and let $u\in\mathcal G$ and a constant $c\ne1$ satisfy $\Psi(y_1uz,w)=c\,\Psi(y_1z,w)$ for all $y_1\in\mathcal G$ and $z\in\widetilde X$. Then $\int_{\Gamma_w\backslash\widetilde X}\Psi(z,w)\,\dd\mu(z)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $\R^n\to\R^n/\Lambda$, the identity~\eqref{eq:dict-images} is the first sum in~\eqref{eq:torus-kernel}. For a finite deck group, the right-hand side of ~\eqref{eq:dict-images} is a fundamental solution of the heat equation on~$X$ in $(\mathrm{pr}\,z,y')$, as $\mathrm{pr}$ is a local isometry, and from uniqueness we obtain equality. So the right-hand side of~\eqref{eq:dict-sheet} is a law on~$\Gamma$. Sample a sheet~$\gamma$ of positive weight from this law, run the bridge on~$\widetilde X$ from~$\tilde y$ to~$\gamma\tilde y'$ and project it to~$X$. By~\eqref{eq:dict-images}, the resulting path has the finite-dimensional densities of the bridge on~$X$, and its lift from~$\tilde y$ ends at~$\gamma\tilde y'$. This proves~\eqref{eq:dict-sheet}. The last assertion holds because the lift from~$\gamma_1\tilde y$ is the image under~$\gamma_1$ of the lift from~$\tilde y$.

(2) This equality is the usual unfolding: the orbit of $w\in\mathcal Q_0$ contributes $\sum_\gamma\int_{\gamma\mathcal D}\Psi(z,w)\,\dd\mu=\int_{\Gamma_w\backslash\widetilde X}\Psi(z,w)\,\dd\mu$ to the left-hand side of~\eqref{eq:dict-unfold}, with $\gamma$ running over representatives of the cosets $\Gamma_w\gamma$, by the invariance of~$\Psi$ and~$\mu$. The same computation for~$\abs{\Psi}$ justifies the interchanges.

(3) The map~$\sigma$ permutes the fundamental domains of~$\Gamma_w$, so it preserves the measure of $\Gamma_w\backslash\widetilde X$, and Lemma~\ref{lem:dict-phase}(2) applies.

(4) Applying~\cite[Theorem~6]{MITIntegration} successively to the inclusions $\Gamma_w\subseteq\mathcal G\subseteq\widetilde X$ writes the integral as
\[
\int_{\mathcal G\backslash\widetilde X}\int_{\Gamma_w\backslash\mathcal G}\Psi(y_1z,w)\,\dd y_1\,\dd z,
\]
where the inner integrals converge absolutely for almost every~$z$ by~(2). Right translation by~$u$ preserves~$\dd y_1$, as $\mathcal G$ is unimodular, and multiplies the inner integrand by~$c$, so each inner integral vanishes by Lemma~\ref{lem:dict-phase}(2).
\end{proof}

\begin{proposition}\label{prop:dict-cover}
Let $\widetilde X$ be a connected regular cover of~$X$ with finite deck group~$\Gamma$. Suppose that $\widetilde X$ is closed. As $t\to\infty$, the deck transformation~$\mathbf g$ reached by the lift of the bridge of duration~$t$ between any two points of~$X$, relative to any lifts, satisfies $\abs\Gamma\,\Prob(\mathbf g=\gamma)\to1$ for every $\gamma\in\Gamma$. For a closed bridge the conjugacy class of~$\mathbf g$ does not depend on the lift. For a closed bridge and every conjugacy class~$\mathcal K$ of~$\Gamma$, the probability satisfies $\Prob(\mathbf g\in\mathcal K)\to\abs{\mathcal K}/\abs\Gamma$.
\end{proposition}

\begin{proof}
Apply~\eqref{eq:dict-spectral} on~$\widetilde X$, where $f_0=\vol(\widetilde X)^{-1/2}$ and $\lambda_1(\widetilde X)>0$. An application of the Cauchy--Schwarz inequality yields $\vol(\widetilde X)p^{\widetilde X}_t(z,z')-1=O(e^{-\lambda_1(\widetilde X)t/2})$ uniformly in $z,z'$. By~\eqref{eq:dict-sheet}, $\abs\Gamma\,\Prob(\mathbf g=\gamma)$ is the ratio of $\vol(\widetilde X)p^{\widetilde X}_t(\tilde y,\gamma\tilde y')$ to the mean of these numbers over~$\gamma$, so it tends to one. By Proposition~\ref{prop:dict-unfold}(1) with $\gamma_2=\gamma_1$, a change of lift conjugates the deck transformation reached by the lift of a closed bridge. Summing over~$\mathcal K$ gives the last assertion.
\end{proof}

Let $\calO$ be the valuation ring of a finite extension of~$\Q_p$, with residue field $\mathbb{F}_q$, uniformizer~$\varpi$ and valuation~$v$ normalized by $v(\varpi)=1$, and put $e_\calO=v(p)$. Let $V$ be a free $\calO$-module of rank~$n'$, let $V'\subseteq V$ be a submodule of finite index, and put $H=V/V'$. For a $\Z_p$-basis $(v_1,\dots,v_n)$ of~$V$, let $\Lambda\subseteq\Z^n$ be the kernel of the map $(n_i)\mapsto\sum_in_iv_i+V'$ from~$\Z^n$ to~$H$.

\begin{proposition}\label{prop:dict-return}
\begin{enumerate}
\item The set~$\Lambda$ is a lattice of index $\#H$ in~$\Z^n$. The map $\R^n/\Lambda\to\R^n/\Z^n$ is a regular cover with finite deck group $\Z^n/\Lambda\simeq H$.
\item The lift of the closed bridge of duration~$t$ on $\R^n/\Z^n$ to this cover is a closed path if and only if its winding number~$W_t$ lies in~$\Lambda$. This is equivalent to the image of~$W_t$ in~$V$ lying in~$V'$. This event has probability $p^\Lambda_t(0)/p^{\Z^n}_t(0)$. As $t\to\infty$, this probability tends to $1/\#H=q^{-\len_\calO H}$.
\item If $V'=AV+p^jV$ for an endomorphism~$A$ of~$V$ and an integer $j\ge0$, and $A=U\diag(z_1,\dots,z_{n'})U'$ in a basis of~$V$ with $U,U'$ invertible (such a factorization exists~\cite[Ch.~III, \S7]{Lang2002}), then $\len_\calO H=\sum_i\min\bigl(v(z_i),e_\calO j\bigr)$, with $v(0)=\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) As $p\calO=\varpi^{e_\calO}\calO$, the module~$H$ is killed by some~$p^j$, so $\Z^n\to H$ factors through $(\Z/p^j\Z)^n\simeq V/p^jV$ and is onto, and $p^j\Z^n\subseteq\Lambda$. (2) The lift of the closed bridge to~$\R^n/\Lambda$ ends at the class of~$W_t$. By~\eqref{eq:winding-law} and the second sum in~\eqref{eq:torus-kernel} with $\covol(\Lambda)=\#H$, the probability is $\sum_{w\in\Lambda}p_t(w)/p^{\Z^n}_t(0)$, that is, $1/\#H$ times $\sum_{\xi\in\Lambda^*}e^{-2\pi^2t\abs\xi^2}/\sum_{\xi\in\Z^n}e^{-2\pi^2t\abs\xi^2}$, and both sums tend to one as $\Lambda^*\subseteq p^{-j}\Z^n$. A module of length~$l$ over~$\calO$ has $q^l$ elements. (3) Through~$U$, we have $H\simeq\bigoplus_i\calO/(z_i\calO+p^j\calO)$. The ideals satisfy $z_i\calO+p^j\calO=\varpi^{\min(v(z_i),e_\calO j)}\calO$.
\end{proof}

\section{A one-sided criterion}\label{sec:criterion}
The logarithmic derivative of each winding transform differs from that of the corresponding Dirichlet $L$-function by the logarithmic derivative of the completion factor in~\eqref{eq:completed-L}. The laws of the winding numbers of bridges therefore determine sums over primes. By Landau's theorem and the quadratic large sieve, a one-sided upper bound for one such sum implies that all zeros of $\E[Y^s]$ and of the winding transforms have real part~$1/2$. We compare smoothed sums over prime powers in an arithmetic progression before and after a quadratic twist.

\subsection{Primes from winding numbers}\label{subsec:primes}
Let $\Lambda(n)$ be the von Mangoldt function. For a primitive character~$\chi$ of conductor $q>1$ and parity~$\kappa$, the logarithmic derivatives of the Euler product and of~\eqref{eq:completed-L} yield, for $\re s>1$,
\begin{equation}\label{eq:primes-from-windings}
 \sum_{n\ge1}\frac{\Lambda(n)\chi(n)}{n^{s}}=\frac{\dd}{\dd s}\log\Bigl[(q/\pi)^{(s+\kappa)/2}\,\Gamma\bigl(\tfrac{s+\kappa}{2}\bigr)\Bigr]-\frac{\mathcal M_\chi'(s)}{\mathcal M_\chi(s)}\,,
\end{equation}
where the derivative $\mathcal M_\chi'$ is the transform~\eqref{eq:winding-transform} of~$K_\chi$ weighted by $\tfrac12\log t$.

\subsection{The twisted prime sum}\label{subsec:twisted-sum}
Fix a positive integer~$M$ divisible by~$16$ and a prime
\begin{equation}\label{eq:d-class}
 d\equiv M/2-1\pmod M\,.
\end{equation}
Since $\gcd(M/2-1,M)=1$, there are infinitely many such primes, and $d\equiv7\pmod8$. Hence the Legendre symbol $\chi_d(n)=(n/d)$, a primitive real character of conductor~$d$, has $\chi_d(2)=1$. Put $\Lambda_d(n)=\Lambda(n)(1-\chi_d(n))$, $\alpha_M=1/\varphi(M)$ with Euler's function~$\varphi$, and for $\re s>1$ and $y\ge1$, write
\begin{equation}\label{eq:S-M}
 F_M(s)=\sum_{n\equiv1\ (\mathrm{mod}\ M)}\frac{\Lambda_d(n)}{n^{s}}\,,\qquad
 S_M(y)=\sum_{\substack{n\le y\\ n\equiv1\ (\mathrm{mod}\ M)}}\Lambda_d(n)\Bigl(\frac1n-\frac1y\Bigr)\,.
\end{equation}
Integrating $x\mapsto(1/n-1/x)_+$ of~$S_M$ termwise gives $\int_1^\infty S_M(x)x^{-s}\,\dd x=F_M(s)/(s(s-1))$ for $\re s>1$. Orthogonality of the characters~$\omega$ modulo~$M$ gives
\begin{equation}\label{eq:F-M}
 F_M(s)=\alpha_M\sum_{\omega\bmod M}\Bigl(-\frac{L'}{L}(s,\omega)+\frac{L'}{L}(s,\omega\chi_d)\Bigr)\,.
\end{equation}
By~\eqref{eq:primes-from-windings}, with Theorem~\ref{thm:range} for the trivial character and~\eqref{eq:induced} for imprimitive ones, $S_M$ is therefore an average over~$\omega$ of differences of smoothed prime sums expressed through the laws of the winding numbers and of the range of bridges. As $d\nmid M$, every $\omega\chi_d$ is nonprincipal, so $F_M$ is meromorphic on~$\C$ with a simple pole of residue~$\alpha_M$ at $s=1$, coming from the principal~$\omega$, and we put
\begin{equation}\label{eq:R-M}
 c_M=\lim_{s\to1}\Bigl(F_M(s)-\frac{\alpha_M}{s-1}\Bigr)-\alpha_M\,,\qquad
 R_M(y)=S_M(y)-\alpha_M\log y-c_M\,.
\end{equation}
By the prime number theorem in arithmetic progressions, $R_M(y)\to0$ as $y\to\infty$ (Lemma~\ref{lem:two-scales}). The same definitions with the modulus~$1$ in place of~$M$, and the same~$d$, give $\alpha_1=1$, $F_1$, $S_1$, $c_1$ and~$R_1$.

\begin{proposition}[One-sided criterion]\label{prop:criterion}
Let $M_0$ be a positive integer divisible by~$16$. Suppose that for every positive multiple~$M$ of~$M_0$, every prime $d\equiv M/2-1\pmod M$ and every $\delta>0$ there exists $x_0=x_0(M,d,\delta)$ such that the remainder~\eqref{eq:R-M} formed with $M$ and~$d$ satisfies $R_M(x)\le x^{-1/2+\delta}$ for all $x\ge x_0$. Then every zero of $\E[Y^s]$ and every zero of the winding transform of every primitive Dirichlet character of conductor greater than one has real part~$1/2$.
\end{proposition}

\subsection{Quadratic twists with a prescribed zero-free region}\label{subsec:twists}
The next lemma finds quadratic twists whose $L$-functions, twisted by any character modulo $M$, have no zeros in a given bounded region to the right of the critical line.

\begin{lemma}\label{lem:twists}
Let $M$ be a positive integer divisible by~$16$. Let $1/2<\beta<1$. Let $H\ge1$. There are arbitrarily large primes $d\equiv M/2-1\pmod M$ such that, for every character~$\omega$ modulo~$M$, $L(s,\omega\chi_d)\ne0$ for all~$s$ with $\re s\ge\beta$ and $\abs{\im s}\le H$.
\end{lemma}

\begin{proof}
A zero makes a mollified Dirichlet polynomial in~$\chi_d$ large. The quadratic large sieve \cite[Theorem~1]{HeathBrown1995} shows that this happens for few~$d$. Since the Euler product converges absolutely and does not vanish for $\mathrm{Re}(s)>1$, it suffices to treat the rectangle $\mathcal Q=\{\beta\le\re s\le1,\ \abs{\im s}\le H\}$. Put $\eta_0=(\beta-1/2)/10$, let $X$ sufficiently large in terms of $M,\beta,$ and $H$, $X_1=X^{1-2\eta_0}$ and $X_2=X^{\eta_0}$, and let $d$ range over the primes in $(X/2,X]$ in the class~\eqref{eq:d-class}. Fix~$\omega$ and write $\psi=\omega\chi_d$, a nonprincipal character modulo~$Md$.

By the P\'olya--Vinogradov inequality~\cite[Ch.~23]{Davenport1980}, $\sum_{n\le y}\psi(n)=O_M(\sqrt X\log X)$ uniformly in~$y$, and partial summation gives $L(s,\psi)=\sum_{n\le X_1}\psi(n)n^{-s}+O_{M,H}(\sqrt X\log X\cdot X_1^{-\beta})$ on~$\mathcal Q$. Multiply by $\sum_{j\le X_2}\mu(j)\psi(j)j^{-s}=O_\beta(X_2^{1-\beta})$, where $\mu$ is the M\"obius function. As $\sum_{j\mid n}\mu(j)=0$ for $1<n\le X_2$, the product of the two finite sums is $1+\Pi_d(s)$ with
\begin{equation*}
 \Pi_d(s)=\sum_{X_2<n\le X_1X_2}\frac{\lambda_n\,\omega(n)\,\chi_d(n)}{n^{s}}\,,\qquad \lambda_n=\sum_{\substack{j\mid n,\ j\le X_2\\ n/j\le X_1}}\mu(j)\,.
\end{equation*}
At a zero $s\in\mathcal Q$ of $L(\cdot,\psi)$ this gives $1+\Pi_d(s)=O_{M,H,\beta}(X^{1/2-\beta+(1+\beta)\eta_0}\log X)$, with a negative exponent because $\beta-1/2=10\eta_0$. Hence, for $X$ large, a zero in~$\mathcal Q$ implies $\sup_{\mathcal Q}\abs{\Pi_d}\ge1/2$.

Write each~$n$ in the range of~$\Pi_d$ as $n=2^{\varkappa}v^2u$ with $\varkappa\in\{0,1\}$ and $u$ odd and squarefree. Since $u,v\le X_1X_2<X/2<d$ and $\chi_d(2)=1$, we have $\chi_d(n)=\chi_d(u)$. On each of $O(\log X)$ dyadic blocks $A<n\le2A$ the part of~$\Pi_d(s)$ is $\sum_u\chi_d(u)\widetilde\lambda_u(s)$, where $\widetilde\lambda_u(s)$, the sum of $\lambda_n\omega(n)n^{-s}$ over the~$n$ of the block with odd squarefree part~$u$, does not depend on~$d$. Let $\mathcal Q'$ be the set of points at distance at most~$\eta_0$ from~$\mathcal Q$, on which $\re s\ge\beta-\eta_0$. For each $\eta_1>0$, $\abs{\lambda_n}\ll_{\eta_1}A^{\eta_1}$, and $u$ arises from $O(\sqrt{A/u})$ pairs $(\varkappa,v)$, so $\sum_u\abs{\widetilde\lambda_u(s)}^2\ll_{\eta_1}A^{1-2(\beta-\eta_0)+2\eta_1}\log A$ on~$\mathcal Q'$. Heath-Brown's large sieve for real characters~\cite[Theorem~1]{HeathBrown1995} states that for complex numbers~$a_u$ and every $\eta_1>0$,
\begin{equation*}
 \sum_{\substack{0<d\le X\\ d\ \text{odd, squarefree}}}\left\lvert\,\sum_{\substack{0<u\le A\\ u\ \text{odd, squarefree}}}\hspace{-3ex}a_u\Bigl(\frac ud\Bigr)\right\rvert^2\ll_{\eta_1}(AX)^{\eta_1}(A+X)\sum_{\substack{0<u\le A\\ u\ \text{odd, squarefree}}}\hspace{-3ex}\abs{a_u}^2\,,
\end{equation*}
where $(u/d)$ denotes the Jacobi symbol. Our primes~$d$ are among these integers, with $(u/d)=\chi_d(u)$, and all terms are nonnegative. The inequality with sieve length $2A$ in each block, where $X_2/2\le A\le X_1X_2<X$, and the Cauchy--Schwarz inequality over the blocks give $\sum_d\abs{\Pi_d(s)}^2\ll_{\eta_1}X^{1+6\eta_1}X_2^{1-2\beta+2\eta_0}$ for $s\in\mathcal Q'$. The function $\abs{\Pi_d}^2$ is subharmonic, and planar Brownian motion started at $s\in\mathcal Q$ and stopped on a circle about~$s$ leaves the disk at a uniformly distributed point. So, by~\eqref{eq:gau-stopping}, $\abs{\Pi_d(s)}^2$ is at most its mean over each circle about~$s$ of radius at most~$\eta_0$, and hence at most its mean over the disk of radius~$\eta_0$ about~$s$. Therefore
\begin{equation*}
 \sum_d\sup_{\mathcal Q}\abs{\Pi_d}^2\le\frac{1}{\pi\eta_0^2}\int_{\mathcal Q'}\sum_d\abs{\Pi_d(s)}^2\,\dd s\ll_{\eta_1,\beta,H}X^{1+6\eta_1}X_2^{1-2\beta+2\eta_0}=X^{1+6\eta_1-18\eta_0^2}\,,
\end{equation*}
where $\dd s$ is the area measure and the last equality uses $2\beta-1=20\eta_0$.

Choose $\eta_1$ with $6\eta_1<9\eta_0^2$. Then there are $O(X^{1-9\eta_0^2})$ primes~$d$ for which some $L(\cdot,\omega\chi_d)$ has a zero in~$\mathcal Q$. By the prime number theorem in arithmetic progressions, the class~\eqref{eq:d-class} contains $\gg_MX/\log X$ primes in $(X/2,X]$. So for large~$X$ some prime~$d$ in the class is not exceptional for any~$\omega$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:criterion}}\label{subsec:landau}

The Mellin transform of~$S_M$ gives
\begin{equation}\label{eq:Phi}
 \Phi(s):=\int_1^\infty R_M(x)\,x^{-s}\,\dd x=\frac{F_M(s)}{s(s-1)}-\frac{\alpha_M}{(s-1)^2}-\frac{c_M}{s-1}\qquad(\re s>1)\,.
\end{equation}
The right-hand side continues $\Phi$ meromorphically to~$\C$. The definition of~$c_M$ in~\eqref{eq:R-M} is exactly the condition that~$\Phi$ be holomorphic at $s=1$. By~\eqref{eq:F-M}, at a point~$z$ with $0<\re z<1$ the function~$\Phi$ has at most a simple pole, with residue
\begin{equation}\label{eq:residue}
 \operatorname*{Res}_{s=z}\Phi=\frac{\alpha_M}{z(1-z)}\sum_{\omega\bmod M}\Bigl(\ord_zL(\cdot,\omega)-\ord_zL(\cdot,\omega\chi_d)\Bigr)\,,
\end{equation}
where $\ord_z$ is the order of vanishing at~$z$.

\begin{proof}[Proof of Proposition~\ref{prop:criterion}]
Suppose that $L(\rho,\chi)=0$ for a Dirichlet character~$\chi$ modulo~$q$ and some~$\rho$ with $1/2<\re\rho<1$. Put $M=M_0q$. Let $\omega_0$ be the character modulo~$M$ induced by~$\chi$. Then $L(\rho,\omega_0)=0$ by~\eqref{eq:induced}. Choose $\beta$ with $1/2<\beta<\re\rho$. Put $H=1+\abs{\im\rho}$. Let $d$ be a prime supplied by Lemma~\ref{lem:twists} for $(M,\beta,H)$. The hypothesis with $\delta=\beta-1/2$, and the boundedness of~$R_M$ on $[1,x_0]$, give a constant~$C_0$ with $C_0x^{\beta-1}-R_M(x)\ge0$ for all $x\ge1$. The Mellin transform $\Psi(s)=\int_1^\infty\bigl(C_0x^{\beta-1}-R_M(x)\bigr)x^{-s}\,\dd x$ equals $C_0/(s-\beta)-\Phi(s)$ and converges for $\re s>1$, with abscissa of convergence $\sigma_c\le1$.

We claim that $\sigma_c\le\beta$. By Landau's theorem, $\Psi$ is not holomorphic at the real point~$\sigma_c$. Otherwise, its Taylor series at a real $\sigma_1>\sigma_c$ would converge at some real $\sigma_2<\sigma_c$. The coefficients of this series are $(-1)^j/j!$ times the nonnegative integrals $\int_1^\infty\bigl(C_0x^{\beta-1}-R_M(x)\bigr)x^{-\sigma_1}(\log x)^j\,\dd x$, so by monotone convergence the integral defining $\Psi(\sigma_2)$ would converge too. Suppose $\sigma_c>\beta$. As $\Psi$ is holomorphic at $s=1$, we have $\beta<\sigma_c<1$, and $\sigma_c$ is a pole of~$\Phi$. By the choice of~$d$ no $L(\cdot,\omega\chi_d)$ vanishes at~$\sigma_c$, so by~\eqref{eq:residue} the residue of~$\Phi$ at~$\sigma_c$ is positive and that of~$\Psi$ is negative. Then $\Psi(\sigma)\to-\infty$ as $\sigma\downarrow\sigma_c$, contradicting $\Psi(\sigma)\ge0$ for real $\sigma>\sigma_c$.

Hence both~$\Psi$ and~$\Phi$ are holomorphic in $\re s>\beta$. The choice of~$d$ gives $L(\rho,\omega\chi_d)\ne0$ for every character~$\omega$ modulo~$M$, since $\re\rho>\beta$ and $\abs{\im\rho}\le H$. We also have $L(\rho,\omega_0)=0$. By~\eqref{eq:residue} the function~$\Phi$ has a pole at~$\rho$. This contradiction shows that no Dirichlet $L$-function has a zero with $1/2<\re\rho<1$. By Theorem~\ref{thm:range} and Proposition~\ref{prop:winding-transform}, with their functional equations, every zero of $\E[Y^s]$ and of~$\mathcal M_\chi$ has real part~$1/2$.
\end{proof}

\section{A CM field and two scales}\label{sec:data}
For each large~$x$, we fix a CM field~$E$, a number for each pair of its complex embeddings and three auxiliary primes (Table~\ref{tab:parameters}). The remainder $R_M(x)$ of Theorem~\ref{thm:one-sided} is built from smoothed prime sums. Lemma~\ref{lem:two-scales} expresses it as a multiple of the weighted sum~$\mathcal{R}$, plus remainders at a much larger point~$x_1$.

\subsection{Parameters}\label{subsec:dat-parameters}

Throughout Sections~\ref{sec:data} to~\ref{sec:twist} we fix a positive integer~$M$ divisible by $M_0=18480=2^4\cdot3\cdot5\cdot7\cdot11$, a prime $d\equiv M/2-1\pmod M$ and $\eps\in(0,1/100)$, and $x$ is large, as in Section~\ref{subsec:conventions}. Then $d\equiv7\pmod8$, as $16\mid M$. Every prime dividing~$M$ splits in $\Q(\sqrt{-d})$, as $-d\equiv1$ modulo~$8$ and modulo every odd prime dividing~$M$. Since all primes up to~$11$ divide~$M$, every prime that does not split is at least~$13$. As $3\mid M$, the conductor~$N_1$ below divides the moduli $Q_x$ and $B_{\mathrm t}$ of Lemmas~\ref{lem:auxiliary-primes} and~\ref{lem:row-characters}. We put
\begin{equation}\label{eq:dat-scales}
 \mathcal{L}=x^{\eps}\,,\qquad b=e^{\mathcal{L}}\,,\qquad x_1=\exp\bigl(\mathcal{L}^{1/6}\bigr)\,,
\end{equation}
\begin{equation}\label{eq:dat-ranks}
\begin{aligned}
 &m=\text{the power of $2$ in }(\sqrt x,2\sqrt x\,]\,,&\qquad&k=r+1-m\,,\\
 &r=\text{the power of $3$ in }(x^5,3x^5]\,,&&t_r=5r\,,
\end{aligned}
\end{equation}
\begin{equation}\label{eq:dat-conductor}
 e_2=22\log_2m\,,\quad e_3=\lfloor\log_3e_2\rfloor+5\,,\quad M_3=M3^{e_3}\,,\quad N_1=M_32^{e_2}\,,\quad a=N_1\lceil xb/N_1\rceil\,.
\end{equation}
Thus $x^{11}<2^{e_2}=m^{22}\le2^{22}x^{11}$ and $81e_2<3^{e_3}\le243e_2$. See Table~\ref{tab:parameters} for the meaning behind these constants.

\subsection{The field and its embeddings}\label{subsec:dat-field}

Let $K=\Q(\sqrt{-d})$, $E=K(\zeta_{N_1})$ for a primitive $N_1$-th root of unity~$\zeta_{N_1}$, and $F$ the maximal totally real subfield of~$E$. As $d\equiv3\pmod4$, the field~$K$ has discriminant~$-d$, which is prime to~$N_1$. Hence $E$ is a CM field of degree $2\varphi(N_1)$ containing the twelfth roots of unity, and
\begin{equation}\label{eq:dat-degree}
 n_F:=[F:\Q]=\varphi(N_1)=\varphi(M)\,T\,,\qquad T:=N_1/M=2^{e_2}3^{e_3}\,.
\end{equation}
An embedding of~$E$ in~$\C$ is given by $\tau\in(\Z/N_1\Z)^\times$, with $\zeta_{N_1}\mapsto e^{2\pi i\tau/N_1}$, and the sign of the image of~$\sqrt{-d}$. Conjugation changes $\tau$ to~$-\tau$ and the sign. We choose in each conjugate pair the embedding with $\sqrt{-d}\mapsto i\sqrt d$. So the pairs, equivalently the real embeddings of~$F$, are indexed by $\mathcal{P}=(\Z/N_1\Z)^\times$, with $\abs\mathcal{P}=n_F$. For an embedding~$\sigma$ of~$E$, the sign $\epsilon_{\mathrm{CM}}(\sigma)$ is $1$ or~$-1$ according as $\sigma$ is chosen or not. Let $\mathcal{T}=\{\tau\in\mathcal{P}:\tau\equiv1\pmod M\}$, with $\abs\mathcal{T}=T$.

As $K$ and $\Q(\zeta_{N_1})$ are linearly disjoint with coprime discriminants, $\calO_E=\calO_K[\zeta_{N_1}]$ and the root discriminants multiply, so that by~\cite[Ch.~2]{Washington1997}
\begin{equation}\label{eq:dat-rd}
 \mathrm{rd}_E=\abs{\disc E}^{1/[E:\Q]}=\sqrt d\,N_1\prod_{p\mid M}p^{-1/(p-1)}\,.
\end{equation}
The different ideal of~$E$ is therefore generated by
\begin{equation}\label{eq:dat-different}
 \varpi_E=\sqrt{-1}\;\zeta_{N_1}^{\,1-n_F/2}\,\sqrt{-d}\;\Phi_{N_1}'(\zeta_{N_1})\,,\qquad\sqrt{-1}=\zeta_{N_1}^{N_1/4}\,,
\end{equation}
with $\Phi_{N_1}$ the cyclotomic polynomial. Differentiating $\Phi_{N_1}(X)=X^{n_F}\Phi_{N_1}(1/X)$ at~$\zeta_{N_1}$ shows that $\zeta_{N_1}^{\,1-n_F/2}\Phi_{N_1}'(\zeta_{N_1})$ is purely imaginary, like $\sqrt{-1}$ and~$\sqrt{-d}$, so $\bar\varpi_E=-\varpi_E$.

\subsection{Separated classes}\label{subsec:dat-separated}
The first lemma of this section finds a set~$\mathcal{S}$ of classes, all congruent to~$-1$ modulo~$M_3$ and at least $T/\mathcal{L}$ in number, among which no three classes other than three equal ones satisfy a multiplicative relation of small exponents modulo~$2^{e_2}$.

\begin{lemma}[Separated classes]\label{lem:separated-classes}
For all sufficiently large~$x$ there is a set $\mathcal{S}\subset\mathcal{P}$ with the following properties.
\begin{enumerate}
\item Every element of~$\mathcal{S}$ is congruent to~$-1$ modulo~$M_3$. The cardinality $J:=\abs{\mathcal{S}}$ satisfies $J\ge T/\mathcal{L}$.
\item If $\tau_0,\tau_1,\tau_2\in\mathcal{S}$ and integers $0<i<j\le324e_2$ satisfy $(\tau_1/\tau_0)^j\equiv(\tau_2/\tau_0)^i\pmod{2^{e_2}}$, then $\tau_0=\tau_1=\tau_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\nu$ be the exponent of~$2$ in~$M$, put $H=324e_2$, $c_0=\lfloor\sqrt{e_2/\log(2e_2)}\rfloor$, $\beta_0=2^{\lfloor e_2/(c_0+4)\rfloor}$ and $q_0=\lfloor\beta_0/(2H)\rfloor$, and let~$\mathcal{S}$ consist of the classes
\begin{equation*}
 \tau(z)=-(1+M_3)^{n(z)}\bmod N_1\,,\qquad n(z)=\sum_{i<c_0}z_i\beta_0^{\,i}+\beta_0^{\,c_0}\abs z^2\,,\qquad z\in\{0,\dots,q_0-1\}^{c_0}\,.
\end{equation*}
As $\nu\ge2$, $1+M_3$ has order $2^{e_2-\nu}$ modulo~$2^{e_2}$, which for large~$x$ exceeds $H\max_zn(z)\le H(c_0+1)\beta_0^{\,c_0+2}$. Thus $z\mapsto\tau(z)$ is injective. For $\tau_l=\tau(z^{(l)})$, the relation in~(2) gives $j\,n(z^{(1)})=(j-i)\,n(z^{(0)})+i\,n(z^{(2)})$ in~$\Z$. As $jq_0<\beta_0$, there are no carries in base~$\beta_0$, so $jz^{(1)}=(j-i)z^{(0)}+iz^{(2)}$ and $j\abs{z^{(1)}}^2=(j-i)\abs{z^{(0)}}^2+i\abs{z^{(2)}}^2$, and the strict convexity of $\abs\cdot^2$ forces $z^{(0)}=z^{(1)}=z^{(2)}$. Finally, $\log_2\abs{\mathcal{S}}=c_0\log_2q_0=e_2-O(\sqrt{e_2\log e_2})$ exceeds $\log_2(T/\mathcal{L})=(1-\eps/11)e_2+O(\log e_2)$.
\end{proof}

Fix a set~$\mathcal{S}$ as in Lemma~\ref{lem:separated-classes}. For $\tau\in\mathcal{P}$ put
\begin{equation}\label{eq:dat-weights}
 w_\tau=\begin{cases}a/x&\text{if }\tau\in\mathcal{S}\,,\\ a/x_1&\text{if }\tau\notin\mathcal{S}\,,\end{cases}\qquad\bar w=\frac1{n_F}\sum_{\tau\in\mathcal{P}}\log w_\tau=\log a-\log x_1-\frac J{n_F}\log\frac{x}{x_1}\,.
\end{equation}
With $\beta_1=N_1\lceil a/(xN_1)\rceil$ and $\beta_2=N_1\lceil a/(x_1N_1)\rceil$, obtained by rounding $a/x$ and~$a/x_1$ up to multiples of~$N_1$, put
\begin{equation}\label{eq:dat-order}
 u_\tau=r^8+N_1\lceil w_\tau/N_1\rceil\in\{r^8+\beta_1,\ r^8+\beta_2\}\,.
\end{equation}

\subsection{Auxiliary primes}\label{subsec:dat-primes}
The next lemma supplies primes that split completely in~$E$: two primes $p_0,p_1$ between $b^{10}$ and~$b^{11}$ whose product is a norm from~$K$, and a prime~$N$ of prescribed size that is a norm from~$\Z[i]$.

\begin{lemma}[Auxiliary primes]\label{lem:auxiliary-primes}
Put $Q_x=(Md)^{2(e_2+6)}$. For all sufficiently large~$x$ the following hold.
\begin{enumerate}
\item Every prime $p\equiv1\pmod{Q_x}$ splits completely in~$E$. For every real $U\ge\mathcal{L}^{1/6}$ there is a prime $p\equiv1\pmod{Q_x}$ with $U\le\log p\le U+\log2$.
\item There are distinct primes $p_0,p_1\equiv1\pmod{Q_x}$ in $[b^{10},b^{11}]$ and an integer~$\pi_{01}$ of~$K$ with $\pi_{01}\bar\pi_{01}=p_0p_1$.
\item Put $\lambda_E=\log\bigl(p_0p_1\,\mathrm{rd}_E/(2\pi)\bigr)$ and $\lambda_N=m\bar w+(m-1)\lambda_E-15\mathcal{L}/2$. Then $m\mathcal{L}\le\lambda_N\le29m\mathcal{L}$, and there are a prime $N\equiv1\pmod{Q_x}$ with $\lambda_N\le\log N\le\lambda_N+\sqrt{\mathcal{L}}$ and an element~$\pi_N$ of $\Z[i]\subset E$ with $\pi_N\bar\pi_N=N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Comparing exponents gives $N_1d\mid Q_x$. Primes $p\equiv1\pmod{N_1d}$ split completely in $\Q(\zeta_{N_1d})\supset E$. By the Siegel--Walfisz theorem~\cite[Ch.~22]{Davenport1980}, for fixed $A_0,A_1>0$, every $q\le(\log y)^{A_0}$ and every reduced class modulo~$q$, the sum of $\log p$ over the primes $p\le y$ in the class is $y/\varphi(q)+O_{A_0,A_1}(y(\log y)^{-A_1})$ (prime powers, included there, add $O(\sqrt y\log^2y)$). As $\log Q_x=O_{M,d}(\log x)$ and $\log y\ge x^{\eps/6}$, it applies to $q=Q_x$ for some $A_0=A_0(M,d,\eps)$, and the sums at $y=e^U$ and~$2y$, with $A_1=A_0+2$, give a prime in $(y,2y]$.

(2) By~(1) each of the intervals $[4^jb^{10},2\cdot4^jb^{10}]\subset[b^{10},b^{11}]$, $0\le j\le h_K$, with $h_K$ the class number of~$K$, contains a prime $\equiv1\pmod{Q_x}$. Prime ideals $\mathfrak p_0\mid p_0$ and $\mathfrak p_1\mid p_1$ of~$K$ above two of these primes lie in one class, so $\mathfrak p_0\bar{\mathfrak p}_1$ is principal, like $\mathfrak p_1\bar{\mathfrak p}_1=(p_1)$, with a generator~$\pi_{01}$ of norm $p_0p_1$.

(3) As $xb\le a\le2xb$ and $\log x<\mathcal{L}^{1/6}$, each $\log w_\tau$, so~$\bar w$, lies in $[\mathcal{L}+\log x-\mathcal{L}^{1/6},\,\mathcal{L}+\log2]$, and $20\mathcal{L}\le\lambda_E\le23\mathcal{L}$ by~\eqref{eq:dat-rd} and~(2). This gives the bounds for~$\lambda_N$, after which~(1) gives~$N$, and $N\equiv1\pmod4$ is a norm from $\Z[i]\subset E$.
\end{proof}

\subsection{The sum $\mathcal{R}$}\label{subsec:dat-centered}

For a positive integer~$n$ and $\tau\in\mathcal{P}$ let $[-n]\tau=-n\tau$ if $n$ is prime to~$N_1$, and $[-n]\tau=\tau$ otherwise. With Euler's constant~$\gamma$ put
\begin{equation}\label{eq:dat-A}
 \ell_d=\gamma-\frac{L'(1,\chi_d)}{L(1,\chi_d)}\,,\qquad A_\tau(y)=\sum_{n\le a}\Lambda_d(n)\Bigl(\frac yn-w_{[-n]\tau}\Bigr)_+\quad(y\ge0)\,,
\end{equation}
and put
\begin{equation}\label{eq:dat-R}
 \mathcal{R}=\sum_{\tau\in\mathcal{T}}\Bigl\{A_\tau(a)-a\bigl(\log a-1-\ell_d-\bar w\bigr)\Bigr\}\,.
\end{equation}
We now write the remainder $R_M(x)$ exactly as $\mathcal{R}$ divided by~$aJ$, plus remainders at the much larger point~$x_1$ that the prime number theorem makes negligible, so that the bound $m\mathcal{R}\le n_Fa\mathcal{L}^5$ gives $R_M(x)\le x^{-1/2+7\eps}$.

\begin{lemma}[Two scales]\label{lem:two-scales}
Let $R_M$ and $R_1$ be the remainders of~\eqref{eq:R-M} at the moduli $M$ and~$1$. Then
\begin{equation}\label{eq:dat-identity}
 R_M(x)=\frac{\mathcal{R}}{aJ}+R_M(x_1)-\frac TJ\,R_1(x_1)\,.
\end{equation}
For every $A_1>0$ and $y\ge3$, we have $R_M(y)=O_{M,d,A_1}((\log y)^{-A_1})$. In the same range, $R_1(y)=O_{d,A_1}((\log y)^{-A_1})$. Consequently, if $m\mathcal{R}\le n_Fa\mathcal{L}^{5}$ for all sufficiently large~$x$, then $R_M(x)\le x^{-1/2+7\eps}$ for all sufficiently large~$x$.
\end{lemma}

\begin{proof}
For each~$n$, the number of $\tau\in\mathcal{T}$ with $[-n]\tau\in\mathcal{S}$ is~$J$ if $n\equiv1\pmod M$, as $\tau\mapsto-n\tau$ then maps~$\mathcal{T}$ onto the classes $\equiv-1\pmod M$. It is~$0$ otherwise, as then $[-n]\tau\not\equiv-1\pmod M$. As $x\le x_1\le a$, summing~\eqref{eq:dat-A} at $y=a$ over~$\mathcal{T}$ thus gives, by~\eqref{eq:S-M}, $a^{-1}\sum_{\tau\in\mathcal{T}}A_\tau(a)=J\bigl(S_M(x)-S_M(x_1)\bigr)+T\,S_1(x_1)$. Insert $S_M(y)=R_M(y)+\alpha_M\log y+c_M$ and $S_1(y)=R_1(y)+\log y+c_1$, where $c_1=-1-\ell_d$ by~\eqref{eq:R-M}, as $F_1(s)=1/(s-1)-\ell_d+o(1)$ at $s=1$. By~\eqref{eq:dat-weights} and $T/n_F=\alpha_M$, we also have $T(\log a-\bar w)=T\log x_1+J\alpha_M\log(x/x_1)$. The logarithms and the constants then cancel, and $\mathcal{R}/a=J\bigl(R_M(x)-R_M(x_1)\bigr)+T\,R_1(x_1)$.

The bounds for the remainders follow by partial summation from the prime number theorem modulo~$Md$~\cite[Ch.~20]{Davenport1980}. The limit of $S_M(y)-\alpha_M\log y$ is~$c_M$, since $\Phi$ of~\eqref{eq:Phi} is holomorphic at~$1$. Finally, $T/J\le\mathcal{L}$ and $n_F/J\le\varphi(M)\mathcal{L}$ by Lemma~\ref{lem:separated-classes}, so $m\mathcal{R}\le n_Fa\mathcal{L}^5$ gives $\mathcal{R}/(aJ)\le\varphi(M)\,x^{-1/2+6\eps}$, and with $A_1=1+24/\eps$ the other terms of~\eqref{eq:dat-identity} are $O(\mathcal{L}\,x^{-4})$.
\end{proof}

\subsection{Bounds on the parameters}\label{subsec:dat-sizes}

\begin{lemma}[Sizes]\label{lem:sizes}
For all sufficiently large~$x$ the following hold.
\begin{enumerate}
\item For every fixed $A_0>0$ and $\eta_0>0$ we have $x^{A_0}\le x_1$, $\;x^{A_0}x_1^{A_0}\le b^{\eta_0}$ and $b^{A_0}\le2^{m/2}$, with a threshold depending also on $A_0$ and~$\eta_0$. In particular, every quantity of the form $x^{O(1)}$ is at most~$b^{\eta_0}$.
\item The quantities $n_F$, $N_1$ and $\mathrm{rd}_E$ are at most $x^{O(1)}$. The exponents satisfy $e_2+e_3=O(\log x)$. The parameters also satisfy $x^{1/2}r^2\le2^{e_2}\le T\le n_F\le N_1\le r^3$.
\item The parameters satisfy $\sqrt x<m\le2\sqrt x$ and $x^5/2<k\le r\le3x^5$. They also satisfy $x^{1/4}m^9\le k$ and $r+5mr\le r^2$.
\item The parameter~$a$ satisfies $xb\le a<xb+N_1$. For every $\tau\in\mathcal{P}$, $a/x_1\le w_\tau\le a/x$. The parameters $\beta_1$ and~$\beta_2$ satisfy $b\le\beta_1<b+2N_1$ and $xb/x_1\le\beta_2<xb/x_1+2N_1$. Moreover, $a/x$, $\beta_1$ and the numbers $u_\tau+2jr^8$, for $\tau\in\mathcal{P}$ and $0\le j\le m$, lie in $[xb/x_1,\,(1+x^{-1})b]$.
\item The auxiliary primes satisfy $b^{20}\le p_0p_1\le b^{22}$. The parameter~$N$ satisfies $N\ge b^m$ and $\log N=O(m\mathcal{L})$. The exponents $20$ and~$22$ are those of Lemma~\ref{lem:auxiliary-primes}(2).
\item For every fixed $A\ge0$ we have $x^A(N_1+2mr^8+r)\le b/x_1$ and $n_Fm\,b^A\le2^{m/2-1}$, with a threshold depending also on~$A$.
\item For every embedding~$\sigma$ of~$E$ in~$\C$, we have $b^{-1}\le\abs{\sigma(\varpi_E)}\le b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Item~(1) compares $\log x$, $\log x_1=x^{\eps/6}$, $\log b=x^{\eps}$ and $m>\sqrt x$. (2), (3) By~\eqref{eq:dat-ranks} to~\eqref{eq:dat-rd}, $N_1=MT=O_M(x^{11}\log x)<r^3$, $\mathrm{rd}_E\le\sqrt d\,N_1$, $x^{1/2}r^2\le9x^{21/2}<2^{e_2}$, $x^{1/4}m^9\le2^9x^{19/4}<x^5/2$ and $5m+1\le r$. Item~(6) follows from (1) to~(3). (4) Rounding up adds less than~$N_1$, and $2(N_1+2mr^8+r)\le b/x$ by~(6). This gives the bounds, the last as $u_\tau+2jr^8<b+2N_1+(2m+1)r^8$. Item~(5) is Lemma~\ref{lem:auxiliary-primes}(2),(3). (7) As $\Phi_{N_1}(X)=\Phi_M(X^T)$, $\abs{\sigma(\varpi_E)}=\sqrt d\,T\abs{\Phi_M'(\xi)}$ for a primitive $M$-th root of unity~$\xi$, and $\Phi_M'(\xi)\ne0$ takes finitely many values.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lp{0.36\textwidth}p{0.42\textwidth}@{}}
\hline
Symbol & Definition & Role \\
\hline
$\mathcal{L}$, $b$ & $x^{\eps}$, $e^{\mathcal{L}}$ & size of the losses ($b$ exceeds every power of~$x$) \\
$x_1$ & $\exp(\mathcal{L}^{1/6})$ & second scale \\
$m$ & power of $2$ in $(\sqrt x,2\sqrt x]$ & number of theta lifts \\
$r$, $k$, $t_r$ & power of $3$ in $(x^5,3x^5]$; $r+1-m$; $5r$ & ranks of the Hermitian spaces \\
$N_1$ & $M3^{e_3}2^{e_2}$ with $2^{e_2}=m^{22}$ & conductor of the cyclotomic part of~$E$ \\
$a$ & multiple of~$N_1$ in $[xb,xb+N_1)$ & order of differentiation of the theta kernels at~$\mathcal{T}$ \\
$E$, $F$, $n_F$ & $\Q(\sqrt{-d},\zeta_{N_1})$, its maximal real subfield, $[F:\Q]$ & the CM field \\
$\mathcal{P}$, $\mathcal{T}$, $\mathcal{S}$ & $(\Z/N_1\Z)^\times$; classes $\equiv1$ mod~$M$; the set of Lemma~\ref{lem:separated-classes} & pairs of conjugate embeddings; $T=\abs{\mathcal{T}}$, $J=\abs{\mathcal{S}}$ \\
$w_\tau$, $\bar w$ & $a/x$ on~$\mathcal{S}$, $a/x_1$ elsewhere; mean of $\log w_\tau$ & numbers assigned to the embeddings \\
$p_0$, $p_1$, $N$ & Lemma~\ref{lem:auxiliary-primes} & completely split auxiliary primes \\
$\mathcal{R}$ & \eqref{eq:dat-R} & to be bounded by $n_Fa\mathcal{L}^5/m$ \\
\hline
\end{tabular}
\caption{Parameters attached to $M$, $d$, $\eps$ and~$x$.}\label{tab:parameters}
\end{table}

\section{Gaussian vectors and stopped Brownian motion}\label{sec:gaussian}
We now compute the second moments of linear images of the position at time one of a complex Brownian motion started at the origin, and show that they are squared Hilbert--Schmidt norms. Then we prove that for $l$ independent standard Gaussian vectors in the space of $l$ fixed vectors, the mean squared modulus of the determinant of their inner products with the fixed vectors is $l!$ times the Gram determinant of the fixed vectors. We also bound suprema and covering radii by the heat kernel (Lemmas~\ref{lem:gau-torus-sup} and~\ref{lem:gau-covering}), use labeled exit arcs and Walsh Brownian motion on a star (Section~\ref{subsec:dict-exits}), and express conditional covariances of Gaussian variables by Schur complements (Lemma~\ref{lem:dict-schur}).

Throughout the remainder of this paper, a \textbf{Hermitian space} is a finite-dimensional complex inner product space. The inner product $\inner{\cdot}{\cdot}$ is linear in the second argument. For a linear map~$A$, write $A^*$ for its adjoint. The Hilbert--Schmidt norm of~$A$ satisfies $\norm{A}_{\HS}^2=\tr(A^*A)$.

\subsection{Standard Gaussian vectors}\label{subsec:gau-endpoint}

For independent Brownian motions $W,W'$ in~$\R^n$, $Z=(W_1+iW'_1)/\sqrt2$ has the unitarily invariant density $\pi^{-n}e^{-\abs{z}^2}$ on~$\C^n$. Hence, for a Hermitian space~$\mathcal{H}$ of dimension~$n$, the law of $\sum_iZ_ie_i$ does not depend on the orthonormal basis~$(e_i)$ of~$\mathcal{H}$. A vector with this law is a \textbf{standard Gaussian vector} of~$\mathcal{H}$.

\begin{lemma}[Second moments]\label{lem:gau-moments}
Let $Z$ be a standard Gaussian vector of a Hermitian space~$\mathcal{H}$ of dimension~$n$.
\begin{enumerate}
\item For all $u,v\in\mathcal{H}$, $\E\bigl[\overline{\inner{Z}{u}}\,\inner{Z}{v}\bigr]=\inner{u}{v}$.
\item Let $Z'$ be a standard Gaussian vector of a Hermitian space~$\mathcal{H}'$, independent of~$Z$. Let $A,B\colon\mathcal{H}'\to\mathcal{H}$ be linear. Then $\E\inner{BZ'}{AZ'}=\E\bigl[\overline{\inner{Z}{BZ'}}\,\inner{Z}{AZ'}\bigr]=\tr(B^*A)$. In particular, $\E\norm{AZ'}^2=\E\abs{\inner{Z}{AZ'}}^2=\norm{A}_{\HS}^2$.
\item In orthonormal coordinates, for multi-indices $\alpha,\beta\in\Z_{\ge0}^n$,
\begin{equation}\label{eq:gau-monomials}
 \E\bigl[Z^\alpha\,\overline{Z}^{\,\beta}\bigr]=\begin{cases}\alpha!&\text{if }\alpha=\beta\,,\\0&\text{otherwise,}\end{cases}\qquad\alpha!=\prod_i\alpha_i!\,.
\end{equation}
\item If $n\ge1$, the squared radius $\abs{Z}^2$ has density $y^{n-1}e^{-y}/(n-1)!$ on $(0,\infty)$. In this case the direction $Z/\abs{Z}$ is uniform on the unit sphere of~$\mathcal{H}$. It is independent of $\abs{Z}^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The coordinates~$Z_i$ are independent. The squared modulus $\abs{Z_i}^2$ is exponential of mean one. The argument of~$Z_i$ is uniform and independent of $\abs{Z_i}^2$. Integrating over the arguments gives~\eqref{eq:gau-monomials}. Part~(1) is its case of degree one. Part~(2) is~(1) given~$Z'$, with $\inner{Z'}{B^*AZ'}$ expanded in an orthonormal basis. For $n\ge1$, part~(4) follows from polar coordinates.
\end{proof}

\begin{lemma}[Determinant moment]\label{lem:gau-determinant}
Let $u_1,\dots,u_l$ and $v_1,\dots,v_l$ be vectors of a Hermitian space~$\mathcal{H}$. Let $Z_1,\dots,Z_l$ be independent standard Gaussian vectors of~$\mathcal{H}$. Put $X_u=\det\bigl(\inner{Z_i}{u_j}\bigr)_{i,j\le l}$ and define $X_v$ likewise. Then
\begin{equation}\label{eq:gau-determinant}
 \E\bigl[\overline{X_u}\,X_v\bigr]=l!\,\det\bigl(\inner{u_i}{v_j}\bigr)_{i,j\le l}\,.
\end{equation}
In particular, the Gram determinant satisfies $\det(\inner{u_i}{u_j})=\E\abs{X_u}^2/l!$. The determinant satisfies $\abs{\det(\inner{u_i}{v_j})}^2\le\det(\inner{u_i}{u_j})\det(\inner{v_i}{v_j})$.
\end{lemma}

\begin{proof}
Expand both determinants over permutations and apply independence and Lemma~\ref{lem:gau-moments}(1). The inequality is the Cauchy--Schwarz inequality for $\E[\overline{X_u}X_v]$.
\end{proof}

\noindent For each degree, the holomorphic polynomials on~$\C^n$ form a Hermitian space, the \textbf{Fock model}, equipped with $\inner{\mathsf P}{\mathsf P'}=\E[\overline{\mathsf P(Z)}\mathsf P'(Z)]$. By~\eqref{eq:gau-monomials}, the monomials are orthogonal in this space. Their norms satisfy $\norm{z^\alpha}^2=\alpha!$. For $\mathsf P(z)=\sum_\alpha c_\alpha z^\alpha$ put $\mathsf P(\partial)=\sum_\alpha c_\alpha\partial^\alpha$ and $\mathsf P(\bar z)=\sum_\alpha c_\alpha\bar z^\alpha$.

The following lemma writes a derivative at the origin of an entire function of growth at most $e^{\abs z^2/2}$ as the mean of the function at a standard Gaussian vector~$Z$, weighted by a polynomial in~$\overline Z$, and uses this identification to bound the derivative.

\begin{lemma}[Reproducing formula]\label{lem:gau-reproducing}
Let $H$ be an entire function on~$\C^n$ such that $M_H=\sup_ze^{-\abs z^2/2}\abs{H(z)}$ is finite. Let $\mathsf P$ be a polynomial on~$\C^n$. Let $Z$ be a standard Gaussian vector of~$\C^n$. Then
\begin{equation}\label{eq:gau-reproducing}
 \mathsf P(\partial)H(0)=\E\bigl[H(Z)\,\mathsf P(\overline Z)\bigr]\,.
\end{equation}
Moreover:
\begin{enumerate}
\item If $\mathsf P$ is homogeneous of degree~$j$ and $\abs{\mathsf P}\le B_{\mathsf P}$ on the polydisk of radius $\sqrt{2j+2}$ about the origin, then $\abs{\mathsf P(\partial)H(0)}\le(2j+2)^n\,M_H\,B_{\mathsf P}$.
\item If $\abs{\mathsf P(\bar z)}\le\prod_is_i(z)^{\lambda_i}$ for integers $\lambda_i\ge0$ and functions $s_i\ge0$ with $\sum_is_i(z)^2\le\abs z^2$, then for every $0<c<1$,
\begin{equation}\label{eq:gau-factorials}
 \abs{\mathsf P(\partial)H(0)}\le M_H\,(2/c)^n\prod_i\Bigl(\frac{\lambda_i!}{(1-c)^{\lambda_i}}\Bigr)^{1/2}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By linearity take $\mathsf P=z^\beta$. At fixed moduli of the coordinates, integrating over their arguments selects, by Cauchy's formula on the polycircle, the term $\partial^\beta H(0)z^\beta/\beta!$ of the Taylor series. The integral over the moduli, convergent by the growth condition, is then $\partial^\beta H(0)$ by~\eqref{eq:gau-monomials}. Hence $\abs{\mathsf P(\partial)H(0)}\le M_HI$ with $I=\pi^{-n}\int e^{-\abs z^2/2}\abs{\mathsf P(\bar z)}\,\dd z$. In~(1), if $j=0$ then $\mathsf P$ is constant and $I=2^n\abs{\mathsf P(0)}\le2^nB_{\mathsf P}$. For $j\ge1$, homogeneity and a gamma integral give $I\le n2^nB_{\mathsf P}\le(2j+2)^nB_{\mathsf P}$. In~(2), $e^v\ge v^\lambda/\lambda!$ at $v=(1-c)s_i^2$ gives $\abs{\mathsf P(\bar z)}\le\prod_i(\lambda_i!/(1-c)^{\lambda_i})^{1/2}e^{(1-c)\abs z^2/2}$, and $\pi^{-n}\int e^{-c\abs z^2/2}\,\dd z=(2/c)^n$.
\end{proof}

\subsection{Stopped planar Brownian motion}\label{subsec:gau-stopped}

Let $W$ be a Brownian motion in $\C=\R^2$ started at a point~$z_0$ of a bounded domain~$\mathcal D$, with exit time~$T_{\mathcal D}$ and exit point $W^{\mathcal D}=W_{T_{\mathcal D}}$. For $F$ continuous on the closure of~$\mathcal D$ and holomorphic in~$\mathcal D$, $F(W_{t\wedge T_{\mathcal D}})$ is a bounded martingale~\cite[Ch.~V, \S2]{RevuzYor1999}, and optional stopping~\cite[Ch.~II, \S3]{RevuzYor1999} gives
\begin{equation}\label{eq:gau-stopping}
 F(z_0)=\E\bigl[F(W^{\mathcal D})\bigr]\,,\qquad\abs{F(z_0)}^2\le\E\bigl[\abs{F(W^{\mathcal D})}^2\bigr]\le\sup_{\partial\mathcal D}\abs F^2\,.
\end{equation}
For the disk of radius~$\varrho$ about~$z_0$, rotation invariance gives $W^{\mathcal D}=z_0+\varrho e^{i\boldsymbol\phi}$ with $\boldsymbol\phi$ uniform on $[0,2\pi)$, and for $z_0=0$ and $F(z)=\sum_{j\ge0}c_jz^j$
\begin{equation}\label{eq:gau-coefficients}
 c_j=\varrho^{-j}\,\E\bigl[F(\varrho e^{i\boldsymbol\phi})e^{-ij\boldsymbol\phi}\bigr]\,.
\end{equation}
The relations~\eqref{eq:gau-stopping} also hold in~$\C^n$ for $n\ge1$ when $F$ is holomorphic on the bounded domain and continuous on its closure. The exit point from a ball of positive radius centered at the starting point is uniform on its boundary sphere. Stopping the coordinates on circles of radii~$\varrho_i$ gives independent uniform angles~$\boldsymbol\phi_i$. For $F$ holomorphic near the closed polydisk of radii~$\varrho_i$, applying~\eqref{eq:gau-coefficients} in each coordinate gives, with $\sup\abs F$ taken over the product of the circles,
\begin{equation}\label{eq:gau-polydisc}
 \partial^\alpha F(0)=\alpha!\prod_i\varrho_i^{-\alpha_i}\;\E\Bigl[F\bigl((\varrho_ie^{i\boldsymbol\phi_i})_i\bigr)\,e^{-i\sum_i\alpha_i\boldsymbol\phi_i}\Bigr]\,,\qquad\abs{\partial^\alpha F(0)}\le\alpha!\prod_i\varrho_i^{-\alpha_i}\sup\abs F\,.
\end{equation}

\subsection{Uniform and Haar-distributed points}\label{subsec:gau-haar}

A point is \textbf{Haar-distributed} if its law is the normalized invariant measure of a compact group or of a quotient of finite volume. If the group or the quotient is finite, the point is also called \textbf{uniformly distributed}.

\begin{lemma}\label{lem:gau-uniform}
Let $\mathbf g$ and $\mathbf g'$ be independent Haar-distributed points of a compact group~$G_0$.
\begin{enumerate}
\item The product $\mathbf g^{-1}\mathbf g'$ is Haar-distributed.
\item For a unitary representation~$\pi$ of~$G_0$ on a Hermitian space, $\E\,\pi(\mathbf g)$ is the orthogonal projection onto the invariant vectors.
\item If $\pi$ and~$\pi'$ are irreducible, write $\pi_{ij}$ and $\pi'_{kl}$ for their matrix coefficients in orthonormal bases, using the same basis when $\pi=\pi'$. Then $\E\bigl[\overline{\pi_{ij}(\mathbf g)}\,\pi'_{kl}(\mathbf g)\bigr]$ is $1/\dim\pi$ if $\pi=\pi'$ and $(i,j)=(k,l)$, and~$0$ if $\pi\not\simeq\pi'$, or if $\pi=\pi'$ and $(i,j)\ne(k,l)$.
\item If $G_0$ acts transitively on a finite set and $\omega$ is a point of it, then $\mathbf g\,\omega$ is uniformly distributed.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (1), (2) and~(4) follow from the invariance of the law of~$\mathbf g$ under translations. Part~(3) is the orthogonality relation of Schur~\cite[\S2.2]{EtingofLieGroups}.
\end{proof}

\begin{lemma}\label{lem:gau-quotient}
Let $G'$ be a unimodular locally compact group with a Haar measure. Let $\Gamma$ be a discrete subgroup such that $\Gamma\backslash G'$ has finite volume~$V$. Let $\mathbf x$ be a Haar-distributed point of $\Gamma\backslash G'$.
\begin{enumerate}
\item For integrable~$F$ on $\Gamma\backslash G'$, $\int_{\Gamma\backslash G'}F=V\,\E[F(\mathbf x)]$.
\item For integrable~$\psi$ on~$G'$, the series $\sum_{\gamma\in\Gamma}\psi(\gamma\mathbf x)$ converges absolutely almost surely and $\E\bigl[\sum_{\gamma\in\Gamma}\psi(\gamma\mathbf x)\bigr]=V^{-1}\int_{G'}\psi$.
\item If $F_1,F_2$ are continuous and square-integrable on $\Gamma\backslash G'$, with $\abs{\E[\overline{F_1(\mathbf x)}F_2(\mathbf x)]}^2$ positive and equal to $\E\abs{F_1(\mathbf x)}^2\,\E\abs{F_2(\mathbf x)}^2$, then $F_2=\varkappa F_1$ for a constant~$\varkappa$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is the definition, (2) is the formula for integration over a quotient~\cite[Theorem~6]{MITIntegration}, and (3) is the case of equality in the Cauchy--Schwarz inequality.
\end{proof}

\begin{lemma}\label{lem:gau-unitary}
Let $\mathbf Z$ be an $n\times n$ matrix whose columns are independent standard Gaussian vectors of~$\C^n$. Almost surely $\mathbf Z$ has a unique factorization $\mathbf Z=\mathbf Q\mathbf R$ with $\mathbf Q$ unitary and $\mathbf R$ upper triangular with positive diagonal. The factor $\mathbf Q$ is Haar-distributed on~$\U(n)$. It is independent of~$\mathbf R$. For $n\ge1$, each column of~$\mathbf Q$ is uniform on the unit sphere of~$\C^n$, whose area is $2\pi^n/(n-1)!$. For $n=0$ the sphere is empty and has area zero. Normalize Haar measure on~$\U(n)$ to have density one at the identity in the independent skew-Hermitian coordinates (the imaginary parts of the diagonal entries and the real and imaginary parts of the entries above the diagonal). Its total mass is
\begin{equation}\label{eq:gau-unitary}
 \abs{\U(n)}=\prod_{l=1}^n\frac{2\pi^l}{(l-1)!}\,.
\end{equation}
\end{lemma}

\begin{proof}
Each Gaussian column almost surely avoids the span of its predecessors, since that span is a proper subspace of Lebesgue measure zero. Gram--Schmidt therefore gives the unique factorization with positive diagonal. Left multiplication by a unitary matrix preserves the law of~$\mathbf Z$, translates~$\mathbf Q$ and fixes~$\mathbf R$, giving the Haar law and independence. For $n\ge1$ the first column of~$\mathbf Q$ is the direction of the first column of~$\mathbf Z$, and Haar measure is invariant under permuting columns. A gamma integral gives the sphere area. The last column fibers $\U(n)$ over the sphere with fiber $\U(n-1)$, compatibly with the normalizations, so $\abs{\U(n)}=\abs{\U(n-1)}\cdot2\pi^n/(n-1)!$. The initial value is $\abs{\U(0)}=1$.
\end{proof}

\subsection{Suprema and covering radii}\label{subsec:gau-torus}

\begin{lemma}\label{lem:gau-torus-sup}
Let $\varrho>0$ and let $\Lambda\subset\C^n$ be a lattice whose nonzero vectors are longer than~$2\varrho$. Let $\mathsf J$ be an entire function on~$\C^n$ such that $\Phi(z)=e^{-\abs z^2}\abs{\mathsf J(z)}^2$ is $\Lambda$-periodic, and let $\mathbf U$ be a Haar-distributed point of $\C^n/\Lambda$. Then $\sup_{z\in\C^n}\Phi(z)\le e^{\varrho^2}\,n!\,(\pi\varrho^2)^{-n}\covol(\Lambda)\,\E[\Phi(\mathbf U)]$.
\end{lemma}

\begin{proof}
For $n=0$ the torus is a single point of covolume one, so the estimate reduces to $\Phi(0)\le e^{\varrho^2}\Phi(0)$. Suppose $n\ge1$ and fix $c\in\C^n$. The Heisenberg translate $\mathsf J_c(w)=e^{-\inner cw-\abs c^2/2}\mathsf J(c+w)$ is entire, with $e^{-\abs w^2}\abs{\mathsf J_c(w)}^2=\Phi(c+w)$. Brownian motion in~$\C^n$ from~$0$ leaves the ball of radius $s<\varrho$ at a uniformly distributed point of the sphere. By~\eqref{eq:gau-stopping}, $\Phi(c)=\abs{\mathsf J_c(0)}^2$ is therefore at most the mean of $\abs{\mathsf J_c}^2$ over that sphere. Averaging over~$s$ with the law of the modulus of a uniform point of the ball~$B_\varrho$ of radius~$\varrho$ about~$0$ bounds it by the mean over~$B_\varrho$, where $\abs{\mathsf J_c(w)}^2\le e^{\varrho^2}\Phi(c+w)$. The ball $c+B_\varrho$ embeds in the torus, so $\int_{B_\varrho}\Phi(c+w)\,\dd w\le\int_{\C^n/\Lambda}\Phi=\covol(\Lambda)\,\E[\Phi(\mathbf U)]$ by Lemma~\ref{lem:gau-quotient}(1). As $\vol(B_\varrho)=\pi^n\varrho^{2n}/n!$, this gives the claim.
\end{proof}

\begin{lemma}\label{lem:gau-covering}
Let $\Gamma\subset\R^n$ be a lattice, with dual lattice~$\Gamma^*$, and let $\Delta_\Gamma>0$ be such that $\abs\xi\ge1/\Delta_\Gamma$ for every nonzero $\xi\in\Gamma^*$. For $n=0$ the transition density on the singleton torus is one at every $t\ge0$.
\begin{enumerate}
\item For every $t\ge9n\Delta_\Gamma^2/(2\pi)$ and every $c\in\R^n$, the transition density~\eqref{eq:torus-kernel} of Brownian motion on $\R^n/\Gamma$ satisfies $\tfrac12\le\covol(\Gamma)\,p_t^\Gamma(c)\le\tfrac32$.
\item Every point of~$\R^n$ lies at distance at most $6n\Delta_\Gamma$ from~$\Gamma$.
\item The vectors of~$\Gamma$ of length at most $18n\Delta_\Gamma$ span~$\R^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $n=0$ the covolume is one, the only point is the lattice point zero, and its span is the whole space, giving all three conclusions. Suppose $n\ge1$. (1) As the balls of radius $1/(2\Delta_\Gamma)$ about the points of~$\Gamma^*$ are disjoint, at most $(2l+3)^n$ of these points have length below $(l+1)/\Delta_\Gamma$. As $2\pi^2t/\Delta_\Gamma^2\ge9\pi n$, the terms $\xi\ne0$ of the second sum in~\eqref{eq:torus-kernel} for $\covol(\Gamma)\,p_t^\Gamma(c)$ thus have total modulus at most $\sum_{l\ge1}(2l+3)^ne^{-9\pi nl^2}<\tfrac12$.

(2) For $t_0=9n\Delta_\Gamma^2/(2\pi)$ and $R=6n\Delta_\Gamma$ we have $R^2/(4t_0)=2\pi n$. If $\abs w>R$ for all $w\in c+\Gamma$, then $p_{t_0}(w)\le2^{n/2}e^{-2\pi n}p_{2t_0}(w)$ by~\eqref{eq:gauss-density}, and summing over $c+\Gamma$ in the first sum in~\eqref{eq:torus-kernel} contradicts~(1) at the times $t_0$ and~$2t_0$.

(3) If the vectors of~$\Gamma$ of length at most $18n\Delta_\Gamma$ were orthogonal to a unit vector~$u$, the point $\gamma\in\Gamma$ within $6n\Delta_\Gamma$ of $12n\Delta_\Gamma u$ given by~(2) would have $\abs\gamma\le18n\Delta_\Gamma$, hence $\gamma\perp u$ and $\abs{12n\Delta_\Gamma u-\gamma}\ge12n\Delta_\Gamma$.
\end{proof}

\subsection{Exit arcs, stars and uniform points}\label{subsec:dict-exits}

\paragraph{Exit arcs.} Planar Brownian motion from~$0$ leaves the disk of radius~$\varrho>0$ at an angle~$\boldsymbol\phi$ uniform on $[0,2\pi)$ (Section~\ref{subsec:gau-stopped}). For a nonempty finite set $\Omega=\{\omega_0,\dots,\omega_{\abs{\Omega}-1}\}$, label the $\abs{\Omega}$ equal arcs of the boundary by the~$\omega_i$. The label of the arc through which the motion leaves is $\omega_i$ for the~$i$ with $2\pi i\le\abs{\Omega}\boldsymbol\phi<2\pi(i+1)$. It is uniformly distributed on~$\Omega$, and independent motions give independent labels. When~$\Omega$ is a finite group, this gives a uniformly distributed element of the group.

\paragraph{Stars.} For $n\ge1$ the \textbf{star} with $n$ edges consists of $n$ copies of $[0,1]$, the \textbf{edges}, glued at~$0$, the \textbf{center}. The point~$1$ of an edge is its \textbf{outer endpoint}. Let $R=\abs{W}$ for a one-dimensional Brownian motion~$W$ from~$0$. Enumerate the excursions of~$R$ away from~$0$ measurably in terms of~$R$, and give them independent uniform labels in $\{1,\dots,n\}$, independent of~$R$. Up to the first time with $R_u=1$, the process at distance~$R_u$ from the center on the edge labeled by the current excursion is \textbf{Walsh Brownian motion} on the star, started at the center and stopped on reaching an outer endpoint. It is a Brownian motion on each edge with the symmetric Kirchhoff condition at the center~\cite{Walsh1978,BarlowPitmanYor1989}. Its \textbf{exit edge}~$\mathbf i$ is the edge whose outer endpoint it reaches first.

\subsection{Conditioned Gaussian variables}\label{subsec:dict-gaussian}

Let $u_1,\dots,u_l$ be linearly independent and $v_1,\dots,v_{l'}$ arbitrary vectors of a Hermitian space~$\mathcal{H}$. Their Gram matrices are $\Gamma_{uu}=(\inner{u_i}{u_{i'}})$, $\Gamma_{uv}=(\inner{u_i}{v_j})$ and $\Gamma_{vv}=(\inner{v_j}{v_{j'}})$, and $\Gamma$ is that of the completed family $(u_1,\dots,u_l,v_1,\dots,v_{l'})$. Let $S=\Gamma_{vv}-\Gamma_{uv}^*\Gamma_{uu}^{-1}\Gamma_{uv}$ be the Schur complement of~$\Gamma_{uu}$ in~$\Gamma$, and $\Pi_u$ the orthogonal projection onto the span of the~$u_i$. For a standard Gaussian vector~$Z$ of~$\mathcal{H}$ put $\xi_i=\inner Z{u_i}$ and $\xi'_j=\inner Z{v_j}$.

\begin{lemma}\label{lem:dict-schur}
\begin{enumerate}
\item The projections satisfy $\inner Z{\Pi_uv_j}=\sum_i(\Gamma_{uu}^{-1}\Gamma_{uv})_{ij}\,\xi_i$. The residuals $\eta_j=\xi'_j-\inner Z{\Pi_uv_j}$ form a centered Gaussian vector independent of $(\xi_i)_i$. Their covariance matrix has entries $\E[\overline{\eta_j}\eta_{j'}]=S_{jj'}$. Thus $S$ is the conditional covariance of the~$\xi'_j$ given the~$\xi_i$.
\item The Gram determinants satisfy $\det\Gamma=\det\Gamma_{uu}\cdot\det S$. For either family, its Gram determinant is the expected squared modulus of the determinant of pairings with independent standard Gaussian vectors, divided by the factorial of its size (Lemma~\ref{lem:gau-determinant}).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We have $\Pi_uv_j=\sum_i(\Gamma_{uu}^{-1}\Gamma_{uv})_{ij}u_i$, as $\inner{u_{i'}}{v_j-\Pi_uv_j}=0$ for all~$i'$, and $\eta_j=\inner Z{v_j^\perp}$ with $v_j^\perp=v_j-\Pi_uv_j$. The variables $\xi_i$ and~$\eta_j$ are jointly Gaussian, $\E[\overline{\xi_i}\eta_j]=\inner{u_i}{v_j^\perp}=0$ by Lemma~\ref{lem:gau-moments}(1), and $\E[\xi_i\eta_j]=0$ as the law of~$Z$ is invariant under $Z\mapsto\zeta Z$, $\abs\zeta=1$. Hence the~$\eta_j$ are independent of the~$\xi_i$, and $\E[\overline{\eta_j}\eta_{j'}]=\inner{v_j^\perp}{v_{j'}}=S_{jj'}$. (2) Replacing each~$v_j$ by~$v_j^\perp$ changes~$\Gamma$ by row and column operations of determinant one into the block diagonal matrix with blocks $\Gamma_{uu}$ and~$S$.
\end{proof}

\section{Theta kernels and the construction of the rows}\label{sec:rows}

The theta kernels are finite sums of expectations over the lifted endpoints of Brownian bridges on tori~\eqref{eq:row-winding}. We construct these kernels, the rows, and their $m$-fold theta lifts. Each is a constant multiple of an iterated mean of an input form multiplied by theta kernels at Haar-distributed points. We use Lemmas~\ref{lem:gau-quotient}, \ref{lem:gau-reproducing} and~\ref{lem:gau-determinant} and the Weil representation, which is recalled in Section~\ref{subsec:row-kernel}.

\subsection{Theta kernels as sums over winding numbers}\label{subsec:row-kernel}

Let $\A_F$ be the adele ring of~$F$ and $\A_{F,f}$ its finite part. Hermitian forms are $E$-linear in the second variable. A Hermitian space~$\mathcal{X}$ over~$E$ is \textbf{definite} if its form is positive definite at every real place of~$F$. As the unitary group $\U(\mathcal{X})$ is reductive without nontrivial characters over~$F$, $[\U(\mathcal{X})]=\U(\mathcal{X})(F)\backslash\U(\mathcal{X})(\A_F)$ has finite mass for the Haar measure of Section~\ref{sec:normalization}~\cite[Ch.~5]{PlatonovRapinchuk1994}, so Haar-distributed points of $[\U(\mathcal{X})]$ are defined. Automorphic forms on $\U(\mathcal{X})$ are smooth functions on $[\U(\mathcal{X})]$. They transform by a prescribed finite-dimensional representation of a maximal compact subgroup at the real places. They are invariant under an open compact subgroup of $\U(\mathcal{X})(\A_{F,f})$. This subgroup is their \textbf{level}.

For Hermitian spaces $\mathcal{Y},\mathcal{Y}'$ over~$E$, $\U(\mathcal{Y})\times\U(\mathcal{Y}')$ preserves the symplectic form~\eqref{eq:nor-symplectic} on $\Hom_E(\mathcal{Y},\mathcal{Y}')$. Choose complementary maximal isotropic subspaces $X$ and $X^\vee$. Then $X(F\otimes_\Q\R)=\R^{n_X}$ with $n_X=n_F\dim\mathcal{Y}\dim\mathcal{Y}'$. Schwartz functions on $X(\A_F)$ are Schwartz--Bruhat functions. The \textbf{splitting characters} are Hecke characters of~$E$, one for each space. The character of a space of dimension~$n$ restricts to $\varepsilon_{E/F}^{\,n}$ on~$\A_F^\times$. Here $\varepsilon_{E/F}$ is the quadratic character attached to~$E/F$. Section~\ref{subsec:row-characters} fixes them.

\paragraph{Weil representation.} There is a representation~$\omega$ of $\U(\mathcal{Y})(\A_F)\times\U(\mathcal{Y}')(\A_F)$ by continuous operators on the Schwartz functions on $X(\A_F)$, unitary for the $L^2$ norm, such that conjugation by $\omega(u,u')$ sends each Heisenberg translation $U(\mathsf M)$ of~\eqref{eq:nor-heisenberg}, $\mathsf M\in\Hom_E(\mathcal{Y},\mathcal{Y}')\otimes_F\A_F$, to $U(u'\mathsf Mu^{-1})$. This determines each $\omega(u,u')$ up to a scalar of modulus one~\cite{Weil1964}. The splitting characters fix the scalar, the unitary group of each space acting through the splitting character of the other~\cite[Theorem~3.1 and \S4]{Kudla1994} (see also~\cite[\S3.2]{Pan2001}). For every Schwartz function~$\varphi$ the sum $\theta_\varphi(u,u')$ of~\eqref{eq:row-theta} converges absolutely, depends continuously on~$\varphi$, and is invariant under $\U(\mathcal{Y})(F)\times\U(\mathcal{Y}')(F)$. Indeed, the theta distribution $\varphi\mapsto\sum_{\xi\in X(F)}\varphi(\xi)$ is continuous on the Schwartz functions, and the operators of the rational symplectic group preserve it~\cite{Weil1964}. As the splitting characters are trivial on~$E^\times$, the operators $\omega(\gamma,\gamma')$ at rational points are among them~\cite{Kudla1994}.

The \textbf{theta kernel}, or \textbf{winding sum}, of a Schwartz function~$\varphi$ and the \textbf{theta lift} of an automorphic form~$v$ on $\U(\mathcal{Y})$ are
\begin{equation}\label{eq:row-theta}
 \theta_\varphi(u,u')=\sum_{\xi\in X(F)}\bigl(\omega(u,u')\varphi\bigr)(\xi)\,,\qquad(I_\varphi v)(u')=\int_{[\U(\mathcal{Y})]}v(u)\,\theta_\varphi(u,u')\,\dd u\,,
\end{equation}
for $u\in\U(\mathcal{Y})(\A_F)$ and $u'\in\U(\mathcal{Y}')(\A_F)$, the integral being taken where it converges absolutely. The theta lift is $\vol([\U(\mathcal{Y})])$ times the mean of $v(\mathbf x)\,\theta_\varphi(\mathbf x,u')$ at a Haar-distributed point~$\mathbf x$ of $[\U(\mathcal{Y})]$ (Lemma~\ref{lem:gau-quotient}(1)).

For fixed $u,u'$ let $L_f\subset X(\A_{F,f})$ be an open compact subgroup on whose cosets the finite components of $\omega(u,u')\varphi$ are constant. Choose a basis of~$X$ over~$F$, which identifies $X$ with~$F^s$, $s=\dim_FX$, and put $K_0=\widehat{\calO}_F^{\,s}$. The quotients of $L_f$ and $K_0$ by $L_f\cap K_0$ are compact and discrete, hence finite. Their orders put $\Lambda=X(F)\cap L_f$ between an integral multiple of $\calO_F^s$ and an inverse integral multiple, so it is a full lattice in~$\R^{n_X}$. The compact supports of the finite factors meet only finitely many $L_f$-cosets. The rational points in each of these cosets, if there are any, form one coset $c+\Lambda$. Evaluating the finite components of $\omega(u,u')\varphi$ at~$c$ gives a Schwartz function~$\varphi_c$ on~$\R^{n_X}$. So the winding formula~\eqref{eq:winding-formula} gives, for every $t>0$,
\begin{equation}\label{eq:row-winding}
 \theta_\varphi(u,u')=\sum_cp_t^\Lambda(c)\;\E\!\left[\frac{\varphi_c(W_t)}{p_t(W_t)}\,\middle|\,W_t\in c+\Lambda\right]\,,
\end{equation}
where the conditional endpoint law at the torus class of~$c$ gives $c+\lambda$ mass $p_t(c+\lambda)/p_t^\Lambda(c)$ for $\lambda\in\Lambda$, as in~\eqref{eq:winding-law}. For each sampled endpoint~$W_t$, translation by $W_t-c\in\Lambda$ is the deck transformation taking the chosen representative~$c$ to~$W_t$.

At the real places, we use the Fock model of Section~\ref{subsec:gau-endpoint}, completed to the entire functions~$\Phi$ of $\zeta\in\C^{n_X}$ with $\E\abs{\Phi(Z)}^2<\infty$. We transport the action to it by the unitary Bargmann transform $f\mapsto\E[(f/p_1^{1/2})(W_1)\,e^{\zeta\cdot W_1-\zeta\cdot\zeta/2}]$~\cite{Bargmann1961}. Here $W_1$ is the endpoint at time one of Brownian motion in~$\R^{n_X}$. Its density in the linear coordinates~$\xi$ is~$p_1$, and $\zeta\cdot\xi=\sum_i\zeta_i\xi_i$. As $\E[e^{\zeta\cdot W_1-\zeta\cdot\zeta/2}e^{z\cdot W_1-z\cdot z/2}]=e^{\zeta\cdot z}$, the transform maps $p_1^{1/2}e^{z\cdot\xi-z\cdot z/2}$ to~$e^{z\cdot\zeta}$. Hence it maps the \textbf{vacuum vector} $p_1^{1/2}$ to~$1$.\footnote{The vacuum vector is the Gaussian in the real Schr\"odinger model and the constant function~$1$ in the Fock model. At the finite places we specify a vector in the line attached to the lattice (Section~\ref{subsec:nor-weil}).} It maps the translation by~$2\eta$ and the multiplication by $e^{-i\eta\cdot\xi}$ ($\eta\in\R^{n_X}$) to the \textbf{Weyl operators} $\Phi\mapsto e^{\zeta\cdot\bar{y}-\abs{y}^2/2}\Phi(\zeta-y)$ by $y=\eta$ and $y=i\eta$. Thus the Heisenberg translations at the real places act, up to scalars, by these Weyl operators for all $y\in\C^{n_X}$. The \textbf{normalized Hermite functions} are the preimages of the orthonormal monomials $\zeta^\alpha/\sqrt{\alpha!}$~\eqref{eq:gau-monomials}. For a definite pair, $\Hom_E(\mathcal{X},\mathcal{X}')$ is the orthogonal sum of $nn'$ lines~$E$, one for each matrix entry (Section~\ref{subsec:nor-weil}). Write each line as $F\oplus\jmath F$. Then $X$ is the sum of the summands~$F$ and $X^\vee$ the sum of the summands~$\jmath F$. On each summand $F\otimes\R$, $\xi$ is a fixed real multiple of $(\tau(\cdot))_{\tau\in\mathcal{P}}$, so these Weyl operators realize the action on one matrix entry in the Fock model on~$\C^{\mathcal{P}}$ (Section~\ref{subsec:nor-vacuum}).

Fix the finite component of~$\varphi$. For a polynomial~$\mathsf P$ on~$\C^{n_X}$ let $\theta_{\mathsf P}$ be the theta kernel whose component at the real places is~$\mathsf P$. Put $\theta_\alpha=\theta_{\zeta^\alpha}$. The kernels~$\theta_\alpha$ are the partial derivatives at the origin of the theta kernel of $p_1^{1/2}e^{z\cdot\xi-z\cdot z/2}$. The Hermite coefficients of this Schwartz function are $z^\alpha/\sqrt{\alpha!}$. A series of normalized Hermite functions with coefficients $O((1+\abs\alpha)^{-K})$ for every~$K$ converges in the Schwartz space~\cite[Theorem~V.13]{ReedSimon1980}, and the theta kernel depends continuously on the Schwartz function. The resulting kernel is therefore an entire function of $z\in\C^{n_X}$:
\begin{equation}\label{eq:row-generating}
 H(z)=\sum_\alpha\theta_{\alpha}(u,u')\,\frac{z^\alpha}{\alpha!}\,,\qquad\text{so that}\qquad\theta_\alpha(u,u')=\partial^\alpha H(0)\quad\text{and}\quad\theta_{\mathsf P}(u,u')=\mathsf P(\partial)H(0)
\end{equation}
for every polynomial~$\mathsf P$. If $e^{-\abs z^2/2}\abs{H(z)}$ is bounded, then $\mathsf P(\partial)H(0)$ equals the Gaussian moment $\E[H(Z)\mathsf P(\overline Z)]$ (Lemma~\ref{lem:gau-reproducing}). Section~\ref{sec:size} establishes this bound. The polynomials~$\mathsf P$ that occur are joint harmonics. The two maximal compact subgroups act on the polynomials, and the centralizer of each in the symplectic group has lowering operators, which are constant-coefficient differential operators of order two (Section~\ref{subsec:fc-real}). The \textbf{joint harmonics} are the polynomials annihilated by the lowering operators of both centralizers. On the joint harmonics the two maximal compact subgroups act through pairs of irreducible representations that determine each other~\cite{Howe1989}.

\subsection{The tower of Hermitian spaces}\label{subsec:row-tower}

Let $\langle-N\rangle$ be the line~$E$ with the form $-N\,\bar vv'$ and $\mathbb H$ the hyperbolic plane. With $k$, $r$, $t_r$, $m$ and the prime~$N$ of Section~\ref{sec:data}, put, for $0\le j\le m$,
\begin{equation}\label{eq:row-tower}
 \mathcal{X}_j=E^{\,k+j(t_r+1)}\ \text{ with the form }\sum_i\bar v_iv'_i\,,\qquad\mathcal{Y}_j=\mathcal{X}_j\perp\mathbb S_{m-1-j}\quad(j<m)\,,\qquad\mathcal{Y}_m\subset\mathcal{X}_m\,,
\end{equation}
where $\mathbb S_i$ is~$E^i$ with the antidiagonal Gram matrix of ones, its middle entry replaced by~$-N$ for odd~$i$, and $\mathcal{Y}_m$ is spanned by the first $\dim\mathcal{X}_m-1$ coordinate vectors of~$\mathcal{X}_m$. Thus $\dim\mathcal{X}_j=k+j(t_r+1)$, written~$n_j$ for $1\le j\le m$, $\dim\mathcal{Y}_j=r+jt_r$, and $\mathcal{Y}_0\simeq\mathcal{X}_0\perp\langle-N\rangle\perp\mathbb H^{m/2-1}$; we use the standard basis of the summand~$\mathbb S_{m-1-j}$ of~$\mathcal{Y}_j$. The~$\mathcal{X}_j$ are definite. In $\mathbb S_i$ the sum and difference of each pair of opposite basis vectors have norms $2$ and $-2$, and for odd~$i$ the middle vector has norm $-N$. Thus $\mathcal{Y}_{m-1}$ and $\mathcal{Y}_m$ are definite, while for $j<m$ the number of negative directions at each real place is $\lceil(m-1-j)/2\rceil$. For $j\le m-2$, a positive and a negative direction span a hyperbolic plane at the real place. In an isotropic basis, the isometries $\diag(t,t^{-1})$, $t>0$, form an unbounded subgroup, so $\U(\mathcal{Y}_j)$ is noncompact there.

Let $\mathcal{X}$ be definite. Let $(\varrho_\kappa,V_\kappa)$ be an irreducible representation of $\U(\mathcal{X})(F\otimes\R)$ with an invariant inner product. Let $\mathsf K$ be an open compact subgroup of $\U(\mathcal{X})(\A_{F,f})$. An \textbf{algebraic modular form} of weight~$\kappa$ and level~$\mathsf K$ is a function $\phi\colon\U(\mathcal{X})(\A_{F,f})/\mathsf K\to V_\kappa$ with $\phi(\gamma y)=\varrho_\kappa(\bar\gamma)\phi(y)$ for $\gamma\in\U(\mathcal{X})(F)$. The matrix $\bar\gamma$ has the complex-conjugate entries of~$\gamma$ in an orthonormal basis (the standard basis for the spaces of the tower). At the real place $\tau\in\mathcal{P}$, the group is a group of complex matrices through the embedding~$\tau$ of Section~\ref{sec:data}. Each algebraic modular form is determined by its values at representatives~$y_c$ of the finitely many~\cite[Theorem~5.1]{PlatonovRapinchuk1994} classes $c\in\U(\mathcal{X})(F)\backslash\U(\mathcal{X})(\A_{F,f})/\mathsf K$. These forms constitute a Hermitian space under
\begin{equation}\label{eq:row-class-sum}
 \inner{\phi}{\phi'}=\sum_c\frac{1}{\abs{\Gamma_c}}\,\inner{\phi(y_c)}{\phi'(y_c)}_{V_\kappa}\,,\qquad\Gamma_c=\U(\mathcal{X})(F)\cap y_c\mathsf Ky_c^{-1}\,,
\end{equation}
with $\Gamma_c$ finite. Indeed, in a fixed $E$-basis the compactness of the real unitary groups gives a positive integer $a$ larger than the absolute values of all entries of $\gamma-1$ at every embedding, for every rational isometry $\gamma$. If $(\gamma-1)/a$ is integral at every finite place, its entries are algebraic integers whose complex conjugates all have absolute value less than one, so each entry vanishes. This congruence defines an open neighborhood of the identity in the finite adelic group, so the rational subgroup is discrete and its intersection with the compact group $y_c\mathsf K y_c^{-1}$ is finite. Give $\U(\mathcal{X})(\A_{F,f})$ Haar measure with $\mathsf K$ of mass one and $\U(\mathcal{X})(F)$ counting measure. On the resulting left quotient, the image of $y_c\mathsf K$ has mass $1/\abs{\Gamma_c}$, since each fiber of the projection from $y_c\mathsf K$ onto its image is one free $\Gamma_c$-orbit. As the inner product of~$V_\kappa$ is invariant, the function $y\mapsto\inner{\phi(y)}{\phi'(y)}_{V_\kappa}$ is left $\U(\mathcal{X})(F)$-invariant and right $\mathsf K$-invariant, hence constant on this image. The sum~\eqref{eq:row-class-sum} is therefore its integral over the quotient, or equivalently the total mass times its mean at a Haar-distributed point (Lemma~\ref{lem:gau-quotient}(1)).

At each real place, each irreducible representation~$V_\kappa$ that we use is the restriction to the compact unitary group of a polynomial representation of the general linear group, possibly twisted by a power of the determinant. We realize~$V_\kappa$ on the span of the products of flag minors of shape~$\kappa$ of a matrix of variables, the power of the determinant acting by a scalar factor. In this span, the \textbf{standard monomials}, one for each semistandard tableau of that shape, form a basis~\cite[Theorems~2.1 and~3.2(1), pp.~141, 147]{DeConciniEisenbudProcesi1980}. The product~$v^+$ of the leading flag minors is a highest-weight vector. We normalize the invariant inner product by $\norm{v^+}=1$ and put
\begin{equation}\label{eq:row-lattice}
 V_\kappa(\Z)=\bigl\{v\in V_\kappa:\inner{v'}{v}\in\Z\text{ for every standard monomial }v'\bigr\}\,,
\end{equation}
with tensor products over the real places. Left unitary multiplication preserves the law of each standard Gaussian matrix, and each determinant twist has absolute value one. Hence $\E[\overline{\mathsf P(Z)}\mathsf P'(Z)]$, for $\mathsf P,\mathsf P'\in V_\kappa$, is an invariant inner product on~$V_\kappa$. By Schur's lemma~\cite[\S2.1]{EtingofLieGroups} and the normalization at~$v^+$, the invariant inner product of~$V_\kappa$ is $\E[\overline{\mathsf P(Z)}\mathsf P'(Z)]/\E\abs{v^+(Z)}^2$. The numerator is an integer on integral polynomials by~\eqref{eq:gau-monomials}, and the denominator is a positive integer since $v^+(I,\ldots,I)=1$. Let $B_\kappa$ be the resulting rational Gram matrix of the standard monomials. For a vector with coordinate column~$x$ in this basis the pairing column is~$B_\kappa x$. Thus the vectors whose pairings are the unit columns form a basis of~$V_\kappa(\Z)$ with Gram matrix~$B_\kappa^{-1}$. In any integral basis the Gram matrix is $G_\kappa=A^{\mathrm T}B_\kappa^{-1}A$ for an integral unimodular matrix~$A$, so it is positive definite and rational.

\subsection{Auxiliary places and columns}\label{subsec:row-columns}

The primes $p_0$, $p_1$ and~$N$ of Lemma~\ref{lem:auxiliary-primes} split completely in~$E$, and the sets of places
\begin{equation}\label{eq:row-places}
 \Sigma_i=\{w:w\mid\bar\pi_{01}\text{ and }w\mid p_i\}\quad(i=0,1)\,,\qquad\Sigma_{01}=\Sigma_0\cup\Sigma_1\,,\qquad\Sigma_N=\{w:w\mid\pi_N\}
\end{equation}
of~$E$ each select one place from every conjugate pair above the corresponding rational prime.
Indeed, for $p=p_i$ take $a=\bar\pi_{01}$, and for $p=N$ take $a=\pi_N$.
The identities $\pi_{01}\bar\pi_{01}=p_0p_1$ and $\pi_N\bar\pi_N=N$ give $\operatorname{ord}_w(a)+\operatorname{ord}_{\bar w}(a)=1$ at each $w\mid p$, since $p_0\ne p_1$ and the ramification index is one.
Both orders are nonnegative, so precisely one is positive.
As $p$ splits completely in~$F$, there are $n_F$ such pairs.
At a finite place~$v$ of~$F$ split in~$E$, the Hermitian form pairs the two factors perfectly.
An automorphism on the factor at $w\mid v$ acts on the other by its inverse dual, so projection to the first identifies $\U(\mathcal{X})(F_v)$ with the general linear group of $\mathcal{X}\otimes_EE_w$.
For~$w$ in~\eqref{eq:row-places} over~$p$, complete splitting gives $E_w=\Q_p$ and the residue field $k_w=\F_p$.
Put $G=\prod_{w\in\Sigma_{01}}\GL_r(k_w)$.

A \textbf{column} is an algebraic modular form on $\U(\mathcal{X}_0)$ of weight $\bigotimes_{\tau\in\mathcal{T}}\Sym^a\C^k$ (trivial at the $\tau\notin\mathcal{T}$) and of level~$\mathsf K_0$. Here $\mathsf K_0$ consists of the elements of the stabilizer of $\calO_E^{\,k}$ that are congruent to the identity modulo~$w$ for every $w\in\Sigma_{01}$ and fix the last coordinate functional modulo~$w$ for every $w\in\Sigma_N$. We write $\mathcal{V}$ for the space of columns, $n_0=\dim\mathcal{V}$, and $\mathcal C$ for the set of classes $\U(\mathcal{X}_0)(F)\backslash\U(\mathcal{X}_0)(\A_{F,f})/\mathsf K_0$. For $w\in\Sigma_N$, $z_w$ is the right translation on~$\mathcal{V}$ by a scalar matrix at~$w$ whose reduction generates~$k_w^\times$, and its order divides $N-1$. The space of \textbf{ramified columns} $\mathcal{V}_{\mathrm{ram}}=\prod_{w\in\Sigma_N}(1-z_w)\mathcal{V}$ is the part of~$\mathcal{V}$ on which no~$z_w$ has a nonzero fixed vector.

\subsection{Characters and twists}\label{subsec:row-characters}

The \textbf{norm-one torus} $\U(1)$ of~$E/F$ has adelic points $\{x\in\A_E^\times:x\bar x=1\}$, and at the real places it is a product of unit circles indexed by~$\mathcal{P}$. A character of $[\U(1)]=\U(1)(F)\backslash\U(1)(\A_F)$ has \textbf{weight} $(l_\tau)_{\tau\in\mathcal{P}}$ if it is $x\mapsto x^{l_\tau}$ on the circle at~$\tau$. Its \textbf{finite unit character} is its restriction to the maximal compact subgroup of $\U(1)(\A_{F,f})$. The \textbf{base change} of a character~$\nu$ of $[\U(1)]$ is the Hecke character $\nu^{\mathrm{BC}}(x)=\nu(x/\bar x)$ of~$E$, which is trivial on~$\A_F^\times$.

\begin{definition}\label{def:row-hecke}
Let $\nu$ be a unitary Hecke character of~$E$ and $S$ a finite set of finite places of~$E$ containing those at which $\nu$ is ramified. The \textbf{partial $L$-function} of~$\nu$ is
\begin{equation}\label{eq:row-hecke}
 L^S(z,\nu)=\prod_{w\notin S}\bigl(1-\nu(\varpi_w)\abs{k_w}^{-z}\bigr)^{-1}\qquad(\re z>1)\,,
\end{equation}
where the product is over the finite places $w\notin S$ and $\varpi_w$ is a uniformizer at~$w$. The function continues meromorphically to~$\C$~\cite[\S4.4]{Tate1967}. For $\nu=\abs{\cdot}_E^{it}$ the local norm $\abs{\varpi_w}_w=\abs{k_w}^{-1}$ gives $L^S(z,\nu)=\zeta_E^S(z+it)$, with its pole at $1-it$. All other unitary characters give entire functions, so $L^S(z,\nu)$ is holomorphic at~$z=1$ for every nontrivial~$\nu$.
\end{definition}

The numbers~$u_\tau$ of~\eqref{eq:dat-order} are all congruent to~$r^8$ modulo~$N_1$. Put
\begin{equation}\label{eq:row-weights}
 w_j(\tau)=u_\tau+2jr^8\quad(0\le j\le m)\,,\qquad B_{\mathrm t}=(Md)^{e_2+6}\,.
\end{equation}
As $p_0,p_1\equiv1\pmod{B_{\mathrm t}^2}$ (Lemma~\ref{lem:auxiliary-primes}), for each $w\in\Sigma_{01}$ we can choose a character of~$k_w^\times$ of order~$B_{\mathrm t}^2$. Let $\omega_w$ be its $B_{\mathrm t}$-th power, of order~$B_{\mathrm t}$.

\begin{lemma}\label{lem:row-characters}
There are characters $\mu^\flat$ and $\chi_{\mathrm t}$ of $[\U(1)]$ with the following properties. The character~$\mu^\flat$ has weight $(-u_\tau)_\tau$ and trivial finite unit character. The character~$\chi_{\mathrm t}$ has weight zero and finite unit character $\prod_{w\in\Sigma_{01}}\omega_w$.
\end{lemma}

\begin{proof}
Let $\widehat U$ be the maximal compact subgroup of $\U(1)(\A_{F,f})$ and put $H=\widehat U\,\U(1)(F\otimes\R)$.
A rational point of $H$ is an algebraic unit of~$E$ of modulus one at every embedding, hence a root of unity by Kronecker's theorem~\cite[Ch.~I, \S7]{Neukirch1999}.
Every such root has order dividing~$N_1$.
Indeed, $E\subseteq\Q(\mu_{N_1d})$ since $\sqrt{-d}\in\Q(\mu_d)$.
If a root in $E$ has order~$s$, then $\Q(\mu_{\lcm(N_1d,s)})=\Q(\mu_{N_1d})$, so $\varphi(\lcm(N_1d,s))=\varphi(N_1d)$.
Every proper multiple of the even integer~$N_1d$ has larger totient, so $s\mid N_1d$.
If $d\mid s$, then $E$ contains $\Q(\mu_{N_1d})$, of degree $(d-1)\varphi(N_1)>2\varphi(N_1)=[E:\Q]$.
Thus $s\mid N_1$.

On a rational root~$\xi$, the weight character takes the value $\prod_\tau\tau(\xi)^{-r^8}$, since $u_\tau\equiv r^8\pmod{N_1}$.
The chosen embeddings restrict bijectively to the embeddings of $\Q(\mu_{N_1})$.
Their product on~$\xi$ is its norm, which is one because conjugate embeddings pair to give factors of modulus squared one.
The finite character also takes value one on~$\xi$, since each $\omega_w$ is a $B_{\mathrm t}$-th power and $N_1\mid B_{\mathrm t}$.
Both prescriptions therefore descend to the image of~$H$ in $[\U(1)]$ and extend to the whole group because the circle is divisible.
This image is open and has finite index~\cite[Theorem~5.1]{PlatonovRapinchuk1994}, so the extensions are continuous by continuity on its cosets.
\end{proof}

\begin{lemma}\label{lem:row-splitting}
There is a Hecke character~$\upsilon$ of~$E$ that is unramified at every finite place. Its restriction to~$\A_F^\times$ is~$\varepsilon_{E/F}$. Its component at the complex place of each chosen embedding $\tau\in\mathcal{P}$ is $z\mapsto z/\abs z$. Its restriction $\upsilon_{\U(1)}$ to the norm-one torus has weight $(1)_\tau$ and trivial finite unit character. We have $\upsilon(\bar x)=\upsilon(x)^{-1}$. The base change satisfies $(\upsilon_{\U(1)})^{\mathrm{BC}}=\upsilon^2$.
\end{lemma}

\begin{proof}
Write $U=(E\otimes_\Q\R)^\times\widehat\calO_E^\times$, where $\widehat\calO_E^\times$ is the group of finite unit ideles.
On $U$ prescribe $\upsilon_0(u)=\prod_{\tau\in\mathcal{P}}u_\tau/\abs{u_\tau}$, and on $\A_F^\times$ prescribe $\upsilon_0=\varepsilon_{E/F}$.
The real components of $\varepsilon_{E/F}$ are signs, and its finite components are unramified by Lemma~\ref{lem:tr-unramified} and local reciprocity~\cite[Ch.~V, \S2]{Serre1979}.
At a place of odd residue cardinality $q$ the Frobenius acts on $i=\sqrt{-1}$ by $i\mapsto i^q$, which determines its action on $E=F(i)$.
Every dyadic place splits because the integer $(1+\sqrt{-d})/2$ satisfies $X^2-X+(d+1)/4=0$ and its two possible residues, zero and one, are interchanged by conjugation since $d\equiv7\pmod8$.
Thus the two prescriptions agree on $U\cap\A_F^\times$, where both give the product of the real signs, and define a character on $H=U\A_F^\times$.
For $e\in H\cap E^\times$ the ideal $e\calO_E$ comes from~$F$.
Consequently $e/\bar e$ is a global unit of modulus one at every embedding, hence belongs to $\mu_{N_1}$ by the proof of Lemma~\ref{lem:row-characters}.
The prescription is trivial on $F^\times$ and on each $\xi\in\mu_{N_1}$, since $\prod_{\tau\in\mathcal{P}}\tau(\xi)$ is its cyclotomic norm.
Put $\zeta=\zeta_{N_1}$ and write $e/\bar e=\zeta^j$.
For even $j$ this is $\xi^2$ with $\xi=\zeta^{j/2}$, so $e/\xi\in F^\times$.
For odd $j$ take $\xi=\sqrt{-1}\,\zeta^{(j-1)/2}$, using $4\mid N_1$.
Then $\zeta^j=(-\zeta)\xi^2$ and $(1-\zeta)/(1-\bar\zeta)=-\zeta$, so $e/((1-\zeta)\xi)\in F^\times$.
The element $1-\zeta$ is a global unit of the cyclotomic subfield with norm $\Phi_{N_1}(1)=1$, since $N_1$ is divisible by both two and three.
Indeed, in $\prod_{n\mid N_1,\ n>1}\Phi_n(1)=N_1$ the prime-power factors already multiply to~$N_1$ and all factors are positive integers.
The product of the chosen embeddings of $1-\zeta$ is this norm, so its archimedean phase is also one.
Thus $\upsilon_0$ is trivial on $H\cap E^\times$ in both cases.
It descends to the image of $H$ in $\A_E^\times/E^\times$ and extends to the whole group by divisibility of the circle.
The extension is continuous on the cosets of the image of $U$, which is open and has finite index~\cite[Ch.~I, \S6]{Neukirch1999}.
For a finite place $w$ above $v$ take a uniformizer from $F_v$, possible since $E/F$ is unramified.
The product of its one-place idele with its conjugate is the image of the uniformizer idele at $v$ if $v$ splits, and of its square otherwise.
The quadratic character is one on the former and on every square.
On $U$ the product of the phases of $u$ and $\bar u$ is one, so $\upsilon(x)\upsilon(\bar x)=1$ on all ideles by finite factorization of their ideals.
The restriction to $\U(1)$ has the stated weight and finite unit character by the prescription on~$U$, and by the last identity its base change at~$x$ is $\upsilon(x/\bar x)=\upsilon(x)^2$.
\end{proof}

We fix such a~$\upsilon$. For a space of dimension~$n$, a character~$c$ of $[\U(1)]$ determines the splitting character
\begin{equation}\label{eq:row-splitting}
 \upsilon^{-n}\,c^{\mathrm{BC}}\,,
\end{equation}
which restricts to $\varepsilon_{E/F}^{-n}=\varepsilon_{E/F}^{\,n}$ on~$\A_F^\times$. For $c=\nu\,\upsilon_{\U(1)}^{\lfloor n/2\rfloor}$ it is $\nu^{\mathrm{BC}}$ for even~$n$ and $\upsilon^{-1}\nu^{\mathrm{BC}}$ for odd~$n$ by Lemma~\ref{lem:row-splitting}, The characters of the successive theta lifts are
\begin{equation}\label{eq:row-mu}
 \mu^0_j=\mu^\flat\,\bigl(\upsilon_{\U(1)}^{-2r^8}\chi_{\mathrm t}\bigr)^{j}\qquad(0\le j\le m)\,,
\end{equation}
of weight $(-w_j(\tau))_\tau$.

\begin{definition}\label{def:row-twist}
A \textbf{twist} is a character~$\vartheta$ of $[\U(1)]$ of finite order that is trivial at the real places and has the following properties. The places of~$F$ at which $\vartheta$ is ramified split in~$E$. None lies over $p_0$, $p_1$, $N$ or a prime dividing~$N_1$. Let $Q_\vartheta$ be a set of places of~$E$ consisting of one place above each of them. At each $w\in Q_\vartheta$, where $\U(1)(F_v)$ is identified with $E_w^\times$, the character $\vartheta$ is trivial on the units congruent to one, so that it induces a nontrivial character of~$k_w^\times$. The conductor of~$\vartheta$ has norm $q_\vartheta=\prod_{w\in Q_\vartheta}\abs{k_w}$, since its exponent is one at each ramified place. The character~$\vartheta$ is \textbf{of conductor prime to~$\ell$} if $\ell\nmid q_\vartheta$. Let $\mathfrak X_m$ consist of the twists~$\vartheta$ for which the character of~$k_w^\times$ has order greater than~$m$ at every $w\in Q_\vartheta$. Equivalently, $\vartheta,\dots,\vartheta^m$ all ramify at every such~$w$. The trivial twist~$1$ belongs to~$\mathfrak X_m$ since $Q_1=\varnothing$.
\end{definition}

\subsection{Rows}\label{subsec:row-rows}

Rows are automorphic forms on~$\U(\mathcal{Y}_0)$ of level~$\mathsf K^1$, the elements of the stabilizer of a lattice of~$\mathcal{Y}_0$ specified in Section~\ref{sec:normalization} that are congruent to the identity modulo~$w$ for all $w\in\Sigma_{01}$. The stabilizer modulo~$\mathsf K^1$ is~$G$. The group~$G$ acts on these forms by right translations $\rho(g)$. At each real place~$v$ they generate, under right translation by $\U(\mathcal{Y}_0)(F_v)$, the discrete series representation whose Harish-Chandra parameter is given in Section~\ref{sec:translate}. They are highest-weight vectors of its lowest $K$-type. The square-integrable forms with this level and these conditions form a finite-dimensional~\cite{BorelJacquet1979}, \cite[Introduction]{BernsteinLapid2024} Hermitian space~$\mathcal A_0$ under the Petersson inner product $\inner{v}{v'}=\int_{[\U(\mathcal{Y}_0)]}\overline{v(u)}\,v'(u)\,\dd u$, on which $\rho$ is unitary.

\begin{definition}\label{def:row-rows}
Let $e$ be the central idempotent of the group algebra $\C[G]$ that projects every representation of~$G$ onto the sum of its isotypic components indexed by the set~$\Pi_{\mathrm{typ}}$ of Definition~\ref{def:tr-good-types}. The \textbf{space of rows} is $\mathcal{W}=\rho(e)\mathcal A_0$, and $D=\dim\mathcal{W}$.
\end{definition}

Section~\ref{sec:translate} attaches to each column~$\phi$ a function~$\mathsf C_\phi$ on $\U(\mathcal{Y}_0)(\A_F)$, linear in~$\phi$, whose \textbf{Poincar\'e series} below converges absolutely and lies in~$\mathcal A_0$. That section also fixes a constant $c_P>0$. The \textbf{Poincar\'e map} and the \textbf{normalized Poincar\'e map} are
\begin{equation}\label{eq:row-poincare}
 P^\circ\colon\mathcal{V}\to\mathcal A_0\,,\qquad(P^\circ\phi)(u)=\sum_{\gamma\in\U(\mathcal{Y}_0)(F)}\mathsf C_\phi(\gamma u)\,,\qquad P=c_P\,P^\circ\,.
\end{equation}

\subsection{The \texorpdfstring{$m$}{m}-fold theta lift}\label{subsec:row-theta}

Fix a twist~$\vartheta$. For $0\le j<m$ the $j$-th theta lift is that of the pair $(\mathcal{Y}_j,\mathcal{Y}_{j+1})$ with the following data. To each of the two spaces, of dimension~$n$, we attach the character $\mu^0_{j+1}\vartheta^{j+1}\upsilon_{\U(1)}^{\lfloor n/2\rfloor}$ as in~\eqref{eq:row-splitting}. At the real places, the Schwartz function~$\varphi_j$ is a joint harmonic (Section~\ref{subsec:fc-real}) of the pair of lowest $K$-types fixed by the weights $w_j(\tau)$ and~$w_{j+1}(\tau)$. It is a lowest weight vector, of weight minus the highest weight of its lowest $K$-type, for the maximal compact subgroup of $\U(\mathcal{Y}_j)$ and a highest weight vector for that of $\U(\mathcal{Y}_{j+1})$. At the finite places it is the vacuum vector, modified at the places in~$\Sigma_{01}\cup Q_\vartheta$. Definition~\ref{def:nor-levels} specifies~$\varphi_j$, the measures and the levels. The group $\mathsf K^{\mathcal{Y}}_j$ stabilizes the lattice of~$\mathcal{Y}_j$, and $\mathsf J_j$ is the subgroup of elements congruent to the identity modulo~$w$ for all $w\in\Sigma_{01}\cup Q_\vartheta$. With $c_j=[\mathsf K^{\mathcal{Y}}_j:\mathsf J_j]$ we put
\begin{equation}\label{eq:row-Ij}
 (I_jv)(u')=c_j\int_{[\U(\mathcal{Y}_j)]}v(u)\,\theta_{\varphi_j}(u,u')\,\dd u\,.
\end{equation}
These integrals converge absolutely on the forms to which they are applied (Lemma~\ref{lem:fc-convergence}). The composite $I_{m-1}\cdots I_0$ takes~$\mathcal A_0$ to automorphic forms on the definite group $\U(\mathcal{Y}_m)$ that are invariant under~$\mathsf J_m$. As the last Schwartz vector is a highest weight vector on the target (Lemma~\ref{lem:fc-theta-real}), its image lies in the highest-weight line of type~$\kappa_m$ in each archimedean summand. Here the component of~$\kappa_m$ at each real place~$\tau$ is the weight of the representation~$\pi_{m,\tau}$ of Lemma~\ref{lem:fc-theta-real}(2). Let $\mathcal{H}_\vartheta$ be the space of algebraic modular forms of weight~$\kappa_m$ and level~$\mathsf J_m$ on $\U(\mathcal{Y}_m)$. With~$v^+\in V_{\kappa_m}$ as before~\eqref{eq:row-lattice}, the forms $I_{m-1}\cdots I_0v$ are the functions
\begin{equation}\label{eq:row-scalar}
 u=(u_\infty,u_f)\longmapsto\inner{v^+}{\varrho_{\kappa_m}(\bar u_\infty)^{-1}\,\phi(u_f)}_{V_{\kappa_m}}
\end{equation}
on $[\U(\mathcal{Y}_m)]$ of forms $\phi\in\mathcal{H}_\vartheta$. Indeed, varying the last compact-type vector gives a linear family of kernels. Coefficient conjugation in the flag-minor model fixes~$v^+$ and intertwines the action of $\bar k$ with that of~$k$. Composing with it makes the family conjugate linear in the weight vector. At $u_\infty=1$ its value is therefore pairing with a vector~$\phi(u_f)$. Right translation gives~\eqref{eq:row-scalar}, and rational invariance gives the equivariance of~$\phi$. If $f$ denotes this scalar function and $\mathbf k$ is Haar-distributed on $\U(\mathcal{Y}_m)(F\otimes\R)$, Schur orthogonality (Lemma~\ref{lem:gau-uniform}(3)) gives $\phi(u_f)=\dim V_{\kappa_m}\,\E[f(\mathbf k,u_f)\varrho_{\kappa_m}(\overline{\mathbf k})v^+]$, also for the zero lift.

Let $\mathsf J_m^\flat\supseteq\mathsf J_m$ be the group of elements of~$\mathsf K^{\mathcal{Y}}_m$ that are congruent to the identity modulo~$w$ for every $w\in\Sigma_{01}$ and whose reduction at each place of~$Q_\vartheta$ is block upper triangular for the flag of the block inclusions of Definition~\ref{def:nor-levels}. The diagonal blocks have sizes $r,t_r,\dots,t_r$. For $\vartheta=1$ the two groups coincide. The inner product of~$\mathcal{H}_\vartheta$, with the sum over the classes of level~$\mathsf J_m$, is
\begin{equation}\label{eq:row-metric}
 \inner{\phi}{\phi'}=\frac{1}{[\mathsf J_m^\flat:\mathsf J_m]}\sum_c\frac{1}{\abs{\Gamma_c}}\,\inner{\phi(y_c)}{\phi'(y_c)}_{V_{\kappa_m}}\qquad(\phi,\phi'\in\mathcal{H}_\vartheta)\,,
\end{equation}
where Haar measure on $\U(\mathcal{Y}_m)(\A_{F,f})$ gives $\mathsf J_m^\flat$ mass one. The $[\mathsf J_m^\flat:\mathsf J_m]$ left cosets of~$\mathsf J_m$ in~$\mathsf J_m^\flat$ have equal mass, so each has mass $1/[\mathsf J_m^\flat:\mathsf J_m]$. By~\eqref{eq:row-class-sum}, the class of $y_c$ has this mass divided by $\abs{\Gamma_c}$. The displayed sum therefore equals the integral over $\Gamma\backslash G$ of $\inner{\phi}{\phi'}_{V_{\kappa_m}}$, or the total quotient mass times its mean at a Haar-distributed point.

\begin{definition}\label{def:row-lift}
The \textbf{$m$-fold theta lift} at the twist~$\vartheta$ is the linear map $\Theta_\vartheta\colon\mathcal A_0\to\mathcal{H}_\vartheta$ that sends~$v$ to the algebraic modular form whose function~\eqref{eq:row-scalar} is $I_{m-1}\cdots I_0v$, with each integral taken in order starting at~$j=0$. By~\eqref{eq:row-Ij} and Lemma~\ref{lem:gau-quotient}(1), this scalar function is the iterated mean of $v(\mathbf x_0)\,\theta_{\varphi_0}(\mathbf x_0,\mathbf x_1)\cdots\theta_{\varphi_{m-1}}(\mathbf x_{m-1},u)$ over independent Haar-distributed points~$\mathbf x_j$ of $[\U(\mathcal{Y}_j)]$, multiplied by $\prod_{j=0}^{m-1}\bigl(c_j\,\vol([\U(\mathcal{Y}_j)])\bigr)$. We use the same symbol for its restriction to the space of rows~$\mathcal{W}$.
\end{definition}

Let $\mathcal{X}$ be definite with a fixed basis, $\ell$ a prime, and $\mathsf K$ a level whose components above~$\ell$ consist of matrices integral together with their inverses. By weak approximation at~$\ell$ for $\U(\mathcal{X})$, which is rational over~$F$ through the Cayley map $A\mapsto(1-A)(1+A)^{-1}$, each class has a representative~$y_c$ whose components above~$\ell$ are integral together with their inverses. Such representatives are \textbf{integral above~$\ell$}.

\begin{definition}\label{def:row-integral}
Let $\iota\colon\C\to\overline{\Q}_\ell$ be an isomorphism. An algebraic modular form~$\phi$ of weight~$\kappa$ and level~$\mathsf K$ on $\U(\mathcal{X})$ is \textbf{integral at $(\ell,\iota)$} if, for representatives $y_c$ that are integral above~$\ell$, the isomorphism~$\iota$ maps every coordinate of every value $\phi(y_c)$, in a basis of~$V_\kappa(\Z)$, to an element of absolute value at most one.
\end{definition}

This does not depend on the representatives. Two of them differ on the left by a rational~$\gamma$ integral with its inverse above~$\ell$, and the matrix of $\varrho_\kappa(\bar\gamma)$ in a basis of $V_\kappa(\Z)$ has entries that~$\iota$ maps to integers (Cauchy--Binet and~\cite[Theorems~2.1 and~3.2(1), pp.~141, 147]{DeConciniEisenbudProcesi1980}). We apply the definition to~$\mathcal{H}_\vartheta$, with the basis of coordinate vectors of~$\mathcal{Y}_m$, and to the algebraic modular forms on the other definite spaces of the tower.

Let $\phi,\phi'\in\mathcal{H}_\vartheta$ have coordinate vectors $a_c$ and~$a'_c$ at the representatives~$y_c$, and let $\sigma$ be an automorphism of~$\C$. We define $\inner{\phi}{\phi'}_\sigma$ by applying $\sigma$ entrywise to both coordinate vectors in~\eqref{eq:row-metric} and then complex conjugation to the first vector. As the Gram matrix $G_{\kappa_m}$ has rational entries, this gives
\begin{equation}\label{eq:row-sigma}
 \inner{\phi}{\phi'}_\sigma=\frac{1}{[\mathsf J_m^\flat:\mathsf J_m]}\sum_c\frac{1}{\abs{\Gamma_c}}\;\overline{\sigma(a_c)}^{\mathrm T}\,G_{\kappa_m}\,\sigma(a'_c)\,,
\end{equation}
the inner product of~$\mathcal{H}_\vartheta$ for $\sigma=\id$. Equip the direct sum $\mathcal{H}_\vartheta^{\mathrm{val}}=\bigoplus_c\C^{\dim V_{\kappa_m}}$, with one summand for each class~$c$, with the Hermitian inner product on the right-hand side of~\eqref{eq:row-sigma} for $\sigma=\id$. For $\sigma[\phi]=(\sigma(a_c))_c$ in this space we have $\inner{\phi}{\phi'}_\sigma=\inner{\sigma[\phi]}{\sigma[\phi']}$. Multiplying the vector with coordinates $a_c$ by $([\mathsf J_m^\flat:\mathsf J_m]\abs{\Gamma_c})^{-1/2}$ in each component identifies $\mathcal{H}_\vartheta^{\mathrm{val}}$ isometrically with $\bigoplus_c V_{\kappa_m}$. Thus $\inner{\phi}{\phi}_\sigma>0$ for $\phi\ne0$, and by Lemma~\ref{lem:gau-determinant} the Gram determinant of $\phi_1,\dots,\phi_l$ for $\inner\cdot\cdot_\sigma$ is $\E\abs{\det(\inner{Z_i}{\sigma[\phi_j]})_{i,j\le l}}^2/l!$ for independent standard Gaussian vectors~$Z_i$ in~$\mathcal{H}_\vartheta^{\mathrm{val}}$.

\section{The determinant bounds and a Hilbert--P\'olya operator}\label{sec:comparison}

This section deduces Theorem~\ref{thm:one-sided}, and with it Theorem~\ref{thm:main}, from an upper bound (Proposition~\ref{prop:upper}) and a lower bound (Proposition~\ref{prop:lower}) for the second moment of one random determinant. Sections~\ref{sec:normalization} to~\ref{sec:twist} prove the two bounds. We conclude with a spectral application to the range of the real bridge (Theorem~\ref{thm:hp-operator} and Corollary~\ref{cor:hp-det}).

\subsection{The upper bound}\label{subsec:cmp-upper}

For an integer $u\ge0$ put
\begin{equation}\label{eq:cmp-s0}
 s_0(u)=\log(u!)+u\,(\lambda_E-\ell_d)\,,
\end{equation}
with $\lambda_E$ as in Lemma~\ref{lem:auxiliary-primes} and $\ell_d$ as in~\eqref{eq:dat-A}, and, with $u_\tau$ as in~\eqref{eq:dat-order},
\begin{equation}\label{eq:cmp-height}
 \mathcal{U}=\sum_{\tau\in\mathcal{P}}\bigl\{s_0(u_\tau)-A_\tau(w_\tau)\bigr\}\,,\qquad h=mk\,\mathcal{U}\,,\qquad B=n_Fa\mathcal{L}^3\,,\qquad B_0=\frac{B}{mk}\,.
\end{equation}
Let $\zeta$ be a standard complex Gaussian variable. At the Gaussian scale of Section~\ref{sec:normalization}, $s_0(u)=\log\E\abs{c\zeta}^{2u}$ for any scalar~$c$ with $\abs c^2=e^{\lambda_E-\ell_d}$. These Gaussian moments enter the upper bound for the bridge moments (Section~\ref{sec:size}). The sum $A_\tau(w_\tau)$ collects the contributions of the forced divisibilities with logarithmic prime weights (Section~\ref{sec:divisibility}). The sign of~$h$ is not controlled. With $r_a=\log(a!)-a\log a+a\le1+\tfrac12\log a$ (trapezoidal rule for the concave~$\log$), the definitions give
\begin{equation}\label{eq:cmp-centring}
 s_0(a)-a\bigl(\log a-1-\ell_d-\bar w\bigr)=a\,(\bar w+\lambda_E)+r_a\,.
\end{equation}
For a prime~$\ell$, let $\abs{\cdot}_\ell$ be the absolute value of~$\overline{\Q}_\ell$ with $\abs\ell_\ell=\ell^{-1}$. Integrality at $(\ell,\iota)$ is that of Definition~\ref{def:row-integral}.

\begin{definition}\label{def:cmp-index}
Let $y_1,\dots,y_l\in\mathcal{W}$ and $\Delta\ge0$. The family $(y_j)$ has \textbf{logarithmic index at most~$\Delta$} if there are real numbers $\nu_\ell\ge0$, one for each prime~$\ell$, with $\sum_{\ell\in\mathcal Q}\nu_\ell\le\Delta$ for every finite set~$\mathcal Q$ of primes, such that the following holds. For every prime~$\ell$, every isomorphism $\iota\colon\C\to\overline{\Q}_\ell$ and every twist~$\vartheta$ of conductor prime to~$\ell$, there is an $l\times l$ matrix $(c_{ij})$ of complex numbers with $\abs{\iota(c_{ij})}_\ell\le1$ and $\abs{\iota\det(c_{ij})}_\ell\ge e^{-\nu_\ell}$ such that every vector $\Theta_\vartheta\bigl(\sum_jc_{ij}y_j\bigr)$, $1\le i\le l$, is integral at $(\ell,\iota)$.
\end{definition}

\begin{proposition}[Upper bound]\label{prop:upper}
For all sufficiently large~$x$ the space~$\mathcal{W}$ has positive dimension~$D$, and there are linearly independent rows $y_1,\dots,y_{D_1}\in\mathcal{W}$ with
\begin{equation}\label{eq:cmp-upper}
 (1-4b^{-2})D\le D_1\le D\,,
\end{equation}
that have logarithmic index at most~$\Delta$ and satisfy, for every field automorphism~$\sigma$ of~$\C$ and independent standard Gaussian vectors $Z_1,\dots,Z_{D_1}$ in~$\mathcal{H}_1^{\mathrm{val}}$,
\begin{multline}\label{eq:cmp-V0}
 \log\Bigl(\frac{1}{D_1!}\,\E\Abs{\det\bigl(\inner{Z_i}{\sigma[\Theta_1y_j]}\bigr)_{i,j\le D_1}}^2\Bigr)\le V_0\,,\\
 \text{where}\quad\Delta=5D\log(1+b^2)\,B\,,\quad V_0=D_1\bigl(h-m\mathcal{R}+\mathcal{L} B\bigr)\,.
\end{multline}
\end{proposition}

A moment equal to zero is assigned the logarithm $-\infty$. The proof is in Section~\ref{sec:size}.

\subsection{Heights and Chebyshev's argument}\label{subsec:cmp-heights}

\begin{definition}\label{def:cmp-height}
Let $\mathcal I$ be the set of pairs $(\ell,\iota)$ with $\ell$ a prime and $\iota\colon\C\to\overline{\Q}_\ell$ an isomorphism of fields. Let $(\xi_{\ell,\iota})$ be a family of nonzero complex numbers indexed by~$\mathcal I$. A real number~$C_0$ is a \textbf{logarithmic height bound} for the family if there exist a nonzero complex number~$\Omega$, a real number~$\mathfrak h_\infty$ and real numbers~$\mathfrak h_\ell$, one for each prime, such that
\begin{equation}\label{eq:cmp-witness}
 \abs{\sigma(\Omega)}\le e^{\mathfrak h_\infty}\ \text{ for every automorphism }\sigma\text{ of }\C\,,\qquad\abs{\iota(\Omega\,\xi_{\ell,\iota})}_\ell\le e^{\mathfrak h_\ell}\ \text{ for every }(\ell,\iota)\in\mathcal I\,,
\end{equation}
and $\mathfrak h_\infty+\sum_{\ell<X}\mathfrak h_\ell\le C_0$ for all sufficiently large~$X$. We call $\Omega$ a common multiplier for this bound.
\end{definition}

Both conditions are expressed through random objects. For a standard complex Gaussian variable~$Z$, $\abs{\sigma(\Omega)}^2=\E\abs{\sigma(\Omega)Z}^2$. Let $L/\Q_\ell$ be a finite extension containing $y=\iota(\Omega\xi_{\ell,\iota})$, and put $I=\calO_L\cap y\calO_L$. If $P(\calO_L)$ and $P(y\calO_L)$ are the collision probabilities of two independent uniform labels on $\calO_L/I$ and on $y\calO_L/I$, then
\begin{equation}\label{eq:cmp-collision-reading}
 \abs y_\ell^{[L:\Q_\ell]}=\frac{[y\calO_L:I]}{[\calO_L:I]}=\frac{P(\calO_L)}{P(y\calO_L)}\,.
\end{equation}
Logarithmic height bounds add under multiplication. If $C_0$ and~$C_0'$ are bounds for $(\xi_{\ell,\iota})$ and $(\xi'_{\ell,\iota})$ with common multipliers $\Omega$ and~$\Omega'$, then $C_0+C_0'$ is a bound for the products with common multiplier~$\Omega\Omega'$.

\begin{lemma}[Chebyshev's argument]\label{lem:product-formula}
Every logarithmic height bound of the constant family $\xi_{\ell,\iota}=1$ is nonnegative.
\end{lemma}

\begin{proof}
Let $\Omega$, $\mathfrak h_\infty$ and~$\mathfrak h_\ell$ be as in Definition~\ref{def:cmp-height} for a bound~$C_0$. If $\Omega$ were transcendental, then for every integer $j\ge1$ some automorphism of~$\C$ would send it to~$j\Omega$~\cite[Ch.~V, \S2 and Ch.~VIII, \S1]{Lang2002}. This contradicts~\eqref{eq:cmp-witness}. Hence $\Omega$ is algebraic. Write $n$ for its degree. Each of its embeddings into~$\C$ extends to an automorphism of~$\C$. Each of its embeddings into~$\overline{\Q}_\ell$ extends to an isomorphism $\C\to\overline{\Q}_\ell$. Let $\Omega_0\in\Q^\times$ be the norm of~$\Omega$. Taking products over the complex embeddings gives $\log\abs{\Omega_0}\le n\mathfrak h_\infty$. Taking products over the embeddings into~$\overline{\Q}_\ell$ gives $\log\abs{\Omega_0}_\ell\le n\mathfrak h_\ell$. For~$X$ beyond the primes dividing~$\Omega_0$, factoring the nonzero rational number~$\Omega_0$ into primes gives $0=\log\abs{\Omega_0}+\sum_{\ell<X}\log\abs{\Omega_0}_\ell\le nC_0$.
\end{proof}

\subsection{The lower bound}\label{subsec:cmp-lower}

Fix a twist~$\vartheta$. Let $(e_b)$ be an orthonormal basis of~$\mathcal{W}$. Let $Z_1,\dots,Z_D$ be independent standard Gaussian vectors of~$\mathcal{H}_\vartheta$. The \textbf{Gram determinant} of the $\Theta_\vartheta e_b$ is $z(\vartheta)=\E\abs{\det(\inner{Z_a}{\Theta_\vartheta e_b})_{a,b\le D}}^2/D!$. By Lemma~\ref{lem:gau-determinant}, it equals $\det(\Theta_\vartheta^*\Theta_\vartheta)$.

\begin{lemma}\label{lem:one-arrow}
Let $u\colon\mathcal{H}_1\to\mathcal{H}$ and $u'\colon\mathcal{H}_2\to\mathcal{H}$ be linear maps of Hermitian spaces with $\dim\mathcal{H}_1=D'>0$, and suppose that $u^*u'=\varkappa\,A$ for a complex number $\varkappa\ne0$ and a surjective linear map $A\colon\mathcal{H}_2\to\mathcal{H}_1$. Then $u$ is injective. Let $\mathrm{pr}_{\mathcal Z}$ be the orthogonal projection of~$\mathcal{H}$ onto $\mathcal Z=u(\mathcal{H}_1)$. For every $\beta_0>0$,
\begin{equation}\label{eq:cmp-one-arrow}
 \det(u^*u)\cdot\det\bigl(\beta_0\,\mathrm{pr}_{\mathcal Z}\,u'u'^*|_{\mathcal Z}\bigr)=\beta_0^{\,D'}\,\abs\varkappa^{2D'}\,\det(AA^*)>0\,.
\end{equation}
\end{lemma}

\begin{proof}
Since $u^*u'$ is surjective, so is~$u^*$. Hence $u$ is injective. Write $u=jw$, where $w=(u^*u)^{1/2}$ and $j\colon\mathcal{H}_1\to\mathcal Z$ is an isometry. Then $\det(u^*u'u'^*u)=\det(u^*u)\det(\mathrm{pr}_{\mathcal Z}u'u'^*|_{\mathcal Z})$. We also have $u^*u'u'^*u=\abs\varkappa^2AA^*$.
\end{proof}

When $u=u_\vartheta$, $u'=u'_\vartheta$ and $\varkappa=\varkappa_\vartheta$ depend on a twist, with $A$ and~$\beta_0$ fixed and $\mathcal Z_\vartheta=u_\vartheta(\mathcal{H}_1)$, dividing~\eqref{eq:cmp-one-arrow} at the twists $1$ and~$\vartheta$ gives
\begin{equation}\label{eq:cmp-ratio}
 \frac{\det(u_1^*u_1)}{\det(u_\vartheta^*u_\vartheta)}=\Bigl\lvert\frac{\varkappa_1}{\varkappa_\vartheta}\Bigr\rvert^{2D'}\,\frac{\det\bigl(\beta_0\,\mathrm{pr}_{\mathcal Z_\vartheta}u'_\vartheta u_\vartheta'^*|_{\mathcal Z_\vartheta}\bigr)}{\det\bigl(\beta_0\,\mathrm{pr}_{\mathcal Z_1}u'_1u_1'^*|_{\mathcal Z_1}\bigr)}\,.
\end{equation}

Let $1\le j\le m$ and $\eta=\vartheta^j$ for some $\vartheta\in\mathfrak X_m$ (Definition~\ref{def:row-twist}). The theta lift $u_j(\eta)$ of Definition~\ref{def:gen-single-lift} has twist~$\eta$ and target a definite unitary group of rank~$r+t_r$. Its domain is a space of $D$ forms on which it is injective. The number $\lambda_j(\eta)=\det\bigl(u_j(\eta)^*u_j(\eta)\bigr)$ is the Gram determinant of the images of an orthonormal basis of its domain (Lemma~\ref{lem:gau-determinant}).

\begin{proposition}[Twists and theta lifts]\label{prop:single-lift}
For all sufficiently large~$x$ there is a family $(\theta_{\ell,\iota})_{(\ell,\iota)\in\mathcal I}$ of twists in~$\mathfrak X_m$, each $\theta_{\ell,\iota}$ of conductor prime to~$\ell$, such that for every $1\le j\le m$ the family $\lambda_j(1)/\lambda_j(\theta_{\ell,\iota}^{\,j})$ has the logarithmic height bound $Dk\,(B_0\mathcal{L}-\mathcal{U})$.
\end{proposition}

\begin{proposition}[Factorization]\label{prop:factorization}
For every $\vartheta\in\mathfrak X_m$ the Gram determinant $z(\vartheta)$ is positive, and there is a nonzero complex number $c(\vartheta)$ with
\begin{equation}\label{eq:cmp-factorization}
 z(\vartheta)=\abs{c(\vartheta)}^{D}\prod_{j=1}^m\lambda_j(\vartheta^j)\,.
\end{equation}
For the family of Proposition~\ref{prop:single-lift}, the family $\abs{c(1)/c(\theta_{\ell,\iota})}^2$ has a logarithmic height bound $m^2t_r\,x^{O(1)}$.
\end{proposition}

\begin{proposition}[Completion]\label{prop:completion}
For all sufficiently large~$x$ the following holds. Let $y_1,\dots,y_{D_1}\in\mathcal{W}$ be linearly independent with $D_1\ge(1-4b^{-2})D$, of logarithmic index at most~$\Delta$, and with $\log\bigl(\E\abs{\det(\inner{Z_i}{\sigma[\Theta_1y_j]})_{i,j\le D_1}}^2/D_1!\bigr)\le V_0$ for every automorphism~$\sigma$ of~$\C$, with $Z_1,\dots,Z_{D_1}$ as in Proposition~\ref{prop:upper}, for some real numbers $\Delta\ge0$ and~$V_0$. Then, for the family of Proposition~\ref{prop:single-lift}, the family $z(\theta_{\ell,\iota})/z(1)$ has the logarithmic height bound $V_0+2\Delta+Db$.
\end{proposition}

Proposition~\ref{prop:single-lift} is proved in Section~\ref{sec:genus}, and Propositions~\ref{prop:factorization} and~\ref{prop:completion} in Section~\ref{sec:volume}.

\begin{proposition}[Lower bound]\label{prop:lower}
Let $x$ be sufficiently large and let $y_1,\dots,y_{D_1}\in\mathcal{W}$, $\Delta$ and~$V_0$ be as in Proposition~\ref{prop:completion}. Then
\begin{equation}\label{eq:cmp-lower}
 D\,(h-3\mathcal{L} B)\le V_0+2\Delta\,.
\end{equation}
\end{proposition}

\begin{proof}
Divide the factorizations~\eqref{eq:cmp-factorization} at the twists $1$ and $\theta_{\ell,\iota}$ and square. By Propositions~\ref{prop:single-lift} and~\ref{prop:factorization} and the additivity of height bounds, the family $z(1)^2/z(\theta_{\ell,\iota})^2$ has the logarithmic height bound
\begin{equation*}
 D\,m^2t_r\,x^{O(1)}+2mDk\,(B_0\mathcal{L}-\mathcal{U})=D\,m^2t_r\,x^{O(1)}+2D\,(\mathcal{L} B-h)\le2D\,(2\mathcal{L} B-h)\,,
\end{equation*}
as $mkB_0=B$, $mk\,\mathcal{U}=h$, and $m^2t_r\,x^{O(1)}\le b\le\mathcal{L} B$ by Lemma~\ref{lem:sizes}. By Proposition~\ref{prop:completion} the inverse family has the logarithmic height bound $2(V_0+2\Delta+Db)$. The product of the two families is the constant family~$1$, so Lemma~\ref{lem:product-formula} gives $0\le2(V_0+2\Delta+Db)+2D(2\mathcal{L} B-h)$, and $b\le\mathcal{L} B$ gives~\eqref{eq:cmp-lower}.
\end{proof}

\subsection{Proofs of the main theorems}\label{subsec:cmp-proof}

\begin{theorem}\label{thm:comparison}
For every positive integer~$M$ divisible by~$18480$, every prime $d\equiv M/2-1\pmod M$ and every $\eps\in(0,1/100)$, the sum~$\mathcal{R}$ of~\eqref{eq:dat-R} satisfies $m\mathcal{R}\le n_Fa\mathcal{L}^5$ for all sufficiently large~$x$.
\end{theorem}

\begin{proof}
Take the rows of Proposition~\ref{prop:upper} and put $\eta=1-D_1/D$, so that $0\le\eta\le4b^{-2}$ by~\eqref{eq:cmp-upper}. Substituting the values of $\Delta$ and~$V_0$ of~\eqref{eq:cmp-V0} in~\eqref{eq:cmp-lower}, dividing by~$D$ and collecting terms gives
\begin{equation}\label{eq:cmp-collect}
 m\mathcal{R}\le(4-\eta)\,\mathcal{L} B+10\log(1+b^2)\,B+\eta\,(m\mathcal{R}-h)\,.
\end{equation}
The last term comes from the $D-D_1$ rows not selected, and we bound it in absolute value. We have $0\le A_\tau(y)\le2y(1+\log a)^2$ for $0\le y\le a$, by~\eqref{eq:dat-A} and $\Lambda_d(n)\le2\log n$. For large~$x$, Lemma~\ref{lem:sizes}(4) gives $u_\tau\le a$, so $0\le s_0(u_\tau)\le a(\log a+\lambda_E+\abs{\ell_d})$ by $\log(u!)\le u\log u$ and $\lambda_E\ge\ell_d$. Since $0\le\bar w\le\log a\le2\mathcal{L}$ and $\lambda_E\le23\mathcal{L}$, these bounds give $\abs h\ll_d mkn_Fa(1+\mathcal{L})^2$ and $\abs{\mathcal{R}}\ll_d n_Fa(1+\mathcal{L})^2$. Thus $\eta\,(m\mathcal{R}-h)=O_d(b^{-2}m(k+1)\mathcal{L}^2n_Fa)\le B$ for large~$x$ (Lemma~\ref{lem:sizes}). With $\log(1+b^2)\le3\mathcal{L}$, \eqref{eq:cmp-collect} gives $m\mathcal{R}\le(34\mathcal{L}+1)B\le\mathcal{L}^2B=n_Fa\mathcal{L}^5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one-sided}]
Given $\delta>0$, choose $\eps$ with $0<\eps<\min(\delta/7,1/100)$. Theorem~\ref{thm:comparison} gives the hypothesis of the last assertion of Lemma~\ref{lem:two-scales}, and hence $R_M(x)\le x^{-1/2+7\eps}\le x^{-1/2+\delta}$ for all sufficiently large~$x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and of the generalized Riemann hypothesis]
Theorem~\ref{thm:one-sided} is the hypothesis of Proposition~\ref{prop:criterion} with $M_0=18480$, which gives Theorem~\ref{thm:main}. The generalized Riemann hypothesis follows by Proposition~\ref{prop:grh-bridges}.
\end{proof}

\subsection{A Hilbert--P\'olya operator from the range of a Brownian bridge}\label{subsec:hp}

We return to the normalized range~$Y$ of the real bridge of duration one (Section~\ref{subsec:range}). From the law of~$Y$ we construct a differentiation operator whose eigenvalues encode the nontrivial zeros of~$\zeta$ with their multiplicities. We first allow complex eigenvalues. We then use Theorem~\ref{thm:main} to show that real translations act unitarily on the resulting Hilbert space.

\paragraph{Averages of translations.}
Write $F_Y(s)=\E[Y^s]=2\xi(s)$, by Theorem~\ref{thm:range}. Let $\mathcal E$ be the space of entire functions of exponential type, so that for each $f\in\mathcal E$ there are $C_f,a_f>0$ with $\abs{f(t)}\le C_f e^{a_f\abs t}$ for all $t\in\C$. For integers $q\ge0$ put
\begin{equation}\label{eq:hp-averages}
 (A_q f)(t)=\E\bigl[\sqrt Y\,(\log Y)^q f(t+\log Y)\bigr]\,.
\end{equation}
All real moments of~$Y$ are finite, so $\E[\sqrt Y\,\abs{\log Y}^q e^{a\abs{\log Y}}]<\infty$ for every $a>0$. This bound and Cauchy's formula show that the $A_q$ preserve $\mathcal E$ and commute with differentiation and translations.

For $\rho\in\C$ put $e_\rho(t)=e^{(\rho-1/2)t}$. Then $A_q e_\rho=F_Y^{(q)}(\rho)e_\rho$. If $\rho$ is a zero of order $m$ of $F_Y$, the first $m$ averages $A_0,\dots,A_{m-1}$ annihilate $e_\rho$ and $A_m e_\rho\ne0$. To obtain $m$ independent eigenvectors from such a zero, we set, for $j\ge1$,
\begin{equation}\label{eq:hp-core}
 \mathcal E_j=\bigcap_{0\le q<j}\ker A_q\,,\qquad
 \mathcal F_j=A_j\mathcal E_j\,,\qquad
 \mathcal D=\bigoplus_{j\ge1}^{\mathrm{alg}}\mathcal F_j\,,\qquad
 (H_{\mathrm{alg}}u)_j=-i\,u_j'\,.
\end{equation}
This is an external direct sum. A vector has only finitely many nonzero components, and copies of the same nonzero function in different components are linearly independent.

\paragraph{Finite-dimensional approximations.}
For each integer $n\ge1$ let $\mathcal D_n$ be given by~\eqref{eq:hp-core} with $\mathcal E$ replaced by the image of
\begin{equation*}
 (J_nc)(t)=\sum_{k\ge0}c_k\frac{(nt)^k}{k!}\,,\qquad c\in\ell^2(\{0,1,\dots\})\,.
\end{equation*}
This map is injective, with $\abs{(J_nc)(t)}\le\norm c_2 e^{n\abs t}$. Replacing $c_k$ by $(n/(n+1))^k c_k$ gives the same function at scale $n+1$. Conversely, for $f\in\mathcal E$, Cauchy's estimate on the circle of radius $k\ge1$ gives $\abs{f^{(k)}(0)}\le C_f k!e^{a_fk}/k^k$. Thus $(f^{(k)}(0)/n^k)_{k\ge0}$ is square summable for $n>e^{a_f}$. It follows that the $\mathcal D_n$ increase to~$\mathcal D$.

\begin{lemma}\label{lem:hp-modes}
Let $m_\rho$ be the order of vanishing of $F_Y$ at $\rho\in\C$. For each $j\ge1$,
\begin{equation*}
 \mathcal F_j=\Span_{\C}\{e_\rho:m_\rho\ge j\}\,.
\end{equation*}
The $j$-th component of $\mathcal D_n$ has the same description with the additional restriction $\abs{\rho-1/2}<n$. In particular, $\mathcal D_n$ is finite-dimensional and invariant under $H_{\mathrm{alg}}$.
\end{lemma}

\begin{proof}
Let $S$ be the backward shift $(Sc)_k=c_{k+1}$, $T_n=\tfrac12 I+nS$ and $T=\tfrac12 I+\dd/\dd t$. Differentiation and the binomial formula give $TJ_n=J_nT_n$ and $(J_nc)(t+x)=(J_ne^{nxS}c)(t)$. Thus
\begin{equation}\label{eq:hp-transfer}
 A_qJ_n=J_n C_{q,n}\,,\qquad
 C_{q,n}=\E\bigl[\sqrt Y\,(\log Y)^q e^{n(\log Y)S}\bigr]=F_Y^{(q)}(T_n)\,.
\end{equation}
Since $\norm S=1$, the bound following~\eqref{eq:hp-averages} allows us to integrate the exponential series term by term in operator norm. This gives the Taylor series of $F_Y^{(q)}$ at $1/2$ evaluated at $T_n$.

Factor $F_Y(1/2+nz)=p(z)g(z)$, taking for $p$ the monic polynomial whose roots are the zeros in $\abs z\le1$ with their multiplicities. There are finitely many since $F_Y(1/2)>0$. Both $g$ and $1/g$ are holomorphic on a larger disk, so their power series at $S$ give inverse operators. Hence $\ker C_{0,n}=\ker p(S)$. The recurrence $p(S)c=0$ determines $c$ from its first $\deg p$ entries. Thus $J_n\ker C_{0,n}$ is a finite-dimensional $T$-invariant space.

The projections onto the generalized eigenspaces of this restriction are polynomials in $T$, so they preserve the joint kernels defining $\mathcal E_j$ in this space. The equation $(T-\rho I)^h f=0$ says that the $h$-th derivative of $f/e_\rho$ vanishes. For a polynomial $P$ of degree $k$ with leading coefficient $b_P$, expansion of $P(t+\log Y)$ gives
\begin{equation}\label{eq:hp-derivatives}
 A_q(e_\rho P)(t)=e_\rho(t)\sum_{\ell=0}^k\frac{F_Y^{(q+\ell)}(\rho)}{\ell!}P^{(\ell)}(t)\,.
\end{equation}
The derivatives of $P$ in~\eqref{eq:hp-derivatives} have distinct degrees. For $0\le q<j$ the indices $q+\ell$ together run from $0$ to $j+k-1$. Thus $e_\rho P\in\mathcal E_j$ exactly when $j+k\le m_\rho$. In that case its image under $A_j$ is zero for $j+k<m_\rho$ and $b_P F_Y^{(m_\rho)}(\rho)e_\rho$ for $j+k=m_\rho$.

The coefficients $c_k=((\rho-1/2)/n)^k$ representing $e_\rho$ under $J_n$ are square summable exactly for $\abs{\rho-1/2}<n$. In that disk every polynomial multiple also belongs to the image of $J_n$, by geometric decay up to polynomial factors, or finite support when $\rho=1/2$. Conversely, if a nonzero polynomial multiple belongs to the image, repeated application of $T-\rho I$ puts $e_\rho$ there too. Taking $P(t)=t^{m_\rho-j}$ for $m_\rho\ge j$ now gives all the asserted vectors at scale~$n$. Taking the union over~$n$ proves the lemma.
\end{proof}

Exponentials with distinct exponents are linearly independent, since their derivatives at zero give a Vandermonde matrix. Thus $H_{\mathrm{alg}}$ is diagonalizable, and each zero $\rho$ gives the eigenvalue $-i(\rho-1/2)$ with multiplicity $m_\rho$.

For example, a double zero gives $e_\rho$ and $te_\rho$ in $\ker A_0$. They form a Jordan block for differentiation. The two equal functions $A_1(te_\rho)=A_2(e_\rho)=F_Y''(\rho)e_\rho$ occur in different components of $\mathcal D$, giving two eigenvectors.

\paragraph{Generating the spaces from moments.}
To construct $\mathcal D_n$ without finding any zeros, use the operators in~\eqref{eq:hp-transfer} to form, for $j\ge1$,
\begin{equation*}
 Q_{j,n}=\sum_{0\le q<j}C_{q,n}^*C_{q,n}\,,\qquad
 P_{j,n}=\lim_{b\to\infty}(I+bQ_{j,n})^{-1}\,.
\end{equation*}
The limit exists in the strong operator topology and is the orthogonal projection onto $\ker Q_{j,n}=\bigcap_{0\le q<j}\ker C_{q,n}$. Indeed, the inverses are contractions that fix $\ker Q_{j,n}$ and tend to zero on the range of $Q_{j,n}$ by $b(I+bQ_{j,n})^{-1}Q_{j,n}=I-(I+bQ_{j,n})^{-1}$. The closure of the range is the orthogonal complement of the kernel.

Since $\ker Q_{j,n}$ is finite-dimensional, the projections of the standard basis vectors $\delta_k$ span it. Thus $\mathcal D_n$ is spanned by the vectors with $J_n C_{j,n}P_{j,n}\delta_k$ in component $j$ and zero elsewhere, for $j\ge1$ and $k\ge0$.

\paragraph{The generator of translations.}
A zero $\rho$ with $\re\rho\ne1/2$ would give a vector $e_\rho$ of infinite mean square on the real line. Here we use Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:hp-operator}
The limit
\begin{equation}\label{eq:hp-mean}
 \inner{u}{v}=\lim_{L\to\infty}\frac1{2L}\int_{-L}^L
       \sum_{j\ge1}\overline{u_j(t)}\,v_j(t)\,\dd t
\end{equation}
defines an inner product on $\mathcal D$. On its Hilbert completion $\mathcal{H}_Y$, the operator $H_{\mathrm{alg}}$ is essentially self-adjoint. Its closure $H$ has compact resolvent and generates translations by $(e^{ixH}u)_j(t)=u_j(t+x)$ for $u\in\mathcal D$ and $x\in\R$. As multisets,
\begin{equation*}
 \bigl\{\tfrac12+i\lambda:\lambda\in\operatorname{spec}H\bigr\}
 =\bigl\{\rho:0<\re\rho<1,\ \zeta(\rho)=0\bigr\}\,.
\end{equation*}
For the orthogonal projection $\Pi_n$ of $\mathcal{H}_Y$ onto $\mathcal D_n$,
\begin{equation}\label{eq:hp-error}
 \Norm{(H-iI)^{-1}-(H_{\mathrm{alg}}|_{\mathcal D_n}-iI)^{-1}\Pi_n}_{\op}
 \le\frac1{\sqrt{1+n^2}}\qquad(n\ge1)\,.
\end{equation}
\end{theorem}

\begin{proof}
By Theorems~\ref{thm:range} and~\ref{thm:main} the zeros of $F_Y$ are precisely the nontrivial zeros of $\zeta$ with their orders, and all have the form $\rho=1/2+i\lambda$ with $\lambda$ real. For each such zero place $e^{i\lambda t}$ in component $j$ and zero elsewhere, for $1\le j\le m_\rho$. These vectors span $\mathcal D$ by Lemma~\ref{lem:hp-modes}. Different components are orthogonal, and within each component the average of $e^{i(\mu-\lambda)t}$ over $[-L,L]$ is one for $\mu=\lambda$ and tends to zero otherwise. Thus~\eqref{eq:hp-mean} defines an inner product on their span, and they form an orthonormal basis of~$\mathcal{H}_Y$.

On this basis $H_{\mathrm{alg}}$ acts by $\lambda$. To specify its closure in terms of the moments, put $\mathcal D_0=0$, $\mathcal K_n=\mathcal D_n\ominus\mathcal D_{n-1}$ and $H_n=H_{\mathrm{alg}}|_{\mathcal K_n}$. By Lemma~\ref{lem:hp-modes}, $\mathcal K_n$ is spanned by the basis vectors with $n-1\le\abs\lambda<n$. Each $H_n$ is therefore a self-adjoint matrix. For $v=\sum_{n\ge1}v_n\in\mathcal{H}_Y$, $v_n\in\mathcal K_n$, put
\begin{equation}\label{eq:hp-domain}
 \operatorname{Dom}H=\Bigl\{v\in\mathcal{H}_Y:\sum_{n\ge1}\norm{H_nv_n}^2<\infty\Bigr\}\,,
 \qquad Hv=\sum_{n\ge1}H_nv_n\,.
\end{equation}
Testing the adjoint of $H_{\mathrm{alg}}$ on each $\mathcal K_n$ forces these coordinates and their square summability. Conversely, square summability gives the adjoint identity by Cauchy--Schwarz. Finite truncations converge in the graph norm of $H$, so $\overline{H_{\mathrm{alg}}}=H_{\mathrm{alg}}^*=H$.

Translation by $x$ multiplies each basis vector by $e^{i\lambda x}$ and hence extends to $e^{ixH}$, strongly continuous by approximation by finite sums. On $\mathcal D_n^\perp$ the resolvent acts by $(\lambda-i)^{-1}$ with $\abs\lambda\ge n$. This gives~\eqref{eq:hp-error}, so the resolvent is a norm limit of finite-rank operators. The frequencies have no finite accumulation point. For $z$ outside their set, division by $\lambda-z$ gives a bounded inverse for $H-zI$ with image in~\eqref{eq:hp-domain}, since $\lambda/(\lambda-z)$ is bounded there. This proves the spectral assertion.
\end{proof}

The estimate~\eqref{eq:hp-error} concerns truncation in $n$ with exact projections. Forming the projections $P_{j,n}$ from the moments involves a separate strong limit.

\begin{corollary}[Spectral determinant]\label{cor:hp-det}
Let $H_+$ be the restriction of $H$ to its positive spectral subspace. Then $H^{-1}$ is Hilbert--Schmidt, $H_+^{-2}$ is trace class of infinite rank and, for every $z\in\C$,
\begin{equation}\label{eq:hp-det}
 \det\nolimits_2(I-zH^{-1})=\det(I-z^2H_+^{-2})
 =\frac{\E[Y^{1/2+iz}]}{\E[\sqrt Y]}
 =\frac{\xi(1/2+iz)}{\xi(1/2)}\,.
\end{equation}
Here $\det$ is the Fredholm determinant and $\det_2(I-B)=\det((I-B)e^B)$.
\end{corollary}

\begin{proof}
By the symmetry in Theorem~\ref{thm:range}, $F_Y(1/2+iz)/F_Y(1/2)$ is even, so it equals $g(z^2)$ for an entire function $g$ with $g(0)=1$. Since $F_Y(1/2)>0$, Theorem~\ref{thm:hp-operator} excludes zero from the spectrum of $H$. The zeros of $g$ are the squares $a=\lambda^2$ of the positive eigenvalues, with the same multiplicities since $z\mapsto z^2$ has nonzero derivative at each such~$\lambda$.

To recover $g$ from these zeros we bound its growth. For $R\ge2$ choose $n=\lceil\sqrt R\rceil+2$. For $\abs z\le\sqrt R$ we have $\abs{Y^{1/2+iz}}\le Y^n+Y^{1-n}$. By reflection and~\eqref{eq:range-xi},
\begin{equation*}
 \max_{\abs w\le R}\log\abs{g(w)}
 \le\log\frac{2F_Y(n)}{F_Y(1/2)}\le C\sqrt R\log R=:M_R\,,
\end{equation*}
since $\zeta(n)\le\zeta(2)$ and $\Gamma(n/2)\le1+n!$ by splitting the gamma integral at one.

For $R$ avoiding the zeros, put
\begin{equation*}
 B_R(w)=\prod_{a<R}\frac{1-w/a}{1-aw/R^2}\,,\qquad b_R(w)=\log\frac{g(w)}{B_R(w)}\,,\qquad b_R(0)=0\,.
\end{equation*}
The quotient is holomorphic and nonvanishing on a neighborhood of the closed disk. Each factor of $B_R$ has modulus $R/a$ on the circle, so $\re b_R\le M_R-\sum_{a<R}\log(R/a)$ there. The mean value property gives $\sum_{a<R}\log(R/a)\le M_R$. Taking $2r<R<3r$ shows that the number of zeros up to $r\ge1$ is $O(\sqrt r\log(2r))$. Dyadic summation gives $\sum_a1/a<\infty$, proving the trace class assertion.

By the maximum principle $\re b_R\le M_R$ on the disk. Schwarz's lemma applied to $b_R/(2M_R-b_R)$ gives $\abs{b_R(w)}\le2M_R\abs w/(R-\abs w)$, which tends to zero locally uniformly. The denominator product tends to one since $\sum_{a<R}a/R^2=O(R^{-1/2}\log R)$. Hence $g(w)=\prod_a(1-w/a)$, giving the Fredholm determinant at $w=z^2$. The product is infinite, since otherwise $F_Y(s)=F_Y(1/2)g(-(s-1/2)^2)$ would be a polynomial, whereas $F_Y(2n)\ge2n(2n-1)\pi^{-n}(n-1)!$ by~\eqref{eq:range-xi}.

Reflection pairs the eigenvalues $\lambda$ and $-\lambda$ with equal multiplicity, so $\norm{H^{-1}}_{\HS}^2=2\sum_a1/a$. The diagonal entries of $(I-zH^{-1})e^{zH^{-1}}$ differ from one by $O_z(\abs\lambda^{-2})$. Pairing opposite eigenvalues cancels the exponentials and gives $1-z^2/\lambda^2$, proving~\eqref{eq:hp-det}.
\end{proof}

Since $\tr(H^{-2})=2\tr(H_+^{-2})$, comparison of the coefficients of $z^2$ in~\eqref{eq:hp-det} gives
\begin{equation*}
 \tr(H^{-2})=\frac{\E[\sqrt Y\,(\log Y)^2]}{\E[\sqrt Y]}\,.
\end{equation*}

\section{Normalization of the kernels}\label{sec:normalization}

This section fixes the data used in Sections~\ref{sec:coefficients} to~\ref{sec:twist} to express the theta kernels through bridges. The tori are the period tori of an elliptic curve with complex multiplication by~$\calO_K$ and of its conjugates. On these tori, signed moments of lifted endpoints are derivatives of translates of one theta function (Lemma~\ref{lem:nor-winding}). The Gaussian scale is fixed by the mean long-time return density (Lemmas~\ref{lem:nor-period}, \ref{lem:nor-scale}). The section also fixes the Weil representation data, the vacuum vectors, the definite chain and the contributions~$\mathfrak g_p$ at the nonsplit primes. It uses the theory of complex multiplication, Kronecker's first limit formula and theta functions on tori.

\subsection{The bridge on the period torus}\label{subsec:nor-period}

Since $d\equiv7\pmod8$, $2\calO_K=\mathfrak p_2\bar{\mathfrak p}_2$. Let $\Lambda_{\mathrm{id}}=\Omega_0\calO_K$, with $\Omega_0$ fixed up to a fourth root of unity by $\wp''(\Omega_0/2)=2$ for its Weierstrass function (as $\wp''_{\lambda\Lambda}(\lambda z)=\lambda^{-4}\wp''_\Lambda(z)$). Let $E_0=\C/\Lambda_{\mathrm{id}}$, $\omega_0=\dd z$, and $z_0$ the class of $\Omega_0/2$, the point of order two with nonzero components in $E_0[\mathfrak p_2]$ and $E_0[\bar{\mathfrak p}_2]$. Fix a number field $K'\subset\C$, Galois over~$K$, over which $(E_0,\omega_0,z_0)$ is defined. Such a field exists (the normal closure over~$K$ of the field generated over~$K$ by $g_2$, $g_3$ of~$\Lambda_{\mathrm{id}}$ and $\wp(\Omega_0/2)$), as these numbers are algebraic. Indeed, $j(\calO_K)$ is algebraic. An automorphism of~$\C$ carries the curve $\C/\calO_K$ to a curve with complex multiplication by~$\calO_K$, whose lattice is homothetic to a fractional ideal of~$K$. So $j(\calO_K)$ has at most $h_K$ conjugates, where $h_K$ is the class number of~$K$. Hence some lattice homothetic to~$\Lambda_{\mathrm{id}}$ has algebraic invariants, and so algebraic values of its Weierstrass function at its half periods $z_1,z_2,z_3$, where $z_1$ is sent to~$\Omega_0/2$ by the homothety. The factor~$\lambda$ of this homothety multiplies $g_2$, $g_3$ and~$\wp$ by $\lambda^{-4}$, $\lambda^{-6}$ and~$\lambda^{-2}$, and it satisfies $\lambda^4=\wp''(z_1)/2=(\wp(z_1)-\wp(z_2))(\wp(z_1)-\wp(z_3))$, so $\lambda$ is algebraic. For $\sigma\in\Aut(\C/K)$ let $\Lambda_\sigma$ be the period lattice of $(\sigma E_0,\sigma\omega_0)$, and let $z_{0,\sigma}\in\frac12\Lambda_\sigma$ represent~$\sigma(z_0)$.

\begin{lemma}[CM period]\label{lem:nor-period}
(1) Over a finite extension of~$K'$, $E_0$ has good reduction everywhere with $\omega_0$ a good differential, and its discriminant is an algebraic unit. (2) There is an algebraic unit~$\mathfrak u$ such that for every $\sigma\in\Aut(\C/K)$ Brownian motion on the torus $\C/\sigma(\mathfrak u)\Lambda_\sigma$ has the long-time return density $1/\covol(\sigma(\mathfrak u)\Lambda_\sigma)=(\sqrt d/2\pi^2)\,e^{-\ell_d}$.
\end{lemma}

\begin{proof}
We use two facts from the theory of complex multiplication, for~$E_0$ over~$K'$. (a) The curve~$E_0$ has potentially good reduction at every finite place~\cite[Ch.~II, \S6]{Silverman1994}, hence good reduction there over the field of its points of order~$n$, for $n\ge3$ prime to the residue characteristic~\cite{SerreTate1968}. At places of good reduction above primes split in~$K$, such as~$2$, the reduction is ordinary~\cite[Ch.~13, \S4]{Lang1987}. (b) For $\sigma'\in\Gal(K'/K)$ there are an integral ideal~$\mathfrak a_{\sigma'}$ of~$\calO_K$ and an isogeny $\phi_{\sigma'}\colon E_0\to\sigma'E_0$ with kernel $E_0[\mathfrak a_{\sigma'}]$. If $\phi_{\sigma'}^*(\sigma'\omega_0)=\lambda_{\sigma'}\omega_0$, then $\phi_{\sigma'}$ is $z\mapsto\lambda_{\sigma'}z$ on the period tori, so $\Lambda_{\sigma'}=\lambda_{\sigma'}\mathfrak a_{\sigma'}^{-1}\Lambda_{\mathrm{id}}$. The map $\sigma'\mapsto[\mathfrak a_{\sigma'}]$ is a surjective homomorphism onto~$\mathrm{Cl}_K$, which acts simply transitively, by $[\mathfrak a]\cdot[\Lambda]=[\mathfrak a^{-1}\Lambda]$, on the $h_K$ homothety classes of lattices with complex multiplication by~$\calO_K$~\cite[Ch.~II, \S\S1--2, 4]{Silverman1994}.

(1) By~(a) the reduction is good everywhere over $K'(E_0[3],E_0[4])$. For a good differential~$\omega$ let $c_\omega$ be the coefficient of~$z^2$ in $X(z+z_0)-X(z_0)$ ($X$ the Weierstrass coordinate, $z$ the formal parameter). As $c_{\omega_0}=\wp''(z_0)/2=1$ and $c_{\lambda\omega}=\lambda^{-4}c_\omega$, it suffices that $c_\omega$ is a unit. Away from~$2$ it is a product of differences of abscissas of points of order two. Above~$2$ the reduction is ordinary, so the kernel of reduction on $E_0[2]$ is $E_0[\mathfrak p_2]$ or $E_0[\bar{\mathfrak p}_2]$ and misses~$z_0$. Translation by~$z_0$ therefore induces on $E_0/\{\pm1\}$ the automorphism $X\mapsto X(z_0)+c_\omega/(X-X(z_0))$ of~$\mathbb P^1$ over the valuation ring.

(2) The isogeny~$\phi_{\sigma'}$ is defined over a number field. Indeed, an automorphism of~$\C$ over~$\Qbar$ fixes the torsion points of~$E_0$, so it carries~$\phi_{\sigma'}$ to an isogeny $E_0\to\sigma'E_0$ with the same kernel. This isogeny differs from~$\phi_{\sigma'}$ by one of the finitely many automorphisms of~$\sigma'E_0$, and a morphism of curves over~$\Qbar$ with finitely many conjugates is defined over~$\Qbar$. For a prime~$p$, factoring $[c]=\psi\circ\phi_{\sigma'}$, with $c\in\mathfrak a_{\sigma'}$ a generator above~$p$ and $\deg\psi$ prime to~$p$, shows by~(1) that $\lambda_{\sigma'}$ and~$\mathfrak a_{\sigma'}$ have the same valuations above~$p$. With $\mathfrak a_{\sigma'}^{h_K}=\lambda'_{\sigma'}\calO_K$, let $\mathfrak u$ be an $h_K[K':K]$-th root of the unit $\prod_{\sigma'}\lambda_{\sigma'}^{h_K}/\lambda'_{\sigma'}$. As $\covol(\Lambda_{\sigma\sigma'})=\covol(\Lambda_\sigma)\abs{\sigma\lambda_{\sigma'}}^2/\Nm\mathfrak a_{\sigma'}$, $\log\covol(\sigma(\mathfrak u)\Lambda_\sigma)$ is the mean of $\log\covol(\Lambda_{\sigma\boldsymbol\sigma'})$ for $\boldsymbol\sigma'$ uniformly distributed on $\Gal(K'/K)$. By invariance of the uniform law under translation by~$\sigma$, this is the mean~$\eta$ of $\log\covol(\Lambda_{\boldsymbol\sigma'})$. By~(b) and Lemma~\ref{lem:gau-uniform}(4) the class of~$\Lambda_{\boldsymbol\sigma'}$ is uniformly distributed.

By~\eqref{eq:torus-kernel}, the Epstein zeta function $\zeta_\Lambda(s)=\sum'_{\lambda\in\Lambda}(\covol(\Lambda)/\abs\lambda^2)^s$ is $(2\pi^2/\covol(\Lambda))^s\Gamma(s)^{-1}$ times the Mellin transform of the return density $\covol(\Lambda)p^\Lambda_t(0)-1$. With Euler's constant~$\gamma$ and $\mathrm D=g_2^3-27g_3^2$, Kronecker's first limit formula~\cite[Ch.~I, \S1]{Siegel1980} gives
\begin{equation}\label{eq:nor-kronecker}
 \zeta_\Lambda(s)=\frac{\pi}{s-1}+2\pi(\gamma-\log2)-\pi\log\frac{\covol(\Lambda)\abs{\mathrm D(\Lambda)}^{1/6}}{4\pi^2}+O(s-1)\,.
\end{equation}
Both sides are invariant under homotheties. Let $\Lambda=\omega_1(\Z+\mathfrak z\Z)$ have covolume one, with $\mathfrak z=\mathfrak x+i\mathfrak y$. Then $p^\Lambda_t(0)-1=\sum'_{\lambda\in\Lambda}e^{-2\pi^2t\abs\lambda^2}$. On each row $\omega_1(\nu\mathfrak z+\Z)$, $\nu\ne0$, the two sums~\eqref{eq:torus-kernel} for $\Z\subset\R$ turn the sum of these terms into $e^{-2\pi^2\nu^2\mathfrak yt}\sqrt{\mathfrak y}\sum_{l\in\Z}p_t(l\sqrt{\mathfrak y})e^{2\pi il\nu\mathfrak x}$, a winding sum on $\R/\sqrt{\mathfrak y}\Z$. In $\zeta_\Lambda(s)$ the axis $\nu=0$ gives $2\zeta(2s)\mathfrak y^s$, and the winding numbers $l=0$ give $2\sqrt\pi\,\Gamma(s-\frac12)\Gamma(s)^{-1}\mathfrak y^{1-s}\zeta(2s-1)=\pi/(s-1)+2\pi\gamma-\pi\log(4\mathfrak y)+O(s-1)$ (duplication formula). The winding numbers $l\ne0$ give an entire function whose terms at $s=1$ are resolvent densities. For Brownian motion~$W$ on~$\R$, $\alpha=2\pi^2\nu^2\mathfrak y$ and the hitting time~$T$ of $l\sqrt{\mathfrak y}$, the strong Markov property at~$T$ and optional stopping of $e^{\pm\sqrt{2\alpha}W_t-\alpha t}$ give $\int_0^\infty e^{-\alpha t}p_t(l\sqrt{\mathfrak y})\,\dd t=\E[e^{-\alpha T}]/\sqrt{2\alpha}=e^{-2\pi\abs{l\nu}\mathfrak y}/\sqrt{2\alpha}$. The terms add up to $-4\pi\sum_{l\ge1}\log\abs{1-e^{2\pi il\mathfrak z}}$. With $2\zeta(2)\mathfrak y=\pi^2\mathfrak y/3$ and Jacobi's infinite product for $\mathfrak y^{-6}\abs{\mathrm D(\Lambda)}=\abs{\mathrm D(\Z+\mathfrak z\Z)}$~\cite[Ch.~I, \S8]{Silverman1994}, this gives~\eqref{eq:nor-kronecker}.

For a fractional ideal~$\Lambda$, $\zeta_\Lambda(s)$ is $\abs{\calO_K^\times}(\sqrt d/2)^s$ times the partial zeta function of the class of~$\Lambda^{-1}$. So its mean over a uniformly distributed class is $h_K^{-1}\abs{\calO_K^\times}(\sqrt d/2)^s\zeta(s)L(s,\chi_d)$~\cite[Ch.~6]{Davenport1980}, with residue~$\pi$ at $s=1$ by~\eqref{eq:nor-kronecker} and constant term $\pi(\gamma+L'(1,\chi_d)/L(1,\chi_d)+\log(\sqrt d/2))$. Comparing with the mean of~\eqref{eq:nor-kronecker} at $\Lambda_{\boldsymbol\sigma'}$ gives $\E[\log(\covol(\Lambda_{\boldsymbol\sigma'})\abs{\mathrm D(\Lambda_{\boldsymbol\sigma'})}^{1/6}/4\pi^2)]=\ell_d-\log(2\sqrt d)$ by~\eqref{eq:dat-A}. The $\mathrm D(\Lambda_{\boldsymbol\sigma'})$ are the conjugates of the unit $\mathrm D(\Lambda_{\mathrm{id}})$ of~(1), whose product is a unit of~$K$, of modulus one. Hence $\E[\log\abs{\mathrm D(\Lambda_{\boldsymbol\sigma'})}]=0$, $\eta=\log(2\pi^2/\sqrt d)+\ell_d$, and $1/\covol$ is the long-time return density by~\eqref{eq:torus-kernel}.
\end{proof}

\begin{definition}\label{def:nor-theta}
For a lattice $\Lambda\subset\C$ and $z^*\in\frac12\Lambda\setminus\Lambda$, let $\chi=-1$ on $2z^*+2\Lambda$ and $\chi=1$ on the rest of~$\Lambda$. Put $t=\covol(\Lambda)/\pi$ and $W=W_t$. Under $\Prob(\cdot\mid W\in\Lambda)$, $W$ is the winding number of the closed bridge of duration~$t$ on $\C/\Lambda$. The \textbf{reduced theta function} $\theta_{\Lambda,z^*}(z)=\E[\chi(W)e^{\overline Wz/t}\mid W\in\Lambda]/\E[\chi(W)\mid W\in\Lambda]$ is the signed moment generating function of this winding number, normalized to take the value one at~$0$. Equivalently (Lemma~\ref{lem:nor-winding}(2)), if $\Lambda=\omega_1(\Z+\mathfrak z\Z)$, $\mathfrak z=\mathfrak x+i\mathfrak y$, $\mathfrak y>0$, $\xi=z/\omega_1$ and $z^*\equiv\omega_1((\frac12-\epsilon_1)\mathfrak z+\frac12-\epsilon_2)\pmod\Lambda$ with $\epsilon_1,\epsilon_2\in\{0,\frac12\}$,
\begin{equation*}
 \theta_{\Lambda,z^*}(z)=e^{\pi\xi^2/(2\mathfrak y)}\,\theta[\epsilon](\xi)/\theta[\epsilon](0)\,,\qquad\theta[\epsilon](\xi)=\sum_{n\in\Z}e^{\pi i(n+\epsilon_1)^2\mathfrak z+2\pi i(n+\epsilon_1)(\xi+\epsilon_2)}\,.
\end{equation*}
Write $\theta_{\mathrm{hp}}=\theta_{\Lambda_{\mathrm{id}},z_0}$ for the reduced theta function with a zero at the half-period~$z_0$ and $\theta_{\mathrm{hp},\sigma}=\theta_{\Lambda_\sigma,z_{0,\sigma}}$ for its conjugates. Put $C_d=\max_\sigma\sup_{z}e^{-\pi\abs z^2/(2\covol(\Lambda_\sigma))}\abs{\theta_{\mathrm{hp},\sigma}(z)}$, which is finite by Lemma~\ref{lem:nor-winding}(1).
\end{definition}

\begin{lemma}[Theta functions on a torus]\label{lem:nor-trace}
Let $A>0$, $g\ge1$, $H(y,z)=A^{-1}\sum_{i\le g}\bar y_iz_i$ on~$\C^{g}$, $(U_yf)(z)=e^{\pi H(y,z)-\frac\pi2H(y,y)}f(z-y)$, $L\subset\C^{g}$ a lattice with $\im H(L,L)\subset\Z$, $\chi\colon L\to\{\pm1\}$ with $\chi(l+l')=\chi(l)\chi(l')(-1)^{\im H(l,l')}$, $\mathrm{Th}(L,\chi)$ the space of entire~$h$ with $U_lh=\chi(l)h$ for $l\in L$, and $\mathbf z$ a Haar-distributed point of $\C^{g}/L$. (1) For $h,h'\in\mathrm{Th}(L,\chi)$, $\overline{h}\,h'e^{-\pi H(z,z)}$ is $L$-periodic. The formula $\inner{h}{h'}=\E[\overline{h(\mathbf z)}\,h'(\mathbf z)\,e^{-\pi H(\mathbf z,\mathbf z)}]$ defines an inner product. (2) For $w\in\C^{g}$, $\rho_w=\sum_{l\in L}\chi(l)\,U_le^{\pi H(w,\cdot)}$ converges locally uniformly to an element of $\mathrm{Th}(L,\chi)$. It satisfies $\inner{\rho_w}{h}=A^{g}\covol(L)^{-1}h(w)$ for all~$h$. (3) The dimension of $\mathrm{Th}(L,\chi)$ is $\covol(L)/A^{g}$, which is~$1$ if $\im H$ is unimodular on~$L$.
\end{lemma}

\begin{proof}
This is the classical theory~\cite{Mumford1970}, with the integrals over the torus written as means at the Haar-distributed point. Part~(1) follows from $e^{-\frac\pi2H(z,z)}\abs{(U_yf)(z)}=e^{-\frac\pi2H(z-y,z-y)}\abs{f(z-y)}$. In~(2), unfolding the mean (Lemma~\ref{lem:gau-quotient}(1), Proposition~\ref{prop:dict-unfold}(2)) gives an integral over~$\C^{g}$, a Gaussian mean, evaluated by Lemma~\ref{lem:gau-reproducing}. Expanding~$\rho_w$ in an orthonormal basis of $\mathrm{Th}(L,\chi)$ by~(2) shows that the dimension in~(3) is the mean of $A^{-g}\covol(L)\rho_{\mathbf z}(\mathbf z)e^{-\pi H(\mathbf z,\mathbf z)}$. The terms $l\ne0$ of $\rho_{\mathbf z}(\mathbf z)e^{-\pi H(\mathbf z,\mathbf z)}$ are multiples of characters of mean zero (Lemma~\ref{lem:dict-phase}(1)), and $\im H$ has Gram determinant $(\covol(L)/A^{g})^2$ on~$L$.
\end{proof}

\begin{lemma}[Derivatives of theta functions as winding moments]\label{lem:nor-winding}
Let $\Lambda$, $z^*$, $\chi$, $t$, $W$ be as in Definition~\ref{def:nor-theta}, $\theta=\theta_{\Lambda,z^*}$, and $H$, $U_y$ as in Lemma~\ref{lem:nor-trace} for $g=1$ and $A=\covol(\Lambda)$, so that $H(y,z)=\bar yz/\covol(\Lambda)$. (1) The function~$\theta$ is entire and even. It satisfies $\theta(0)=1$. Its zeros are the points of $z^*+\Lambda$, all simple. For $l\in\Lambda$, it satisfies $U_l\theta=\chi(l)\theta$. The function $e^{-\frac\pi2H(z,z)}\abs{\theta(z)}$ is $\Lambda$-periodic. (2) The conditional mean $\E[\chi(W)\mid W\in\Lambda]$ is positive, the two expressions of Definition~\ref{def:nor-theta} agree, and for $y\in\C$ and $n\ge0$, $W$ being under $\Prob(\cdot\mid W\in y+\Lambda)$ the lifted endpoint of the bridge of duration~$t$ on $\C/\Lambda$ from~$0$ to the class of~$y$ (Definition~\ref{def:torus-bridge}),
\begin{equation*}
 \partial^n(U_y\theta)(0)=\frac{p_t^\Lambda(y)}{p_t^\Lambda(0)}\cdot\frac{\E\bigl[\chi(W-y)\,e^{\pi i\im H(y,W)}\,(\overline W/t)^n\bigm|W\in y+\Lambda\bigr]}{\E\bigl[\chi(W)\bigm|W\in\Lambda\bigr]}\,.
\end{equation*}
\end{lemma}

\begin{proof}
For $y\in\C$ let $\Phi_y(z)=\sum_{w\in y+\Lambda}\chi(w-y)e^{\pi i\im H(y,w)}e^{\pi H(w,z)-\frac\pi2H(w,w)}$. As $e^{-\frac\pi2H(w,w)}=2\pi t\,p_t(w)$ and $\pi H(w,z)=\bar wz/t$, the winding formula~\eqref{eq:winding-formula} shows that $\Phi_y(z)$ is $2\pi t\,p_t^\Lambda(y)\,\E[\chi(W-y)e^{\pi i\im H(y,W)}e^{\overline Wz/t}\mid W\in y+\Lambda]$. We may differentiate under~$\E$, as the law of the winding number has Gaussian tails. Writing $w=y+l$, a Cameron--Martin shift of the endpoint, gives $\Phi_y=U_y\Phi_0$. As $\Phi_0$ is the kernel~$\rho_0$ of Lemma~\ref{lem:nor-trace} and $\im H$ is unimodular on~$\Lambda$, $\mathrm{Th}(\Lambda,\chi)$ is a line, on which $\inner{\Phi_0}{h}=h(0)$.

The reflection $h\mapsto h(-\cdot)$ is an involution of this line, as $\chi(-l)=\chi(l)$. As in Lemma~\ref{lem:nor-trace}(3), its trace is the mean of $\rho_{\mathbf z}(-\mathbf z)e^{-\pi H(\mathbf z,\mathbf z)}=\sum_{l\in\Lambda}\chi(l)e^{-\frac\pi2H(2\mathbf z+l,2\mathbf z+l)}$. Since $\chi$ is constant on the classes modulo~$2\Lambda$, this mean unfolds (Lemma~\ref{lem:gau-quotient}(2)) to $2\E[\chi(\mathbf r)]$ for~$\mathbf r$ uniformly distributed on $\Lambda/2\Lambda$, and $2\E[\chi(\mathbf r)]=1$ as $\chi$ is~$-1$ on one class of four. So the line is spanned by an even~$h$. As $\chi(2z^*)=-1$, we have $h(-z^*)=(U_{2z^*}h)(z^*)=-h(z^*)$, so $h(z^*)=0$. The Haar law of $\C/\Lambda$ is invariant under Brownian motion, so the Laplacian of the periodic function $\log\abs{h}-\frac\pi2H(z,z)$ has mass zero on the torus. As this Laplacian is $2\pi$ times the counting measure of the zeros of~$h$ minus $2\pi/\covol(\Lambda)$ times Lebesgue measure, $h$ has one zero modulo~$\Lambda$, the simple zero~$z^*$.

So $h(0)\ne0$, $\Phi_0=\overline{h(0)}\,h/\inner{h}{h}$, and the signed probability of closing is a positive second moment at a Haar-distributed point~$\mathbf z$ of $\C/\Lambda$:
\begin{equation*}
 2\pi t\,p_t^\Lambda(0)\,\E[\chi(W)\mid W\in\Lambda]=\Phi_0(0)=\E\bigl[\abs{\Phi_0(\mathbf z)}^2e^{-\pi H(\mathbf z,\mathbf z)}\bigr]>0\,.
\end{equation*}
Hence $\theta=\Phi_0/\Phi_0(0)$ is a multiple of~$h$, which gives~(1) with Lemma~\ref{lem:nor-trace}(1), and $\partial^n(U_y\theta)(0)=\partial^n\Phi_y(0)/\Phi_0(0)$. The function $e^{\pi\xi^2/(2\mathfrak y)}\theta[\epsilon](\xi)$ lies on the line by its multipliers under $\xi\mapsto\xi+1$, $\xi\mapsto\xi+\mathfrak z$, so it is $\theta[\epsilon](0)\,\theta$. It is not identically zero: the mean over $\xi\in[0,1]$ of the uniformly convergent series $e^{-2\pi i\epsilon_1\xi}\theta[\epsilon](\xi)$ is its term $n=0$, which is $e^{\pi i\epsilon_1^2\mathfrak z+2\pi i\epsilon_1\epsilon_2}\ne0$. Hence $\theta[\epsilon](0)\ne0$.
\end{proof}

\subsection{Weil representation data, levels and measures}\label{subsec:nor-weil}

Put $\jmath=-1/\sqrt{-d}$, so that $\bar\jmath=-\jmath$, $\jmath\calO_K$ is the inverse different of~$K$, and $\tau(\jmath)=i/\sqrt d$ for every chosen embedding~$\tau$. For Hermitian spaces $\mathcal{Y},\mathcal{Y}'$ over~$E$ the symplectic form of Section~\ref{subsec:row-kernel} on $\mathbb W=\Hom_E(\mathcal{Y},\mathcal{Y}')$ is, with adjoints~$\mathsf M^*$,
\begin{equation}\label{eq:nor-symplectic}
 \langle\!\langle\mathsf M,\mathsf M'\rangle\!\rangle=\tr_{E/F}\bigl(\jmath\,\tr(\mathsf M'^*\mathsf M)\bigr)\,.
\end{equation}
Let $\psi_\Q$ be the character of $\Q\backslash\A_\Q$ equal to $e^{-2\pi ix}$ on~$\R$ and $e^{2\pi i\{x\}_p}$ on~$\Q_p$~\cite[\S\S2.2, 3.2, 4.1]{Tate1967}, $\psi_F=\psi_\Q\circ\tr_{F/\Q}$ and $\psi_E=\psi_\Q\circ\tr_{E/\Q}$. Then $\psi_F(\langle\!\langle\mathsf M,\mathsf M'\rangle\!\rangle)=\psi_E(\jmath\tr(\mathsf M'^*\mathsf M))$, and the largest fractional ideal on which $\psi_{E,w}$ is trivial is $\mathfrak D_{E_w}^{-1}$. The Heisenberg group $\mathbb W\times F$ has the product $(\mathsf M,c)(\mathsf M',c')=(\mathsf M+\mathsf M',c+c'+\tfrac12\langle\!\langle\mathsf M,\mathsf M'\rangle\!\rangle)$. For the decomposition $\mathbb W=X\oplus X^\vee$ of Section~\ref{subsec:row-kernel}, it acts on Schwartz functions on $X(\A_F)$ by
\begin{equation}\label{eq:nor-heisenberg}
 \bigl(U(p+p^\vee,c)\phi\bigr)(\xi)=\psi_F\bigl(c+\langle\!\langle\xi,p^\vee\rangle\!\rangle+\tfrac12\langle\!\langle p,p^\vee\rangle\!\rangle\bigr)\,\phi(\xi+p)\,,
\end{equation}
where $p\in X$, $p^\vee\in X^\vee$ and $U(\mathsf M)=U(\mathsf M,0)$. The Weil representation conjugates these operators as recalled in Section~\ref{subsec:row-kernel}. The \textbf{Weyl operator at the finite adeles} associated to $\gamma\in\mathbb W(\A_{F,f})$ is $U_f(\gamma)=U(\gamma)$ on finite vectors, and these operators satisfy $U_f(\gamma)U_f(\gamma')=\psi_F(\tfrac12\langle\!\langle\gamma,\gamma'\rangle\!\rangle)U_f(\gamma+\gamma')$. For $\gamma\in\mathbb W(F)$, the theta distribution $\theta(\phi)=\sum_{\xi\in X(F)}\phi(\xi)$, the winding sum~\eqref{eq:row-winding}, satisfies $\theta(U(\gamma)\phi)=\theta(\phi)$.

\paragraph{Matrix entries and split places.} For $\mathcal{X}=E^n$, $\mathcal{X}'=E^{n'}$ with the forms $\sum_i\bar v_iv'_i$, $\Hom_E(\mathcal{X},\mathcal{X}')$ is the orthogonal sum of $nn'$ lines~$E$, one for each matrix entry, with the form $\tr_{E/F}(\jmath\bar\lambda'\lambda)$ on each line. We use polarizations that are sums over these lines, so that the representations of a definite pair are tensor products indexed by the matrix entries. At a place $v=w\bar w$ of~$F$ split in~$E$, $\U(\mathcal{Y})(F_v)=\GL(\mathcal{Y}_w)$. In the model on $\Hom(\mathcal{Y}_w,\mathcal{Y}'_w)$, with matrices in fixed bases, $n=\dim\mathcal{Y}$ and $n'=\dim\mathcal{Y}'$,
\begin{equation}\label{eq:nor-split}
 \bigl(\omega(u,u')\phi\bigr)(\mathsf M)=\chi_{\mathcal{Y}}(\det u')\,\chi_{\mathcal{Y}'}(\det u)^{-1}\abs{\det u'}_w^{-n/2}\abs{\det u}_w^{n'/2}\,\phi(u'^{-1}\mathsf Mu)\,,
\end{equation}
where $\chi_{\mathcal{Y}}$, $\chi_{\mathcal{Y}'}$ are the components at~$w$ of the splitting characters~\eqref{eq:row-splitting} of $\mathcal{Y}$, $\mathcal{Y}'$: each group acts through the character of the other space, the source group through its inverse. In the $j$-th pair of the tower each space, of dimension~$n$, has the splitting character $\upsilon^{2\lfloor n/2\rfloor-n}(\mu^0_{j+1}\vartheta^{j+1})^{\mathrm{BC}}$ (Section~\ref{subsec:row-theta}).

\paragraph{Self-dual lattices and vacuum vectors.} Put $c_K=(1+\sqrt{-d})/2$. Each prime $\ell\mid N_1$ splits in~$K$ (Section~\ref{subsec:dat-parameters}) and divides $c_K\bar c_K=(1+d)/4$, as $d+1\equiv M/2\pmod M$ and $16\mid M$. Since $c_K+\bar c_K=1$, $c_K$ lies in exactly one prime of~$K$ above~$\ell$. Let $\alpha_E$ be the finite idele with component $1/\Phi'_{N_1}(\zeta_{N_1})$ at the places of~$E$ above the primes of~$K$ containing~$c_K$, and~$1$ elsewhere. As $\mathfrak D_{E/K}=(\Phi'_{N_1}(\zeta_{N_1}))$ ($\calO_E=\calO_K[\zeta_{N_1}]$) is stable under conjugation and $\mathfrak D_E=\mathfrak D_{E/K}\mathfrak D_K$ is generated by the purely imaginary~$\varpi_E$ of~\eqref{eq:dat-different},
\begin{equation}\label{eq:nor-alpha}
 (\alpha_E\bar\alpha_E)=\mathfrak D_{E/K}^{-1}\,,\qquad(\jmath\alpha_E\bar\alpha_E)=\mathfrak D_E^{-1}\,,\qquad\mathfrak a_E:=E\cap\alpha_E\widehat\calO_E\supset\calO_E\,.
\end{equation}
A \textbf{lattice} of~$\mathcal{Y}$ is an open compact $\widehat\calO_E$-submodule of $\mathcal{Y}\otimes_E\A_{E,f}$, \textbf{unimodular} if it is self-dual for the Hermitian form. For unimodular lattices $\Lambda_1$ of~$\mathcal{Y}$ and $\Lambda_2$ of~$\mathcal{Y}'$, $\mathbb L=\alpha_E\Hom(\Lambda_1,\Lambda_2)$ is self-dual for $\psi_F(\langle\!\langle\cdot,\cdot\rangle\!\rangle)$ by~\eqref{eq:nor-alpha}. The function $\epsilon_{\mathbb L}(l)=\psi_F(\tfrac12\tr(l^*l))$ on~$\mathbb L$ is trivial away from~$2$, and it satisfies $\epsilon_{\mathbb L}(l)\epsilon_{\mathbb L}(l')=\psi_F(\tfrac12\langle\!\langle l,l'\rangle\!\rangle)\epsilon_{\mathbb L}(l+l')$, as $\tfrac12(1-\jmath)=c_K/\sqrt{-d}$ and $\tr(l^*l')\in\mathfrak D_{E/K}^{-1}$. The~$\phi$ with $U_f(l)\phi=\epsilon_{\mathbb L}(l)\phi$ for $l\in\mathbb L$ form the image of $\Pi_{\mathbb L}=\E[\epsilon_{\mathbb L}(\mathbf l)^{-1}U_f(\mathbf l)]$, where $\mathbf l$ is Haar-distributed on~$\mathbb L$ (Lemma~\ref{lem:gau-uniform}(2)), and this image is a line~\cite{Weil1964}. At a place not above~$2$ where $\mathbb L=(\mathbb L\cap X)\oplus(\mathbb L\cap X^\vee)$, let $\mathbf p$ be the component of~$\mathbf l$ in~$X$. Given~$\mathbf p$, the character $\psi_F(\langle\!\langle\xi+\mathbf p/2,\cdot\rangle\!\rangle)$ has mean zero at the other component unless $\xi\in\mathbb L\cap X$ (Lemma~\ref{lem:dict-phase}(1)), so the local factor of~$\Pi_{\mathbb L}$ is $\phi\mapsto\E[\phi(\mathbf p)]\ind_{\mathbb L\cap X}$. The vector of the line equal to $\ind_{\mathbb L\cap X}$ at these places, and to fixed local vectors at the others, is the vacuum vector of~$\mathbb L$. At a split place above~$2$ the fixed vector is again $\ind_{\mathbb L\cap X}$, for $X=\Hom(\mathcal{Y}_w,\mathcal{Y}'_w)$: it lies on the line by~\eqref{eq:nor-heisenberg}, as $\tr(l^*l)=0$ on $\mathbb L\cap X$ and on $\mathbb L\cap X^\vee$. For a definite pair it is the tensor power of a single vacuum vector~$\varphi_{\mathrm{vac}}$ of the lattice $\alpha_E\widehat\calO_E$ for one matrix entry.

\paragraph{Stabilizers of the vacuum vectors.} Let $v$ be a finite place of~$F$ at which the splitting characters of~$\mathcal{Y}$ and~$\mathcal{Y}'$ are unramified, and let $\Lambda_1$, $\Lambda_2$ be unimodular. Then the stabilizers of~$\Lambda_1$ in $\U(\mathcal{Y})(F_v)$ and of~$\Lambda_2$ in $\U(\mathcal{Y}')(F_v)$ fix the vacuum vector of~$\mathbb L$ at~$v$. At a split place $v=w\bar w$ this follows from~\eqref{eq:nor-split}. There the vacuum vector is the indicator of $\alpha_E\Hom(\Lambda_{1,w},\Lambda_{2,w})$, which the substitution preserves, and the determinants are units. Let $v$ be inert, with the place~$w$ of~$E$ above it. Then $E_w/F_v$ is unramified (Lemma~\ref{lem:tr-unramified}) and the residue characteristic is odd, as the places above~$2$ split. Also $\alpha_E$ is~$1$ at~$w$, as its other components sit at places above primes of~$K$ that differ from their conjugates. The stabilizers preserve $\mathbb L$ and~$\epsilon_{\mathbb L}$, hence the vacuum line, and act on it by characters. The character of the stabilizer of~$\Lambda_1$ is trivial on the elements of determinant one~\cite[\S3.3, case~(ii) and Proposition]{Pan2001}, so it is $\nu_1\circ\det$ for a character~$\nu_1$ of the compact group $\U(1)(F_v)$. To find~$\nu_1$, take orthonormal bases $(e_i)$ of~$\Lambda_1$ and $(e'_j)$ of~$\Lambda_2$~\cite{Jacobowitz1962}. The splittings are compatible with orthogonal sums~\cite{Kudla1994}, and the vacuum vector of~$\mathbb L$ is the product of the vacuum vectors of the lattices $\Hom(\calO_we_i,\calO_we'_j)$. Hence $\nu_1$ is the product over~$j$ of the characters by which $\U(Ee_1)(F_v)=\U(1)(F_v)$ acts on the vacuum vectors of the pairs of lines $(Ee_1,Ee'_j)$. Here each line $Ee'_j$ carries the unramified character~$\chi$ of~$E_w^\times$ that restricts to~$\varepsilon_{E/F}$ on~$F_v^\times$, as the product of these is the splitting character of~$\mathcal{Y}'$ at~$w$. In the notation of~\cite[\S\S5.2, 6.1]{Pan2001}, take a trace-zero unit~$\delta$ generating~$E_w/F_v$. Write $r,r'$ for the values of the Hermitian and skew-Hermitian forms on the chosen generators. The scalar $\rho$ defined by $\delta\rho=rr'$ has valuation congruent to that of~$\jmath$ modulo~$2$, since a change of basis contributes a norm. By~\eqref{eq:nor-alpha} and unramifiedness, $\jmath$ generates the extension of the inverse different of~$F_v$, so this valuation has the parity of the conductor exponent of~$\psi_F$. Thus the even case of Pan's Lemma~6.1 applies. For $z\in\U(1)(F_v)$ with $z\not\equiv1$ modulo~$w$, the element $(z+\bar z)/2$ is also distinct from~$1$ modulo~$w$, since $z+\bar z-2=(z-1)^2/z$. The character on the vacuum vector is therefore $\chi((z-1)\delta)$. This value is~$1$, as $z-1$ is then a unit. These~$z$ generate $\U(1)(F_v)$, so $\nu_1$ is trivial. The same argument applies to the stabilizer of~$\Lambda_2$.

\begin{definition}\label{def:nor-levels}
Fix a twist~$\vartheta$ (Definition~\ref{def:row-twist}).
(1) (Levels.) The group $\mathsf K_j\subset\U(\mathcal{X}_j)(\A_{F,f})$ consists of the elements stabilizing $\widehat\calO_E^{\,\dim\mathcal{X}_j}$, congruent to~$1$ modulo~$w$ at each $w\in\Sigma_{01}$, and fixing the last coordinate functional modulo~$w$ at each $w\in\Sigma_N$. The group $\mathsf K_0$ is the level of the columns. For $j<m$ let $e_0,\dots,e_{m-2-j}$ be the standard basis of~$\mathbb S_{m-1-j}$, and let $z$ be its middle vector if $m-1-j$ is odd. Let $\beta_{01}$ be the finite idele equal to~$\bar\pi_{01}$ on~$\Sigma_{01}$ and~$1$ elsewhere, and put $\alpha'=\alpha_E/\bar\beta_{01}$ and $\tilde u_j=(\alpha'/\bar\alpha')^{\lceil(m-j)/2\rceil}$. The lattice~$\Lambda^{\mathcal{Y}}_j$ has the ordered basis: for even~$m-1-j$, the standard basis of~$\mathcal{X}_j$, then $\tilde u_j\alpha'^{-1}e_i$ ($i<(m-1-j)/2$) and $\tilde u_j\bar\alpha'e_i$ ($i\ge(m-1-j)/2$); for odd~$m-1-j$, the standard basis of~$\mathcal{X}_j$ with its last vector~$\mathsf e_{\dim\mathcal{X}_j}$ replaced by $\mathsf e_{\dim\mathcal{X}_j}/\bar\pi_N+\tilde u_jz/N$, then $\tilde u_je_i$ ($i<m-1-j$). Let $\Lambda^{\mathcal{Y}}_m=\widehat\calO_E^{\,n_m-1}$. These are the lattices of Section~\ref{subsec:row-theta}, which define $\mathsf K^{\mathcal{Y}}_j$, $\mathsf J_j$ and~$c_j$. The level of the rows is $\mathsf K^1=\mathsf J_0$ for $\vartheta=1$, so $\mathsf K^{\mathcal{Y}}_0/\mathsf K^1=G$. The intersection $\mathsf K^1\cap\U(\mathcal{X}_0)(\A_{F,f})$ is~$\mathsf K_0$. Indeed, at $w\in\Sigma_N$ an element of $\U(\mathcal{X}_0)$ preserves $\Lambda^{\mathcal{Y}}_0$ exactly when it is integral at~$w$ with last row congruent to that of the identity modulo~$w$ (the condition at~$\bar w$ follows by unimodularity). Away from~$N$ the lattice is the sum of $\widehat\calO_E^{\,k}$ and its intersection with the summand~$\mathbb S_{m-1}$.
(2) (Measures.) The groups $\mathsf K^{\mathcal{Y}}_j$ and $\mathsf K_j$ have volume one. At a real place the Haar measure of $\U(\mathcal{Y}_j)(F_v)$ gives the discrete series with Harish-Chandra parameter $(\lambda_1,\dots,\lambda_n)$ the formal degree $\prod_{i<i'}\abs{\lambda_i-\lambda_{i'}}/(i'-i)$~\cite{HarishChandra1966}, and $[\U(\mathcal{Y}_j)]$ has the quotient measure. Compact quotients of unipotent groups and of vector spaces over~$F$ have mass one, $\mathbb W(F_v)$ carries the measure self-dual for $\psi_F(\langle\!\langle\cdot,\cdot\rangle\!\rangle)$, and $X(F_v)$, $X^\vee(F_v)$ carry measures dual to each other. The inner product~\eqref{eq:row-metric} of~$\mathcal{H}_\vartheta$ is $[\mathsf K^{\mathcal{Y}}_m:\mathsf J_m^\flat]$ times the integral of $\inner{\phi}{\phi'}_{V_{\kappa_m}}$ for the measure giving $\mathsf K^{\mathcal{Y}}_m$ volume one.
(3) (Schwartz functions.) For $j<m$, the Schwartz function of the pair $(\mathcal{Y}_j,\mathcal{Y}_{j+1})$ is $\varphi_j=\bigotimes_v\varphi_{j,v}$. At a real place~$\tau$, $\varphi_{j,\tau}$ is, in the Fock model, the joint harmonic specified in Section~\ref{subsec:fc-real} for the lowest $K$-types of $\pi_{j,\tau}$ and $\pi_{j+1,\tau}$ of Lemma~\ref{lem:fc-theta-real}(2), unique up to a scalar, which we fix. Below $w\in\Sigma_{01}\cup Q_\vartheta$ it is the indicator, in the model on $\Hom(\mathcal{Y}_{j,w},\mathcal{Y}_{j+1,w})$ with matrices in the bases of~(1), of the integral matrices congruent modulo~$w$ to the block inclusion $\bigl(\begin{smallmatrix}1\\0\end{smallmatrix}\bigr)$. This inclusion sends the $i$-th basis vector of $\Lambda^{\mathcal{Y}}_j$ to the $i$-th of $\Lambda^{\mathcal{Y}}_{j+1}$ ($i\le\dim\mathcal{Y}_j$), which is a standard basis vector of~$\mathcal{X}_{j+1}$ as $n_{j+1}>\dim\mathcal{Y}_j$. So the composed inclusions identify $\mathcal{Y}_0$ with the span of the first~$r$ basis vectors of each~$\mathcal{Y}_j$, and the images of $\mathcal{Y}_0,\dots,\mathcal{Y}_{m-1}$ in~$\mathcal{Y}_m$ form the coordinate flag of $\mathsf J_m^\flat$ in~\eqref{eq:row-metric}. At the other finite places $\varphi_{j,v}$ is the vacuum vector of $\alpha_E\Hom(\Lambda^{\mathcal{Y}}_j,\Lambda^{\mathcal{Y}}_{j+1})$.
\end{definition}

The $\Lambda^{\mathcal{Y}}_j$ are unimodular: paired basis vectors in the~$\mathbb S_{m-1-j}$ summand pair to $\bar{\tilde u}_j\tilde u_j=1$, and for odd~$m-1-j$ the replaced vector is isotropic and pairs to~$-1$ with~$\tilde u_jz$. With these measures a theta lift of Section~\ref{sec:rows} is the mass of the quotient times the mean at a Haar-distributed point (Lemma~\ref{lem:gau-quotient}(1)). On $\U(\mathcal{X}_j)(F)\backslash\U(\mathcal{X}_j)(\A_{F,f})$ the double coset of~$y_c$ under an open $\mathsf K'\subset\mathsf K_j$ has mass $\vol(\mathsf K')/\abs{\Gamma'_c}$, where $\Gamma'_c=\U(\mathcal{X}_j)(F)\cap y_c\mathsf K'y_c^{-1}$. So a Haar-distributed point lies in it with probability proportional to $1/\abs{\Gamma'_c}$, which gives the class sums~\eqref{eq:row-class-sum}.

\subsection{The vacuum scalar and the derivative scale}\label{subsec:nor-vacuum}

For $l\in E\otimes_\Q\R$ let $\underline l=(\tau(l))_{\tau\in\mathcal{P}}\in\C^{\mathcal{P}}$, $\tau$ also denoting the chosen embedding, $\tau(\zeta_{N_1})=e^{2\pi i\tau/N_1}$. At the real places each of these lines is realized in the Fock model of Section~\ref{subsec:row-kernel} on~$\C^{\mathcal{P}}$, where $U(l)$ acts by $\mathsf P\mapsto e^{\bar{\xi}\cdot Z-\abs{\xi}^2/2}\mathsf P(Z-\xi)$ with $\xi=(2\pi/\sqrt d)^{1/2}\,\overline{\underline l}$. This is a model of~\eqref{eq:nor-heisenberg}, as $\im(\bar{\xi}\cdot\xi')=-\pi\tr_{F/\Q}\langle\!\langle l,l'\rangle\!\rangle$. For a finite vector~$v$ of this line let $H_v(w)=\sum_\alpha\theta(Z^\alpha\otimes v)w^\alpha/\alpha!$, the function~\eqref{eq:row-generating} at all real places, and $v^\sharp(z)=H_v((2\pi/\sqrt d)^{1/2}z/\Omega_0)$ in the variable~$z$ on the universal cover of the period torus. Let $H_{\mathcal{P}}(y,z)=\sum_\tau\bar y_\tau z_\tau/\covol(\Lambda_{\mathrm{id}})$, and $U_y$ be as in Lemma~\ref{lem:nor-trace} with $g=n_F$ and $H=H_{\mathcal{P}}$. The invariance of~$\theta$ under $U(\gamma_0)$, applied to exponentials, gives
\begin{equation}\label{eq:nor-translate}
 (U_f(\gamma_0)v)^\sharp=U_{\Omega_0\underline{\gamma_0}}\,v^\sharp\qquad(\gamma_0\in E)\,:
\end{equation}
a rational finite translation moves the endpoint class of the corresponding bridge by $\Omega_0\underline{\gamma_0}$. If $v$ is an eigenvector, with roots of unity as eigenvalues, of the translations by an open subgroup~$\mathbb L'$, and $\gamma-\gamma_0\in\mathbb L'$ with $\gamma_0\in E$, then $U_f(\gamma)v$ is a root of unity times $U_f(\gamma_0)v$: finite translates are torsion translates.

Put $\Lambda_0=\{\Omega_0\underline l:l\in\mathfrak a_E\}$, $\Lambda'=2N_1\Lambda_0$ and $v_{\mathrm{vac}}=\varphi_{\mathrm{vac}}^\sharp$, which is nonzero. Then $U_uv_{\mathrm{vac}}=\epsilon_{\mathrm{vac}}(u)v_{\mathrm{vac}}$, with $\epsilon_{\mathrm{vac}}(\Omega_0\underline l)=\epsilon_{\mathbb L}(l)=\pm1$ for $\mathbb L=\alpha_E\widehat\calO_E$. The function $\epsilon_{\mathrm{vac}}$ is multiplicative as in Lemma~\ref{lem:nor-trace}, by the cocycle $U_uU_{u'}=e^{\pi i\im H_{\mathcal{P}}(u,u')}U_{u+u'}$. As $\im H_{\mathcal{P}}(\Omega_0\underline l,\Omega_0\underline{l'})=\tr_{E/\Q}(\bar ll'/\sqrt{-d})$ is unimodular on~$\mathfrak a_E$ by~\eqref{eq:nor-alpha}, $\mathrm{Th}(\Lambda_0,\epsilon_{\mathrm{vac}})=\C v_{\mathrm{vac}}$ (Lemma~\ref{lem:nor-trace}(3)). Let $\mathrm{Th}(\Lambda')=\mathrm{Th}(\Lambda',1)$, admissible as $\im H_{\mathcal{P}}(\Lambda',\Lambda')\subset2\Z$. For $c\in\Z/N_1\Z$ let $\ell_c(z)=N_1^{-1}\sum_\tau e^{-2\pi ic\tau/N_1}z_\tau$, and put
\begin{equation}\label{eq:nor-frame}
 \theta_{\mathrm{fr}}(z)=\prod_{c\in\Z/N_1\Z}\theta_{\mathrm{hp}}\bigl(\ell_c(z)\bigr)^{N_1}\,,
\end{equation}
the signed moment generating function, at the forms~$\ell_c$, of the winding number of a closed bridge on $(\C/\Lambda_{\mathrm{id}})^{N_1^2}$. The coordinates of this bridge are independent bridges on $\C/\Lambda_{\mathrm{id}}$, as the density and the law~\eqref{eq:winding-law} factor. As $\E[e^{2\pi i\mathbf c(\tau-\tau')/N_1}]=\ind_{\tau=\tau'}$ for~$\mathbf c$ uniformly distributed on $\Z/N_1\Z$ (Lemma~\ref{lem:dict-phase}(1)), we have $N_1\sum_c\overline{\ell_c(y)}\ell_c(z)=\sum_\tau\bar y_\tau z_\tau$, so $U_y\theta_{\mathrm{fr}}=\prod_c(U_{\ell_c(y)}\theta_{\mathrm{hp}})(\ell_c(\cdot))^{N_1}$. For $y\in\Q\Lambda_0$ this is the generating function of a bridge to a torsion class, as $\ell_c(\Lambda_0)\subset N_1^{-1}\Lambda_{\mathrm{id}}$ by $\ell_c(\Omega_0\underline l)=\Omega_0\tr_{E/K}(\zeta_{N_1}^{-c}l)/N_1$ and $\mathfrak a_E\subset\mathfrak D_{E/K}^{-1}$. A finite family of linear forms~$\ell_i$ in the~$z_\tau$ with $\sum_i\overline{\ell_i(y)}\ell_i(z)=\sum_\tau\bar y_\tau z_\tau$ is a \textbf{Parseval frame}. The forms~$\ell_c$, each taken $N_1$ times, form a Parseval frame.

\begin{lemma}[Vacuum scalar]\label{lem:nor-vacuum}
(1) The functions $\theta_{\mathrm{fr}}$ and $v_{\mathrm{vac}}$ lie in $\mathrm{Th}(\Lambda')$, and $\theta_{\mathrm{fr}}(0)=1$. (2) There are $\tilde y\in(2N_1)^{-1}\Lambda_0$ and $c_{\mathrm{vac}}\in\C^\times$, depending only on $d$ and~$N_1$, such that with $\theta'_{\mathrm{fr}}=U_{\tilde y}\theta_{\mathrm{fr}}$
\begin{equation}\label{eq:nor-vacuum}
 c_{\mathrm{vac}}\,v_{\mathrm{vac}}=\sum_{u\in\Lambda_0/\Lambda'}\epsilon_{\mathrm{vac}}(u)\,U_u\theta'_{\mathrm{fr}}\,.
\end{equation}
(3) For $\gamma\in E\otimes\A_{F,f}$ and $\sigma\in\Aut(\C)$, $\sigma\bigl((U_f(\gamma)c_{\mathrm{vac}}\varphi_{\mathrm{vac}})^\sharp(0)\bigr)$ is an algebraic integer of absolute value at most $(2N_1)^{2n_F}C_d^{N_1^2}\le\exp(O_d(N_1^2))$. For $l$ matrix entries the same holds for $(c_{\mathrm{vac}}\varphi_{\mathrm{vac}})^{\otimes l}$, with the $l$-th power of the bound.
\end{lemma}

\begin{proof}
(1) For $\lambda\in\Lambda'$ each $\ell_c(\lambda)$ lies in $2\Lambda_{\mathrm{id}}$, where $\chi=1$, and $\epsilon_{\mathrm{vac}}(2u)=1$. (2) The $\tilde U_u=\epsilon_{\mathrm{vac}}(u)U_u$ form a representation of $\Lambda_0/\Lambda'$ on $\mathrm{Th}(\Lambda')$, unitary as $\mathbf z-u$ is again Haar-distributed, with invariant vectors $\C v_{\mathrm{vac}}$. Hence, for~$\mathbf u$ uniformly distributed on $\Lambda_0/\Lambda'$, $\E[\tilde U_{\mathbf u}]$ is the projection onto $\C v_{\mathrm{vac}}$ (Lemma~\ref{lem:gau-uniform}(2)). For $\tilde y\in(2N_1)^{-1}\Lambda_0$, $U_{\tilde y}$ preserves $\mathrm{Th}(\Lambda')$ and $\tilde U_uU_{\tilde y}=\psi_{\tilde y}(u)U_{\tilde y}\tilde U_u$ with $\psi_{\tilde y}(u)=e^{2\pi i\im H_{\mathcal{P}}(u,\tilde y)}$. By unimodularity these~$\psi_{\tilde y}$ are all the characters of $\Lambda_0/\Lambda'$. The means $\E[\overline{\psi(\mathbf u)}\tilde U_{\mathbf u}\theta_{\mathrm{fr}}]=U_{\tilde y}^{-1}\E[\tilde U_{\mathbf u}U_{\tilde y}\theta_{\mathrm{fr}}]$, where $\psi_{\tilde y}=\bar\psi$, add up to $\theta_{\mathrm{fr}}\ne0$ (Lemma~\ref{lem:dict-phase}(1)). So for some~$\tilde y$ the right-hand side of~\eqref{eq:nor-vacuum}, which is $\abs{\Lambda_0/\Lambda'}\,\E[\tilde U_{\mathbf u}\theta'_{\mathrm{fr}}]$, is a nonzero multiple of~$v_{\mathrm{vac}}$. (3) By~\eqref{eq:nor-translate}, \eqref{eq:nor-vacuum} and the cocycle, the value is a sum of $(2N_1)^{2n_F}$ roots of unity times products $\prod_c(U_{\ell_c(y')}\theta_{\mathrm{hp}})(0)^{N_1}$ at torsion points $\ell_c(y')$. These factors are algebraic integers (Lemma~\ref{lem:chs-torsion} with $q=1$, derivative order zero). By Lemma~\ref{lem:siz-conjugate}(1), each conjugate of such a factor by $\sigma\in\Aut(\C/K)$ is a root of unity times some $(U_{y''}\theta_{\mathrm{hp},\sigma})(0)$, whose absolute value is $e^{-\pi\abs{y''}^2/(2\covol(\Lambda_\sigma))}\abs{\theta_{\mathrm{hp},\sigma}(-y'')}\le C_d$. For the other~$\sigma$ compose with complex conjugation, and use $n_F\le N_1$.
\end{proof}

\begin{lemma}[Derivative scale]\label{lem:nor-scale}
Let $\upsilon$ be the Hecke character of Lemma~\ref{lem:row-splitting} and $\norm\cdot$ the norm of finite ideles. Let $\varsigma_0$ be an $n_F$-th root of $\upsilon(\alpha_E)^{-1}\norm{\alpha_E}^{1/2}$, and put $\varsigma_1=\varsigma_0/\mathfrak u$, $\varsigma=\varsigma_1(2\pi/\sqrt d)^{1/2}/\Omega_0$ and $\varsigma_{\mathrm F}=\bar\pi_{01}\varsigma$, so that $H_v(\varsigma_{\mathrm F}Z)=v^\sharp(\bar\pi_{01}\varsigma_1Z)$. Then $\varsigma_0$ is algebraic and a unit away from~$N_1$, and $\abs{\sigma(\bar\pi_{01}\varsigma_1)}^2=e^{\lambda_E-\ell_d}\,t_\sigma$ for $\sigma\in\Aut(\C/K)$, where $t_\sigma=\covol(\Lambda_\sigma)/\pi$ is the duration of the bridges on $\C/\Lambda_\sigma$.
\end{lemma}

\begin{proof}
Write $\alpha_E^{h_E}=c_\alpha u_\alpha$, $h_E$ the class number, $c_\alpha\in E^\times$, $u_\alpha\in\widehat\calO_E^\times$. As $\upsilon$ is trivial on~$E^\times$ and is $z\mapsto z/\abs z$ at each~$\tau$, and $\norm{c_\alpha}=\prod_\tau\abs{\tau(c_\alpha)}^{-2}$, $\varsigma_0^{n_Fh_E}=\upsilon(u_\alpha)^{-1}\prod_\tau\overline{\tau(c_\alpha)}^{\,-1}$, with $\upsilon(u_\alpha)$ a root of unity. So $\varsigma_0$ is algebraic and a unit away from~$N_1$, and, the $\sigma\circ\bar\tau$ being again the conjugates of the chosen embeddings, $\abs{\sigma\varsigma_0}^{2n_F}=\Nm((\alpha_E)^{-1})=\Nm(\mathfrak D_{E/K})^{1/2}=(\mathrm{rd}_E/\sqrt d)^{n_F}$ by~\eqref{eq:nor-alpha}, that is $\abs{\sigma\varsigma_0}^2=\mathrm{rd}_E/\sqrt d$. With $\abs{\sigma\bar\pi_{01}}^2=p_0p_1$, Lemma~\ref{lem:nor-period}(2) gives $\pi\abs{\sigma(\bar\pi_{01}\varsigma_1)}^2/\covol(\Lambda_\sigma)=p_0p_1\mathrm{rd}_E\,e^{-\ell_d}/(2\pi)=e^{\lambda_E-\ell_d}$.
\end{proof}

\subsection{The definite chain, its coefficients and Schur derivatives}\label{subsec:nor-chain}

Let $\kappa$ be a Young diagram with at most~$n$ rows. For $z\in M_{n'\times n}(\C)$, the map $S_\kappa(z)\colon S_\kappa(\C^n)\to S_\kappa(\C^{n'})$ is given by the Schur functor, with entries $S_{\kappa,ab}$ in bases of the lattices $V_\kappa(\Z)$ of~\eqref{eq:row-lattice}, and $S_\kappa(\partial)$ is the matrix of differential operators. We write $V_\lambda$ for the irreducible representation of $\U(n)$ of highest weight~$\lambda$, a dominant integral weight in~$\Z^n$, and embed $\U(n-1)$ in $\U(n)$ by $\mathsf k\mapsto\diag(\mathsf k,1)$. Let $X=(X_{il})$ be an $n\times n$ matrix of variables. A \textbf{flag minor} of height~$q$ is a minor of~$X$ in the columns $1,\dots,q$. A product of flag minors has \textbf{shape}~$\kappa$ if $\kappa_q-\kappa_{q+1}$ of its factors have height~$q$ for each~$q$ ($\kappa_{n+1}=0$), and $V_\kappa$ is the span of these products (Section~\ref{subsec:row-tower}). The \textbf{standard monomial} of a semistandard tableau~$\mathsf t$ of shape~$\kappa$ is the product, over the columns of~$\mathsf t$, of the flag minors whose rows are the entries of the column.

\begin{lemma}[Tableaux]\label{inp:nor-gl}
(1) For $n\ge2$ and a dominant integral weight~$\lambda$ of $\U(n)$, the restriction of~$V_\lambda$ to $\U(n-1)$ is the sum, each with multiplicity one, of the~$V_{\lambda'}$ with $\lambda_i\ge\lambda'_i\ge\lambda_{i+1}$ for $i<n$. (2) For the lexicographic order of monomials in which $X_{11}>X_{12}>\dots>X_{1n}>X_{21}>\dots>X_{nn}$, the standard monomials of shape~$\kappa$ have distinct leading monomials, each with coefficient one. Hence their images over any field are linearly independent. A polynomial of~$V_\kappa$ with integer coefficients is an integral combination of standard monomials.
\end{lemma}

\begin{proof}
(1) is the branching rule~\cite[\S25.3]{FultonHarris1991}. The multiplicity of an irreducible~$\pi$ is the mean, at a Haar-distributed point~$\mathbf g$ of $\U(n-1)$, of $\overline{\tr\pi(\mathbf g)}\,\tr V_\lambda(\diag(\mathbf g,1))$ (Lemma~\ref{lem:gau-uniform}(3)), and it is found by erasing the entries~$n$ of the semistandard tableaux that give the character~\cite[Theorem~6.3 and Appendix~A]{FultonHarris1991}. (2) is standard monomial theory~\cite{DeConciniEisenbudProcesi1980}, the leading term of a minor being its diagonal term.
\end{proof}

\begin{lemma}[Schur derivatives]\label{lem:nor-schur}
For $j<m$ and $\tau\in\mathcal{P}$ let $\kappa_{j,\tau}$ have $a\ind_{\mathcal{T}}(\tau)$ columns of height one, $u_\tau+2r^8-\lfloor n_1/2\rfloor$ of height~$k$, and $2r^8-t_r-1$ of height~$n_i$ for each $1\le i\le j$. Put $S_{\kappa_j}=\bigotimes_\tau S_{\kappa_{j,\tau}}$. (1) The size of~$\kappa_{j,\tau}$ is $\abs{\kappa_{j,\tau}}=a\ind_{\mathcal{T}}(\tau)+k(u_\tau+2r^8-\lfloor n_1/2\rfloor)+(2r^8-t_r-1)\sum_{i=1}^jn_i$. (2) The entries of $S_{\kappa_j}$ are polynomials with integer coefficients whose monomials have degree $\abs{\kappa_{j,\tau}}$ in the variables at~$\tau$. (3) For a formal power series~$\Theta$ and a polynomial~$\mathsf P$, $\mathsf P(\partial)\Theta(0)=\sum_\alpha[Z^\alpha]\mathsf P\cdot\E\abs{Z^\alpha}^2\cdot[Z^\alpha]\Theta$, which is $\E[\Theta(Z)\mathsf P(\overline Z)]$ if $\Theta$ is entire with $e^{-\abs Z^2/2}\abs\Theta$ bounded. Consequently, for integral~$\mathsf P$, a lower bound for the valuations of the $\alpha!\,[Z^\alpha]\Theta$ at the monomials of~$\mathsf P$ bounds that of $\mathsf P(\partial)\Theta(0)$.
\end{lemma}

\begin{proof}
(1) The column heights are $1$, $k$, $n_1,\dots,n_j$. (2) The lattice $V_\kappa(\Z)$ is dual to the span of the standard monomials~\eqref{eq:row-lattice}, $S_\kappa(z)^*=S_\kappa(z^*)$, and by Cauchy--Binet the coefficient of each monomial in~$\bar z$ in the image under $S_\kappa(z^*)$ of a product of flag minors of shape~$\kappa$ is an integral polynomial of~$V_\kappa$, hence an integral combination of standard monomials (Lemma~\ref{inp:nor-gl}(2)). (3) Taylor expansion, $\alpha!=\E\abs{Z^\alpha}^2$~\eqref{eq:gau-monomials}, Lemma~\ref{lem:gau-reproducing} (the uniform arguments of the coordinates of~$Z$ select the Taylor terms) and the ultrametric inequality.
\end{proof}

For a diagram~$\kappa$ let $\kappa(n)$ be its number of columns of height~$n$, and for $j<m$ let $\kappa^\circ_{j,\tau}$ be $\kappa_{j,\tau}$ without its columns of height $\dim\mathcal{X}_j$. Put
\begin{equation}\label{eq:nor-exponents}
 e_{j,\tau}=\Bigl\lfloor\frac{n_{j+1}}2\Bigr\rfloor-w_{j+1}(\tau)+\kappa_{j,\tau}(\dim\mathcal{X}_j)=\begin{cases}0&(j=0)\,,\\ \lfloor\dim\mathcal{X}_{j-1}/2\rfloor-w_j(\tau)&(1\le j<m)\,,\end{cases}
\end{equation}
and $e_{m,\tau}=\lfloor n_{m-1}/2\rfloor-w_m(\tau)$. The two expressions agree as $\kappa_{0,\tau}(k)=w_1(\tau)-\lfloor n_1/2\rfloor$, $n_{j+1}=\dim\mathcal{X}_{j-1}+2(t_r+1)$ and $w_{j+1}(\tau)=w_j(\tau)+2r^8$. All $\dim\mathcal{X}_j$ are even, $k$ and $t_r+1$ being even. As columns of full height contribute determinants, $S_{\kappa_{j,\tau}}\otimes{\det}^{\lfloor n_{j+1}/2\rfloor-w_{j+1}(\tau)}=S_{\kappa^\circ_{j,\tau}}\otimes{\det}^{e_{j,\tau}}$ on $\U(\dim\mathcal{X}_j)$. For $j=0$ this is the weight of the columns, $\Sym^a$ at $\tau\in\mathcal{T}$ and trivial at the other~$\tau$. Let $c_{\mathrm{kp}}=r^8-(t_r+1)/2$ and $V_\tau=S_{\kappa_{m-1,\tau}}(\C^{n_m})\otimes{\det}^{e_{m,\tau}}$, a representation of $\U(n_m)$.

\begin{lemma}[Restriction of the weight at the last step]\label{lem:nor-terminal}
Let $\tau\in\mathcal{P}$. (1) The restriction of~$V_\tau$ to $\U(n_m-1)$ contains exactly once the representation~$V'_\tau$ whose diagram, before the factor ${\det}^{e_{m,\tau}}$, keeps $c_{\mathrm{kp}}$ of the columns of each height $k,n_1,\dots,n_{m-1}$ of~$\kappa_{m-1,\tau}$ and removes the last box of every other column. (2) The highest weight of~$V'_\tau$ plus $(n_m/2-i)_{1\le i<n_m}$ is the parameter of~$\pi_{m,\tau}$ in Lemma~\ref{lem:fc-theta-real}(2), so $V'_\tau\simeq\pi_{m,\tau}$ is the weight~$\kappa_m$ of~$\mathcal{H}_\vartheta$ at~$\tau$. (3) For an integer $e\ne e_{m,\tau}$, the restriction of $S_{\kappa_{m-1,\tau}}(\C^{n_m})\otimes{\det}^{e}$ to $\U(n_m-1)$ does not contain~$V'_\tau$.
\end{lemma}

\begin{proof}
Let $\lambda$ be the highest weight of~$V_\tau$, and note that $2r^8-t_r-1=2c_{\mathrm{kp}}$. By $\dim\mathcal{X}_l=k+l(t_r+1)$ and $w_l(\tau)=w_m(\tau)-2(m-l)r^8$, $\lambda_i=a\ind_{\mathcal{T}}(\tau)\ind_{i=1}-m(t_r+1)/2$ for $i\le k$ and $\lambda_i=e_{m,\tau}+2(m-l)c_{\mathrm{kp}}$ for $\dim\mathcal{X}_{l-1}<i\le\dim\mathcal{X}_l$, $1\le l\le m$. (1) Removing the last box of a column shortens the row indexed by its height, so $V'_\tau$ has highest weight $\lambda'_i=\lambda_{i+1}$, except $\lambda'_i=\lambda_{i+1}+c_{\mathrm{kp}}$ at $i=\dim\mathcal{X}_l$, $0\le l<m$. This interlaces, as there are $2c_{\mathrm{kp}}\ge c_{\mathrm{kp}}$ columns of height $\dim\mathcal{X}_l$ for $l\ge1$ and $w_1(\tau)-n_1/2=u_\tau+r^8-k/2+c_{\mathrm{kp}}\ge c_{\mathrm{kp}}$ of height~$k$ (\eqref{eq:dat-order}, $k\le r$), and Lemma~\ref{inp:nor-gl}(1) applies. (2) With $n_m/2=k/2+m(t_r+1)/2$, the numbers $\lambda'_i+n_m/2-i$ are $k/2-i$ for $i<k$, $r^8-w_{l+1}(\tau)$ at $i=\dim\mathcal{X}_l$, and $(t_r-1)/2-w_{l+1}(\tau)-c$ at $i=\dim\mathcal{X}_l+1+c$, $0\le c<t_r$, for $0\le l<m$. These are the numbers of Lemma~\ref{lem:fc-theta-real}(2) at $j=m$, where all signs are positive and, $m$ being even, nothing is lowered. (3) The last $t_r+1\ge2$ rows of~$\kappa_{m-1,\tau}$ are empty, so every constituent of the restriction has last entry~$e$, whereas that of~$V'_\tau$ is $\lambda_{n_m}=e_{m,\tau}$.
\end{proof}

\begin{definition}\label{def:nor-chain}
Fix a twist~$\vartheta$ and let $\mathbb W_j=\Hom_E(\mathcal{X}_j,\mathcal{X}_{j+1})$ and $v^\circ_j=c_{\mathrm{vac}}^{\,n_{j+1}\dim\mathcal{X}_j}v^{\mathrm{vac}}_j$, with $v^{\mathrm{vac}}_j$ the vacuum vector of $\alpha_E\mathrm{Mat}_{n_{j+1}\times\dim\mathcal{X}_j}(\widehat\calO_E)$.
(1) For the Heisenberg translations with parameters $\boldsymbol\gamma=(\gamma_j)_{j<m}$, $\gamma_j\in\mathbb W_j(\A_{F,f})$, put $v_j(\boldsymbol\gamma)=U_f(\gamma_j)v^\circ_j$.
(2) For a finite vector~$v$ of~$\mathbb W_j$, $H_v$ is~\eqref{eq:row-generating} for $(\mathcal{X}_j,\mathcal{X}_{j+1})$ at $(u,u')=(1,1)$ with the Fock monomials at all real places, $\mathfrak F_v(Z)=H_v(\varsigma_{\mathrm F}Z)$, and $\mathfrak S_j(v)=S_{\kappa_j}(\partial)\mathfrak F_v(0)$.
(3) The Weil representation~$\omega^{\mathcal{X}}_j$ of $\U(\mathcal{X}_j)\times\U(\mathcal{X}_{j+1})$ on Schwartz functions on~$\mathbb W_j$ has, at the finite places, the splitting characters of~\eqref{eq:nor-split}, and at $\tau\in\mathcal{P}$ it acts on Fock polynomials, for $\mathsf k\in\U(\dim\mathcal{X}_j)$ and $\mathsf k'\in\U(n_{j+1})$, by
\begin{equation}\label{eq:nor-fock}
 \omega^{\mathcal{X}}_j(\mathsf k,\mathsf k')\mathsf P(Z)=\det(\mathsf k)^{w_{j+1}(\tau)-\lfloor n_{j+1}/2\rfloor}\det(\mathsf k')^{\lfloor\dim\mathcal{X}_j/2\rfloor-w_{j+1}(\tau)}\,\mathsf P(\mathsf k'^{\mathrm T}Z\bar{\mathsf k})\,,
\end{equation}
the orientation of~\eqref{eq:nor-split} for the torus characters of the two spaces. It is forced: two splittings with theta distributions invariant under the rational points differ by a character of $[\U(1)]$ composed with the determinants, trivial at the split places, hence trivial by the pole of~$\zeta_E$ at~$1$~\cite[Main Theorem~4.4.1]{Tate1967}. An algebraic modular form~$\phi$ on $\U(\mathcal{X}_j)$ has weight $(\kappa_j,e_j)$ if $\phi(\gamma y)=\varrho(\bar\gamma)\phi(y)$ for $\gamma\in\U(\mathcal{X}_j)(F)$, where $\varrho=\bigotimes_\tau S_{\kappa_{j,\tau}}\otimes{\det}^{\lfloor n_{j+1}/2\rfloor-w_{j+1}(\tau)}=\bigotimes_\tau S_{\kappa^\circ_{j,\tau}}\otimes{\det}^{e_{j,\tau}}$ (Section~\ref{subsec:row-tower}). For such~$\phi$ the definite theta lift
\begin{equation*}
 \bigl(I^{\mathcal{X}}_j(v)\phi\bigr)(y')=\int_{\U(\mathcal{X}_j)(F)\backslash\U(\mathcal{X}_j)(\A_{F,f})}\mathfrak S_j\bigl(\omega^{\mathcal{X}}_j(y,y')v\bigr)\,\phi(y)\,\dd y\qquad(y'\in\U(\mathcal{X}_{j+1})(\A_{F,f}))
\end{equation*}
is, by Lemma~\ref{lem:gau-quotient}(1), the mass of the quotient times the mean of the integrand at a Haar-distributed point. Its values lie in $\bigotimes_\tau S_{\kappa_{j,\tau}}(\C^{n_{j+1}})$, and $(I^{\mathcal{X}}_j(v)\phi)(\gamma'y')=\varrho'(\bar\gamma')(I^{\mathcal{X}}_j(v)\phi)(y')$ for $\gamma'\in\U(\mathcal{X}_{j+1})(F)$, with $\varrho'=\bigotimes_\tau S_{\kappa_{j,\tau}}\otimes{\det}^{\lfloor\dim\mathcal{X}_j/2\rfloor-w_{j+1}(\tau)}$. The weight is $(\kappa_{j+1},e_{j+1})$ if $j+1<m$ and $\bigotimes_\tau V_\tau$ if $j=m-1$.
(4) We put $I^{\mathcal{X}}_\bullet(\bigotimes_jv_j)=I^{\mathcal{X}}_{m-1}(v_{m-1})\cdots I^{\mathcal{X}}_0(v_0)$, extended linearly.
(5) For~$\Phi$ on $\U(\mathcal{X}_m)$ of weight $\bigotimes_\tau V_\tau$ and $y'\in\U(\mathcal{Y}_m)(\A_{F,f})$, put $(\mathrm{res}\,\Phi)(y')=d_N^{-1}R_{\mathrm{br}}\Phi(\diag(y',1))$. Here $d_N=\prod_{\tau\in\mathcal{P}}\tau(\bar\pi_N)^{a\ind_{\mathcal{T}}(\tau)-mr^8}$ and $R_{\mathrm{br}}=\bigotimes_\tau R_\tau$, where $R_\tau$ is a generator, unique up to sign, of the $\U(n_m-1)$-maps $V_\tau\to V'_\tau$ (Lemma~\ref{lem:nor-terminal}(1)) that send $V_\tau(\Z)$ into $V'_\tau(\Z)$, for the lattices~\eqref{eq:row-lattice} (Lemma~\ref{lem:siz-branching}).
(6) For a finitely supported function~$\Psi$ of~$\boldsymbol\gamma$ and a column~$\phi$, $\mathcal D_\vartheta(\Psi)\phi=\mathrm{res}\,I^{\mathcal{X}}_\bullet\bigl(\sum_{\boldsymbol\gamma}\Psi(\boldsymbol\gamma)\bigotimes_jv_j(\boldsymbol\gamma)\bigr)\phi$, an algebraic modular form of weight~$\kappa_m$ on $\U(\mathcal{Y}_m)$ whose level depends only on~$\Psi$.
\end{definition}

The claims in~(3) follow from the automorphy of the kernel. For rational $(\gamma,\gamma')$ the theta distribution is invariant under $\omega^{\mathcal{X}}_j(\gamma,\gamma')$ combined with~\eqref{eq:nor-fock} at the real places. With $\mathfrak S_j(v)_{ab}=\varsigma_{\mathrm F}^{\abs{\kappa_j}}\theta(S_{\kappa_j,ab}\otimes v)$ and $S_\kappa(\bar\gamma'Z\gamma^{\mathrm T})=S_\kappa(\bar\gamma')S_\kappa(Z)S_\kappa(\bar\gamma)^{-1}$, this invariance gives
\begin{equation*}
 \mathfrak S_j\bigl(\omega^{\mathcal{X}}_j(\gamma,\gamma')v\bigr)=\overline{\det\gamma'}^{\,\lfloor\dim\mathcal{X}_j/2\rfloor-w_{j+1}}\,\overline{\det\gamma}^{\,w_{j+1}-\lfloor n_{j+1}/2\rfloor}\,S_{\kappa_j}(\bar\gamma')\,\mathfrak S_j(v)\,S_{\kappa_j}(\bar\gamma)^{-1}\,,
\end{equation*}
where $\overline{\det\gamma}^{\,c}=\prod_\tau\overline{\tau(\det\gamma)}^{\,c_\tau}$ and $S_{\kappa_j}(\bar\gamma)=\bigotimes_\tau S_{\kappa_{j,\tau}}(\overline{\tau(\gamma)})$. The exponents of~\eqref{eq:nor-fock} are those the diagrams require (at $j=0$ by the weight of the columns, at $j=m-1$ by Lemma~\ref{lem:nor-terminal}(3)). The stages compose, as the exponent of $\det\mathsf k'$ drops by $2r^8-t_r-1$ from stage~$j$ to stage~$j+1$, which is the number of columns of height~$n_{j+1}$ that $\kappa_{j+1,\tau}$ adds to~$\kappa_{j,\tau}$.

Let $O^{(q)}$ be the set of $c\in\C$ with $\abs{\iota(c)}_\ell\le1$ for all primes $\ell\nmid q$ and isomorphisms $\iota\colon\C\to\overline\Q_\ell$, and $\mathsf A(n)$ the set of tuples with $\pi_{01}\gamma_j$ integral at all finite places prime to~$n$. Let $\Pi_j=\E[U_f(\mathbf l)]$ for $\mathbf l$ Haar-distributed in the self-dual lattice of~$\mathbb W_j$ at the places of $\Sigma_N\cup\bar\Sigma_N$, the projection onto the vacuum line there (Lemma~\ref{lem:gau-uniform}(2)). For $i<m/2$ let $\mathbb T_i=\sum_yU_f(\gamma'_y)\otimes U_f(\gamma''_y)$ on $\mathbb W_{2i}\otimes\mathbb W_{2i+1}$, where $y$ runs over $\prod_{w\in\Sigma_N}k_w^{\,n_{2i+1}}$ with fixed integral lifts. Here $\gamma'_y$ has last column $-y/N$, $\gamma''_y$ has last row $-\bar y/N$, and all their other entries are zero.

\begin{definition}\label{def:nor-good}
For a twist~$\vartheta$ we impose the following conditions on a finitely supported coefficient function~$\Psi$ of the translation parameters~$\boldsymbol\gamma$ in Definition~\ref{def:nor-chain}.
\begin{enumerate}[label=(G\arabic*)]
\item Its support lies in $\mathsf A(q_\vartheta N)$.
\item Its values lie in~$O^{(q_\vartheta)}$.
\item If $Q_\vartheta=\varnothing$, then $\sum_{\boldsymbol\gamma}\abs{\sigma\Psi(\boldsymbol\gamma)}\le\exp(x^{C_*})$ for all $\sigma\in\Aut(\C)$, where $C_*$ is the absolute constant fixed before Proposition~\ref{prop:fc-period-identity}.
\item The vector $\sum_{\boldsymbol\gamma}\Psi(\boldsymbol\gamma)\bigotimes_jv_j(\boldsymbol\gamma)$ is fixed by $\prod_{j<m}\omega^{\mathcal{X}}_j(y_j,y_{j+1})$ for all $y_j\in\mathsf K_j$ with $y_m=1$.
\item On every algebraic modular form of weight $(\kappa_0,e_0)$, with $I^{\mathcal{X}}_\bullet$ extended bilinearly to each pair,
\begin{equation*}
 \sum_{\boldsymbol\gamma}\Psi(\boldsymbol\gamma)I^{\mathcal{X}}_\bullet\Bigl(\bigotimes_jv_j(\boldsymbol\gamma)\Bigr)=\sum_{\boldsymbol\gamma}\Psi(\boldsymbol\gamma)I^{\mathcal{X}}_\bullet\Bigl(\bigotimes_i\mathbb T_i\bigl(\Pi_{2i}v_{2i}(\boldsymbol\gamma)\otimes\Pi_{2i+1}v_{2i+1}(\boldsymbol\gamma)\bigr)\Bigr)\,.
\end{equation*}
\end{enumerate}
\end{definition}

\subsection{Frobenius congruences and contributions at nonsplit primes}\label{subsec:nor-gains}

\begin{lemma}\label{lem:dict-frobenius-power}
Let $p$ be a prime. Let $R$ be a commutative ring. Let $y_1,\dots,y_n\in R$. The tuples $(i_1,\dots,i_p)\in\{1,\dots,n\}^p$ are the outcomes of $p$ independent exit edges of the star. Their cyclic shift preserves $y_{i_1}\cdots y_{i_p}$. Its orbits have one element (the constant tuples) or~$p$ elements. Consequently $(\sum_iy_i)^{p^j}-\sum_iy_i^{p^j}\in pR$ for $j\ge1$, also coefficientwise for formal power series~$y_i$ over~$R$.
\end{lemma}

\begin{proof}
In $(\sum_iy_i)^p$, expanded over the tuples, each nonconstant tuple has an orbit of size~$p$ under cyclic rotation, and all terms in that orbit are equal. The general case follows by iteration in $R/pR$.
\end{proof}

For $\tau\in\mathcal{P}$ let $\gamma\mapsto\gamma^{[\tau]}$ be the automorphism of $E/K$ with $\zeta_{N_1}\mapsto\zeta_{N_1}^{\tau}$.

\begin{lemma}[Frobenius congruence]\label{lem:nor-frobenius}
Let $p$ be a prime that does not split in~$K$. Then $p\nmid N_1$. Let $(\gamma_i)$ be $p$-integral elements of~$E$ and $M_{\mathrm{fr}}$ an integer prime to~$p$ with $\sum_i\gamma_i^{[\tau]}\overline{\gamma_i^{[\tau']}}=M_{\mathrm{fr}}\ind_{\tau=\tau'}$ for $\tau,\tau'\in\mathcal{P}$. Fix an embedding $\iota\colon E\to\C_p$, and put $\lambda_p=p$ if $p$ is inert and $\lambda_p=\iota(\sqrt{-d})$ if $p=d$. For a commutative ring~$R$ of characteristic~$p$ with a homomorphism from the valuation ring of~$\C_p$ killing~$\lambda_p$, and for $\beta\in R$, put $z_{\tau i}=\beta\,\iota(\overline{\gamma_i^{[\tau]}})$ in~$R$. Then, in~$R$, for all odd $n\ge1$ if $p$ is inert and all $n\ge0$ if $p=d$,
\begin{equation}\label{eq:nor-frobenius}
 \sum_iz_{\tau i}^{\,p^n}z_{\tau' i}=M_{\mathrm{fr}}\,\beta^{p^n+1}\,\ind_{\tau'=-p^n\tau}\qquad(\tau,\tau'\in\mathcal{P})\,.
\end{equation}
\end{lemma}

\begin{proof}
The primes dividing~$N_1$ divide~$M$ and split in~$K$ (Section~\ref{subsec:dat-parameters}), so $p\nmid N_1$, and $\gamma_i=\sum_l\gamma_{il}\zeta_{N_1}^l$ with $p$-integral $\gamma_{il}\in K$. In~$R$ the $p^n$-th power map is multiplicative, and additive for $n\ge1$ by Lemma~\ref{lem:dict-frobenius-power}. It maps $\iota(\bar c)$ to $\iota(c)$ for $p$-integral $c\in K$, as the residue field of~$K$ at~$p$ is $\F_{p^2}$ with conjugation the $p$-th power map if $p$ is inert ($n$ odd), and~$\F_d$ with trivial conjugation if $p=d$. So $\iota(\overline{\gamma_i^{[\tau]}})^{p^n}=\sum_l\iota(\gamma_{il})\,\iota(\zeta_{N_1})^{-p^n\tau l}=\iota(\gamma_i^{[-p^n\tau]})$ in~$R$, and the assumed identity for~$(\gamma_i)$ at $(-p^n\tau,\tau')$ gives~\eqref{eq:nor-frobenius}.
\end{proof}

For nonsplit~$p$ put $\mathcal E_p=\{n\ge1:\chi_d(p^n)\ne1\}$. With the weights~\eqref{eq:dat-weights} define the contribution~$\mathfrak g_p$ at~$p$ and, for $\mathcal M\subset\mathcal{P}$, the sum~$\mathcal C_p(\mathcal M)$ by
\begin{equation*}
 \mathfrak g_p=\sum_{n\ge1}\frac{1-\chi_d(p^n)}2\Bigl[\sum_{\tau\in\mathcal{T}}\Bigl(\frac a{p^n}-w_{-p^n\tau}\Bigr)_++k\sum_{\tau\in\mathcal{P}}\Bigl(\frac{w_\tau}{p^n}-w_{-p^n\tau}\Bigr)_+\Bigr],\qquad\mathcal C_p(\mathcal M)=\sum_{n\in\mathcal E_p}\ \sum_{\substack{\tau\in\mathcal{T}\setminus\mathcal M\\-p^n\tau\in\mathcal{T}\setminus\mathcal M}}\frac a{p^n}\,.
\end{equation*}
For split~$p$ we put $\mathfrak g_p=0$. For nonsplit $p<x_1$ put $L_p=n_Fa\mathcal{L}^2/p$, with an extra factor of~$m$ if $p\equiv\pm1\pmod m$.

For a prime $p\nmid M$, let $\mathsf{ord}_p$ be the order of~$-p$ in $(\Z/M\Z)^\times$. We call $p$ \textbf{semiprimitive modulo~$M$} if $p^j\equiv-1\pmod M$ for some integer $j\ge1$. Since $4\mid M$ and $p^2\equiv1\pmod4$, every such~$j$ is odd. For odd~$j$ the congruence is equivalent to $(-p)^j\equiv1\pmod M$. Thus $p$ is semiprimitive modulo~$M$ precisely when $\mathsf{ord}_p$ is odd, in which case $\mathsf{ord}_p$ is the least such~$j$.

Let $S_{\mathrm H}$ consist of the primes $p<x_1$ that are inert in~$K$, are semiprimitive modulo~$M$ and satisfy
\begin{equation*}
 p\not\equiv\pm1\pmod m\qquad\text{and}\qquad\mathsf{ord}_p\le\lceil\log_pm\rceil\,.
\end{equation*}
In Section~\ref{subsec:div-hecke} we apply Hecke operators at these primes to the columns.

For $p\in S_{\mathrm H}$ and $\iota\colon\C\to\overline\Q_p$, each $\tau\in\mathcal{P}$ induces a place of~$E$ above~$p$ through $\iota\circ\tau$. In each conjugate pair of places above~$p$ containing a place induced by an element of~$\mathcal{T}$, we choose one such place. Let $\mathcal M_p$ be the set of all $\tau\in\mathcal{P}$ that induce a chosen place.

\begin{lemma}[Contributions at nonsplit primes]\label{lem:nor-gains}
(1) If $p\ge x_1$, then $\mathfrak g_p=0$. (2) The contributions satisfy $2\sum_p\mathfrak g_p\log p=\sum_{\tau\in\mathcal{T}}A_\tau(a)+k\sum_{\tau\in\mathcal{P}}A_\tau(w_\tau)$. (3) The quantity $\mathcal C_d(\varnothing)$ vanishes. If $p<x_1$ is inert and $p\notin S_{\mathrm H}$, then $m\,\mathcal C_p(\varnothing)\le L_p$. (4) If $p\in S_{\mathrm H}$, then $\bar{\mathfrak l}\ne\mathfrak l$ for every place~$\mathfrak l$ of~$E$ above~$p$. In this case $\mathcal C_p(\mathcal M_p)=0$. (5) For absolute $c_1,c_2>0$, $\sum_{p<x_1\text{ nonsplit}}c_1L_p\log p+c_2mn_Fb\log N=O_{c_1,c_2}(n_Fa\mathcal{L}^{7/3})$, which is at most~$B$ for large~$x$.
\end{lemma}

\begin{proof}
(1) For $p^n\ge x_1$ and $y\le a$, $y/p^n\le a/x_1\le w_{-p^n\tau}$. (2) For nonsplit~$p$, $\Lambda_d(p^n)=(1-\chi_d(p^n))\log p$ and the terms with $p^n>a$ vanish, so this is~\eqref{eq:dat-A}. (3) As $-d\equiv1+M/2\pmod M$, $-d^n$ is $1+M/2$ or $-1$ modulo~$M$, never~$1$. For an inert prime $p<x_1$, a term of $\mathcal C_p(\varnothing)$ requires $p^n\equiv-1\pmod M$ with $n$ odd. Hence $\mathcal C_p(\varnothing)=0$ unless $p$ is semiprimitive modulo~$M$. In that case the possible exponents are the odd multiples of~$\mathsf{ord}_p$, so $\mathcal C_p(\varnothing)\le Ta\,p^{-\mathsf{ord}_p}/(1-p^{-2\mathsf{ord}_p})$. If $p\equiv\pm1\pmod m$, this gives $m\,\mathcal C_p(\varnothing)\le2mn_Fa/p\le L_p$. If $p\not\equiv\pm1\pmod m$ and $p\notin S_{\mathrm H}$, semiprimitivity implies $\mathsf{ord}_p>\lceil\log_pm\rceil$, so $m\,\mathcal C_p(\varnothing)\le2n_Fa/p\le L_p$. (4) In the abelian group $\Gal(E/\Q)$ the decomposition group of~$\mathfrak l$ is generated by the Frobenius, which conjugates~$K$ and raises $\zeta_{N_1}$ to the $p$-th power. If it contained complex conjugation, then $p^n\equiv-1\pmod{N_1}$ for an odd~$n$, hence modulo the power of two~$m$, and as $(p^n+1)/(p+1)$ is odd, $p\equiv-1\pmod m$. For odd~$n$ the embedding $-p^n\tau$ is $\tau$ composed with complex conjugation and the $n$-th power of the Frobenius, so $\tau$ and $-p^n\tau$ induce conjugate places, one of them chosen, and no term of $\mathcal C_p(\mathcal M_p)$ survives. (5) The first sum is $O(c_1n_Fa\mathcal{L}^{7/3})$ by $\sum_{p<x_1}\log p/p\le\log x_1(1+\log x_1)$, $m/p\le2/i$ for $p=mi\pm1$, and $\log x_1=\mathcal{L}^{1/6}$. Lemma~\ref{lem:sizes}(5), $m^2\le4x$ and $xb\le a$ bound the second term by $O(c_2n_Fa\mathcal{L})$.
\end{proof}

\section{Winding sums over compact quotients}\label{sec:coefficients}

This section follows the bridges of~\eqref{eq:row-winding} through the $m$ stages of the tower. Each stage is a volume times a mean at a Haar-distributed point of a compact Bessel quotient~\eqref{eq:fc-recursion}. The integrand is one Fourier coefficient of a winding sum~\eqref{eq:fc-CT}. If a unipotent translation multiplies this coefficient by a nontrivial phase, its mean vanishes by invariance of the Haar law. Only one orbit can contribute. Proposition~\ref{prop:fc-period-identity} expresses the $m$-fold winding integral of a Poincar\'e series through polynomial moments of lifted endpoints of bridges on tori with complex multiplication (Lemma~\ref{lem:nor-winding}(2)). The proof uses the real theta correspondence, Flensted-Jensen's formula and Witt's theorem.

The winding sum $\theta(v)=\sum_{\xi\in X(F)}v(\xi)$ of a Schwartz function~$v$~\eqref{eq:row-theta} is a finite sum of expectations over lifted endpoints of Brownian bridges on tori~\eqref{eq:row-winding}. The \textbf{winding integral} $I_jv$~\eqref{eq:row-Ij} is $c_j\vol([\U(\mathcal{Y}_j)])$ times the mean of $v(\mathbf u)\,\theta(\omega_j(\mathbf u,u')\varphi_j)$ at a Haar-distributed point~$\mathbf u$ of $[\U(\mathcal{Y}_j)]$ (Lemma~\ref{lem:gau-quotient}). Likewise, $\Theta_\vartheta$ (Definition~\ref{def:row-lift}) and $I^{\mathcal{X}}_j$ (Definition~\ref{def:nor-chain}(3)) are the $m$-fold and the definite winding integrals. The matrix $\mathfrak S_j(v)=S_{\kappa_j}(\partial)\mathfrak F_v(0)$ (Definition~\ref{def:nor-chain}(2)) consists of derivatives of the generating function of winding sums. We use $\mathcal D_\vartheta(\Psi)$ and $O^{(q)}$ as in Definition~\ref{def:nor-chain} and the conditions~(G1)--(G5) of Definition~\ref{def:nor-good}. We put $\mathfrak H=(p_0p_1)^{n_Fn_m^2}$, where $n_m=\dim\mathcal{X}_m$, and fix an absolute constant~$C_*$ with $\log(\mathfrak H^{3m}N^{n_Fn_mm/2})\le x^{C_*}$ for large~$x$ (Lemma~\ref{lem:sizes}(2), (3), (5)).

\begin{proposition}[Period identity]\label{prop:fc-period-identity}
There is $c_\Theta\in\C^\times$ such that for every twist~$\vartheta$ there is a finitely supported function~$\Psi_\vartheta$ satisfying~(G1)--(G5) for~$\vartheta$ with
\begin{equation}\label{eq:fc-identity}
 \Theta_\vartheta\bigl(P^\circ(c_\Theta\phi)\bigr)=\sum_{\boldsymbol\gamma}\Psi_\vartheta(\boldsymbol\gamma)\,\mathrm{res}\,I^{\mathcal{X}}_{m-1}\bigl(v_{m-1}(\boldsymbol\gamma)\bigr)\cdots I^{\mathcal{X}}_0\bigl(v_0(\boldsymbol\gamma)\bigr)\phi=\mathcal D_\vartheta(\Psi_\vartheta)\phi\qquad\text{for every }\phi\in\mathcal{V}_{\mathrm{ram}}\,.
\end{equation}
The constant~$c_\Theta$ depends only on the data of Sections~\ref{sec:data} and~\ref{sec:rows} and the choices of Section~\ref{sec:normalization}, and not on the twist, the column, the prime~$\ell$ or the isomorphism~$\iota$. The middle term of~\eqref{eq:fc-identity} is a finite combination of composites of definite winding integrals whose integrands are the matrices $\mathfrak S_j\bigl(\omega^{\mathcal{X}}_j(y,y')v_j(\boldsymbol\gamma)\bigr)$ of translated vacuum vectors. If $Q_\vartheta=\varnothing$, then $\sum_{\boldsymbol\gamma}\abs{\sigma(\Psi_\vartheta(\boldsymbol\gamma))}\le\mathfrak H^{3m}N^{n_Fn_mm/2}$ for every automorphism~$\sigma$ of~$\C$. For large~$x$ this bound is at most $\exp(x^{C_*})$.
\end{proposition}

\subsection{The real places}\label{subsec:fc-real}

Here we prove the real theta correspondence for the discrete series of the tower (Lemma~\ref{lem:fc-theta-real}), a decay bound for the matrix coefficients of highest weight vectors in their lowest $K$-types (Lemma~\ref{lem:fc-decay}) and the absolute convergence of the winding integrals (Lemma~\ref{lem:fc-convergence}). At a real place~$\tau$ the Weil representation acts unitarily on the completed Fock model of Section~\ref{subsec:row-kernel}. Its vectors are the entire functions~$\Phi$ of the Fock variables with $\E\abs{\Phi(Z)}^2<\infty$, where $Z$ is a standard Gaussian vector, and this second moment is the squared norm~\cite{Bargmann1961}. A discrete series representation~$\pi$ of $\U(p_+,p_-)$ has a \textbf{Harish-Chandra parameter}: $n=p_++p_-$ distinct signed elements of $\frac{n-1}2+\Z$, $p_+$ of them with positive sign, which we order decreasingly. It also has a \textbf{lowest $K$-type}, its lowest $\U(p_+)\times\U(p_-)$-type, with highest weight~$\Lambda$ and unit highest weight vector~$v_\pi$. Suppose that the matrix coefficient $a_\pi(y)=\inner{v_\pi}{\pi(y)v_\pi}$ of~$v_\pi$ is integrable. Then in every unitary representation the operator $\mathsf E_\pi=\deg(\pi)\int\overline{a_\pi(y)}\,y\,\dd y$, where $\deg(\pi)$ is the formal degree, is the orthogonal projection onto the vectors of the $\pi$-isotypic part that transform like~$v_\pi$~\cite{HarishChandra1966}. We realize~$\pi^\vee$ on the conjugate space, with $v_{\pi^\vee}=\bar v_\pi$ of weight~$-\Lambda$ and $a_{\pi^\vee}=\overline{a_\pi}$. As $a_\pi(y^{-1})=\overline{a_\pi(y)}$, the substitution $u\mapsto uy^{-1}$ moves~$\mathsf E_\pi$, acting by right translation on a form~$v$, through the winding integral $\int v(u)\,\theta(\omega(u,u')\varphi)\,\dd u$ to $\mathsf E_{\pi^\vee}$ acting on~$\varphi$ through $\omega(\cdot,1)$, where the integrals converge absolutely. So the \textbf{theta lift} $\theta(\pi)$ is the representation of the other group that Howe duality attaches to~$\pi^\vee$: $\pi^\vee\otimes\theta(\pi)$ is the unique irreducible quotient of the largest $\pi^\vee$-isotypic quotient of the Fock polynomials~\cite{Howe1989}. For a dual pair $\U(V)\times\U(V')$ with positive and negative parts $V_\pm$ and~$V'_\pm$, the lowering operators that define joint harmonics are those of~\cite{Howe1989}. For each maximal compact subgroup, they are the operators of the complexified Lie algebra of its centralizer in the symplectic group that are differential operators of order two. The centralizer of $\U(V'_+)\times\U(V'_-)$ is $\U(V)\times\U(V)$, acting on $\Hom(V,V'_+)\oplus\Hom(V,V'_-)$. That of $\U(V_+)\times\U(V_-)$ is $\U(V')\times\U(V')$, and that of the group of a definite space is the other group. Let $\pi'$ be a representation of the other group, and $\Lambda'$ the highest weight of its lowest $K$-type. For the lowest $K$-types of $\pi$ and~$\pi'$, take the joint harmonic (Section~\ref{subsec:row-kernel}) that is a lowest weight vector of weight~$-\Lambda$ for the first maximal compact subgroup and a highest weight vector of weight~$\Lambda'$ for the second. It is unique up to a scalar~\cite{Howe1989}. For $\pi_{j,\tau}$ and~$\pi_{j+1,\tau}$ below, it is the real component of~$\varphi_j$ (Definition~\ref{def:nor-levels}(3)).

\begin{lemma}[Real theta correspondence]\label{lem:fc-theta-real}
\begin{enumerate}
\item Let $\U(V)\times\U(V')$ be a real dual pair. Let $\dim V=n$ and $\dim V'=n+t$ with $t\ge1$. Let $z\mapsto(z/\abs z)^{\mathsf a}$ and $z\mapsto(z/\abs z)^{\mathsf a'}$ be the splitting characters of~$V$ and~$V'$, respectively. The integers satisfy $\mathsf a\equiv n$ and $\mathsf a'\equiv n+t\pmod2$. Use the orientation of~\eqref{eq:nor-split} and~\eqref{eq:nor-fock}. Let $\pi$ be a discrete series representation of $\U(V)$ with Harish-Chandra parameter~$\lambda$. Subtract scalars entrywise, retaining the signs attached to the entries. Suppose every entry of $2\lambda-\mathsf a'$ has absolute value greater than~$t$. Suppose that the signature of~$V'$ arises from that of~$V$ by keeping the sign at each positive entry of $2\lambda-\mathsf a'$, reversing it at each negative entry, and adding $t$ positive signs. Let $\pi'$ be the discrete series representation of $\U(V')$ with Harish-Chandra parameter~$\lambda'$ such that $2\lambda'-\mathsf a$ consists of the entries of $2\lambda-\mathsf a'$ with these signs and of $t-1,t-3,\dots,1-t$ with positive signs, and suppose that $a_\pi$ and~$a_{\pi'}$ are integrable. Then $\theta(\pi)=\pi'$. The $\pi^\vee$-isotypic part of the completed Fock model under $\U(V)$ equals its $\pi'$-isotypic part under $\U(V')$. This space is the completed tensor product of $\pi^\vee$ and~$\pi'$. The lowest $K$-types of $\pi$ and~$\pi'$ have a joint harmonic~$\mathsf P$ with the extremal weights specified above, and the vector $\mathsf E_{\pi^\vee}\mathsf P=\mathsf E_{\pi'}\mathsf P$, with $\mathsf E_{\pi^\vee}$ acting through $\omega(\cdot,1)$ and $\mathsf E_{\pi'}$ through $\omega(1,\cdot)$, has positive Fock norm $\E\abs{(\mathsf E_{\pi^\vee}\mathsf P)(Z)}^2$. In particular, $\mathsf E_{\pi'}\mathsf E_{\pi^\vee}\mathsf P=\mathsf E_{\pi^\vee}\mathsf P\ne0$.
\item Let $0\le j\le m$ and $\tau\in\mathcal{P}$. For $0\le i<r$ put $a'_i=\max(i+1-k,0)$, and let $\mathsf p_i=k/2-1-i$ if $i<k-1$ and $\mathsf p_i=r^8-w_{a'_i+1}(\tau)$ otherwise, with the sign $(-1)^{a'_i+\min(a'_i,j)}$. Add for $1\le j'\le j$ and $0\le c<t_r$ the entries $(t_r-1)/2-w_{j'}(\tau)-c$ with positive signs. After subtracting $(j\bmod2)/2$ from each of these numbers we obtain the Harish-Chandra parameter of a representation $\pi_{j,\tau}$ of $\U(\mathcal{Y}_j)(F_\tau)$, finite-dimensional for $j\ge m-1$. For $j<m$ the representations $\pi_{j,\tau}$ and~$\pi_{j+1,\tau}$ satisfy the hypotheses of~(1) for $(\mathcal{Y}_j,\mathcal{Y}_{j+1})$ with $t=t_r$, so $\theta(\pi_{j,\tau})=\pi_{j+1,\tau}$. Entries of opposite signs differ by at least $2r^8$ in the Harish-Chandra parameter.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $n'=n+t$. We cite Howe duality~\cite{Howe1989}, Blattner's formula and the multiplicity one of the lowest $K$-type~\cite{Schmid1975}, Harish-Chandra's projection and Bargmann's isometry (above), the compatibility of the splittings with orthogonal sums~\cite{Kudla1994}, the characterization of discrete series representations by their infinitesimal character and lowest $K$-type~\cite[Proposition~6.1]{VoganZuckerman1984}, and Flensted-Jensen's formula, which is recalled in the proof of Lemma~\ref{lem:fc-decay}. We prove the rest here. The entries of $2\lambda-\mathsf a'$ are $\equiv t+1\pmod2$, as those of~$2\lambda$ lie in $n-1+2\Z$ and $\mathsf a'\equiv n+t$, so their absolute values are at least $t+1$. Hence the entries of the proposed list for~$2\lambda'$ lie in $n'-1+2\Z$, since $\mathsf a\equiv n\pmod2$. Its entries are distinct, as the added entries $t-1,\dots,1-t$ lie in $[1-t,t-1]$, and as many of them have positive sign as~$V'$ has positive directions. Dividing the list by two thus gives the Harish-Chandra parameter~$\lambda'$.

Let $V_\pm$ and~$V'_\pm$ be the positive and negative parts, with bases indexed by the entries of~$\pi$, respectively~$\pi'$, of the corresponding sign in decreasing order, so that upper triangular matrices give the compact positive roots. In the orientation of~\eqref{eq:nor-fock}, the Fock variables~$Z_{\epsilon'\epsilon}$ of the block $\Hom(V_\epsilon,V'_{\epsilon'})$ are its conjugated entries if $\epsilon'=\epsilon$ and its entries otherwise, since~\eqref{eq:nor-symplectic} has opposite signs on these blocks. The pairs $(\mathsf k_+,\mathsf k_-)$ and $(\mathsf k'_+,\mathsf k'_-)$ act by $Z_{\epsilon\epsilon}\mapsto\mathsf k'^{\mathrm T}_\epsilon Z_{\epsilon\epsilon}\bar{\mathsf k}_\epsilon$ and $Z_{\epsilon'\epsilon}\mapsto\mathsf k'^*_{\epsilon'}Z_{\epsilon'\epsilon}\mathsf k_\epsilon$ ($\epsilon'\ne\epsilon$). They act on the vacuum vector by the square root of the determinant of the substitution, the metaplectic factor, times $\det(\mathsf k)^{-\mathsf a'/2}\det(\mathsf k')^{\mathsf a/2}$. For definite spaces this is~\eqref{eq:nor-fock}. In general the splittings restrict on the four blocks to those of definite pairs, with characters multiplying to those of~$V$ and~$V'$~\cite{Kudla1994}. The pair of negative parts carries the representation of their negatives. A block with $\epsilon'\ne\epsilon$, on which~\eqref{eq:nor-symplectic} is negated, carries the complex conjugate of the representation for the conjugate characters. So the factors of~\eqref{eq:nor-fock} for the four blocks multiply to the one stated. For the spaces we use, orthogonal sums of lines $\langle\pm1\rangle$ and $\langle-N\rangle$ over~$E$ (a hyperbolic plane being $\langle1\rangle\perp\langle-1\rangle$), these facts also follow from the argument after~\eqref{eq:nor-fock}, applied to the unitary groups of the four summands. Write $\omega_{\rm vac}$ and $\omega'_{\rm vac}$ for the weights of the vacuum vector under the two groups. Put $\widetilde\Lambda=\Lambda+\omega_{\rm vac}$ and $\widetilde\Lambda'=\Lambda'-\omega'_{\rm vac}$. A polynomial has weights $-\Lambda$ and~$\Lambda'$ exactly when its weights under the substitutions are $-\widetilde\Lambda$ and~$\widetilde\Lambda'$. By Blattner's formula $\Lambda=\lambda+\rho-2\rho_{\mathrm c}$ (proof of Lemma~\ref{lem:fc-decay}, \cite{Schmid1975}) and a count of ranks, the coordinates of~$\widetilde\Lambda'$ equal those of~$\widetilde\Lambda$ at the corresponding entries and vanish at the added entries. At an entry~$\nu$ of $2\lambda-\mathsf a'$ the corresponding coordinate of~$\widetilde\Lambda$ lies on the same side of~$0$ as~$\nu$, at distance at least~$t$ from~$0$ if the attached sign is opposite to that of the number~$\nu$, as all entries of $\lambda-\mathsf a'/2$ have absolute value at least $(t+1)/2$. So the following exponents are nonnegative. Let $\mathsf P_{\epsilon'\epsilon}$ be the product of principal minors of~$Z_{\epsilon'\epsilon}$, leading if $\epsilon'=\epsilon$ and trailing otherwise. Its exponents are the successive differences of the absolute values, completed by zero, of the coordinates of $\widetilde\Lambda$ and~$\widetilde\Lambda'$ at the entries of sign~$\epsilon$ in~$\pi$ and~$\epsilon'$ in~$\pi'$, respectively (the first of their sign if $\epsilon'=\epsilon$, the last otherwise). Then $\mathsf P=\mathsf P_{++}\mathsf P_{+-}\mathsf P_{-+}\mathsf P_{--}$ has weights $-\Lambda$ and~$\Lambda'$. It is a lowest weight vector for the first group and a highest weight vector for the second, since leading minors are invariant under adding multiples of earlier rows or columns to later ones and trailing minors under the converse. These operations are the substitutions of the lower triangular unipotent elements of the first complexified group and of the upper triangular ones of the second. For the centralizer $\U(V)\times\U(V)$ the lowering operators contract the rows of~$Z_{++}$ with those of~$Z_{+-}$ and of~$Z_{-+}$ with those of~$Z_{--}$. For $\U(V')\times\U(V')$ they contract the columns of~$Z_{++}$ with those of~$Z_{-+}$ and of~$Z_{+-}$ with those of~$Z_{--}$. The factors involved use these rows and columns disjointly, so $\mathsf P$ is a joint harmonic.

As $\mathsf E_{\pi^\vee}$ is an orthogonal projection and $a_{\pi^\vee}=\overline{a_\pi}$,
\begin{equation*}
 \E\abs{(\mathsf E_{\pi^\vee}\mathsf P)(Z)}^2=\inner{\mathsf P}{\mathsf E_{\pi^\vee}\mathsf P}=\deg(\pi)\int a_\pi(y)\,\inner{\mathsf P}{\omega(y,1)\mathsf P}\,\dd y\,,
\end{equation*}
absolutely convergent as $a_\pi$ is integrable. Write $y=\mathsf kh$ with $h=(y^*y)^{1/2}$ positive definite in~$\U(V)$ and $\mathsf k$ in the maximal compact subgroup. The Haar measure, invariant under left translation and under conjugation by that subgroup, is the image of the Haar probability of the subgroup times a conjugation-invariant measure~$\mu$ on the~$h$. Hence $\int f(y)\,\dd y=\int\E[f(\mathbf ph\mathbf q^{-1})]\,\dd\mu(h)$ for integrable~$f$ and independent Haar-distributed points $\mathbf p,\mathbf q$ of the subgroup. Let $V^\vee_\Lambda$ be the lowest $K$-type of~$\pi^\vee$, and let $\gamma$ be the equivariant map of~$V^\vee_\Lambda$ onto the span of the $\omega(\mathsf k,1)\mathsf P$ with $\gamma(v_{\pi^\vee})=\mathsf P$, which is $\norm{\mathsf P}$ times an isometry. Let $X(h)$ be the compression of $\pi^\vee(h)$ to~$V^\vee_\Lambda$, and put $Y(h)=\norm{\mathsf P}^{-2}\gamma^*\omega(h,1)\gamma$. Then $\mathbf x=\pi^\vee(\mathbf p)^{-1}v_{\pi^\vee}$ and $\mathbf x'=\pi^\vee(\mathbf q)^{-1}v_{\pi^\vee}$ are independent with $\E[\mathbf x\mathbf x^*]=(\dim V_\Lambda)^{-1}$ (Lemma~\ref{lem:gau-uniform}(3)). The integrand at $\mathbf ph\mathbf q^{-1}$ is $\norm{\mathsf P}^2\,\overline{\inner{\mathbf x}{X(h)\mathbf x'}}\,\inner{\mathbf x}{Y(h)\mathbf x'}$, and the means over~$\mathbf x$ and then over~$\mathbf x'$ give
\begin{equation}\label{eq:fc-positivity}
 \E\abs{(\mathsf E_{\pi^\vee}\mathsf P)(Z)}^2=\frac{\deg(\pi)\,\norm{\mathsf P}^2}{(\dim V_\Lambda)^2}\int\tr\bigl(X(h)^*Y(h)\bigr)\,\dd\mu(h)\,.
\end{equation}
The integrand is continuous, equals $\dim V_\Lambda$ at $h=1$, and is nonnegative, as $X(h)$ and~$Y(h)$ are positive semidefinite by (i) and~(ii). As every neighborhood of~$1$ has positive mass, $\mathsf E_{\pi^\vee}\mathsf P\ne0$.

(i) By Flensted-Jensen's formula (in the proof of Lemma~\ref{lem:fc-decay}, which also defines the minors~$\Delta_l$), its complex conjugate, $\Delta_\Lambda=a_\pi$ on the maximal compact subgroup and $c_\Lambda=1/\dim V_\Lambda$, we have
\begin{equation*}
 a_{\pi^\vee}(\mathsf ph\mathsf q^{-1})=\dim V_\Lambda\,\E\bigl[a_{\pi^\vee}(\mathsf p\mathbf u)\,\overline{a_{\pi^\vee}(\mathsf q\mathbf u)}\big/\Delta_{-\lambda^+}(\mathbf u^*h\mathbf u)\bigr]
\end{equation*}
with a positive denominator. As $a_{\pi^\vee}(\mathsf p\mathbf u)=\inner{\pi^\vee(\mathsf p)^{-1}v_{\pi^\vee}}{\mathbf e}$ for $\mathbf e=\pi^\vee(\mathbf u)v_{\pi^\vee}$, and the vectors $\pi^\vee(\mathsf p)^{-1}v_{\pi^\vee}$ span~$V^\vee_\Lambda$, this says that $X(h)=\dim V_\Lambda\,\E\bigl[\mathbf e\mathbf e^*/\Delta_{-\lambda^+}(\mathbf u^*h\mathbf u)\bigr]$. This is a mean of rank-one projections with positive weights, hence positive semidefinite, indeed definite.

(ii) The Fock space is the tensor product of those of $\Hom(V,V'_+)$ and $\Hom(V,V'_-)$, on which $\U(V)$ acts by the Weil representations~$\omega_\pm$ of the pairs $(\U(V),\U(V'_\pm))$, up to a character of the determinant, trivial at~$h$. The complexified noncompact part of the Lie algebra of $\U(V)$ is the sum of the abelian subalgebras $\mathfrak p_\nearrow$ and~$\mathfrak p_\swarrow$ of upper right and lower left block matrices. By the weights of $Z_{++}Z_{+-}$ and $Z_{-+}Z_{--}$, the lowering operators of~$\omega_+$ and of~$\omega_-$ are those of~$\mathfrak p_\nearrow$ and of~$\mathfrak p_\swarrow$, while the others multiply by quadratic polynomials. Together they are the lowering operators of the centralizer $\U(V)\times\U(V)$ that define joint harmonics (an element of~$\mathfrak p_\nearrow$ acts through~$\omega$ by lowering in the first factor and raising in the second). So the factors $\mathsf P_\pm=\mathsf P_{\pm+}\mathsf P_{\pm-}$ of~$\mathsf P$ in the variables of $\Hom(V,V'_\pm)$, and the spans~$L_\pm$ of their translates under the maximal compact subgroup, which normalizes $\mathfrak p_\nearrow$ and~$\mathfrak p_\swarrow$, are killed by the lowering operators of~$\omega_\pm$. Each $g\in\U(V)$ is $\exp(\xi)\kappa_+(g)\exp(\xi')$ with $\xi\in\mathfrak p_\swarrow$, $\xi'\in\mathfrak p_\nearrow$ and $\kappa_+(g)$ block diagonal, as the diagonal blocks of~$g$ are invertible (Harish-Chandra's decomposition). Let $\varrho_+$ be the holomorphic extension of the action on~$L_+$. Then $\inner{x}{\omega_+(g)y}=\inner{x}{\varrho_+(\kappa_+(g))y}$ for $x,y\in L_+$. Indeed, both sides are real-analytic on the connected group $\U(V)$, Fock polynomials being analytic vectors. Both are killed by right derivatives along~$\mathfrak p_\nearrow$ and left derivatives along~$\mathfrak p_\swarrow$, as the adjoint of the operator of a Lie algebra element is minus that of its complex conjugate. They agree on the maximal compact subgroup, so their holomorphic extensions agree near~$1$, where the decomposition is a local biholomorphism. Likewise for~$L_-$, with the subalgebras exchanged and the block diagonal factor~$\kappa_-(g)$. As $h^{-1}=\sigma h\sigma$ for the signature matrix~$\sigma$, Schur complements give the positive definite matrices $\kappa_+(h)=\diag(h_{++},h_{--}^{-1})$ and $\kappa_-(h)=\diag(h_{++}^{-1},h_{--})$, which holomorphic extensions of unitary representations map to positive definite operators. So the compression of $\omega(h,1)$ to $L_+\otimes L_-$, which is $\varrho_+(\kappa_+(h))\otimes\varrho_-(\kappa_-(h))$, and its compression~$Y(h)$ to the span of the translates of~$\mathsf P$ are positive definite.

As $\pi^\vee$ is square integrable, its isotypic part is the completed $\pi^\vee\otimes\mathsf Q$ for a unitary representation~$\mathsf Q$ of $\U(V')$. Its orthogonal projection~$\mathrm{pr}$ commutes with both groups, so on Fock polynomials it factors through their largest $\pi^\vee$-isotypic quotient $\pi^\vee\otimes\mathsf T$, as the identity of~$\pi^\vee$ times a map $\beta\colon\mathsf T\to\mathsf Q$ with dense image. As the lowest $K$-type of~$\pi^\vee$ occurs once~\cite{Schmid1975}, $\mathrm{pr}\,\mathsf P=\mathsf E_{\pi^\vee}\mathsf P=v_{\pi^\vee}\otimes\beta(\mathsf P_{\mathsf T})$ for the image~$\mathsf P_{\mathsf T}$ of~$\mathsf P$ in~$\mathsf T$, so $\beta(\mathsf P_{\mathsf T})$ is a nonzero highest weight vector of weight~$\Lambda'$. By Howe duality~\cite{Howe1989}, $\mathsf T$ has finite length and $\theta(\pi)$ is its only irreducible quotient. The image of~$\beta$, of finite length with an invariant inner product, is semisimple, hence equal to~$\theta(\pi)$, and $\mathsf Q$, its completion, is irreducible and contains the type of highest weight~$\Lambda'$.

Shifted by $\frac{\mathsf a'}2\tr$ on the Lie algebra of $\U(V)$ and by $-\frac{\mathsf a}2\tr$ on that of $\U(V')$, the action through~$\omega$ becomes the metaplectic one. Indeed, both satisfy the Heisenberg relation, so they differ by a linear form vanishing on commutators. By the factor of the vacuum vector they agree on the maximal compact subgroups, which contain the centers. Complexified, the Lie algebras act on $\Hom(V,V')\otimes_\R\C=\Hom(V,V')\oplus\Hom(V',V)$, the second summand through adjoints, by $\mathsf M\mapsto\mathsf D'\mathsf M-\mathsf M\mathsf D$ and $\mathsf B\mapsto\mathsf D\mathsf B-\mathsf B\mathsf D'$. The summands are paired by $\tau(\jmath)\tr(\mathsf B\mathsf M)$, whatever the signatures. As the Weyl algebra of this space is simple and acts on the Fock polynomials, a relation between the metaplectic operators of the centers of the two enveloping algebras that holds for the definite pair of dimensions $n,n'$ holds for every pair of these dimensions. For the definite pair, by Lemma~\ref{lem:fc-schur-pairing}(1) with the metaplectic factor $\det(\mathsf k)^{-n'/2}\det(\mathsf k')^{n/2}$ of the vacuum vector, the Fock polynomials are the sum of the $(S_\eta\otimes{\det}^{n'/2})^\vee\otimes(S_\eta\otimes{\det}^{n/2})$ over the partitions~$\eta$ with at most $n$ parts. These summands have the infinitesimal characters $-(\eta_i+\frac{n+n'+1}2-i)_{i\le n}$ and $(\eta_i+\frac{n+n'+1}2-i)_{i\le n'}$, where $\eta_i=0$ for $i>n$. Hence each element of the center for~$V'$ acts as the element of the center for~$V$ whose Harish-Chandra polynomial arises from its own by substituting the negatives of the variables for the first $n$ of them and $\frac{t-1}2,\frac{t-3}2,\dots,\frac{1-t}2$ for the last~$t$. On the quotient $\pi^\vee\otimes\theta(\pi)$ of the Fock polynomials the shifted action is that of $(\pi\otimes{\det}^{-\mathsf a'/2})^\vee$ and $\theta(\pi)\otimes{\det}^{-\mathsf a/2}$. So (a case of~\cite{Przebinda1996}) twice the infinitesimal character of~$\theta(\pi)$, minus~$\mathsf a$, is $2\lambda-\mathsf a'$ with $t-1,t-3,\dots,1-t$ adjoined. Thus $\theta(\pi)$ has the infinitesimal character of~$\pi'$.

An irreducible unitary representation that has the infinitesimal character of a discrete series representation and contains its lowest $K$-type is that discrete series representation. This is the case of a $\theta$-stable Borel subalgebra of~\cite[Proposition~6.1]{VoganZuckerman1984}, where the modules $A_{\mathfrak q}$ are the discrete series representations, and it is used in this way in~\cite{Li1990}. As the type of highest weight~$\Lambda'$ is the lowest $K$-type of~$\pi'$, $\mathsf Q=\pi'$, that is, $\theta(\pi)=\pi'$, and $\beta(\mathsf P_{\mathsf T})$ spans the highest line of this type, which occurs once. The same argument over $\U(V')$ shows that the $\pi'$-isotypic part is the completed $\mathsf Q'\otimes\pi'$ with $\mathsf Q'$ irreducible. This part contains $\pi^\vee\otimes\pi'$, so $\mathsf Q'=\pi^\vee$, the isotypic parts coincide, and $\mathsf E_{\pi'}\mathsf P=v_{\pi^\vee}\otimes\beta(\mathsf P_{\mathsf T})=\mathsf E_{\pi^\vee}\mathsf P$.

(2) A space of dimension~$n$ of the pair has at~$\tau$ the splitting exponent $2\lfloor n/2\rfloor-n-2w_{j+1}(\tau)$ (the paragraph on split places of Section~\ref{subsec:nor-weil}, Lemma~\ref{lem:row-splitting}, \eqref{eq:row-mu}). So for $\pi=\pi_{j,\tau}$ and $\pi'=\pi_{j+1,\tau}$ the entries of $2\lambda-\mathsf a'$ and~$2\lambda'-\mathsf a$ are twice the listed numbers plus $2w_{j+1}(\tau)$. For $j=0$ the source uses the parameter of the rows~\eqref{eq:tr-hc}. With $w_{j'}(\tau)=u_\tau+2j'r^8$ the entries of these two shifted lists are $2r^8(1+2(j-a'_i))$ at $i\ge k-1$, above $2w_{j+1}(\tau)-k$ at $i<k-1$, and within $t_r-1$ of $4(j+1-j')r^8$ on the block~$j'$. The negative signs, at the~$i$ with $a'_i>j$ and $a'_i-j$ odd, match the signature of~$\mathcal{Y}_j$. By $t_r=5r$, \eqref{eq:dat-order} and Lemma~\ref{lem:sizes}(4), (6), this gives the hypotheses of~(1) on entries and signs and the separation $\min(2r^8,3r^8-t_r/2,u_\tau)=2r^8$ of opposite signs. Lemma~\ref{lem:fc-decay} with $H_*=2r^8$ bounds $\abs{a_{\pi_{j,\tau}}(y)}$ by $\min(1,(2/\norm y_{\op})^{2r^8})$, integrable against the Haar density in Cartan coordinates, at most a constant times $\norm y_{\op}^{2n^2}$, as $n\le r^2$ (Lemma~\ref{lem:sizes}(3)). So~(1) applies.
\end{proof}

\begin{lemma}[Matrix coefficients of lowest $K$-types]\label{lem:fc-decay}
Let $\pi$ be a discrete series representation of $\U(p_+,p_-)$ with Harish-Chandra parameter $\lambda_1>\dots>\lambda_n$, $\rho$ the half-sum of the positive roots of this order, $\lambda^+=\lambda+\rho$, and $H_*>0$ with $\lambda^+_i-\lambda^+_{i+1}\ge H_*$ whenever the signs at $i$ and $i+1$ differ. Then, for $y=\mathsf k\exp\bigl(\sum_is_iX_i\bigr)\mathsf k'$ in Cartan coordinates, with $\mathsf k,\mathsf k'$ in the maximal compact subgroup and $s_i\ge0$ (the singular values of~$y$ are the~$e^{\pm s_i}$ and~$1$),
\begin{equation*}
 \abs{a_\pi(y)}\le\prod_i(\cosh s_i)^{-H_*}\le\bigl(2/\norm{y}_{\op}\bigr)^{H_*}\,.
\end{equation*}
\end{lemma}

\begin{proof}
Let $\Delta_A(g)$ be the principal minor of a matrix~$g$ on a set~$A$ of indices, $A_i$ the set of the first $i$ indices, and $\Delta_l(g)=\prod_{\nu\in\Z}\Delta_{\{i:l_i\ge\nu\}}(g)$ for an integral weight~$l$, the factors with $\nu\le0$ divided by $\det g$. Let $\Lambda=\lambda+\rho-2\rho_{\mathrm c}$, $\rho_{\mathrm c}$ the half-sum of the compact positive roots, be the highest weight of the lowest $K$-type~$V_\Lambda$, and $\mathbf u$ a Haar-distributed point of the maximal compact subgroup. On this subgroup $\Delta_\Lambda=a_\pi$, both being holomorphic and equal to $\prod_iz_i^{\Lambda_i}$ on the Gauss products $n_-zn_+$ of the complexification, so $c_\Lambda=\E\abs{\Delta_\Lambda(\mathbf u)}^2=1/\dim V_\Lambda$ (Lemma~\ref{lem:gau-uniform}(3)).

For $\mathsf p,\mathsf q$ in the maximal compact subgroup and $h$ positive definite in the group, Flensted-Jensen's formula gives
\begin{equation*}
 a_\pi(\mathsf ph\mathsf q^{-1})=\frac{\E\bigl[\Delta_\Lambda(\mathsf p\mathbf u)\,\overline{\Delta_\Lambda(\mathsf q\mathbf u)}\big/\Delta_{-\lambda^+}(\mathbf u^*h\mathbf u)\bigr]}{\E\abs{\Delta_\Lambda(\mathbf u)}^2}\,.
\end{equation*}
This is~\cite[\S6.3, eq.~(26), p.~220]{SunFormula} at the positive element $h^{1/2}$. There the integral over the maximal compact subgroup is the mean at one Haar-distributed point~$\mathbf u$ entering all three factors, and the constant is forced by $a_\pi(1)=1$. As $\det(\mathbf u^*h\mathbf u)=1$, the denominator is the product $\prod_{i<n}\Delta_{A_i^{\mathrm c}}(\mathbf u^*h\mathbf u)^{\lambda^+_i-\lambda^+_{i+1}}$ of trailing principal minors.

So $a_\pi(y)$, $y=\mathsf kh\mathsf k'$, is a mean at~$\mathbf u$ with a positive weight. By Cauchy--Schwarz at the Haar-distributed points $\mathsf k\mathbf u$, $\mathsf k'^{-1}\mathbf u$ and $\prod_i\cosh s_i\ge\norm y_{\op}/2$, it suffices to bound the denominator below by $\prod_i(\cosh s_i)^{H_*}$ at each value~$\mathsf u$ of~$\mathbf u$. Let $\Delta_A=\Delta_A(\Gamma)$, $\Gamma=\mathsf u^*h\mathsf u$, be the covariance determinant of $\xi_A=(\xi_i)_{i\in A}$ for a centered Gaussian vector~$\xi$ with covariance~$\Gamma$. By Lemma~\ref{lem:dict-schur}, $\Delta_{A\cup B}=\Delta_A\det\mathrm{Cov}(\xi_B\mid\xi_A)$ for disjoint $A,B$. Conditioning on more coordinates lowers the conditional covariance by that of an independent term, so comparing $\xi_{B\smallsetminus A}$ given~$\xi_A$ and given~$\xi_{A\cap B}$ gives $\Delta_{A\cup B}\Delta_{A\cap B}\le\Delta_A\Delta_B$. As $\mathsf u$ commutes with the signature matrix~$\sigma$, $\Gamma^{-1}=\sigma\Gamma\sigma$, $\det\Gamma=1$, and the minors of~$\Gamma$ on the indices of each sign are $\prod_i\cosh s_i$. By the Gaussian density, $\xi_A$ given $\xi_{A^{\mathrm c}}$ has covariance $(\sigma_A\Gamma_A\sigma_A)^{-1}$, so $\Delta_A=\Delta_{A^{\mathrm c}}$, and the inequality at $B=A^{\mathrm c}$ gives $\Delta_A\ge1$. Let $A'_l$ be the union of the first $l$ of the $L$ maximal runs of equal sign. The inequality bounds the minor of the $l$-th run by $\Delta_{A'_l}\Delta_{A'_{l-1}}$ ($A=A'_l$, $B=A'^{\mathrm c}_{l-1}$), and the minor of each sign by the product of those of its runs, so that $\prod_i(\cosh s_i)^2\le\prod_{0<l<L}\Delta_{A'_l}^2$. As $\Delta_A=\Delta_{A^{\mathrm c}}\ge1$ and the exponents are positive, and at least~$H_*$ at the ends of the runs, the denominator is $\prod_{i<n}\Delta_{A_i}^{\lambda^+_i-\lambda^+_{i+1}}\ge\prod_{0<l<L}\Delta_{A'_l}^{H_*}\ge\prod_i(\cosh s_i)^{H_*}$.
\end{proof}

\begin{lemma}[Convergence]\label{lem:fc-convergence}
\begin{enumerate}
\item Let $\mathbb V,\mathbb V'$ be Hermitian spaces over~$E$ of dimensions $n,n'$, let $\omega$ be a Weil representation of $\U(\mathbb V)\times\U(\mathbb V')$ on Schwartz functions on a maximal isotropic subspace~$X$ of $\Hom_E(\mathbb V,\mathbb V')$ (Section~\ref{subsec:nor-weil}), and let $\varphi$ be a Schwartz function. Let $\Omega_f\subset\U(\mathbb V)(\A_{F,f})$ be a compact set with $\U(\mathbb V)(F)\Omega_f=\U(\mathbb V)(\A_{F,f})$, and $\Omega'_f$ likewise for~$\mathbb V'$. We write $\norm{u_\infty}$ for the product over the real places of the operator norms in fixed bases. There are $C,A>0$, with~$C$ a Schwartz seminorm of the real component of~$\varphi$ when its finite component is fixed, such that the absolute winding sum satisfies $\sum_{\xi\in X(F)}\abs{(\omega(u,u')\varphi)(\xi)}\le C\bigl(\norm{u_\infty}\norm{u'_\infty}\bigr)^A$ for $u_f\in\Omega_f$ and $u'_f\in\Omega'_f$. The same holds for real derivatives of~$\varphi$, and a real translation~$y$ multiplies the bound by at most $C(1+\norm y_{\op})^{3nn'+4}$ at each real place. So $\abs{\theta(\omega(u,u')\varphi)}\le C(\mathrm{ht}(u)\mathrm{ht}(u'))^A$ for all $u,u'$, where the \textbf{height} $\mathrm{ht}(u)$ is the infimum of $\norm{(\gamma u)_\infty}$ over the rational~$\gamma$ with $(\gamma u)_f\in\Omega_f$, and likewise for~$u'$.
\item Let $0\le j<m$. If $v$ is a rapidly decreasing automorphic form on $\U(\mathcal{Y}_j)$ fixed by every $\mathsf E_{\pi_{j,\tau}}$, then $I_jv$ converges absolutely. It is fixed by every $\mathsf E_{\pi_{j+1,\tau}}$. The integral $I_jv$ is cuspidal, rapidly decreasing and bounded. The transposed integral over $[\U(\mathcal{Y}_{j+1})]$ converges absolutely on rapidly decreasing automorphic forms fixed by the projections of the contragredients of the~$\pi_{j+1,\tau}$. Its value is fixed by the projections of the contragredients of the~$\pi_{j,\tau}$. It is cuspidal, rapidly decreasing and bounded.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By the winding formula~\eqref{eq:winding-formula} at time~$R^2$ and the Markov property at time $R^2-1$ with the spectral sum~\eqref{eq:torus-kernel}, a ball of radius $R\ge1$ contains at most $e^{1/2}(2\pi R^2)^{l/2}p^\Lambda_1(0)$ points of a lattice coset in~$\R^l$. Dyadic summation, the Sobolev inequality and the action of~$y$ on $3nn'+4$ operators of multiplication by a coordinate or of differentiation, with coefficients $O(\norm y_{\op})$, give the bounds, the one for~$\theta$ by rational invariance.

(2) By~(1) and reduction theory~\cite{BorelJacquet1979}, $I_jv$ converges absolutely. The kernel $\deg(\pi_{j,\tau})\overline{a_{\pi_{j,\tau}}}$ of~$\mathsf E_{\pi_{j,\tau}}$ is $O((2/\norm y_{\op})^{2r^8})$ (Lemmas~\ref{lem:fc-theta-real}(2), \ref{lem:fc-decay}). This kernel is integrable against $(1+\norm y_{\op})^{3nn'+4}$ times the Haar density, at most a constant times $\norm y_{\op}^{2n^2}$, as $2r^8>5r^4+r^2+5$ for $n,n'\le r^2$ (Lemma~\ref{lem:sizes}(3)). The projection~$\mathsf E_{\pi_{j,\tau}}$ therefore moves onto the kernel of~$I_j$ by right invariance of the Haar law (Section~\ref{subsec:fc-real}), where on~$\varphi_j$ it is $\mathsf E_{\pi^\vee_{j,\tau}}=\mathsf E_{\pi_{j+1,\tau}}$ (Lemma~\ref{lem:fc-theta-real}). As $a_{\pi_{j+1,\tau}}$ integrates to zero over conjugates of the real points of unipotent radicals~\cite{HarishChandra1966}, $I_jv$ is cuspidal. Being finite under the maximal compact subgroup and the center, it is rapidly decreasing and bounded~\cite{BorelJacquet1979}. Transposed integrals are treated alike, and the cuspidality argument applies to $P^\circ\phi$ (Lemma~\ref{lem:fc-recursion}(1)).
\end{proof}

By Lemma~\ref{lem:fc-convergence}(2), $I_{m-1}\cdots I_0v$, $v\in\mathcal A_0$, is fixed by every $\mathsf E_{\pi_{m,\tau}}$, which gives it the form~\eqref{eq:row-scalar} with $\kappa_m$ the weight of~$\pi_{m,\tau}$ (Lemma~\ref{lem:nor-terminal}(2)). The representation~$\pi_{0,\tau}$ is generated by the rows (Section~\ref{sec:translate}).

\subsection{Fourier coefficients, Bessel subgroups and the recursion}\label{subsec:fc-bessel}

Here we define the Bessel--Fourier coefficients and unfold one stage of the tower (Lemmas~\ref{lem:fc-recursion} and~\ref{lem:fc-unfold}). For $0\le j<m$ let $e_0,\dots,e_{m-2-j}$ be the standard basis of the summand $\mathbb S_{m-1-j}$ of~\eqref{eq:row-tower} (Definition~\ref{def:nor-levels}(1)), $z$ its middle vector for even~$j$. Grade $\mathcal{Y}_j$ by $0$ on~$\mathcal{X}_j$ and $m-2-j-2i$ on~$e_i$, and $\mathcal{Y}_m$ by~$0$, and let $\mathcal{Y}_j^{>\delta}$ be the span of the basis vectors of degree above~$\delta$. The \textbf{Bessel subgroup} $\mathcal B_j\subset\U(\mathcal{Y}_j)$ consists of the~$u$ with $ue_i\in e_i+\mathcal{Y}_j^{>\deg e_i}$ whenever $\deg e_i\ge0$, and $\mathcal B_m=\U(\mathcal{Y}_m)$. Then $\mathcal B_j=\mathcal B^{\mathrm u}_j\rtimes\U(\mathcal{X}_j)$ with $u-1$ raising degrees on~$\mathcal B^{\mathrm u}_j$, and $\mathcal N_j$ is the normal subgroup where it raises them by at least two. As $\U(\mathcal{X}_j)$ is anisotropic, $[\mathcal B_j]$ is compact~\cite{BorelJacquet1979}, with the measure of Definition~\ref{def:nor-levels}(2). Let $\jmath$, \eqref{eq:nor-symplectic} and~$\psi_E$ be as in Section~\ref{subsec:nor-weil}, put $c_*=-(\jmath p_0p_1\varpi_E)^{-1}\in F$~\eqref{eq:dat-different}, and let $(e'_i)$ be the standard basis of the summand~$\mathbb S_{m-2-j}$ of~$\mathcal{Y}_{j+1}$ when $j<m-1$. The map $\mathsf T_j\colon\mathcal{Y}_j\to\mathcal{Y}_{j+1}$ kills $\mathcal{X}_j$ and $e_{m-2-j}$ and sends $e_i$ to $\lambda_ie'_i$. Here $\lambda_i=1$, $-Nc_*$, $c_*$ for $\deg e_i>0$, $=0$, $<0$ if $j$ is even, and $\lambda_i=c_*$, $1$ for $\deg e_i>0$, $<0$ if $j$ is odd. Put $\mathsf T_{m-1}=0$. The map~$\mathsf T_j$ lowers degrees by one, $\mathsf T_j^*\mathsf T_j$ kills $\mathcal{X}_j$ and maps $e_i$ to a nonzero multiple of $e_{i+1}$ ($i<m-2-j$), and $\mathsf T_j\mathsf T_j^*=\mathsf T_{j+1}^*\mathsf T_{j+1}$. The \textbf{Bessel character} $\psi_j(u)=\psi_E(\tfrac\jmath2\tr(\mathsf T_j^*\mathsf T_ju))$ of $\mathcal N_j(\A_F)$ is trivial on $\mathcal N_j(F)$ and invariant under $\U(\mathcal{X}_j)$. At $j=m$, put $\mathcal N_m=\{1\}$ and let $\psi_m$ be its trivial character. We consider continuous functions on $\U(\mathcal{Y}_j)(\A_F)$ that are left invariant under $\mathcal B_j(F)$ and left $\psi_j$-equivariant under $\mathcal N_j(\A_F)$.

The kernel of~$I_j$ is the winding sum for the Weil representation~$\omega_j$ of $\mathbb M_j=\Hom_E(\mathcal{Y}_j,\mathcal{Y}_{j+1})$, on which $(u,u')$ acts by $\mathsf M\mapsto u'\mathsf Mu^{-1}$. The operator $\omega_j(u,u')$ conjugates the Heisenberg operator $U(\mathsf M)$~\eqref{eq:nor-heisenberg} to $U(u'\mathsf Mu^{-1})$. For $\epsilon\in\{0,1\}$ the map from a source basis vector~$e$ to a target basis vector~$e'$ has degree $\epsilon\deg e'-\deg e$. The maps of positive degree span an isotropic $\mathfrak n^\epsilon_+$, whose annihilator $\mathfrak n^\epsilon_{\ge0}$ is spanned by those of nonnegative degree. For a Haar-distributed point~$\mathbf n$ of $\mathfrak n^\epsilon_+(F)\backslash\mathfrak n^\epsilon_+(\A_F)$ put
\begin{equation}\label{eq:fc-CT}
 \mathrm{CT}^\epsilon(w;v)=\E\bigl[\theta\bigl(U(\mathbf n)U(w)v\bigr)\bigr]\,,\qquad\mathrm{CT}=\mathrm{CT}^1\,,
\end{equation}
the \textbf{Fourier coefficient} of index~$w\in\mathbb M_j(F)/\mathfrak n^\epsilon_{\ge0}(F)$. In a mixed model the indices are the classes of the dual coordinates of the lifted endpoints. Nontrivial characters have mean zero at~$\mathbf n$ (Lemma~\ref{lem:dict-phase}(1)), so $\theta=\sum_w\mathrm{CT}^\epsilon(w;\cdot)$~\cite{Weil1964,Tate1967}. Here $\mathrm{CT}^\epsilon(0;v)$ is the \textbf{constant term}, the winding sum of the value of~$v$ at zero in the dual coordinates.

Fix a twist~$\vartheta$, a column~$\phi$ and points $\mathsf x_j\in\U(\mathcal{Y}_j)(\A_F)$ ($j<m$) with finite components~$\mathsf y_j$, and let $\omega_j,\varphi_j$ be the data of~$I_j$ (Section~\ref{subsec:row-theta}). The \textbf{Bessel--Fourier coefficients} are $\mathfrak P_0(u)=\sum_{\gamma\in\mathcal B_0(F)}\mathsf C_\phi(\gamma u)$ and, for $\mathbf r$ Haar-distributed in $[\mathcal B_j]$ and independent of~$\mathbf n$,
\begin{equation}\label{eq:fc-recursion}
 \mathfrak P_{j+1}(h)=\vol([\mathcal B_j])\,\E\bigl[\mathfrak P_j(\mathbf r\mathsf x_j)\,\mathrm{CT}\bigl(\mathsf T_j;\omega_j(\mathbf r\mathsf x_j,h)\varphi_j\bigr)\bigr]\qquad\bigl(h\in\U(\mathcal{Y}_{j+1})(\A_F)\bigr)\,.
\end{equation}
The functions~$\mathsf C_\phi$ are integrable (\eqref{eq:tr-seed}, Proposition~\ref{prop:tr-bessel}(3)) with bounded absolute periodization (Proposition~\ref{prop:tr-unfolding}(1)).

\begin{lemma}\label{lem:fc-recursion}
\begin{enumerate}
\item The series for $P^\circ\phi$ and~$\mathfrak P_0$ and the integrals in~\eqref{eq:fc-recursion} and in Lemmas~\ref{lem:fc-unfold} to~\ref{lem:fc-finite} converge absolutely, and $P^\circ\phi$ is bounded and fixed by every $\mathsf E_{\pi_{0,\tau}}$.
\item The function~$\mathfrak P_0$ is continuous, left invariant under $\mathcal B_0(F)$ and left $\psi_0$-equivariant under $\mathcal N_0(\A_F)$. It vanishes outside $\mathcal B_0(\A_F)\,\U(\mathcal{Y}_0)(F\otimes\R)\,\mathsf K^1$. For $n\in\mathcal B^{\mathrm u}_0(\A_F)$, $a\in\U(\mathcal{X}_0)(\A_F)$, $\xi\in\U(\mathcal{Y}_0)(F\otimes\R)$ and $y\in\mathsf K^1$, we have $\mathfrak P_0(na\xi y)=\psi_0(n)\,\ell_\xi\bigl(\varrho(\bar a_\infty)^{-1}\phi(a_f)\bigr)$. Here $\ell_\xi$ is a linear functional depending only on~$\xi$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from the compactness of the $[\mathcal B_j]$, the polynomial growth of the kernels (Lemma~\ref{lem:fc-convergence}(1)) and Proposition~\ref{prop:tr-bessel}. For~(2), use~\eqref{eq:tr-seed} in the sum defining~$\mathfrak P_0$, the stabilizers of the level structures being trivial (Lemma~\ref{lem:tr-marked}(1)), and apply Proposition~\ref{prop:tr-bessel}(2). Its character~$\chi$ is~$\psi_0$, as $\tr(\mathsf T_0^*\mathsf T_0n)=c_*(\mathrm{sr}(n)-\overline{\mathrm{sr}(n)})$ for the simple-root sum~$\mathrm{sr}$ of Section~\ref{subsec:tr-bessel-subgroup}.
\end{proof}

\begin{lemma}\label{lem:fc-unfold}
Let $0\le j<m$, let $\mathfrak P$ be a continuous function on $\U(\mathcal{Y}_j)(\A_F)$, left invariant under $\mathcal B_j(F)$ and left $\psi_j$-equivariant under $\mathcal N_j(\A_F)$, let $v$ be a Schwartz function of the pair $(\mathcal{Y}_j,\mathcal{Y}_{j+1})$, $\mathsf x\in\U(\mathcal{Y}_j)(\A_F)$, and $\mathsf f$ a smooth rapidly decreasing automorphic form on $\U(\mathcal{Y}_{j+1})$. Suppose that the absolute integrals are finite. Then, for $\mathbf r$ Haar-distributed in $[\mathcal B_j]$,
\begin{equation}\label{eq:fc-unfold}
 \vol([\mathcal B_j])\,\E\Bigl[\mathfrak P(\mathbf r\mathsf x)\int_{[\U(\mathcal{Y}_{j+1})]}\theta\bigl(\omega_j(\mathbf r\mathsf x,h)v\bigr)\mathsf f(h)\,\dd h\Bigr]=\int_{\mathcal B_{j+1}(F)\backslash\U(\mathcal{Y}_{j+1})(\A_F)}\mathfrak P'(h)\,\mathsf f(h)\,\dd h\,,
\end{equation}
where $\mathfrak P'$, the right-hand side of~\eqref{eq:fc-recursion} with $\mathfrak P,v,\mathsf x$ for $\mathfrak P_j,\varphi_j,\mathsf x_j$, is continuous, left invariant under $\mathcal B_{j+1}(F)$ and left $\psi_{j+1}$-equivariant under $\mathcal N_{j+1}(\A_F)$.
\end{lemma}

\begin{proof}
For $u\in\mathcal N_j(\A_F)$, which acts trivially on $\mathfrak n^\epsilon_{\ge0}/\mathfrak n^\epsilon_+$, we have $\mathrm{CT}^\epsilon(w;\omega_j(u)v')=\mathrm{CT}^\epsilon(wu;v')$, and for $x\in\mathfrak n^\epsilon_+(\A_F)$, $U(\mathbf n)U(w+x)=\psi_E(-\frac\jmath2\tr(w^*x))U(\mathbf n+x)U(w)$~\eqref{eq:nor-heisenberg}, with $\mathbf n+x$ distributed as~$\mathbf n$. So the $\psi_j$-equivariance of~$\mathfrak P$ and $\tr(\mathsf T_j^*\mathsf T_j)=0$ give, for $\Phi_w(\mathsf r)=\mathfrak P(\mathsf r\mathsf x)\,\mathrm{CT}^\epsilon(w;\omega_j(\mathsf r\mathsf x,h)v)$ and $u$ in the group $\mathcal N^w_j(\A_F)$ of the $u\in\mathcal N_j(\A_F)$ with $w(u-1)\in\mathfrak n^\epsilon_+(\A_F)$,
\begin{equation}\label{eq:fc-multiplier}
 \Phi_w(u\mathsf r)=\chi_w(u)\,\Phi_w(\mathsf r)\,,\qquad\chi_w(u)=\psi_E\Bigl(\frac\jmath2\tr\bigl((\mathsf T_j^*\mathsf T_j-w^*w)(u-1)\bigr)\Bigr)\,.
\end{equation}
As $\Phi_w(\gamma\mathsf r)=\Phi_{w\gamma}(\mathsf r)$ on $\mathcal N_j(F)$, Proposition~\ref{prop:dict-unfold}(2) turns an orbit of indices into the integral of~$\Phi_w$ over $\Gamma_w\backslash\mathcal N_j(\A_F)$, $\Gamma_w$ the stabilizer, which normalizes the unipotent group~$\mathcal N^w_j$ ($w(\gamma-1)$ having nonnegative degree). By the tower property along the compact fibers $[\mathcal N^w_j]$, this is an integral of means $\E[\Phi_w(\mathbf n'g)]$ at a Haar-distributed point~$\mathbf n'$ of $[\mathcal N^w_j]$. By~\eqref{eq:fc-multiplier} applied twice, $\Phi_w(\mathbf n'ug)=\chi_w(u)\Phi_w(\mathbf n'g)$. The point $\mathbf n'u$ has the same law as~$\mathbf n'$. If $\chi_w(u)\ne1$ for some $u\in\mathcal N^w_j(\A_F)$, the orbit contributes zero. Thus only indices with $\chi_w$ trivial on $\mathcal N^w_j(\A_F)$ may contribute.

For adelic $v_0,v_1$ with $(v_0,v_0)=(v_1,v_0)=0$ the \textbf{Eichler transformation}
\begin{equation}\label{eq:fc-test}
 u=1+v_0v_1^*-v_1v_0^*-\tfrac12(v_1,v_1)\,v_0v_0^*\,,\qquad v^*=(v,\cdot)\,,
\end{equation}
is an isometry. If $v_0$ is supported in degrees at least $\max(1,q+2)$, $v_1$ is a multiple of a basis vector of degree~$-q$, $wv_0$ has weights above $\max(q,-1)$ and the weights of $wv_1$ plus the degrees of~$v_0$ are positive, then the Eichler transformations for $(v_0,sv_1)$, $s\in\A_E$, lie in $\mathcal N^w_j(\A_F)$ and have $\chi_w=\psi_E(\jmath\bar{s}\Delta)$, $\Delta=(\mathsf T_jv_1,\mathsf T_jv_0)-(wv_1,wv_0)$. For rational $v_0,v_1$, $\Delta\in E$, and this character of~$s$ is nontrivial unless $\Delta=0$. Hence an index with $\chi_w$ trivial on $\mathcal N^w_j(\A_F)$ satisfies $(wv_1,wv_0)=(\mathsf T_jv_1,\mathsf T_jv_0)$ for all such rational pairs.

For $\epsilon=0$ the index is $w$ restricted to~$\mathcal{Y}_j^{>0}$. Assume $\chi_w$ is trivial on $\mathcal N^w_j(\A_F)$. The Eichler transformations for the pairs $(e_i,se_a)$ with $\deg e_i,\deg e_a>0$ show that its columns $we_i$, $\deg e_i>0$, have the same, possibly singular, Gram matrix as the vectors $\mathsf T_je_i$, which are multiples of distinct target basis vectors. These columns are independent. Indeed, suppose that a nonzero rational $x\in\mathcal{Y}_j^{>0}$ satisfies $wx=0$, let $\delta_0$ be its least degree, and let $e$ be the basis vector of~$\mathbb S_{m-1-j}$ of degree $2-\delta_0$. Then $\Delta=(e,\mathsf T_j^*\mathsf T_jx)\ne0$, so the Eichler transformation for $(x,se)$ gives a nontrivial character of~$s$, a contradiction. Two linearly independent families with the same Gram matrix in a nondegenerate Hermitian space over~$E$ differ by an isometry of the space (Witt's extension theorem~\cite{Scharlau1985}). The indices with $\chi_w$ trivial on $\mathcal N^w_j(\A_F)$ are therefore the disjoint translates by $\mathcal B_{j+1}(F)\backslash\U(\mathcal{Y}_{j+1})(F)$ of the indices aligned with~$\mathsf T_j$. The sum over the aligned indices is the same in both models.

For $\epsilon=1$ the Eichler transformations with $v_0$ the basis vector of~$\mathbb S_{m-1-j}$ of degree $1-\delta'$, $v_1=e_a$ and $q=-\deg e_a\ge0$ fix, by induction on the target degree~$\delta'$, the columns $we_a$ to the $\mathsf T_je_a$, alignment fixing the positive columns. So the indices with $\chi_w$ trivial on $\mathcal N^w_j(\A_F)$ are the translates of~$\mathsf T_j$ by $\mathcal B_{j+1}(F)\backslash\U(\mathcal{Y}_{j+1})(F)$, and unfolding them against~$\mathsf f$ (Proposition~\ref{prop:dict-unfold}(2)) gives~\eqref{eq:fc-unfold}. The function $\mathfrak P'$ is continuous, left invariant under $\mathcal B_{j+1}(F)$ and left $\psi_{j+1}$-equivariant under $\mathcal N_{j+1}(\A_F)$, as rational elements of~$\mathcal B_{j+1}$ change~$\mathsf T_j$ by maps of nonnegative degree and the Heisenberg phase of $(u'-1)\mathsf T_j$, $u'\in\mathcal N_{j+1}(\A_F)$, is $\psi_{j+1}(u')$.
\end{proof}

\subsection{Pairing consecutive stages}\label{subsec:fc-pair}
Stages $2i\to2i+1\to2i+2$ combine into two definite winding integrals. After the adjoint on the first factor, $\omega_{2i}\otimes\omega_{2i+1}$ is the Weil representation of $\widetilde{\mathbb M}_i=\Hom_E(\mathcal{Y}_{2i+1},\mathcal{Y}_{2i}^-\oplus\mathcal{Y}_{2i+2})$, where $\mathcal{Y}^-$ is $\mathcal{Y}$ with the negated form. Its winding sum is the product of the two winding sums.

\begin{lemma}[Fock decomposition]\label{lem:fc-schur-pairing}
Let $n'=n+t$ with $t\ge1$, and let $\U(n)\times\U(n')$ act on the polynomials on $\Hom(\C^n,\C^{n'})$ by $\mathsf P\mapsto\chi(\mathsf k,\mathsf k')\,\mathsf P(\mathsf k'^{\mathrm T}\cdot\,\bar{\mathsf k})$, where $\chi$ is a character (with the twist~$\chi$ of~\eqref{eq:nor-fock} this is the action of a definite pair). Let $Z$ be an $n'\times n$ matrix of independent standard complex Gaussian entries.
\begin{enumerate}
\item The polynomials of degree~$q'$ are the sum, orthogonal for $\E[\overline{\mathsf P(Z)}\mathsf P'(Z)]$, over the partitions~$\lambda$ of~$q'$ with at most $n$ parts, of irreducible summands $\chi\otimes S_\lambda(\C^n)\otimes S_\lambda(\C^{n'})^*$. In each summand the source group acts on $S_\lambda(\C^n)$ and the target group on its partner $S_\lambda(\C^{n'})^*$, through the conjugate matrices $\bar{\mathsf k}$ and~$\bar{\mathsf k}'$ and with the twist~$\chi$.
\item Let $\pi$ be an irreducible representation of $\U(n)$, $\pi_{bb'}$ its matrix coefficients and $\mathsf S_{ab}$ the matrix-coefficient polynomials of the summand containing~$\pi$, both in orthonormal bases, $\mathbf k$ Haar-distributed in $\U(n)$, and $\varphi$ a Schwartz vector. Then $\dim\pi\cdot\E[\overline{\pi_{bb'}(\mathbf k)}\,\omega(\mathbf k)\varphi]=\sum_a\ell(a)\,\mathsf S_{ab}$, with $\ell$ a functional on the $\U(n')$-type of the summand depending only on $\varphi$ and~$b'$. For the entries~$\mathsf S_{ab}$ of~$S_\lambda$ in any bases, $\theta(\mathsf S_{ab}\otimes v)=\mathsf S_{ab}(\partial)H_v(0)$ for the generating function~$H_v$ of~\eqref{eq:row-generating}. This is the Gaussian moment $\E[H_v(Z)\,\mathsf S_{ab}(\overline Z)]$ when $e^{-\abs Z^2/2}\abs{H_v}$ is bounded (Lemma~\ref{lem:gau-reproducing}). In the bases of Section~\ref{subsec:nor-chain} it is $\varsigma_{\mathrm F}^{-\abs\lambda}$ times the $(a,b)$ entry of the Schur derivative matrix of Definition~\ref{def:nor-chain}(2).
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is the $(\GL_n,\GL_{n'})$ duality on the symmetric powers of $\C^n\otimes(\C^{n'})^*$~\cite{FultonHarris1991,Howe1989}. It is made orthogonal by Schur orthogonality at a Haar-distributed point of $\U(n)\times\U(n')$, which preserves the law of~$Z$ (Lemma~\ref{lem:gau-uniform}(3)). Part~(2) follows from Schur orthogonality at~$\mathbf k$, \eqref{eq:row-generating}, Lemma~\ref{lem:gau-reproducing} and $\mathfrak F_v(Z)=H_v(\varsigma_{\mathrm F}Z)$, the factorials of~\eqref{eq:gau-monomials} in the projection coefficients canceling those of~$H_v$.
\end{proof}

Let $j=2i<m$ and $l=(m-2-j)/2$. The summands $\mathbb S_{m-1-j}$ of~$\mathcal{Y}_j$ and $\mathbb S_{m-2-j}$ of~$\mathcal{Y}_{j+1}$ have dimensions $2l+1$ and~$2l$; let $z$ be the middle vector of the first. For $l>0$, the summand $\mathbb S_{m-3-j}$ of~$\mathcal{Y}_{j+2}$ has dimension $2l-1$ and middle vector~$z''$. As $\mathsf T_j\mathsf T_j^*=\mathsf T_{j+1}^*\mathsf T_{j+1}$, the map $\mathsf S=(\mathsf T_j^*,\mathsf T_{j+1})\in\widetilde{\mathbb M}_i$ is isotropic. For $l>0$, it sends the degree-one vector of~$\mathcal{Y}_{j+1}$ to $c_*(z+z'')$, which is isotropic, and the maps of degree zero go from $\mathcal{X}_{j+1}$ to $\mathcal{X}_j^-\oplus\mathcal{X}_{j+2}\oplus Ez\oplus Ez''$. For $l=0$, they go from $\mathcal{X}_{j+1}$ to $\mathcal{X}_j^-\oplus Ez\oplus\mathcal{Y}_m$, and $z/\pi_N$ is the last coordinate of $\mathcal{X}_m\supset\mathcal{Y}_m$. Let $\mathcal Z$ be the constant term along the maps of positive degree and, for $l>0$, along $\Hom(\mathcal{X}_{j+1},E(z+z''))$, with values in the Weil representation of the two definite pairs. On finite vectors the map~$\Xi_i$ translates by $\mathsf S_f=\alpha_E^{-1}\mathsf S$, takes the finite factor of~$\mathcal Z$ and undoes the adjoint. The vector $\Upsilon_i(\mathbf y)$, for finite points $\mathbf y=(\mathsf y_0,\dots,\mathsf y_m)$, is $\Xi_i$ of the finite part of $\omega_j(\mathsf y_j,\mathsf y_{j+1})\varphi_j\otimes\omega_{j+1}(\mathsf y_{j+1},\mathsf y_{j+2})\varphi_{j+1}$, and $\Upsilon(\mathbf y)=\bigotimes_{i<m/2}\Upsilon_i(\mathbf y)$.

\begin{lemma}\label{lem:fc-pair}
\begin{enumerate}
\item The function $\Upsilon(\mathbf y)$ depends only on the cosets $\mathsf y_j\mathsf J_j$. The map~$\Xi_i$ intertwines $\omega_j\otimes\omega_{j+1}$, restricted to the finite points of $\U(\mathcal{X}_j)\times\U(\mathcal{X}_{j+1})\times\U(\mathcal{X}_{j+2})$, with $\omega^{\mathcal{X}}_j\otimes\omega^{\mathcal{X}}_{j+1}$ of Definition~\ref{def:nor-chain}. For $j+2=m$ the third factor is $\U(\mathcal{Y}_m)$, acting on~$\mathcal{X}_m$ through $h\mapsto\diag(h,1)$.
\item Let $\phi\in\mathcal{V}_{\mathrm{ram}}$, $\mathsf y_0\in\mathsf K^1$ and $\mathsf y_m=1$. There is a function $c_\infty$ of the real components $\mathsf x_\infty$ of $\mathsf x_0,\dots,\mathsf x_{m-1}$ alone, the same for all twists, with
\begin{equation*}
 \inner{\mathsf f}{\mathfrak P_m}=c_\infty(\mathsf x_\infty)\,\inner{\mathsf f}{\mathrm{res}\,I^{\mathcal{X}}_\bullet\bigl(\Upsilon(\mathbf y)\bigr)\phi}\qquad(\mathsf f\in\mathcal{H}_\vartheta)\,,
\end{equation*}
where $\mathfrak P_m$ is viewed as an algebraic modular form (Definition~\ref{def:row-lift}).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Elements of~$\mathsf J_j$ fix the finite data and the determinant characters. Splitting characters depend on dimensions only through their parity (the paragraph on split places of Section~\ref{subsec:nor-weil}), and each group acts through the character of the other space~\eqref{eq:nor-split}. As $\mathcal{Y}_j$ and~$\mathcal{Y}_{j+2}$ have odd and $\mathcal{Y}_{j+1}$ and the~$\mathcal{X}$'s even dimension, both representations have the same characters on the three definite groups, the factors $\upsilon^{\mp1}$ on the middle one canceling. Then the constant term, the value at zero in variables dual to an isotropic subspace on which these groups act $E$-linearly, intertwines. At split places a change of variables turns the moduli of the indefinite pairs into those of the definite pairs, and elsewhere Definition~\ref{def:nor-chain}(3) applies.

(2) Apply~\eqref{eq:fc-recursion} twice at $\diag(h,1)\mathsf x$. The character of~$\mathfrak P_j$ cancels the phase of the index~$\mathsf T_j$~\eqref{eq:fc-multiplier}. A unipotent $u'\in\mathcal B_{j+1}$ turns it into $\mathsf Su'$, whose positive degrees the first constant term absorbs ($\mathsf S^*\mathsf S=0$) and whose degree-zero part, for $l>0$, is $c_*(z+z'')$ times the row $(u'-1)_1$ at the degree-one vector. This row is a homomorphism onto $\Hom(\mathcal{X}_{j+1},E)$ over $F$ and~$\A_F$ (by the Eichler transformations~\eqref{eq:fc-test}), so it carries the Haar law of the compact unipotent quotient to that of $[\Hom(\mathcal{X}_{j+1},E(z+z''))]$, and the conditional mean over the rows is the second constant term. The constant term factors over the places. Its finite factor $\Upsilon_i(\mathbf y)$ enters $I^{\mathcal{X}}_j$ and~$I^{\mathcal{X}}_{j+1}$ by~(1). Lemma~\ref{lem:fc-schur-pairing} turns the real compact means into a functional on the outgoing type. This functional is independent of the finite data, the input and the twist. The types match by~\eqref{eq:nor-fock} and Definition~\ref{def:nor-chain}(3). Induction from Lemma~\ref{lem:fc-recursion}(2), and Schur orthogonality at a Haar-distributed point of $\U(\mathcal{Y}_m)(F\otimes\R)$ with the multiplicity one of Lemma~\ref{lem:nor-terminal}, give $c_\infty(\mathsf x_\infty)$.
\end{proof}

\subsection{Finite cosets and the proof of Proposition~\ref{prop:fc-period-identity}}\label{subsec:fc-cosets}

Here we show that the Bessel--Fourier coefficients vanish off finitely many double cosets of the finite points (Lemma~\ref{lem:fc-support}), write the period as a finite sum over cosets (Lemma~\ref{lem:fc-finite}) and prove Proposition~\ref{prop:fc-period-identity}. For $\mathsf y\in\U(\mathcal{Y}_j)(\A_{F,f})$ and a finite place~$w$, let $\mathrm{val}_i(w)$ be the valuation of the $i$-th diagonal entry in the~$\mathbb S_{m-1-j}$ coordinates of a basis of $\mathsf y\Lambda^{\mathcal{Y}}_j\otimes\calO_{E_w}$ triangular for the flag of the standard basis vectors of~$\mathbb S_{m-1-j}$ in decreasing degree, with $\Lambda^{\mathcal{Y}}_j$ as in Definition~\ref{def:nor-levels}(1). Let $\mathrm{val}^0_i(w)$ be its value at $\mathsf y=1$. As a function of~$\mathsf y$, $\mathrm{val}_i(w)$ is invariant under $\mathcal B_{j,f}=\mathcal B_j(\A_{F,f})$ on the left and~$\mathsf K^{\mathcal{Y}}_j$ on the right. By~\eqref{eq:nor-alpha}, $\ord_wc_*=\ord_w(\alpha'\bar\alpha')$ for the~$\alpha'$ of Definition~\ref{def:nor-levels}(1).

\begin{lemma}\label{lem:fc-support}
\begin{enumerate}
\item The $\mathrm{val}_i(w)$ with $2i\le m-2-j$ determine the double coset $\mathcal B_{j,f}\,\mathsf y\,\mathsf K^{\mathcal{Y}}_j$.
\item Let $\phi\in\mathcal{V}_{\mathrm{ram}}$ and $\mathsf y_0\in\mathsf K^1$. If $\mathfrak P_j$ does not vanish at a point with finite component~$\mathsf y$, then $\abs{\mathrm{val}_i(w)-\mathrm{val}^0_i(w)}\le j\,\ind_{Q_\vartheta\cup\bar Q_\vartheta}(w)$ for all $i$ and~$w$.
\item So these points lie in finitely many double cosets $\mathcal B_{j,f}\backslash\U(\mathcal{Y}_j)(\A_{F,f})/\mathsf J_j$, with representatives that equal one off $\Sigma_{01}\cup Q_\vartheta\cup\bar Q_\vartheta$ and lie in~$\mathsf K^{\mathcal{Y}}_j$ at~$\Sigma_{01}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Adapted frames with the same valuations have, after unit rescaling, equal Gram matrices. Their reductions differ by an isometry (Witt's extension theorem over the residue field~\cite{Taylor1992} at inert places, linear algebra on $V\oplus V^*$ at split places, Lemma~\ref{lem:tr-unramified}). Hensel's lemma for $L+L^*=R$, solvable as the residue trace is surjective, lifts it to an integral isometry, which lies in~$\mathcal B_{j,f}$ by triangularity.

(2) By induction from Lemma~\ref{lem:fc-recursion}(2). The translations~$x$ of positive degree by $\mathfrak b\widehat\calO_E$, where $\mathfrak b$ generates the ideals of $\Sigma_{01}\cup Q_\vartheta$, fix the finite datum, and $\mathbf n+x$ has the law of~$\mathbf n$. So they multiply each Fourier coefficient by the phase of their pairing with its index, and an index with nonzero coefficient annihilates them. Hence $A'^{-1}(\bar{\mathfrak b}/\alpha_E)X\Gamma^{-1}(A^*)^{-1}$ is integral for adapted basis matrices $A,A'$, the source Gram matrix~$\Gamma$ and some~$X$ equal to $\mathsf T_j$ in negative degree. Its entry in row~$i$ and column $m-2-j-i$, where the factor $-N$ of~$\mathsf T_j$ cancels the $-1/N$ of~$\Gamma^{-1}$, gives $\mathrm{val}'_i(w)+\mathrm{val}_{m-2-j-i}(\bar w)\le-\ord_w\alpha'+\ind_{\bar Q_\vartheta}(w)+\epsilon_i\ord_wc_*$ for the target valuations~$\mathrm{val}'_i$ and some $\epsilon_i\in\{0,1\}$, with equality without the indicator at $\mathsf y=1$. Self-duality gives $\mathrm{val}'_i(w)+\mathrm{val}'_{m-3-j-i}(\bar w)\ge0$, except possibly $-1$ at the middle of an odd-dimensional~$\mathbb S_{m-2-j}$ above~$N$. This case is excluded, as the central element~$z_w$ then passes through the paired integrals (Lemma~\ref{lem:fc-pair}(1)) and $(1-z_w)\phi'$ gives zero. Here $\phi'$ is a column with $\phi=(1-z_w)\phi'$, which exists as $\phi\in\mathcal{V}_{\mathrm{ram}}$. The reversed conjugate index gives the lower bound.

(3) By~(1) and~(2), the points of~(2) lie in finitely many double cosets $\mathcal B_{j,f}\mathsf y\mathsf K^{\mathcal{Y}}_j$ with~$\mathsf y$ equal to one off $Q_\vartheta\cup\bar Q_\vartheta$. Each of them is the union of the finitely many $\mathcal B_{j,f}\mathsf y\mathsf k\mathsf J_j$ with $\mathsf k\in\mathsf K^{\mathcal{Y}}_j$ equal to one off $\Sigma_{01}\cup Q_\vartheta$, as $\mathsf J_j$ differs from~$\mathsf K^{\mathcal{Y}}_j$ only there. The places of~$Q_\vartheta$ lie over none of $p_0,p_1$ (Definition~\ref{def:row-twist}), so $\mathsf y=1$ at~$\Sigma_{01}$, and the representatives $\mathsf y\mathsf k$ are as stated.
\end{proof}

Put $\mathsf K^\sharp_0=\mathsf K^1$ and $\mathsf K^\sharp_j=\mathsf K^{\mathcal{Y}}_j$ for $j\ge1$, so that $\mathsf K_j\subset\mathcal B_{j,f}\cap\mathsf K^\sharp_j$ (Definition~\ref{def:nor-levels}(1)). In each double coset of Lemma~\ref{lem:fc-support}(3), at $j=0$ in each one in $\mathcal B_{0,f}\mathsf K^1$, choose a coset $\mathsf y\mathsf J_j$ with~$\mathsf y$ as in Lemma~\ref{lem:fc-support}(3), and with $\mathsf y\in\mathsf K^1$ if $j=0$. The set $\mathfrak C_j$ is the union of their orbits under $\mathcal B_{j,f}\cap\mathsf K^\sharp_j$. A coset $\mathsf y\mathsf J_j$ of~$\mathfrak C_j$ has the weight $i_{\mathsf y}^{-1}$, where $i_{\mathsf y}=[\mathcal B_{\mathsf y}:\mathcal B_{\mathsf y}\cap\mathsf K^\sharp_j]$ and $\mathcal B_{\mathsf y}=\mathcal B_{j,f}\cap\mathsf y\mathsf J_j\mathsf y^{-1}$.

\begin{lemma}\label{lem:fc-finite}
Each $i_{\mathsf y}$ divides a power of~$q_\vartheta$. If $Q_\vartheta=\varnothing$, then $\mathfrak C_j\subset\mathsf K^{\mathcal{Y}}_j/\mathsf J_j$ and $\abs{\mathfrak C_j}\le\mathfrak H$. There is $c_\infty\in\C$, independent of~$\vartheta$, such that with
\begin{equation}\label{eq:fc-tensor}
 \Upsilon_\vartheta=\sum_{\mathsf y_j\mathsf J_j\in\mathfrak C_j\ (0\le j<m)}\Bigl(\prod_{j<m}i_{\mathsf y_j}^{-1}\Bigr)\,\Upsilon(\mathsf y_0,\dots,\mathsf y_{m-1},1)\,,
\end{equation}
we have $\Theta_\vartheta P^\circ\phi=c_\infty\,\mathrm{res}\,I^{\mathcal{X}}_\bullet(\Upsilon_\vartheta)\phi$ for every $\phi\in\mathcal{V}_{\mathrm{ram}}$, and $\Upsilon_\vartheta$ is fixed by $\prod_{j<m}\omega^{\mathcal{X}}_j(b_j,b_{j+1})$ for all $b_j\in\mathsf K_j$, $b_m=1$.
\end{lemma}

\begin{proof}
Off $Q_\vartheta\cup\bar Q_\vartheta$ we have $\mathcal B_{\mathsf y}\subset\mathsf K^\sharp_j$, as $\mathsf y\in\mathsf K^\sharp_j$ there (by Lemma~\ref{lem:fc-support}(3), and by the choice $\mathsf y\in\mathsf K^1$ at $j=0$) and $\mathsf J_j\subset\mathsf K^\sharp_j$. Above a prime~$p$ congruence subgroups are pro-$p$, so the local factor of~$i_{\mathsf y}$ at a place above~$p$ is a power of~$p$. If $Q_\vartheta=\varnothing$, the chosen~$\mathsf y$ lie in~$\mathsf K^{\mathcal{Y}}_j$, so $\mathfrak C_j\subset\mathsf K^{\mathcal{Y}}_j/\mathsf J_j$. The reduction at~$\Sigma_{01}$ of a Haar-distributed point of~$\mathsf K^{\mathcal{Y}}_j$ determines its coset of~$\mathsf J_j$ and is uniform on a subgroup of $\prod_{w\in\Sigma_{01}}\GL_{\dim\mathcal{Y}_j}(k_w)$, so $\abs{\mathfrak C_j}\le[\mathsf K^{\mathcal{Y}}_j:\mathsf J_j]\le\mathfrak H$. Let $\mathbf b$ be a Haar-distributed point of $\mathcal B_{j,f}\cap\mathsf K^\sharp_j$, a group given mass one. Then $\mathbf b\mathsf y\mathsf J_j$ is uniform on the orbit of $\mathsf y\mathsf J_j$ (Lemma~\ref{lem:gau-uniform}(4)), so $\vol(\mathcal B_{\mathsf y})=i_{\mathsf y}\Prob(\mathbf b\mathsf y\mathsf J_j=\mathsf y\mathsf J_j)$ is the inverse total weight of that orbit. As the double coset of $\mathsf y\mathsf J_j$ has quotient mass $\vol(\mathsf J_j)/\vol(\mathcal B_{\mathsf y})$, integrals of functions of the cosets over $\mathcal B_{j,f}\backslash\U(\mathcal{Y}_j)(\A_{F,f})$ are $\vol(\mathsf J_j)=1/c_j$ times weighted sums over~$\mathfrak C_j$ (Lemma~\ref{lem:gau-quotient}). Unfolding $\inner{\mathsf f}{\Theta_\vartheta P^\circ\phi}$, $\mathsf f\in\mathcal{H}_\vartheta$, stage by stage, a tower of conditional means (Lemmas~\ref{lem:fc-convergence}(2) and~\ref{lem:fc-unfold}, Proposition~\ref{prop:dict-unfold}(2)), and applying Lemmas~\ref{lem:fc-pair}(2) and~\ref{lem:fc-support} give the identity. Here $c_\infty$ is the real integral, which converges by Lemma~\ref{lem:fc-recursion}(1) if a finite term is nonzero ($c_\infty=0$ otherwise). The invariance follows from Lemma~\ref{lem:fc-pair}(1), as $\prod_j\omega^{\mathcal{X}}_j(b_j,b_{j+1})$ translates the~$\mathsf y_j$ by the~$b_j$, preserving the uniform law on each orbit in~$\mathfrak C_j$ and the weights.
\end{proof}

\emph{Proof of Proposition~\ref{prop:fc-period-identity}.} There is $C_{\mathrm{fin}}\in\C$, independent of~$\vartheta$, such that each tuple~$\mathbf y$ in~\eqref{eq:fc-tensor} has $\Upsilon(\mathbf y)=\sum_{\boldsymbol\gamma\in\mathsf A(q_\vartheta)}r_{\boldsymbol\gamma}C_{\mathrm{fin}}V(\boldsymbol\gamma)$ with finitely many $r_{\boldsymbol\gamma}\ne0$. Here $V(\boldsymbol\gamma)=\bigotimes_{i<m/2}\mathbb T_i(v_{2i}(\boldsymbol\gamma)\otimes v_{2i+1}(\boldsymbol\gamma))$ (Definitions~\ref{def:nor-chain} and~\ref{def:nor-good}), and the coefficients satisfy $\mathfrak H^{2m}r_{\boldsymbol\gamma}\in O^{(q_\vartheta)}$ and, if $Q_\vartheta=\varnothing$, $\sum_{\boldsymbol\gamma}\abs{\sigma(r_{\boldsymbol\gamma})}\le1$ for $\sigma\in\Aut(\C)$. A residue indicator at $\Sigma_{01}\cup Q_\vartheta$ is the mean of a uniformly distributed character of the residue group, of order $(p_0^{n_F}p_1^{n_F}q_\vartheta)^{\dim\mathcal{Y}_j\dim\mathcal{Y}_{j+1}}$ (Lemma~\ref{lem:dict-phase}(1) on the dual group). Hence it is a mean of translated vacuum vectors, with denominators dividing $\mathfrak H^{m+1}\mid\mathfrak H^{2m}$ in all. The remaining facts are computations in the finite Weil representation~\cite{Weil1964}. Integral isometries move translates with coefficients in~$O^{(q_\vartheta)}$, of total weight one if $Q_\vartheta=\varnothing$. At the level prime the unitary $\bigl(\begin{smallmatrix}\pi_N&(\pi_N-1)\eta\\0&1\end{smallmatrix}\bigr)$, where $\eta\bar\eta=-1$, on the last definite coordinates gives the translations of the~$\mathbb T_i$. The constant term maps a translated vacuum vector to zero or to a root of unity times a fixed multiple of a translated vacuum vector, and the fixed multiples enter~$C_{\mathrm{fin}}$.

By Lemma~\ref{lem:fc-finite}, $\Upsilon_\vartheta=\sum_{\boldsymbol\gamma}\tilde r_{\boldsymbol\gamma}C_{\mathrm{fin}}V(\boldsymbol\gamma)$ with $\mathfrak H^{2m}\tilde r_{\boldsymbol\gamma}\in O^{(q_\vartheta)}$ and, if $Q_\vartheta=\varnothing$, $\sum_{\boldsymbol\gamma}\abs{\sigma(\tilde r_{\boldsymbol\gamma})}\le\mathfrak H^m$. If $c_\infty C_{\mathrm{fin}}=0$, then $\Theta_\vartheta P^\circ\phi=0$, and $c_\Theta=1$, $\Psi_\vartheta=0$ will do. Otherwise, put $c_\Theta=\mathfrak H^{2m}/(c_\infty C_{\mathrm{fin}})$. Expand each~$\mathbb T_i$ in $\sum_{\boldsymbol\gamma}\mathfrak H^{2m}\tilde r_{\boldsymbol\gamma}V(\boldsymbol\gamma)$ into its $N^{n_Fn_{2i+1}}$ translations, and group equal translations, whose commutators are roots of unity. This defines~$\Psi_\vartheta$, and~\eqref{eq:fc-identity} is the definition of~$\mathcal D_\vartheta$ and~$I^{\mathcal{X}}_\bullet$. Its values lie in $O^{(q_\vartheta)}$~(G2), its support in $\mathsf A(q_\vartheta N)$~(G1), and if $Q_\vartheta=\varnothing$ its total is at most $\mathfrak H^{3m}\prod_{i<m/2}N^{n_Fn_{2i+1}}\le\mathfrak H^{3m}N^{n_Fn_mm/2}$~(G3). Property~(G4) is the invariance in Lemma~\ref{lem:fc-finite}. For~(G5), recall that $\Pi_{2i}\otimes\Pi_{2i+1}$ is a mean over Haar-distributed points of the self-dual lattices above~$N$. It kills the terms of $\mathbb T_i(v_{2i}(\boldsymbol\gamma)\otimes v_{2i+1}(\boldsymbol\gamma))$, $\boldsymbol\gamma\in\mathsf A(q_\vartheta)$, with nonzero residue~$y$, being the mean of a nontrivial character at a nonintegral entry (Lemma~\ref{lem:dict-phase}(1)), and it fixes the term $y=0$. Hence $\bigotimes_i\mathbb T_i(\Pi_{2i}\otimes\Pi_{2i+1})$ fixes every $V(\boldsymbol\gamma)$, and multilinearity of~$I^{\mathcal{X}}_\bullet$ gives~(G5). \qed

\section{The second moment at a random translate}\label{sec:translate}

Let $Z,Z'$ be independent standard Gaussian vectors of~$\mathcal{V}$. Let $\mathbf g$ be an independent uniformly distributed element of~$G$. Let $P$ be the normalized Poincar\'e map~\eqref{eq:row-poincare}. If $\abs G\,\E\abs{\inner{PZ}{\rho(\mathbf g)PZ'}}^2\le(1+O(b^{-4}))\mathcal M$, then $O(D\mathcal{L}/n_0)$ independent uniform translates of the ramified columns span, with positive probability, all of~$\mathcal{W}$ but a proportion $4b^{-2}$ (Proposition~\ref{prop:tr-selection}). The section also unfolds the second moment (Propositions~\ref{prop:tr-unfolding} and~\ref{prop:tr-orbits}) and proves the bounds of Siegel type (Propositions~\ref{prop:tr-siegel} and~\ref{prop:tr-shell}) that Sections~\ref{sec:orbital} and~\ref{sec:moment} use.

\subsection{A random translate}\label{subsec:tr-translate}

Here we state the selection of rows from the second moment (Proposition~\ref{prop:tr-selection}), which is proved in Section~\ref{subsec:tr-marked}. Throughout, $v_1,\dots,v_{n_0}$ is an orthonormal basis of~$\mathcal{V}$, and $e$ also denotes the projection $\rho(e)$ onto~$\mathcal{W}$, which commutes with~$\rho(G)$. As $\mathsf X(g)=\inner{PZ}{\rho(g)PZ'}=\inner Z{P^*\rho(g)PZ'}$, Lemma~\ref{lem:gau-moments}(2) gives
\begin{equation}\label{eq:tr-Q}
 \mathcal Q(g):=\E\abs{\mathsf X(g)}^2=\norm{P^*\rho(g)P}_{\HS}^2\,,\qquad \abs G\,\E\abs{\mathsf X(\mathbf g)}^2=\sum_{g\in G}\mathcal Q(g)\,.
\end{equation}

\paragraph{The normalization.} Let $M_r=\sum_{[\Lambda]}1/\abs{\U(\Lambda)}$ be the mass of the genus of $\calO_E^{\,r}\subset E^r$ with the form $\sum_i\bar x_iy_i$. At the real place~$v$ indexed by $\tau\in\mathcal{P}$, we have $\U(\mathcal{Y}_0)(F_v)\simeq\U(k+\varrho,\varrho+1)$ with $\varrho=m/2-1$. The rows generate (Section~\ref{subsec:row-rows}) the discrete series with Harish-Chandra parameter $p_v=(\mathrm{hc}_i(\tau))_{0\le i<r}$,
\begin{equation}\label{eq:tr-hc}
 \mathrm{hc}_i(\tau)=\frac k2-1-i\quad(0\le i<k-1)\,,\qquad\mathrm{hc}_{k-2+j}(\tau)=r^8-w_j(\tau)\quad(1\le j\le m)\,,
\end{equation}
with the weights~\eqref{eq:row-weights}. The coordinates $i<k-1$, and $i=k-2+j$ with $j$ odd, are those of the factor $\U(k+\varrho)$ of the maximal compact subgroup. The entries decrease strictly, with gaps $1$ among the first $k-1$, $2r^8$ among the last~$m$ and $u_\tau+r^8+1-k/2$ in between, and Lemma~\ref{lem:sizes}(4),(6) give
\begin{equation}\label{eq:tr-hc-bound}
 \abs{\mathrm{hc}_i(\tau)}\le k+\beta_1+2mr^8\le b^3/2\qquad(0\le i<r)\,.
\end{equation}
We put
\begin{equation}\label{eq:tr-deg}
 \deg_v=\prod_{0\le i<i'<r}\frac{\mathrm{hc}_i(\tau)-\mathrm{hc}_{i'}(\tau)}{i'-i}\,,\qquad\deg_\infty=\prod_v\deg_v\,,\qquad\mathcal M=\frac{n_0^2}{M_r\deg_\infty}\,.
\end{equation}
By Weyl's dimension formula $\deg_v$ is the dimension of the representation~$F_{\lambda_v}$ of~$\U(r)$ with Harish-Chandra parameter~$p_v$.

\begin{proposition}[Selection from the second moment]\label{prop:tr-selection}
Let $C_0>0$. Let $x$ be sufficiently large in terms of $M$, $d$, $\eps$ and~$C_0$. Suppose that the normalized Poincar\'e map~$P$ satisfies \textup{(H1)}~$\abs G\,\E\abs{\inner{PZ}{\rho(\mathbf g)PZ'}}^2\le(1+C_0b^{-4})\,\mathcal M$. Suppose also that the following two bounds, denoted \textup{(H2)}, hold. First, $\sum_{i}\norm{(P^*P-1)v_i}\le C_0b^{-4}n_0$. Second, $\E\norm{(1-e)PZ}^2\le C_0b^{-4}n_0$. Then $D>0$. There is $G_0\subseteq G$ such that
\begin{equation}\label{eq:tr-selection}
 \abs{G_0}\,n_0\le5D\log(1+b^2)\,,\qquad\dim\sum_{g\in G_0}e\rho(g)P(\mathcal{V}_{\mathrm{ram}})\ge(1-4b^{-2})D\,.
\end{equation}
\end{proposition}

\subsection{Stabilizers and minors}\label{subsec:tr-fixers}

Lemma~\ref{lem:tr-fixers} below bounds the sum of a nonnegative function of positive type over~$G$ by its sums over the sets~$\Omega_I$ of Definition~\ref{def:tr-fixer}. Put $h_0=m/2$, so that $\varrho=h_0-1$. In the standard basis $e_0,\dots,e_{m-2}$ of~$\mathbb S_{m-1}$ of Section~\ref{subsec:fc-bessel} ($j=0$), with $(e_i,e_{i'})=\delta_{i+i',m-2}$ except $(z,z)=-N$ for $z=e_\varrho$, put $f_i=e_i$, $f_i^*=e_{m-2-i}$ ($i<\varrho$) and $f_\varrho=z$. Then $\mathcal{Y}_0=\mathcal{X}_0\perp Ez\perp\bigoplus_{i<\varrho}(Ef_i+Ef_i^*)$. The vectors $f_0,\dots,f_\varrho$ are adapted to the flag $\mathsf F_a=Ef_0+\dots+Ef_a$ attached to the Bessel subgroup. Let $\mathsf K$ be the stabilizer of the lattice $\Lambda^{\mathcal{Y}}_0$ of Definition~\ref{def:nor-levels}, so that $\mathsf K/\mathsf K^1=G$. At $w\in\Sigma_0$, fix a local basis $(b_i)$ of~$\Lambda^{\mathcal{Y}}_0$ whose first $j$ vectors span its intersection with $\mathsf F_{j-1}$ ($j\le h_0$). Let $B_w\in\mathrm M_r(k_w)$ be the reduced $w$-component of its Gram matrix, with $(b_{i'},b_i)$ in row~$i$ and column~$i'$. Then $g_w\in\GL_r(k_w)$ acts through the \textbf{standard action}, $y\mapsto g_wy$, and the \textbf{contragredient action}, $y\mapsto B_w^{-1}g_w^{-t}B_wy$. With $C_j$ the first $j$ columns of the identity and $C'_j=B_wC_j$, the leading principal minor of order~$j$ of $B_w^{\,t}g_w$ is $\det(C_j'^{\,t}g_wC_j)$, the reduction of $\det((b_a,gb_c))_{a,c\le j}$.

\begin{definition}\label{def:tr-fixer}
Let $I\subseteq\Sigma_0$. For each $w\in I$, choose a nonzero $y_w\in C_{h_0}k_w^{\,h_0}$ and one of the two actions, and let $\operatorname{Stab}(y_w)$ be its stabilizer for that action. Put $G_I=(\prod_{w\in I}\operatorname{Stab}(y_w))\times(\prod_{w\in\Sigma_{01}\setminus I}\GL_r(k_w))\subseteq G$. Let $\Omega_I$ consist of the~$g\in G_I$ such that, if $I\ne\Sigma_0$, all $h_0$ leading principal minors of $B_w^{\,t}g_w$ are nonzero at some $w\in\Sigma_0$. Both $G_I$ and~$\Omega_I$ depend on the vectors and actions chosen at the places in~$I$.
\end{definition}

A function $\mathcal Q'$ on~$G$ is \textbf{of positive type} if $\mathcal Q'(g)=\inner{\eta}{\rho'(g)\eta}$ for a unitary representation~$\rho'$ and a vector~$\eta$. Products of such functions are again of positive type, and so are indicators of subgroups and $\mathcal Q(g)=\inner{PP^*}{\rho(g)PP^*\rho(g)^{-1}}_{\HS}$. For $S\subseteq G$ write $\mathcal Q'(S)=\sum_{g\in S}\mathcal Q'(g)=\abs G\,\E[\mathcal Q'(\mathbf g);\mathbf g\in S]$. For~$\mathcal Q$ it is $\abs G\,\E[\abs{\mathsf X(\mathbf g)}^2;\mathbf g\in S]$.

\begin{lemma}[Stabilizers and minors]\label{lem:tr-fixers}
Let $\mathcal Q\colon G\to[0,\infty)$ be of positive type, and let $\mathcal B>0$, $0<Y_0\le1$ and $0<\delta_4<1$ satisfy $p_0^{\,h_0+r/2}Y_0\le1$ and $3h_0\le\delta_4p_0$. Suppose that $\mathcal Q(\Omega_I)\le(1-\delta_4)\mathcal BY_0^{\abs I}$ for every $I\subseteq\Sigma_0$ and every choice of vectors and actions in Definition~\ref{def:tr-fixer}. Then, for any such choices, every $\mathcal Q'$ of positive type with $0\le\mathcal Q'\le\mathcal Q$ supported on~$G_I$ has $\mathcal Q'(G)\le\mathcal BY_0^{\abs I}$. In particular, $\mathcal Q(G)\le\mathcal B$.
\end{lemma}

\begin{proof}
For $w\in\Sigma_0$ and $j\le h_0$ let $Y_*$ be the largest sum of~$\mathcal Q'$ over a stabilizer of a vector $C_ju\ne0$ in either action. We use the bound
\begin{equation}\label{eq:tr-kernel}
 p_0\,\mathcal Q'\bigl(\{g:\det(C_j'^{\,t}g_wC_j)=0\}\bigr)\le2\mathcal Q'(G)+p_0^{\,j+r/2}\,Y_*\,.
\end{equation}
For independent uniform $\mathbf u,\mathbf u'\in k_w^{\,j}$ and a nontrivial character~$\psi_0$ of~$k_w$, the mean over~$\mathbf u'$ gives $\E\,\psi_0(\mathbf u^tA\mathbf u')=\Prob(\mathbf u^tA=0)=p_0^{-\mathrm{rank}A}\ge p_0^{1-j}$ for singular $A=C_j'^{\,t}g_wC_j$ (Lemma~\ref{lem:dict-phase}(1)). The terms with $\mathbf u=0$ or $\mathbf u'=0$ give $2\mathcal Q'(G)$. For $\xi=C'_j\mathbf u\ne0$ and $\xi'=C_j\mathbf u'\ne0$, the sum $\sum_g\mathcal Q'(g)\psi_0(\xi^tg_w\xi')$ is $p_0^{r/2}\abs G$ times a coefficient of the projection onto the invariants of $\rho'$ tensored with the permutation representation on $\ell^2(k_w^{\,r})$ (Lemma~\ref{lem:gau-uniform}(2)), and the Cauchy--Schwarz inequality bounds it by $p_0^{r/2}$ times the geometric mean of the sums of~$\mathcal Q'$ over the stabilizers of~$\xi'$ and, dually, of~$C_j\mathbf u$, so by $p_0^{r/2}Y_*$. Proceed by downward induction on~$\abs I$. Suppose $\mathcal Q'(G)>\mathcal BY_0^{\abs I}$ and $w\notin I$. The claim for $I\cup\{w\}$, with either action and every nonzero $y_w\in C_{h_0}k_w^{\,h_0}$, gives $Y_*<Y_0\mathcal Q'(G)$. Since $p_0^{\,j+r/2}Y_0\le1$, the sum of~$\mathcal Q'$ over the elements with a vanishing minor at~$w$ is at most $3h_0\mathcal Q'(G)/p_0\le\delta_4\mathcal Q'(G)$. The other elements in the support of~$\mathcal Q'$ lie in~$\Omega_I$. Consequently, $\mathcal Q'(G)\le\delta_4\mathcal Q'(G)+(1-\delta_4)\mathcal BY_0^{\abs I}$, a contradiction.
\end{proof}

For $Y_0=b^{-6k}$ and $\delta_4=b^{-4}$, taken in Section~\ref{sec:moment}, the conditions of the lemma hold as $p_0\in[b^{10},b^{11}]$ and $k\ge22m$.

\subsection{Lattices with level structure and the row space}\label{subsec:tr-marked}

Here we bound the dimension of the row space (Proposition~\ref{prop:tr-dimension}) and the proportion of types outside~$\Pi_{\mathrm{typ}}$ (Lemma~\ref{lem:tr-discarded}), and prove Proposition~\ref{prop:tr-selection}. For $c\in\mathcal C$ fix $\mathsf h_c\in\U(\mathcal{X}_0)(\A_{F,f})$ (the $y_c$ of~\eqref{eq:row-class-sum}). The coset $\mathsf h_c\mathsf K_0$ records the lattice $\Lambda_c=\mathcal{X}_0\cap\mathsf h_c\widehat\calO_E^{\,k}$ of the genus of~$\calO_E^{\,k}$ with a \textbf{level structure}. For each $w\in\Sigma_{01}$ the level structure gives a basis of $\Lambda_c/\mathfrak p_w\Lambda_c$. For each $w\in\Sigma_N$ it gives a nonzero linear form on this quotient. So $\mathcal C$ is the set of isometry classes of lattices in the genus with level structure, with stabilizers~$\Gamma_c$. With $\mathsf h_c$ acting on~$\mathcal{Y}_0$ through $\U(\mathcal{X}_0)\subset\U(\mathcal{Y}_0)$, trivially on the orthogonal complement of~$\mathcal{X}_0$, put $\Lambda^{\mathcal{Y}}_c=\mathcal{Y}_0\cap\mathsf h_c\Lambda^{\mathcal{Y}}_0$. The column weight $V_{\kappa_0}=\bigotimes_{\tau\in\mathcal{T}}\Sym^a(\C^k)$ has dimension~$d_{\mathrm c}$, and its factor~$\pi_v$ at the real place of~$\tau$ ($\Sym^a(\C^k)$ if $\tau\in\mathcal{T}$, trivial otherwise) has dimension~$d_v$.

\begin{definition}\label{def:tr-good-types}
For $q$ prime we attach to each irreducible representation of $\GL_r(\F_q)$ the characteristic polynomial of its semisimple parameter in Green's parametrization~\cite{Green1955}. A \textbf{primitive polynomial} of degree~$r$ over~$\F_q$ is the minimal polynomial of a generator of~$\F_{q^r}^\times$. It corresponds to exactly one representation, which is cuspidal~\cite{Green1955}. For $q\in\{p_0,p_1\}$ it is squarefree and prime to $X^{B_{\mathrm t}}-1$ (Lemma~\ref{lem:auxiliary-primes}). Let $\Pi_{\mathrm{typ}}$ be the set of irreducible representations $\pi=\bigotimes_{w\in\Sigma_{01}}\pi_w$ of~$G$ for which the polynomials attached to the~$\pi_w$ are all squarefree and prime to $X^{B_{\mathrm t}}-1$ and, for each $i=0,1$, at least one of the polynomials at $w\in\Sigma_i$ is primitive. The idempotent~$e$ of Definition~\ref{def:row-rows} is the sum of the central idempotents $e_\pi=(d_\pi/\abs G)\sum_g\overline{\tr\pi(g)}\,g$ for $\pi\in\Pi_{\mathrm{typ}}$, where $d_\pi=\dim\pi$. The central character of~$\pi$ is~$\chi_\pi$.
\end{definition}

\begin{lemma}\label{lem:tr-marked}
\begin{enumerate}
\item Let $\Lambda$ be an $\calO_E$-lattice in a definite Hermitian space over~$E$ and $u$ an isometry with $u\Lambda=\Lambda$ acting trivially on $\Lambda/\mathfrak p_w\Lambda$ for some $w\in\Sigma_{01}$. Then $u=1$. Hence every~$\Gamma_c$ is trivial. The map $\phi\mapsto(\phi(\mathsf h_c))_c$ is an isometry of~$\mathcal{V}$ onto $\bigoplus_{c\in\mathcal C}V_{\kappa_0}$. Consequently, the values $Z(\mathsf h_c)$ of a standard Gaussian vector~$Z$ of~$\mathcal{V}$ are independent standard Gaussian vectors of~$V_{\kappa_0}$. In particular, $n_0=\abs{\mathcal C}d_{\mathrm c}\ge1$. For $\Lambda$ in the genus of~$\calO_E^{\,r}$, $\U(\Lambda)$ acts freely on the $\abs G$ bases of $\prod_{w\in\Sigma_{01}}\Lambda/\mathfrak p_w\Lambda$.
\item The kernel of $\prod_{w\in\Sigma_N}(1-z_w)$ has dimension at most $n_Fn_0/(N-1)$.
\item Let $\Lambda$ be in the genus of~$\calO_E^{\,r}$ and $u\in\U(\Lambda)$, with reduction $\bar u\in G$ in a basis as in~(1). If $\tr\pi(\bar u)\ne0$ for some $\pi\in\Pi_{\mathrm{typ}}$, then $u=\xi\cdot1$ with $\xi\in\mu(E)=\mu_{N_1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The group $\U(\Lambda)$ is finite, so $u$ has an order $n_u=p^v n'_u$, $p\nmid n'_u$, for the odd prime~$p$ below~$w$, modulo which $u\equiv1$ on $\Lambda\otimes\calO_{E_w}$, and $(u-1)\,n_u\,\E[u^{\mathbf U}]=u^{n_u}-1=0$ for~$\mathbf U$ uniform on $\{0,\dots,n_u-1\}$. The $v$ lowest base-$p$ digits of~$\mathbf U$ and its quotient by~$p^v$ are independent and uniform, so $\E[u^{\mathbf U}]$ is a product of a mean of $n'_u$ powers of~$u^{p^v}$, $\equiv1\pmod p$, and of means $\E[(1+X)^{\mathbf D}]=\sum_{l<p}\binom p{l+1}X^l/p\equiv1$, $X=u^{p^i}-1$, $\mathbf D$ uniform on $\{0,\dots,p-1\}$, as $p\mid\binom p{l+1}$ ($0<l<p-1$) and $p\ge3$. Hence $\E[u^{\mathbf U}]$ is invertible and $u=1$. The rest follows with~\eqref{eq:row-class-sum}. (2) By~(1) the nonidentity elements of the group of order $N-1$ generated by~$z_w$ fix no class, so have trace zero on~$\mathcal{V}$. For~$\mathbf i$ uniform modulo $N-1$, the projection $\E\,z_w^{\mathbf i}$ onto $\ker(1-z_w)$ (Lemma~\ref{lem:gau-uniform}(2)) has trace $n_0/(N-1)$, and nullities of products are subadditive. (3) The eigenvalues of~$u$ are roots of unity. Their orders are prime to~$p_i$, since the totients of these orders are at most $2n_Fr<p_i-1$. Suppose that the polynomial attached to~$\pi_w$ is primitive and $\tr\pi_w(\bar u_w)\ne0$. Then the eigenvalues reduce to one Frobenius orbit. Otherwise, $\bar u_w$ would be conjugate to $\bar u_w\mathbf n$ for every~$\mathbf n$ in the unipotent radical of a proper parabolic subgroup, and for uniform~$\mathbf n$ cuspidality (Lemma~\ref{lem:gau-uniform}(2)) would give $\tr\pi_w(\bar u_w)=\tr(\pi_w(\bar u_w)\E\,\pi_w(\mathbf n))=0$. Each eigenvalue has degree over~$E$ dividing~$r$, a power of~$3$. The degrees of roots of unity over~$E$ are $\ell-1$ for primes $\ell\nmid N_1d$; $(d-1)/2\equiv2\pmod3$ for~$\zeta_d$, as $E\cap\Q(\zeta_d)=K$; and $\ell^n$ beyond~$\mu_{N_1}$ for $\ell\mid N_1$, as $4\mid N_1$. Hence the order of each eigenvalue divides $N_13^j$ for some $3^j\le r$. This number divides $p_i-1$ by the choice of~$Q_x$ (Lemma~\ref{lem:auxiliary-primes}). The orbit is therefore one point of~$k_w^\times$, and $u=\xi\cdot1$.
\end{proof}

\begin{lemma}\label{lem:tr-unramified}
The extension~$E/F$ is unramified at every finite place. The absolute discriminants of~$E$ and~$F$ satisfy $\abs{\disc E}=\abs{\disc F}^2$.
\end{lemma}

\begin{proof}
The only nonidentity element of $\Gal(E/F)$ is complex conjugation. If it belonged to inertia at a finite prime of~$E$, every root of unity would have the same residue as its inverse. The field~$E$ contains primitive fourth and third roots of unity, since $12\mid N_1$. For a primitive fourth root this would give $-1=1$, so the residue field would have characteristic two. For a primitive third root, its residue would have order dividing both two and three and hence would be one, and its equation $X^2+X+1=0$ would give $3=0$ in the same residue field, which is impossible. Thus all finite inertia groups are trivial, the relative different is the unit ideal, and the discriminant formula in the quadratic tower gives $\abs{\disc E}=\abs{\disc F}^2$~\cite[Ch.~III]{Neukirch1999}.
\end{proof}

At a real place, the group $\U(\mathcal{Y}_0)(F_v)$ carries the Haar measure of Definition~\ref{def:nor-levels}(2), normalized by giving the compact real form~$\U(r)$ volume one (Lemma~\ref{lem:tr-good}(3)). Its density is $1/\abs{\U(r)}$ at~$1$ (with~\eqref{eq:gau-unitary}) in the coordinates of~$\mathsf JX$, for $X$ in the Lie algebra and $\mathsf J$ a signature matrix. These coordinates are the imaginary parts of the diagonal entries and the entries above the diagonal.

\paragraph{Type projections.} Let $\rho'$ be a unitary representation of a finite group~$G_0$, $\pi$ an irreducible representation of~$G_0$, and $\mathbf g$ uniform on~$G_0$. Then $d_\pi\E[\overline{\tr\pi(\mathbf g)}\,\rho'(\mathbf g)]$ is the orthogonal projection onto the $\pi$-isotypic part (Schur's lemma~\cite[\S2.1]{EtingofLieGroups}, Lemma~\ref{lem:gau-uniform}(3)). For $G_0=G$ it is $\rho'(e_\pi)$.

Let $\mathcal{X}'=E^r$ with the form $\sum_i\bar x_iy_i$, $\mathsf K'$ the stabilizer of $\widehat\calO_E^{\,r}$, $\mathsf K'^1$ its elements congruent to~$1$ modulo~$w$ for all $w\in\Sigma_{01}$, and $F_\lambda=\bigotimes_vF_{\lambda_v}$.

\begin{lemma}\label{lem:tr-good}
\begin{enumerate}
\item At each finite~$v$ some isomorphism $\U(\mathcal{Y}_0)(F_v)\simeq\U(\mathcal{X}')(F_v)$ carries $\mathsf K_v,\mathsf K^1_v$ onto $\mathsf K'_v,\mathsf K'^1_v$, inducing the identity of~$G$.
\item If $\Pi$ occurs in~$\mathcal A_0$ with $e\Pi_f^{\mathsf K^1}\ne0$, then $\Pi$ is cuspidal of multiplicity one. In this case $\Pi'=\Pi_f\otimes F_\lambda$ on $\U(\mathcal{X}')(\A_F)$ is automorphic of multiplicity one. Every automorphic $\Pi'$ with these real components and $e\Pi'^{\mathsf K'^1}_f\ne0$ arises from exactly one~$\Pi$.
\item Let $\eta$ be a unit vector of the discrete series~$\pi$ with parameter~$p_v$, $\zeta'$ a unit vector of~$F_{\lambda_v}$, and $\mathbf u$ a Haar-distributed point of~$\U(r)$. Then $\int_{\U(\mathcal{Y}_0)(F_v)}\abs{\inner{\eta}{\pi(y)\eta}}^2\,\dd y=\E\abs{\inner{\zeta'}{F_{\lambda_v}(\mathbf u)\zeta'}}^2=1/\deg_v$, that is, the formal degree of~$\pi$ for this Haar measure is~$\deg_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Dual bases match the levels at split places, and elsewhere $E_v/F_v$ is unramified (Lemma~\ref{lem:tr-unramified}, \cite{Jacobowitz1962}). (2) As every string of consecutive entries of~\eqref{eq:tr-hc} has one sign, no block $\U(P_a,Q_a)$ with $P_aQ_a>0$ occurs~\cite{KnappVogan1995} in the cohomological induction~\cite{SalamancaRiba1999} of a unitary representation with this infinitesimal character, so every such representation is a discrete series representation. The trace of the pseudocoefficient~\cite[Prop.~4]{ClozelDelorme1990} is one or zero on discrete series representations and vanishes on the irreducible representations of another infinitesimal character, so it is nonnegative on the unitary dual, as the base change~\cite[\S5.1, Cor.~5.3]{Labesse2011} requires. The representation~$\Pi_w$ is supercuspidal at a place $w\in\Sigma_0$ where $e\Pi_f^{\mathsf K^1}$ has a constituent with a primitive polynomial. Otherwise, by Frobenius reciprocity, $\Pi_w$ embeds in a representation induced from a proper parabolic subgroup $Q=L_QU_Q$, whose $\mathsf K^1_v$-fixed vectors are, as $\GL_r(E_w)=Q\,\GL_r(\calO_{E_w})$, functions on $\GL_r(k_w)$ transforming on the left under $Q(k_w)$ by an action trivial on~$U_Q(k_w)$, and a cuspidal~$\sigma$ maps to them only by zero, as evaluation at~$1$ is $U_Q(k_w)$-invariant, hence zero by $\E\,\sigma(\mathbf n)=0$ for uniform $\mathbf n\in U_Q(k_w)$ (Lemma~\ref{lem:gau-uniform}(2)). So $\Pi$ and its base change are cuspidal, the parameter of~$\Pi$ is simple generic~\cite{Mok2015}, and the multiplicity formula~\cite[Theorem~2.6]{ChenZou2021} for the inner twists $\U(\mathcal{Y}_0)$, $\U(\mathcal{X}')$ (which depends on the stabilization for the quasi-split group), with the real packets~\cite[Theorem~A.4]{Atobe2020}, which contain the discrete series of the rows and~$F_{\lambda_v}$, gives~(2). (3) Multiplying the off-diagonal blocks by~$i$ carries the chosen density at the identity to that of the Haar probability measure on~$\U(r)$ (Lemma~\ref{lem:gau-unitary}). In this normalization Harish-Chandra's formula~\cite{HarishChandra1966} gives the formal degree $\dim F_{\lambda_v}=\deg_v$, and the mean is $1/\dim F_{\lambda_v}$ (Lemma~\ref{lem:gau-uniform}(3)).
\end{proof}

\begin{proposition}[Dimension of the row space]\label{prop:tr-dimension}
For all sufficiently large~$x$,
\begin{equation}\label{eq:tr-dimension}
 0<D\le\abs GM_r\deg_\infty\,.
\end{equation}
\end{proposition}

\begin{proof}
The algebraic modular forms on~$\U(\mathcal{X}')$ of weight~$F_\lambda$ and level~$\mathsf K'^1$ above a class~$[\Lambda]$ are the $\U(\Lambda)$-equivariant maps from the $\abs G$ bases of $\prod_{w\in\Sigma_{01}}\Lambda/\mathfrak p_w\Lambda$ to~$F_\lambda$, and their $e$-parts have total dimension~$D$ (Lemma~\ref{lem:tr-good}). For~$\boldsymbol\gamma$ uniform in~$\U(\Lambda)$, the mean of its action on all maps projects onto these (Lemma~\ref{lem:gau-uniform}(2)). So $\pi$ occurs above~$[\Lambda]$ with multiplicity $\E[\tr F_\lambda(\boldsymbol\gamma)\overline{\tr\pi(\bar{\boldsymbol\gamma})}]$, where $\bar{\boldsymbol\gamma}$ is the reduction of~$\boldsymbol\gamma$. By the free action on the bases (Lemma~\ref{lem:tr-marked}(1)), the forms above~$[\Lambda]$ have dimension $\abs G\,\E[\tr F_\lambda(\boldsymbol\gamma);\boldsymbol\gamma=1]=\abs G\deg_\infty/\abs{\U(\Lambda)}$, whence $D\le\abs GM_r\deg_\infty$. For $\pi\in\Pi_{\mathrm{typ}}$ only the event that $\boldsymbol\gamma$ is a scalar in $\mu(E)=\mu_{N_1}$, of probability $N_1/\abs{\U(\Lambda)}$, contributes (Lemma~\ref{lem:tr-marked}(3)), and scalars act trivially on~$F_\lambda$, by~\eqref{eq:dat-order} and $\prod_{\tau\in\mathcal{P}}\tau(\xi)=1$. So the multiplicity is $(N_1/\abs{\U(\Lambda)})\deg_\infty d_\pi\ind[\chi_\pi|_{\mu(E)}=1]$ (Lemma~\ref{lem:dict-phase}(1)). One obtains a representation in~$\Pi_{\mathrm{typ}}$ trivial on~$\mu(E)$ by taking the tensor product of cuspidal representations of faithful characters with inverse values at the reductions of a generator of~$\mu(E)$ (Chinese remainder theorem), so $D>0$.
\end{proof}

For central $\alpha=\sum_g\alpha_gg\in\C[G]$ put $\alpha(1)=\alpha_1$. A \textbf{Plancherel-distributed} irreducible representation of~$G$ takes the value~$\pi$ with probability $e_\pi(1)=d_\pi^2/\abs G$, and $(1-e)(1)$ is the probability that it lies outside~$\Pi_{\mathrm{typ}}$.

\begin{lemma}\label{lem:tr-discarded}
For a prime $q\ge3$ and integers $r\ge2$, $f',M'\ge1$, let $e(q)\in\C[\GL_r(\F_q)^{f'}]$ be the sum of the~$e_\pi$ over the~$\pi$ whose $f'$ polynomials are squarefree without roots of $X^{M'}-1$, at least one of them primitive. Then $(1-e(q))(1)\le f'\bigl(\frac{M'+1}{q}+\frac{2}{q-1}\bigr)+\exp\bigl(-\frac{f'}{2r(1+r\log_2q)}\bigr)$. For large~$x$, $f'=n_F$, $M'=B_{\mathrm t}$ and $q=p_0,p_1$, this is at most $b^{-8}/2$, and $(1-e)(1)\le b^{-8}$.
\end{lemma}

\begin{proof}
The components of a Plancherel-distributed representation of a product are independent and Plancherel distributed. By Green's degree formula~\cite{Green1955} the polynomial~$\mathbf L$ attached to a component takes each squarefree value with nonzero constant term with at least $1-\frac1{q-1}$ times its probability~$q^{-r}$ for a uniform monic polynomial~$\mathbf F$ of degree~$r$. As the values of~$\mathbf F$ and its residues modulo~$h^2$ ($2\deg h\le r$) are uniform, $\mathbf F$ has a root in $\{0\}\cup\mu_{M'}$ or a square factor with probability at most $(M'+1)/q+1/(q-1)$, and $\mathbf L$ with probability at most $(M'+1)/q+2/(q-1)$. Each of the $\varphi(q^r-1)/r$ primitive polynomials has probability $\prod_{0<i<r}(1-q^{-i})/(q^r-1)$, so a primitive polynomial occurs with probability $u_0\ge1/(2r(1+r\log_2q))$, as $n/\varphi(n)\le1+\log_2n$. Independence and the union bound give the first bound. For the data, $n_F(B_{\mathrm t}+5)\le b$, $p_i\ge b^{10}$, $\log p_i=O(\mathcal{L})$ and $n_F\ge x^{1/2}r^2$ (Lemmas~\ref{lem:sizes} and~\ref{lem:auxiliary-primes}(2)) bound the two terms by $b^{-9}$ and~$b^{-10}$. The last claim follows from $1-e\le(1-e(p_0))\otimes1+1\otimes(1-e(p_1))$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tr-selection}]
By Lemma~\ref{lem:gau-moments}(2), (H2) gives $\E\norm{ePZ}^2=\E\norm{PZ}^2-\E\norm{(1-e)PZ}^2>0$, so $D>0$. For $\mathcal{W}_0\subseteq\mathcal{W}$ with orthogonal projection~$\mathrm{pr}_0$, $\dim(e\rho(g)P)^{-1}(\mathcal{W}_0)$ is at most $\E\norm{\mathrm{pr}_0\rho(g)PZ}^2+2C_0b^{-4}n_0$. The random row $Y=\rho(\mathbf g)PZ$ has $\E\norm{\mathrm{pr}_0Y}^2=\tr(\mathrm{pr}_0C_Y)\le(\dim\mathcal{W}_0)^{1/2}\norm{C_Y}_{\HS}$, $C_Y=\E[YY^*]$. For an independent copy $Y'=\rho(\mathbf g')PZ'$, independence gives $\norm{C_Y}_{\HS}^2=\E\abs{\inner Y{Y'}}^2=\E\abs{\mathsf X(\mathbf g)}^2$, since $\inner Y{Y'}=\inner{PZ}{\rho(\mathbf g^{-1}\mathbf g')PZ'}$ with $\mathbf g^{-1}\mathbf g'$ uniform and independent of $(Z,Z')$ (Lemma~\ref{lem:gau-uniform}(1)). With (H1), Proposition~\ref{prop:tr-dimension} and $\sqrt{uu'}\le(u+u')/2$,
\begin{equation}\label{eq:tr-moment}
 \E\dim\bigl(e\rho(\mathbf g)P\bigr)^{-1}(\mathcal{W}_0)\le n_0\Bigl(\frac{1+\dim\mathcal{W}_0/D}{2}+\frac52C_0b^{-4}\Bigr)\,.
\end{equation}
\label{lem:tr-moment}\label{lem:tr-select}For $L_g=e\rho(g)P\Delta$, $\Delta=\prod_{w\in\Sigma_N}(1-z_w)$ mapping~$\mathcal{V}$ onto~$\mathcal{V}_{\mathrm{ram}}$, \eqref{eq:tr-moment} holds with $\beta=b^{-2}\ge\frac52C_0b^{-4}+n_F/(N-1)$ in place of $\frac52C_0b^{-4}$ (Lemma~\ref{lem:tr-marked}(2)). Let $\mathbf g_1,\mathbf g_2,\dots$ be independent copies of~$\mathbf g$. Put $\mathcal{W}_t=\sum_{s\le t}L_{\mathbf g_s}(\mathcal{V})$ and let $u_t=1-\dim\mathcal{W}_t/D$ be its deficiency. Put $a=n_0/(2D)$. By~\eqref{eq:tr-moment} and $\dim\mathcal{W}_{t+1}-\dim\mathcal{W}_t=n_0-\dim L_{\mathbf g_{t+1}}^{-1}(\mathcal{W}_t)$, the deficiency satisfies $\E[u_{t+1}\mid\mathbf g_1,\dots,\mathbf g_t]\le u_t-a(u_t-2\beta)$. If $a\le1$, the tower property gives $\E u_t\le2\beta+(1-a)^t\le4\beta$ for $t=\lceil a^{-1}\log(1/(2\beta))\rceil$. If $a>1$, then $t=1$, since $\E u_1\le1-a(1-2\beta)<2\beta$. In this case $n_0\le2D/(1-2\beta)$ because $u_1\ge0$. So $u_t\le4\beta$ with positive probability, and $tn_0\le2D\log(1/(2\beta))+3D\le5D\log(1+b^2)$. Together these give~\eqref{eq:tr-selection} for $G_0=\{\mathbf g_1,\dots,\mathbf g_t\}$.
\end{proof}

\subsection{The Bessel subgroup}\label{subsec:tr-bessel-subgroup}

Lemma~\ref{lem:tr-measures} below fixes the measures on the Bessel subgroup and computes the covolume of its unipotent lattices. Let $U=\mathcal B^{\mathrm u}_0$ and $S_B=U\rtimes H_0$, $H_0=\U(\mathcal{X}_0)$, be the Bessel subgroup of Section~\ref{subsec:fc-bessel} for $j=0$. The simple-root sum $\mathrm{sr}(u)=\sum_{i<\varrho}(f_i^*,uf_{i+1})$ is additive on~$U$ and $H_0$-invariant. The \textbf{generic character} $\chi(u)=\psi_E(-\mathrm{sr}(u)/(p_0p_1\varpi_E))$ on $U(\A_F)$, with~$\psi_E$ of Section~\ref{subsec:nor-weil}, extended trivially on~$H_0$, is trivial on $S_B(F)$. Its finite component~$\chi_f$ is trivial on $U(\A_{F,f})\cap\mathsf h\mathsf K^1\mathsf h^{-1}$ for $\mathsf h\in H_0(\A_{F,f})$. At a real place~$v$ let $\kappa_v=p_0p_1v(\varpi_E)/(2\pi i)\in\R$, $s_{vi}=\kappa_v^{\varrho-i}/\sqrt N$ and $l_{vi}=\abs{s_{vi}}^2$. In the \textbf{rescaled basis} $s_{vi}f_i$, $\bar s_{vi}^{-1}f_i^*$ ($i<\varrho$), $z/\sqrt N$ and the standard basis $\mathsf e_1,\dots,\mathsf e_k$ of~$\mathcal{X}_0$, the simple-root sum is $\mathrm{sr}_v=\mathrm{sr}/\kappa_v$ and $\chi_v(u)=\exp(\mathrm{sr}_v(u)-\overline{\mathrm{sr}_v(u)})$. The norm $\norm\cdot_{\op}$ is the operator norm for which this basis is orthonormal. For $i<\varrho$ let $\mathcal{Y}_{(i+1)}$ be the orthogonal complement of $\sum_{a\le i}(Ef_a+Ef_a^*)$, of dimension $d_i=k+2\varrho-2i-1$. Fix $\varsigma_0\in\calO_E$ of trace one over~$F$. Let $U_i$ consist of the \textbf{Eichler transformations} $\mathsf s_i(\mathsf v,t)$ ($\mathsf v\in\mathcal{Y}_{(i+1)}$, $t+\bar t=0$). They fix $f_a,f_a^*$ ($a<i$) and~$f_i$, and send $f_i^*$ to $f_i^*+\mathsf v+(t-\varsigma_0(\mathsf v,\mathsf v))f_i$ and $y\in\mathcal{Y}_{(i+1)}$ to $y-(\mathsf v,y)f_i$. In~\eqref{eq:fc-test} they have $v_0=f_i$ and $v_1=-\mathsf v-\frac12\bigl(t+(\frac12-\varsigma_0)(\mathsf v,\mathsf v)\bigr)f_i$. Let $\bar U,\bar S_B,\bar H_0\subseteq G$ be the images of $U,S_B,H_0$ intersected with~$\mathsf K$, and $\Gamma_{U,c}=U(F)\cap\mathsf h_c\mathsf K^1\mathsf h_c^{-1}$, a lattice in $U_\infty=\prod_vU(F_v)$.

\begin{lemma}\label{lem:tr-measures}
\begin{enumerate}
\item For $n\ge1$, measurable $\phi_1\ge0$ on $(0,\infty)$ and $\phi_2\ge0$ on the unit sphere~$S$ of~$\C^n$, and $\boldsymbol\Theta$ uniformly distributed on~$S$,
\begin{equation}\label{eq:tr-polar}
 \int_{\C^n}\phi_1(\abs y^2)\,\phi_2(y/\abs y)\,\dd y=\frac{\pi^n}{(n-1)!}\int_0^\infty\phi_1(\alpha)\,\alpha^{n-1}\,\dd\alpha\cdot\E\,\phi_2(\boldsymbol\Theta)\,.
\end{equation}
We put $O=\frac{\abs{\U(k)}}{\abs{\U(r)}}\frac{2\pi^k}{(k-1)!}$ and $\mathfrak c_\infty=\frac{\abs{\U(k)}}{\abs{\U(r)}}\pi^{(m-1)k}$.
\item Each element of~$U$ is uniquely $\mathsf s_0\cdots\mathsf s_{\varrho-1}$ with $\mathsf s_i\in U_i$, and $\dim_FU=2\varrho(k+\varrho)+\varrho$. At a real place, $U_i(F_v)$ carries the Lebesgue measure $\dd\mathsf v\,\dd t$ of the coordinates in the rescaled basis, and $U(F_v)$ and~$U_\infty$ the product measures. The elements of $U\cap\mathsf K^1$ are those of $U\cap\mathsf K$ with the coordinates $(\mathsf v,t)$ divisible by~$p_0p_1$, so $\abs{\bar U}=Q_U:=(p_0p_1)^{n_F(2\varrho(k+\varrho)+\varrho)}$ and $\abs{\bar S_B}=Q_U\abs{\bar H_0}$.
\item The covolume $\nu=\vol(\Gamma_{U,c}\backslash U_\infty)$ does not depend on~$c$, and, with $c_E=2^{n_F}/\sqrt{\abs{\disc E}}$,
\begin{equation}\label{eq:tr-nu}
 \nu\prod_v\prod_{i=0}^{\varrho}l_{vi}^{\,k+2(\varrho-i)}=Q_U\,N^{-kn_F}c_E^{-\varrho(k+\varrho)}\abs{\disc E}^{\varrho/4}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The left-hand side is $\pi^n\E[e^{\abs Z^2}\phi_1(\abs Z^2)\phi_2(Z/\abs Z)]$ for a standard Gaussian vector~$Z$ of~$\C^n$, to which Lemma~\ref{lem:gau-moments}(4) applies. (2) This follows by induction on~$\varrho$ from isotropy, and from the unimodularity of the lattice of Definition~\ref{def:nor-levels}. (3) By density of $U(F)$ in $U(\A_{F,f})$ it suffices to take the standard class. There layer~$i$ contributes $N^{-n_F}c_E^{-d_i}$ (horizontal coordinates), $\abs{\disc E}^{1/4}$ (skew coordinate), $(p_0p_1)^{n_F(2d_i+1)}$ (level) and $Nl_{vi}^{-(d_i+1)}$ at each real~$v$ (rescaled basis). Moreover, $d_i+1=k+2(\varrho-i)$ and $l_{v\varrho}=1/N$.
\end{proof}

\subsection{The real Bessel vector}\label{subsec:tr-bessel}

Here we construct the real Bessel vector (Proposition~\ref{prop:tr-bessel}) from bounds for the matrix coefficient of a highest weight vector in the lowest $K$-type (Lemma~\ref{lem:tr-coefficient}). Let $\pi$ be a discrete series representation of $\U(P',Q')$, $P'+Q'=l$, with maximal compact subgroup~$K$ and Harish-Chandra parameter~$\mu$. In a \textbf{weight basis}, orthonormal for a majorant, the form is $\mathsf J=\diag(\epsilon_i)$ ($\epsilon_i=\pm1$), $K$ is block diagonal with diagonal maximal torus, and $\mu_1>\dots>\mu_l$. Matrices and norms are taken in this basis. Let $\zeta$ be a unit highest weight vector of the lowest $K$-type~$V_\Lambda$, where $\Lambda=\mu+\rho_n-\rho_{\mathrm c}$ and $\rho_n$, $\rho_{\mathrm c}$ are the half-sums of the noncompact and the compact positive roots for this order. Put $a(y)=\inner{\zeta}{\pi(y)\zeta}$ and $q_\alpha(X)=\sum_{i,j}\abs{\alpha_i-\alpha_j}\abs{X_{ij}}^2$ for a weight~$\alpha$.

\begin{lemma}\label{lem:tr-coefficient}
\begin{enumerate}
\item If $\mu_i-\mu_{i+1}\ge H_*$ whenever $\epsilon_i\ne\epsilon_{i+1}$, then $\abs{a(y)}\le\prod_i(\cosh t_i)^{-H_*}\le(2/\norm y_{\op})^{H_*}$, where $(t_i)$ are the Cartan coordinates of~$y$.
\item For $y$ in the group and real diagonal $w\ge0$, $\norm{\sqrt w(y-1)}_{\mathrm F}^2+2\re\tr(w(y-1))=2\sum_{\epsilon_i\ne\epsilon_j}w_i\abs{y_{ij}}^2$.
\item If $T_0\ge\max(l^2,\log\dim V_\Lambda)$ and $\norm{y-1}_{\mathrm F}\le10^{-12}/T_0$, then $\bigl|e^{-\tr(\Lambda\log y)}a(y)-e^{-q_\mu(y-1)/4}\bigr|\le e^{-q_\mu(y-1)/4}/10+e^{-100T_0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is Lemma~\ref{lem:fc-decay}, as $(\mu+\rho)_i-(\mu+\rho)_{i+1}>\mu_i-\mu_{i+1}$, and (2) follows from the row relations $\sum_j\epsilon_j\abs{y_{ij}}^2=\epsilon_i$. (3) Let $\mathbf u$ be Haar-distributed in~$K$. Let $m_i$ be the leading principal minors, and put $m_\alpha=\prod_im_i^{\alpha_i-\alpha_{i+1}}$ and $c_\Lambda=1/\dim V_\Lambda$. We extend Flensted-Jensen's formula~\cite[\S6.3, eq.~(26), p.~220]{SunFormula}, with leading minors as in the proof of Lemma~\ref{lem:fc-decay}, to $y$ near~$1$:
\[
a(y)=c_\Lambda^{-1}\E\bigl[\abs{m_\Lambda(\mathbf u)}^2/m_{\mu+\rho}(\mathbf u^*y^{-1}\mathbf u)\bigr].
\]
Both sides are holomorphic, agree on the positive elements, and transform alike under the diagonal and unitriangular groups. For the mean, the transformation law holds because the Gram--Schmidt change of flag $g\mathsf k=\mathsf k'\beta$ transports the Haar law of the flag~$\mathbf uT$ with Jacobian $\abs{\beta^{-2\rho_{\mathrm c}}}^2$: its tangent map is triangular with diagonal entries $\beta_{jj}/\beta_{ii}$. This Jacobian cancels the factors of the minors, as $\Lambda=\mu+\rho-2\rho_{\mathrm c}$.

Next, we remove the same-sign triangular entries of $y-1$ and expand the logarithms of the minors to second order. This shows that $e^{-\tr(\Lambda\log y)}a(y)$ is the mean of $\exp(-q_\mu(y-1)/4+\mathcal E)$ under the law of~$\mathbf u$ tilted by $c_\Lambda^{-1}\abs{m_\Lambda(\mathbf u)}^2$, where
\[
\abs{\mathcal E}\le10^6\norm{y-1}_{\mathrm F}\bigl(q_\mu(y-1)/4+q_\Lambda(\mathbf u)/2+l^2\bigr).
\]
The bounds $\abs{m_\Lambda(\mathbf u)}^2\le e^{-q_\Lambda(\mathbf u)/2}$ and $c_\Lambda^{-1}\le e^{T_0}$ control the part where $q_\mu(y-1)/4+q_\Lambda(\mathbf u)/2>1000T_0$.
\end{proof}

Let $\mathbf J_v=\U(\mathcal{Y}_0)(F_v)$ and $S_v=U(F_v)\rtimes\U(k)$, with the measures of Definition~\ref{def:nor-levels}(2) and Lemma~\ref{lem:tr-measures}(2) (times the Haar probability). For $s\in S_v$ let $s_{\mathrm c}$ be its $\U(k)$-component, and put $R(\phi)f(y)=\int_{\mathbf J_v}\phi(z)f(yz)\,\dd z$. Let $\pi$ be the discrete series of the rows at~$v$, $\zeta$ a unit highest weight vector of its lowest $K$-type, $a_v(y)=\inner{\zeta}{\pi(y)\zeta}$ and $e_v(y)=\deg_va_v(y^{-1})$. Let $\xi_v$ be a unit highest weight vector of~$\pi_v$, and put $\norm y_B=\inf_{s\in S_v}(1+\norm{sy}_{\op})$. For $y_0\in\mathbf J_v$ put
\begin{equation*}
 \tilde{\mathfrak b}_{y_0}(y)=\int_{S_v}a_v(y_0^{-1}sy)\,\overline{\chi_v(s)}\,\pi_v(s_{\mathrm c})^{-1}\xi_v\,\dd s\,,\qquad\mathrm v(y_0)=\vol\{s\in S_v:\norm{y_0^{-1}sy_0-1}_{\op}\le1\}\,.
\end{equation*}

\begin{proposition}[The real Bessel vector]\label{prop:tr-bessel}
For all sufficiently large~$x$, every real place~$v$ and $R_{\mathrm{cut}}=b^{3m+2}$:
\begin{enumerate}
\item there is $y_0\in\mathbf J_v$ with $\norm{y_0}_B\le b^{5m/2}$ and $\abs{\inner{\xi_v}{\tilde{\mathfrak b}_{y_0}(y_0)}}\ge b^{-60(r+k)^2}\mathrm v(y_0)$;
\item for it, $\tilde{\mathfrak b}_{y_0}$ has finite positive norm $\norm{\tilde{\mathfrak b}_{y_0}}_2$ in $L^2(U(F_v)\backslash\mathbf J_v)$, and $\mathfrak b_v=\sqrt{d_v}\,\tilde{\mathfrak b}_{y_0}/\norm{\tilde{\mathfrak b}_{y_0}}_2$ satisfies $\mathfrak b_v(u\mathsf ky)=\chi_v(u)\pi_v(\mathsf k)\mathfrak b_v(y)$ ($u\in U(F_v)$, $\mathsf k\in\U(k)$), $\norm{\mathfrak b_v}_2^2=d_v$ and $R(e_v)\mathfrak b_v=\mathfrak b_v$;
\item there are a left $S_v$-invariant $\mathfrak h_v\ge0$ and a finite measure~$\mu_v$ on~$\mathbf J_v$ with $\norm{\mathfrak b_v(y)}\le\mathfrak h_v(y)\le\int\ind[\norm{yz}_B\le R_{\mathrm{cut}}]\,\dd\mu_v(z)$, $\mu_v(\mathbf J_v)\int_{U\backslash\mathbf J_v}\mathfrak h_v\le b^{2r^3}d_v$, and $\norm{\mathfrak b_v(y)}\le b^{-3r^3n_F}\mathfrak h_v(y)$ if $\norm y_B>R_{\mathrm{cut}}-1$;
\item the \textbf{truncated Bessel vector} $\mathfrak b_v^\flat(y)=\max(0,\min(1,R_{\mathrm{cut}}-\norm y_B))\,\mathfrak b_v(y)$ has $\norm{\mathfrak b_v^\flat}_2^2\le d_v$ and $\norm{\mathfrak b_v^\flat-\mathfrak b_v}_2^2\le b^{-10r^2}d_v$.
\end{enumerate}
\end{proposition}

\begin{proof}
We construct an element~$y_0$ at which the phases of the three factors of the integrand cancel near~$1$. In a weight basis of~$\pi$, $\Lambda_v=p_v+\rho_n-\rho_{\mathrm c}$ vanishes on the first $k-1$ coordinates. On the last~$m$ coordinates it decreases strictly and lies in $[-3u_\tau,-u_\tau]$, as $2mr^8+r\le u_\tau$, and the signs~$\epsilon_i$ alternate. Entries of~$p_v$ at coordinates of opposite signs differ by at least $2r^8\ge H_*:=r^7$. Take the weight basis orthonormal for the inner product of the rescaled basis, which is a majorant, with the first $k-1$ basis vectors orthogonal to the line~$\ell_0$ with $\xi_v\in\Sym^a(\ell_0)$ (any line if $\tau\notin\mathcal{T}$), $P_0$ the projection on~$\ell_0$, and $a_0=a\ind[\tau\in\mathcal{T}]$. Lagrange interpolation at the integer nodes $0$ and $\Lambda_{v,k-2+i}-a_0$, of modulus at most $2b^2$, gives vectors $\omega_0,\dots,\omega_{m-1}$ supported on the last~$m$ coordinates, of norm at most $\sqrt m(2b^2)^{m-1}$, with $(\omega_n,\omega_{n'})=\ind[n=n'=0]-\ind[n+n'=m]$ for $n+n'\le m$. By Witt's theorem~\cite{Scharlau1985} some $y_0\in\mathbf J_v$ with $\norm{y_0}_B\le b^{5m/2}$ fixes the first $k-1$ basis vectors and sends $\omega_0$ into~$\ell_0$, $\omega_i$ to $s_{v,i-1}f_{i-1}$ ($1\le i\le\varrho$) and $\omega_{h_0}$ to $z/\sqrt N$. Then $y_0\Lambda_vy_0^{-1}$ is the shift $f_{i-1}\mapsto\kappa_v^{-1}f_i$, plus its adjoint, plus a flag-preserving operator acting on~$\mathcal{X}_0$ as $a_0P_0$, so that for $s\in S_v$ and $\mathfrak g_s=y_0^{-1}sy_0$, and also for logarithms near~$1$,
\begin{equation*}
 \tr(\Lambda_v(\mathfrak g_s-1))-\tr(a_0P_0(s_{\mathrm c}-1))=\mathrm{sr}_v(s)-\overline{\mathrm{sr}_v(s)}\,.
\end{equation*}
For~(1) let $d_*=(r+k)^2$, $T_0=3d_*\log b$ and $\delta_*=10^{-13}/T_0$. Where the opposite-sign entries of~$\mathfrak g_s$ have squared norm above~$\delta_*^2$, Lemma~\ref{lem:tr-coefficient}(1) and $H_*\ge10^{30}T_0^3$ bound the integrand~$\Xi$ of $\inner{\xi_v}{\tilde{\mathfrak b}_{y_0}(y_0)}$ by $e^{-100T_0}(2/\norm{\mathfrak g_s}_{\op})^{8d_*}$. Elsewhere Lemma~\ref{lem:tr-coefficient}(2) and the trace identity, after a unitary change of~$s$ on the first $k-1$ coordinates that leaves~$\Xi$ unchanged, bring $\mathfrak g_s$ and~$s_{\mathrm c}$ within $\sqrt{13}\,\delta_*<10^{-12}/T_0$ of~$1$. There Lemma~\ref{lem:tr-coefficient}(3) and the trace identity for logarithms cancel the phases, so that $\re\Xi\ge\abs\Xi/2-5e^{-100T_0}$. As $\abs\Xi\ge1/4$ on a set of mass at least $b^{-54d_*}\mathrm v(y_0)$ and, by packing, $\int(2/\norm{\mathfrak g_s}_{\op})^{8d_*}\dd s\le2^{30d_*}\mathrm v(y_0)$, this gives $\re\inner{\xi_v}{\tilde{\mathfrak b}_{y_0}(y_0)}\ge(b^{-54d_*}/8-2^{30d_*+4}b^{-150d_*})\mathrm v(y_0)\ge b^{-60d_*}\mathrm v(y_0)$. For (2)--(4), equivariance holds by invariance of the Haar measures, and $R(e_v)\tilde{\mathfrak b}_{y_0}=\tilde{\mathfrak b}_{y_0}$ by Schur orthogonality~\cite{HarishChandra1966} with Lemma~\ref{lem:tr-good}(3). By Lemma~\ref{lem:tr-coefficient}(1), $\norm{\tilde{\mathfrak b}_{y_0}}\le\Phi_*:=\int_{S_v}\varphi_*(y_0^{-1}s\,\cdot\,)^2\dd s$ with $\varphi_*=(2/\norm\cdot_{\op})^{16r^2+2}$. Where $\norm y_B>R_{\mathrm{cut}}-1$ we have $\norm{\tilde{\mathfrak b}_{y_0}}\le b^{-3r^3n_F}\Phi_*$, as there $\norm{y_0^{-1}sy}_{\op}>2b$ and $2(16r^2+2)+3r^3n_F\le H_*$ (Lemma~\ref{lem:sizes}(2),(3)). The reproducing identity at~$y_0$ and~(1) give the lower bound $\norm{\tilde{\mathfrak b}_{y_0}}_2^2\ge b^{-Cr^2}\mathrm v(y_0)\vol\{\norm{z-1}_{\op}\le1\}$ with an absolute constant~$C$. With this bound, packing gives~(3) with $\mathfrak h_v$ a multiple of~$\Phi_*$ and $\mu_v$ a multiple of $\varphi_*(z)\dd z$, as $Cr^2\le r^3$. Finally,~(3) gives~(4), as $b^{-6r^3n_F+2r^3}\le b^{-10r^2}$.
\end{proof}

\subsection{Unfolding and rational orbits}\label{subsec:tr-unfolding}

Here we unfold the second moment (Proposition~\ref{prop:tr-unfolding}) and describe the rational double cosets that contribute to it (Proposition~\ref{prop:tr-orbits}). Let $\Gamma=\U(\mathcal{Y}_0)(F)$ and $\mathbf J=\U(\mathcal{Y}_0)(\A_F)=\mathbf J_\infty\times\mathbf J_f$, with the measures of Definition~\ref{def:nor-levels}(2), so that $\vol\mathsf K^1=1/\abs G$. Fix orthonormal bases $(\xi_{v,j})_j$ of the~$\pi_v$. For a multi-index $i=(i_v)_v$, let $\phi_{c,i}$ be the column with value $\bigotimes_v\xi_{v,i_v}$ at~$\mathsf h_c$ and zero at the other classes. These columns form an orthonormal basis of~$\mathcal{V}$ (Lemma~\ref{lem:tr-marked}(1)). Put $\mathfrak B_i(y)=\prod_v\inner{\xi_{v,i_v}}{\mathfrak b_v(y_v)}$, and $\mathfrak B_i^\flat$ likewise with~$\mathfrak b_v^\flat$. The \textbf{cutoffs} $\varkappa_c\ge0$ on~$\mathbf J_\infty$ satisfy $\sum_{\gamma\in\Gamma_{U,c}}\varkappa_c(\gamma y)=1$, so that $\int_{U_\infty}\varkappa_c(uy)\dd u=\nu$. Let $U^0\subseteq U$ be the subgroup fixing each~$f_a$ for $0\le a\le\varrho$, and $U^0_c=U^0(F)\cap\Gamma_{U,c}$. The cutoffs have the two properties used in Section~\ref{sec:moment}: (I)~$\sum_{u\in U^0_c}\varkappa_c(uy)$ is invariant under left multiplication by the groups $U^0(F_v)H_0(F_v)$, and (P)~$\varkappa_c(y)=0$ if $\norm{y_v}_B\le R_{\mathrm{cut}}$ for all~$v$ and $\norm{y_v^{-1}f_\alpha}>b^{2h_0^2}$ in the rescaled basis for some $v,\alpha$. Such cutoffs are $\varkappa_c=\eta_c\ind_{\mathcal R}/\mathsf n_c$, where $\sum_{u\in U^0_c}\eta_c(uy)=1$ and $\mathcal R$ is the set where $\norm{y_v^{-1}f_\alpha}\le h_0(1+p_0p_1Nb^2)\norm{y_v}_B$ for all $v,\alpha$ (invariant under these groups). Here $\mathsf n_c(y)\ge1$ is the number of cosets $U^0_c\delta$ with $\delta y\in\mathcal R$ (rounding as in Lemma~\ref{lem:mom-cut}(1)). Property~(P) holds as $h_0(1+p_0p_1Nb^2)R_{\mathrm{cut}}\le b^{2h_0^2}$. The functions~$\mathsf C_{c,i}$ and the constant~$c_P$ of $P=c_PP^\circ$ are
\begin{equation}\label{eq:tr-seed}
 \mathsf C_{c,i}(y)=\varkappa_c(y_\infty)\mathfrak B_i(y_\infty)\ind_{\mathsf h_c\mathsf K^1}(y_f)\,,\qquad P^\circ\phi_{c,i}(y)=\sum_{\gamma\in\Gamma}\mathsf C_{c,i}(\gamma y)\,,\qquad c_P=(\nu\vol\mathsf K^1)^{-1/2}\,,
\end{equation}
and the functions~$\mathsf C^\flat_{c,i}$ have the same definition with~$\mathfrak B_i^\flat$ in place of~$\mathfrak B_i$. The map $P^\circ$ does not depend on~$\varkappa_c$. For $g\in G$ with a lift $l\in\mathsf K$ let $\Gamma(c',g,c)=\{\gamma\in\Gamma:\mathsf h_{c'}^{-1}\gamma\mathsf h_c\in l^{-1}\mathsf K^1\}$ and
\begin{equation}\label{eq:tr-amplitude}
 A_{(c,i),(c',i')}(g)=\sum_{\gamma\in\Gamma(c',g,c)}\int_{\mathbf J_\infty}\overline{\varkappa_{c'}(\gamma y)\mathfrak B_{i'}(\gamma y)}\,\varkappa_c(y)\mathfrak B_i(y)\,\dd y\,.
\end{equation}
The coordinate vectors $Z_c=(Z_{c,i})_i$, $Z_{c,i}=\inner{\phi_{c,i}}Z$, and~$Z'_c$ of $Z(\mathsf h_c)$ and $Z'(\mathsf h_c)$ are independent standard Gaussian vectors (Lemma~\ref{lem:tr-marked}(1)). The Gaussian fields $\mathsf S_c=\sum_iZ_{c,i}\mathfrak B_i$ and $\mathsf S'_c=\sum_iZ'_{c,i}\mathfrak B_i$ on~$\mathbf J_\infty$, and $\mathsf S^\flat_c$, $\mathsf S'^\flat_c$ built with~$\mathfrak B_i^\flat$, are independent centered Gaussian random functions. Finally, $\chi_{\bar U}(\bar u)=\chi_f(u)$ ($u\in U(\A_{F,f})\cap\mathsf K$ reducing to~$\bar u$) is a character of~$\bar U$.

\begin{proposition}[Unfolding]\label{prop:tr-unfolding}
For all sufficiently large~$x$, the following holds for both $\mathsf C_{c,i}$ and~$\mathsf C^\flat_{c,i}$, with the corresponding definitions of the other objects:
\begin{enumerate}
\item for $l\in\mathbf J$, $\sum_{\gamma\in\Gamma}\int_{\mathbf J}\abs{\mathsf C_{c',i'}(\gamma yl)\mathsf C_{c,i}(y)}\,\dd y<\infty$, $\sum_\gamma\abs{\mathsf C_{c,i}(\gamma y)}$ is bounded, and $P^\circ\phi_{c,i}\in\mathcal A_0$ for the functions~$\mathsf C_{c,i}$.
\item for $g\in G$, almost surely,
\begin{equation}\label{eq:tr-cross}
 \mathsf X(g)=\frac1\nu\sum_{c,c'\in\mathcal C}\ \sum_{\gamma\in\Gamma(c',g,c)}\int_{\mathbf J_\infty}\overline{\varkappa_c(y)\mathsf S_c(y)}\,\varkappa_{c'}(\gamma y)\mathsf S'_{c'}(\gamma y)\,\dd y\,,
\end{equation}
the series and the integrals converging absolutely. Equivalently, the entry $(P^*\rho(g)P)_{(c,i),(c',i')}$ is $\overline{A_{(c,i),(c',i')}(g)}/\nu$, so that $\mathcal Q(g)=\sum\abs{A_{(c,i),(c',i')}(g)/\nu}^2$. For the functions~$\mathsf C^\flat_{c,i}$, all these objects use~$\mathfrak B_i^\flat$ in place of~$\mathfrak B_i$.
\item For the functions~$\mathsf C_{c,i}$, the terms of~$\mathsf X(1)$ with $\gamma\in S_B(F)$ sum to $\inner Z{Z'}$. For the functions~$\mathsf C^\flat_{c,i}$, these terms sum to $\prod_v(\norm{\mathfrak b_v^\flat}_2^2/d_v)\inner Z{Z'}$. The product lies in $(0,1]$. Equivalently, the terms of $A_{(c,i),(c',i')}(1)$ with $\gamma\in S_B(F)$ sum to $\nu\,\ind[(c,i)=(c',i')]$, respectively $\nu\prod_v(\norm{\mathfrak b_v^\flat}_2^2/d_v)\,\ind[(c,i)=(c',i')]$. Suppose $g\in G$ has trivial components at all places of~$\Sigma_0$ or at all places of~$\Sigma_1$. For both choices of functions, if $g\notin\bar U$, the terms of $A_{(c,i),(c,i')}(g)$ with $\gamma\in S_B(F)$ sum to zero. If $g\in\bar U$, they sum to $\chi_{\bar U}(g^{-1})$ times their value at $g=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) and~(2) follow by unfolding (Lemma~\ref{lem:gau-quotient}(2)), as the majorant of Proposition~\ref{prop:tr-bessel}(3) has compact support modulo~$U(F_v)$, $R(e_v)\mathfrak b_v=\mathfrak b_v$, and the integral over~$\mathbf J_f$ is $\vol\mathsf K^1\ind[\gamma\in\Gamma(c',g,c)]$. Expanding $Z,Z'$ in the basis $(\phi_{c,i})$ turns the entries into~\eqref{eq:tr-cross}. (3) For $\gamma\in S_B(F)\cap\Gamma(c',1,c)$ the $H_0$-component is an isometry of lattices with level structure, so $c=c'$ and $\gamma\in\Gamma_{U,c}$ (Lemma~\ref{lem:tr-marked}(1)). These terms give $\nu$ times, in each real factor, the Gram operator $\int_{U(F_v)\backslash\mathbf J_v}\mathfrak b_v\mathfrak b_v^*$, which commutes with $\pi_v(\U(k))$ (Proposition~\ref{prop:tr-bessel}(2)) and so is the scalar $\norm{\mathfrak b_v}_2^2/d_v=1$, respectively $\norm{\mathfrak b_v^\flat}_2^2/d_v$ (Lemma~\ref{lem:gau-uniform}(3)). Suppose that $g\in G$ is trivial on~$\Sigma_0$ or on~$\Sigma_1$. The $H_0$-component of $\gamma\in S_B(F)\cap\Gamma(c,g,c)$ acts trivially on $\Lambda_c/\mathfrak p_w\Lambda_c$ at those places, hence is trivial (Lemma~\ref{lem:tr-marked}(1)), and $\mathsf h_c^{-1}\gamma\mathsf h_c\in U(\A_{F,f})\cap\mathsf K$ reduces to~$g^{-1}$. So there are no such terms unless $g\in\bar U$, and then they form one coset $\gamma_1\Gamma_{U,c}=\Gamma_{U,c}\gamma_1$, on which the equivariance in Proposition~\ref{prop:tr-bessel}(2) and $\chi(\gamma)=1$ give the factor $\chi_f(\mathsf h_c^{-1}\gamma_1\mathsf h_c)=\chi_{\bar U}(g^{-1})$, the cutoffs summing to one over the coset.
\end{proof}

On $\A_E/E$, of mass one, the characters are $y\mapsto\psi_E(\xi y)$, $\xi\in E$~\cite{Tate1967}, and we put $\widehat{\mathcal F}(\xi)=\int_{\A_E}\mathcal F(y)\psi_E(-\xi y)\dd y$.

\begin{lemma}[One-sided Poisson inequality]\label{lem:tr-poisson}
If $\mathcal F\ge0$ is integrable on~$\A_E$ and lower semicontinuous at each point of a finite set $T'\subset E$, then $\sum_{\alpha\in T'}\mathcal F(\alpha)\le\sum_{\xi\in E}\abs{\widehat{\mathcal F}(\xi)}$.
\end{lemma}

\begin{proof}
We smooth by Brownian motion. Let $W$ be a Brownian motion in $E_\infty=E\otimes_\Q\R$ (Haar measure as volume), and let $\mathbf u_n$ be independent Haar-distributed points of compact open subgroups $\mathsf K_n\downarrow0$ of~$\A_{E,f}$. Semicontinuity and Fatou's lemma bound the left-hand side by $\liminf_n\E\sum_{\alpha\in E}\mathcal F(W_{t_n}+\mathbf u_n+\alpha)$, $t_n\downarrow0$. By Fubini's theorem this mean is $\sum_\xi\mu_n(\xi)\widehat{\mathcal F}(\xi)$ with the coefficients $\mu_n(\xi)\in[0,1]$ of the law of Brownian motion on a torus~\eqref{eq:torus-kernel}.
\end{proof}

For $\gamma\in\Gamma$ let $\mathsf Z(\gamma)=((f_i,\gamma f_{i'}))_{0\le i,i'\le\varrho}$ be the matrix of pairings and $\mathsf D_j(\gamma)$ its leading minors ($\mathsf D_0=1$), which are invariant under~$U$. Put $\mathrm{disc}(\gamma)=\abs{\mathsf D_{\varrho+1}}^2-N^2\abs{\mathsf D_\varrho}^2$. For $\mathbf p\in(E^\times)^\varrho$, the element $\mathsf w_{\mathbf p}\in\Gamma$ sends $f_i\mapsto\mathbf p_if_i^*$, $f_i^*\mapsto\bar{\mathbf p}_i^{-1}f_i$ and fixes $\mathcal{X}_0\perp Ez$. The element~$\gamma$ is \textbf{relevant} if $\chi_f(u)=\chi_f(\gamma^{-1}u\gamma)$ for all $u\in U(F)\cap\gamma U(F)\gamma^{-1}$. Write $\sigma(\alpha)=\sum_i\alpha_if_i$ for $\alpha\in E^{\varrho+1}$. For $0\le j\le\varrho$ a vector in $\mathsf F_j\cap\gamma\mathsf F_j$ has two coordinate vectors $\alpha,\alpha'$ supported on $\{0,\dots,j\}$, with $\sigma(\alpha)=\gamma\sigma(\alpha')$. For $g\in G$ with a lift~$l$, and the Haar measures giving $U(\A_{F,f})\cap\mathsf h_{c'}\mathsf K^1\mathsf h_{c'}^{-1}$ and $U(\A_{F,f})\cap\mathsf h_c\mathsf K^1\mathsf h_c^{-1}$ mass one,
\begin{equation}\label{eq:tr-kl}
 \mathrm{Kl}_{c,c',g}(\gamma)=\int_{U(\A_{F,f})^2}\chi_f(u)\,\overline{\chi_f(u')}\,\ind\bigl[\mathsf h_{c'}^{-1}u\gamma u'^{-1}\mathsf h_c\in l^{-1}\mathsf K^1\bigr]\,\dd u\,\dd u'\,.
\end{equation}

\begin{proposition}[Rational orbits]\label{prop:tr-orbits}
Parts~(3) and~(4) apply to both $\mathsf C_{c,i}$ and~$\mathsf C^\flat_{c,i}$, with the corresponding definitions of the other objects.
\begin{enumerate}
\item If $\mathsf D_1(\gamma),\dots,\mathsf D_\varrho(\gamma)\ne0$, then $\gamma=u_1\mathsf w_{\mathbf p}\gamma_0u_2$ for unique $u_1,u_2\in U(F)$, $\mathbf p\in(E^\times)^\varrho$, $\gamma_0\in\U(\mathcal{X}_0\perp Ez)(F)$, and $U\cap\mathsf w_{\mathbf p}\gamma_0U(\mathsf w_{\mathbf p}\gamma_0)^{-1}=1$. If $\gamma_0z=\mathsf y+\lambda z$ ($\mathsf y\in\mathcal{X}_0$) and $\mathsf t=(z,\gamma_0z)$, then $N(\mathsf y,\mathsf y)=\abs{\mathsf t}^2-N^2$, $\mathrm{disc}(\gamma)=\abs{\mathbf p_0\cdots\mathbf p_{\varrho-1}}^2N(\mathsf y,\mathsf y)$, and if $\mathrm{disc}(\gamma)\ne0$ then $\abs{v(\mathsf t)}>N$ at every real place.
\item Let $\gamma$ be relevant, and $\mathcal L_j\subseteq E^2$ the set of coordinate pairs $(\alpha_j,\alpha'_j)$ arising from vectors in $\mathsf F_j\cap\gamma\mathsf F_j$. Then $\mathcal L_j\subseteq\mathcal L_{j+1}$ for $j<\varrho$. Each nonzero~$\mathcal L_j$ is one line $E(\lambda',1)$ with $\lambda'\bar\lambda'=1$. If $\mathcal L_j\ne0$, choosing for each $a=j,\dots,\varrho$ a vector in $\mathsf F_a\cap\gamma\mathsf F_a$ with $(\alpha_a,\alpha'_a)\ne(0,0)$ gives a triangular basis of $\mathsf F_\varrho$ modulo~$\mathsf F_{j-1}$. If $\mathrm{disc}(\gamma)=0$, the least~$j$ with $\mathcal L_j\ne0$ is at most~$\varrho$ and $\mathsf D_j(\gamma)\ne0$. If also $\mathsf D_1(\gamma)\cdots\mathsf D_\varrho(\gamma)\ne0$, then $j=\varrho$ and $\gamma_0z=\lambda'z$ in~(1).
\item For $\gamma=\mathsf w_{\mathbf p}\gamma_0$ as in~(1), the terms of~\eqref{eq:tr-cross} from $U(F)\gamma U(F)$ sum, for both choices of functions, to $\nu^{-1}\sum_{c,c'}\overline{\mathrm{Kl}_{c,c',g}(\gamma)}\int_{\mathbf J_\infty}\overline{\mathsf S_c(y)}\,\mathsf S'_{c'}(\gamma y)\,\dd y$, where~\eqref{eq:tr-kl} is a finite product of local integrals, one at almost all places. Equivalently, the terms of $A_{(c,i),(c',i')}(g)$ from $U(F)\gamma U(F)$ sum to $\mathrm{Kl}_{c,c',g}(\gamma)\int_{\mathbf J_\infty}\overline{\mathfrak B_{i'}(\gamma y)}\mathfrak B_i(y)\dd y$.
\item If $\gamma$ is not relevant, the terms of~\eqref{eq:tr-cross} from $U(F)\gamma U(F)$ sum to zero, for both choices of functions, and so do those of every entry $A_{(c,i),(c',i')}(g)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Row reduction in the order $f_0,\dots,f_\varrho$ from the pivot $\mathsf D_1(\gamma)$ gives the decomposition, unique as $\mathsf w_{\mathbf p}\gamma_0$ carries the flag to the opposite flag. The identities follow from $\mathsf Z(\mathsf w_{\mathbf p}\gamma_0)=\diag(\mathbf p_0,\dots,\mathbf p_{\varrho-1},\mathsf t)$ and $(\gamma_0z,\gamma_0z)=-N$. (2) Take a vector $\sigma(\alpha)=\gamma\sigma(\alpha')$ in $\mathsf F_a\cap\gamma\mathsf F_a$ for some $a<\varrho$ and a vector $\delta\perp\mathsf F_a+\gamma\mathsf F_a$. The transvections $u_\kappa(y)=y+\kappa\sigma(\alpha)(\delta,y)-(\delta+\tfrac12(\delta,\delta)\kappa\sigma(\alpha))(\kappa\sigma(\alpha),y)$ ($\kappa\in E$) lie in $U\cap\gamma U\gamma^{-1}$. Their simple-root sums differ by $\kappa(\delta,\sigma(\alpha^+)-\gamma\sigma(\alpha'^+))$, where $\alpha^+$ is the shifted vector. So relevance makes $\sigma(\alpha^+)-\gamma\sigma(\alpha'^+)\in\mathsf F_a+\gamma\mathsf F_a$. Thus $\sigma(\alpha^+)-v=\gamma(\sigma(\alpha'^+)-v')$ for some $v,v'\in\mathsf F_a$, giving a vector in $\mathsf F_{a+1}\cap\gamma\mathsf F_{a+1}$ with $(a+1)$-st coordinates $(\alpha_a,\alpha'_a)$. Iteration gives the triangular spanning. At~$\varrho$, $(\sigma(\alpha),\sigma(\alpha))=-N\abs{\alpha_\varrho}^2$ gives the line. If $\mathrm{disc}(\gamma)=0$, a kernel vector of~$\mathsf Z(\gamma)$ or the last column of its adjugate gives a nonzero vector in $\mathsf F_\varrho\cap\gamma\mathsf F_\varrho$, by definiteness of~$\mathcal{X}_0$, and the rest of~(2) follows from the minimality of~$j$. (3) Unfold the cutoffs (Proposition~\ref{prop:dict-unfold}(2)) over the injective parametrization $(u,u')\mapsto u\gamma u'^{-1}$ of~(1), with $\overline{\chi_\infty(u)}\chi_\infty(u')=\chi_f(u)\overline{\chi_f(u')}$. (4) On a double coset $\Gamma_{U,c'}\gamma_1\Gamma_{U,c}$ the integrand transforms under $(U\cap\gamma_1U\gamma_1^{-1})(F_\infty)$ by a character trivial on the lattice $\Gamma_{U,c'}\cap\gamma_1\Gamma_{U,c}\gamma_1^{-1}$ and, by irrelevance and the equality of the finite and inverse real character values on rational points, not trivial, so its mean at a Haar-distributed point vanishes (Proposition~\ref{prop:dict-unfold}(4)).
\end{proof}

\subsection{Siegel's mean value and the shell inequality}\label{subsec:tr-siegel}

Here we prove Siegel's inequality (Proposition~\ref{prop:tr-siegel}) and the shell inequality (Proposition~\ref{prop:tr-shell}). Let $\mathsf t\in E$ with $\abs{v(\mathsf t)}>N$ at the real places, $\alpha_{\mathsf t}=\mathsf t\bar{\mathsf t}/N-N$, and $\Sigma$ a finite set of finite places of~$F$ containing those over $p_0p_1N$ and those where $\alpha_{\mathsf t}$ is not integral. Write $\mathsf m=\mathsf m(\mathsf y,u)=\mathsf y-(u/N)z$ for $\mathsf y\in\mathcal{X}_0\otimes E_\Sigma$ and $u\in E_\Sigma=E\otimes_FF_\Sigma$. The intersection of the lattice~$\Lambda^{\mathcal{Y}}_0$ of Definition~\ref{def:nor-levels}(1) with $(\mathcal{X}_0\perp Ez)\otimes E_\Sigma$ has the basis $\mathsf e_1,\dots,\mathsf e_{k-1}$, $\mathsf e_k/\bar\pi_N+\tilde u_0z/N$, $\tilde u_0z$, where $\mathsf e_1,\dots,\mathsf e_k$ is the standard basis of~$\mathcal{X}_0$. Let $\mu_\Sigma$ be the measure on the quadric $(\mathsf m,\mathsf m)=-N$ obtained by disintegrating the Haar measure that gives this lattice mass one along $\mathsf m\mapsto(\mathsf m,\mathsf m)$, against the Haar measure of~$F_\Sigma$ that gives its integers mass one. Consider finitely many distinct pairs $(c,\mathsf y)$ with $c\in\mathcal C$, $(\mathsf y,\mathsf y)=\alpha_{\mathsf t}$ and $\mathsf h_c^{-1}\mathsf y$ integral off~$\Sigma$, carrying weights $a_{c,\mathsf y}\ge0$ of total $a(c)$ over the~$\mathsf y$. Let $\Psi$ be a function with $\Psi\ge a_{c,\mathsf y}$ near the orbit of $\mathsf m((\mathsf h_c^{-1}\mathsf y)_\Sigma,\mathsf t)$ under the column level at~$\Sigma$. Put $G_{\mathsf t}=\prod_v(\abs{v(\mathsf t)}^2-N^2)^{k-1}$ and $C_{\mathrm S}=\abs{\disc E}^{1/4}c_E^{\,k}\bigl(\pi^k/((k-1)!N^k)\bigr)^{n_F}$.

\begin{proposition}[Siegel's inequality]\label{prop:tr-siegel}
\begin{enumerate}
\item Let $v$ be a finite place of~$F$ with residue field of order~$q_v$, and $\psi_v$ a character of~$F_v$ trivial on~$\calO_{F_v}$ and not on~$\mathfrak p_v^{-1}$. Let $L$ be a unimodular Hermitian lattice of rank $n'\ge3$ over $\calO_{E\otimes F_v}$, and $\mathbf X$ Haar-distributed in~$L$. Then $\abs{\E\psi_v(\xi(\mathbf X,\mathbf X))}=q_v^{-n'j}$ for $\xi$ of valuation $-j<0$. The law of $(\mathbf X,\mathbf X)$ has density at most $(1-q_v^{1-n'})^{-1}$ at integral~$\alpha$ (relative to the Haar probability of~$\calO_{F_v}$), and its density at $\alpha=1$ is within $(q_v^{n'-1}-1)^{-1}$ of~$1$.
\item For a uniformly distributed class~$\mathbf c\in\mathcal C$ and every compact open subgroup~$\mathfrak n$ of~$E_\Sigma$ small in terms of these data (lower integrals for nonmeasurable~$\Psi$),
\begin{equation}\label{eq:tr-siegel}
 \vol(\mathfrak n)\,\E\,a(\mathbf c)\le(1+O(b^{-6}))\,C_{\mathrm S}\,G_{\mathsf t}\int_{(z,\mathsf m)\in\mathsf t+\mathfrak n}\Psi\,\dd\mu_\Sigma\,,
\end{equation}
with an absolute implied constant.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\mathbf X'$ be an independent copy of~$\mathbf X$. Then $\mathbf d=\mathbf X'-\mathbf X$ is Haar-distributed and independent of~$\mathbf X$, and averaging over~$\mathbf X$ (Lemmas~\ref{lem:dict-phase}(1) and~\ref{lem:tr-unramified}) gives $\abs{\E\psi_v(\xi(\mathbf X,\mathbf X))}^2=\Prob(\mathbf d\in\mathfrak p_v^jL)=q_v^{-2n'j}$. Fourier inversion gives the density bounds. (2) A locally constant invariant minorant of~$\Psi$ attaining the weights, times the lattice indicators off~$\Sigma$, is a finite sum of factorizable tests with the same components off~$\Sigma$, with representation numbers $r(c)\ge a(c)$ at~$\alpha_{\mathsf t}$. As the~$\Gamma_c$ are trivial, $\mathbf c$ is the class of a Haar-distributed point of $[\U(\mathcal{X}_0)]$. The Siegel--Weil formula for one vector~\cite[\S52, Thm.~5]{Weil1965} (definite~$\mathcal{X}_0$ of rank $k\ge3$), applied term by term, writes $\E\,r(\mathbf c)$ as $\abs{\disc E}^{1/4}c_E^{\,k}$ (Lemma~\ref{lem:tr-unramified}) times the product of the local densities. The real densities are $\pi^k\alpha_v^{k-1}/(k-1)!$ with $\alpha_v=(\abs{v(\mathsf t)}^2-N^2)/N$ (by~\eqref{eq:tr-polar}). The densities off~$\Sigma$ have product at most $\zeta(k-1)^{n_F}\le1+O(b^{-6})$ by~(1), as $3n_F2^{1-k}\le b^{-6}$. The density at~$\Sigma$ is locally constant near~$\mathsf t$. In the coordinates $(\mathsf y,u)$, with mass one for the integral points, the lattice induced on $(\mathcal{X}_0\perp Ez)\otimes E_\Sigma$ has volume $\abs{N}_{E_\Sigma}/\abs{\bar\pi_N}_{E_\Sigma}=N^{-n_F}$, so $\dd\mathsf y\,\dd u=N^{-n_F}\dd\mathsf m$. Disintegrating at $(\mathsf m,\mathsf m)=-N$ gives~\eqref{eq:tr-siegel}.
\end{proof}

For the shell inequality, let $\Sigma$ also contain the places where the data below or their inverses are not integral. Let $\mathfrak F$ be a nonempty finite set of quadruples $(c_\iota,c'_\iota,g_\iota,\gamma_\iota)\in\mathcal C^2\times G\times\U(\mathcal{X}_0\perp Ez)(F)$ with $(z,\gamma_\iota z)=\mathsf t$, and $\mathsf A\subset(E^\times)^\varrho$ finite. Put $\mathrm{Kl}_{\iota\mathbf p}=\mathrm{Kl}_{c_\iota,c'_\iota,g_\iota}(\mathsf w_{\mathbf p}\gamma_\iota)$, and let $\mathbf r_{\iota\mathbf p}$ be the vector of the integrals $\int\overline{\mathfrak B^\flat_{i'}(\mathsf w_{\mathbf p}\gamma_\iota y)}\mathfrak B^\flat_i(y)\dd y$. The cross-correlation of the truncated Gaussian fields is $\mathsf Y_{\iota\mathbf p}=\int_{\mathbf J_\infty}\overline{\mathsf S^\flat_{c_\iota}(y)}\,\mathsf S'^\flat_{c'_\iota}(\mathsf w_{\mathbf p}\gamma_\iota y)\,\dd y=\sum_{i,i'}\overline{Z_{c_\iota,i}}\,Z'_{c'_\iota,i'}\,\overline{(\mathbf r_{\iota\mathbf p})_{i,i'}}$. Let $Z_\Sigma$ be a group with $\mathsf K^1_\Sigma\subseteq Z_\Sigma\subseteq\mathsf K_\Sigma$ and all $g_\iota\in Z_\Sigma/\mathsf K^1_\Sigma$, and put $d_Z=\abs{Z_\Sigma/\mathsf K^1_\Sigma}$, $\mathrm m_1=\vol\mathsf K^1_\Sigma$ and $M_Z=d_Z\mathrm m_1^2\abs{\bar U}^2$. Define $\phi_\Sigma$ by $\phi_\Sigma(uk)=\chi_\Sigma(u)$ for $u\in U(F_\Sigma)$ and $k\in\mathsf K^1_\Sigma$, and $\phi_\Sigma=0$ off $U(F_\Sigma)\mathsf K^1_\Sigma$. Put $\phi_{\Sigma,\mathsf a}(y)=\phi_\Sigma(y\mathsf a^{-1})$ for $\mathsf a\in Z_\Sigma/\mathsf K^1_\Sigma$, and for $l\in\U(\mathcal{X}_0\perp Ez)(F_\Sigma)$
\begin{equation}\label{eq:tr-Cp}
 C_{\mathbf p}(l)_{\mathsf a\mathsf b}=d_{\mathbf p}\int_{\mathbf J_\Sigma}\phi_{\Sigma,\mathsf a}(y)\overline{\phi_{\Sigma,\mathsf b}(l\mathsf w_{\mathbf p}^{-1}y)}\,\dd y\,,\qquad d_{\mathbf p}=\prod_{i<\varrho}\prod_{w\mid\Sigma}\abs{\mathbf p_i}_w^{(k+2(\varrho-i)-1)/2}\,.
\end{equation}
Put $r_*=O^{n_F/2}d_{\mathrm c}^{-1}\prod_{v,\,i\le\varrho}l_{vi}^{\,k+2(\varrho-i)-1}$, $\lambda_{\mathbf p}=r_*\sqrt{G_{\mathsf t}}/d_{\mathbf p}$ and $P_*=\abs{\bar H_0}\abs{\bar U}^2\abs{\mathcal C}C_{\mathrm S}$. Let $\mathcal J_{\mathfrak n}(\mathbf p,\mathbf q)$ be the integral of $\inner{C_{\mathbf p}(l)}{C_{\mathbf q}(l)}$ over $(z,l^{-1}z)\in\mathsf t+\mathfrak n$, with $\mu_\Sigma$ on $l^{-1}z$ and mass one for $H_0(F_\Sigma)\cap\mathsf K_\Sigma$ on the fibers. Put $R_{\mathbf p\mathbf q}=\E[\overline{\lambda_{\mathbf p}\mathsf Y_{\iota\mathbf p}}\,\lambda_{\mathbf q}\mathsf Y_{\iota\mathbf q}]$, which is $\inner{\lambda_{\mathbf p}\bar{\mathbf r}_{\iota\mathbf p}}{\lambda_{\mathbf q}\bar{\mathbf r}_{\iota\mathbf q}}$ by Lemma~\ref{lem:gau-moments}(2).

\begin{proposition}[Shell inequality]\label{prop:tr-shell}
The matrix $(R_{\mathbf p\mathbf q})$ does not depend on~$\iota$. For every sufficiently small compact open subgroup~$\mathfrak n$ of~$E_\Sigma$,
\begin{equation}\label{eq:tr-shell}
 r_*^2\sum_{\iota\in\mathfrak F}\E\Bigl|\sum_{\mathbf p\in\mathsf A}\overline{\mathrm{Kl}_{\iota\mathbf p}}\,\mathsf Y_{\iota\mathbf p}\Bigr|^2\le(1+O(b^{-6}))\,\frac{P_*}{M_Z\vol(\mathfrak n)}\,\re\sum_{\mathbf p,\mathbf q\in\mathsf A}R_{\mathbf p\mathbf q}\,\mathcal J_{\mathfrak n}(\mathbf p,\mathbf q)\,,
\end{equation}
with an absolute implied constant, uniformly in $\mathsf t$, $\Sigma$, $\mathfrak F$ and~$\mathsf A$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gau-moments}(2) the left-hand side is $r_*^2\sum_\iota\norm{\sum_{\mathbf p}\mathrm{Kl}_{\iota\mathbf p}\mathbf r_{\iota\mathbf p}}^2$. For $l_\iota=(\mathsf h_{c'_\iota}^{-1}\gamma_\iota\mathsf h_{c_\iota})_\Sigma^{-1}$ and $\mathsf a\mathsf b^{-1}\equiv g_\iota^{-1}$, a change of variables gives $C_{\mathbf p}(l_\iota)_{\mathsf a\mathsf b}=d_{\mathbf p}\mathrm m_1\overline{\mathrm{Kl}_{\iota\mathbf p}}$, as $\mathsf w_{\mathbf p}$ commutes with~$H_0$. The matrix $(R_{\mathbf p\mathbf q})$ does not depend on~$\iota$: the real components of the~$\gamma_\iota$ lie in one double coset of $H_0(F_\infty)$ (transitive on spheres, commuting with~$\mathsf w_{\mathbf p}$), whose translations preserve the law of the truncated Gaussian fields (Proposition~\ref{prop:tr-bessel}(2)). Let $\Psi_\Sigma(\mathsf m)$ be the integral, over the fiber of $\mathsf m=l^{-1}z$ and summed over $\mathsf a,\mathsf b$, of $\sum_{\mathbf p,\mathbf q}R_{\mathbf p\mathbf q}\overline{C_{\mathbf p}(l)_{\mathsf a\mathsf b}}C_{\mathbf q}(l)_{\mathsf a\mathsf b}\ge0$. Hence, near the level orbit of a pair $(c,\mathsf y)$ obtained from some~$\iota$ through $\gamma_\iota z=\mathsf y-(\mathsf t/N)z$, $\Psi_\Sigma$ is at least $\abs{\bar H_0}^{-1}d_Z\mathrm m_1^2G_{\mathsf t}r_*^2$ times the sum of $\norm{\sum_{\mathbf p}\mathrm{Kl}_{\iota\mathbf p}\mathbf r_{\iota\mathbf p}}^2$ over the~$\iota$ with that pair, as their cosets $(H_0(F_\Sigma)\cap\mathsf K^1_\Sigma)l_\iota$ are disjoint (Lemma~\ref{lem:tr-marked}(1)). Proposition~\ref{prop:tr-siegel}(2) with $\Psi=\Psi_\Sigma$, times~$\abs{\mathcal C}$, integrated over the fibers, gives~\eqref{eq:tr-shell}.
\end{proof}

\section{Local orbital integrals as exit averages}\label{sec:orbital}

This section estimates the local kernels of Proposition~\ref{prop:tr-shell} place by place. At a finite place, these are means of the Bessel test vector at a position conjugated by a Haar-distributed point chosen using the labeled exit arcs of Section~\ref{subsec:dict-exits} (Proposition~\ref{prop:dict-orbital}(2)). At a real place, they are radial integrals of means at the exit point of Brownian motion from a ball (Proposition~\ref{prop:dict-orbital}(1)). Their decay comes from uniform characters at a random dual point, negative moments of beta and geometric laws and a killed Markov chain with a stopping time. Their main terms come from positive second moments.

\subsection{Orbital integrals and the flag}\label{subsec:orb-flag}

\begin{proposition}\label{prop:dict-orbital}
\begin{enumerate}
\item Let $\mathcal{H}$ be a Hermitian space of dimension $n\ge1$. Give $\mathcal{H}\oplus\C z$ the form with $\mathcal{H}\perp z$ and $(z,z)=-1$. Let $\mu_s$ be the \textbf{Gelfand--Leray measures} of the quadrics $\{(y,y)=s\}$, defined by $\dd y=\int_\R\mu_s\,\frac{\dd s}2$ for the Lebesgue measure~$\dd y$ and by vague continuity in~$s$. If $\mathbf u$ is the exit point from the unit ball of~$\mathcal{H}$ of a Brownian motion started at~$0$, then, for measurable $\phi\ge0$ and for $\phi\in L^1(\mu_{-1})$,
\begin{equation}\label{eq:dict-quadric}
 \int\phi\,\dd\mu_{-1}=\frac{2\pi^n}{(n-1)!}\int_{\abs c>1}(\abs c^2-1)^{n-1}\,\E\bigl[\phi\bigl((\abs c^2-1)^{1/2}\mathbf u-cz\bigr)\bigr]\,\dd c\,,
\end{equation}
with Lebesgue measure~$\dd c$ on~$\C$.
\item Let $G_0$ be a profinite group in a topological group~$\mathcal G$. Let $\mathrm m$ be its Haar measure. Let $\mathsf x\in\mathcal G$. Let $\beta$ be locally constant on~$\mathcal G$. The function $\kappa\mapsto\beta(\kappa\mathsf x\kappa^{-1})$ is constant on the cosets of an open normal subgroup~$G_1$. Let $\boldsymbol\kappa$ be a point of the coset corresponding to a uniformly distributed element of $G_0/G_1$, obtained from labeled exit arcs as in Section~\ref{subsec:dict-exits}. Let $\boldsymbol\kappa'$ be an independent copy of~$\boldsymbol\kappa$. Then $\int_{G_0}\beta(\kappa\mathsf x\kappa^{-1})\,\dd\mathrm m(\kappa)=\mathrm m(G_0)\E[\beta(\boldsymbol\kappa\mathsf x\boldsymbol\kappa^{-1})]$. Its squared modulus is $\mathrm m(G_0)^2\E[\beta(\boldsymbol\kappa\mathsf x\boldsymbol\kappa^{-1})\overline{\beta(\boldsymbol\kappa'\mathsf x\boldsymbol\kappa'^{-1})}]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The exit point~$\mathbf u$ is uniform on the unit sphere by rotation invariance. By the Gaussian polar coordinates~\eqref{eq:tr-polar}, Lebesgue measure on~$\mathcal{H}$ is therefore $\frac{\pi^n}{(n-1)!}\rho^{n-1}\dd\rho$, where $\rho=\norm u^2$, times the law of~$\mathbf u$. Put $y=u-cz$ and $s=\rho-\abs c^2$. As $\dd u\,\dd c=\int\mu_s\frac{\dd s}2$, this gives~\eqref{eq:dict-quadric} for~$\mu_s$, with $s+\abs c^2$ in place of $\abs c^2-1$, for almost every~$s$. By vague continuity it holds for $s=-1$. (2) The open normal subgroups form a base at~$1$ of the compact group~$G_0$, their cosets have equal mass, and $\abs{\E X}^2=\E[X\overline{X'}]$ for independent copies $X,X'$.
\end{proof}

Throughout, $h_0=m/2$, $\varrho=h_0-1$, and $\Sigma$ is as in Proposition~\ref{prop:tr-shell}. Let $A$ be either $E_\Sigma=E\otimes_FF_\Sigma$, with $R=\calO_A$, $q_A=p_0p_1$, $c_A=1$ and the self-dual measure, for which $\vol(R)=1$~\cite[\S\S2.2--2.3]{Tate1967}, or~$\C$ at a real place~$v$, with $R=\C$, $q_A=1$, $c_A=\pi^2$ and Lebesgue measure. For $\xi\in A^\times$, $\abs\xi_A$ is the module of~$\xi$ ($\abs\xi_\C=\abs\xi^2$), $[\xi]=\abs\xi_A^{-1}$ and $\mathrm{den}(\xi)=\vol(R\cap\xi^{-1}R)^{-1}$. The character~$\psi$ of~$A$ is $\psi(t)=\psi_E(-t/\varpi_E)$ at~$\Sigma$ and $\psi(t)=e^{t-\bar t}$ on~$\C$. At~$\Sigma$ it is trivial on~$R$ and on no larger fractional ideal, as $\varpi_E$ generates the different (Section~\ref{subsec:dat-field}). The generic character of Section~\ref{subsec:tr-bessel-subgroup} is $\chi(u)=\psi(\mathrm{sr}(u)/q_A)$, with~$\mathrm{sr}_v$ in place of~$\mathrm{sr}$ at a real place.

Let $\mathbf J=\U(\mathcal{Y}_0)(A)$, with the groups $\mathsf K^1\subseteq\mathsf K$ at~$\Sigma$. The vectors $f_a,f_a^*$ ($a<\varrho$), $f_\varrho=z$, the spaces~$\mathcal{Y}_{(a)}$, $d_a=\dim\mathcal{Y}_{(a+1)}$, the layers~$U_a$ of Eichler transformations $\mathsf s_a(v,t)$ and $H_0=\U(\mathcal{X}_0)$ are those of Section~\ref{subsec:tr-bessel-subgroup}. At a real place we use the rescaled basis of that section and write $z$ for $z/\sqrt N$, so $(z,z)=-1$. Let $\U_a=\U(\mathcal{Y}_{(a)})(A)$, and let $U_{<a}$ be the unipotent radical of the stabilizer of $\mathsf F_0\subset\dots\subset\mathsf F_{a-1}$. Then $U=U_{<\varrho}$ and $U_a=U_{<a+1}\cap\U_a$. Put $Q_a=U_{<a}\U_a$, $\mathrm{fl}_a(u)=\abs u_A^{d_a+1/2}$ and $G_a(y)=(f_a,yf_a)$, and let $w_a(c)$ be the Weyl element that maps $f_a$ to $cf_a^*$ and $f_a^*$ to $f_a/\bar c$ and fixes~$\mathcal{Y}_{(a+1)}$. For pivots $\mathbf p\in(A^\times)^j$ let $w_j(\mathbf p)=\prod_{a<j}w_a(\mathbf p_a)$ and $\mathsf D_l(\mathbf p)=\mathbf p_0\cdots\mathbf p_{l-1}$, and let $\mathbf p[c]$ append~$c$ to~$\mathbf p$.

On~$\U_a$ we use a measure~$\mu^{\mathrm{orb}}_a$ whose image under $\mathsf u\mapsto\mathsf u^{-1}f_a$ is the invariant measure on the orbit of~$f_a$. For $a<\varrho$, $\mu^{\mathrm{orb}}_a$ is the image of $\abs c_A^{d_a}\dd c\,\dd v\,\dd t$ under $(c,v,t)\mapsto w_a(c)^{-1}\mathsf s_a(v,t)$ (Lemma~\ref{lem:tr-measures}(2)). The measure $\mu^{\mathrm{orb}}_\varrho$ lifts the Gelfand--Leray measure of $\{(y,y)=(z,z)\}$, as in Proposition~\ref{prop:dict-orbital}(1), which at~$\Sigma$ is~$\mu_\Sigma$ of Proposition~\ref{prop:tr-shell}, and $\mu^{\mathrm{orb}}_{h_0}$ is the Haar measure of~$H_0$ with $\vol(H_0\cap\mathsf K)=1$, respectively the law of a Haar-distributed point of $H_0=\U(k)$. Put $\mu^{\mathrm{orb}}_{[i,j]}=\mu^{\mathrm{orb}}_j*\dots*\mu^{\mathrm{orb}}_i$ and $\mathrm m_j=\dd u_{<j}*\mu^{\mathrm{orb}}_{[0,j-1]}$, with $\dd u_{<j}$ the Haar measure of~$U_{<j}$.

\begin{lemma}[Haar measure along the flag]\label{lem:orb-flag-measures}
\begin{enumerate}
\item The measure $\mathrm m=\dd u*\mu^{\mathrm{orb}}_{[0,h_0]}$ is a Haar measure of~$\mathbf J$. At~$\Sigma$, the measure~$\dd u$ satisfies $\vol(U\cap\mathsf K)=1$. The quotient measure on $U\backslash\mathbf J$ is $\dd\dot y=\mu^{\mathrm{orb}}_{[0,h_0]}$ on left $U$-invariant functions.
\item At a real place, $\mathrm m=\lambda_\infty\,\dd y$, where $\lambda_\infty=\abs{\U(r)}/\abs{\U(k)}$ and $\dd y$ is the Haar measure of Section~\ref{subsec:tr-marked}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is the formula~\cite[Theorem~6]{MITIntegration} along the stabilizers of the vectors~$f_a$, on a compact open subgroup the chain rule for the Haar law, and $\abs c_A^{d_a}$ is the Jacobian of $\mathsf u^{-1}f_a=c\,\mathsf s_a(v,t)^{-1}f_a^*$. (2) $\dd y$ and~$\mu^{\mathrm{orb}}_{h_0}$ correspond to the Haar laws of $\U(r)$ and~$\U(k)$, of densities $1/\abs{\U(r)}$ and $1/\abs{\U(k)}$ at the identity~\eqref{eq:gau-unitary}, while the flag measures have density one there.
\end{proof}

\paragraph{Weighted samples.} Let $\mu$ be a $\sigma$-finite measure with a countable partition into pieces~$A_h$ of finite positive mass. Suppose that an exit angle (Section~\ref{subsec:dict-exits}) chooses the piece~$A_h$ with probability $p_h>0$, that given~$h$ the point~$Y$ has the law $\mu|_{A_h}/\mu(A_h)$, and that $W=\mu(A_h)/p_h$. Then
\begin{equation}\label{eq:orb-sampling}
 \int F\,\dd\mu=\E[W F(Y)]\qquad(F\ge0\text{ or }F\in L^1(\mu))\,.
\end{equation}

\paragraph{The Bessel vector at~$\Sigma$.} Let $\phi=\phi_\Sigma$ be the \textbf{Bessel test vector} of Proposition~\ref{prop:tr-shell}. For $\mathsf K^1\subseteq Z_\Sigma\subseteq\mathsf K$ let $\bar Z_\Sigma=Z_\Sigma/\mathsf K^1$. Let $\beta_Z=(\beta_{\mathsf a})_{\mathsf a\in\bar Z_\Sigma}$ be the vector of its translates, where $\beta_{\mathsf a}(y)=\phi(y\mathsf a^{-1})$, that is, the family $(\phi_{\Sigma,\mathsf a})_{\mathsf a}$ of~\eqref{eq:tr-Cp}. Put $\mathrm m_1=\mathrm m(\mathsf K^1)$, and let $M_Z=\mathrm m(Z_\Sigma)\mathrm m_1\abs{\bar U}^2$ be the constant of that proposition. Let~$\mathbf a$ be a uniformly distributed element of~$\bar Z_\Sigma$ obtained from labeled exit arcs (Section~\ref{subsec:dict-exits}), let $\mathbf y$ be Haar-distributed in the coset~$\mathbf a$, hence in~$Z_\Sigma$, and let $\mathbf y'$ be an independent copy of~$\mathbf y$. Then $\inner{\beta_Z(y)}{\beta_Z(y')}=\abs{\bar Z_\Sigma}\E[\overline{\phi(y\mathbf a^{-1})}\phi(y'\mathbf a^{-1})]$. By Proposition~\ref{prop:dict-orbital}(2), the \textbf{orbital integral} $\mathrm{Orb}_Z(\mathsf x)=\int_{Z_\Sigma}\phi(y\mathsf xy^{-1})\,\dd\mathrm m(y)$ equals $\mathrm m(Z_\Sigma)\E[\phi(\mathbf y\mathsf x\mathbf y^{-1})]$, and $\abs{\mathrm{Orb}_Z(\mathsf x)}^2=\mathrm m(Z_\Sigma)^2\E[\phi(\mathbf y\mathsf x\mathbf y^{-1})\overline{\phi(\mathbf y'\mathsf x\mathbf y'^{-1})}]$.

\begin{lemma}[Finite normalization]\label{lem:orb-normalization}
Let $\mathbf b$ be an independent uniformly distributed element of~$\bar Z_\Sigma$, obtained in the same way.
\begin{enumerate}
\item The integral $\iint_{(U\backslash\mathbf J)^2}\abs{\inner{\beta_Z(y)}{\beta_Z(y')}}^2\,\dd\dot y\,\dd\dot y'$ equals $M_Z\abs{\bar Z_\Sigma}\Prob(\mathbf b\mathbf a^{-1}\in\bar U)$, which is at most $M_Z\abs{\bar U}$.
\item For $\mathsf x\in\mathbf J$, the integral satisfies $\int_{U\backslash\mathbf J}\inner{\beta_Z(y)}{\beta_Z(y\mathsf x)}\,\dd\dot y=\abs{\bar U}\mathrm{Orb}_Z(\mathsf x)$. On~$\mathsf K^1$, we have $\mathrm{Orb}_Z=\mathrm m(Z_\Sigma)$.
\item The probability that a Haar-distributed point of $U\cap\mathsf K$ lies in~$\mathsf K^1$ is $\abs{\bar U}^{-1}=\vol(U\cap\mathsf K^1)=\prod_{i<\varrho}\mathrm{fl}_i(p_0p_1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(3) The $(\mathsf v,t)$ coordinates of a Haar-distributed point of $U\cap\mathsf K$ are independent Haar-distributed points of~$R^{d_i}$ and of the skew part of~$R$ (Lemma~\ref{lem:tr-measures}(2)), divisible by~$p_0p_1$ with probabilities $\abs{p_0p_1}_A^{d_i}$ and $\abs{p_0p_1}_A^{1/2}$. (1) Write the kernel through~$\mathbf a$ and~$\mathbf b$. The supports $U\mathsf K^1\mathsf a$ have quotient measure $\mathrm m_1\abs{\bar U}$. Two of them coincide when $\mathsf b\mathsf a^{-1}\in\bar U$, and $\overline{\beta_{\mathsf a}}\beta_{\mathsf b}$ is then constant of modulus one on them. Otherwise, they are disjoint. The quotient $\mathbf b\mathbf a^{-1}$ is uniformly distributed (Lemma~\ref{lem:gau-uniform}(1)). (2) is the tower property over the label and its coset, because $\overline{\beta_{\mathsf a}(u\kappa)}\beta_{\mathsf a}(u\kappa\mathsf x)=\phi(\kappa\mathsf x\kappa^{-1})$ for $u\in U$ and $\kappa\in\mathsf a$, and because $\kappa\mapsto U\kappa$ has fibers of mass $\abs{\bar U}^{-1}$ by~(3).
\end{proof}

\subsection{Fourier transform on a quadric}\label{subsec:orb-quadric}

Lemma~\ref{lem:orb-quadric} bounds the measures of the fibers of a quadric and uses these bounds and Plancherel's identity to estimate Fourier transforms on the quadric. On $\mathcal{Y}_{(j)}\otimes A$ ($0\le j\le\varrho$) we use coordinates $x=(x',v,x'')\in A^{n_h}\oplus A^{n_d}\oplus A^{n_h}$ in which $(x,y)=\overline{x'}^ty''+\overline{x''}^ty'+\bar v_x^tv_y$. Here $(n_h,n_d)=(1+\varrho-j,k-1)$ at a real place and $(n_h,n_d)=(4\varrho+7-j,k-6\varrho-13)$ at~$\Sigma$, where the coordinates come from an integral unimodular basis, which exists by Lemma~\ref{lem:tr-unramified}. The Gelfand--Leray measure of $\{(x,x)=\gamma\}$ is $\dd x'\,\dd v\,\dd\lambda_{x',v}(x'')$, where $\lambda_{x',v}$ disintegrates~$\dd x''$ along the map $x''\mapsto\overline{x'}^tx''+\overline{x''}^tx'$ at the value $\gamma-\bar v^tv$. The disintegration is taken against $\dd s/2$ for the value~$s$ at a real place, as in Proposition~\ref{prop:dict-orbital}(1), and against the Haar measure of~$F_\Sigma$ that gives its integers mass one at~$\Sigma$. In the ambient space, $\lambda_{x',v}=\dd x''$. For a set~$S$, let $m_S(x')$ bound the measures of its fibers uniformly in~$v$, so that $\lambda_{x',v}\{x'':(x',v,x'')\in S\}\le m_S(x')$ for all~$v$. Put $M_S=\int m_S\,\dd x'$.

\begin{lemma}[Fourier transform on a quadric]\label{lem:orb-quadric}
\begin{enumerate}
\item Let $S_1,S_2$ be measurable subsets of quadrics or of the ambient space, with measures $\mu_1,\mu_2$ and $M_{S_1},M_{S_2}<\infty$. Let $\xi\in A^\times$. Let $g\in L^2(\mu_1)$ vanish off~$S_1$. Then
\begin{equation}\label{eq:orb-quadric}
 \int_{S_2}\Bigl\lvert\int_{S_1}\psi\bigl(\xi(x,y)\bigr)g(y)\,\dd\mu_1(y)\Bigr\rvert^2\dd\mu_2(x)\le M_{S_1}M_{S_2}\Bigl(\frac{c_A}{\abs\xi_A}\Bigr)^{n_d}\norm{g}_2^2\,,
\end{equation}
also when the phase is multiplied by $\psi(\ell(y))$ for an additive function~$\ell$. The inner integral converges absolutely for $g\in L^1(\mu_1)$. For other~$g$ it denotes the continuous extension to $L^2(\mu_1)$, with values in $L^2(\mu_2)$ on~$S_2$, that this bound provides from the dense subspace $L^1(\mu_1)\cap L^2(\mu_1)$.
\item At a real place, let $S$ be the set of the points of a quadric, or of the ambient space, whose coordinates all have modulus at most $\mathsf R\ge4$. Then $M_S\le(C\mathsf R)^{4n_h}$ with an absolute constant~$C$. At~$\Sigma$, the set of the integral points of a quadric with integral~$\gamma$ has $M_S\le1+2^{-h_0}/(2h_0)$, and the set of the integral points of the ambient space has $M_S=1$. For the points with coordinates in $\alpha^{-i}R$, where $\alpha=\bar\alpha\in R\cap A^\times$ and $i\ge0$, these bounds are multiplied by $\abs\alpha_A^{-(2n_h-1)i}$ on a quadric and by $\abs\alpha_A^{-2n_hi}$ in the ambient space.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The gain comes from Plancherel's identity $\int_{A^n}\abs{\hat g}^2=(c_A/\abs\xi_A)^n\int\abs{g}^2$ for $\hat g(u)=\int\psi(\xi\bar u^tv)g(v)\,\dd v$. We apply it in~$v$ after the Cauchy--Schwarz inequality on the fibers in~$y''$, and follow it by Minkowski's inequality and the Cauchy--Schwarz inequality in~$y'$. Plancherel's identity is a collision probability. At~$\Sigma$, let $H\supseteq\supp g$ be a lattice, $\varpi$ a uniformizer and $H_c=\xi^{-1}\varpi^cR^n$. A Haar-distributed point of~$\varpi^{-c}R^n$ gives a uniformly distributed character of $H/H_c$, whose mean keeps only the pairs of independent Haar-distributed points $Y,Y'$ of~$H$ that lie in one coset (Lemma~\ref{lem:dict-phase}(1)). This gives $\int_{\varpi^{-c}R^n}\abs{\hat g}^2=\abs\xi_A^{-n}\vol(H)\,\E\abs{\E[g(Y)\mid Y+H_c]}^2$, and martingale convergence as $c\to\infty$ concludes. At a real place a Gaussian dual point $\epsilon^{-1/2}Z$ does the same, as its characteristic function is a multiple of the density of a difference of independent Gaussian vectors. So $\int\abs{\hat g}^2e^{-\epsilon\abs u^2}\dd u$ is $(\pi^2/\abs\xi^2)^n$ times the squared norm of a Brownian average of~$g$, and we let $\epsilon\to0$.

(2) At a real place, solve for the coordinate~$x''_l$ with $\abs{x'_l}$ maximal, and use that $1/\abs{x'_1}$ has mean $2/\mathsf R$ on the disk of radius~$\mathsf R$. At~$\Sigma$ and for integral~$x'$, the map $x''\mapsto\overline{x'}^tx''+\overline{x''}^tx'$ carries the Haar law of~$R^{n_h}$ to that of an ideal whose index is at most the norm of the ideal generated by the coordinates of~$x'$, as $A/F_\Sigma$ is unramified. This norm bounds the fiber density. At a Haar-distributed~$\mathbf x'$ it equals $\prod_wq_w^{N_w}$, where $w$ runs over the places of~$E$ above~$\Sigma$, $q_w$ is the order of the residue field at~$w$, and the~$N_w$ are independent geometric minima with $\Prob(N_w\ge e)=q_w^{-n_he}$. Its mean is $\prod_w(1-q_w^{-n_h})/(1-q_w^{1-n_h})\le\zeta(n_h-1)^{2n_F}\le1+2^{-h_0}/(2h_0)$, as $\log\zeta(u)\le3\cdot2^{-u}$ for $u\ge3$, $n_h-1\ge3\varrho+6$ and $2n_Fh_0\le2^{2\varrho}$ (Lemma~\ref{lem:sizes}(6)). Dilation gives the rest.
\end{proof}

\subsection{Entry bounds and flag weights}\label{subsec:orb-weights}

Lemma~\ref{lem:orb-sizes} bounds the entries of sums and products and the values of minors, and Lemma~\ref{lem:orb-weights} bounds the integrals of the flag weights by moments of beta and geometric laws. At a real place, choose a scale parameter $\mathsf L\ge R_{\mathrm{cut}}=b^{3m+2}$ (Proposition~\ref{prop:tr-bessel}) and put $\Lambda_{\mathrm s}=\mathsf L^2$ and $\mathsf B_i=\{\abs t\le\mathsf L^i\}$. At~$\Sigma$, choose a scale parameter $\alpha=\bar\alpha\in R\cap A^\times$ and put $\Lambda_{\mathrm s}=2/\abs\alpha_A$ and $\mathsf B_i=\alpha^{-i}R$. We take entries in the basis adapted to the flag. We write $\mathsf B_{O(d)}$ for $\mathsf B_i$ with $i\le Cd$ for some absolute constant~$C$. Put $\mathsf B=\{\norm y_{\op}\le R_{\mathrm{cut}}\}$ at a real place and $\mathsf B=\mathsf K$ at~$\Sigma$. At depth~$j$ put $\mathsf B^{(j)}=\{y\in\mathbf J:Q_jy\cap\mathsf B\ne\varnothing\}$. Let $\mathrm{Pos}=\{g^{-1}ug:u\in U,\,g\in\mathbf J\}\mathsf K^1$ at~$\Sigma$ and $\mathrm{Pos}=\mathbf J$ at a real place. The set $\mathrm{Pos}_{\Lambda_{\mathrm s}}$ consists of those $\mathsf x\in\mathrm{Pos}$ for which every entry of $(\mathsf x-I)/q_A$ lies in~$\mathsf B_1$.

\begin{lemma}[Entry bounds]\label{lem:orb-sizes}
Let $X$ and~$X'$ be vectors or matrices with entries in $\mathsf B_i$ and~$\mathsf B_{i'}$, respectively.
\begin{enumerate}
\item The entries of $X+X'$ lie in $\mathsf B_{\max(i,i')+1}$ and those of $XX'$ in $\mathsf B_{i+i'+1}$. Taking the adjoint or changing to the coordinates of Lemma~\ref{lem:orb-quadric} increases the subscript by $O(1)$. Each minor of order~$l$ of~$X$ lies in $\mathsf B_{l(i+1)}$. For a set~$S$ of vectors with entries in~$\mathsf B_i$, one can choose the bounds on the measures of its fibers so that $M_S\le\Lambda_{\mathrm s}^{Ch_0(i+1)}$.
\item Let $u\in U_{<j}$ and $c\ge0$. For each $a<j$ let $w_a$ be a vector whose first $a+1$ dual coordinates are $0,\dots,0,1$, such that $w_a$ and $(I-u)w_a/q_A$ have entries in $\mathsf B_c$. Then $(I-u)/q_A$ and $(I-u^{-1})/q_A$ have entries in $\mathsf B_{O(h_0(c+1))}$.
\item Let $q_1,q_2\in Q_j$ and $y\in\mathbf J$ with $q_1y$ and $q_2w_j(\mathbf p)^{-1}y$ in~$\mathsf B$. Then $\mathsf D_l(\mathbf p)$ lies in $\mathsf B_{O(h_0)}$ for $l\le j$. If $\mathsf D_l(\mathbf p)^{-1}\in\mathsf B_1$ for all $l\le j$, then $\mathbf p_l^{\pm1}$ and the entries of $q_1f_l^*$ lie in $\mathsf B_{O(h_0)}$ for $l<j$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bounds on the measures of the fibers in~(1) follow from the geometric laws of Lemma~\ref{lem:orb-quadric}(2). (2) is the triangular elimination of Proposition~\ref{prop:tr-orbits}. The middle and dual rows of $(I-u)/q_A$ vanish off the dual columns. These columns are recovered one at a time from the vectors $(I-u)w_a/q_A$, and each step increases the subscript in the entry bound by $O(c+1)$. For the inverse, $(I-u^{-1})uw_a=-(I-u)w_a$. (3) The matrix $q_1w_j(\mathbf p)q_2^{-1}$ has entries in $\mathsf B_{O(1)}$. Its leading minors in the isotropic columns and dual rows are the $\mathsf D_l(\mathbf p)$, and with the last row replaced by row~$i$ they are $\pm\mathsf D_l(\mathbf p)(q_1f^*_{l-1})_i$. So~(1) applies.
\end{proof}

Let $\mathcal C_A$ consist of the pairs $(y_1,y'_1)$ of vectors for which $y_1$ and $(y_1-y'_1)/q_A$ both lie in the open ball of radius~$1/4$ at a real place and both lie in~$R^r$ at~$\Sigma$. For $a<\varrho$, write $\mathrm{Val}_a(y,\mathsf x)$ for the image under $w\mapsto(f_a,w)$ of the set of vectors~$w$ satisfying $(f_l,w)=0$ for $l<a$ and $(y^{-1}w,(y\mathsf x)^{-1}w)\in\mathcal C_A$. It is a bounded neighborhood of~$0$ at a real place and an ideal at~$\Sigma$. Put $\varsigma=n_d-3h_0-1=k-3h_0-2$ at a real place and $\varsigma=n_d-3h_0-3\varrho-7=k-12h_0-11$ at~$\Sigma$, and put $\mathsf W_j(y,\mathsf x)=\prod_{a<j}\vol(\mathrm{Val}_a(y,\mathsf x))^{\varsigma}$. This weight is left $Q_j$-invariant in~$y$, and its factor of depth~$a$ is left $Q_{a+1}$-invariant.

\begin{lemma}[Flag weights]\label{lem:orb-weights}
Let $\mathsf x\in\mathrm{Pos}$, let $a<\varrho$ and $0\le j\le\varrho$, and let $\dd u$ be the Haar measure of~$U_{<j}$. In~\eqref{eq:orb-w2} and~\eqref{eq:orb-w3}, take $y\in\mathsf B^{(j)}$. In~\eqref{eq:orb-w3} suppose also that $\mathsf D_l(\mathbf p)^{-1}\in\mathsf B_1$ for every $l\le j$. Then, with an absolute constant~$C$,
\begin{align}
 \int_{\mathsf uy\in\mathsf B^{(a+1)}}\vol\bigl(\mathrm{Val}_a(\mathsf uy,\mathsf x)\bigr)^{-\varsigma}\,\dd \mu^{\mathrm{orb}}_a(\mathsf u)&\le\Lambda_{\mathrm s}^{Ch_0}\,,\label{eq:orb-w1}\\
 \int_{y^{-1}uz\in\mathrm{Pos}_{\Lambda_{\mathrm s}}}\mathsf W_j(y,y^{-1}uz)\,\dd u&\le\Bigl(\prod_{a<j}\mathrm{fl}_a(q_A)\Bigr)c_A^{n_dj}\Lambda_{\mathrm s}^{Ch_0j}\qquad(z\in\mathbf J)\,,\label{eq:orb-w2}\\
 \int_{w_j(\mathbf p)uy\in\mathsf B^{(j)}}\mathsf W_j\bigl(w_j(\mathbf p)uy,\mathsf x\bigr)^{-1}\,\dd u&\le\Lambda_{\mathrm s}^{Ch_0^3}\prod_{a<j}\mathrm{fl}_a(\mathbf p_a^{-1})\,.\label{eq:orb-w3}
\end{align}
\end{lemma}

\begin{proof}
Let $\iota_0$ be the inclusion of the $n_d$ orthonormal coordinates. For $y\in\mathsf B$, $\mathsf x\in\mathrm{Pos}$ and at most~$\varrho$ linear equations on $w\in A^{n_d}$, let~$S$ be the set of solutions with $(y^{-1}\iota_0w,(y\mathsf x)^{-1}\iota_0w)\in\mathcal C_A$. We give~$\Phi$ with $\int_{\mathsf B_i^{n_d}}\Phi^\varsigma\le\Lambda_{\mathrm s}^{Ch_0(i+1)}$ that bounds the inverse volume of $\{\bar u^tw:w\in S\}$ and the volume of the set of scalars~$c$ for which each $\bar c\,\bar u^tw$, $w\in S$, is a difference of pairings of pairs in~$\mathcal C_A$ divided by~$q_A$. At a real place both images preserve length on a subspace of dimension $\varsigma+1$ (at most $3h_0$ conditions) whose ball of radius~$1/9$ lies in~$S$, so $\Phi(u)=C/\norm{Pu}^2$ works, $P$ the orthogonal projection onto it. At~$\Sigma$, for $\mathsf x=g^{-1}u_0g\kappa_1$ ($u_0\in U$, $\kappa_1\in\mathsf K^1$), the saturated integral kernel $\prod_w\mathsf S_w$ of the equations and of $(u_0^{-1}-I)gy^{-1}\iota_0w=0$, of ranks $r_w\ge n_d-3\varrho$, lies in~$S$, so $\Phi(u)=\vol(I(u))^{-1}$ works for the ideal~$I(u)$ of values of~$\bar u^t$ on it. These integrals are moments of laws: a uniform point~$\mathbf U$ of the ball of radius~$B$ in~$\C^{n_d}$ is $B(G_l/\norm G)_{l\le n_d}$ for a standard Gaussian vector~$G$ of~$\C^{n_d+1}$, so $\norm{P\mathbf U}^2/B^2$ has the beta law with parameters $\varsigma+1$ and $n_d-\varsigma=3h_0+1$, whose moment of order~$-\varsigma$ gives $\int_{\norm u\le B}\Phi^\varsigma=(C\pi)^\varsigma(\pi B^2)^{n_d-\varsigma}/(\varsigma!\,(n_d-\varsigma)!)$, and we take $B=\sqrt{n_d}\,\mathsf L^i$. At~$\Sigma$ the values of a Haar-distributed $\mathbf u\in R^{n_d}$ on a basis of~$\mathsf S_w$ are independent Haar-distributed points of the component~$R_w$ of~$R$ at~$w$, so $\Phi(\mathbf u)=\prod_wq_w^{N_w}$ with independent geometric minima, $\Prob(N_w\ge e)=q_w^{-r_we}$, and $\int_{R^{n_d}}\Phi^\varsigma=\prod_w(1-q_w^{-r_w})/(1-q_w^{\varsigma-r_w})\le2$ as $r_w-\varsigma\ge3\varrho+10$, and dilation multiplies it by $\abs\alpha_A^{-(n_d-\varsigma)i}$.

After moving~$y$ into~$\mathsf B$, each weight is the integral of~$\Phi^\varsigma$ at the orthonormal component of a vector with entries in $\mathsf B_{O(h_0)}$. The vector is $\mathsf u^{-1}f_a$ in~\eqref{eq:orb-w1}, the vector $v/q_A$ of the Eichler transformation $\mathsf s_a(v,t)$ comparing two positions in~\eqref{eq:orb-w2}, where the values satisfy the preceding condition on scalars, and $\bar{\mathbf p}_av$ in~\eqref{eq:orb-w3} (Lemma~\ref{lem:orb-sizes}(3)). The skew coordinates contribute $\abs{q_A}_A^{1/2}$, respectively $\abs{\mathbf p_a}_A^{-1/2}$, up to powers of~$\Lambda_{\mathrm s}$, which gives the factors $\mathrm{fl}_a(q_A)c_A^{n_d}\Lambda_{\mathrm s}^{O(h_0)}$ and $\mathrm{fl}_a(\mathbf p_a^{-1})\Lambda_{\mathrm s}^{O(h_0^2)}$ per depth.
\end{proof}

\subsection{Integration along the flag}\label{subsec:orb-floor}

Lemmas~\ref{lem:orb-second-moment} to~\ref{lem:orb-cap} bound the integrals~$\mathcal I_j$ of Definition~\ref{def:orb-floor} through the recursion~\eqref{eq:orb-recursion} and a killed Markov chain with a stopping time. The Bessel vector~$\beta$ is~$\beta_Z$ at~$\Sigma$ and the truncated Bessel vector $\mathfrak b^\flat_v$ of Proposition~\ref{prop:tr-bessel}(4), with values in a space of dimension~$d_v$, at a real place, and $\beta'$ is a second bounded function with the same left $(U,\chi)$-equivariance. For $0\le j\le\varrho$, $\mathbf p,\mathbf q\in(A^\times)^j$ and $\delta=w_j(\mathbf q)^{-1}w_j(\mathbf p)$ let $\mathcal K(y,y')=\inner{\beta(y)}{\beta(y')}$, $\mathcal K'(y,y')=\inner{\beta(y)}{\beta'(\delta y')}$, and for $\mathsf k\in\{\mathcal K,\mathcal K'\}$ let $\mathsf k_l(y,y')=\int\mathsf k(ty,ty')\,\dd \mu^{\mathrm{orb}}_{[l,h_0]}(t)$ and $\mathcal N(\mathsf k)=\iint\abs{\mathsf k}^2\,\dd \mu^{\mathrm{orb}}_{[0,h_0]}\,\dd \mu^{\mathrm{orb}}_{[0,h_0]}$. Let $\mathcal N'_0$ be $\mathcal N(\mathcal K')$ at $\delta=1$.

\begin{definition}\label{def:orb-floor}
For $\xi_0\in A$ define the integral at depth~$j$ by
\begin{multline}\label{eq:orb-floor}
 \mathcal I_j(\mathbf p,\mathbf q;\xi_0)=\kappa_j(\mathbf p,\mathbf q)\int\!\!\int\!\!\iint\psi\bigl(\xi_0 G_j(\mathsf u\mathsf u'^{-1})\bigr)\,\mathcal K_{j+1}(\mathsf uy,\mathsf uy\mathsf x)\\
 \times\overline{\mathcal K'_{j+1}(\mathsf u'y_{\mathbf p},\mathsf u'y_{\mathbf p}\mathsf x)}\,\dd \mu^{\mathrm{orb}}_j(\mathsf u)\,\dd \mu^{\mathrm{orb}}_j(\mathsf u')\,\dd\mathrm m_j(y)\,\dd\mathrm m(\mathsf x)\,,
\end{multline}
with $y_{\mathbf p}=w_j(\mathbf p)^{-1}y$, $\kappa_j(\mathbf p,\mathbf q)=\prod_{i<j}\abs{\mathbf p_i\mathbf q_i}_A^{d_i/2}$ and $\beta'=\beta$. We use two cases. In case~(D) the \textbf{frequency} is $\xi=\xi_0\in A^\times$. In case~(U) we take $j=i+1$ and $\xi_0=0$, and require the frequency $\xi=\xi(\mathbf p,\mathbf q)=(\mathbf p_i^{-1}-\mathbf q_i^{-1})/q_A$ to be invertible. Thus in case~(U) the argument of the integral is zero while the bounds use the frequency supplied by the pivots. The \textbf{local kernels} are $\mathcal J^\Sigma_j=\mathcal I_j(\cdot,\cdot;0)/M_Z$ and $\mathcal J^v_j=C_v\mathcal I_j(\cdot,\cdot;0)$ for $j\le\varrho$, where $C_v=(\abs{\U(k)}/\abs{\U(r)})/(\lambda_\infty d_v)^2$. The top kernels are $\mathcal J^\Sigma_{h_0}=\mathcal J_{\mathfrak n}/(\vol(\mathfrak n)M_Z)$, where $\mathcal J_{\mathfrak n}$ is the kernel of Proposition~\ref{prop:tr-shell} for a compact open subgroup $\mathfrak n\subset A$ and its coset centered at the last pivot, and the kernel $\mathcal J^v_{h_0}$ of Proposition~\ref{prop:orb-real}. With $\kappa_*=h_0^6$, $\mathfrak t_0=k-h_0^7$ and $\mathrm d_n(u)=u^n\min(1,u)^6$, the weights on the pivots are
\begin{equation*}
 \mathfrak w_j(\mathbf p)=\prod_{l=1}^j\ind_{\mathsf D_l(\mathbf p)\in R}\,[\mathsf D_l(\mathbf p)]^{\kappa_*/2}\,,\qquad\mathfrak w^\infty_j(\mathbf p)=\prod_{l=1}^j\mathrm d_{\kappa_*}\bigl(\abs{\mathsf D_l(\mathbf p)}^{-1}\bigr)\,.
\end{equation*}
\end{definition}

The proofs use $Ch_0^4\le\kappa_*\le6h_0^6$ and $Ch_0^4\le k-\mathfrak t_0\le k/(Cm)$, the upper ends coming from Section~\ref{sec:moment}. Let $\mathsf B^{\mathsf k}_{h_0}=0$ and, for $l<h_0$,
\begin{equation}\label{eq:orb-recursion}
 \mathsf B^{\mathsf k}_l(y,\mathsf x)=\int\Bigl[\mathsf W_l(\mathsf uy,\mathsf x)\abs{\mathsf k_{l+1}(\mathsf uy,\mathsf uy\mathsf x)}^2+\mathsf B^{\mathsf k}_{l+1}(\mathsf uy,\mathsf x)\Bigr]\dd \mu^{\mathrm{orb}}_l(\mathsf u)\,,\qquad\mathsf Z^{\mathsf k}_l(\mathsf x)=\int\mathsf B^{\mathsf k}_l(y,\mathsf x)\,\dd \mu^{\mathrm{orb}}_{[0,l-1]}(y)\,,
\end{equation}
and $\mathcal D_j(\mathsf x)=c_{<j}(\mathbf p)^2A_{\mathrm s}^3\mathsf Z^{\mathcal K}_0(\mathsf x)\mathsf Z^{\mathcal K'}_j(\mathsf x)$, with $c_{<j}(\mathbf p)=\prod_{a<j}\mathrm{fl}_a(\mathbf p_a^{-1})$, $A_{\mathrm s}=\Lambda_{\mathrm s}^{C_1h_0^3}$ and an absolute constant~$C_1$. Then $\mathsf B^{\mathsf k}_l$ is left $Q_l$-invariant and vanishes outside~$\mathsf B^{(l)}$. The recursion gives
\begin{equation*}
 \mathsf Z^{\mathsf k}_l(\mathsf x)=\sum_{a\ge l}\int\mathsf W_a(y,\mathsf x)\abs{\mathsf k_{a+1}(y,y\mathsf x)}^2\,\dd \mu^{\mathrm{orb}}_{[0,a]}(y)\,.
\end{equation*}

\begin{lemma}[Weighted square integrals]\label{lem:orb-second-moment}
Let $\Lambda'$ correspond to a second choice of scale (with $\mathsf L'\ge R_{\mathrm{cut}}$ at a real place), let $S\subseteq\mathrm{Pos}_{\Lambda'}$ be measurable, let $\eta\ge0$, and let $F\ge0$ be measurable with $F^2\le\eta^2\mathcal D_j$ on~$S$. If $\mathsf D_l(\mathbf q)^{-1}\in\mathsf B_1$ for every $l\le j$ at the original scale~$\Lambda_{\mathrm s}$, then
\begin{equation*}
 \kappa_j(\mathbf p,\mathbf q)\int_SF\,\dd\mathrm m\le\eta\sqrt{\mathcal N(\mathcal K)\mathcal N'_0}\,\Bigl(\prod_{a<\varrho}\mathrm{fl}_a(q_A)\Bigr)c_A^{n_d\varrho}\,\Lambda_{\mathrm s}^{Ch_0^3}\,\Lambda'^{\,Ch_0^2}\,.
\end{equation*}
\end{lemma}

\begin{proof}
By the Cauchy--Schwarz inequality in~$\mathsf x$ and the substitution removing~$\delta$ (Lemma~\ref{lem:orb-flag-measures}(1)), whose factor, times $(\kappa_jc_{<j}(\mathbf p))^2$, is $\abs{\mathsf D_j(\mathbf q)}_A^{-1}\le\Lambda_{\mathrm s}$, it suffices to bound the integral over $\mathrm{Pos}_{\Lambda'}$ of each term of~$\mathsf Z^{\mathsf k}_l$ by $\mathcal N(\mathsf k)\prod_{a<\varrho}\mathrm{fl}_a(q_A)c_A^{n_d\varrho}\Lambda'^{O(h_0^2)}$. In the term of depth~$a$, $y\mathsf x=uz$ with $u\in U_{<a}$ changes $\mathsf k_{a+1}$ only by a phase, and~\eqref{eq:orb-w2} at scale~$\Lambda'$ integrates the weight over~$u$, leaving~$\Theta_a$, where $\Theta_b$ is the integral of $\ind[z\in U_{<b}Y\mathrm{Pos}_{\Lambda'}]\abs{\mathsf k_{b+1}(Y,z)}^2$ against $\mu^{\mathrm{orb}}_{[0,b]}$ in~$Y$ and the quotient measure in $z\in U_{<b}\backslash\mathbf J$.

For $b<\varrho$, we use $\Theta_b\le\mathrm{fl}_b(q_A)c_A^{n_d}\Lambda'^{O(h_0)}\Theta_{b+1}$. For $z=\mathsf s_b(v,t)z'$, conjugation by $\mathsf u\in\U_{b+1}$ turns the Bessel character into $\psi(-(v,\mathsf u^{-1}f_{b+1})/q_A)$, so $\mathsf k_{b+1}(Y,z)$ does not depend on~$t$ and is, in~$v$, a Fourier transform of a function on the orbit of~$f_{b+1}$. Lemma~\ref{lem:orb-quadric}(1) gives the gain on a bounded domain of these Eichler transformations. The indicator bounds the domain. With $Y$ and~$z$ centered together by~$Q_{b+1}$ so that $Y\in\mathsf B$, the points on the orbit contributing to the integral have entries in $\mathsf B_{O(1)}$ at scale~$\Lambda'$, and comparing two transformations in the domain of integration through $Y((\mathsf x-\mathsf x_0)/q_A)\mathsf x_0^{-1}Y^{-1}$ confines $v/q_A$ to a translate of a set of vectors with entries in $\mathsf B_{O(1)}$ at that scale and, at fixed~$v$, the skew coordinate to a set of measure $\abs{q_A}_A^{1/2}\Lambda'^{O(1)}$, as~$U_{<b}$ adds to $f^*_b$, $f_b$ and~$\mathcal{Y}_{(b+1)}$ only vectors of~$\mathsf F_{b-1}$. The bound vanishes unless $z'\in U_{<b+1}Y\mathrm{Pos}_{\Lambda'}$, and $(Y,z')\mapsto(\mathsf uY,\mathsf uz')$ turns it into~$\Theta_{b+1}$. Finally, $\Theta_\varrho\le\mathcal N(\mathsf k)$, as $H_0\cap\mathsf B^{(\varrho)}$ has mass at most one.
\end{proof}

For $\mathsf x\in\mathrm{Pos}$, let $F_j(\mathsf x;\xi_0)$ be the $\mathrm m_j$-integral in~$y$ of the modulus of the inner double integral in~\eqref{eq:orb-floor}. Let $F^+_j(\mathsf x)$ be the same integral with the modulus taken inside, the phase omitted and~$\beta'$ arbitrary.

\begin{lemma}[Frequency bound]\label{lem:orb-floor-bounds}
Let $\mathsf D_l(\mathbf p)^{-1},\mathsf D_l(\mathbf q)^{-1}\in\mathsf B_1$ for every $l\le j$ and let $\mathsf x\in\mathrm{Pos}$. In cases~(D) and~(U) $F_j(\mathsf x;\xi_0)^2\le(c_A/\abs\xi_A)^{n_d}\mathcal D_j(\mathsf x)$, with $\beta'=\beta$. In case~(D) this holds also when $\psi(\xi\,\cdot)$ is replaced by a character that agrees with it on~$\mathsf B_{C_1h_0^2}$.
\end{lemma}

\begin{proof}
Case~(D). The phase depends only on the two vectors $\mathsf u^{-1}f_j$ and $(\mathsf u')^{-1}f_j$, whose entries lie in $\mathsf B_{O(h_0^2)}$ on the supports once~$y$ is centered by $\U_jU_{<j}$ (Lemma~\ref{lem:orb-sizes}(2),(3)), so their pairing lies in~$\mathsf B_{C_1h_0^2}$, which gives the second assertion, and Lemma~\ref{lem:orb-quadric}(1) bounds the inner double integral by $(c_A/\abs\xi_A)^{n_d/2}A_{\mathrm s}$ times the two $L^2(\mu^{\mathrm{orb}}_j)$ norms, which are at most $(\mathsf B^{\mathsf k}_j/\mathsf W_j)^{1/2}$ by~\eqref{eq:orb-recursion}. The Cauchy--Schwarz inequality in~$y$, pairing each~$\mathsf B^{\mathsf k}_j$ with the inverse weight at the other argument, and~\eqref{eq:orb-w3} conclude. Case~(U), $j=i+1$: the Cauchy--Schwarz inequality with the multipliers $(\mathsf W_i(y,\mathsf x)/\mathsf W_j(y_{\mathbf p},\mathsf x))^{\pm1}$ leaves the term of depth~$i$ of~\eqref{eq:orb-recursion} and a square in which, after $y\mapsto w_j(\mathbf p)y$, the Bessel character has the coefficient $(\mathbf p_i/\mathbf q_i-1)/q_A=-\mathbf p_i\xi$ on the horizontal coordinate of~$U_i$, where both weights are constant. There Lemma~\ref{lem:orb-quadric}(1) gives the factor $(c_A/\abs\xi_A)^{n_d}\mathrm{fl}_i(\mathbf p_i^{-1})A_{\mathrm s}$, and~\eqref{eq:orb-w3} the rest.
\end{proof}

\begin{lemma}[Small value volumes]\label{lem:orb-cap}
Let $\mathsf D_l(\mathbf p)^{-1},\mathsf D_l(\mathbf q)^{-1}\in\mathsf B_1$ for every $l\le j$ and let $\mathsf x\in\mathrm{Pos}$. Suppose that $\beta'$ vanishes outside~$\mathsf B^{(j)}$ and that $V\ge1$ bounds the $\mu^{\mathrm{orb}}_j$-mass of $\mathsf B^{(j+1)}$.
\begin{enumerate}
\item Let $0<\mathsf v<1$ have the following property: whenever $\mathcal K(Y,Y\mathsf x)\ne0$ for $Y=t\mathsf uy$ with $\mathsf u\in\supp \mu^{\mathrm{orb}}_j$, $t\in\supp \mu^{\mathrm{orb}}_{[j+1,h_0]}$, and $Y,w_j(\mathbf p)^{-1}Y\in\mathsf B^{(j)}$, some $j\le a<\varrho$ has $\vol\mathrm{Val}_a(Y,\mathsf x)\le\mathsf v$. Then $F^+_j(\mathsf x)^2\le\mathsf v^\varsigma V^2\mathcal D_j(\mathsf x)$, and if $j=0$ and $\beta'=\beta$, then $F^+_0(\mathsf x)\le\mathsf v^\varsigma\sqrt{\mathcal D_0(\mathsf x)}$.
\item Without the hypothesis on the values, $F^+_j(\mathsf x)^2\le V^2\mathcal D_j(\mathsf x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $R=\Lambda_{\mathrm s}^{Ch_0}$ be the bound of~\eqref{eq:orb-w1}, $\mathsf B_l=\mathsf B^{\mathcal K}_l(\cdot,\mathsf x)$, $\mathsf W_l=\mathsf W_l(\cdot,\mathsf x)$ and $\mathsf A_l(z)=\allowbreak\int\abs{\mathcal K_{l+1}(\mathsf uz,\mathsf uz\mathsf x)}\,\dd \mu^{\mathrm{orb}}_l(\mathsf u)$, so that $\mathsf A_j$ is the first factor of~$F^+_j$. On the set where $\mathsf uz\in\mathsf B^{(l+1)}$, which carries the integrand, $r^{-\varsigma}\dd \mu^{\mathrm{orb}}_l(\mathsf u)/R$, $r=\vol\mathrm{Val}_l(\mathsf uz,\mathsf x)$, has mass at most one by~\eqref{eq:orb-w1}: it is the law of the step~$\mathbf u$ from~$z$ of a \textbf{killed Markov chain}, with the remaining probability assigned to a cemetery state. Jensen's inequality for $\mathsf A_l(z)=R\,\E[r^\varsigma\abs{\mathcal K_{l+1}(\mathbf uz,\mathbf uz\mathsf x)};\mathbf u\text{ alive}]$ gives $\mathsf A_l(z)^2\le R\int r^\varsigma\abs{\mathcal K_{l+1}}^2\,\dd \mu^{\mathrm{orb}}_l$, and $\mathsf W_{l+1}(\mathsf uz)=\mathsf W_l(z)r^\varsigma$.

(1) The chain is stopped at~$T$, the first depth $a\ge j$ with $\vol\mathrm{Val}_a\le\mathsf v$, a stopping time, since a prefix $z=\mathsf u_{l-1}\cdots\mathsf u_jy$ ($\mathsf u_i\in\supp \mu^{\mathrm{orb}}_i$) fixes the values of its continuations at the depths $a<l$. Let $y,w_j(\mathbf p)^{-1}y\in\mathsf B^{(j)}$. By backward induction, a prefix~$z$ of depth~$l$ with $T\ge l$ has $\mathsf A_l(z)^2\le\mathsf v^\varsigma R^{\varrho-l}\mathsf B_l(z)/\mathsf W_l(z)$: $\mathsf A_\varrho(z)=0$ by the hypothesis, the continuations preserving both membership conditions. For $l<\varrho$ the event $\{T=l\}$, where $r\le\mathsf v$, contributes at most $\mathsf v^\varsigma$ times the first term of~\eqref{eq:orb-recursion} over~$\mathsf W_l(z)$, while on $\{T>l\}$ the bound $\abs{\mathcal K_{l+1}}\le\mathsf A_{l+1}$ and the induction hypothesis, $r^\varsigma$ canceling, give $\mathsf v^\varsigma R^{\varrho-l-1}$ times the second term over~$\mathsf W_l(z)$. At $l=j$, with $R^\varrho\le A_{\mathrm s}$, Jensen's inequality on the corresponding domain of integration for the second factor and the pairing of the proof of Lemma~\ref{lem:orb-floor-bounds} give $F^+_j(\mathsf x)^2\le\mathsf v^\varsigma V^2\mathcal D_j(\mathsf x)$. If $j=0$ and $\beta'=\beta$, the two factors coincide, $\mathsf W_0=1$ and $\mathsf B_0(1)=\mathsf Z^{\mathcal K}_0$, so $F^+_0=\mathsf A_0(1)^2\le\mathsf v^\varsigma A_{\mathrm s}\mathsf Z^{\mathcal K}_0\le\mathsf v^\varsigma\sqrt{\mathcal D_0}$. (2) Without stopping, Jensen's inequality on the corresponding domain of integration and the same pairing give the bound.
\end{proof}

\subsection{The finite places}\label{subsec:orb-finite}

Lemma~\ref{lem:orb-shells} sums these bounds over shells of positions, and Proposition~\ref{prop:orb-finite} gives the local kernels at~$\Sigma$. Let $C_2$ be an absolute constant such that, at a real place, the set $\mathsf B^{(j)}$ at scale $\mathsf L=R_{\mathrm{cut}}$ has $\mu^{\mathrm{orb}}_j$-mass at most $(\pi R_{\mathrm{cut}}^{C_2})^k\pi^{-\varsigma/2}$ (Lemma~\ref{lem:orb-sizes}(1) and $R_{\mathrm{cut}}^k\ge\pi^{\varsigma/2}$).

\begin{lemma}[Shell sums]\label{lem:orb-shells}
Let $\mathsf D_l(\mathbf p)^{-1},\mathsf D_l(\mathbf q)^{-1}\in\mathsf B_1$ for $l\le j$ and let $0\le F\le F^+_j$ be measurable. Here $C$ denotes absolute constants.
\begin{enumerate}
\item At~$\Sigma$, let $\beta'=\beta$, and if $j\ge1$ assume $1/q_A\in\mathsf B_1$. If $\mathsf v_1\ge0$, $F\le\mathsf v_1^\varsigma\sqrt{\mathcal D_j}$ in case $\mathsf v_1<1$, and $n'+Ch_0^4\le k$, then $\kappa_j\int F\,\dd\mathrm m\le M_Z\Lambda_{\mathrm s}^{Ch_0^4}\min(1,\mathsf v_1)^{n'}$.
\item At a real place, with scale parameter $\mathsf L\ge R_{\mathrm{cut}}$, let $\beta'$ vanish outside~$\mathsf B^{(j)}$ with $\norm{\beta'}_2\le\epsilon\sqrt{d_v}$, let $\mathsf T\ge1$, and if $\mathsf T>1$ assume $F\le(\pi R_{\mathrm{cut}}^{C_2})^k\mathsf T^{-\varsigma}\sqrt{\mathcal D_j}$. Then $C_v\kappa_j\int F\,\dd\mathrm m\le\mathfrak c_\infty\mathsf L^{Ch_0^4}R_{\mathrm{cut}}^{C_2k}\mathsf T^{Ch_0^3-\varsigma}\epsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Split $\mathrm{Pos}$ into the shells~$\Omega_c$ on which $(\mathsf x-I)/(p_0p_1)$ has denominator ideal~$cR$. With $\mathsf I=[c]$, $\Omega_c\subseteq\mathrm{Pos}_{\Lambda'}$ for the scale parameter $\alpha\bar cc$, $\Lambda'=\Lambda_{\mathrm s}\mathsf I^2$. A large denominator forces one of the ideals $\mathrm{Val}_a(Y,\mathsf x)$ to have small volume. Let $\mathsf v_0^{C'h_0^2}=\mathsf I^{-1}\Lambda_{\mathrm s}^{C''h_0^2}$, with $C'\ge4C$ and $C''\ge C$ for the constant~$C$ below. If the ideals $c_aR=\mathrm{Val}_a(Y,\mathsf x)$ ($j\le a<\varrho$) at a contributing~$Y$ all had $\abs{c_a}_A>\mathsf v_0^2$, then, for $u',u''\in U$ with $u'Y$ and $u''Y\mathsf x$ in one $\mathsf K^1$-coset, $u''u'^{-1}$ would move $u'f^*_a$ ($a<j$) and $c_a^{-1}u'w$ ($w$ of value~$c_a$) by vectors which, divided by~$p_0p_1$, have entries in $\mathsf B_{O(h_0)}$ for the scale parameter $\alpha^{Ch_0}\bar{\mathsf C}\mathsf C$, $\mathsf C=\prod_ac_a$ (Lemma~\ref{lem:orb-sizes}(3)), and Lemma~\ref{lem:orb-sizes}(2) would give $\mathsf I^{-1}\ge\abs\alpha_A^{Ch_0^2}\abs{\mathsf C}_A^{Ch_0}$, which is false. So Lemma~\ref{lem:orb-cap}, with $V=2$ (Lemma~\ref{lem:orb-quadric}(2)), gives on~$\Omega_c$ the bound $F\le2\min(1,\mathsf v_1,\mathsf v_0)^\varsigma\sqrt{\mathcal D_j}\le2\min(1,\mathsf v_1)^{n'}\mathsf I^{-Ch_0^2}\Lambda_{\mathrm s}^{Ch_0^4}\sqrt{\mathcal D_j}$, as $\varsigma\ge n'+Ch_0^4$, whose power of~$\mathsf I$ exceeds by~$h_0^2$ that of the loss $\Lambda'^{Ch_0^2}$ of Lemma~\ref{lem:orb-second-moment}. That lemma, with $\sqrt{\mathcal N(\mathcal K)\mathcal N'_0}\prod_{a<\varrho}\mathrm{fl}_a(p_0p_1)\le M_Z$ (Lemma~\ref{lem:orb-normalization}(1),(3)), bounds the shell by $M_Z\Lambda_{\mathrm s}^{Ch_0^4}\min(1,\mathsf v_1)^{n'}\mathsf I^{-h_0^2}$, and $\sum_c\mathsf I^{-h_0^2}\le2$. (2) The same argument applies to the shells $\max_{ab}\abs{(\mathsf x-I)_{ab}}\in(\mathsf T_i^{Ch_0},\mathsf T_{i+1}^{Ch_0}]$, $\mathsf T_i=\mathsf T\mathsf L^{Ch_0i}$, with $\mathsf v=\pi/\mathsf T_i^2$, the factor $(\pi R_{\mathrm{cut}}^{C_2})^k\mathsf T_i^{-\varsigma}$ given by~$C_2$, $\Lambda'=\mathsf T_{i+1}^{Ch_0}$ and $C_v\sqrt{\mathcal N(\mathcal K)\mathcal N'_0}\,c_A^{n_d\varrho}\pi^k\le\epsilon\mathfrak c_\infty$. As $\varsigma>Ch_0^3+1$, the shells sum to at most twice shell~$0$.
\end{proof}

\begin{proposition}[The finite places]\label{prop:orb-finite}
Let $\mathsf K^1\subseteq Z_\Sigma\subseteq\mathsf K$ and let $\mathfrak n\subset A$ be a compact open subgroup. There is an absolute constant~$C$ such that, for $x$ sufficiently large, $0\le j\le\varrho$ and pivots $\mathbf p,\mathbf q\in(A^\times)^j$, uniformly in~$\Sigma$, $Z_\Sigma$ and~$\mathfrak n$:
\begin{enumerate}[label=(\alph*)]
\item In cases~(D) and~(U) $\abs{\mathcal I_j(\mathbf p,\mathbf q;\xi_0)}\le M_Z\,b^{Ch_0^9n_F}\,[\xi]^{\mathfrak t_0/2}\,\mathrm{den}(\xi)^{-6}\,\mathfrak w_j(\mathbf p)\mathfrak w_j(\mathbf q)$, and the unweighted absolute majorants are integrable.
\item For independent Haar-distributed points $y,y'$ of $Z_{\Sigma}$,
\begin{equation}\label{eq:orb-depth-zero}
 \frac{\mathcal I_0(\cdot,\cdot;0)}{M_Z}=\abs{\bar Z_\Sigma}\int_{\mathbf J}\E\bigl[\phi(\mathbf y\mathsf x\mathbf y^{-1})\,\overline{\phi(\mathbf y'\mathsf x\mathbf y'^{-1})}\bigr]\,\dd\mathrm m(\mathsf x)\,,
\end{equation}
and $\mathrm m(Z_\Sigma)\le\mathcal I_0(\cdot,\cdot;0)/M_Z\le\mathrm m(Z_\Sigma)+2^{-h_0}\vol(R\setminus R^\times)^{n'+1}$ for $0\le n'\le k-Ch_0^4$. For $Z_\Sigma=\mathsf K$, $\mathcal I_0(\cdot,\cdot;0)/M_{\mathsf K}\le1+O(b^{-6})$.
\item If $Z_\Sigma$ is the preimage of the stabilizers, in the natural or the dual action, of nonzero vectors prescribed as in Definition~\ref{def:tr-fixer} at a set $I_0\subseteq\Sigma_{p_0}=\Sigma_0$, then $\mathcal I_0(\cdot,\cdot;0)/M_Z\le(1+O(b^{-6}))\,b^{-6k\abs{I_0}}$.
\item Let $\xi\in A$. For $j<\varrho$, the integral $\int_A\psi(\xi c)\,\mathcal J^\Sigma_{j+1}(\mathbf p[c],\mathbf q[c])\,\dd c$ converges absolutely and equals $\mathcal I_j(\mathbf p,\mathbf q;\xi)/M_Z$. The integral $\int_A\psi(\xi c)\,\mathcal J^\Sigma_{h_0}(\mathbf p[c],\mathbf q[c])\,\dd c$ converges absolutely and equals $\widehat\ind_{\mathfrak n}(\xi)\,\mathcal I_\varrho(\mathbf p,\mathbf q;\xi)/M_Z$, where $\widehat\ind_{\mathfrak n}(\xi)=\vol(\mathfrak n)^{-1}\int_{\mathfrak n}\psi(-\xi u)\,\dd u$ has modulus at most one and $\widehat\ind_{\mathfrak n}(0)=1$.
\item The kernel~$\mathcal J^\Sigma_{h_0}$ is positive semidefinite on finite families of pivots with a common last entry. For each fixed last entry, its restriction is therefore the covariance kernel of a Gaussian family. The kernel~$\mathcal J^\Sigma_{h_0}$ is locally constant in unit pivots.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Where $F^+_j\ne0$, the $\mathsf D_l(\mathbf p)$, $\mathsf D_l(\mathbf q)$ are integral (Lemma~\ref{lem:orb-sizes}(3)). Take the scale parameter $\alpha=p_0p_1\bar{\mathsf B}_*\mathsf B_*$, where $\mathsf B_*=\prod_{l\le j}\mathsf D_l(\mathbf p)\mathsf D_l(\mathbf q)$. At this scale $\mathsf D_l(\mathbf p)^{-1},\mathsf D_l(\mathbf q)^{-1}\in\mathsf B_1$ for every $l\le j$, both $1/(p_0p_1)$ and the frequency in case~(U) lie in~$\mathsf B_1$, and $\Lambda_{\mathrm s}^n\le(2[p_0p_1])^{\kappa_*}\mathfrak w_j(\mathbf p)\mathfrak w_j(\mathbf q)$ for $4n\le\kappa_*$. In case~(D) let $\xi'$ be $\gamma'=\alpha^{C_1h_0^2}$ at the components where $\xi\in\gamma'R_w$ and~$\xi$ elsewhere. Then $\psi(\xi'\,\cdot)=\psi(\xi\,\cdot)$ on~$\mathsf B_{C_1h_0^2}$, $\abs{\xi'}_A\ge\abs\xi_A$, and $\gamma''=\gamma'/\xi'$ and~$\xi\gamma''$ are integral (in case~(U), $\xi'=\xi$ and $\gamma''=\gamma'$). Lemmas~\ref{lem:orb-floor-bounds} and~\ref{lem:orb-shells}(1), with $\mathsf v_1=\min(1,\abs{\xi'}_A^{-1/2})$ and $n'=\mathfrak t_0+12$, give~(a). This uses $\mathsf v_1^{\mathfrak t_0}\le[\xi]^{\mathfrak t_0/2}$, $\mathsf v_1^{12}\le(\abs{\gamma''}_A/\abs{\gamma'}_A)^6\le\mathrm{den}(\xi)^{-6}\Lambda_{\mathrm s}^{Ch_0^2}$, $Ch_0^4\le\kappa_*/4$ and $(2[p_0p_1])^{\kappa_*}\le b^{h_0^9n_F}$ (Lemma~\ref{lem:sizes}(5)). The choice $\mathsf v_1=1$ gives the integrability.

(b) At $j=0$ the two factors coincide and $\mathrm m_0$ is the unit mass at~$1$, so $\mathcal I_0(\cdot,\cdot;0)=\int\abs{\mathsf A}^2\dd\mathrm m$ with $\mathsf A(\mathsf x)=\int\mathcal K(y,y\mathsf x)\,\dd \mu^{\mathrm{orb}}_{[0,h_0]}(y)=\abs{\bar U}\mathrm{Orb}_Z(\mathsf x)$ (Lemmas~\ref{lem:orb-flag-measures}(1) and~\ref{lem:orb-normalization}(2)), and the two-conjugator form of~$\abs{\mathrm{Orb}_Z}^2$ gives~\eqref{eq:orb-depth-zero}. Its integrand, the squared modulus of a mean, is nonnegative and equal to one on~$\mathsf K^1$, which contributes $\mathrm m(Z_\Sigma)$. Off~$\mathsf K^1$ some ideal $\mathrm{Val}_a$ is proper (back substitution and unimodularity), of volume at most $d_0=\min(1/2,\vol(R\setminus R^\times))$, so Lemma~\ref{lem:orb-cap}(1) with $\mathsf v=d_0$ and Lemma~\ref{lem:orb-shells}(1) with $\mathsf v_1=d_0$ and the exponent $n'+1+h_0+Ch_0^4$ bound the rest by $M_Z2^{-h_0}\vol(R\setminus R^\times)^{n'+1}$. By the chain rule along the stabilizers (Lemma~\ref{lem:orb-flag-measures}(1)), $\mathrm m(\mathsf K)$ is the product of the masses of the $h_0$ orbits of the vectors~$f_a$, integral points of quadrics, each at most $1+2^{-h_0}/(2h_0)$ (Lemma~\ref{lem:orb-quadric}(2)), so $\mathrm m(\mathsf K)\le1+2^{-h_0}$, and $2^{1-h_0}\le b^{-6}$ (Lemma~\ref{lem:sizes}(6)).

(c) The components of~$\mathbf y$ are independent, so the mean in~\eqref{eq:orb-depth-zero} is a product of local means. By~(b), it suffices to bound the factor at each $w\in I_0$ by $b^{-6k}\mathrm m(\mathsf K_w)$. The reduction of a Haar-distributed point of~$\mathsf K_w$ is uniformly distributed on $\mathsf K_w/\mathsf K^1_w\simeq\GL_r(\F_{p_0})$, which is transitive on the nonzero vectors in both actions. So it fixes the prescribed vector with probability $1/(p_0^r-1)$ (Lemma~\ref{lem:gau-uniform}(4)). The mass $\mathrm m(\mathsf K_w)$ is at least $(1-2/p_0)^{h_0}\ge2^{-h_0}$, the probability that $h_0$ independent Haar-distributed pivots in~$R_w$ are units, and $\vol(R_w\setminus R_w^\times)\le2/p_0\le b^{-9}$, as $p_0\ge b^{10}$ (Lemma~\ref{lem:auxiliary-primes}(2)). Hence~(b) at~$w$ with $n'=k-Ch_0^4$ bounds the factor by $\mathrm m(\mathsf K_w)/(p_0^r-1)+2^{-h_0}b^{-9(n'+1)}\le\mathrm m(\mathsf K_w)b^{-6k}$, because $9>6$, $r\ge k$ and $h_0^4=o(k)$.

(d) Both identities are changes of variables, justified by~(a). For $j<\varrho$, write $\mathsf u'\mathsf u^{-1}=w_{(j)}(c)^{-1}n$ with $n\in U_j$, modulo the stabilizer of the next vector in the flag, where $w_{(j)}(c)$ is the Weyl element $w_a(c)$ with $a=j$. This makes $c=G_j(\mathsf u\mathsf u'^{-1})$ the common last pivot, and the density $\abs c_A^{d_j}$ turns~$\kappa_j$ into~$\kappa_{j+1}$. At the top, take $\dd y=\mathrm m$ in~\eqref{eq:tr-Cp}. The coset indicator then contributes $\vol(\mathfrak n)\widehat\ind_{\mathfrak n}(\xi)\psi(\xi G_\varrho(l^{-1}))$. The substitution $Y=\mathsf h\mathsf uy$, $Y'=Y\mathsf x$, $l=\mathsf h'\mathsf u'(\mathsf h\mathsf u)^{-1}$, with $\mathsf h,\mathsf h'\in H_0$, gives $\mathcal I_\varrho(\mathbf p,\mathbf q;\xi)=\int\psi(\xi G_\varrho(l^{-1}))\inner{C_{\mathbf p}(l)}{C_{\mathbf q}(l)}\,\dd l$, as $d_{\mathbf p}d_{\mathbf q}=\kappa_\varrho$. (e) The kernel $\mathcal J_{\mathfrak n}=\int\inner{C_{\mathbf p}(l)}{C_{\mathbf q}(l)}\,\dd l$ is a Gram integral. Hence it is the covariance of the Gaussian family $\inner{\mathbf G}{C_{\mathbf p}}$ for a standard Gaussian vector~$\mathbf G$ of the span of any finite family of the~$C_{\mathbf p}$ (Lemma~\ref{lem:gau-moments}(1)). Near unit pivots Lemma~\ref{lem:orb-sizes}(2) bounds the domains uniformly, so the integrands are locally constant.
\end{proof}

\subsection{The real places}\label{subsec:orb-real}

Proposition~\ref{prop:orb-real} describes and bounds the local kernels at a real place, using Schur orthogonality (Lemma~\ref{lem:orb-schur}) and the formal degree (Lemma~\ref{lem:orb-formal-degree}). At a real place~$v$, let $\pi$ be the discrete series of the rows on~$\mathcal{H}_\pi$, and let the unit vector~$\zeta$, the coefficient $a_v(y)=\inner\zeta{\pi(y)\zeta}$ and $e_v(y)=\deg_v\,a_v(y^{-1})$ be those of Section~\ref{subsec:tr-bessel}. The group $\mathbf J_v=\U(\mathcal{Y}_0)(F_v)$ carries the Haar measure normalized as in Section~\ref{subsec:tr-marked}, and $\phi^*(y)=\overline{\phi(y^{-1})}$.

\begin{lemma}[Schur orthogonality]\label{lem:orb-schur}
At each real place~$v$, $e_v=e_v^*=e_v*e_v$, and $e_v*\phi^**\phi*e_v=(\norm{\phi*e_v}_2^2/\deg_v)\,e_v$ for every compactly supported continuous~$\phi$ on~$\mathbf J_v$. For all $\eta,\eta',u,u'\in\mathcal{H}_\pi$,
\begin{equation}\label{eq:orb-orthogonality}
 \int_{\mathbf J_v}\inner{\pi(y)\eta}{u}\,\overline{\inner{\pi(y)\eta'}{u'}}\,\dd y=\frac1{\deg_v}\,\inner{u'}{u}\inner{\eta}{\eta'}\,.
\end{equation}
\end{lemma}

\begin{proof}
Equation~\eqref{eq:orb-orthogonality} is Schur orthogonality for the square-integrable irreducible representation~$\pi$, by von Neumann's theorem~\cite{vonNeumann1932} and Schur's lemma~\cite{Folland1995} for the intertwiner $u\mapsto\inner{\pi(\cdot)\eta}{u}$. Its constant is the inverse formal degree $1/\deg_v$ for this Haar measure (Lemma~\ref{lem:tr-good}(3)). It gives the convolution identities. As $e_v=\deg_v\overline{a_v}$, these are $e_v^*=e_v=e_v*e_v$ and $e_v*\delta_{y_0}*e_v=a_v(y_0)e_v$. So $e_v*\phi^**\phi*e_v$ is a multiple of~$e_v$, its value at~$1$ is $\norm{\phi*e_v}_2^2$, and $e_v(1)=\deg_v$.
\end{proof}

\begin{lemma}[Formal degree]\label{lem:orb-formal-degree}
Let $R(\phi)\mathfrak b(y)=\int\phi(\mathsf x)\mathfrak b(y\mathsf x)\,\dd\mathsf x$, with the same Haar measure, for compactly supported continuous~$\phi$ on~$\mathbf J$. If $R(e_v)\mathfrak b=\mathfrak b$ and $\norm{\mathfrak b}_2^2=d_v$ in $L^2(U\backslash\mathbf J)$, then $\int_{U\backslash\mathbf J}\E\abs{R(\phi)\Psi}^2=\norm{R(\phi)\mathfrak b}_2^2\le(d_v/\deg_v)\norm\phi_2^2$ for the Gaussian field $\Psi=\inner Z{\mathfrak b}$, $Z$ standard Gaussian in the space of values. Moreover, $\mathfrak c_\infty\deg_v\le b^{4r^2}$.
\end{lemma}

\begin{proof}
The equality is Lemma~\ref{lem:gau-moments}(1) with Tonelli's theorem. As $R(\phi)\mathfrak b=R(\phi*e_v)\mathfrak b$ and $R(f)^*=R(f^*)$, Lemma~\ref{lem:orb-schur} gives $\norm{R(\phi)\mathfrak b}_2^2=(\norm{\phi*e_v}_2^2/\deg_v)\norm{\mathfrak b}_2^2$. Here $\norm{\phi*e_v}_2\le\norm\phi_2$, as the Gaussian value of~$\phi$ is that of its orthogonal projection $\phi*e_v$ plus an independent residual (Lemma~\ref{lem:dict-schur}(1)). Finally, $\deg_v\le b^{3r^2/2}$ by~\eqref{eq:tr-deg} and~\eqref{eq:tr-hc-bound}, and $\mathfrak c_\infty\le r^{rm}\pi^{mk}\le b^{r^2}$.
\end{proof}

Let $O$ and~$\mathfrak c_\infty$ be as in Lemma~\ref{lem:tr-measures}(1), and put $\mathcal J_{\mathfrak b}(\mathsf h)=\int\beta(y)\otimes\overline{\beta(\mathsf h^{-1}y)}\,\dd y$. For $\abs c>1$, let $s_c\in\U(\mathcal{X}_0\perp\C z)$ depend continuously on~$c$ and map~$z$ to $\sqrt{\abs c^2-1}\,\mathsf e_k-cz$, so that $(z,s_cz)=c$. For $\mathbf p\in(\C^\times)^{h_0}$, let $\mathbf v(\mathbf p)=0$ if $\abs{\mathbf p_\varrho}\le1$, and otherwise
\begin{equation*}
 \mathbf v(\mathbf p)=\frac{\sqrt O}{d_v}\bigl(\abs{\mathbf p_\varrho}^2-1\bigr)^{(k-1)/2}\prod_{i<\varrho}\abs{\mathbf p_i}^{d_i}\,\mathcal J_{\mathfrak b}\bigl(w_\varrho(\mathbf p)s_{\mathbf p_\varrho}\bigr)\,.
\end{equation*}

\begin{proposition}[The real places]\label{prop:orb-real}
At each real place~$v$, for $x$ sufficiently large and with an absolute constant~$C$:
\begin{enumerate}[label=(\alph*)]
\item The top kernel is $\mathcal J^v_{h_0}(\mathbf p,\mathbf q)=\inner{\mathbf v(\mathbf p)}{\mathbf v(\mathbf q)}=\E\bigl[\overline{\inner{Z}{\mathbf v(\mathbf p)}}\,\inner{Z}{\mathbf v(\mathbf q)}\bigr]$, where $Z$ is a standard Gaussian vector of the span of any finite family of the vectors $\mathbf v(\mathbf p)$. It is positive semidefinite and continuous in the pivots. At a common last entry, it does not depend on the choice of~$s_c$ among the isometries with $(z,s_cz)=c$.
\item For $\xi\in\C$, $\int_\C\psi(\xi c)\,\mathcal J^v_{h_0}(\mathbf p[c],\mathbf q[c])\,\dd c=C_v\mathcal I_\varrho(\mathbf p,\mathbf q;\xi)$. The lower descents of Proposition~\ref{prop:orb-finite}(d) hold for~$\mathcal J^v_j$ without the factor~$\widehat\ind_{\mathfrak n}$, and the integrals converge absolutely.
\item In cases~(D) and~(U) $\abs{C_v\mathcal I_j(\mathbf p,\mathbf q;\xi_0)}\le\mathfrak c_\infty\,b^{Ch_0^9}\,\mathrm d_{\mathfrak t_0}(\abs\xi^{-1})\,\mathfrak w^\infty_j(\mathbf p)\mathfrak w^\infty_j(\mathbf q)$.
\item The kernel of depth zero satisfies $\abs{\mathcal J^v_0}\le(1+b^{-10})/\deg_v$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The covariance form is Lemma~\ref{lem:gau-moments}(1). Two choices of~$s_c$ differ on both sides by elements of $H_0=\U(k)$. These change all the~$\mathcal J_{\mathfrak b}(w_\varrho(\mathbf p)s_c)$ by one unitary map, which preserves the Gaussian law. Continuity follows by dominated convergence.

(b) The lower descents are those of Proposition~\ref{prop:orb-finite}(d). At the top, the substitution used in that proof, with $\mathrm m=\lambda_\infty\dd y$, gives
\begin{equation*}
 \mathcal I_\varrho(\mathbf p,\mathbf q;\xi)=\kappa_\varrho\lambda_\infty^2\int\psi(\xi G_\varrho(l^{-1}))\iint\mathcal K(Y,Y')\overline{\mathcal K(lw_\varrho(\mathbf p)^{-1}Y,lw_\varrho(\mathbf q)^{-1}Y')}\,\dd Y\,\dd Y'\,\dd l
\end{equation*}
with $\dd l=\mu^{\mathrm{orb}}_{h_0}*\mu^{\mathrm{orb}}_\varrho$. To compute the law of~$l$, let $\mathbf h_1,\mathbf h_2\in H_0$ be independent and Haar-distributed. Then $\mathbf h_1s_c\mathbf h_2z=\sqrt{\abs c^2-1}\,\mathbf h_1\mathsf e_k-cz$, where $\mathbf h_1\mathsf e_k$ has the law of the exit point of Proposition~\ref{prop:dict-orbital}(1) for $\mathcal{H}=\mathcal{X}_0$ (Lemma~\ref{lem:gau-unitary}) and $(\mathbf h_1s_c\mathbf h_2)^{-1}$ is Haar-distributed on its fiber given~$\mathbf h_1$. Hence~\eqref{eq:dict-quadric} gives $\int F\,\dd l=\frac{2\pi^k}{(k-1)!}\int_{\abs c>1}(\abs c^2-1)^{k-1}\E[F((\mathbf h_1s_c\mathbf h_2)^{-1})]\,\dd c$, with $c=G_\varrho(l^{-1})$. As~$\mathcal K$ is $H_0$-invariant and~$H_0$ commutes with $w_\varrho(\mathbf p)$, the inner integral is $\inner{\mathcal J_{\mathfrak b}(w_\varrho(\mathbf p)s_c)}{\mathcal J_{\mathfrak b}(w_\varrho(\mathbf q)s_c)}$, and $C_v\lambda_\infty^2\,2\pi^k/(k-1)!=O/d_v^2$ gives the identity. Lemma~\ref{lem:orb-shells}(2) gives the absolute convergence.

(c) Apply Lemma~\ref{lem:orb-shells}(2) with $\beta'=\beta$, $\epsilon=1$, $\mathsf T=\max(1,R_{\mathrm{cut}}^{C_2}\abs\xi)$, and with $\mathsf L$ the largest of~$R_{\mathrm{cut}}$ and the $\abs{\mathsf D_l(\mathbf p)}^{-1},\abs{\mathsf D_l(\mathbf q)}^{-1}$. Its hypothesis holds by Lemma~\ref{lem:orb-floor-bounds}, and the lemma gives~(c), as $Ch_0^4\le\kappa_*$, $\abs{\mathsf D_l}\le R_{\mathrm{cut}}^{Ch_0}$ on the support (Lemma~\ref{lem:orb-sizes}(3)), $\varsigma\ge Ch_0^3+\mathfrak t_0+6$, and the remaining power of $R_{\mathrm{cut}}=b^{3m+2}$ has exponent $O(h_0^8)$.

(d) With $\mathsf A(\mathsf x)=\int\inner{\beta(y)}{\beta(y\mathsf x)}\,\dd \mu^{\mathrm{orb}}_{[0,h_0]}(y)$, $\mathcal J^v_0=C_v\int\abs{\mathsf A}^2\dd\mathrm m$. The full Bessel vector~$\mathfrak b_v(y\mathsf x)$ for $\beta(y\mathsf x)$, with $R(e_v)\mathfrak b_v=\mathfrak b_v$ and $\norm{\mathfrak b_v}_2^2=d_v$ (Proposition~\ref{prop:tr-bessel}(2)), gives~$\mathsf A'$, whose pairing with~$\phi$ is the mixed second moment $\int\E[\overline S\,R(\phi)\Psi]\,\dd \mu^{\mathrm{orb}}_{[0,h_0]}$ of the Gaussian fields $S=\inner Z\beta$ and $\Psi=\inner Z{\mathfrak b_v}$. The Cauchy--Schwarz inequality and Lemma~\ref{lem:orb-formal-degree} give $C_v\int\abs{\mathsf A'}^2\dd\mathrm m\le C_v\lambda_\infty^3d_v^2/\deg_v=1/\deg_v$. As $\abs{\mathsf A}^2\le\abs{\mathsf A'}^2+2\abs{\mathsf A}\abs{\mathsf A-\mathsf A'}$, the rest is at most twice the majorant of Lemma~\ref{lem:orb-shells}(2) at $j=0$ with $\beta'=\beta-\mathfrak b_v$, $\mathsf T=1$, $\mathsf L=R_{\mathrm{cut}}$ and $\epsilon=b^{-5r^2}$ (Proposition~\ref{prop:tr-bessel}(4)), which is at most $2\mathfrak c_\infty R_{\mathrm{cut}}^{Ch_0^4+C_2k}b^{-5r^2}\le b^{-10}/\deg_v$ by Lemma~\ref{lem:orb-formal-degree}, as $(3m+2)(Ch_0^4+C_2k)+10\le r^2$.
\end{proof}

\section{The sharp second moment}\label{sec:moment}

Let $Z,Z'$ be the independent standard Gaussian vectors of~$\mathcal{V}$ from Section~\ref{sec:translate}. Let $\mathbf g$ be the independent uniformly distributed element of~$G$ from that section. Let $P$ be the normalized Poincar\'e map~\eqref{eq:row-poincare}. The pairing $\mathsf X(\mathbf g)=\inner{PZ}{\rho(\mathbf g)PZ'}$ has mean square with leading constant one (Proposition~\ref{prop:second-moment}). At the identity, $PZ$ pairs with the columns almost as~$Z$ does (Proposition~\ref{prop:mom-identity}). These results give the selection of rows (Proposition~\ref{prop:selection}). The main part is a mean at a uniform class in~$\mathcal C$ of Gaussian covariance kernels, summed over rational points by Brownian motion on the adelic torus. The other parts are bounded by Gaussian determinants, quadratic forms and integrality.

Throughout, $x$ is large in terms of $M$, $d$ and~$\eps$, and the notation is that of Sections~\ref{sec:translate} and~\ref{sec:orbital}. We put $\Upsilon=b^{kn_F/4}$, $n_B=\abs{\bar S_B}\,n_0$ and $Y_0=b^{-6k}$, and recall $\mathfrak t_0=k-h_0^7$.

\subsection{Decomposition of the Gaussian pairing}\label{subsec:mom-decomposition}

\begin{lemma}\label{lem:dict-overlap}
\begin{enumerate}
\item Let $B$ and~$C$ be finite abelian groups. Fix the following data:
\begin{gather*}
 S,S'\colon B\to C\text{ homomorphisms},\qquad y_1,y_2\in C,\qquad B_0\subseteq B\text{ a subgroup},\\
 y_0\in B,\qquad \mathbf u\text{ uniformly distributed on }y_0+B_0,\qquad S_0=(S-S')|_{B_0}\,.
\end{gather*}
If $y_2-y_1-(S-S')y_0\in S_0(B_0)$, then $\Prob(S\mathbf u+y_1=S'\mathbf u+y_2)=1/\#S_0(B_0)$. Otherwise, the probability is~$0$. If $B,C$ are vector spaces over a field of $q$ elements, $B_0$ is a subspace and $S,S'$ are linear, then $\#S_0(B_0)=q^{\rank S_0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The event is $S_0(\mathbf u-y_0)=y_2-y_1-(S-S')y_0$. The map~$S_0$ carries the uniform law of~$B_0$ to that of $S_0(B_0)$.
\end{proof}

For linear maps $A,A'$ of~$\mathcal{V}$, the pairing $\inner Z{AZ'}$ is centered, and Lemma~\ref{lem:gau-moments}(2) gives
\begin{equation}\label{eq:mom-covariance}
 \E\bigl[\inner{Z}{AZ'}\,\overline{\inner{Z}{A'Z'}}\bigr]=\tr(A'^*A)\,.
\end{equation}
In~\eqref{eq:tr-cross} the elements $\gamma\in\Gamma(c',g,c)$ map $\Lambda^{\mathcal{Y}}_c$ onto~$\Lambda^{\mathcal{Y}}_{c'}$. Let $\mathcal S$ be a set of rational elements stable under $U(F)$ on both sides. The part of the pairing from~$\mathcal S$ is $\mathsf X_{\mathcal S}(g)=\nu^{-1}\sum_{c,c'}\inner{Z_c}{\overline{A_{\mathcal S}(c,g,c')}Z'_{c'}}$, where $A_{\mathcal S}(c,g,c')$ is the sum over~$\mathcal S$ in the block $(A_{(c,i),(c',i')}(g))_{i,i'}$ of~\eqref{eq:tr-amplitude} (Proposition~\ref{prop:tr-unfolding}(2)). Its \textbf{scaled second moment} on $\Omega\subseteq G$ is $\mathcal E_{\mathcal S}(\Omega)=\abs G\,\E[\abs{\mathsf X_{\mathcal S}(\mathbf g)}^2;\mathbf g\in\Omega]$. The superscript~$\flat$ indicates that the functions~$\mathsf C^\flat_{c,i}$ are used. The class components of $Z$ and~$Z'$ are independent and centered, so the summands at distinct $(c,c')$ are uncorrelated. It follows that
\begin{equation*}
 \mathcal E_{\mathcal S}(\Omega)=\nu^{-2}\sum_{g\in\Omega}\sum_{c,c'}\norm{A_{\mathcal S}(c,g,c')}_{\HS}^2\,.
\end{equation*}
For a partition into such sets, Minkowski's inequality bounds $(\abs G\,\E[\abs{\mathsf X(\mathbf g)}^2;\mathbf g\in\Omega])^{1/2}$ by $\sum_{\mathcal S}\mathcal E_{\mathcal S}(\Omega)^{1/2}$.

\paragraph{Rational terms.} We use $\mathsf Z(\gamma)$, $\mathsf D_j(\gamma)$, $\disc\gamma$, relevance and~$\mathcal L_j$ of Proposition~\ref{prop:tr-orbits}. Terms that are not relevant contribute zero (part~(4) there). A relevant term~$\gamma$ is \textbf{regular} if $\disc\gamma\ne0$. Its level~$j$ is~$h_0$ if $\gamma$ is regular, and otherwise the least~$j$ with $\mathcal L_j\ne0$. Then $\mathsf D_j(\gamma)\ne0$ (Proposition~\ref{prop:tr-orbits}(2), and for regular~$\gamma$ definiteness applied to the vector given by the adjugate of $\mathsf Z(\gamma)$). If $\mathsf D_1(\gamma)\cdots\mathsf D_\varrho(\gamma)\ne0$, the term~$\gamma$ has the \textbf{normal form} $u_1\mathsf w_{\mathbf p}\gamma_0u_2$ of Proposition~\ref{prop:tr-orbits}(1), with pivots~$\mathbf p$, middle isometry~$\gamma_0$ and last scalar $\mathsf t=(z,\gamma_0z)$.

\paragraph{Lagrangians.} Let $\mathcal{X}_{\mathrm{iso}}=\mathsf F_{\varrho-1}$, $\mathcal{X}_{\mathrm m}=\mathcal{X}_{\mathrm{iso}}^\perp/\mathcal{X}_{\mathrm{iso}}\simeq\mathcal{X}_0\perp Ez$, and $(\cdot,\cdot)_{\mathrm m}=(\cdot,\cdot)\oplus(-(\cdot,\cdot))$ on $\mathcal{X}_{\mathrm m}\oplus\mathcal{X}_{\mathrm m}$. The \textbf{Lagrangian} of~$\gamma$ is $\mathfrak L_\gamma=\{([\eta],[\gamma^{-1}\eta]):\eta\perp\mathcal{X}_{\mathrm{iso}}+\gamma\mathcal{X}_{\mathrm{iso}}\}$, where $[\cdot]$ denotes the class in~$\mathcal{X}_{\mathrm m}$. It does not change when $\gamma$ is multiplied by elements of $U(F)$ on either side (Lemma~\ref{lem:mom-links}(1)). For fixed $c,g,c'$ partition the regular elements of $\Gamma(c',g,c)$ into the fibers~$\mathfrak L$ of $\gamma\mapsto\mathfrak L_\gamma$. Write $\mathsf X^\flat_{\mathfrak L}(g)$ for the truncated sum over a fiber.

For a finite place~$w$ of~$F$, let $q_w$ be the order of the residue field of~$F_w$. Let $\beta_{w,l}$ be the density at~$1$, relative to the Haar probability of~$\calO_{F_w}$, of the law of $(\mathbf X,\mathbf X)$ for $\mathbf X$ Haar-distributed in~$\calO_{E_w}^{\,l}$ (Proposition~\ref{prop:tr-siegel}(1)).

\begin{lemma}[Masses]\label{lem:mom-mass}
\begin{enumerate}
\item For $k<l\le r$, $M_{l-1}/M_l=\abs{\disc E}^{1/4}c_E^{\,l}\bigl(\pi^l/(l-1)!\bigr)^{n_F}\prod_w\beta_{w,l}$, and $\abs{\beta_{w,l}-1}\le(q_w^{l-1}-1)^{-1}$.
\item The number of classes with level structure is $\abs{\mathcal C}=\abs{\bar H_0}\,(N^k-1)^{n_F}M_k$.
\item With $c_\alpha=c_E\prod_vl_{v\alpha}^{-2}$ $(0\le\alpha\le\varrho)$ and the constants $P_*$, $r_*$ of Proposition~\ref{prop:tr-shell},
\begin{equation}\label{eq:mom-mass}
 \frac{\nu^2r_*^2\deg_\infty\mathcal M}{P_*\prod_{\alpha\le\varrho}c_\alpha}=(1-N^{-k})^{n_F}\prod_{l=k+1}^{r}\prod_w\beta_{w,l}\ge\frac{1}{1+b^{-9}}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Splitting off a vector of norm one (Witt cancellation) makes $M_{l-1}/M_l$ the mean number of vectors of norm one in a lattice~$\Lambda$ drawn from the genus of~$\calO_E^{\,l}$ with probability proportional to $\abs{\U(\Lambda)}^{-1}$. Siegel's mean value theorem~\cite[\S52, Theorem~5]{Weil1965} evaluates this mean (Lemma~\ref{lem:tr-unramified}, \eqref{eq:tr-polar}, Proposition~\ref{prop:tr-siegel}(1)). (2) The isometries of a lattice permute its $\abs{\bar H_0}(N^k-1)^{n_F}$ level structures freely (Lemma~\ref{lem:tr-marked}(1)). (3) Insert~\eqref{eq:tr-nu}, Propositions~\ref{prop:tr-siegel} and~\ref{prop:tr-shell}, (1), (2) and~\eqref{eq:gau-unitary}. The other factors multiply to $(2^{-n_F}c_E\abs{\disc E}^{1/2})^{2\varrho}=1$ (Lemma~\ref{lem:tr-measures}(3)). The lower bound follows from~(1), as $\sum_w(q_w^{l-1}-1)^{-1}\le6n_F\,2^{1-l}$.
\end{proof}

\begin{lemma}[Second-moment scales]\label{lem:mom-scales}
\begin{enumerate}
\item We have $\Upsilon^{44}\,n_B\le\mathcal M\le n_B\,(p_0p_1/b)^{kn_F}/(2\Upsilon^{20})$.
\item We have $\mathfrak c_\infty^{\,n_F}\deg_\infty\,b^{7kn_F}\prod_v\bigl(\abs{\kappa_v}^{m-1}/(p_0p_1N)\bigr)^{\mathfrak t_0}\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\eqref{eq:tr-hc} and Lemma~\ref{lem:sizes}(4),(6), the definition~\eqref{eq:tr-deg} gives, with $\bar w$ as in~\eqref{eq:dat-weights},
\begin{equation}\label{eq:mom-weyl}
 m(k-1)\bar w\le n_F^{-1}\log\deg_\infty+\sum_{l=k-1}^{r-1}\log l!\le mr(\bar w+1/x)\,,
\end{equation}
and, with~\eqref{eq:gau-unitary}, $n_F^{-1}\log(\mathfrak c_\infty^{\,n_F}\deg_\infty)\le mr(\bar w+1/x)$. (2) As $\varpi_E$ generates the different, Lemma~\ref{lem:auxiliary-primes}(3), the bound $p_0p_1\ge b^{20}$ and the shift $\frac{15}2\mathcal{L}$ in~$\lambda_N$ give $n_F^{-1}\sum_v\log(\abs{\kappa_v}^{m-1}/(p_0p_1N))\le-m\bar w-(20-\frac{15}2)\mathcal{L}$. Hence the logarithm of the left-hand side of~(2), divided by~$n_F$, is at most $m(r-\mathfrak t_0)\bar w+mr/x-((20-\frac{15}2-7)k-\frac{25}2h_0^7)\mathcal{L}$. This is negative, as $20-\frac{15}2>7$, $r-\mathfrak t_0=m-1+h_0^7$, $\bar w\le2\mathcal{L}$ and $k\ge x^{1/4}m^9$ (Lemma~\ref{lem:sizes}(3),(4)). (1) By Lemma~\ref{lem:mom-mass}(1),(2), the identity $\abs{\bar S_B}=Q_U\abs{\bar H_0}$ (Lemma~\ref{lem:tr-measures}(2)) and~\eqref{eq:mom-weyl}, we have $n_F^{-1}\log(\mathcal M/n_B)=k(\log(p_0p_1)-\frac{15}2\mathcal{L})+\Xi$ with $-\frac18k\mathcal{L}\le\Xi\le(\frac54+\frac18)k\mathcal{L}$. Here $\frac54k\mathcal{L}$ bounds $n_F^{-1}\log d_{\mathrm c}+\log(k-1)!$. As $20\mathcal{L}\le\log(p_0p_1)\le22\mathcal{L}$, the lower bound follows from $20-\frac{15}2-\frac18\ge11$, and the upper bound from $\frac{15}2-\frac54-\frac18\ge6$.
\end{proof}

\subsection{Iterated one-sided Poisson summation}\label{subsec:mom-poisson}

Lemma~\ref{lem:mom-frequencies} bounds sums over frequencies, and Lemma~\ref{lem:mom-kernels} applies it to the Fourier transforms of the products of local kernels. For $\xi\in E^\times$ let $\mathrm{den}(\xi)=[\calO_E:\calO_E\cap\xi^{-1}\calO_E]$ and $[\xi]_\Sigma=\prod_{w\mid\Sigma}\abs\xi_w^{-1}$, the product over the places of~$E$ above a finite set~$\Sigma$ of finite places of~$F$. The function~$\mathrm d_n$ is as in Definition~\ref{def:orb-floor}.

\begin{lemma}[Frequencies]\label{lem:mom-frequencies}
Let $\Sigma$ be a finite set of finite places of~$F$, $n\ge0$, $Q'\ge1$, and for each real place~$v$ let $\beta_v\in\C^\times$ and $Q_v$ satisfy $\abs{\beta_v}^{-1}\le Q_v\le Q'$. Then, summing over the nonzero $\xi\in E$ integral at every place of~$E$ not above~$\Sigma$, with an absolute constant~$C$,
\begin{equation*}
 \sum_\xi\frac{[\xi]_\Sigma^{\,n/2}}{\mathrm{den}(\xi)^6}\prod_v\mathrm d_n\bigl(\abs{\beta_vv(\xi)}^{-1}\bigr)\le C^{n_F}\,Q'^{\,6n_F}\prod_vQ_v^{\,n}\,.
\end{equation*}
\end{lemma}

\begin{proof}
By the identity relating the absolute values of~$\xi$ at all places, the summand is at most $Q'^{6n_F}\prod_vQ_v^n\,\mathrm{den}(\xi)^{-6}\prod_v\max(1,\abs{v(\xi)})^{-6}$. The element~$\xi$ lies in~$\mathfrak a^{-1}$, where $\mathfrak a=\calO_E\cap\xi^{-1}\calO_E$ has norm $\mathrm{den}(\xi)$, and the nonzero elements~$\eta$ of~$\mathfrak a^{-1}$ satisfy $\prod_v\abs{v(\eta)}^2\ge1/\Nm\mathfrak a$. Let $\Delta$ be the polydisk of radii $R_v\ge1$, and put $\delta=(\Nm\mathfrak a\prod_vR_v^2)^{-1/(2n_F)}/2$. For $\xi'\in\mathfrak a^{-1}\cap\Delta$, the events that a uniform point of $(1+\delta)\Delta$ lies in $\xi'+\delta\Delta$ are disjoint by this bound and have probability $(\delta/(1+\delta))^{2n_F}$. So $\Delta$ contains at most $9^{n_F}\Nm\mathfrak a\prod_vR_v^2$ points of $\mathfrak a^{-1}\setminus0$, and none if $\delta>1/2$. Take independent radii~$\mathbf R_v$ with $\Prob(\mathbf R_v>u)=\min(1,u^{-6})$. Then $\prod_v\max(1,\abs{v(\xi)})^{-6}$ is the probability that the polydisk of radii~$\mathbf R_v$ contains~$\xi$. The sum over $\mathfrak a^{-1}\setminus0$ is therefore a mean number of points, at most $9^{n_F}\Nm\mathfrak a\,(\E\mathbf R_v^2)^{n_F}=(27/2)^{n_F}\Nm\mathfrak a$. Finally, $\sum_{\mathfrak a}\Nm\mathfrak a^{-5}\le(\sum_{l\ge1}l^{-5})^{2n_F}$.
\end{proof}

\paragraph{Products of local kernels.} Let $\Sigma$, $\mathfrak n\subset E_\Sigma=E\otimes_FF_\Sigma$ and~$Z_\Sigma$ be as in Proposition~\ref{prop:tr-shell}. For $j\le h_0$, the kernel~$\mathcal J_j$ on $j$-tuples of points of $E_\infty\times E_\Sigma$, where $E_\infty=\prod_v\C$, is the product of the local kernels $\mathcal J^\Sigma_j$ (for~$Z_\Sigma$) and~$\mathcal J^v_j$ of Definition~\ref{def:orb-floor}. A pivot $u\in E^\times$ in the entry~$\alpha$ sits at $\mathsf z_\alpha(u)=((l_{v\alpha}v(u))_v,u_\Sigma)$. For $\mathbf p\in(E^\times)^j$, put $\mathsf z(\mathbf p)=(\mathsf z_\alpha(\mathbf p_\alpha))_{\alpha<j}$, and let $\mathfrak W_j(\mathbf p)$ be the product of the weights on the pivots of Definition~\ref{def:orb-floor} at~$\mathsf z(\mathbf p)$. For a finite set $\mathsf A\subset E^\times$ of elements integral and invertible off~$\Sigma$, and $0\le i<h_0$, let $\norm{\mathfrak W_i}_1=\sum_{\mathbf p\in\mathsf A^i}\mathfrak W_i(\mathbf p)$,
\begin{equation*}
 \mathcal F_i(\mathfrak z)=\sum_{\mathbf p,\mathbf q\in\mathsf A^i}\mathcal J_{i+1}\bigl((\mathsf z(\mathbf p),\mathfrak z),(\mathsf z(\mathbf q),\mathfrak z)\bigr)\,,\qquad\mathfrak e_*=Q_*^{\,6n_F}b^{Ch_0^9n_F}\,\mathfrak c_\infty^{\,n_F}\prod_v\Bigl(\frac{\abs{\kappa_v}^{m-1}}{p_0p_1N}\Bigr)^{\mathfrak t_0}\,,
\end{equation*}
with $Q_*=\max(1,\max_v\abs{\kappa_v}^{m-1}/(p_0p_1N))$ and $C$ the constant of Lemma~\ref{lem:mom-frequencies} and Propositions~\ref{prop:orb-finite}(a) and~\ref{prop:orb-real}(c). On~$\A_E$ we put $\mathcal F_i(\mathfrak z)=\mathcal F_i(((l_{vi}\mathfrak z_v)_v,\mathfrak z_\Sigma))$ if $\mathfrak z$ is integral off~$\Sigma$, and $\mathcal F_i(\mathfrak z)=0$ otherwise.

\begin{lemma}[Products of local kernels]\label{lem:mom-kernels}
Let $0\le i<h_0$.
\begin{enumerate}
\item The function~$\mathcal F_i$ is nonnegative. It is lower semicontinuous at the points whose finite entries are invertible.
\item The Fourier transform satisfies $\widehat{\mathcal F}_i(0)=c_i\sum_{\mathbf p,\mathbf q\in\mathsf A^i}\mathcal J_i(\mathsf z(\mathbf p),\mathsf z(\mathbf q))$. The sum converges absolutely. The constant~$c_i$ is as in Lemma~\ref{lem:mom-mass}(3).
\item The sum of $\abs{\widehat{\mathcal F}_i}$ over the nonzero frequencies is at most $c_i\,\mathfrak e_*\,\norm{\mathfrak W_i}_1^2$. For $i\ge1$, the sum of $\abs{\mathcal J_i(\mathsf z(\mathbf p),\mathsf z(\mathbf q))}$ over the $\mathbf p,\mathbf q\in\mathsf A^i$ with $\mathbf p_{i-1}\ne\mathbf q_{i-1}$ is at most $\mathfrak e_*\,\norm{\mathfrak W_i}_1^2$.
\item In the notation of Proposition~\ref{prop:tr-shell}, $R_{\mathbf p\mathbf q}\mathcal J_{\mathfrak n}(\mathbf p,\mathbf q)/(M_Z\vol\mathfrak n)=\mathcal J_{h_0}\bigl((\mathsf z(\mathbf p),\mathsf z_\varrho(\mathsf t)),(\mathsf z(\mathbf q),\mathsf z_\varrho(\mathsf t))\bigr)$ for a shell~$\mathsf t$ and $\mathbf p,\mathbf q\in\mathsf A^\varrho$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On tuples with a common last entry, $\mathcal J^\Sigma_{h_0}$ and~$\mathcal J^v_{h_0}$ are covariance kernels of Gaussian fields (Propositions~\ref{prop:orb-finite}(e), \ref{prop:orb-real}(a)), so $\mathcal J_{h_0}$ is that of their independent product. Its integrals~$\mathcal J_j$ over common last entries (Propositions~\ref{prop:orb-finite}(d), \ref{prop:orb-real}(b)) are therefore covariances too. So $\mathcal F_i(\mathfrak z)$ is the mean square of a sum of centered Gaussian variables, and Fatou's lemma for the nonnegative integrands gives the semicontinuity. (2) is the descent at frequency zero. (3) Off~$\Sigma$, the transform at~$\xi$ is a mean of characters at Haar-distributed points of the~$\calO_{E_w}$, which is zero unless $\xi\in\varpi_E^{-1}\calO_{E_w}$ (Lemma~\ref{lem:dict-phase}(1)). So the nonzero frequencies are the $\xi/\varpi_E$ with $\xi$ integral off~$\Sigma$, and the component of such a frequency at~$v$ is $\beta_vv(\xi)$ with $\abs{\beta_v}^{-1}=\abs{\kappa_v}l_{vi}/(p_0p_1)\le\abs{\kappa_v}^{m-1}/(p_0p_1N)$. Propositions~\ref{prop:orb-finite}(a) and~\ref{prop:orb-real}(c) bound the coefficients by $c_ib^{Ch_0^9n_F}\mathfrak c_\infty^{\,n_F}\norm{\mathfrak W_i}_1^2$ times the summands of Lemma~\ref{lem:mom-frequencies} with $n=\mathfrak t_0$ and $Q_v=\abs{\kappa_v}^{m-1}/(p_0p_1N)$. They bound in the same way the pairs with $\mathbf p_{i-1}\ne\mathbf q_{i-1}$, at the frequencies of case~(U) of Definition~\ref{def:orb-floor}. (4) Unwind Definition~\ref{def:orb-floor} at the scaled pivots $(l_{v\alpha}v(\mathbf p_\alpha))_{\alpha<\varrho}[v(\mathsf t)/N]$ with the $H_0(F_v)$-equivariance of~$\mathfrak b^\flat_v$ and the identities relating the absolute values at all places.
\end{proof}

\subsection{The coherent second moment}\label{subsec:mom-coherent}

Proposition~\ref{prop:mom-coherent} bounds the scaled second moment of the sums over terms with fixed Lagrangian on~$\Omega_I$ of Definition~\ref{def:tr-fixer}, by the one-sided Poisson inequality (Lemma~\ref{lem:tr-poisson}) and Lemma~\ref{lem:mom-kernels}. For $I\ne\Sigma_0$, with vectors and actions as in that definition, and $g\in\Omega_I$, the terms over~$g$ have nonzero minors~$\mathsf D_j$, as they reduce to~$g^{-1}$, whose matrix of pairings is the adjoint of that of~$g$. They therefore have the normal form, and each fiber of $\gamma\mapsto\mathfrak L_\gamma$ consists of the terms with a fixed middle isometry (Lemma~\ref{lem:mom-links}(1)).

\begin{proposition}[Coherent second moment]\label{prop:mom-coherent}
Let $I\subsetneq\Sigma_0$, with vectors and actions as in Definition~\ref{def:tr-fixer}. Then, with the inner sum over the fibers of $\gamma\mapsto\mathfrak L_\gamma$ on the regular elements of $\Gamma(c',\mathbf g,c)$,
\begin{equation}\label{eq:mom-coherent}
 \abs G\,\E\Bigl[\sum_{c,c'}\sum_{\mathfrak L}\abs{\mathsf X^\flat_{\mathfrak L}(\mathbf g)}^2;\,\mathbf g\in\Omega_I\Bigr]\le(1+b^{-4})\,Y_0^{\abs I}\,\mathcal M\,.
\end{equation}
\end{proposition}

\begin{proof}
It suffices to bound uniformly the sums over finitely many fibers truncated to finitely many pivots (Proposition~\ref{prop:tr-unfolding}(1)). Let $\mathsf A$ contain their pivot entries and the set~$\mathsf A_0$ of their last scalars, and let $\Sigma$ consist of the places above $p_0p_1N$ and of those where these data are not integral. By Proposition~\ref{prop:tr-orbits}(3) the contribution of the fiber with middle isometry~$\gamma_0$ is $\nu^{-1}\sum_{\mathbf p}\overline{\mathrm{Kl}_{c,c',g}(\mathsf w_{\mathbf p}\gamma_0)}\,\Xi_{\mathbf p}$, with the cross-correlations~$\Xi_{\mathbf p}$ of the truncated Gaussian fields. Hence we may apply Proposition~\ref{prop:tr-shell} for each $\mathsf t\in\mathsf A_0$, where $\abs{v(\mathsf t)}>N$ (Proposition~\ref{prop:tr-orbits}(1)), and for the full preimage $Z_\Sigma$ of~$G_I$ under reduction to~$G$. With Lemma~\ref{lem:mom-kernels}(4), it bounds the variances of these parts by $(1+O(b^{-6}))P_*\mathcal N_\varrho(\mathsf A_0)/(\nu^2r_*^2)$, where $\mathcal N_i(\mathsf A')=\sum_{u\in\mathsf A'}\mathcal F_i(\mathsf z_i(u))$.

By Lemma~\ref{lem:tr-poisson} (Brownian motion on~$\A_E/E$) and Lemma~\ref{lem:mom-kernels}, $\mathcal N_i(\mathsf A')\le c_i(\mathcal N_{i-1}(\mathsf A)+2\mathfrak e_*\norm{\mathfrak W_i}_1^2)$ for $1\le i\le\varrho$, where the pairs with equal last entries in $\widehat{\mathcal F}_i(0)$ give $c_i\mathcal N_{i-1}(\mathsf A)$. For $i=0$ they give $\mathcal N_0(\mathsf A')\le c_0(\eta_0+\mathfrak e_*)$, where $\abs{\mathcal J_0}\le\eta_0=(1+O(b^{-6}))Y_0^{\abs I}(1+b^{-10})^{n_F}/\deg_\infty$ by Propositions~\ref{prop:orb-finite}(b),(c) and~\ref{prop:orb-real}(d). The partial products $\mathsf D_l(\mathbf p)$ of the pivots are algebraic integers that determine~$\mathbf p$. Lemma~\ref{lem:mom-frequencies}, applied to each $\mathsf D_l(\mathbf p)$ with $n=h_0^6$ and $Q_v=Q'=N^l$, gives $\norm{\mathfrak W_i}_1^2\le b^{C'h_0^9n_F}\prod_{j<i}c_j$. So $\mathcal N_\varrho(\mathsf A_0)\le\prod_{\alpha\le\varrho}c_\alpha\,(\eta_0+(2h_0-1)b^{C'h_0^9n_F}\mathfrak e_*)$. By Lemma~\ref{lem:mom-scales}(2) and $Q_*\le b^{46h_0}$, we have $(2h_0-1)b^{C'h_0^9n_F}\mathfrak e_*\le b^{(C+C'+301)h_0^9n_F-7kn_F}/\deg_\infty\le b^{-6kn_F-10}/\deg_\infty$, as $7>6$ and $h_0^9\le x^{-1/4}k$. With~\eqref{eq:mom-mass}, $n_F\le b$ and $b^{-6kn_F}\le Y_0^{\abs I}$, this gives $(1+O(b^{-6}))((1+O(b^{-9}))Y_0^{\abs I}+b^{-6kn_F-10})\mathcal M\le(1+b^{-4})Y_0^{\abs I}\mathcal M$.
\end{proof}

\subsection{Lagrangian subspaces associated with two terms}\label{subsec:mom-links}

\begin{lemma}[Two terms for the same triple]\label{lem:mom-overlap}
Let $\gamma,\gamma'\in\Gamma(c',g,c)$. Then $(\eta,(1-\gamma\gamma'^{-1})\eta')\in p_0p_1\calO_E$ for all $\eta,\eta'\in\Lambda^{\mathcal{Y}}_{c'}$.
\end{lemma}

\begin{proof}
As $\mathsf h_{c'}^{-1}\gamma\mathsf h_c$ and $\mathsf h_{c'}^{-1}\gamma'\mathsf h_c$ lie in $l^{-1}\mathsf K^1$ for a lift~$l$ of~$g$, $\gamma\gamma'^{-1}\in\mathsf h_{c'}l^{-1}\mathsf K^1l\,\mathsf h_{c'}^{-1}=\mathsf h_{c'}\mathsf K^1\mathsf h_{c'}^{-1}$, as $\mathsf K^1$ is normal in~$\mathsf K$, and it acts trivially modulo $p_0p_1$ (at the places in~$\bar\Sigma_{01}$ by unitarity). Hence $(1-\gamma\gamma'^{-1})\eta'\in p_0p_1\Lambda^{\mathcal{Y}}_{c'}$. The form is integral on $\Lambda^{\mathcal{Y}}_{c'}$.
\end{proof}

\paragraph{Lattices.} For an $\calO_E$-module $\Lambda=L\calO_E^{\,n}$ in a Hermitian space with positive metrics~$\mathcal G_v$ at the real places, the \textbf{normalized covolume} is $\mathrm{cv}(\Lambda)=c_E^{\,n}\covol(\Lambda)=\prod_v\det(L_v^*\mathcal G_vL_v)$, extended through finite indices. Let $\mathcal G=\frac12(\mathcal G_{\mathrm m}\oplus\mathcal G_{\mathrm m})$, with $\mathcal G_{\mathrm m}$ the positive form on~$\mathcal{X}_{\mathrm m}$ in which $(z,z)=-N$ is replaced by~$N$. For $\gamma\in\Gamma(c',g,c)$ of level~$j$, the lattice $\Lambda_\gamma\subset\mathfrak L_\gamma$, with the metric~$\mathcal G$, is the image of the vectors orthogonal to $\mathcal{X}_{\mathrm{iso}}+\gamma\mathcal{X}_{\mathrm{iso}}$ and integral in the lattice of class~$c'$; $j_\wedge=\min(j,\varrho)$, $\mathsf d_j=\abs{\Nm_{E/\Q}\mathsf D_j(\gamma)}/N^{2n_F(j-\varrho)_+}$; $\mathsf R_\gamma$ is the first $\varrho$ rows of $\mathsf Z(\gamma)$, $\mathrm{ri}_\gamma$ the index of the $\widehat\calO_E$-module of its first $j_\wedge$ rows in that of all its rows, and $\mathrm{sat}_\gamma$ the saturation index, in the lattice of class~$c'$, of the module of the columns $f_\alpha,\gamma f_\alpha$ ($\alpha<\varrho$). For~$\gamma^{-1}$ the classes are exchanged. For $\gamma,\gamma'\in\Gamma(c',g,c)$ put $\mathsf i=k+1-\dim(\mathfrak L_\gamma\cap\mathfrak L_{\gamma'})$; $\mathcal{X}^\circ\subseteq\mathcal{X}_0$ is the first projection of the part of $\mathfrak L_\gamma\cap\mathfrak L_{\gamma'}$ where both $z$-coordinates vanish, and $c_\circ=k-\dim\mathcal{X}^\circ$; $\mathrm{cv}_Q(\gamma)$ is the normalized covolume of the $\mathcal G$-orthogonal projection of~$\Lambda_\gamma$ away from $\mathfrak L_\gamma\cap\mathfrak L_{\gamma'}$. With $\Lambda'_c=\Lambda^{\mathcal{Y}}_c\cap\mathcal{X}_0$, with $\mathfrak M_\gamma(\mathcal{X}')\subseteq\widehat\calO_E^{\,h_0}$ generated by the $((\eta,\gamma f_\alpha))_{\alpha\le\varrho}$, $\eta\in\Lambda'_{c'}\cap\mathcal{X}'$, for $\mathcal{X}'\subseteq\mathcal{X}_0$, and with $\mathsf R_\gamma^*\widehat\calO_E^{\,\varrho}$ generated by the adjoints of the rows of~$\mathsf R_\gamma$, put $\mathrm{ind}_\gamma=[\mathfrak M_\gamma(\mathcal{X}^\circ):\mathfrak M_\gamma(\mathcal{X}^\circ)\cap\mathsf R_\gamma^*\widehat\calO_E^{\,\varrho}]$, $\mathfrak P(\gamma)=\mathrm{cv}(\Lambda'_{c'}\cap\mathcal{X}^\circ)\,\mathrm{ind}_\gamma\,\mathrm{sat}_\gamma$, $\mathsf T_\gamma=\prod_v\abs{v(\disc\gamma)}$ and $\mathsf G_\gamma=\max(\mathsf T_\gamma,N^{n_F}\mathsf d_j)/(\mathrm{ri}_\gamma\mathrm{ri}_{\gamma^{-1}})$. Finally, $q'_{\mathrm{fix}}=1$ unless $j=h_0$ and $\mathsf i=0$, in which case it is the product of the residue norms of the places in~$\Sigma_{01}\cup\bar\Sigma_{01}$ at which $g$ fixes a prescribed nonzero vector in the span of the reductions of the~$f_a$.

\begin{lemma}[Lagrangians of two terms]\label{lem:mom-links}
Let $\gamma,\gamma'\in\Gamma(c',g,c)$.
\begin{enumerate}
\item The subspace~$\mathfrak L_\gamma$ is Lagrangian for~$(\cdot,\cdot)_{\mathrm m}$. It is unchanged under multiplication of~$\gamma$ by~$U(F)$ on either side. For $\gamma=u_1\mathsf w_{\mathbf p}\gamma_0u_2$, it is the graph of~$\gamma_0^{-1}$.
\item If $\mathsf i\ge1$, then $\mathrm{cv}_Q(\gamma)\,\mathrm{cv}_Q(\gamma')\ge(p_0p_1/2)^{2n_F\mathsf i}$.
\item If $\gamma$ is relevant of level~$j$, then $\mathrm{cv}(\Lambda_\gamma)\,\mathrm{sat}_\gamma\,\mathrm{ri}_\gamma\mathrm{ri}_{\gamma^{-1}}\le\mathsf d_j$.
\item If $\gamma,\gamma'$ are relevant of the same level~$j$, then $c_\circ\le\mathsf i+(j-\varrho)_+$ and
\begin{equation}\label{eq:mom-pair}
 \mathfrak P(\gamma)\,\mathfrak P(\gamma')\,(q'_{\mathrm{fix}})^2\le\bigl(2/(p_0p_1)\bigr)^{2n_F\mathsf i}\,\mathsf G_\gamma\mathsf G_{\gamma'}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is a direct check, as $\gamma$ is an isometry, $U$ acts trivially on~$\mathcal{X}_{\mathrm m}$, and for $\gamma=\mathsf w_{\mathbf p}\gamma_0$ the orthogonal of $\mathcal{X}_{\mathrm{iso}}+\gamma\mathcal{X}_{\mathrm{iso}}$ is $\mathcal{X}_0\perp Ez$.

(2) Let $\Pi_\alpha\in\mathfrak L_\gamma$ and $\Pi'_\alpha\in\mathfrak L_{\gamma'}$ ($\alpha\le\mathsf i$) be images of integral vectors forming bases modulo $\mathfrak L_\gamma\cap\mathfrak L_{\gamma'}$. A Lagrangian is its own orthogonal, so $\mathcal D=((\Pi_\alpha,\Pi'_{\alpha'})_{\mathrm m})$ is invertible, and its entries lie in $p_0p_1\calO_E$ (Lemma~\ref{lem:mom-overlap}). Hence $\abs{\Nm_{E/\Q}\det\mathcal D}\ge(p_0p_1)^{2n_F\mathsf i}$. Write $(\cdot,\cdot)_{\mathrm m}=2\mathcal G(\cdot,\sigma_{\mathrm m}\cdot)$ with the $\mathcal G$-unitary $\sigma_{\mathrm m}=\sigma\oplus(-\sigma)$, where $\sigma=1$ on~$\mathcal{X}_0$ and $\sigma=-1$ on~$Ez$. Let $\mathbf Z_\alpha$ be independent standard Gaussian vectors for~$\mathcal G_v$. The random determinants $\det(\mathcal G_v(\mathbf Z_\alpha,\Pi_{\alpha'}))$ and $\det(\mathcal G_v(\mathbf Z_\alpha,\sigma_{\mathrm m}\Pi'_{\alpha'}))$ have mixed moment $\mathsf i!\,2^{-\mathsf i}v(\det\mathcal D)$ and second moments $\mathsf i!\det\mathcal G_v(\Pi_\alpha,\Pi_{\alpha'})$ and $\mathsf i!\det\mathcal G_v(\Pi'_\alpha,\Pi'_{\alpha'})$ (Lemma~\ref{lem:gau-determinant}). The Cauchy--Schwarz inequality, multiplied over~$v$, and the invariance of~$\mathcal D$ under projection orthogonal to $\mathfrak L_\gamma\cap\mathfrak L_{\gamma'}$ give~(2).

(3) The columns $f_\alpha$ ($\alpha<\varrho$) and $\gamma f_\alpha$ ($\alpha<j_\wedge$) span $\mathcal{X}_{\mathrm{iso}}+\gamma\mathcal{X}_{\mathrm{iso}}$ (Proposition~\ref{prop:tr-orbits}(2)). Border their Gram matrix by $f^*_\alpha$ ($j_\wedge\le\alpha<\varrho$), $z$ and~$\gamma z$, adding~$N$ on the diagonal there. The bordered determinant has absolute norm $N^{2n_F}\mathsf d_j$. Jacobi's identity for complementary minors equates it with $N^{2n_F}\mathrm{ri}_\gamma\mathrm{cv}(\Lambda_\gamma)$ times the saturation index of the columns. This index is at least $\mathrm{sat}_\gamma\mathrm{ri}_{\gamma^{-1}}$, as the rows of~$\mathsf R_\gamma$ cut out the integral radical by definiteness.

(4) Filter~$\Lambda_\gamma$ by $\mathfrak L_\gamma\cap\mathfrak L_{\gamma'}$ and by its part where both $z$-coordinates vanish, of covolume at least $\mathrm{cv}(\Lambda'_{c'}\cap\mathcal{X}^\circ)\mathrm{ind}_\gamma$ (it projects isometrically into $\Lambda'_{c'}\cap\mathcal{X}^\circ$, with pairings with the vectors~$\gamma f_\alpha$ in $\mathsf R_\gamma^*\widehat\calO_E^{\,\varrho}$). On~$\mathfrak L_\gamma$ the two $z$-coordinates are integral forms of $\mathcal G_v$-Gram determinant $N^2(1-\abs{v(\beta_\gamma)}^2)$, with $\beta_\gamma=N\mathsf D_\varrho/\mathsf D_{h_0}$ if $j=h_0$ and $\abs{v(\beta_\gamma)}=1$ if $j\le\varrho$. Their rank is therefore at most $1+(j-\varrho)_+$, which bounds~$c_\circ$, and the middle quotient has covolume at least $1$, $N^{-n_F}$, $\mathsf d_j/\mathsf T_\gamma$ in ranks $0$, $1$, $2$ (Lemma~\ref{lem:gau-determinant}). If $j=h_0$ and $\mathsf i=0$, the rank-two determinant is also divisible by~$\mathfrak p_w$ at each $w\in\Sigma_{01}\cup\bar\Sigma_{01}$ where $g$ fixes a prescribed vector in the span of the reductions of the~$f_a$, by the argument of the proof of Proposition~\ref{prop:tr-orbits}(2) modulo~$\mathfrak p_w$ applied to this vector, a nonzero vector in the intersection of that span with its image under the reduced terms, with the transvections lifted to integral elements of $U\cap\gamma U\gamma^{-1}$ (where relevance applies by density of the rational points). So the middle quotient has covolume at least $q'_{\mathrm{fix}}\mathsf d_j/\max(\mathsf T_\gamma,N^{n_F}\mathsf d_j)$, (3) gives $\mathfrak P(\gamma)\,q'_{\mathrm{fix}}\,\mathrm{cv}_Q(\gamma)\le\mathsf G_\gamma$, and~(2) gives~\eqref{eq:mom-pair}.
\end{proof}

\subsection{Archimedean bounds, truncation and counting}\label{subsec:mom-counting}

Lemma~\ref{lem:mom-cut} bounds the number of cosets meeting the archimedean bounds below and the error of the cutoff. Lemma~\ref{lem:mom-counting} gives weighted counts under these bounds. Put $\mathsf B_*=b^{2h_0^2}$. Let $\Gamma_\infty(c',g,c)$ consist of the elements $\gamma\in\Gamma(c',g,c)$ for which there exists $y=(y_v)_v$ such that both $\norm{y_v}_B$ and $\norm{\gamma_v^{-1}y_v}_B$ are at most~$R_{\mathrm{cut}}$ and $\norm{y_v^{-1}\gamma_vf_\alpha}\le\mathsf B_*$ in the rescaled basis for every real place~$v$ and every~$\alpha$.

\begin{lemma}[Truncation]\label{lem:mom-cut}
\begin{enumerate}
\item Fix $c'$, $g$ and~$y$. Every right coset, under the arithmetic unipotent group of~$c$ ($c$ varying), of elements $\gamma\in\Gamma(c',g,c)$ with $\norm{\gamma_v^{-1}y_v}_B\le R_{\mathrm{cut}}$ for all~$v$ has a representative with $\norm{y_v^{-1}\gamma_vf_\alpha}\le\mathsf B_*$ for all $v$ and~$\alpha$. There are at most $n_{\mathrm{pack}}=(1+2N\mathsf B_*^2)^{2n_Frh_0}$ such cosets.
\item For every set~$\mathcal S$ of rational terms and every $\Omega\subseteq G$, $\abs G\,\E\bigl[\abs{\mathsf X_{\mathcal S}(\mathbf g)-\mathsf X^\flat_{\mathcal S}(\mathbf g)}^2;\,\mathbf g\in\Omega\bigr]\le b^{-30}n_B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) An element of~$S_v$ moves $\gamma_v^{-1}y_v$ into the $\norm\cdot_{\op}$-ball of radius~$R_{\mathrm{cut}}$ and acts on $(f_0,\dots,f_\varrho)$ by an upper unitriangular matrix. Round this matrix column by column with the Eichler transformations that add $p_0p_1Nt\,f_\alpha$ to~$f_{\alpha'}$ ($\alpha<\alpha'$, $t\in\calO_E$). As every point of~$E_\infty$ is within $b^2$ of~$\calO_E$ (Lemma~\ref{lem:gau-covering}(2)), this gives $\norm{y_v^{-1}\gamma_vf_\alpha}\le h_0(1+p_0p_1Nb^2)R_{\mathrm{cut}}\le\mathsf B_*$. Representatives of distinct cosets are $(N\mathsf B_*)^{-1}$-separated, as small integral pairings $(f_{\alpha'},(\gamma^{-1}\gamma'-1)f_\alpha)$ vanish (Lemma~\ref{lem:tr-marked}(1)). So balls of radius $(2N\mathsf B_*)^{-1}$ about them are disjoint events for a uniform point of a ball of radius $\mathsf B_*+(2N\mathsf B_*)^{-1}$, which gives the count. (2) By Proposition~\ref{prop:tr-bessel}(3),(4), $\mathfrak b_v$ and~$\mathfrak b^\flat_v$ differ only where they are at most $b^{-3r^3n_F}$ times their common majorant~$\mathfrak h_v$. With the bounds for~$\mathfrak h_v$ given there and~(1), $\sum_c\norm{A_{\mathcal S}-A^\flat_{\mathcal S}}_{\HS}(c,g,c')\le2\nu n_{\mathrm{pack}}d_{\mathrm c}b^{-r^3n_F}\le\nu b^{-k^3n_F}/2$. Summing squares over~$g$, where $\abs G\le b^{23n_Fr^2}$, and over~$c'$ gives~(2).
\end{proof}

\begin{lemma}[Counting]\label{lem:mom-counting}
\begin{enumerate}
\item Let $0\le n'\le k$, let $\mathbf c\in\mathcal C$ be a uniformly distributed class, and sum over the subspaces $\mathcal{X}'\subseteq\mathcal{X}_0$ of codimension~$n'$, with the definite metric. Then $\E\sum_{\mathcal{X}'}\mathrm{cv}(\Lambda'_{\mathbf c}\cap\mathcal{X}')^{-(k+1)}\le N^{-kn_F}\Upsilon^{n'+1}$.
\item Fix~$c'$, a level~$j$, the right $\bar S_B$-coset of~$g$, and a subspace $\mathcal{X}'\subseteq\mathcal{X}_0$ of codimension at most~$n'$, and retain one term $(c,\gamma)$ with $\gamma\in\Gamma_\infty(c',g,c)$ in each double coset $U^0_{c'}\gamma U^0_c$. If $n_\gamma$ is a positive integer divisible by $[\mathfrak M_\gamma(\mathcal{X}'):\mathfrak M_\gamma(\mathcal{X}')\cap p_0p_1\mathsf R_\gamma^*\widehat\calO_E^{\,\varrho}]$, then $\sum_{(c,\gamma)}n_\gamma^{-k}\le b^{Ch_0^6(n'+1)n_F}$, also over every subfamily.
\item For relevant $\gamma,\gamma'\in\Gamma_\infty(c',g,c)$ of the same level, put $\mathsf M_0=\abs{\bar S_B}\abs{\mathcal C}N^{-kn_F}$ and $\mathrm w(\gamma,\gamma')=\mathrm{cv}(\Lambda'_{c'}\cap\mathcal{X}^\circ)^{-(k+1)}/(\mathsf M_0(2\Upsilon^2)^{c_\circ}((p_0p_1)^{2n_Fj_\wedge}\mathrm{ind}_\gamma)^k\mathrm{sat}_{\gamma'}^{\,k})$. The sum of $\mathrm w(\gamma,\gamma')$ over all such pairs and all $(c,g,c')$ is at most $2\Upsilon^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\Lambda$ be a unimodular lattice. Minkowski's second theorem~\cite[Chapter~VIII]{Cassels1959} for $\Lambda\cap\mathcal{X}'^\perp$, which has the same covolume as $\Lambda\cap\mathcal{X}'$, and packing give $\sum_{\mathcal{X}'}\mathrm{cv}(\Lambda\cap\mathcal{X}')^{-(k+1)}\le x^{O(n_Fkn')}$ (Lemma~\ref{lem:sizes}(2),(3)). Given the lattice~$\Lambda$ of~$\mathbf c$, consider its residue forms at the $n_F$ places in~$\Sigma_N$, with common kernel $\Lambda'_{\mathbf c}$ (Definition~\ref{def:nor-levels}). They are independent and uniformly distributed among the nonzero forms, as the isometries of~$\Lambda$ permute the level structures freely (Lemma~\ref{lem:tr-marked}(1)). Such a form vanishes on the reduction of $\Lambda\cap\mathcal{X}'$, of dimension $k-n'$, with probability $(N^{n'}-1)/(N^k-1)\le N^{n'-k}$ (Lemma~\ref{lem:dict-overlap}(1)), and otherwise it imposes index~$N$. So the conditional mean of $\mathrm{cv}(\Lambda'_{\mathbf c}\cap\mathcal{X}')^{-(k+1)}$ is at most $(2N^{n'-k})^{n_F}\mathrm{cv}(\Lambda\cap\mathcal{X}')^{-(k+1)}$. Finally, $2^{n_F}N^{n'n_F}x^{O(n_Fkn')}\le\Upsilon^{n'+1}$.

(2) The entries of $\mathsf Z(\gamma)$ are integers of modulus at most $b^{5h_0^2}$, so at most $b^{Ch_0^4n_F}$ matrices occur. Fix one of them, and let $\mathsf R$ be its first $\varrho$ rows and $\mathsf Y$ its first $j$ rows completed by identity rows. The pairings of the middle coordinates of the images of $(f_0,\dots,f_\varrho)$, taken modulo $p_0p_1(\mathsf R^*\widehat\calO_E^{\,\varrho}+\mathsf Y^*\widehat\calO_E^{\,h_0})$ and modulo $p_0^{h_0^4}p_0p_1\abs{\det\mathsf Y}^2$, take at most $b^{Ch_0^6(n'+1)n_F}$ values, up to a factor absorbed by~$n_\gamma^{-k}$. Terms with equal values lie in one double coset, as Eichler transformations in~$U^0_{c'}$ identify these tuples of images and the vectors in the flag intersections, of size below $p_0^{h_0^4}/2$, kill the remaining difference (Lemma~\ref{lem:tr-marked}(1)).

(3) For fixed $c'$, $\mathcal{X}^\circ$, $\gamma$ and $\eta\in\Lambda'_{c'}\cap\mathcal{X}^\circ\cap(\mathrm{pr}_{\mathcal{X}_0}\gamma\mathsf F_\varrho)^\perp$, a space of codimension at most $c_\circ+h_0$, $(\gamma'\gamma^{-1}-1)\eta$ lies in $\mathcal{X}_{\mathrm{iso}}+\gamma'\mathcal{X}_{\mathrm{iso}}$ (uniqueness in the common Lagrangian) and in $p_0p_1$ times the lattice (Lemma~\ref{lem:mom-overlap}). Consequently, the pairings of these~$\eta$ with the vectors~$\gamma'f_\alpha$ modulo $p_0p_1\mathsf R_{\gamma'}^*\widehat\calO_E^{\,\varrho}$ embed into a quotient of order dividing~$\mathrm{sat}_{\gamma'}$, and~(2) bounds the sum over~$\gamma'$ by $b^{Ch_0^6(c_\circ+h_0+1)n_F}$. Then~(2) at codimension~$c_\circ$ bounds the sum over~$\gamma$, whose index divides $(p_0p_1)^{2n_Fj_\wedge}\mathrm{ind}_\gamma$, there are $\abs{\bar S_B}$ right factors, and~(1) bounds the sum over $(c',\mathcal{X}^\circ)$. Altogether, codimension~$c_\circ$ contributes at most $2^{-c_\circ}\Upsilon^{1-c_\circ}b^{Ch_0^6(2c_\circ+h_0+2)n_F}\le2^{-c_\circ}\Upsilon^2$, as $h_0^6=o(k)$.
\end{proof}

\subsection{The amplitude of one double coset}\label{subsec:mom-amplitude}

Lemma~\ref{lem:mom-amplitude} bounds the amplitude of a double coset of rational terms and, through it, the standard deviation of the sum over regular terms with fixed Lagrangian. Fix $g$, $c$, $c'$, and let $\mathcal D=U^0_{c'}\gamma U^0_c$ be a double coset in $\Gamma(c',g,c)$. The part $\nu^{-1}\inner{Z_c}{\overline{A^\flat_{\mathcal D}}Z'_{c'}}$ of the truncated pairing from~$\mathcal D$ has standard deviation at most $\nu^{-1}\sum_{\gamma_1\in\mathcal D}\mathcal A(c,c',\gamma_1)$. Here $\mathcal A(c,c',\gamma_1)$ is the integral, against the cutoff weights, of the norm of the tensor of the truncated Bessel vectors at $y$ and~$\gamma_1^{-1}y$. By~(P) of Section~\ref{subsec:tr-unfolding}, if $\norm{y_v}_B<R_{\mathrm{cut}}$ for all~$v$ and $\varkappa_c(uy)\ne0$ for some $u\in U^0_c$, then $\norm{y_v^{-1}f_\alpha}\le\mathsf B_*$. At $y$ and~$\gamma_1^{-1}y$, where the integrand of $\mathcal A(c,c',\gamma_1)$ is nonzero, these inequalities give $\gamma_1\in\Gamma_\infty(c',g,c)$ with this~$y$. Its inverse satisfies the same archimedean bounds with $\gamma_1^{-1}y$ in place of~$y$. Thus only terms in~$\Gamma_\infty(c',g,c)$ can contribute.

\begin{lemma}[One double coset]\label{lem:mom-amplitude}
\begin{enumerate}
\item For $\gamma\in\Gamma(c',g,c)$ of level~$j$,
\begin{equation*}
 \sum_{\gamma_1\in U^0_{c'}\gamma U^0_c}\mathcal A(c,c',\gamma_1)\le\nu d_{\mathrm c}\,\Upsilon^2\,(b^4p_0p_1)^{-j_\wedge kn_F}\Bigl(\frac{\mathrm{ri}_\gamma\mathrm{ri}_{\gamma^{-1}}}{\mathsf d_j(\gamma)}\Bigr)^{(k+1)/2}\,.
\end{equation*}
\item Let $\mathfrak L$ be a fiber of $\gamma\mapsto\mathfrak L_\gamma$ on the regular elements of $\Gamma(c',g,c)$. For $\gamma$ in this fiber put
\begin{equation*}
 \mathfrak B_\gamma=\Upsilon^2\bigl(\mathcal M/(\mathsf M_0(p_0p_1)^{2\varrho kn_F}\mathsf G_\gamma^{\,k+1})\bigr)^{1/2}\,.
\end{equation*}
The standard deviation $(\E\abs{\mathsf X^\flat_{\mathfrak L}(g)}^2)^{1/2}$ is at most the sum of the~$\mathfrak B_\gamma$ over the representatives $\gamma\in\Gamma_\infty(c',g,c)$ of the double cosets $U^0_{c'}\gamma U^0_c$ in~$\mathfrak L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At~$v$, with $\mathsf Q$ the matrix of the vectors adapted to the flag, the Hermitian involution~$\mathsf I_v$ of the rescaled basis and $\mathsf Q_-=(1-\mathsf I_v)\mathsf Q$, let $\mathsf q(y)=\abs{\det(\mathsf Q_-^*y^{-1}\mathsf Q)}$ and $\mathsf U_y=(\mathsf Q_-^*y^{-1}\mathsf Q)^{-1}\mathsf Q_-^*y^{-1}$, so that $\mathsf q(\gamma_1^{-1}y)/\mathsf q(y)=\abs{\det(\mathsf U_y\gamma_1\mathsf Q)}$. By the Schur test with the weights~$\mathsf q^{k+h_0}$, it suffices to bound the integrals of $(\mathsf q(y)/\mathsf q(\gamma_1^{\pm1}y))^{k+h_0}$. Let $\mathsf Z_{(j)}$ be the leading $j\times j$ block of $\mathsf Q^*\mathsf I_v\gamma_1\mathsf Q$, $\mathsf Q_j$ the first $j$ columns of~$\mathsf Q$, $\mathsf p=\mathsf Q^*\mathsf I_v\gamma_1\mathsf Q_j\mathsf Z_{(j)}^{-1}$ and $\mathsf M=\mathsf p^*\mathsf U_y\gamma_1\mathsf Q_j\mathsf Z_{(j)}^{-1}$. Sylvester's identity and the spanning vectors of Proposition~\ref{prop:tr-orbits}(2) in $\mathsf F_a\cap\gamma_1\mathsf F_a$ for $j\le a\le\varrho$ give $\abs{\det(\mathsf U_y\gamma_1\mathsf Q)}=\abs{\det\mathsf Z_{(j)}}\abs{\det\mathsf M}$. We use the bound $\abs{\det\mathsf M}^{-1}\le(2R_{\mathrm{cut}}^2)^j\E e^{-\abs{\mathsf W\mathbf Z_0}^2}$ for a standard Gaussian vector~$\mathbf Z_0$ of~$\C^j$ and the $\mathcal{X}_0$-block~$\mathsf W$ of $R_{\mathrm{cut}}(\mathsf I_v\gamma_1\mathsf Q_j\mathsf Z_{(j)}^{-1}-\mathsf U_y^*\mathsf p)\mathsf n_y^*$, where $\mathsf n_y$ is the unitriangular matrix by which some $\mathsf s_y\in S_v$ with $\norm{\mathsf s_yy}_{\op}\le R_{\mathrm{cut}}$ acts on the first $j$ columns of~$\mathsf Q$. Such an element exists where the truncated Bessel vector is nonzero. Indeed, expanding the form on the columns of that matrix, which $\mathsf Q^*$ annihilates, bounds the Hermitian part~$\mathsf H$ of $\mathsf A=-R_{\mathrm{cut}}^2\mathsf n_y\mathsf M\mathsf n_y^*$ below by $\frac12(\mathsf W^*\mathsf W+1_j)$, the term~$1_j$ because $R_{\mathrm{cut}}^{-1}(\mathsf s_yy)^{-1}\mathsf Q_j$ is a right inverse of $R_{\mathrm{cut}}\mathsf n_y\mathsf p^*\mathsf U_yy$ of operator norm at most one. Moreover, $\E e^{-\mathbf Z_0^*(\mathsf B-1)\mathbf Z_0}=(\det\mathsf B)^{-1}$ if $\mathsf B$ has Hermitian part $\mathsf H_{\mathsf B}>0$ (by the law of $\mathsf H_{\mathsf B}^{-1/2}\mathbf Z_0$, unitary invariance and Lemma~\ref{lem:gau-moments}(4)), so $\abs{\det\mathsf A}^{-1}\le\E e^{-\mathbf Z_0^*(\mathsf H-1)\mathbf Z_0}\le2^j\E e^{-\abs{\mathsf W\mathbf Z_0}^2}$. Shifting the positive block of~$\gamma_1$ by $\mathsf C\,\diag(\pi p_0p_1/(bs_{v\alpha}))_{\alpha<j_\wedge}$ times the first $j_\wedge$ dual rows, $\mathsf C\in\C^{k\times j_\wedge}$, adds $\mathsf C\mathsf V$ to~$\mathsf W$, $\mathsf V$ of rank~$j_\wedge$. As $(\E e^{-\abs{\mathsf W\mathbf Z_0}^2})^{k+h_0}=\E e^{-\sum_i\abs{\mathsf W\mathbf Z_i}^2}$ for independent copies~$\mathbf Z_i$ ($i\le k+h_0$), Gaussian integration over the rows of~$\mathsf C$ bounds its integral by $\pi^{kj_\wedge}\E\det(\sum_i\mathsf V\mathbf Z_i(\mathsf V\mathbf Z_i)^*)^{-k}\le(\pi^{j_\wedge}/j_\wedge!)^k\det(\mathsf V\mathsf V^*)^{-k}$, as the determinant over $\det(\mathsf V\mathsf V^*)$ is a Gram determinant of $j_\wedge$ independent standard Gaussian vectors of~$\C^{k+h_0}$, a product of independent gamma variables of shapes ${}\ge k+2$ (Lemmas~\ref{lem:dict-schur}(2), \ref{lem:gau-moments}(4)). The elements of $\mathcal D\cap\Gamma_\infty(c',g,c)$ have positive blocks differing by $p_0p_1\mathsf C$ times the first $j_\wedge$ rows of~$\mathsf R_\gamma$ with $\mathsf C$ integral, so they fill at most $\mathrm{ri}_\gamma^{k+1}$ classes of disjoint boxes of cutoff weight at most~$\Upsilon$ (Lemma~\ref{lem:mom-cut}(1)), and $\prod_v\abs{v(\mathsf D_j)}=\mathsf d_j^{1/2}N^{n_F(j-j_\wedge)}$, $l_{v\alpha}\ge1/N$, $N\le b^{30m}$, $p_0p_1\ge b^{20}$ and the factor $\nu d_{\mathrm c}$ of the cutoff integration yield~(1).

(2) If $\mathsf T_\gamma\le N^{n_F}\mathsf d_j$, then~(1) gives~$\mathfrak B_\gamma$, as $d_{\mathrm c}^2N^{n_F(k+1)}\mathsf M_0b^{-8\varrho kn_F}=d_{\mathrm c}N^{n_F}n_Bb^{-8\varrho kn_F}\le\Upsilon^{13}n_B\le\mathcal M$ (Lemma~\ref{lem:mom-scales}(1)). Otherwise, $\mathsf G_\gamma=\mathsf T_\gamma$, as $j=h_0$. The group $\Gamma_{U,c'}\times U^0_c$ acts freely on $\Gamma_{U,c'}\gamma U^0_c\supseteq\mathcal D$, and the sum over this set unfolds to one integral over the real group. In this integral the full vectors replace the truncated ones, with an error at most $\nu b^{-k^3n_F}/2$ (proof of Lemma~\ref{lem:mom-cut}(2)). Since the unfolded weight $\sum_{u\in U^0_c}\varkappa_c(uy)$ is left invariant under $U^0(F_v)H_0(F_v)$, equivariance lets us choose the local variables freely. We bound this integral by calculus on small cubes in the matrix of pairings~$\mathsf Z_v$ of~$\gamma$. Put $\Delta(\mathsf Z_v)=\abs{\det\mathsf Z_v}^2-\abs{\det(\mathsf Z_v)_{(\varrho)}}^2$, which equals $\abs{v(\disc\gamma)}\prod_{\alpha<h_0}l_{v\alpha}^2$, and $\mathsf S_v=\mathsf B_*^{9h_0}/\Delta(\mathsf Z_v)$, which is at least $\mathsf B_*^{3h_0}$ by the archimedean bounds. (i)~Near a Gram matrix~$\mathsf Z$, Haar measure on $U^0(F_v)\backslash\mathbf J_v$ is $O\,\Delta(\mathsf Z)^{k-1}\dd\mathsf Z$ times the uniform law of the direction of the last column in~$\mathcal{X}_0$ and the Haar measures of $U^0(F_v)$ and~$H_0(F_v)$. This follows from Witt's theorem~\cite{Scharlau1985} and a change of variables in which the powers of $\abs{\det\mathsf Z}$ cancel ($h_0=\varrho+1$) and the constant is $2(\abs{\U(k)}/\abs{\U(r)})\pi^k/(k-1)!=O$ (Lemma~\ref{lem:tr-measures}(1)). (ii)~A section of the orbit map has derivatives of order at most $2h_0^2+1$ bounded by $\mathsf S_v^{Ch_0^3}$ on cubes of side $\mathsf S_v^{-100h_0}$~\eqref{eq:gau-polydisc}. (iii)~The contributing points, where $\norm{y_v^{-1}f_\alpha}\le\mathsf B_*$ as shown above, lie in a tube over a box $\mathcal Z\subset U^0(F_v)$ on which $\int\norm{\mathfrak b_v}^2\le\vol(\mathcal Z)\mathsf S_v^{Ch_0^3}d_v$. (iv)~Let $\mathsf E$ be a word of length $l\le2h_0^2+1$ in the elementary matrices of the rescaled basis. Then $R(\mathsf E)\mathfrak b_v$ is continuous. Let $\Psi_v=\inner{Z_v}{\mathfrak b_v}$ be the Gaussian field of the Bessel vector, with $Z_v$ standard Gaussian, and let $R$ be as in Lemma~\ref{lem:orb-formal-degree}. For bounded measurable~$\phi$ of compact support,
\begin{equation}\label{eq:mom-derivatives}
 \int_{U(F_v)\backslash\mathbf J_v}\E\Bigl\lvert\int_{\mathbf J_v}\phi(y')\,(R(\mathsf E)\Psi_v)(yy')\,\dd y'\Bigr\rvert^2\dd y\le b^{10l}\,\frac{d_v}{\deg_v}\int_{\mathbf J_v}\abs\phi^2\,.
\end{equation}
For (iv), Lemma~\ref{lem:gau-moments}(1) identifies the left-hand side of~\eqref{eq:mom-derivatives} as $\norm{R(\phi)R(\mathsf E)\mathfrak b_v}_2^2$. Schur orthogonality (Lemma~\ref{lem:orb-schur}, Proposition~\ref{prop:tr-bessel}(2)) makes $\mathfrak b_v=\Phi\zeta$ ($\zeta$, $\pi$ as in Section~\ref{subsec:tr-bessel}) for an intertwiner~$\Phi$ from $\pi$ to~$R$ multiplying norms by~$d_v^{1/2}$~\cite{Folland1995}, so $R(\mathsf E)\mathfrak b_v=\Phi\,\mathrm d\pi(\mathsf E)\zeta$ is continuous (by Sobolev's lemma, as $\zeta$ is smooth), the left-hand side is at most $d_v\deg_v^{-1}\norm\phi_2^2\norm{\mathrm d\pi(\mathsf E)\zeta}^2$ (Lemma~\ref{lem:tr-good}(3)), and $\norm{\mathrm d\pi(\mathsf E)\zeta}\le b^{5l}$ by the Casimir scalar~\cite[Theorem~14.1(ii),(iii)]{EtingofLieGroups} and~\eqref{eq:tr-hc-bound} on the types reached from the lowest one, of highest weight $p_v+\rho_n-\rho_c$~\cite[p.~113]{KnappMinimal1983}.

With (i) to~(iv), the fundamental theorem of calculus on the cubes bounds the square of the integral, at a joint choice of the local variables, by $\prod_v\mathsf S_v^{Ch_0^3}d_v^2/(O(\Delta(\mathsf Z_v)/2)^{k-1}\deg_v)$. As $\disc\gamma$ is a nonzero algebraic integer, $\mathsf T_\gamma\ge1$ and $\prod_v\mathsf S_v\le b^{19h_0^3n_F}/\mathsf T_\gamma$. By~\eqref{eq:mom-mass}, the quotient of this bound by $(\nu\mathfrak B_\gamma)^2$ is at most $b^{Ch_0^6n_F}2^{kn_F}N^{-kn_F}(p_0p_1)^{2\varrho kn_F}\prod_{v,\alpha}l_{v\alpha}^{2(1+2(\varrho-\alpha))}/(Q_UC_{\mathrm S}c_E^{\,h_0}\Upsilon^4)\le\frac14$, as $(p_0p_1)^{2\varrho kn_F}\le Q_U$, $l_{v\alpha}\le b^{46h_0}$, $N^{-kn_F}/(C_{\mathrm S}c_E^{\,h_0})\le k^{kn_F}(\mathrm{rd}_E/2)^{(k+h_0)n_F}$ and $\Upsilon^4=b^{kn_F}$. Finally, $\mathfrak B_\gamma\ge b^{-k^3n_F}$ absorbs the truncation error. As $\mathsf T_\gamma$ and~$\mathsf d_j$ are invariant under~$U$ on both sides, the fiber~$\mathfrak L$ is partitioned into the double cosets of the first case and the sets $\Gamma_{U,c'}\gamma U^0_c$ of the second. Minkowski's inequality gives~(2).
\end{proof}

\subsection{Second moments of the remaining terms}\label{subsec:mom-offmain}

Lemma~\ref{lem:mom-off-main} bounds the covariances between sums over distinct fibers of $\gamma\mapsto\mathfrak L_\gamma$ and the scaled second moments of the terms off the main term, using~\eqref{eq:mom-pair} and Lemma~\ref{lem:mom-counting}. For $p\in\{p_0,p_1\}$, let $\Omega_{(p)}$ be the set of $g\in G$ whose components at the places over~$p$ lie in the reduction of~$S_B$, and let $\mathcal S_B^c$ be the set of rational terms outside~$S_B(F)$.

\begin{lemma}[Second moments off the main term]\label{lem:mom-off-main}
Let $\Omega\subseteq G$.
\begin{enumerate}
\item Consider a set of regular terms stable under $U(F)$ on both sides. The sum of the absolute covariances $\abs{\E[\mathsf X^\flat_{\mathfrak L}(g)\overline{\mathsf X^\flat_{\mathfrak L'}(g)}]}$ over $g\in\Omega$, over the pairs $(c,c')$ and over the pairs of distinct fibers $\mathfrak L,\mathfrak L'$ of $\gamma\mapsto\mathfrak L_\gamma$ on the given regular terms in $\Gamma(c',g,c)$ is at most $4\Upsilon^{-10}n_B$.
\item If every $g\in\Omega$ fixes nonzero vectors in the span of the reductions of the~$f_a$ at places in~$\Sigma_{01}\cup\bar\Sigma_{01}$ whose residue norms multiply to at least $q_*\ge1$, then $\abs G\,\E\bigl[\sum_{c,c'}\sum_{\mathfrak L}\abs{\mathsf X^\flat_{\mathfrak L}(\mathbf g)}^2;\,\mathbf g\in\Omega\bigr]\le4\Upsilon^8\mathcal M/q_*^{\,k}$.
\item For a set~$\mathcal S_0$ of terms of zero discriminant stable under $U(F)$ on both sides, $\mathcal E_{\mathcal S_0}(\Omega)\le b^{-20}\Upsilon^{20}n_B$, and $\mathcal E_{\mathcal S_0}(\Omega)\le3b^{-30}n_B$ if moreover $\mathcal S_0\subseteq\mathcal S_B^c$ and $\Omega\subseteq\Omega_{(p)}$.
\item For $p\in\{p_0,p_1\}$, the scaled second moment satisfies $\mathcal E_{\mathcal S_B^c}(\Omega_{(p)})\le b^{-12}n_B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Cauchy--Schwarz and Lemma~\ref{lem:mom-amplitude}(2), a covariance is at most $\sum\mathfrak B_\gamma\mathfrak B_{\gamma'}$ over the representatives $\gamma\in\mathfrak L$ and $\gamma'\in\mathfrak L'$ that lie in $\Gamma_\infty(c',g,c)$. Here $\mathsf i\ge1$, $c_\circ\le\mathsf i+1$ and $q'_{\mathrm{fix}}=1$ (Lemma~\ref{lem:mom-links}(4), $j=h_0$). So~\eqref{eq:mom-pair}, paired with AM-GM, bounds $\mathfrak B_\gamma\mathfrak B_{\gamma'}$ by $\Upsilon^4\mathcal M$ times $(2\Upsilon^2)^{c_\circ}(2/(p_0p_1))^{n_F\mathsf i(k+1)}$ times $(\mathrm w(\gamma,\gamma')+\mathrm w(\gamma',\gamma))/2$. As $2\Upsilon^2(2/(p_0p_1))^{n_F(k+1)}\le1$, the middle factor is at most $4\Upsilon^4(b/(p_0p_1))^{kn_F}$. Lemmas~\ref{lem:mom-counting}(3) and~\ref{lem:mom-scales}(1) then bound the total by $8\Upsilon^{10}(b/(p_0p_1))^{kn_F}\mathcal M\le4\Upsilon^{-10}n_B$. (2) The same computation within one fiber ($\mathsf i=0$, $c_\circ\le1$, $q'_{\mathrm{fix}}\ge q_*$) gives $4\Upsilon^8\mathcal Mq_*^{-(k+1)}$. (3) Here $\mathsf T_\gamma=0$, so Lemma~\ref{lem:mom-amplitude}(1), $d_{\mathrm c}N^{n_F}\le\Upsilon^{13}$ and $b^{-8jkn_F}=\Upsilon^{-32j}$ bound the standard deviation of the part of a double coset of level~$j$ by $\Upsilon^2(\Upsilon^{13-32j}n_B/(\mathsf M_0(p_0p_1)^{2jkn_F}\mathsf G_\gamma^{k+1}))^{1/2}$. The argument of~(1), with $c_\circ\le\mathsf i$, then bounds the scaled second moment of the truncation at level~$j$ by $2\Upsilon^{19-32j}n_B$. Minkowski's inequality over the levels and Lemma~\ref{lem:mom-cut}(2) give the first bound. In the second case, a term of level zero multiplies~$f_0$ by a scalar~$\zeta$ of modulus one at every~$v$ (Proposition~\ref{prop:tr-orbits}(2)). This scalar is a unit, as both class lattices contain~$f_0$ primitively, hence a root of unity~\cite[Ch.~I, \S7]{Neukirch1999} in $\mu_{N_1}$ (Lemma~\ref{lem:tr-marked}(3)). It is congruent to~$1$ above $p\nmid N_1$, where the term reduces into the Bessel subgroup and so fixes~$f_0$. The mean of~$\zeta^{\mathbf u}$, for $\mathbf u$ uniform modulo the order of~$\zeta$, is then congruent to~$1$. So it is nonzero, and $\zeta=1$ (Lemma~\ref{lem:dict-phase}(1)). Then the term lies in~$S_B(F)$, so only levels $j\ge1$ occur, which gives $3b^{-30}n_B$. (4) An integral element of the Bessel subgroup fixes~$f_0$ at both places of each conjugate pair over~$p$. So~(2) with $q_*=p^{2n_F}$ bounds the Lagrangian parts by $4\Upsilon^8\mathcal Mp^{-2kn_F}\le2b^{-3kn_F}n_B$ (Lemma~\ref{lem:mom-scales}(1), $p_0p_1\le bp^2$). Minkowski's inequality with~(1), (3) and Lemma~\ref{lem:mom-cut}(2) concludes.
\end{proof}

\subsection{Identity and discarded types}\label{subsec:mom-identity}

Proposition~\ref{prop:mom-identity} compares $\inner{PZ}{Pv_i}$ with $\inner{Z}{v_i}$ and bounds the Gaussian mass of the discarded types, using Lemma~\ref{lem:mom-off-main}(4). The terms outside the Bessel subgroup give the \textbf{off-Bessel part} $\mathsf X^{\mathrm{off}}=\mathsf X_{\mathcal S_B^c}$. For $p\in\{p_0,p_1\}$ let $G_{(p)}=\prod_{w\in\Sigma_{01},\,w\mid p}\GL_r(k_w)\subseteq G$, where $k_w$ is the residue field at~$w$. Let $\xi_{(p)}=1-e(p)\in\C[G_{(p)}]$ be the central idempotent of the types discarded at~$p$ (Lemma~\ref{lem:tr-discarded}).

\begin{proposition}[Identity and discarded types]\label{prop:mom-identity}
For all sufficiently large~$x$,
\begin{equation*}
 \sum_{i=1}^{n_0}\bigl(\E\abs{\inner{PZ}{Pv_i}-\inner{Z}{v_i}}^2\bigr)^{1/2}\le b^{-6}n_0\,,\qquad\E\norm{(1-e)PZ}^2\le2(b^{-4}+b^{-6})\,n_0\,.
\end{equation*}
\end{proposition}

\begin{proof}
Let $A^{\mathrm{off}}(g)$ be the matrix with blocks $A_{\mathcal S_B^c}(c,g,c')/\nu$, so that $\mathsf X^{\mathrm{off}}(g)=\inner{Z}{\overline{A^{\mathrm{off}}(g)}Z'}$. Right translation by~$\bar S_B$ multiplies $A^{\mathrm{off}}(g)$ on the right by a unitary matrix, and the law of~$Z'$ is unitarily invariant. So $\mathsf X^{\mathrm{off}}$ has one law on $\bar S_B\subseteq\Omega_{(p)}$, and Lemma~\ref{lem:mom-off-main}(4) gives $\E\abs{\mathsf X^{\mathrm{off}}(1)}^2\le b^{-12}n_0$. By Proposition~\ref{prop:tr-unfolding}(3), $\mathsf X^{\mathrm{off}}(1)=\inner{Z}{(P^*P-1)Z'}$, whose mean square is $\sum_i\E\abs{\inner{PZ}{Pv_i}-\inner{Z}{v_i}}^2$ (Lemma~\ref{lem:gau-moments}(1)). The Cauchy--Schwarz inequality gives the first bound. Likewise $\sum_i\norm{(\xi*A^{\mathrm{off}})(1)v_i}\le b^{-6}n_0$ for a central idempotent $\xi\in\C[G_{(p)}]$. Indeed, $\xi*A^{\mathrm{off}}$ is an orthogonal projection of~$A^{\mathrm{off}}$, of constant norm on~$\bar S_B$, and on~$\bar S_B$ it involves only $\Omega_{(p')}$ for the other prime $p'\in\{p_0,p_1\}$.

Next, $\E\norm{(1-e)PZ}^2\le\sum_p\tr(P^*\rho(\xi_{(p)})P)$ (Lemma~\ref{lem:gau-moments}(2)). Each trace is a complementary trace plus a Bessel trace. The complementary trace is $\tr(\xi_{(p)}*A^{\mathrm{off}})(1)$ up to conjugation, and so at most $b^{-6}n_0$. The Bessel trace is $\sum_{g'\in G_{(p)}}\xi_{(p)}(g')\sum_{c,i}A^{S_B}_{(c,i),(c,i)}(g'^{-1})/\nu$, the contribution of the terms in~$S_B(F)$. As $g'$ is trivial at the places in~$\Sigma_{01}$ above the other prime~$p'$, Proposition~\ref{prop:tr-unfolding}(3) gives $\sum_iA^{S_B}_{(c,i),(c,i)}(g'^{-1})=\nu d_{\mathrm c}\chi_{\bar U}(g')$ if $g'\in\bar U$ and~$0$ otherwise, for every class~$c$. By centrality, the Bessel trace is therefore $n_0\sum_{g'}\xi_{(p)}(g')f_{\mathrm{cl}}(g')$ up to inversion, where $f_{\mathrm{cl}}(g')$ is the mean of~$\chi_{\bar U}$, extended by zero, at $\mathbf hg'\mathbf h^{-1}$ for $\mathbf h$ uniformly distributed in~$G_{(p)}$. As $\sum_{g'}\abs{\xi_{(p)}(g')}^2=\xi_{(p)}(1)\le b^{-8}/2$ (Lemma~\ref{lem:tr-discarded}), Cauchy--Schwarz bounds it by $b^{-4}n_0$ once $\sum_{g'}\abs{f_{\mathrm{cl}}(g')}^2\le2$. By independence of the components of~$\mathbf h$ at the $n_F$ places $w\mid p$, and as $(1-2p^{-k-1})^{-n_F}\le2$ (Lemmas~\ref{lem:sizes}(2), \ref{lem:auxiliary-primes}(2)), it suffices that each local sum is at most $\prod_{l=k+1}^r(1-p^{-l})^{-1}$.

At~$w$, let $\bar U_w=1+\mathfrak u_w$ be the component of~$\bar U$, let $\mathfrak q_w$ be the annihilator of~$\mathfrak u_w$ for the trace pairing, and let $\beta$ be the matrix of the character. By Lemma~\ref{lem:dict-phase}(1), the Fourier transform of $L\mapsto f_{\mathrm{cl},w}(1+L)$ on $\mathrm M_r(k_w)$ is, at~$L'$, $\abs{\bar U_w}$ times the probability that $\mathbf h^{-1}L'\mathbf h\in\beta+\mathfrak q_w$ for $\mathbf h$ uniformly distributed in $\GL_r(k_w)$. This transform is therefore nonnegative with mean $f_{\mathrm{cl},w}(1)=1$. By the Plancherel formula, it suffices to bound it by $\prod_{l=k+1}^r(1-p^{-l})^{-1}$. On that event, the first column~$u_1$ of~$\mathbf h$ and the last row~$u_2$ of~$\mathbf h^{-1}$ satisfy $u_2L'^{\,i}u_1=0$ for $i<2\varrho$ and $u_2L'^{\,2\varrho}u_1\ne0$. So the vectors $L'^{\,i}u_1$ ($i\le2\varrho$) are linearly independent, and at most $p^{r-2\varrho-1}=p^k$ rows~$u_2$ occur for each~$u_1$ (Lemma~\ref{lem:dict-overlap}(1)). As each pair fixes~$\mathbf h$ up to $\bar U_w\rtimes\GL_k(k_w)$ (chain rule), the transform is at most $p^{r+k}\abs{\bar U_w}^2\abs{\GL_k(k_w)}/\abs{\GL_r(k_w)}=\prod_{l=k+1}^r(1-p^{-l})^{-1}$.
\end{proof}

\subsection{Proof of the sharp second moment bound}\label{subsec:mom-assembly}

\begin{proposition}[Sharp second moment]\label{prop:second-moment}
For all sufficiently large~$x$, with a threshold depending on $M$, $d$ and~$\eps$,
\begin{equation*}
 \abs G\,\E\abs{\inner{PZ}{\rho(\mathbf g)PZ'}}^2\le(1+4b^{-4})\,\mathcal M\,.
\end{equation*}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:tr-fixers} to~$\mathcal Q$, which is of positive type, with $Y_0=b^{-6k}$, $\delta_4=b^{-4}$ and $\mathcal B=(1+4b^{-4})\mathcal M$ (Section~\ref{subsec:tr-fixers}). Since $(1-b^{-4})(1+4b^{-4})\ge1+2b^{-4}$, it suffices to show $\mathcal Q(\Omega_I)=\abs G\,\E[\abs{\mathsf X(\mathbf g)}^2;\mathbf g\in\Omega_I]\le(1+2b^{-4})Y_0^{\abs I}\mathcal M$ for every $I\subseteq\Sigma_0$ and every choice of vectors and actions in Definition~\ref{def:tr-fixer}. Splitting off the terms of zero discriminant, Section~\ref{subsec:mom-decomposition} and Lemmas~\ref{lem:mom-cut}(2), \ref{lem:mom-off-main}(3) give $\mathcal Q(\Omega_I)^{1/2}\le\mathcal E^\flat_{\mathrm{reg}}(\Omega_I)^{1/2}+(b^{-30}n_B)^{1/2}+(b^{-20}\Upsilon^{20}n_B)^{1/2}$. The scaled second moment $\mathcal E^\flat_{\mathrm{reg}}(\Omega_I)$ of the regular terms is at most the sum of the variances and absolute covariances of the Lagrangian parts. If $I\ne\Sigma_0$, the sum of the variances is at most $(1+b^{-4})Y_0^{\abs I}\mathcal M$ (Proposition~\ref{prop:mom-coherent}). If $I=\Sigma_0$, it is at most $4\Upsilon^8\mathcal Mp_0^{-kn_F}\le4b^{-8kn_F}\mathcal M$ (Lemma~\ref{lem:mom-off-main}(2), $q_*=p_0^{n_F}$). The sum of the absolute covariances is at most $4\Upsilon^{-10}n_B$ (Lemma~\ref{lem:mom-off-main}(1)). As $Y_0^{\abs I}\mathcal M\ge b^{-6kn_F}\Upsilon^{44}n_B=\Upsilon^{20}n_B$ (Lemma~\ref{lem:mom-scales}(1)), $\mathcal Q(\Omega_I)/(Y_0^{\abs I}\mathcal M)\le(\sqrt{1+b^{-4}+4\Upsilon^{-30}}+b^{-15}+b^{-10})^2\le1+2b^{-4}$.
\end{proof}

\begin{proposition}[Selection of rows]\label{prop:selection}
For all sufficiently large~$x$, with a threshold depending on $M$, $d$ and~$\eps$, the space~$\mathcal{W}$ has positive dimension~$D$. For such~$x$, there is $G_0\subseteq G$ with $\abs{G_0}\,n_0\le5D\log(1+b^2)$ and $\dim\sum_{g\in G_0}e\rho(g)P(\mathcal{V}_{\mathrm{ram}})\ge(1-4b^{-2})D$.
\end{proposition}

\begin{proof}
Propositions~\ref{prop:second-moment} and~\ref{prop:mom-identity} give (H1) and~(H2) of Proposition~\ref{prop:tr-selection} with $C_0=4$. Indeed, by Lemma~\ref{lem:gau-moments}(1) the first bound of Proposition~\ref{prop:mom-identity} is $\sum_i\norm{(P^*P-1)v_i}\le b^{-6}n_0$, while $b^{-6}\le4b^{-4}$ and $2(b^{-4}+b^{-6})\le4b^{-4}$.
\end{proof}

\section{Divisibility of the normalized bridge moments}\label{sec:divisibility}

This section begins the proof of Proposition~\ref{prop:upper}. At each prime $p<x_1$ that does not split in~$K$, the joint moments of independent bridges on the torus $\C/\Lambda_{\mathrm{id}}$ that form the chain of theta lifts are divisible by~$p^{\mathcal G_p}$ up to a small loss (Proposition~\ref{prop:divisibility}). The divisibility comes from Frobenius on the formal group of $\C/\Lambda_{\mathrm{id}}$. At the primes in~$S_{\mathrm H}$ (Section~\ref{subsec:nor-gains}) we also apply Hecke operators to the columns. Each operator is a sum over cosets and thus equals the number of cosets times a mean at the exit edge of a star.

Let $t=\covol(\Lambda_{\mathrm{id}})/\pi$ for $\Lambda_{\mathrm{id}}=\Omega_0\calO_K$ (Section~\ref{subsec:nor-period}) and $W=W_t$ for planar Brownian motion. For a torsion point~$y$, under $\Prob(\cdot\mid W\in y+\Lambda_{\mathrm{id}})$ the variable~$W$ is the lifted endpoint of the bridge of duration~$t$ on $\C/\Lambda_{\mathrm{id}}$ from~$0$ to the class of~$y$ (Definition~\ref{def:torus-bridge}). By Lemma~\ref{lem:nor-winding}(2), the function $U_y\theta_{\mathrm{hp}}$ is the moment generating function of~$\overline W/t$, weighted as in that lemma and normalized by the closed bridge:
\begin{equation}\label{eq:div-generating}
 (U_y\theta_{\mathrm{hp}})(w)=\frac{p^{\Lambda_{\mathrm{id}}}_t(y)}{p^{\Lambda_{\mathrm{id}}}_t(0)}\cdot\frac{\E\bigl[\chi(W-y)\,e^{\pi i\im H(y,W)}\,e^{w\overline W/t}\bigm|W\in y+\Lambda_{\mathrm{id}}\bigr]}{\E\bigl[\chi(W)\bigm|W\in\Lambda_{\mathrm{id}}\bigr]}\qquad(w\in\C)\,,
\end{equation}
whose derivatives at~$0$ are the \textbf{normalized moments} of the bridge to~$y$, and those of products of such functions along linear forms are \textbf{joint moments}~\eqref{eq:div-joint}.

\paragraph{Conventions.} The contribution~$\mathfrak g_p$ at~$p$ in Lemma~\ref{lem:nor-gains} vanishes at split primes. For the $m$ lifts put $\mathcal G_p=m\,\mathfrak g_p$. Except in Lemmas~\ref{lem:div-elliptic}(1) and~\ref{lem:div-vacuum}, which hold at every prime, $p$ is a prime with $\chi_d(p)\ne1$, so $p\ge13$ (Section~\ref{subsec:dat-parameters}) and $p\nmid N_1$ (Lemma~\ref{lem:nor-frobenius}). Let $\iota\colon\C\to\overline\Q_p$ be an isomorphism, $v$ the valuation of~$\C_p$ with $v(p)=1$, $v_\iota=v\circ\iota$ and $O_\iota=\{z:v_\iota(z)\ge0\}$. For an algebraic modular form~$\phi$ on a definite space of the tower, $v_\iota(\phi)\ge c$ means that the coordinates in a basis of $V_\kappa(\Z)$~\eqref{eq:row-lattice} of the values of~$\phi$ at representatives integral above~$p$ have $v_\iota\ge c$ (the case $c=0$ is integrality, Definition~\ref{def:row-integral}). The $O_\iota$-module~$\mathcal{V}_\iota$ of columns with $v_\iota(\phi)\ge0$ is free of rank~$n_0$, the class stabilizers being trivial (Lemma~\ref{lem:tr-marked}(1)). We use the notation $S_{\mathrm H}$, $\mathsf{ord}_p$, $L_p$, $\mathcal C_p(\mathcal M)$ and~$\mathcal M_p$ of Section~\ref{subsec:nor-gains}. For $p<x_1$ we have $L_p\ge n_Fa\mathcal{L}^2/p>1$. For $\tau\in\mathcal{P}$, $\sigma_\tau$ is the chosen embedding of~$E$ at~$\tau$ (Sections~\ref{subsec:dat-field} and~\ref{subsec:row-tower}) and $\mathfrak l(\tau)$ the prime above~$p$ at which $\iota\circ\sigma_\tau$ is continuous. For $p\in S_{\mathrm H}$ the set of places chosen above~$p$ is $\Sigma_p=\{\mathfrak l(\tau):\tau\in\mathcal M_p\}$. Let $r_p=\lceil\log_pm\rceil$ and $j_p=\lceil2mn_Fa/p\rceil$.

\begin{proposition}[Divisibility]\label{prop:divisibility}
For all sufficiently large~$x$, with a threshold depending only on $M$, $d$ and~$\eps$, the following holds for every prime $p<x_1$ with $\chi_d(p)\ne1$, every isomorphism $\iota\colon\C\to\overline\Q_p$, every twist~$\vartheta$ of conductor prime to~$p$, every finitely supported~$\Psi$ satisfying~(G1)--(G5) for~$\vartheta$ (Definition~\ref{def:nor-good}) and every $\phi\in\mathcal{V}_\iota$.
\begin{enumerate}
\item If $p\notin S_{\mathrm H}$, then $v_\iota\bigl(\mathcal D_\vartheta(\Psi)\phi\bigr)\ge\mathcal G_p-2L_p$.
\item If $p\in S_{\mathrm H}$, then the operator $\widetilde{\mathbf T}_p$ of Definition~\ref{def:div-hecke} preserves~$\mathcal{V}_\iota$. In this case,
\begin{equation*}
 v_\iota\bigl(\mathcal D_\vartheta(\Psi)\,\widetilde{\mathbf T}_p^{\,m}\phi\bigr)\ge\mathcal G_p-2L_p\,,\qquad v_\iota\bigl(\mathcal D_\vartheta(\Psi)\,p^{j_p}\phi\bigr)\ge\mathcal G_p-L_p\,.
\end{equation*}
\item For every prime $p\ge x_1$, the exponent satisfies $\mathcal G_p=0$. The exponents also satisfy $2\sum_p\mathcal G_p\log p=m\sum_{\tau\in\mathcal{T}}A_\tau(a)+mk\sum_{\tau\in\mathcal{P}}A_\tau(w_\tau)$, where the sum is over all primes.
\end{enumerate}
\end{proposition}

Part~(3) follows from $\mathcal G_p=m\,\mathfrak g_p$ and Lemma~\ref{lem:nor-gains}(1),(2).

\subsection{The integral expansion of the generating function}\label{subsec:div-elliptic}

This subsection proves Lemma~\ref{lem:div-elliptic}, the integral expansion of the generating functions $U_y\theta_{\mathrm{hp}}$ at the torsion points~$y$, from the good model of Lemma~\ref{lem:nor-period}(1) and, at the nonsplit primes, the Lubin--Tate form of its formal group. Let $\theta_y=U_y\theta_{\mathrm{hp}}$, in the coordinate~$z$ of~$\omega_0$ (Section~\ref{subsec:nor-period}). Let $S_y=\theta_y/\theta_{\mathrm{hp}}$ be the ratio of the generating functions of the bridges to~$y$ and to~$0$, and for $0\ne\mu\in\calO_K$ let $R_\mu(z)=\theta_{\mathrm{hp}}(\bar\mu z)/\theta_{\mathrm{hp}}(z)^{\mu\bar\mu}$. The identity $\theta_y(z)=e^{(\bar yz-\abs y^2/2)/t}\theta_{\mathrm{hp}}(z-y)$ is a Cameron--Martin shift (Lemma~\ref{lem:nor-winding}(2)). For $ny\in\Lambda_{\mathrm{id}}$ it makes the ratios along the orbit of~$y$ telescope to the sign of the lattice point~$ny$, by the invariance of the closed bridge under lattice translations up to sign (Lemma~\ref{lem:nor-winding}(1)):
\begin{equation}\label{eq:div-orbit}
 \prod_{j=0}^{n-1}S_y(z-jy)=e^{(n\bar yz-n^2\abs y^2/2)/t}\,\frac{\theta_{\mathrm{hp}}(z-ny)}{\theta_{\mathrm{hp}}(z)}=\frac{(U_{ny}\theta_{\mathrm{hp}})(z)}{\theta_{\mathrm{hp}}(z)}=\chi(ny)\,,
\end{equation}
and likewise for every lattice~$\Lambda$ and $\theta_{\Lambda,z^*}$, with $t=\covol(\Lambda)/\pi$. Let $z_0=\Omega_0/2$, $\wp_0(z)=\wp(z+z_0)-\wp(z_0)$ for the Weierstrass function~$\wp$ of~$\Lambda_{\mathrm{id}}$, and $A=\theta_{\mathrm{hp}}''(0)$, the normalized moment of order two. Fix a finite extension~$L'$ of~$K'$ over which the good model of Lemma~\ref{lem:nor-period}(1) is defined, and let $O$ be the valuation ring of the completion of the maximal unramified extension of~$\iota(L')$, enlarged by~$\pi_p$ below when $\chi_d(p)\ne1$. A series, vector or matrix is \textbf{integral} if its coefficients lie in~$\calO_{\C_p}$.

\begin{lemma}[Integral expansion]\label{lem:div-elliptic}
\begin{enumerate}
\item Let $p$ be any prime, $2$ and the split primes included. Let $\iota$ be any isomorphism. The theta function satisfies $(\log\theta_{\mathrm{hp}})''=A-\wp_0$. The function $\wp_0$ is a power series over~$O$ in a parameter of the good model at the origin. For torsion points~$y$ of order prime to~$p$, the same holds for~$S_y$. If $p\ne d$, then $v(A)\ge0$. If $p=d$, then $v(A)\ge-\frac12$. If $p\ne d$, then for every $0\ne\mu\in\calO_K$ and every torsion point~$y$ with $\mu y=0$ the normalized moments $\bar\mu^n\partial^n(U_y\theta_{\mathrm{hp}})(0)$, $n\ge0$, of $z\mapsto(U_y\theta_{\mathrm{hp}})(\bar\mu z)$ are integral.
\item Let $\chi_d(p)\ne1$, $(\varpi_p,q_p)=(p,p^2)$ if $p$ is inert and $(\iota(\sqrt{-d}),d)$ if $p=d$, $\beta_p=v(\varpi_p)$, and $\pi_p^{q_p-1}=\varpi_p$. There are a parameter~$\xi$ of the formal group of the good model and $\mathfrak c\in O^\times$ with
\begin{equation}\label{eq:div-logarithm}
 z=\mathfrak c\sum_{j\ge0}\xi^{q_p^j}/\varpi_p^{\,j}\,,
\end{equation}
and $u_0,u_1,u_2$ with $v(u_i)\ge\frac1{p-1}-\beta_p$, $u_0=0$ for inert~$p$, such that for every torsion point~$y$ of order prime to~$p$ the generating function of the bridge to the class of~$y$ is
\begin{equation}\label{eq:div-expansion}
 (U_y\theta_{\mathrm{hp}})(\mathfrak c\pi_pX)=\Xi_y(X)\exp\bigl(u_1\psi(X)^{p+1}+u_2\psi(X)^{p+q_p}+u_0X^2\bigr)
\end{equation}
with $\Xi_y,\psi\in O[[X]]$, where $\xi=\pi_p\psi(X)$ when $z=\mathfrak c\pi_pX$. In particular, $\psi+\psi^{q_p}\equiv X\pmod{\varpi_p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The function $F=\log\theta_{\mathrm{hp}}$ is the cumulant generating function of the signed closed bridge, and $F''=A-\wp_0$ is the second logarithmic derivative of the $\sigma$-function, $\theta_{\mathrm{hp}}$ being even with simple zeros $z_0+\Lambda_{\mathrm{id}}$ (Lemma~\ref{lem:nor-winding}(1)). The invariance $U_l\theta_{\mathrm{hp}}=\chi(l)\theta_{\mathrm{hp}}$, $l\in\Lambda_{\mathrm{id}}$, gives the numerator and the denominator of~$R_\mu$ the same multipliers, as $\chi(\bar\mu l)=\chi(l)^{\mu\bar\mu}$ ($\chi(\Omega_0\lambda)=-1$ exactly when $\lambda\equiv1$ modulo $2\calO_K=\mathfrak p_2\bar{\mathfrak p}_2$). Hence $R_\mu$ is elliptic, with $R_\mu(0)=1$ and zeros at the~$w$ with $\bar\mu w=z_0$. Likewise, for a multiple~$n$ of the order of~$y$, $S_y^{\,n}$ is elliptic with divisor $n([z_0+y]-[z_0])$ ($U_lU_y=e^{2\pi i\im H(l,y)}U_yU_l$), and its translates by the multiples of~$y$ have product~$\pm1$ by~\eqref{eq:div-orbit}.

The point~$z_0$ does not reduce to the origin. For odd~$p$ this is~\cite[Ch.~VII, \S3]{Silverman2009}. For $p=2$ the reduction is ordinary (Section~\ref{subsec:nor-period}), and $z_0$ has nonzero components in $E_0[\mathfrak p_2]$ and $E_0[\bar{\mathfrak p}_2]$, one of which is the kernel of reduction on~$E_0[2]$. For a function over~$L'(y)$ with the divisor of~$S_y^{\,n}$ and vertical order zero, the product of its translates by the multiples of~$y$ is a unit. Therefore $S_y^{\,n}$ is such a function times a root of a unit, of vertical order zero and, if $p\nmid n$, defined over an extension of~$\iota(L')$ unramified above~$p$~\cite[Ch.~VII, \S\S4, 7]{Silverman2009}. The functions $\wp_0=z^2+O(z^3)$, $S_y^{\,n}$ and its $n$-th root~$S_y$ (for $p\nmid n$), $R_\mu$, and, over a finite extension of~$O$, $\theta_y(\bar\mu z)/\theta_{\mathrm{hp}}(z)^{\mu\bar\mu}=R_\mu(z-u)S_u(z)^{\mu\bar\mu}$ for $\mu y=0$ and $\bar\mu u=y$ have vertical order zero and no poles reducing to the origin. By the normality of the smooth model they lie in $O[[\xi]]$, which $\dd/\dd z$ preserves (Lemma~\ref{lem:nor-period}(1)).

Cumulants are homogeneous and add over independent summands. So $(\log R_\mu)''(0)=\bar\mu^2A-\mu\bar\mu A$ is the second cumulant of~$\overline{\mu W}/t$ minus that of a sum of $\mu\bar\mu$ independent copies of~$\overline W/t$, and it lies in~$O$. This gives the bounds for~$v(A)$: take $\mu\equiv0$ at the prime above a split~$p$ at which $\iota$ is continuous and $\mu\equiv1$ at the other, $\mu$ of residue outside~$\F_p$ at an inert~$p$, and $\mu=(1+\sqrt{-d})/2$ at~$d$. For $p\ne d$ all cumulants $F^{(n)}(0)$ are then integral, and so are the moments $\partial^n\theta_{\mathrm{hp}}(0)$, which are integral polynomials in them ($\theta_{\mathrm{hp}}'=F'\theta_{\mathrm{hp}}$). The same holds for the moments of $\theta_y(\bar\mu z)$, the generating function of the sum of $\mu\bar\mu$ independent closed bridges times the integral series $R_\mu(z-u)S_u(z)^{\mu\bar\mu}$.

(2) The endomorphisms make the formal group of the good model a formal $\calO_{K_p}$-module of height one, as $[\varpi_p]$ reduces to an isogeny of degree~$q_p$ killing the tangent space. Over~$O$ it is therefore, up to an isomorphism multiplying the differential by a unit, the Lubin--Tate module with logarithm $\sum_j\xi^{q_p^j}/\varpi_p^j$~\cite{LubinTate1965}, \cite{Drinfeld1974}, \cite[\S2.2]{Hazewinkel1978}. This gives~\eqref{eq:div-logarithm}, $[\zeta]\xi=\zeta\xi$ and $\zeta\bar\zeta=\zeta^{p+1}$ for $\zeta\in\mu_{q_p-1}$. Let $F_*$ be the part of~$F$, in~$\xi$, in the degrees $\equiv p+1\pmod{q_p-1}$. By~(1), $\log R_\mu=F([\bar\mu]\xi)-\mu\bar\mu F(\xi)$ is the logarithm of a series in $1+\xi O[[\xi]]$, and so is its limit $F(\zeta\xi)-\zeta^{p+1}F(\xi)$ as $\iota(\bar\mu)\to\zeta$. For a uniformly distributed $\boldsymbol\zeta\in\mu_{q_p-1}$ the mean of $\boldsymbol\zeta^{-p-1}(F(\boldsymbol\zeta\xi)-\boldsymbol\zeta^{p+1}F(\xi))$ is $F_*-F$, by the means of the characters $\boldsymbol\zeta^{n-p-1}$ (Lemma~\ref{lem:dict-phase}(1)). Since the weights $\zeta^{-p-1}/(q_p-1)$ lie in~$\Z_p$, the series $\exp(F-F_*)$ lies in $1+\xi O[[\xi]]$. Integrating $F''=A-\wp_0$ twice, with $v([\xi^{q_p^j-1}]\,\dd z/\dd\xi)=j\beta_p$, gives $v([\xi^n]H_1)\ge-v_p(n)+\min_{q_p^j<n}\{j\beta_p-v_p(n-q_p^j)\}$ for $H_1=(F-Az^2/2)(z(\xi))$. As $p\ge13$, after $\xi\mapsto\pi_p\xi$ the coefficients of~$F_*$ have valuation at least $\frac1{p-1}$, except in the degrees $p+1$ and $p+q_p$, where it is at least $\frac1{p-1}-\beta_p$. At~$d$ the coefficient $[\xi^2]H_1$ vanishes and $A(\mathfrak c\pi_pX)^2/2$ has valuation at least $\frac1{d-1}-\frac12$. Define~$\psi$ by $z(\pi_p\psi(X))=\mathfrak c\pi_pX$. By~\eqref{eq:div-logarithm}, $\psi+\psi^{q_p}+\varpi_p^{\,q_p-1}\psi^{q_p^2}+\dots=X$, so $\psi\in O[[X]]$. Hence $F_*=u_1\psi^{p+1}+u_2\psi^{p+q_p}+u_0X^2+F_1$ with $\exp(F_1)$ integral, as $v(j!)<j/(p-1)$, and $\Xi_y=S_y\exp(F-F_*+F_1)$ is integral by~(1).
\end{proof}

\subsection{Frobenius congruences}\label{subsec:div-frobenius}

This subsection considers products whose derivatives at~$0$ are joint moments~\eqref{eq:div-joint}. Lemma~\ref{lem:nor-frobenius} shows that the translates of the products along the Parseval frame formed by the~$\ell_c$, each repeated $N_1$ times, satisfy the conditions below. Let $\mathcal F_p$ be the set of odd $e\ge1$ if $p$ is inert and of all $e\ge0$ if $p=d$. For $e\ge1$, $e\in\mathcal F_p$ exactly when $\chi_d(p^e)\ne1$, and then $\frac12(1-\chi_d(p^e))=\beta_p$. Consider a product $\Theta(Z)=\prod_\nu(U_{y_\nu}\theta_{\mathrm{hp}})(\Lambda_\nu(Z))$ of variables $Z_{\tau,i}$, $\tau\in\mathcal{P}$, $i$ indexing a finite set of matrix entries. Here the~$y_\nu$ are finitely many torsion points of order prime to~$p$, and the~$\Lambda_\nu$ are linear forms over~$O$ such that, for each $e\in\mathcal F_p$ and some $u_e\in O$,
\begin{equation}\label{eq:div-frame}
 \sum_\nu\Lambda_\nu(Z)^{p^e}\Lambda_\nu(Z)\equiv u_e\sum_{\tau,i}Z_{\tau,i}^{p^e}Z_{-p^e\tau,i}\pmod{\varpi_p}\,.
\end{equation}
If $\Lambda_\nu(Z)=\sum_{\tau,i}\iota(\lambda_{\nu,\tau,i})Z_{\tau,i}$ with complex~$\lambda_{\nu,\tau,i}$, then $\Theta$ is the image under~$\iota$ of the entire function~$\Theta_\C$ with these coefficients. Let $W_\nu$ be the lifted endpoints of independent bridges of duration~$t$ on $\C/\Lambda_{\mathrm{id}}$ from~$0$ to the classes of the~$y_\nu$, with the weights $\phi_\nu=\chi(W_\nu-y_\nu)e^{\pi i\im H(y_\nu,W_\nu)}$ of~\eqref{eq:div-generating}. Put $V_{\tau,i}=\sum_\nu\lambda_{\nu,\tau,i}\overline{W_\nu}/t$. As the exponents in~\eqref{eq:div-generating} add up to $\sum_{\tau,i}Z_{\tau,i}V_{\tau,i}$, independence gives, for every complex polynomial~$Q$,
\begin{equation}\label{eq:div-joint}
 Q(\partial)\Theta_\C(0)=c_\Theta\,\E\Bigl[\prod_\nu\phi_\nu\cdot Q(V)\Bigr]\,,\qquad c_\Theta=\prod_\nu\frac{p^{\Lambda_{\mathrm{id}}}_t(y_\nu)}{p^{\Lambda_{\mathrm{id}}}_t(0)\,\E[\chi(W)\mid W\in\Lambda_{\mathrm{id}}]}\,,
\end{equation}
so the derivatives of~$\Theta$ at~$0$ are the images under~$\iota$ of joint moments. Lemma~\ref{lem:nor-frobenius}, applied in $\calO_{\C_p}/\varpi_p$, shows that the translates by torsion points of order prime to~$p$ of the products along the Parseval frame of~\eqref{eq:nor-frame}, over several matrix entries, satisfy these conditions. Here $u_e=N_1^2\beta^{p^e+1}$ for the scale~$\beta$ of the linear forms.

\subsection{One theta lift}\label{subsec:div-arrow}

This subsection bounds the valuations of the Schur derivatives of a product satisfying the conditions of Section~\ref{subsec:div-frobenius} (Lemma~\ref{lem:div-arrow}), using the expansion~\eqref{eq:div-expansion} and the congruences~\eqref{eq:div-frame}. Fix $0\le j<m$ and put $n=n_{j+1}$. The Schur derivatives of the $j$-th definite pair act on functions of $Z=(Z_{\tau,i,i'})$, $\tau\in\mathcal{P}$, with each matrix entry indexed by a target label $i\le n$ and an input label $i'\le\dim\mathcal{X}_j$. The diagram $\kappa_{j,\tau}$ of Lemma~\ref{lem:nor-schur} has $a\ind_\mathcal{T}(\tau)$ columns of height one and $\kappa_\tau(l)$ columns of height~$l$, $2\le l<n$. Put $\abs\kappa=\sum_\tau\abs{\kappa_{j,\tau}}$, $\mathrm{col}_\tau=\sum_{l\ge2}\kappa_\tau(l)$ and $\mathrm{box}_\tau=\sum_{l\ge2}l\kappa_\tau(l)$, so that $kw_\tau\le\mathrm{box}_\tau\le kw_\tau+x^C$ and $\mathrm{col}_\tau\le w_\tau+x^C$ (Lemmas~\ref{lem:nor-schur}(1) and~\ref{lem:sizes}). The rows of $\mathsf S(\Theta)=S_{\kappa_j}(\partial)\Theta(0)$ are indexed by the target tableaux~$\mathsf t$, the fillings of the boxes of the~$\kappa_{j,\tau}$ by target labels. For complex coefficients this matrix is the image of the matrix of joint moments $c_\Theta\E[\prod_\nu\phi_\nu\,S_{\kappa_j}(V)]$ by~\eqref{eq:div-joint}.

\begin{lemma}\label{lem:div-arrow}
Let $x$ be large, let $p<x_1$ and let $\Theta$ be a product in~$Z$ satisfying the conditions of Section~\ref{subsec:div-frobenius}. Suppose that $\mathcal M=\varnothing$ or that $p\in S_{\mathrm H}$ and $\mathcal M=\mathcal M_p$. Let $c_{\tau,l,i}\ge0$ be integers, for $\tau\in\mathcal{P}$, a column height~$l$ at~$\tau$ and a target label~$i$, all zero if $\mathcal M=\varnothing$. Suppose that $c_{\tau,1,i}+c_{-p^e\tau,l,i}>0$ and $c_{\tau',1,i}+c_{\tau,1,i}>0$ whenever $\tau\in\mathcal{T}\cap\mathcal M$, $e\in\mathcal F_p$, $l$ is a column height at $-p^e\tau$, and $\tau'\in\mathcal{T}$ satisfies $-p^e\tau'=\tau$. Let $c(\mathsf t)$ be the sum of the $c_{\tau,l,i}$ over the boxes of~$\mathsf t$. Then every entry of $\mathsf S(\Theta)$ in the row of~$\mathsf t$ has valuation at least
\begin{equation}\label{eq:div-arrow}
 \frac{\mathcal G_p}m-\mathcal C_p(\mathcal M)+\abs{\mathcal{T}\cap\mathcal M}\,\frac a{x_1}-\frac{n_Fa\mathcal{L}^2}{pm}-c(\mathsf t)\,.
\end{equation}
\end{lemma}

\begin{proof}
For integral vectors $y_{\tau,\lambda}\in\calO_{\C_p}^{\dim\mathcal{X}_j}$ let $f_{\mathsf t}(y)$ be the value at~$0$ on~$\Theta$ of the product over the columns~$C$ of~$\mathsf t$ of $\det\bigl(\sum_{i'}(y_{\tau,\lambda})_{i'}\,\partial/\partial Z_{\tau,i,i'}\bigr)_{i\in C,\,\lambda\le\abs C}$. By the Cauchy--Binet formula, $f_{\mathsf t}=\sum_{\mathsf s}\mathsf S(\Theta)_{\mathsf t\mathsf s}P_{\mathsf s}(y)$ over the source tableaux~$\mathsf s$, the fillings of the boxes by input labels, where up to a common factor the~$P_{\mathsf s}$ are the standard monomials in the flag minors, whose reductions are linearly independent (Lemma~\ref{inp:nor-gl}(2)). So it suffices to bound $v(f_{\mathsf t}(\mathbf y))$ almost surely for coordinates of~$\mathbf y$ that are independent uniformly distributed elements of a group~$\Gamma$ of roots of unity of order prime to~$p$, obtained from labeled exit arcs (Section~\ref{subsec:dict-exits}), $\abs{\Gamma}>\abs\kappa$: if an entry of the row had smaller valuation, $f_{\mathsf t}$ divided by one of least valuation would have a nonzero reduction of degree at most~$\abs\kappa$, vanishing at~$\mathbf y$ with probability at most $\abs\kappa/\abs{\Gamma}<1$ (condition on all coordinates but one and induct, the labels having distinct reductions).

For integral $l\times l$ matrices $\Delta_{\tau,l}$, replace $y_{\tau,1},\dots,y_{\tau,l}$ in the columns of height~$l$ at~$\tau$ by the rows $\delta_{\tau,l,\lambda}$ of $\Delta_{\tau,l}(y_{\tau,\lambda})_\lambda$. This multiplies $f_{\mathsf t}$ by $\prod\det(\Delta_{\tau,l})^{\kappa_\tau(l)}$. Make the substitution
\begin{equation*}
 Z_{\tau,i,i'}=\pi_p\sum_{l,\lambda}p^{c_{\tau,l,i}}X_{\tau,l,\lambda,i}(\delta_{\tau,l,\lambda})_{i'}\,.
\end{equation*}
By the chain rule, the corresponding determinants in the~$\partial/\partial X$ give $\pi_p^{\abs\kappa}p^{c(\mathsf t)}\prod\det(\Delta_{\tau,l})^{\kappa_\tau(l)}f_{\mathsf t}(y)$. Modulo~$p$, the frame sum of $Z/\pi_p$ at $(\tau,\tau')$, $\tau'=-p^e\tau$, is the sum of the couplings
\begin{equation*}
 p^{p^ec_{\tau,l,i}+c_{\tau',l',i}}X_{\tau,l,\lambda,i}^{\,p^e}X_{\tau',l',\lambda',i}\langle\delta_{\tau,l,\lambda}^{(p^e)},\delta_{\tau',l',\lambda'}\rangle\,.
\end{equation*}
Here $\delta^{(p^e)}$ denotes the entrywise power. The exponents $c_{\tau,l,i}$ put a factor~$p$ on those with $l=1$ and $\tau\in\mathcal M$, or $l=l'=1$ and $\tau'\in\mathcal M$. For $e\in\mathcal F_p$ with $p^e\le\abs\kappa$ the others are made $\equiv0\pmod{\varpi_p}$ as follows: (1)~if $l,l'\ge2$, multiply the $\Delta_{\tau,l}$ by $\varpi_p^{1/p^e}$ or the $\Delta_{\tau',l'}$ by~$\varpi_p$; (2)~if $l\ge2$ and $l'=1$, impose $\sum_{i'}\delta_{i'}(y_{\tau',1})_{i'}^{1/p^e}\equiv0\pmod{\varpi_p^{1/p^e}}$, whose $p^e$-th power is $\langle\delta^{(p^e)},y_{\tau',1}\rangle\equiv0$, on the rows~$\delta$ of each $\Delta_{\tau,l}$; (3)~if $l=1$ and $\tau\in\mathcal{T}\setminus\mathcal M$, multiply $\Delta_{\tau,1}$ by $\varpi_p^{1/p^e}$, or impose $\langle y_{\tau,1}^{(p^e)},\delta\rangle\equiv0\pmod{\varpi_p}$ on the rows of each $\Delta_{\tau',l'}$ (for $l'=1$ only if $\tau'\in\mathcal{T}\setminus\mathcal M$). A congruence modulo~$c$ needs a left factor of determinant valuation at most~$v(c)$, as a coefficient of least valuation of a linear form divides the others, and later changes of the matrices preserve it, as it is imposed against an original flag vector. With the cheaper option in each case, the losses, valuations of $\prod\det(\Delta_{\tau,l})^{\kappa_\tau(l)}$, are $\beta_p$ times the three terms in the bracket below, from cases (3), (2) and~(1), where $s_\tau=a\ind_{\mathcal{T}\setminus\mathcal M}(\tau)$.

By~\eqref{eq:div-expansion}, $\Theta(Z(X))$ is an integral series times $\exp\Phi$, $\Phi=\sum_\nu(u_1\psi(X_\nu)^{p+1}+u_2\psi(X_\nu)^{p+q_p}+u_0X_\nu^2)$, $X_\nu=\mathfrak c^{-1}\Lambda_\nu(Z/\pi_p)$. Modulo~$\varpi_p$, $\psi(X)\equiv\sum_{j'}(-1)^{j'}X^{q_p^{j'}}$, so by the additivity of $p$-th powers modulo~$p$, from the cyclic invariance of $p$ independent labels obtained from Brownian exit arcs (Lemma~\ref{lem:dict-frobenius-power}), the sums over~$\nu$ in~$\Phi$ are signed sums of $p^{e'}$-th powers of the $\sum_\nu X_\nu^{p^e}X_\nu$, $e\in\mathcal F_p$ (for inert~$p$ the exponents in each product are an odd and an even power of~$p$), which vanish modulo~$\varpi_p$ in degrees at most~$\abs\kappa$ by~\eqref{eq:div-frame} and the preceding choice of the matrices~$\Delta_{\tau,l}$, since $Z/\pi_p$ has no constant term. So in these degrees $\Phi$ has coefficients of valuation at least $\frac1{p-1}$, and $\Theta(Z(X))$ is integral, as $v(i!)<i/(p-1)$. The differential operator in this change of variables is a sum of terms $\pm\partial_X^{\,\alpha}$ with $\abs\alpha=\abs\kappa$, and $v(\alpha!)\ge\abs\kappa/(p-1)-n_Fn^3(1+\lfloor\log_p\abs\kappa\rfloor)$ by Legendre's formula, there being at most~$n_Fn^3$ variables. As $v(\pi_p)=\beta_p/(q_p-1)$, $v(f_{\mathsf t}(y))$ is at least
\begin{multline*}
 \Bigl(\frac1{p-1}-\frac{\beta_p}{q_p-1}\Bigr)\abs\kappa-c(\mathsf t)-n_Fn^3\bigl(1+\lfloor\log_p\abs\kappa\rfloor\bigr)\\
 -\beta_p\sum_{\substack{e\in\mathcal F_p\\ p^e\le\abs\kappa}}\sum_\tau\Bigl[\min\Bigl(\frac{s_\tau}{p^e},\mathrm{col}_{\tau'}+s_{\tau'}\Bigr)+\frac{\mathrm{col}_\tau}{p^e}+\min\Bigl(\frac{\mathrm{box}_\tau}{p^e},\mathrm{box}_{\tau'}\Bigr)\Bigr]\,.
\end{multline*}

Insert $\frac1{p-1}-\frac{\beta_p}{q_p-1}=\sum_{e\ge1}\frac12(1-\chi_d(p^e))p^{-e}$ and $\abs\kappa=\sum_\tau(a\ind_\mathcal{T}(\tau)+\mathrm{box}_\tau)$, and use $y-\min(y,z)=(y-z)_+$ and the bounds for $\mathrm{box}_\tau$ and~$\mathrm{col}_\tau$. For $e\ge1$ the terms at~$\tau$ give those of $\mathfrak g_p=\mathcal G_p/m$ at $(\tau,-p^e\tau)$ up to $O(x^C)$ (those of~$\mathfrak g_p$ with $p^e>\abs\kappa$ vanish), except that the middle terms add at most $2a/(pm)$ per~$\tau$ and the first minimum adds $a/p^e$ when $\tau,-p^e\tau\in\mathcal{T}\setminus\mathcal M$, at most $\mathcal C_p(\mathcal M)$ in all, and is absent at $\tau\in\mathcal{T}\cap\mathcal M$, leaving the gain $\min(a/p,w_{-p\tau})\ge a/x_1$ at $e=1$. The terms with $e=0$ (only at $p=d$) are at most $6a/(dm)$, as $\tau$ and $-\tau$ are not both in~$\mathcal{T}$ nor both in~$\mathcal{S}$ and $dm\le x$, $kdm\le x_1$. The remainders total at most $n_Fa\mathcal{L}^2/(pm)$, as $1+\log_p\abs\kappa\le2\mathcal{L}$ and $a/(pm)\ge x^C$ (Lemma~\ref{lem:sizes}).
\end{proof}

\subsection{Divisibility without Hecke operators}\label{subsec:div-unmarked}
This subsection proves Proposition~\ref{prop:divisibility}(1) and the second bound in~(2) using Lemma~\ref{lem:div-arrow} with $\mathcal M=\varnothing$ and the finite Heisenberg identity of Lemma~\ref{lem:div-vacuum}. Let $\Lambda_0$ be the lattice corresponding to one matrix entry and $\mathsf v=c_{\mathrm{vac}}v_{\mathrm{vac}}$ the normalized vacuum vector (Section~\ref{subsec:nor-vacuum}). For a sublattice $\Lambda'\subseteq\Lambda_0$ of finite index and a function~$\epsilon$ on~$\Lambda'$, let $\mathrm{Th}(\Lambda',\epsilon)$ be the space of entire functions~$f$ on~$\C^{\mathcal{P}}$ with $U_\lambda f=\epsilon(\lambda)f$ for $\lambda\in\Lambda'$, for the translations of Section~\ref{subsec:nor-vacuum}, and put $\mathrm{Th}(\Lambda')=\mathrm{Th}(\Lambda',1)$. Let $(\Lambda')^\#\supseteq\Lambda'$ be the set of $h\in\C^{\mathcal{P}}$ with $\im H_{\mathcal{P}}(h,\Lambda')\subseteq\Z$.

\begin{lemma}\label{lem:div-vacuum}
Work in one line corresponding to a matrix entry or a finite direct sum of such lines, with product polarization and normalized vacuum vector $\mathsf v$. Let $p$ be a prime, $\iota$ a coefficient isomorphism, $\Lambda'$ a finite-index sublattice of the period lattice, $\epsilon$ a function on~$\Lambda'$ and $H'=(\Lambda')^\#/\Lambda'$. Suppose $\mathsf v$ and a nonzero section $\theta_\star$ belong to $\mathrm{Th}(\Lambda',\epsilon)$. Then $\mathrm{Th}(\Lambda',\epsilon)$ has dimension $\abs{H'}^{1/2}$, an integer prime to~$p$ when $p\nmid\abs{H'}$, and it is irreducible under the translations~$U_{h}$, $h\in(\Lambda')^\#$. For a uniformly distributed element~$\mathbf h$ of~$H'$, with $U_{\mathbf h}$ taken at any representative, and every $f\in\mathrm{Th}(\Lambda',\epsilon)$,
\begin{equation*}
 \abs{H'}^{1/2}\,\E\bigl[(U_{\mathbf h}f)(0)\,U_{\mathbf h}^{-1}\theta_\star\bigr]=\theta_\star(0)\,f\,,
\end{equation*}
also with the evaluation at~$0$ replaced on both sides by any linear functional on $\mathrm{Th}(\Lambda',\epsilon)$. The values $(U_{h}\mathsf v)(0)$, $h\in(\Lambda')^\#$, are integral at~$\iota$.
\end{lemma}

\begin{proof}
The $U_{h}$ commute with the~$U_\lambda$, $\lambda\in\Lambda'$, so they act on $\mathrm{Th}(\Lambda',\epsilon)$, through~$H'$ up to scalars that cancel between $U_{\mathbf h}$ and~$U_{\mathbf h}^{-1}$. As $\theta_\star\ne0$ lies in it, this space has dimension $\abs{H'}^{1/2}$ by the Riemann--Roch theorem for complex tori~\cite{Mumford1970}. For $h\notin\Lambda'$, conjugation by~$U_{h'}$ multiplies~$U_{h}$ by $e^{2\pi i\im H_{\mathcal{P}}(h',h)}$, a nontrivial character of the class of~$h'$, as $((\Lambda')^\#)^\#=\Lambda'$. So $\tr U_{h}$ equals its product with the mean of this character at a uniform point of~$H'$, which is~$0$ (Lemma~\ref{lem:dict-phase}(1)). Hence the $\abs{H'}$ operators~$U_{h}$, $h$ over representatives of~$H'$, are linearly independent, as $\tr(U_{h}U_{h'}^{-1})=0$ for distinct classes. Being as many as the square of the dimension, they span the endomorphisms, and the space is irreducible. The operator $f\mapsto\E[\lambda_\star(U_{\mathbf h}f)\,U_{\mathbf h}^{-1}\theta_\star]$, for a linear functional~$\lambda_\star$, commutes with every~$U_{h}$, as the class of $\mathbf h+h$ is again uniformly distributed (Lemma~\ref{lem:gau-uniform}). By Schur's lemma it is therefore a scalar, equal to $\lambda_\star(\theta_\star)/\abs{H'}^{1/2}$ as its trace is~$\lambda_\star(\theta_\star)$. Up to roots of unity, $(U_{h}\mathsf v)(0)$ is the value at~$0$ of a finite Heisenberg translate of~$\mathsf v$~\eqref{eq:nor-translate}, integral by Lemma~\ref{lem:nor-vacuum}(3).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:divisibility}\textup{(1)} and of the second bound in~\textup{(2)}]
We first show that, for $\phi\in\mathcal{V}_\iota$,
\begin{equation*}
 v_\iota(\mathcal D_\vartheta(\Psi)\phi)\ge\mathcal G_p-L_p-m\,\mathcal C_p(\varnothing)\,.
\end{equation*}
The levels of Definition~\ref{def:nor-levels} have volume one and are congruent to~$1$ modulo every $w\in\Sigma_{01}$, so the class stabilizers are trivial (Lemma~\ref{lem:tr-marked}(1)) and the integrals of Definition~\ref{def:nor-chain}, masses times means at Haar-distributed points, which lie in uniformly distributed classes (Lemma~\ref{lem:gau-quotient}(1), Section~\ref{subsec:nor-weil}), are sums over the classes with weight one. By~(G4), the coordinates of $\mathcal D_\vartheta(\Psi)\phi$ are thus sums over tuples of classes, with coefficients $\Psi(\boldsymbol\gamma)\in O_\iota$ ($p\nmid q_\vartheta$) and the coordinates of~$\phi$, of products of the matrices $\mathfrak S_j(\omega(y,y')v_j(\boldsymbol\gamma))$ at representatives integral above~$p$, followed by the restriction of Definition~\ref{def:nor-chain}(5). At such representatives the other factors of Definition~\ref{def:nor-chain} are integral (the Weil action preserves the lattice line at~$p$; $R_{\mathrm{br}}$ preserves the lattices; $d_N$, the normalized Gauss phases, the determinant characters away from~$p$ and the scale of Lemma~\ref{lem:nor-scale} are units), and by~(G1) and~\eqref{eq:nor-translate} the Heisenberg translations are, up to roots of unity, by torsion points of order prime to~$p$. So Lemma~\ref{lem:div-vacuum}, with $\Lambda'=2N_1\Lambda_0$ for each matrix entry, $\epsilon=1$ and $\theta_\star=\theta_{\mathrm{fr}}$ (Lemma~\ref{lem:nor-vacuum}(1)), writes each $\mathfrak F_{\omega(y,y')v_j(\boldsymbol\gamma)}$ as an $O_\iota$-combination of products satisfying the conditions of Section~\ref{subsec:div-frobenius}, and Lemma~\ref{lem:div-arrow} with $\mathcal M=\varnothing$, summed over the $m$ theta lifts, gives the bound, as $n_Fa\mathcal{L}^2/p\le L_p$.

For $p\notin S_{\mathrm H}$, Lemma~\ref{lem:nor-gains}(3) gives $m\,\mathcal C_p(\varnothing)\le L_p$, proving~(1). In all cases $m\,\mathcal C_p(\varnothing)\le m\sum_{e\ge1}Ta/p^e\le2mn_Fa/p\le j_p$, which gives the second bound in~(2).
\end{proof}

\subsection{Divisibility with Hecke operators}\label{subsec:div-hecke}

\begin{proposition}\label{prop:dict-star}
\begin{enumerate}
\item The exit edge~$\mathbf i$ of Walsh Brownian motion on the star with $n$ equal edges, started at the center, is uniformly distributed on the edges.
\item Let $y_1,\dots,y_n$ be points of a set, repetitions allowed, $\phi$ a function on that set with values in a complex vector space, and $\alpha_1,\dots,\alpha_n$ linear maps. Label the edges $1,\dots,n$. Then $\sum_{i=1}^n\alpha_i(\phi(y_i))=n\,\E[\alpha_{\mathbf i}(\phi(y_{\mathbf i}))]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) In the construction of Section~\ref{subsec:dict-exits}, with $R=\abs W$ and the labels of its excursions independent of~$R$, the star motion first reaches an outer endpoint during the first excursion of~$R$ that reaches height one. This excursion exists almost surely and is determined by~$R$, so its label is independent of~$R$ and uniformly distributed. (2) follows from~(1).
\end{proof}

\begin{definition}\label{def:div-hecke}
Fix $p\in S_{\mathrm H}$ and $\mathfrak l\in\Sigma_p$, so $\mathfrak l\ne\bar{\mathfrak l}$. Let $\mathfrak v$ be the place of~$F$ below~$\mathfrak l$. For a definite Hermitian space~$\mathcal{X}$ of rank~$n$ with its standard lattice and $0\le i\le n$, let $g_i\in\U(\mathcal{X})(F_{\mathfrak v})$ have the components $\diag(pI_i,I_{n-i})$ at~$\mathfrak l$ and $\diag(p^{-1}I_i,I_{n-i})$ at~$\bar{\mathfrak l}$ (Section~\ref{subsec:row-columns}). Let $\mathsf K_{\mathfrak v}$ be the stabilizer of the standard lattice at~$\mathfrak v$, $\delta_{n,i}$ the number of cosets in $\mathsf K_{\mathfrak v}g_i\mathsf K_{\mathfrak v}/\mathsf K_{\mathfrak v}$, and~$\mathbf g$ the coset labeling the exit edge of Walsh Brownian motion started at the center of the star with one edge per coset. For an algebraic modular form~$\Phi$ on~$\U(\mathcal{X})$ invariant under~$\mathsf K_{\mathfrak v}$ and $y\in\U(\mathcal{X})(\A_{F,f})$, the Hecke operator, as a sum over these cosets, is
\begin{equation*}
 \mathbf T^{(n)}_{\mathfrak l,i}\Phi(y)=\delta_{n,i}\,\E\bigl[\Phi(y\mathbf g)\bigr]=\sum_{g\in\mathsf K_{\mathfrak v}g_i\mathsf K_{\mathfrak v}/\mathsf K_{\mathfrak v}}\Phi(yg)\,,
\end{equation*}
the equality by Proposition~\ref{prop:dict-star}. On columns put $\mathbf T_{\mathfrak l,i}=\mathbf T^{(k)}_{\mathfrak l,i}$, $t_{\mathfrak l}=\abs{\{\tau\in\mathcal{T}:\mathfrak l(\tau)=\mathfrak l\}}$, $\widetilde{\mathbf T}_{\mathfrak l}=p^{at_{\mathfrak l}}\mathbf T_{\mathfrak l,r_p}$ and $\widetilde{\mathbf T}_p=\prod_{\mathfrak l\in\Sigma_p}\widetilde{\mathbf T}_{\mathfrak l}$, a product of commuting operators.
\end{definition}

Let $y$ be a representative integral above~$p$ and $g$ a coset representative. Then $yg=\gamma y'h$ with a rational $\gamma\in\U(\mathcal{X})(F)$, the element attached to the coset, $y'$ integral above~$p$ and $h$ in the level, so that $\Phi(yg)=\varrho(\bar\gamma)\Phi(y')$ (Section~\ref{subsec:row-tower}). The element~$\gamma$ lies in $\mathsf K_{\mathfrak v}g_i\mathsf K_{\mathfrak v}$ at~$\mathfrak v$ and is integral at the other places above~$p$. A local element~$x$ above~$p$ acts on values through the matrices $\iota\sigma_\tau(\bar x)$, computed from its component at the place conjugate to~$\mathfrak l(\tau)$, carried to~$\mathfrak l(\tau)$ by the complex conjugation. Hence $\iota\sigma_\tau(\bar\gamma)$ lies in $\GL_n(O)\diag(p^{\mp1}I_i,I)\GL_n(O)$ if $\mathfrak l(\tau)$ is $\mathfrak l$ or~$\bar{\mathfrak l}$, and in $\GL_n(O)$ otherwise. As the weight on columns is~$\Sym^a$ at the $\tau\in\mathcal{T}$ and trivial elsewhere, $p^{at_{\mathfrak l}}\varrho(\bar\gamma)$ is integral, and $\widetilde{\mathbf T}_{\mathfrak l}$ and~$\widetilde{\mathbf T}_p$ preserve~$\mathcal{V}_\iota$: this is the first assertion of Proposition~\ref{prop:divisibility}(2).

\begin{proof}[Proof of the first bound in Proposition~\ref{prop:divisibility}\textup{(2)}]
Lemma~\ref{lem:div-arrow} with $\mathcal M=\mathcal M_p$, where $\mathcal C_p(\mathcal M_p)=0$ (Lemma~\ref{lem:nor-gains}(4)), loses one unit for each box of a height-one column at an embedding $\tau\in\mathcal M_p$. For $\mathfrak l=\mathfrak l(\tau)$ the factor $p^{at_{\mathfrak l}}$ in~$\widetilde{\mathbf T}_{\mathfrak l}$ supplies these units.

Let $\varkappa_p=n_Fr_p(n_m+r_p)$, $I_j=I^{\mathcal{X}}_j(v_j(\boldsymbol\gamma))$ and $\mathsf L_j=I_{j-1}\cdots I_0$. On forms invariant under~$\mathsf K_{\mathfrak v}$, $p^{\varkappa_p}\mathsf L_j\mathbf T_{\mathfrak l,r_p}=\sum_{i\le r_p}c_{j,i}\mathbf T^{(n_j)}_{\mathfrak l,i}\mathsf L_j$ with $c_{j,i}\in O_\iota$ independent of~$\boldsymbol\gamma$ and~$\Psi$. Indeed, at~$\mathfrak v$ the data are indicators of integral matrices, and a Hecke operator of colength~$i$ multiplies the indicator at~$\xi$ by the splitting characters~\eqref{eq:nor-split}, units here as their weights~\eqref{eq:row-mu} agree at the embeddings $\tau\notin\mathcal{S}$ inducing $\mathfrak l$ and~$\bar{\mathfrak l}$, the volume factor $q^{ni/2}$ or $q^{n'i/2}$ on the target or source side of a theta lift~$I$ from rank~$n$ to rank~$n'$ ($q=q_{\mathfrak l}$), the number of cosets, and the probability that a uniform coset, a codimension-$i$ subspace, contains the span of the columns, or rows, of the reduction of~$\xi$. For $\Pi_{n'}(X_0)=\sum_i(-1)^iq^{\binom i2}\mathbf T^{(n')}_{\mathfrak l,i}X_0^i$, the $q$-binomial identity, proved by a uniform vector in the proof of Proposition~\ref{prop:prj-split-polynomial}, gives $\Pi_{n'}(X_0)I=P(X_0)\,I\,\Pi_n(uX_0)$ with $P\in1+X_0O_\iota[X_0]$ and $v(u)=(n'-n)v(q)/2$. Iterating and comparing the coefficients of~$X_0^{r_p}$ gives the claim, with denominators of valuation at most $(\binom{r_p}2+r_p(n_j-k)/2)v(q)\le\varkappa_p$. So $\mathsf L_m\widetilde{\mathbf T}_p^{\,m}=\mathsf T_mI_{m-1}\cdots\mathsf T_1I_0$ with $\mathsf T_j=\prod_{\mathfrak l}p^{at_{\mathfrak l}-\varkappa_p}\sum_ic_{j,i}\mathbf T^{(n_j)}_{\mathfrak l,i}$.

As in the expansion of $\mathcal D_\vartheta(\Psi)\phi$ in the proof of~(1), using~(G4) away from the places below~$\Sigma_p$ and the standard vacuum vectors of~(G1) at those places, and by the automorphy of the kernel under rational elements (after Definition~\ref{def:nor-chain}), the coordinates of $\mathcal D_\vartheta(\Psi)\widetilde{\mathbf T}_p^{\,m}\phi$ are $O_\iota$-combinations of products over~$j$ of $\prod_{\mathfrak l}p^{at_{\mathfrak l}-\varkappa_p}\varrho_j(\bar\gamma)\mathfrak S_{j-1}(v')$. Here $\varrho_j$ is the weight at stage~$j$, $v'=\omega(\tilde y,y'h)v_{j-1}(\boldsymbol\gamma)$, where $\tilde y$ runs over the class representatives of stage~$j-1$ and $y'h$ is integral above~$p$, and $\gamma=\mathfrak b_1g_{\mathbf J}\mathfrak b_2$ with $\mathfrak b_1,\mathfrak b_2$ integral and $g_{\mathbf J}$ equal to~$g_i$, for a set~$\mathsf J_{\mathfrak l}$ of $i\le r_p$ labels, below each $\mathfrak l\in\Sigma_p$, and to~$1$ at the other places above~$p$, so that $\varrho_j(\bar\gamma)=\varrho_j(\bar{\mathfrak b}_1)\varrho_j(\bar g_{\mathbf J})\varrho_j(\bar{\mathfrak b}_2)$ with integral invertible outer factors. The factor $\varrho_j(\bar g_{\mathbf J})$ multiplies the row of~$\mathsf t$ by $p^{\eta(\mathsf t)}$, $\eta(\mathsf t)=\sum_{\mathfrak l}\eta_{\mathfrak l}(\mathsf t)$, where $\eta_{\mathfrak l}(\mathsf t)$ is the number of boxes of~$\mathsf t$ with labels in~$\mathsf J_{\mathfrak l}$ at embeddings inducing~$\bar{\mathfrak l}$ minus that at embeddings inducing~$\mathfrak l$. The determinant characters cancel between the two halves of the orbit of embeddings $\tau\notin\mathcal{S}$ inducing $\mathfrak l$ or~$\bar{\mathfrak l}$ (Lemmas~\ref{lem:div-ends}(1) and~\ref{lem:separated-classes}(1)), as the determinant exponent of~$\varrho_j$ depends on~$\tau$ only through~$u_\tau$ (\eqref{eq:nor-exponents}, Lemma~\ref{lem:nor-terminal}), which is constant for $\tau\notin\mathcal{S}$ by~\eqref{eq:dat-order}. The factor $\varrho_j(\bar{\mathfrak b}_2)\mathfrak S_{j-1}(v')$ is the Schur derivative matrix of $\mathfrak F_{v'}$ after a change of target coordinates by the $\iota\sigma_\tau(\bar{\mathfrak b}_2)$, which preserves the right-hand side of~\eqref{eq:div-frame} modulo~$p$, as $\iota\sigma_{-p^e\tau}(\bar{\mathfrak b}_2)\equiv(\iota\sigma_\tau(\bar{\mathfrak b}_2)^{(p^e)})^{-\mathrm T}$ for odd~$e$ ($\sigma_{-p^e\tau}=\sigma_\tau\circ c\circ\Frob_p^{\,e}$ and $\mathfrak b_2$ is unitary). It is therefore an $O_\iota$-combination of matrices~$\mathsf S$ of products satisfying the conditions of Section~\ref{subsec:div-frobenius}.

Apply Lemma~\ref{lem:div-arrow} with $\mathcal M=\mathcal M_p$ and, for each $\mathfrak l\in\Sigma_p$, the exponents $c_{\tau,1,i}=1$ for $\tau\in\mathcal{T}$, $\mathfrak l(\tau)=\mathfrak l$ and $i\notin\mathsf J_{\mathfrak l}$, and $c_{\tau,l,i}=1$ for $\mathfrak l(\tau)=\bar{\mathfrak l}$ and $i\in\mathsf J_{\mathfrak l}$, the others being~$0$. The hypothesis holds since $-p^e$, $e$ odd, exchanges the embeddings inducing $\mathfrak l$ and~$\bar{\mathfrak l}$. In the row of~$\mathsf t$ the exponents at~$\bar{\mathfrak l}$ cancel the positive part of~$\eta_{\mathfrak l}(\mathsf t)$, each of the $at_{\mathfrak l}$ boxes of height-one columns at~$\mathfrak l$ loses exactly one unit (by its exponent or by~$\bar g_{\mathbf J}$), and a column of height $l\ge2$ at most~$r_p$, its labels being distinct. With the coefficients $p^{at_{\mathfrak l}-\varkappa_p}$, \eqref{eq:div-arrow} bounds the valuation of each factor below by
\begin{equation*}
 \frac{\mathcal G_p}m-\frac{n_Fa\mathcal{L}^2}{pm}+\abs{\mathcal{T}\cap\mathcal M_p}\,\frac a{x_1}-\abs{\Sigma_p}\,\varkappa_p-r_p\sum_{\tau\in\mathcal M_p}\mathrm{col}_\tau\,.
\end{equation*}
Here $\mathrm{col}_\tau\le a/x_1+x^C$ for $\tau\in\mathcal M_p\setminus\mathcal{S}$. If $p\le m$, then $r_pa/x_1\le a/(pm)$, as $m^3\le x_1$, and if $p>m$, then $r_p=\mathsf{ord}_p=1$ and $\mathcal M_p\subseteq\mathcal{T}$, so the positive term cancels the terms~$a/x_1$. As $\abs{\Sigma_p}\le n_F$ and $\varkappa_p+r_px^C\le a/(pm)$, the sum over the $m$ theta lifts is at least $\mathcal G_p-2L_p$.
\end{proof}

\subsection{The two classes joined by a coset}\label{subsec:div-ends}

For Section~\ref{sec:index} we write $\widetilde{\mathbf T}_{\mathfrak l}$ through the evaluations of a column at the two classes joined by each coset. Let $\calO_{\mathfrak l}$ be the completion of~$\calO_E$ at~$\mathfrak l$, $Q=p^{\mathsf{ord}_p}$, and $\mathcal P_a$ the space of polynomials in variables $X_{i,s}$, $0\le i<k$, $s\in\Z/2t_{\mathfrak l}\Z$, homogeneous of degree~$a$ in each family $(X_{i,s})_{i<k}$, on which $g\in\GL_k(\calO_{\mathfrak l})$ acts by $\varrho(g)\colon X_{i,s}\mapsto\sum_{i_1}(g_s)_{i_1i}X_{i_1,s}$, with $g_s=\iota_s(g)$ for even and $\iota_s(g^{-\mathrm T})$ for odd~$s$ ($\iota_s$ as in Lemma~\ref{lem:div-ends}(1)), the stabilizer of the standard lattice at~$\mathfrak v$ acting as in Section~\ref{subsec:div-hecke}. Let $\mathcal I_{\mathfrak l}$ be the set of pairs $(i,s)$ for which $i\ge r_p$ and $s$ is even, or $i<r_p$ and $s$ is odd. Put $\deg_{\mathfrak l}\alpha=\sum_{(i,s)\in\mathcal I_{\mathfrak l}}\alpha_{i,s}$ for the monomial~$X^\alpha$, $w=\sqrt p$, $D_w=\diag(w^{\deg_{\mathfrak l}\alpha})$. Let $P\subseteq\GL_k(\calO_{\mathfrak l})$ be the group of elements with block lower triangular reduction for the blocks of sizes $r_p$ and $k-r_p$. Let $\mathcal{V}_O$ be the free $O$-module of columns with coordinates in~$O$, on which $\widetilde{\mathbf T}_{\mathfrak l}$ acts through~$\iota$, and $\mathcal K$ the free $O$-module with one summand $\mathcal P_a\otimes O$ for each coset of~$\mathbf T_{\mathfrak l,r_p}$ at each class and each spectator coordinate (a basis vector of the other factors of the weight).

\begin{lemma}\label{lem:div-ends}
Let $p\in S_{\mathrm H}$ and $\mathfrak l\in\Sigma_p$.
\begin{enumerate}
\item The $\tau\in\mathcal{P}$ with $\mathfrak l(\tau)\in\{\mathfrak l,\bar{\mathfrak l}\}$ form one orbit $\tau_0\langle-p\rangle$, $\tau_0\in\mathcal{T}$, on which $\mathfrak l(\tau)$ alternates between $\mathfrak l$ and~$\bar{\mathfrak l}$. Its elements in~$\mathcal{T}$ are $\tau_s=\tau_0(-p)^{\mathsf{ord}_ps}$, $s\in\Z/2t_{\mathfrak l}\Z$, with $\mathfrak l(\tau_s)=\mathfrak l$ exactly for even~$s$. The ring maps $\iota_s\colon\calO_{\mathfrak l}\to\calO_{\C_p}$ extending $\iota\circ\sigma_{\tau_s}$ for even~$s$ and $\iota\circ\sigma_{\tau_s}\circ c$ for odd~$s$ ($c$ the complex conjugation) satisfy $\iota_{s+1}(x)\equiv\iota_s(x)^Q\pmod p$. The residue field of~$\calO_{\mathfrak l}$ has $q_{\mathfrak l}=Q^{2t_{\mathfrak l}}$ elements, $m^{21}\mid2t_{\mathfrak l}$, $t_{\mathfrak l}>r_p$ and $Q^{t_{\mathfrak l}}\ge b^2$.
\item If the cosets $g_e^{-1}P$ run once through $\GL_k(\calO_{\mathfrak l})/P$, then the map $\mathcal J\colon F\mapsto(D_w\varrho(g_e)F)_e$ factors as $\mathcal J=\mathsf Qd$ with $\mathsf Q$ having an integral left inverse, $d$ square, and $v(\det d)\le\dim(\mathcal P_a)\,t_{\mathfrak l}a/(mp)$.
\item The operator $\widetilde{\mathbf T}_{\mathfrak l}$ preserves~$\mathcal{V}_\iota$. The evaluations at the two classes joined by each coset, at the class where~$\phi$ is evaluated and at the class where $\widetilde{\mathbf T}_{\mathfrak l}\phi$ is evaluated, are maps $\mathcal J_1,\mathcal J_2\colon\mathcal{V}_O\to\mathcal K$ with components $D_w\varrho(g_e)\phi_e$. Here $\phi_e$ is the value of~$\phi$ at the class and spectator coordinate of the summand~$e$, and at each class the $g_e$ of its cosets are as in~(2). Consequently, $\mathcal J_i=\mathsf Q_id_i$ with $\mathsf Q_i$ having an integral left inverse and $v(\det d_1)+v(\det d_2)\le2n_0at_{\mathfrak l}/(mp)$. For every matrix~$\mathsf B$ over~$O$, diagonal in the monomial basis, with $\mathsf B\varrho(g^{\mathrm T})=\varrho(g)^{\mathrm T}\mathsf B$ for all~$g$,
\begin{equation*}
 \widetilde{\mathbf T}_{\mathfrak l}\,\mathsf B=d_2^{\mathrm T}\mathsf Q_2^{\mathrm T}\,\Upsilon\mathsf B\,\mathsf Q_1d_1\,,
\end{equation*}
where $\Upsilon$ permutes the cosets and acts by integral invertible matrices on the spectator coordinates only.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $\sigma_{-p\tau}=\sigma_\tau\circ c\circ\Frob_p$ and $\Frob_p$ generates the decomposition group of~$\mathfrak l$ in the abelian group $\Gal(E/\Q)$, the embeddings inducing $\mathfrak l$ or~$\bar{\mathfrak l}$ form one orbit $\tau_0\langle-p\rangle$, alternating between the two. Since $\mathfrak l\in\Sigma_p$, the orbit meets~$\mathcal{T}$. The points of intersection are the $\tau_0(-p)^{\mathsf{ord}_ps}$, which alternate between the two places since $\mathsf{ord}_p$ is odd. Also $\iota_{s+1}=\iota_s\circ\Frob_p^{\,\mathsf{ord}_p}$ and $\Frob_p^{\,\mathsf{ord}_p}x\equiv x^Q$ modulo~$\mathfrak l$. The residue degree $2t_{\mathfrak l}\mathsf{ord}_p$ of~$\mathfrak l$ is the order of~$-p$ modulo~$N_1$, so $m^{22}\mid N_1\mid p^{2t_{\mathfrak l}\mathsf{ord}_p}-1$, and $v_2(p^{2s}-1)=v_2(p^2-1)+v_2(s)$ with $v_2(p^2-1)\le\log_2m$ ($p\not\equiv\pm1\pmod m$) gives $m^{21}\mid2t_{\mathfrak l}$, so $t_{\mathfrak l}>r_p$ and $Q^{t_{\mathfrak l}}\ge13^{m^{21}/2}\ge b^2$ (Lemma~\ref{lem:sizes}).

(2) A Smith form of~$\mathcal J$ over~$O$ gives $\mathcal J=\mathsf Qd$, $\mathsf Q$ formed by columns of an invertible matrix. Let $F_i$ be its right basis vectors and $\eta_i$ the valuations of its elementary divisors, so that $v(\det d)=\sum_i\eta_i$. If $2\eta_i>u-1$ for an integer $u\ge1$, the coefficients of monomials $X^\alpha$ with $\deg_{\mathfrak l}\alpha<u$ of all $\varrho(g_e)F_i$ vanish modulo the maximal ideal, also for other~$g_e$ in the same cosets, as $D_w\varrho(\pi)D_w^{-1}$ is integral for $\pi\in P$. So the reduction~$\bar F_i$, over the field of rational functions in the variables $X_{i,s}$ with $(i,s)\notin\mathcal I_{\mathfrak l}$, vanishes to order~$u$ at the translates of the origin by the matrices $\bigl(\begin{smallmatrix}1&A\\0&1\end{smallmatrix}\bigr)$, $A\in\mathrm{Mat}_{r_p\times(k-r_p)}(\F_{q_{\mathfrak l}})$, representing the open cell of $\GL_k(\calO_{\mathfrak l})/P$. By~(1) these matrices translate the variables $X_{i,s}$ with $(i,s)\in\mathcal I_{\mathfrak l}$ by $z_{s,j}=\sum_{i<r_p}A_{ij}^{Q^s}X_{s,i}$ ($s$ even) and $z_{s,i}=-\sum_{j\ge r_p}A_{ij}^{Q^s}X_{s,j}$ ($s$ odd), at $q_{\mathfrak l}^{r_p(k-r_p)}$ distinct points. Give $X_{j,s}$ with $s$ even and $(j,s)\in\mathcal I_{\mathfrak l}$ the weight $Q^{-2r_p}$ if $j\ge2r_p$ and $Q^{-(2(j-r_p)+1)}$ otherwise, and $X_{i,s}$ with $s$ odd and $(i,s)\in\mathcal I_{\mathfrak l}$ the weight $Q^{-(2i+1)}$. Then the weights~$\lambda_X$ satisfy $\prod_X\lambda_X^{-1}=q_{\mathfrak l}^{r_p(k-r_p)}$. At these points, each $z_X^{1/\lambda_X}$ agrees with a polynomial $L_X(z)$ of weight less than one in the~$z$, with coefficients rational in the variables $X_{i,s}$ with $(i,s)\notin\mathcal I_{\mathfrak l}$. Indeed, by~(1), $z_{s,\cdot}^{Q^{s'-s}}$, with $s'-s$ taken in $\{0,\dots,2t_{\mathfrak l}-1\}$, is linear in the entries~$A^{Q^{s'}}$, with weight $Q^{s'-s}$ times that of its variable. These entries are found successively by linear systems invertible over the field of the variables $X_{i,s}$ with $(i,s)\notin\mathcal I_{\mathfrak l}$ (specialize to the standard basis): for the columns $j\ge2r_p$ from the even indices among $s'-2r_p+1,\dots,s'$, and then, for $i_0=r_p-1,\dots,0$, for column $r_p+i_0$ and row~$i_0$ from the even and the odd indices among $s'-2i_0,\dots,s'$. These indices are distinct as $t_{\mathfrak l}>r_p$. Reducing by the relations $Z_X^{1/\lambda_X}-L_X(Z)$ leaves the monomials with exponents below the~$1/\lambda_X$, as many as the points and with independent evaluations. So the relations generate the ideal~$I$ of the points. At each point their linear parts, as many as the variables, span the linear forms: a polynomial~$h$ vanishing there and equal to~$1$ at the other points has $h-h^2\in I$, so the polynomials vanishing there lie in $I$ plus those of order at least two there. By induction on~$u$, a polynomial of order at least~$u$ at all points lies in~$I^u$. Such a polynomial lies in~$I^{u-1}$ by the induction hypothesis, so it can be written as $\sum_{\abs\gamma=u-1}c_\gamma\prod_X(Z_X^{1/\lambda_X}-L_X(Z))^{\gamma_X}$. Its terms of degree $u-1$ at each point are the values of the~$c_\gamma$ there times the products of these linear parts. These products are independent, so all~$c_\gamma$ vanish at all points and lie in~$I$. Hence the products of relations and these monomials form a basis whose elements of order at least~$u$ at all points have weight at least~$u$, and the~$\bar F_i$ with $2\eta_i>u-1$ project injectively to the monomials of weight at least~$u$. Summing over~$u$ bounds $2\sum_i\eta_i$ by the total weight of the monomials of~$\mathcal P_a$. This total weight is $\dim(\mathcal P_a)\frac ak\sum_X\lambda_X$, as an exponent of a uniformly distributed monomial has mean~$a/k$ (the permutations of the variables in one family preserve the uniform law on the monomials), and
\begin{equation*}
 \frac ak\sum_X\lambda_X=\frac{2t_{\mathfrak l}a}{2k}\Bigl(\frac{k-2r_p}{Q^{2r_p}}+2\sum_{i<r_p}Q^{-(2i+1)}\Bigr)\le\frac{2t_{\mathfrak l}a}{mp}\,,
\end{equation*}
as $Q^{2r_p}\ge mp$, $2\sum_iQ^{-(2i+1)}\le3/p$ and $3m\le k$.

(3) The first assertion is shown after Definition~\ref{def:div-hecke}. In the action of~(2), $g_{r_p}$ is $g=\diag(p^{-1}I_{r_p},I)$. The group $\mathsf K=\GL_k(\calO_{\mathfrak l})$ satisfies $\mathsf K\cap g^{-1}\mathsf Kg=P$ and $\mathsf K\cap g\mathsf Kg^{-1}=P^{\mathrm T}$, and the element attached to a coset is $\mathfrak b_1g\mathfrak b_2$ with $\mathfrak b_1,\mathfrak b_2\in\mathsf K$. The exit coset from a class is the image of a Haar-distributed point of~$\mathsf K$ (Lemma~\ref{lem:gau-uniform}(4)), and $P^{\mathrm T}$ is the stabilizer of the coset of~$g$. So, the class stabilizers being trivial, $\mathfrak b_1$ runs once over $\mathsf K/P^{\mathrm T}$ over the cosets from a class, and likewise $\mathfrak b_2$ over $P\backslash\mathsf K$ over those into a class. On the monomials $p^{at_{\mathfrak l}}\varrho(g)=D_w^2$, and $\varrho(x)$ has the matrix $\varrho(x^{\mathrm T})^{\mathrm T}$ in the dual basis of $V_\kappa(\Z)$ (by the relation for the Gram matrix of the monomials). Splitting $D_w^2=D_wD_w$ therefore gives the formula with $\mathcal J_1=(D_w\varrho(\mathfrak b_2))_e$ and $\mathcal J_2=(D_w\varrho(\mathfrak b_1^{\mathrm T}))_e$, whose cosets satisfy the hypothesis of~(2) at every class. Summing~(2) over the classes and the spectator coordinates gives the determinant bound (Lemma~\ref{lem:tr-marked}(1)).
\end{proof}

\section{Closing probabilities at the primes in~\texorpdfstring{$S_{\mathrm H}$}{S\_H}}\label{sec:index}

At every nonsplit prime $p<x_1$, this section bounds from below the limiting probability that the lift of a long closed bridge on the torus of the columns is a closed path on the cover defined by a submodule of columns whose normalized moments are divisible by $p^{\mathcal G_p-2L_p}$ (Proposition~\ref{prop:index}). This lower bound controls the contribution of~$p$ to the logarithmic index of Definition~\ref{def:cmp-index}. Closing probabilities are Haar probabilities of open subgroups. They compose through Haar-distributed points. It therefore suffices to treat one factor of the scaled Hecke operator of Section~\ref{sec:divisibility}. We invert the Gaussian pairing of its end evaluations. We count the residues where the inverse fails using a root estimate and a Gaussian ordering probability.

\paragraph{Closing probabilities.} Let $O$ be the ring of integers of a finite extension of~$\Q_p$, with maximal ideal~$\mathfrak m$, residue field of $q_O$ elements, ramification index $e_O=\len_O(O/pO)$ and valuation~$v$ with $v(p)=1$. Let $\mathcal{V}$ be a free $O$-module of rank~$n$. A $\Z_p$-basis of~$\mathcal{V}$ maps $W\in\Z^{n_O}$, $n_O=n[O:\Z_p]$, to the combination $[W]\in\mathcal{V}$ with coefficients~$W$. Let $t\ge0$ be an integer and $\mathcal{V}'$ a submodule with $p^t\mathcal{V}\subset\mathcal{V}'\subset\mathcal{V}$. A closed bridge on the torus $\R^{n_O}/\Z^{n_O}$ (Definition~\ref{def:torus-bridge}) with winding number~$W$ lifts to a closed path on the cover defined by the lattice $\{W':[W']\in\mathcal{V}'\}$ exactly when $[W]\in\mathcal{V}'$ (Proposition~\ref{prop:dict-return}). Let $\Prob_\infty(\mathcal{V}')$ be the limiting probability of this event as the duration tends to infinity. We write $\operatorname{ix}(\mathcal{V}')=\len_O(\mathcal{V}/\mathcal{V}')/e_O$ for the \textbf{normalized length} of the quotient.

\begin{remark}\label{rem:idx-return}
By Proposition~\ref{prop:dict-cover}, applied to the cover $\R^{n_O}/p^t\Z^{n_O}$ with deck group $\mathcal{V}/p^t\mathcal{V}$, the deck transformation $[W]+p^t\mathcal{V}$ reached by the lift converges in law to the class of a Haar-distributed point~$\mathbf v$ of~$\mathcal{V}$. Hence $\Prob_\infty(\mathcal{V}')=\Prob(\mathbf v\in\mathcal{V}')$. Conditionally on $\mathbf v\in\mathcal{V}'$, the point~$\mathbf v$ is Haar-distributed on~$\mathcal{V}'$, so the limiting probabilities multiply along chains (the chain rule). By Proposition~\ref{prop:dict-return} or the proof of Lemma~\ref{lem:idx-exponent}(1), we have $\Prob_\infty(\mathcal{V}')=q_O^{-\len_O(\mathcal{V}/\mathcal{V}')}$. Thus $\operatorname{ix}(\mathcal{V}')=-\log\Prob_\infty(\mathcal{V}')/(e_O\log q_O)$, and normalized lengths of the successive quotients add along chains. If $\mathcal{V}'=\bigoplus_iz_iOe_i$ in a Smith basis~$(e_i)$ of~$\mathcal{V}$, then $\operatorname{ix}(\mathcal{V}')=\sum_iv(z_i)$. We put $\operatorname{ix}(O'\otimes_O\mathcal{V}')=\operatorname{ix}(\mathcal{V}')$ for valuation rings $O'\supset O$, which by the Smith form does not depend on~$O$.
\end{remark}

\begin{lemma}\label{lem:idx-exponent}
Let $t\ge0$ be an integer and $A,A'$ endomorphisms of~$\mathcal{V}$.
\begin{enumerate}
\item The limiting probability satisfies $\Prob_\infty(A\mathcal{V}+p^t\mathcal{V})\ge q_O^{-e_Ov(\det A)}$.
\item The limiting probabilities satisfy $\Prob_\infty(AA'\mathcal{V}+p^t\mathcal{V})\ge\Prob_\infty(A\mathcal{V}+p^t\mathcal{V})\,\Prob_\infty(A'\mathcal{V}+p^t\mathcal{V})$.
\item If $p^t\mathcal{V}\subset\mathcal{V}'\subset\mathcal{V}$ and $O'\supset O$ is a valuation ring whose valuation extends~$v$, then for all $u_1,\dots,u_l\in O'\otimes_O\mathcal{V}$ there is $(c_{ij})\in M_l(O')$ with $v(\det(c_{ij}))\le\operatorname{ix}(\mathcal{V}')$ and $\sum_jc_{ij}u_j\in O'\otimes_O\mathcal{V}'$ for all~$i$.
\item If $c'\ge0$ is an integer and $S\subset\mathcal{V}$ a submodule generated by $n_1$ elements with $p^{c'}\mathcal{V}\subset A\mathcal{V}+S$, then $\Prob_\infty(A\mathcal{V}+p^t\mathcal{V})\ge q_O^{-e_O(c'n+tn_1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathbf v$ be Haar-distributed on~$\mathcal{V}$. (1) In a Smith form $A=U\diag(z_i)U'$, the coordinates of $U^{-1}\mathbf v$ are independent Haar-distributed points of~$O$, and the $i$-th lies in~$z_iO$ when its first $e_Ov(z_i)$ digits in base a uniformizer, which are independent and uniform, vanish, and hence $\Prob(\mathbf v\in A\mathcal{V})=q_O^{-e_Ov(\det A)}$. (2) Given $\mathbf v\in A\mathcal{V}+p^t\mathcal{V}$, $\mathbf v$ is Haar-distributed on this open subgroup, like $A\mathbf u+p^t\mathbf u'$ for independent Haar-distributed $\mathbf u,\mathbf u'$ (invariance), which lies in $AA'\mathcal{V}+p^t\mathcal{V}$ if $\mathbf u\in A'\mathcal{V}+p^t\mathcal{V}$. (3) If the~$u_j$ have coordinates in the ring of integers $O''\subset O'$ of a finite extension of the fraction field of~$O$, as when $O'=O_\iota$, let the rows of $(c_{ij})$ be a basis of $\Lambda=\{c\in O''^{\,l}:\sum_jc_ju_j\in O''\otimes_O\mathcal{V}'\}$. For $\mathbf c$ Haar-distributed on~$O''^{\,l}$ the class of $\sum_j\mathbf c_ju_j$ modulo $O''\otimes_O\mathcal{V}'$ is uniform on a subgroup (invariance), so $q_{O''}^{-e_{O''}v(\det(c_{ij}))}=\Prob(\mathbf c\in\Lambda)\ge\Prob_\infty(O''\otimes_O\mathcal{V}')$ by~(1). For general $O'$, take a Smith basis $\mathcal{V}'=\bigoplus_iz_iOe_i$ and clear each coordinate in turn with the member of least valuation there and multiply it by~$z_i$. (4) Let $s_1,\dots,s_{n_1}$ be generators of~$S$. Let $(\mathbf u,\mathbf u',\mathbf u'')$ be Haar-distributed on $\mathcal{V}\times O^{n_1}\times\mathcal{V}$. Put $H=A\mathcal{V}+S+p^t\mathcal{V}\supset p^{c'}\mathcal{V}$. Given $\mathbf v\in H$, the point~$\mathbf v$ has the Haar law of~$H$. The random sum $A\mathbf u+\sum_i\mathbf u'_is_i+p^t\mathbf u''$ has the same law. If $\mathbf u'\in p^tO^{n_1}$, this sum lies in $A\mathcal{V}+p^t\mathcal{V}$. By~(1), therefore, $\Prob(\mathbf v\in A\mathcal{V}+p^t\mathcal{V})\ge\Prob(\mathbf v\in p^{c'}\mathcal{V})\Prob(\mathbf u'\in p^tO^{n_1})=q_O^{-e_O(c'n+tn_1)}$.
\end{proof}

From now on $p$ and~$\iota$ are as in Proposition~\ref{prop:index}, and $O\subset O_\iota$ is the ring of integers of the extension of~$\Q_p$ generated by~$\sqrt p$ and the closure of the image of the Galois field~$E$, which contains the values of the maps~$\iota_s$ and the entries of the operators~$\widetilde{\mathbf T}_{\mathfrak l}$ on columns (Lemma~\ref{lem:div-ends}(1),~(3)). The bridges live on the torus of the module~$\mathcal{V}_O$ of columns with coordinates in~$O$, and $\mathcal{V}_\iota=O_\iota\otimes_O\mathcal{V}_O$ has rank~$n_0$. We use $S_{\mathrm H}$, $\mathsf{ord}_p$ and~$L_p$ as in Section~\ref{subsec:nor-gains}. The remaining notation is that of Section~\ref{sec:divisibility}, in particular $j_p=\lceil2mn_Fa/p\rceil$.

\begin{proposition}\label{prop:index}
Let $x$ be large, depending only on $M$, $d$ and~$\eps$. Let $p<x_1$ be a prime with $\chi_d(p)\ne1$. Let $\iota\colon\C\to\Qbar_p$ be an isomorphism. If $p\notin S_{\mathrm H}$, put $\mathcal{V}'_\iota=\mathcal{V}_\iota$. If $p\in S_{\mathrm H}$, put $\mathcal{V}'_\iota=\widetilde{\mathbf T}_p^{\,m}\mathcal{V}_\iota+p^{j_p}\mathcal{V}_\iota$.
\begin{enumerate}
\item The lift of a closed bridge on the torus of~$\mathcal{V}_O$ to the cover defined by the winding numbers in~$\mathcal{V}'_\iota$ is a closed path with limiting probability at least $q_O^{-3e_OL_pn_0}$. Equivalently, $\operatorname{ix}(\mathcal{V}'_\iota)\le3L_pn_0$.
\item For every twist~$\vartheta$ of conductor prime to~$p$ and every finitely supported~$\Psi$ satisfying~(G1)--(G5) for~$\vartheta$, $v_\iota(\mathcal D_\vartheta(\Psi)[W])\ge\mathcal G_p-2L_p$ for the winding numbers~$W$ of the bridges whose lifts to the cover of~(1) are closed paths.
\item For every finite family $\phi_1,\dots,\phi_l\in\mathcal{V}_\iota$ there is a matrix $(c_{ij})\in M_l(O_\iota)$. This matrix is independent of~$\vartheta$ and~$\Psi$. It satisfies $v_\iota(\det(c_{ij}))\le3L_pn_0$. For every~$i$ and all $\vartheta,\Psi$ as in~(2), it also satisfies $v_\iota(\mathcal D_\vartheta(\Psi)\sum_jc_{ij}\phi_j)\ge\mathcal G_p-2L_p$.
\end{enumerate}
\end{proposition}

\subsection{Evaluations at the classes joined by the cosets}\label{subsec:idx-residue}

We prove the root estimate (Lemma~\ref{lem:idx-root}) and count the residues of the evaluations (Lemma~\ref{lem:idx-residue}). Until Section~\ref{subsec:idx-served} we fix a prime $p\in S_{\mathrm H}$, an isomorphism $\iota\colon\C\to\Qbar_p$ and a place $\mathfrak l\in\Sigma_p$. We use the notation of Lemma~\ref{lem:div-ends}. So $Q=p^{\mathsf{ord}_p}\ge13$ (Section~\ref{subsec:dat-parameters}), $\calO_{\mathfrak l}$ has maximal ideal $p\calO_{\mathfrak l}$ and residue field~$\F_{q_{\mathfrak l}}$, and $\iota_s(z)^{Q^j}\equiv\iota_{s+j}(z)\pmod p$, indices~$s$ being taken modulo~$2t_{\mathfrak l}$. Let $V=\mathcal P_a\otimes O$, with monomial basis~$(X^\beta)$, where $\beta(X)$ is the exponent of a variable~$X$ in~$X^\beta$. For the set $\mathcal I_{\mathfrak l}$ and degree $\deg_{\mathfrak l}$ defined in Section~\ref{subsec:div-ends}, $\deg_{\mathfrak l}\beta\le2t_{\mathfrak l}a$. Let $\mathfrak L$ be the block diagonal subgroup of $\GL_k(\calO_{\mathfrak l})$ for the blocks $\{0,\dots,r_p-1\}$ and $\{r_p,\dots,k-1\}$. The components $D_w\varrho(g_e)\phi_e$ of the end maps $\mathcal J_i=\mathsf Q_id_i$ of Lemma~\ref{lem:div-ends}(3) are the \textbf{evaluations} of a column~$\phi$ at the two classes joined by each coset~$e$, and $\mathsf Q_i^\dagger$ is an integral left inverse of~$\mathsf Q_i$.

\paragraph{Root weights and levels.} For adjacent coordinates $(i_0,i_0+1)$ let $X^+_s$ be $X_{i_0+1,s}$ for even and $X_{i_0,s}$ for odd~$s$, and $X^-_s$ the other variable. For an index~$s_0$ let $\langle s-s_0\rangle\in\{0,\dots,2t_{\mathfrak l}-1\}$ be the residue of $s-s_0$, $\gamma_s=Q^{\langle s-s_0\rangle}$ for $s\ne s_0$ and $\gamma_{s_0}=q_{\mathfrak l}$, and, for real arrays~$\beta$,
\begin{equation}\label{eq:idx-weight}
 \mathrm{wt}^{i_0}_{s_0}(\beta)=\frac1{q_{\mathfrak l}}\sum_s\bigl(\gamma_s\,\beta(X^+_s)-Q^{\langle s-s_0\rangle}\beta(X^-_s)\bigr)\,,
\end{equation}
whose coefficients lie in $[-1/Q,1]$. For the pair $(r_p-1,r_p)$, for which the indices of $X^+_s$ lie in~$\mathcal I_{\mathfrak l}$ and those of $X^-_s$ lie outside it, we write $\mathrm{wt}_{s_0}$. For real~$y$ and an ideal~$I$ of~$O$, let $\mathcal N(y,I)$ be the set of $F\in V$ with $(\varrho(g)F)_\beta\in I$ whenever $g\in\mathfrak L$ and $\max_{s_0}\mathrm{wt}_{s_0}(\beta)>y$. The set $\mathcal N(y,0)$ is defined alike over $O/\mathfrak m$, and a vector of~$\mathcal K$ lies in $\mathcal N(y,I)$ if its components do. Given real weights $\lambda(X)$ of the variables and $\lambda(\beta)=\sum_X\beta(X)\lambda(X)$, a polynomial~$F$ has level~$y$ if $w^{\max(0,\lceil y-\lambda(\beta)\rceil)}\mid F_\beta$ for all~$\beta$ (over $O/\mathfrak m$ with $w=0$, $0^0=1$). Levels add under multiplication, so substituting for each variable~$X$ a polynomial of level~$\lambda(X)$ preserves levels.

\begin{lemma}[Root estimate]\label{lem:idx-root}
Let $\mathfrak L'$ be the group of block diagonal elements of $\GL_k(\calO_{\mathfrak l})$ for blocks of coordinates with $i_0$ and~$i_0+1$ in one block, $s_0$ an index, $\lambda$ weights of the variables with $\frac25\le\lambda(X^+_s)-\lambda(X^-_s)\le\frac85$ for all~$s$, and $l_0\ge0$ an integer. Let $F$ be a polynomial over $O$ or $O/\mathfrak m$ in the variables~$X_{i,s}$, and $\alpha$ an exponent with $w^{l_0+1}\nmid F_\alpha$. If $\varrho(g)F$ has level $l_0+\lambda(\alpha)$ for every $g\in\mathfrak L'$, then $\mathrm{wt}^{i_0}_{s_0}(\alpha)\le0$.
\end{lemma}

\begin{proof}
Put $\varsigma=(\lambda(X^+_{s_0})-\lambda(X^-_{s_0}))/q_{\mathfrak l}$, $\eta_s=q_{\mathfrak l}Q^{\langle s-s_0\rangle}$, and, for $F$ over $O/\mathfrak m$, replace $O/w^{l_0+1}$ by $O/\mathfrak m$. Let $\psi_1$ fix the variables outside the pair, map $X^+_{s_0}\mapsto X^-_{s_0}$, $X^-_{s_0}\mapsto X^-_{s_0}X_\ast^{q_{\mathfrak l}}$ ($X_\ast$ a new variable) and, for $s\ne s_0$, $X^+_s\mapsto X^+_s+(-1)^{s-s_0}X^-_s$, $X^-_s\mapsto X^-_sX_\ast^{\eta_s}+(-1)^{s-s_0}X^+_sX_\ast^{\eta_s/q_{\mathfrak l}}$. The map $\psi_0$ keeps the first monomial of each image. For the weights $-\varsigma$ of~$X_\ast$ and $\lambda(X^-_s)+\varsigma\eta_s$ of~$X^-_s$, $\psi_0(X)$ has weight~$\lambda(X)$ and the other monomials have weight at least $\lambda(X)+\frac1{20}$, as $\varsigma\eta_s\ge\frac25Q$, $\varsigma\gamma_s\le\frac8{5Q}$ ($s\ne s_0$) and $Q\ge13$. So the coefficient $h\in(O/w^{l_0+1})[X_\ast]$ of~$X^{\check\alpha}$ in~$\psi_1(F)$, $\check\alpha$ being~$\alpha$ with the exponent of~$X^+_{s_0}$ moved to~$X^-_{s_0}$, has degree $\eta^-=\sum_s\eta_s\alpha(X^-_s)$ and top coefficient~$F_\alpha$, as $X^{\check\alpha}X_\ast^j$ has weight $\lambda(\alpha)+\varsigma(\eta^--j)$ and the exponent of~$X_\ast$ in $\psi_0(X^\beta)$, $\check\beta=\check\alpha$, determines~$\beta$.

For $z\in\calO_{\mathfrak l}$ let $g_z\in\mathfrak L'$ be the transposition of $i_0,i_0+1$ times the elementary matrix with entry $(-1)^{s_0+1}z$ at $(i_0,i_0+1)$, so that $\varrho(g_z)$ maps $X^-_s\mapsto X^+_s$ and $X^+_s\mapsto X^-_s-(-1)^{s-s_0}\iota_s(z)X^+_s$. Let $\psi_z$ be $\varrho(g_z)$ followed by~$\psi_1$ and by $X_\ast\mapsto X_\ast+\iota_{s_0}(z)$, and $\psi'$ the interchange of~$X^+_s$ and~$X^-_s$ at all indices followed by~$\psi_1$. By the binomial theorem modulo~$p$ and $\iota_{s_0}(z)^{Q^j}\equiv\iota_{s_0+j}(z)$, $\psi_z(X)-\psi'(X)$ has coefficients in $w^2O$. For the weights $\varsigma$ of~$X_\ast$ and $\lambda(X^+_s)-\varsigma\gamma_s$ of~$X^+_s$, the monomials of~$\psi'(X)$ have weight at least~$\lambda(X)$ and those of $\psi_z(X)-\psi'(X)$ at least $\lambda(X)-\frac85$, so $\psi_z$ preserves levels. It maps $\varrho(g_z)^{-1}F$ to $\psi_1(F)$ at $X_\ast+\iota_{s_0}(z)$, where $X^{\check\alpha}X_\ast^j$ has weight $\lambda(\alpha)+\varsigma(j-\eta^+)$, $\eta^+=\sum_s\gamma_s\alpha(X^+_s)$, so that $(X_\ast-\iota_{s_0}(z))^{\eta^+}$ divides~$h$.

Write $h=\sum_nc_nX_\ast^n$. Then $c_{\eta^-}=F_\alpha$, and $c_n=0$ for $n<\eta^+$ by the preceding divisibility at $z=0$. For $\boldsymbol\zeta$ uniform on $\mu_{q_{\mathfrak l}-1}(O)=\iota_{s_0}(\mu_{q_{\mathfrak l}-1}(\calO_{\mathfrak l}))$, $\E[\boldsymbol\zeta^j]=0$ unless $q_{\mathfrak l}-1$ divides~$j$ (Lemma~\ref{lem:dict-phase}(1), as $\zeta-1$ is a unit for $\zeta\ne1$). The same divisibility shows that the coefficient $\sum_n\binom nic_n\boldsymbol\zeta^{\,n-i}$ of~$X_\ast^i$ in $h(X_\ast+\boldsymbol\zeta)$ vanishes for $i<\eta^+$, and its mean against $\boldsymbol\zeta^{\,i-\rho}$ gives $\sum_{n\equiv\rho}\binom nic_n=0$ for each residue~$\rho$ modulo $q_{\mathfrak l}-1$. If $\eta^-<q_{\mathfrak l}\eta^+$, the $n\equiv\eta^-$ in $[\eta^+,\eta^-]$ are $n_j=\eta^--j(q_{\mathfrak l}-1)$, $j<e'\le\eta^+$, and the equations for $i<e'$ have unit determinant $\pm(q_{\mathfrak l}-1)^{\binom{e'}2}$ (Vandermonde), so $F_\alpha=c_{\eta^-}$ would vanish. Hence $q_{\mathfrak l}\eta^+\le\eta^-$, which is the claim.
\end{proof}

\begin{lemma}\label{lem:idx-residue}
\begin{enumerate}
\item For every integer $c'\ge0$ and real $y\ge2c'$, the images of $\mathsf Q_1$ and~$\mathsf Q_2$ lie in $\mathcal N(y,(w^{c'}))$.
\item If $0<\kappa_\star\le1\le y_\star$, $2(2t_{\mathfrak l}+2)k\le\kappa_\star y_\star$ and $(y_\star+2t_{\mathfrak l}(k+1))kQ^{3r_p}+k+2\le a/y_\star$, then $[\GL_k(\calO_{\mathfrak l}):P]\dim\mathcal N(y_\star,0)\le(1+\kappa_\star)\binom{a+k-1}{k-1}^{2t_{\mathfrak l}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal J=\mathsf Qd$ be an end map and $c_0=2t_{\mathfrak l}a$. As $D_w\varrho(g_0)D_w^{-1}$ is integral for $g_0\in P$ (entries lowering $\deg_{\mathfrak l}$ lie in~$pO$), the hypothesis of Lemma~\ref{lem:div-ends}(2) on the cosets shows that a divisor of~$\mathcal J\phi$ in~$O$ divides every $w^{\deg_{\mathfrak l}\beta}(\varrho(g')\phi_e)_\beta$. At $g'=1$ the elementary divisors of~$d$ therefore divide~$w^{c_0}$, so each column of~$\mathsf Q$ is $w^{-c_0}\mathcal J\phi$ with $\phi$ integral and $w^{c_0-\deg_{\mathfrak l}\beta}\mid(\varrho(g')F)_\beta$ for the values~$F$ of~$\phi$. Put $\lambda(X)=\ind[X\in\{X_{i,s}:(i,s)\in\mathcal I_{\mathfrak l}\}]-\frac12\mathrm{wt}_{s_0}(X)$, where $\mathrm{wt}_{s_0}(X)$ is the coefficient of~$X$ in~\eqref{eq:idx-weight}, so that $\lambda(X^+_s)-\lambda(X^-_s)\in[\frac25,1]$. Then every $\varrho(g')F$ has level~$c_0$. Indeed, let $w^{l_\beta}$ be the largest power up to $w^{\max(0,\lceil c_0-\lambda(\beta)\rceil)}$ dividing all $(\varrho(g')F)_\beta$. At a~$\beta$ minimizing $l_\beta+\lambda(\beta)$, either $l_\beta$ reaches its bound, or Lemma~\ref{lem:idx-root} ($\mathfrak L'=\GL_k(\calO_{\mathfrak l})$, $l_0=l_\beta$) gives $\mathrm{wt}_{s_0}(\beta)\le0$, so that $l_\beta+\lambda(\beta)\ge(c_0-\deg_{\mathfrak l}\beta)+\deg_{\mathfrak l}\beta$. As $\mathfrak L$ commutes with~$D_w$, the $\beta$-coefficients of the $\varrho(\mathfrak L)$-transforms of the components of these columns are the $w^{\deg_{\mathfrak l}\beta-c_0}(\varrho(gg_e)F)_\beta$. They are divisible by $w^{\lceil\mathrm{wt}_{s_0}(\beta)/2\rceil}$ if $\mathrm{wt}_{s_0}(\beta)\ge0$, hence by~$w^{c'}$ if $\mathrm{wt}_{s_0}(\beta)>y$.

(2) Residues are lattice points of a cone whose volume is a Gaussian probability. We work over $O/\mathfrak m$, where the action factors through~$\F_{q_{\mathfrak l}}$. Let $y'=y_\star+2t_{\mathfrak l}(k+1)$, and let $C(y)$ be the cone of real arrays with $\mathrm{wt}_{s_0}\le y$ and $\mathrm{wt}^{i_0}_{s_0}\le0$ for all~$s_0$ and all $i_0\ne r_p-1$. Let $A$ be the set of arrays $\beta\ge0$ with sums $\sum_i\beta_{i,s}\in[a+k,a+k+1]$, $\mathfrak I$ the group of elements of $\GL_k(\calO_{\mathfrak l})$ with lower triangular reduction, and $R$ a set of representatives of $(\mathfrak I\cap\mathfrak L)\backslash\mathfrak L$.

For $j\ge1$ map an array $(F_{\xi})$ in $\mathcal N(y_\star,0)$, indexed by the arrays~$\xi$ of integers in $[0,q_{\mathfrak l}^{\,j})$, to $F^\sharp=\sum_{\xi}X^{\xi^\sharp}F_{\xi}(X^{q_{\mathfrak l}^j})$, where $\xi^\sharp$ adds to each $\xi_{r_p-1,s}$ the multiple of~$q_{\mathfrak l}^{\,j}$ putting the sums over~$i$ at each~$s$ in $[kq_{\mathfrak l}^{\,j},(k+1)q_{\mathfrak l}^{\,j})$. If $(F_{\xi})\ne0$, an exponent~$\alpha$ with least $\lambda(\alpha)=\sum_{i,s}(-1)^si\,\alpha_{i,s}$ in the supports of the $\varrho(g)F^\sharp$, $g\in R$, lies in $q_{\mathfrak l}^{\,j}(C(y')\cap A)$, as $\varrho(g)$ commutes with $q_{\mathfrak l}^{\,j}$-th powers and, $\varrho(\mathfrak I\cap\mathfrak L)$ not lowering~$\lambda$, Lemma~\ref{lem:idx-root} ($\mathfrak L'=\mathfrak L$, $l_0=0$) applies for $i_0\ne r_p-1$. Counting dimensions and letting $j\to\infty$ (Riemann sums at the rounding of a uniform point of a box) gives $\dim\mathcal N(y_\star,0)\le\abs{R}\vol(C(y')\cap A)$.

For tuples $\pi=(\pi_s)_s$ of permutations of $\{0,\dots,k-1\}$ and real arrays~$\zeta$ let $(\zeta\circ\pi)_{i,s}=\zeta_{\pi_s(i),s}$ and $(\mathrm S_\pi\zeta)_{i,s}=(-1)^s(Q\zeta_{i,s+1}-\zeta_{\pi_s(i),s})$. By telescoping, $\mathrm{wt}^{i_0}_{s_0}(\mathrm S_1\zeta)=(1-q_{\mathfrak l}^{-1})((\mathrm S_1\zeta)(X^+_{s_0})-\zeta_{i_0,s_0}+\zeta_{i_0+1,s_0})$. Hence translation by $y'\mathrm S_1\zeta^\circ$, $\zeta^\circ_{i,s}=2Q^{2(r_p-1-i)+\ind[s\text{ odd}]}\ind[i<r_p]$, maps $C(y')\cap A$ into $C(0)\cap A'$, $A'=\{\beta\ge0:\sum_i\beta_{i,s}\in[\delta_s-1,\delta_s]\}$ with $\delta_s\le a+a/y_\star$ by the second hypothesis. Moreover, $\mathrm S_1\zeta\in C(0)$, $\mathrm S_1\zeta>0$ say that the columns $\zeta_{\cdot,s}$ and $Q\zeta_{\cdot,s+1}$ interlace. The indicator that the sorted columns of~$\zeta$ interlace is thus $\sum_\pi\ind[\mathrm S_1(\zeta\circ\pi)\in C(0),\,\mathrm S_1(\zeta\circ\pi)>0]$, and, as a product of determinants of step matrices, $\sum_\pi\sgn(\pi)\ind[\mathrm S_\pi\zeta>0]$ off a null set, $\sgn\pi=\prod_s\sgn\pi_s$. Integrate both over the~$\zeta$ whose $\mathrm S_1\zeta$ has sums over~$i$ at each~$s$ in $[\delta_s-1,\delta_s]$, which $\beta=\mathrm S_1(\zeta\circ\pi)$ and $\beta=\mathrm S_\pi\zeta$ carry onto the slabs of~$A'$, as $\pi$ permutes entries within columns. With $\abs{\det\mathrm S_\pi}=q_{\mathfrak l}^{\,k}\abs{\det(1-q_{\mathfrak l}^{-1}\pi_{2t_{\mathfrak l}-1}\cdots\pi_0)}$, this gives
\begin{equation}\label{eq:idx-fraction}
 \frac{\vol(C(0)\cap A')}{\vol(A')}=\frac{\abs{\det(1-q_{\mathfrak l}^{-1})}}{k!}\sum_{\pi\in S_k}\frac{\sgn\pi}{\abs{\det(1-q_{\mathfrak l}^{-1}\pi)}}\,.
\end{equation}
By the same argument for one index~$s$ with multiplier~$q_{\mathfrak l}$, this is the fraction of every slab $\{\beta\in[0,\infty)^k:\sum_i\beta_i\in[\delta-1,\delta]\}$ occupied by the cone $\{\beta_0\ge q_{\mathfrak l}\beta_1\ge\dots\ge q_{\mathfrak l}^{\,k-1}\beta_{k-1}\}$. The squared moduli of a standard Gaussian vector~$Z$ of~$\C^k$ are independent exponential variables with mean one (Lemma~\ref{lem:gau-moments}), uniform on a simplex given their sum. As the cone is stable under dilations, integrating out $\abs{Z_0}^2,\dots,\abs{Z_{k-1}}^2$ in turn gives the fraction
\begin{equation*}
 \Prob\bigl(\abs{Z_0}^2\ge q_{\mathfrak l}\abs{Z_1}^2\ge\dots\ge q_{\mathfrak l}^{\,k-1}\abs{Z_{k-1}}^2\bigr)=\prod_{j=1}^k\frac{q_{\mathfrak l}-1}{q_{\mathfrak l}^{\,j}-1}\,.
\end{equation*}

As $\mathfrak L,\mathfrak I\subset P$, $[\GL_k(\calO_{\mathfrak l}):P]\abs{R}\le[\GL_k(\calO_{\mathfrak l}):\mathfrak I]$, the reciprocal of the probability that a uniform element of $\GL_k(\F_{q_{\mathfrak l}})$ is lower triangular, which by the chain rule (the image of~$e_{k-1}$ is a uniform nonzero vector, and one passes to the quotient) is $\prod_{j\le k}(q_{\mathfrak l}-1)/(q_{\mathfrak l}^{\,j}-1)$, the Gaussian ordering probability. So $[\GL_k(\calO_{\mathfrak l}):P]\dim\mathcal N(y_\star,0)\le\vol(A')\le(1+1/y_\star)^{2t_{\mathfrak l}(k-1)}\binom{a+k-1}{k-1}^{2t_{\mathfrak l}}$, and the first factor is at most $e^{\kappa_\star/2}\le1+\kappa_\star$ by the first hypothesis.
\end{proof}

\subsection{An approximate inverse of the pairing}\label{subsec:idx-inverse}

We construct an approximate inverse of the Fock pairing (Lemma~\ref{lem:idx-inverse}). Put $c_\star=4(k+k^2)\mathsf{ord}_pt_{\mathfrak l}^2$, $c=2c_\star+2$ and $D_\star=2t_{\mathfrak l}ak(t_{\mathfrak l}+2)Q^{t_{\mathfrak l}}$, so that $p^{c_\star}=q_{\mathfrak l}^{\,2t_{\mathfrak l}(k+k^2)}$ and $w^c=p^{c_\star}w\cdot w$. For an exponent~$\nu$ of degree $\delta<q_{\mathfrak l}$ in $n'$ variables, $\sigma_\nu=q_{\mathfrak l}^{\,n'}\nu!/\delta!$ lies in~$\Z_{(p)}$, as a multinomial coefficient is a product of $n'-1$ binomial coefficients, each of $p$-adic valuation at most $\log_p\delta<2\mathsf{ord}_pt_{\mathfrak l}$ by Legendre's formula.

\paragraph{The Fock pairing.} For an $n'\times n'$ matrix~$A$ and a polynomial~$F$ in a row~$X$ of $n'$ variables put $A\cdot F(X)=F(XA)$. For a standard Gaussian row~$Z$ of~$\C^{n'}$, the operator $A^*\cdot{}$ is adjoint to $A\cdot{}$ for the pairing $\E[\overline{F(Z)}F'(Z)]$, by Lemma~\ref{lem:gau-moments}(1) on powers of linear forms, which span by~\eqref{eq:gau-monomials}. Comparing coefficients~$[X^\nu]$ by~\eqref{eq:gau-monomials} gives an identity of integer polynomials in~$A$ which, multiplied by $q_{\mathfrak l}^{\,n'}/\delta!$, becomes over~$O$, for $\abs\nu=\abs{\nu'}=\delta<q_{\mathfrak l}$,
\begin{equation}\label{eq:idx-adjoint}
 \sigma_\nu\,[X^\nu](A\cdot X^{\nu'})=\sigma_{\nu'}\,[X^{\nu'}](A^{\mathrm T}\cdot X^\nu)\,.
\end{equation}
Let $\mathsf B$ be diagonal on~$V$ with entries $\mathsf b_\beta=\prod_s\sigma_{\beta_{\cdot,s}}$, $\beta_{\cdot,s}$ being the part of~$\beta$ at the index~$s$ ($n'=k$, and $\delta=a<q_{\mathfrak l}$ under the hypothesis of Lemma~\ref{lem:idx-inverse}). As $\varrho(g)$ acts at the index~$s$ by $g_s\cdot{}$ and $(g^{\mathrm T})_s=(g_s)^{\mathrm T}$, \eqref{eq:idx-adjoint} gives $\mathsf B\varrho(g^{\mathrm T})=\varrho(g)^{\mathrm T}\mathsf B$.

\begin{lemma}[Inverse pairing]\label{lem:idx-inverse}
Let $y_\star\in\R$ and $2t_{\mathfrak l}ak(t_{\mathfrak l}+2)+a+k<Q^{t_{\mathfrak l}}$. There is a matrix~$\mathfrak Z$ over~$O$ on~$V$ with $\mathfrak ZV\subset\mathcal N(y_\star,(w^c))$ and $F^{\mathrm T}\mathsf B\mathfrak ZF'\equiv p^{c_\star}F^{\mathrm T}F'\pmod{w^c}$ for all $F\in\mathcal N(y_\star-4c-2,(w^c))$ and $F'\in V$.
\end{lemma}

\begin{proof}
The hypothesis gives $a<q_{\mathfrak l}$, $D_\star+k<q_{\mathfrak l}$ and $2t_{\mathfrak l}ak(t_{\mathfrak l}+2)\le Q^{t_{\mathfrak l}}$. The matrix~$\mathfrak Z$ applies to Frobenius products, at each index, invariant linear forms that remove high root weights.

Let $\Xi$ be a $k\times k$ matrix of variables and, for an exponent~$\nu$ of its entries, $\mathrm{rw}(\nu)=Q^{-t_{\mathfrak l}}\sum_{i,i'}\nu_{ii'}\mathrm{sg}(i)$ and $\mathrm{cw}(\nu)=Q^{-t_{\mathfrak l}}\sum_{i,i'}\nu_{ii'}\mathrm{sg}(i')$, where $\mathrm{sg}(r_p)=-\mathrm{sg}(r_p-1)=1$ and $\mathrm{sg}=0$ otherwise. For $\abs\nu=\delta\le D_\star$ let $C_\nu$ be the coefficient of~$\Xi^\nu$ in~$\Xi'^{\otimes\delta}$, $\Xi'$ the transpose of the block diagonal part of~$\Xi$ ($C_\nu$ maps $e_{i_1}\otimes\dots\otimes e_{i_{\delta}}$ of weight $Q^{-t_{\mathfrak l}}\sum_l\mathrm{sg}(i_l)=\mathrm{rw}(\nu)$ to weight $\mathrm{cw}(\nu)$ and kills the others). For $H\subset\R$ let $Y$ be the $O$-span of the $C_\nu u$, $u$ of weight in~$H$, and $\tr_{H}(F)=\sum_{\delta\le D_\star}\tr(C(F)|_{Y})$, $C(F)=\sum_{\abs\nu=\delta}\sigma_\nu([\Xi^\nu]F)C_\nu$ ($\sigma_\nu$ for the $k^2$ entries). For $A=\iota_s(g)$, $g\in\mathfrak L$, the $A^{\otimes\delta}=\sum_\nu(A^{\mathrm T})^\nu C_\nu$ span the same $O$-module as the~$C_\nu$, by the Schwartz--Zippel bound for a uniformly distributed block diagonal matrix over~$\F_{q_{\mathfrak l}}$, as $\delta+k<q_{\mathfrak l}$. So $Y$ is stable under the~$C_\nu$ and spanned by the $A^{\otimes\delta}u$. With $F\circ\mathrm{cj}_{s,g}=F(A^{-1}\Xi A)$, \eqref{eq:idx-adjoint} for the $k^2$ entries gives $C(F\circ\mathrm{cj}_{s,g})=A^{\otimes\delta}C(F)A^{-\otimes\delta}$, hence, at every index, (F1) $\tr_{H}(F\circ\mathrm{cj}_{s,g})=\tr_{H}(F)$. (F2) $\tr_{H}(\Xi^\nu)=0$ if $\mathrm{rw}(\nu)\ne\mathrm{cw}(\nu)$, by~(F1) at $\diag(\boldsymbol\omega^{\mathrm{sg}(i)})_i$, $\boldsymbol\omega$ uniform on $\mu_{q_{\mathfrak l}-1}(\calO_{\mathfrak l})$, which multiplies $\Xi^\nu$ by $\iota_s(\boldsymbol\omega)^N$, $N=Q^{t_{\mathfrak l}}(\mathrm{cw}(\nu)-\mathrm{rw}(\nu))$, of mean zero by the Teichm\"uller-unit calculation in the proof of Lemma~\ref{lem:idx-root}: $0<\abs N\le\abs\nu<q_{\mathfrak l}-1$ unless $\tr_{H}(\Xi^\nu)=0$ by definition. As $C_\nu$ maps into~$Y$ for $\mathrm{rw}(\nu)\in H$ and $\tr\Xi'^{\otimes\delta}=(\tr\Xi)^{\delta}$, we get (F3) $\tr_{H}(\Xi^\nu)=q_{\mathfrak l}^{\,k^2}\ind[\nu\text{ diagonal}]$ if $\mathrm{rw}(\nu)\in H$ and $\abs\nu\le D_\star$; (F4) computing traces in a basis of~$Y$ made of combinations of the $A^{\otimes\delta}u$, $\tr_{H}$ is an $O$-combination of forms $F\mapsto\eta(F\circ\mathrm{cj}_{s,g})$ with $\eta$ integral and vanishing at the~$\Xi^\nu$ with $\mathrm{rw}(\nu)\notin H$.

Let $\Xi_s$ be independent matrices of variables, one for each index, and $\mathrm{Fr}(s,j)$ the matrix of $Q^j$-th powers of the entries of~$\Xi_{s-j}$. Let row~$i$ of~$R_s$ be row~$i$ of $\mathrm{Fr}(s,n_{i,s}-1)\cdots\mathrm{Fr}(s,0)$, $n_{i,s}=t_{\mathfrak l}+\ind[(i,s)\in\mathcal I_{\mathfrak l}]$, for even~$s$ and of its transposed adjugate for odd~$s$, and $\Phi$ the matrix on~$V$ of the substitution of $X_{\cdot,s}R_s$ for the row~$X_{\cdot,s}$ of variables at each index. Its entries have degree at most $2t_{\mathfrak l}ak(t_{\mathfrak l}+1)Q^{t_{\mathfrak l}}\le D_\star$ in each~$\Xi_s$, and $\Phi=1$ at $\Xi_s=1$. As the conjugations telescope and $n_{i,s}$ is constant on the blocks, for $g\in\mathfrak L$ the substitution $\Xi_s\mapsto\iota_s(g)^{-1}\Xi_s\iota_s(g)$ maps~$\Phi$ to $\varrho(g)^{-1}\Phi_g\varrho(g)$, where $\Phi_g$ is built in the same way from the entrywise powers $\mathrm{Fr}_g(s,j)=\iota_s(g)(\iota_{s-j}(g)^{-1}\Xi_{s-j}\iota_{s-j}(g))^{(Q^j)}\iota_s(g)^{-1}$.

Let $g\in\mathfrak L$, $s_0$ an index, $\beta$ an exponent of~$V$, and $\nu=(\nu_s)_s$ an exponent of the entries of the~$\Xi_s$ with $\mathrm{rw}(\nu_s)=\mathrm{cw}(\nu_s)$ for $s\ne s_0$ and $\abs{\mathrm{wt}_{s_0+t_{\mathfrak l}}(\beta)-\mathrm{rw}(\nu_{s_0})}>2c+1$. Then $w^c$ divides the coefficient of~$\Xi^\nu$ in row~$\beta$ of~$\Phi_g$. Indeed, with $\pm$ the sign of the difference and $\mathfrak w(i)=\pm\mathrm{sg}(i)Q^{-t_{\mathfrak l}}/(2q_{\mathfrak l})$, give the entry $(i,i')$ of~$\Xi_s$ the weight $Q^{\langle s-s_0\rangle}(\mathfrak w(i)-\mathfrak w(i'))$ for $s\ne s_0$ and $q_{\mathfrak l}\mathfrak w(i)$ for $s=s_0$, so that $\Xi^\nu$ has weight $\pm\frac12\mathrm{rw}(\nu_{s_0})$. As $\mathrm{Fr}_g-\mathrm{Fr}$ is $w^2$ times terms of weight at least~$-1$, telescoping and cofactor expansion give row~$i$ of~$R_{g,s}$ the level $\pm\frac12\mathrm{wt}_{s_0+t_{\mathfrak l}}(X_{i,s})-k(t_{\mathfrak l}+2)/(2Q^{t_{\mathfrak l}})$. The entries of row~$\beta$ of~$\Phi_g$, built from products of $2t_{\mathfrak l}a$ entries of the~$R_{g,s}$ with $\beta(X_{i,s})$ of them in row~$i$, therefore have level at least $\pm\frac12\mathrm{wt}_{s_0+t_{\mathfrak l}}(\beta)-\frac12$, more than~$c$ above the weight of~$\Xi^\nu$.

Let $\mu_s=\tr_{\R}-\tr_{(y_\star-2c-1,\infty)}$ on polynomials in~$\Xi_s$, $\mathsf B'$ diagonal with entries $\prod_sa!/\beta_{\cdot,s}!$, so that $\mathsf B\mathsf B'=q_{\mathfrak l}^{\,2t_{\mathfrak l}k}$, and $\mathfrak Z=(\bigotimes_s\mu_s)(\Phi)\,\mathsf B'$. By~(F2) and~(F3), $\mu_s(\Xi_s^{\nu_s})=0$ unless $\mathrm{rw}(\nu_s)=\mathrm{cw}(\nu_s)\le y_\star-2c-1$, so by~(F1), the transformation law for~$\Phi$ and the coefficient estimate ($s_0=s_1-t_{\mathfrak l}$) the rows~$\beta$ of $\varrho(g)\mathfrak Z=(\bigotimes_s\mu_s)(\Phi_g)\varrho(g)\mathsf B'$, $g\in\mathfrak L$, with $\mathrm{wt}_{s_1}(\beta)>y_\star$ lie in~$(w^c)$: $\mathfrak ZV\subset\mathcal N(y_\star,(w^c))$. Expand $\bigotimes_s\mu_s$ over the sets of indices where $-\tr_{(y_\star-2c-1,\infty)}$ is taken: the empty set contributes $q_{\mathfrak l}^{\,2t_{\mathfrak l}k^2}F^{\mathrm T}\mathsf B\mathsf B'=p^{c_\star}F^{\mathrm T}$ to $F^{\mathrm T}\mathsf B\mathfrak Z$ by~(F3), as $\Phi=1$ at $\Xi_s=1$, while a nonempty set gives, by~(F4) at one of its indices~$s_0$ and the invariance of the other forms, terms $F^{\mathrm T}\mathsf B\varrho(g)^{-1}(\eta\otimes\cdots)(\Phi_g)\varrho(g)\mathsf B'$ in~$(w^c)$. Indeed, by the symmetry of~$\mathsf B$ the $\beta$-entry of $F^{\mathrm T}\mathsf B\varrho(g)^{-1}$ is $\mathsf b_\beta(\varrho(g^{-\mathrm T})F)_\beta\in(w^c)$ if $\mathrm{wt}_{s_0+t_{\mathfrak l}}(\beta)>y_\star-4c-2$, and otherwise the coefficient estimate puts row~$\beta$ of $(\eta\otimes\cdots)(\Phi_g)$ in~$(w^c)$, as $\eta$ kills the~$\Xi^\nu$ with $\mathrm{rw}(\nu_{s_0})\le y_\star-2c-1$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:index}}\label{subsec:idx-served}

\begin{lemma}\label{lem:idx-mark}
Let $C_\star$ be an absolute constant with $3m^2n_F+8Tk+24MT^2k^2+14\le x^{C_\star}$ for large~$x$, which exists by Lemma~\ref{lem:sizes}(2),~(3), and put $\kappa_\star=x^{-C_\star}$ and $y_\star=x^{2C_\star}$. For all sufficiently large~$x$, every $p\in S_{\mathrm H}$, every~$\iota$, every $\mathfrak l\in\Sigma_p$ and every integer $t\ge0$, $\widetilde{\mathbf T}_{\mathfrak l}\mathcal{V}_\iota\subset\mathcal{V}_\iota$ and
\begin{equation*}
 \operatorname{ix}\bigl(\widetilde{\mathbf T}_{\mathfrak l}\mathcal{V}_\iota+p^t\mathcal{V}_\iota\bigr)\le n_0\Bigl(\frac{2at_{\mathfrak l}}{mp}+\kappa_\star t+y_\star\Bigr)\,.
\end{equation*}
\end{lemma}

\begin{proof}
The inclusion is Lemma~\ref{lem:div-ends}(3). As $2t_{\mathfrak l}\le T$, $\mathsf{ord}_p<M$ and $c_\star\le2MT^2k^2$, the choice of~$C_\star$ gives $6c+2=12c_\star+14\le y_\star$ and $2(2t_{\mathfrak l}+2)k\le8Tk\le\kappa_\star y_\star$. With $a\le2xb$, $Q^{3r_p}\le(pm)^{3\mathsf{ord}_p}\le x_1^{6M}$, $Q^{t_{\mathfrak l}}\ge b^2$ (Lemma~\ref{lem:div-ends}(1)) and Lemma~\ref{lem:sizes}(1)--(4), the hypotheses of Lemmas~\ref{lem:idx-residue}(2) and~\ref{lem:idx-inverse} hold for large~$x$.

Extend $\mathfrak Z$ and~$\mathsf B$ by the identity on cosets, classes and spectator coordinates, and put $L=\mathsf Q_2^{\mathrm T}\Upsilon\mathsf B$, $R=\Upsilon^{-1}\mathfrak Z(\mathsf Q_2^\dagger)^{\mathrm T}$. The matrix $\Upsilon$ commutes with $\mathsf B$ and~$\mathfrak Z$ and preserves each $\mathcal N(y,I)$. By Lemma~\ref{lem:idx-residue}(1) with $c'=c$, the columns of $\mathsf Q_1$ and~$\mathsf Q_2$ lie in $\mathcal N(y_\star,(w^c))$ and $\mathcal N(y_\star-4c-2,(w^c))$, as $y_\star-4c-2\ge2c$. So Lemma~\ref{lem:idx-inverse} gives $LR\equiv p^{c_\star}(\mathsf Q_2^\dagger\mathsf Q_2)^{\mathrm T}=p^{c_\star}$ modulo $w^c=p^{c_\star}w\cdot w$, and if $\mathsf Q_1u-Ru'=p^{c_\star}wF$ with $u,u'\in\mathcal{V}_O$, then $F\in\mathcal N(y_\star,(w))$, the left-hand side lying in $\mathcal N(y_\star,(w^c))$. By Lemma~\ref{lem:idx-residue}(2), summed over the classes, spectator coordinates and $[\GL_k(\calO_{\mathfrak l}):P]$ cosets at each class (Lemma~\ref{lem:div-ends}(3)), the reductions of these~$F$ span at most $(1+\kappa_\star)n_0$ dimensions, as $n_0$ is the number of classes times that of spectator coordinates times $\dim V$ (Lemma~\ref{lem:tr-marked}(1)).

Let $Y=(\mathsf Q_1\mathsf Q_1^\dagger-1)R\mathsf Q_1^\dagger=U\diag(z_j)U'$ in Smith form and $I_0=\{j:z_j\ne0,\ z_j\mid p^{c_\star}w\}$. As $Y=\mathsf Q_1(\mathsf Q_1^\dagger R\mathsf Q_1^\dagger)-R\mathsf Q_1^\dagger$, the $Ue_j=z_j^{-1}YU'^{-1}e_j$, $j\in I_0$, are among the vectors~$F$ for which $\mathsf Q_1u-Ru'=p^{c_\star}wF$ for some $u,u'\in\mathcal{V}_O$, as are the columns of~$\mathsf Q_1$, and, as $\mathsf Q_1^\dagger Y=0$ and $(1-\mathsf Q_1\mathsf Q_1^\dagger)Y=Y$, all these are independent modulo~$\mathfrak m$, whence $\abs{I_0}\le\kappa_\star n_0$. With $z'_j=z_j/(p^{c_\star}w)\in O$ for $j\notin I_0$, $z'_j=0$ for $j\in I_0$, the matrix $H=LU\diag(p^{c_\star}wz'_j-z_j)$ has at most $\abs{I_0}$ nonzero columns, and as $Y\mathsf Q_1=(\mathsf Q_1\mathsf Q_1^\dagger-1)R$,
\begin{equation*}
 HU'\mathsf Q_1+L\mathsf Q_1\mathsf Q_1^\dagger R=p^{c_\star}w\,LU\diag(z'_j)U'\mathsf Q_1+LR=p^{c_\star}(1+w\Gamma)
\end{equation*}
with $\Gamma$ over~$O$, so $p^{c_\star}\mathcal{V}_O\subset H\mathcal K+L\mathsf Q_1\mathcal{V}_O$, and Lemma~\ref{lem:idx-exponent}(4) with $c'=c_\star$ gives $\operatorname{ix}(L\mathsf Q_1\mathcal{V}_O+p^t\mathcal{V}_O)\le c_\star n_0+\kappa_\star n_0t$.

By Lemma~\ref{lem:div-ends}(3), $\widetilde{\mathbf T}_{\mathfrak l}\mathsf B=d_2^{\mathrm T}L\mathsf Q_1d_1$, and $\widetilde{\mathbf T}_{\mathfrak l}\mathsf B\mathcal{V}_O\subset\widetilde{\mathbf T}_{\mathfrak l}\mathcal{V}_O$. So Lemma~\ref{lem:idx-exponent}(2), and~(1) for $d_1$ and~$d_2^{\mathrm T}$, with $v(\det d_1)+v(\det d_2)\le2n_0at_{\mathfrak l}/(mp)$, give the bound, as $c_\star\le y_\star$.
\end{proof}

\emph{Proof of Proposition~\ref{prop:index}.} (1) If $p\notin S_{\mathrm H}$, then $\operatorname{ix}(\mathcal{V}'_\iota)=0$. If $p\in S_{\mathrm H}$, then $\widetilde{\mathbf T}_p^{\,m}$ is a product of $m\abs{\Sigma_p}$ factors~$\widetilde{\mathbf T}_{\mathfrak l}$ preserving~$\mathcal{V}_O$. The sets $\{\tau\in\mathcal{T}:\mathfrak l(\tau)=\mathfrak l\}$ are disjoint, so $\sum_{\mathfrak l}t_{\mathfrak l}\le T\le n_F$, and $\abs{\Sigma_p}\le n_F$ as each $t_{\mathfrak l}\ge1$ (Lemma~\ref{lem:div-ends}(1)). As $j_p\le3mn_Fa/p$, Lemma~\ref{lem:idx-exponent}(2) at $t=j_p$, summing the bounds of Lemma~\ref{lem:idx-mark}, gives
\begin{equation*}
 \operatorname{ix}(\mathcal{V}'_\iota)\le n_0\Bigl(\frac{2n_Fa}p+\frac{3m^2n_F^2a}{x^{C_\star}p}+mn_Fx^{2C_\star}\Bigr)\,.
\end{equation*}
Since $p\in S_{\mathrm H}$, we have $p\not\equiv\pm1\pmod m$ and hence $L_p=n_Fa\mathcal{L}^2/p$ (Section~\ref{subsec:nor-gains}). Each of the three terms in parentheses is at most~$L_p$. For the first two terms this follows from $\mathcal{L}^2\ge2$ and $3m^2n_F\le x^{C_\star}$, respectively. For the third we use $mpx^{2C_\star}\le2\sqrt x\,x_1x^{2C_\star}\le xb\le a$ (Lemma~\ref{lem:sizes}(1),~(4)).

(2) This amounts to the bound for all $\phi\in\mathcal{V}'_\iota$, which these winding numbers span over~$O_\iota$. For $p\notin S_{\mathrm H}$, the bound follows from Proposition~\ref{prop:divisibility}(1). For $p\in S_{\mathrm H}$, write $\phi=\widetilde{\mathbf T}_p^{\,m}\phi_1+p^{j_p}\phi_2$. Then Proposition~\ref{prop:divisibility}(2) bounds the valuations of the two terms below by $\mathcal G_p-2L_p$ and $\mathcal G_p-L_p$.

(3) Lemma~\ref{lem:idx-exponent}(3) with $O'=O_\iota$, applied to $\mathcal{V}'_\iota\cap\mathcal{V}_O$ and the family, gives a matrix that depends only on the family and~$\mathcal{V}'_\iota$, and by~(1) and~(2) it has both properties. \qed

\section{Size at the complex places}\label{sec:size}

This section proves Proposition~\ref{prop:upper}. Let $\sigma$ be an automorphism of~$\C$. After applying~$\sigma$, conditioning Gaussian variables bounds the Gram determinant of the rows by the product of their second moments. These second moments are iterated means over uniformly distributed classes of Gaussian moments of generating functions of fresh bridges on the conjugate torus (Lemma~\ref{lem:siz-conjugate}). Brownian motion stopped on leaving a ball bounds the Gaussian-normalized squared moduli of the conjugated generating functions in terms of their means at Haar-distributed points (Lemma~\ref{lem:siz-vacuum}). The logarithmic index comes from integrality away from the level prime~$N$ (Lemma~\ref{lem:siz-jets}) and from a limiting closing probability of bridges on covers at~$N$ (Lemma~\ref{lem:siz-level}).

Throughout, $x\ge x_0(M,d,\eps)$ and $\sigma\in\Aut(\C)$. The norms $\norm\cdot_\sigma$ are those of~\eqref{eq:row-sigma}, in bases of the lattices $V_\kappa(\Z)$ of~\eqref{eq:row-lattice}, and $\norm A_\sigma$ is the operator norm of the matrix with conjugated entries. As $G_\kappa$ is rational, the norms satisfy $\norm\cdot_\sigma=\norm\cdot_{\mathrm{conj}\circ\sigma}$, so in bounds for these norms we assume that $\sigma$ fixes~$K$. A sum of a fixed number of terms $x^{O(1)}$, $4mn_Fb\mathcal{L}$ and $O(n_Fr^2\mathcal{L})$ is at most~$B$, as $B\ge n_Fxb\mathcal{L}^3$, $m\le2\sqrt x$ and $x^{O(1)}\le b$ (Lemma~\ref{lem:sizes}(1)).

\subsection{Moments on the conjugate torus}

This subsection shows that the moments of the bridges to torsion points are algebraic, with conjugates equal, up to roots of unity, to the moments of fresh bridges on the conjugate tori (Lemma~\ref{lem:siz-conjugate}), and it bounds the conjugated vacuum vector (Lemma~\ref{lem:siz-vacuum}). For a lattice $\Lambda\subset\C$, $z^*\in\frac12\Lambda\setminus\Lambda$, $y\in\C$ and $n\ge0$, let $\mathfrak m_n(\Lambda,z^*;y)$ be the moment of order~$n$ of the lifted endpoint of the bridge of duration $\covol(\Lambda)/\pi$ on $\C/\Lambda$ from~$0$ to the class of~$y$, with the weights of Lemma~\ref{lem:nor-winding}(2). By that lemma this moment equals $\partial^n(U_y\theta_{\Lambda,z^*})(0)$. Put $\mathfrak m_n(y)=\mathfrak m_n(\Lambda_{\mathrm{id}},z_0;y)$ (Section~\ref{subsec:nor-period}). For $\sigma\in\Aut(\C/K)$ and a torsion point~$y$ let $y_\sigma\in\Q\Lambda_\sigma$ represent~$\sigma(y)$, with $y_\sigma=0$ for $y=0$. The \textbf{conjugate} moments $\mathfrak m^\sigma_n(y_\sigma)=\mathfrak m_n(\Lambda_\sigma,z_{0,\sigma};y_\sigma)$ are those of a fresh bridge of duration $t_\sigma=\covol(\Lambda_\sigma)/\pi$ on the conjugate torus $\C/\Lambda_\sigma$, and $U_{y_\sigma}\theta_{\mathrm{hp},\sigma}$ and the corresponding products along the conjugate Parseval frame are also called conjugate.

\begin{lemma}[Conjugation]\label{lem:siz-conjugate}
Let $\sigma\in\Aut(\C/K)$.
\begin{enumerate}
\item For every torsion point~$y$, the moments $\mathfrak m_n(y)$ are algebraic. For each such~$y$, there is one root of unity~$\epsilon_{\sigma,y}$, the same for all orders, such that $\sigma(\mathfrak m_n(y))=\epsilon_{\sigma,y}\,\mathfrak m^\sigma_n(y_\sigma)$ for every $n\ge0$. For $y=0$, the root is $\epsilon_{\sigma,0}=1$. Equivalently, $\sigma$ maps the Taylor coefficients at~$0$ of $U_y\theta_{\mathrm{hp}}$, which are algebraic, to $\epsilon_{\sigma,y}$ times those of $U_{y_\sigma}\theta_{\mathrm{hp},\sigma}$.
\item Let $\mathcal F$ be spanned over~$\Qbar$ by finitely many products, over the linear forms~$\ell_i$ of the Parseval frame of~\eqref{eq:nor-frame} on one or several matrix entries, of torsion translates of~$\theta_{\mathrm{hp}}$. Let $n'$ be a common multiple of the orders of these torsion points. Let $\ell^\sigma_i$ be the form with the conjugated coefficients. The Taylor coefficients of every $g\in\mathcal F$ are algebraic. Applying~$\sigma$ to them gives a $\sigma$-semilinear bijection $g\mapsto g^\sigma$ onto the span~$\mathcal F^\sigma$ of the conjugate products. For every torsion point~$y$ of the torus for one matrix entry, there are points~$y_\sigma$ with $\ell^\sigma_i(y_\sigma)\in n'(\ell_i(y)/n')_\sigma+n'\Lambda_\sigma$ for every~$i$. For each of these points, there is $\epsilon_y$ with $\abs{\epsilon_y}=1$ such that $(U_yg)^\sigma=\epsilon_y\,U_{y_\sigma}g^\sigma$ for all $g\in\mathcal F$ with $U_yg\in\mathcal F$.
\item The values at finite ideles of the characters of $\U(1)(F)\backslash\U(1)(\A_F)$ of Section~\ref{subsec:row-characters}, of the twists and of the splitting characters~\eqref{eq:row-splitting} are algebraic. Their images under~$\sigma$ have absolute value one. Let $q\colon\Gamma\to\Q/\Z$ be a nondegenerate quadratic form on a finite abelian group~$\Gamma$ of order~$I$, let $\psi(s)=e^{2\pi is}$ for $s\in\Q/\Z$, and let $\mathbf v$ be a uniformly distributed element of~$\Gamma$. Then the normalized Gauss sum $I^{1/2}\E[\psi(q(\mathbf v))]$ is algebraic. Its image under~$\sigma$ has absolute value one.
\end{enumerate}
\end{lemma}

\begin{proof}
By complex multiplication~\cite[Ch.~II]{Silverman1994}, \cite[Ch.~III, \S2 and Ch.~VI, \S\S3, 5]{Silverman2009}, $E_0$ and its torsion points are defined over~$\Qbar$, and $\Lambda_\sigma$ is the $\calO_K$-stable period lattice of the conjugate Weierstrass equation. The automorphism~$\sigma$ acts through the coefficients on the functions \textbf{rational over~$\Qbar$} (in $\Qbar(\wp,\wp')$ for the lattice). It commutes with torsion translations, divisors and Taylor coefficients at~$0$, and it maps $\wp(z+z_0)$ to $\wp_\sigma(z+z_{0,\sigma})$. An elliptic function with divisor supported at torsion points is a constant times a function rational over~$\Qbar$~\cite[Ch.~III, \S3]{Silverman2009}.

(1) By Lemma~\ref{lem:nor-winding}(1), the function $f=(\log\theta_{\mathrm{hp}})''+\wp(z+z_0)$ is entire and $\Lambda_{\mathrm{id}}$-periodic. It is constant. Indeed, for a planar Brownian motion~$W$ from~$0$, $\E[f(z+W_t)]=f(z)$ by the mean value property~\eqref{eq:gau-stopping}. As $t\to\infty$ the left-hand side tends to the mean of~$f$ at a Haar-distributed point~\eqref{eq:torus-kernel}, which does not depend on~$z$. Thus
\begin{equation}\label{eq:siz-curvature}
 (\log\theta_{\mathrm{hp}})''(z)=A-\wp(z+z_0)+\wp(z_0)\,,\qquad A=\theta_{\mathrm{hp}}''(0)\,,
\end{equation}
likewise for $\theta_{\mathrm{hp},\sigma}$. Integrating~\eqref{eq:siz-curvature} twice shows that it suffices that $A=\mathfrak m_2(0)$ is algebraic with $\sigma(A)=A_\sigma=\mathfrak m^\sigma_2(0)$. For $\varkappa\in\calO_K\setminus\Z$ the even function $R_\varkappa(z)=\theta_{\mathrm{hp}}(\bar\varkappa z)/\theta_{\mathrm{hp}}(z)^{\varkappa\bar\varkappa}$ is elliptic with divisor $[\bar\varkappa]^*(z_0)-\varkappa\bar\varkappa\,(z_0)$ and value~$1$ at~$0$, as $2$ splits in~$K$ (proof of Lemma~\ref{lem:div-elliptic}(1), also for~$\Lambda_\sigma$). It is therefore rational over~$\Qbar$ and mapped by~$\sigma$ to~$R_{\varkappa,\sigma}$, formed with~$\theta_{\mathrm{hp},\sigma}$, and~\eqref{eq:siz-curvature} gives $R_\varkappa''(0)=(\bar\varkappa^2-\varkappa\bar\varkappa)A$, likewise for~$\sigma$. Let $n'y=0$ and $S_y=U_y\theta_{\mathrm{hp}}/\theta_{\mathrm{hp}}$. Then $S_y^{\,n'}$ is elliptic with divisor $n'(z_0+y)-n'(z_0)$ (proof of Lemma~\ref{lem:div-elliptic}(1)). The product of its translates by the~$jy$, $0\le j<n'$, is~$\pm1$ by~\eqref{eq:div-orbit}, while for a rational function with the same divisor it is an algebraic constant. Hence $S_y^{\,n'}$ is rational over~$\Qbar$ and $\sigma(S_y^{\,n'})=c'S_{y_\sigma}^{\,n'}$ with $c'^{\,n'}=\pm1$. Extracting $n'$-th roots of power series gives $\sigma(S_y)=\epsilon_{\sigma,y}S_{y_\sigma}$ with one root of unity~$\epsilon_{\sigma,y}$, hence~(1).

(2) As the forms~$\ell_c$ of the Parseval frame have coefficients in~$E$ up to an integer factor, (1), with one phase for all orders, and the chain rule give the first two assertions. For the last, the forms are $K$-linear on $\Q\Lambda_0$ with values in~$\Omega_0K$. So $(\ell_i(y/n'))_i=C\xi$ for a matrix~$C$ over~$\calO_K$ with $\sigma$-stable image and a torsion point~$\xi$ of a power of~$E_0$, and $y_\sigma=n'z'$ with $(\ell^\sigma_i(z'))_i=C\xi_\sigma$ satisfies the congruence. Take any such~$y_\sigma$ and spanning products $g_j=\prod_i(U_{a_{ji}}\theta_{\mathrm{hp}})(\ell_i(z))$. Then $(U_yg_j/U_yg_0)(n'z)=\prod_i(\eta_{a_{ji}}/\eta_{a_{0i}})(\ell_i(z)-\ell_i(y/n'))$, where $\eta_a=S_a(n'\,\cdot\,)$. The function~$\eta_a$ is elliptic, rational over~$\Qbar$ as $\eta_a^{\,n'}=S_a^{\,n'}\circ[n']$, and mapped by~$\sigma$ to $\epsilon_{\sigma,a}S_{a_\sigma}(n'\,\cdot\,)$. As the $\ell^\sigma_i(y_\sigma/n')$ represent the $\sigma(\ell_i(y/n'))$ modulo~$\Lambda_\sigma$, the automorphism~$\sigma$ maps this ratio to $(U_{y_\sigma}g^\sigma_j/U_{y_\sigma}g^\sigma_0)(n'z)$. So $\epsilon_y=(U_yg_j)^\sigma/U_{y_\sigma}g^\sigma_j$ does not depend on~$j$, and it is a root of unity by~(1), the cocycle $U_bU_{b'}=e^{\pi i\im H(b,b')}U_{b+b'}$ and the multipliers of~$\theta_{\mathrm{hp},\sigma}$.

(3) By Hilbert's Theorem~90 the characters are algebraic Hecke characters of the CM field~$E$ at ideles $t/\bar{t}$. Write $t^{h_E}=\alpha u$ ($h_E$ the class number, $\alpha\in E^\times$, $u$ a unit idele). Then an $h_E$-th power of a value is a root of unity times $\prod_\tau(\tau(\alpha)/\overline{\tau(\alpha)})^{-c_\tau}$, $(c_\tau)_\tau$ the weight, of absolute value one under every~$\sigma$. The same holds for the splitting characters, as $\upsilon(t)^2=\upsilon(t/\bar{t})$ (Lemma~\ref{lem:row-splitting}). For the Gauss sum, the difference~$\mathbf w$ of $\mathbf v$ and an independent copy~$\mathbf v'$ is uniformly distributed and independent of~$\mathbf v'$. For $\mathbf w\ne0$ the character $\psi(q(\cdot+\mathbf w)-q(\cdot)-q(\mathbf w))$ has mean zero at~$\mathbf v'$ (Lemma~\ref{lem:dict-phase}(1)), so $\abs{\E[\psi(q(\mathbf v))]}^2=\Prob(\mathbf w=0)=1/I$. Finally, $\sigma$ maps the Gauss sum, up to sign, to that for $\sigma\circ\psi=\psi^c$.
\end{proof}

The vectors of the chain are Weil translates of the vacuum vector: for a pair $(\mathcal{X},\mathcal{X}')$ of definite spaces with $l=\dim\mathcal{X}\dim\mathcal{X}'$ matrix entries they have the form
\begin{equation}\label{eq:siz-moved}
 v=\omega(\mathsf k)\,U_f(\gamma)\,v^\circ\,,\qquad v^\circ=(c_{\mathrm{vac}}\varphi_{\mathrm{vac}})^{\otimes l}\,,
\end{equation}
with $\gamma$ a finite adelic vector and $\omega(\mathsf k)$ the finite Weil action, splitting characters included, of some $\mathsf k\in\U(\mathcal{X})(\A_{F,f})\times\U(\mathcal{X}')(\A_{F,f})$. The vectors $\omega^{\mathcal{X}}_j(y,y')v_j(\boldsymbol\gamma)$ of Definition~\ref{def:nor-chain} have the same form. Recall that $\mathfrak F_v(Z)=v^\sharp(\bar\pi_{01}\varsigma_1Z)$ in the variables on the universal cover of the period torus (Section~\ref{subsec:nor-vacuum}). For $\sigma\in\Aut(\C/K)$ let $\mathfrak F^\sigma_v$ have the conjugated Taylor coefficients. For each matrix entry we use the rescaled Fock coordinate $z/\sqrt{t_\sigma}$, where $z$ is the coordinate associated with~$\sigma\omega_0$.

\begin{lemma}[The conjugated vacuum vector]\label{lem:siz-vacuum}
Let $v$ be as in~\eqref{eq:siz-moved} with $l\le x^{12}$, put $n_l=n_Fl$, and let $\sigma\in\Aut(\C/K)$. There are an entire function~$\mathsf J$ on~$\C^{n_l}$ and a number~$c_\sigma$ with $\abs{c_\sigma}^2=e^{\lambda_E-\ell_d}$ such that $\mathfrak F^\sigma_v(Z)=\mathsf J(c_\sigma Z)$. There is a lattice $\Lambda_{\mathsf J}\subset\C^{n_l}$ under which $\Phi(z)=e^{-\abs z^2}\abs{\mathsf J(z)}^2$ is periodic. Let $\mathbf U$ be a Haar-distributed point of $\C^{n_l}/\Lambda_{\mathsf J}$. Then:
\begin{enumerate}
\item The lattice~$\Lambda_{\mathsf J}$ is stable under~$\calO_K$. Its covolume is $\pi^{n_l}$. Its nonzero vectors have length at least $\sqrt\pi\,d^{-1/4}$.
\item The mean satisfies $\E[\Phi(\mathbf U)]\le e^{O_d(N_1^2l)}$.
\item With $\delta=\min(1,\sqrt\pi/(3d^{1/4}))$, the supremum satisfies $\sup\Phi\le e^{\delta^2}\,n_l!\,\delta^{-2n_l}\,\E[\Phi(\mathbf U)]\le\exp(x^{O(1)})$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the conjugation property of the Weil representation (Section~\ref{subsec:row-kernel}) and finite Heisenberg duality, recalled in~(2), $v$ is a combination of torsion translates of~$v^\circ$ (Section~\ref{subsec:nor-vacuum}), so Lemma~\ref{lem:siz-conjugate}(2) applies (Lemma~\ref{lem:nor-vacuum}). Let $\mathsf J$ be the conjugate combination in the rescaled Fock coordinate at~$\sigma$, the generating function of the moments of the fresh bridges. Then $c_\sigma=\sigma(\bar\pi_{01}\varsigma_1)/\sqrt{t_\sigma}$, of squared modulus $e^{\lambda_E-\ell_d}$ by Lemma~\ref{lem:nor-scale}.

(1) Let $\Lambda_{\mathsf J}$ be the set of~$\xi$ for which the Heisenberg translate~$\mathsf J_\xi$ defined in the proof of Lemma~\ref{lem:gau-torus-sup} is a multiple of~$\mathsf J$. For $\sigma=1$ it is the image of the self-dual $\calO_E$-lattice of $\omega(\mathsf k)v^\circ$, on which the form $\im\inner\xi{\xi'}/\pi$ governing the commutators of unitary translations is integral and unimodular, and conjugation preserves this (Lemma~\ref{lem:siz-conjugate}(2)). Hence $\covol(\Lambda_{\mathsf J})=\pi^{n_l}$, and for $0\ne\xi\in\Lambda_{\mathsf J}$ the integer $\im\inner\xi{\sqrt{-d}\,\xi}/\pi=\sqrt d\abs\xi^2/\pi$ is nonzero.

(2) For $\mathsf k=1$, the value of~$\Phi$ at a torsion point is the squared modulus of a product of $l$ conjugated values of translates of the vacuum vector for one matrix entry, each at most $e^{O_d(N_1^2)}$ (Lemmas~\ref{lem:siz-conjugate}(2) and~\ref{lem:nor-vacuum}). So $\sup\Phi\le e^{O_d(N_1^2l)}$ by density. In general, finite Heisenberg duality writes $\omega(\mathsf k)v^\circ$ as a normalized Gauss sum and character values times $I^{1/2}$ times the projection $\E[\epsilon_{\mathbf u}U_f(\mathbf u)v^\circ]$ of~$v^\circ$ onto the line of $\omega(\mathsf k)v^\circ$ (Lemma~\ref{lem:gau-uniform}(2)). Here $L$ and~$L'$ are the self-dual lattices of $v^\circ$ and $\omega(\mathsf k)v^\circ$, $I=[L:L\cap L']$, $\mathbf u$ is uniformly distributed on $L'/(L\cap L')$, $\abs{\epsilon_{\mathbf u}}=1$, and the translates $U_f(\mathbf u)v^\circ$ have distinct characters under~$L$, also after~$\sigma$ (Lemma~\ref{lem:siz-conjugate}(2),(3)). The cross terms of~$\Phi$ have mean zero at a Haar-distributed point: a translation by an element of the conjugate of~$L$ at which their characters differ preserves the law of the point but multiplies them by a constant other than one (Lemma~\ref{lem:dict-phase}(2)). The diagonal terms are translates of the function~$\Phi$ of~$v^\circ$ and have its mean.

(3) By~(1), the number $2\delta$ is less than the length of every nonzero vector of~$\Lambda_{\mathsf J}$, so Lemma~\ref{lem:gau-torus-sup} with the radius~$\delta$ gives the first inequality and $n_l,N_1^2l\le x^{O(1)}$ (Lemma~\ref{lem:sizes}(2)) the second.
\end{proof}

\subsection{The size bound}

\begin{lemma}[Class numbers]\label{lem:siz-classes}
Let $\mathcal{X}$ be a definite Hermitian space over~$E$ of dimension $n\le x^{12}$ with a self-dual $\calO_E$-lattice~$\Lambda$, $q_0\ge1$ an integer, and $\mathsf K\subset\U(\mathcal{X})(\A_{F,f})$ an open compact subgroup containing the elements of the stabilizer of~$\widehat\Lambda$ congruent to~$1$ modulo~$q_0$. Then $\log\#\bigl(\U(\mathcal{X})(F)\backslash\U(\mathcal{X})(\A_{F,f})/\mathsf K\bigr)\le x^{O(1)}+2n_Fn^2\log q_0$. In particular, the numbers of classes of $\mathcal{X}_0,\dots,\mathcal{X}_m$ and~$\mathcal{Y}_m$ at the levels of Definition~\ref{def:nor-levels} and of~$\mathcal{H}_1$, which contain these subgroups for $q_0=p_0p_1N$, have logarithms at most~$x^{O(1)}$.
\end{lemma}

\begin{proof}
Above each isometry class of the genus lie at most $\abs{\GL_n(\calO_E/q_0)}\le q_0^{2n_Fn^2}$ classes for~$\mathsf K$. The trace form makes a lattice~$L$ of the genus an integral Euclidean lattice of rank $n'=2n_Fn$ whose dual $\mathfrak D_E^{-1}L$ is mapped into~$L$ by $N_1d\in\mathfrak D_E$~\eqref{eq:dat-different}. So the two computations of the heat kernel of its torus give independent $v_1,\dots,v_{n'}\in L$ of length at most $R=36n_FnN_1d$ (Lemma~\ref{lem:gau-covering}(3)). Their Gram matrix~$\Gamma$ has $\det\Gamma\le R^{2n'}$, conditional variances being at most variances (Lemma~\ref{lem:dict-schur}(2)), so $L'=\sum_i\Z v_i$ has index $I\le R^{n'}$ in~$L$. Up to isometry, $L$ is determined by~$\Gamma$, by $L/L'\subset I^{-1}L'/L'$ and by the matrices of multiplication by $\zeta_{N_1}$ and $(1+\sqrt{-d})/2$ in the basis~$(v_i)$. These matrices lie in $I^{-1}M_{n'}(\Z)$ and have entries at most $n'!\,d\,R^{2n'}$. There are therefore at most $\exp(O(n'^3\log(n'dR)))\le\exp(x^{O(1)})$ isometry classes (Lemma~\ref{lem:sizes}(2)). Finally, $\log(p_0p_1N)=O(m\mathcal{L})$ (Lemma~\ref{lem:sizes}(5)).
\end{proof}

By Definition~\ref{def:nor-chain}(3) the forms~$\Phi$ on~$\U(\mathcal{X}_m)$ produced by the chain take values in $\bigotimes_\tau V_\tau$, with~$V_\tau$ as before Lemma~\ref{lem:nor-terminal}, and $\Phi(\gamma y)=\varrho(\bar\gamma)\Phi(y)$ for $\gamma\in\U(\mathcal{X}_m)(F)$, where $\varrho=\bigotimes_\tau\varrho_\tau$. By Lemma~\ref{lem:nor-terminal}(1) the $\U(n_m-1)$-maps $V_\tau\to V'_\tau$ form a line defined over~$\Q$, and $R_\tau$ is a generator of its maps sending $V_\tau(\Z)$ into $V'_\tau(\Z)$ (Definition~\ref{def:nor-chain}(5)).

\begin{lemma}[Branching map and level scalar]\label{lem:siz-branching}
\begin{enumerate}
\item For each~$\tau$ and $\zeta\in\C^\times$, the branching map satisfies $R_\tau\varrho(\diag(1,\dots,1,\zeta))=\zeta^{\beta_\tau}R_\tau$. The exponent is $\beta_\tau=a\ind_{\mathcal{T}}(\tau)-mr^8$.
\item For every~$\sigma$, the bound is $\log\max(1,\norm{R_{\mathrm{br}}}_\sigma)\le x^{O(1)}$.
\item The number $d_N=\prod_{\tau\in\mathcal{P}}\tau(\bar\pi_N)^{\beta_\tau}$ of Definition~\ref{def:nor-chain}(5) is a unit at every prime other than~$N$. For every~$\sigma$, it satisfies $\log\abs{\sigma(d_N)}^2=(Ta-n_Fmr^8)\log N$. For every $\iota\colon\C\to\Qbar_N$, its valuation satisfies $v_\iota(d_N)=\sum_{\tau\in I_\iota}\beta_\tau$, where $I_\iota=\{\tau:v_\iota(\tau(\bar\pi_N))=1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For a Haar-distributed point $(\mathbf g,\boldsymbol\zeta)$ of $\U(n_m-1)\times\U(1)$, the multiplicity of $V'_\tau\otimes\boldsymbol\zeta^{c}$ in~$V_\tau$ is the mean of $\overline{\tr V'_\tau(\mathbf g)}\,\boldsymbol\zeta^{-c}\tr V_\tau(\diag(\mathbf g,\boldsymbol\zeta))$ (Lemma~\ref{lem:gau-uniform}(3)). As in the proof of Lemma~\ref{inp:nor-gl}(1), this mean is one for $c=e_{m,\tau}+\abs\kappa-\abs{\kappa'}$ and zero otherwise, where $\kappa$ and~$\kappa'$ are the diagrams of $V_\tau$ and~$V'_\tau$ without determinant factors. So $\diag(1,\dots,1,\zeta)$, commuting with $\U(n_m-1)$, acts by~$\zeta^{c}$ on the unique copy of~$V'_\tau$, through which~$R_\tau$ factors, and a count of the removed boxes gives $c=\beta_\tau$.

(2) Up to determinant factors, the line is spanned by $\mathrm{pr}\circ\mathrm{ct}$. Here the integral map~$\mathrm{ct}$ of norm at most one contracts the shortened columns with the last coordinate covector and projects the kept ones, giving diagrams $\lambda^{\mathrm{sh}}$ and~$\nu^{\mathrm{kp}}$, and $\mathrm{pr}$ is the orthogonal projection of $V_{\lambda^{\mathrm{sh}}}\otimes V_{\nu^{\mathrm{kp}}}$ onto its Cartan component~$V'_\tau$. By the Pieri rule the projection~$\mathrm{pr}$ is a sum of products of $d_{\mathrm{kp}}=\abs{\nu^{\mathrm{kp}}}\le mr^8n_m$ projections $\prod_{j\ne i}(\Omega-c_j)/(c_i-c_j)$, where $\Omega=\sum_{i',j'}E_{i'j'}\otimes E_{j'i'}$ acts on $V_{\alpha+e_i}\subset V_\alpha\otimes\C^n$ by $c_i=\alpha_i+1-i$~\cite[\S\S6.1, 25.1]{FultonHarris1991}. The denominators of these products divide $\mathfrak D_*^{d_{\mathrm{kp}}}$ for a product~$\mathfrak D_*$ of $n_m^2(2d_{\mathrm{kp}}+1)$ integers of size at most $4xb+d_{\mathrm{kp}}+n_m$. As the lattices~\eqref{eq:row-lattice} are saturated and the Cartan embedding is dual to the surjective multiplication of products of minors, the map $\mathfrak D_*^{d_{\mathrm{kp}}}\mathrm{pr}\circ\mathrm{ct}$ is a nonzero integral multiple of~$R_\tau$, so $\log\norm{R_\tau}\le d_{\mathrm{kp}}\log\mathfrak D_*\le x^{O(1)}$.

(3) The $\tau(\bar\pi_N)$ have norm~$N$, $\abs{\sigma\tau(\bar\pi_N)}^2=N$ as $E$ is a CM field, $\sum_\tau\beta_\tau=Ta-n_Fmr^8$, and $v_\iota(\tau(\bar\pi_N))\in\{0,1\}$ as $N$ is unramified in~$E$.
\end{proof}

By Lemma~\ref{lem:nor-schur}(2) the entries of $\mathfrak S_j(v)=S_{\kappa_j}(\partial)\mathfrak F_v(0)$ (Definition~\ref{def:nor-chain}(2)) are integral homogeneous polynomials of degree $\abs{\kappa_j}=\sum_\tau\abs{\kappa_{j,\tau}}$ in the derivatives of~$\mathfrak F_v$ at~$0$. So, with $\mathsf J$ and~$c_\sigma$ of Lemma~\ref{lem:siz-vacuum}, $\sigma(\mathfrak S_j(v))=c_\sigma^{\abs{\kappa_j}}S_{\kappa_j}(\partial)\mathsf J(0)$, and Lemmas~\ref{lem:gau-reproducing} and~\ref{lem:siz-vacuum}(3) make it a matrix of Gaussian moments,
\begin{equation}\label{eq:siz-gauss}
 \sigma\bigl(\mathfrak S_j(v)\bigr)=c_\sigma^{\abs{\kappa_j}}\,\E\bigl[\mathsf J(Z)\,S_{\kappa_j}(\overline Z)\bigr]\,,
\end{equation}
for a standard Gaussian vector~$Z$ of $\C^{n_l}=\bigoplus_\tau\Hom(\C^{\dim\mathcal{X}_j},\C^{\dim\mathcal{X}_{j+1}})$.

\begin{proposition}[Size of the definite chain]\label{prop:size}
Let $\Psi$ be finitely supported and satisfy~(G1)--(G5) for the trivial twist (Definition~\ref{def:nor-good}). Let $\phi\in\mathcal{V}_{\mathrm{ram}}$. Let $\beta$ be a real number with $\log\norm{\phi(\gamma)}_\sigma^2\le\beta$ for every $\gamma\in\U(\mathcal{X}_0)(\A_{F,f})$. Then, for every $\gamma'\in\U(\mathcal{Y}_m)(\A_{F,f})$,
\begin{equation*}
 \log\norm{(\mathcal D_1(\Psi)\phi)(\gamma')}_\sigma^2\le\beta+m\Bigl[T\,s_0(a)+k\sum_{\tau\in\mathcal{P}}s_0(u_\tau)\Bigr]-Ta\log N+B\,.
\end{equation*}
\end{proposition}

\begin{proof}
Let $v$ be as in~\eqref{eq:siz-moved} for $(\mathcal{X}_j,\mathcal{X}_{j+1})$ and $\mu_{\tau,i}$ the row lengths of~$\kappa_{j,\tau}$. As $S_{\kappa_{j,\tau}}(z_\tau)$ is the restriction of $\bigotimes_c\bigwedge^{q_c}z_\tau$ over the columns of heights~$q_c$~\cite[\S\S15.3, 15.5]{FultonHarris1991}, its norm, in the invariant norms, is at most $\prod_is_{\tau,i}^{\mu_{\tau,i}}$ for the singular values~$s_{\tau,i}$ of~$z_\tau$, whose squares add up to~$\abs z^2$. So the Gaussian integral~\eqref{eq:gau-factorials} with the parameter $1/(a+1)$ and Lemma~\ref{lem:siz-vacuum}(3) bound the squared matrix coefficients of~\eqref{eq:siz-gauss} by $e^{x^{O(1)}}\prod_{\tau,i}\E\abs{c_\sigma\zeta}^{2\mu_{\tau,i}}$, $\zeta$ a standard complex Gaussian. As $\E\abs{c_\sigma\zeta}^{2\mu}=e^{s_0(\mu)}$ (\eqref{eq:cmp-s0}, \eqref{eq:gau-monomials}), this is the first inequality of
\begin{equation}\label{eq:siz-step}
 \log\norm{\mathfrak S_j(v)}_\sigma^2\le\sum_{\tau,i}s_0(\mu_{\tau,i})+x^{O(1)}\le T\,s_0(a)+k\sum_{\tau\in\mathcal{P}}s_0(u_\tau)+4Tb\mathcal{L}+x^{O(1)}\,,
\end{equation}
and the second holds as $\kappa_{j,\tau}$ has one row of length $a\ind_{\mathcal{T}}(\tau)+u_\tau+\eta$, $k-1$ of length $u_\tau+\eta$ and at most $\dim\mathcal{X}_j$ of length at most~$\eta$, with $0\le\eta\le2mr^8$ (Lemma~\ref{lem:nor-schur}). It also uses that $s_0$ is increasing with $s_0(u+\eta)\le s_0(u)+\eta\,O(\mathcal{L})$ for $u\le3xb$, as $\lambda_E\ge\ell_d$, and that $s_0(a+u_\tau)-s_0(a)-s_0(u_\tau)=\log\binom{a+u_\tau}{u_\tau}\le4b\mathcal{L}$ (Lemma~\ref{lem:sizes}(4)).

By Definition~\ref{def:nor-chain} and~(G4) of Definition~\ref{def:nor-good}, the value $(\mathcal D_1(\Psi)\phi)(\gamma')$ equals $d_N^{-1}R_{\mathrm{br}}X$. Here $X$ is an iterated class sum~\eqref{eq:row-class-sum} with trivial stabilizers (Lemma~\ref{lem:tr-marked}(1)), weighted by~$\Psi$, of products of the matrices~$\mathfrak S_j$ applied to~$\phi$, which are Gaussian moment matrices after~$\sigma$~\eqref{eq:siz-gauss}. Each class sum is the number of classes times a mean at a uniformly distributed class (Section~\ref{subsec:nor-weil}). The numbers of classes (Lemma~\ref{lem:siz-classes}), the bound~(G3) for $\sum_{\boldsymbol\gamma}\abs{\sigma\Psi(\boldsymbol\gamma)}$ and~\eqref{eq:siz-step}, with the splitting characters of modulus one after~$\sigma$ (Lemma~\ref{lem:siz-conjugate}(3)), give $\log\norm X_\sigma^2\le\beta+m[Ts_0(a)+k\sum_\tau s_0(u_\tau)]+4mTb\mathcal{L}+x^{O(1)}$. Lemma~\ref{lem:siz-branching}(2),(3), $n_Fmr^8\log N\le x^{O(1)}$ (Lemma~\ref{lem:sizes}(5)) and $4mn_Fb\mathcal{L}+x^{O(1)}\le B$ give the claim.
\end{proof}

\subsection{Integrality away from the level prime}

This subsection proves that, at a prime other than~$d$ and~$N$, the chain maps integral columns to integral forms (Lemma~\ref{lem:siz-jets}). For a prime~$p$ let $\iota\colon\C\to\Qbar_p$ be an isomorphism, $v_\iota$ the valuation with $v_\iota(p)=1$ and $O_\iota=\{z:v_\iota(z)\ge0\}$.

\begin{lemma}[Integral moments]\label{lem:siz-jets}
Let $p\ne d$.
\begin{enumerate}
\item Let $0\ne\varkappa\in\calO_K$, $c'\in\C$ with $v_\iota(c')\ge v_\iota(\bar\varkappa)$, and $v=U_f(\gamma)v^\circ$ with $\varkappa\gamma$ integral at the places above~$p$. Then $Q(\partial)\bigl[v^\sharp(c'\varsigma_1\,\cdot\,)\bigr](0)\in O_\iota$ for every polynomial~$Q$ with coefficients in~$O_\iota$.
\item Let $p\ne N$ and let $\vartheta$ be a twist of conductor prime to~$p$. Suppose that $\Psi$ is finitely supported and satisfies~(G1)--(G5) for~$\vartheta$. Then $\mathcal D_\vartheta(\Psi)$ maps $\iota$-integral columns to algebraic modular forms integral at $(p,\iota)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $\mathrm{Tr}_{E/K}(\xi\bar{\xi}')$ is unimodular on the ideal~$\mathfrak a_E$ of~\eqref{eq:nor-alpha}, the field~$E$ has an orthogonal $K$-basis of vectors $\xi_i\in\mathfrak a_E$ with norms~$\nu_i$ prime to~$p$. Let $q$ be a common multiple of the~$\nu_i$ prime to~$p$, even if $p$ is odd and odd if $p=2$. The forms $\ell_i=\sum_\tau\overline{\tau(\xi_i)}z_\tau/q$, with $\xi_i$ repeated $q^2/\nu_i$ times, make a Parseval frame (Section~\ref{subsec:nor-vacuum}), and the product~$\theta'$ of~$\theta_{\mathrm{hp}}$ over it has on~$q\Lambda_0$ the multiplier of the vacuum vector. Indeed, for $\lambda=\Omega_0\underline\eta\in q\Lambda_0$ the arguments $\ell_i(\lambda)=\Omega_0\mathrm{Tr}_{E/K}(\bar\xi_i\eta)/q$ lie in~$\Lambda_{\mathrm{id}}$ by~\eqref{eq:nor-alpha}, and at $\Omega_0\mu\in\Lambda_{\mathrm{id}}$ the multiplier of~$\theta_{\mathrm{hp}}$ is $(-1)^{\mu\bar\mu}$, as it is $-1$ exactly when $\mu\equiv1$ modulo $2\calO_K=\mathfrak p_2\bar{\mathfrak p}_2$ (Definition~\ref{def:nor-theta}, Lemma~\ref{lem:nor-winding}(1)). By the defining identity of a Parseval frame, the sum of the $\abs{\ell_i(\lambda)}^2/\abs{\Omega_0}^2$ over the frame is $\sum_\tau\abs{\tau(\eta)}^2=\tr_{F/\Q}(\bar\eta\eta)$, so the multiplier of~$\theta'$ at~$\lambda$ is $(-1)^{\tr_{F/\Q}(\bar\eta\eta)}$. By the triviality of~$\psi_F$ on~$F$, this is $\epsilon_{\mathrm{vac}}(\lambda)=\psi_F(\tfrac12\bar\eta\eta)$ (Section~\ref{subsec:nor-vacuum}). By Lemma~\ref{lem:div-vacuum}, applied to each matrix entry, the normalized vacuum vector $v^\circ$ is $q^{2n_F}$ times the mean of $\iota$-integral values times translates of~$\theta'$ by~$\mathbf h$, at a uniformly distributed~$\mathbf h$ in the group $q^{-1}\Lambda_0/q\Lambda_0$ of order $q^{4n_F}$, prime to~$p$. These translations are by points of order prime to~$p$. In the variable of $v^\sharp(c'\varsigma_1\,\cdot\,)$ the coefficients of these forms lie in~$\bar\varkappa O_\iota$ by the proof of Lemma~\ref{lem:nor-scale}, as $(\alpha_E)$ is $\Gal(E/K)$-stable and $\xi_i\in\alpha_E\widehat\calO_E$. The translation by~$\gamma$ becomes in each factor a torsion translation killed by $n\varkappa$ for an integer~$n$ prime to~$p$. Lemma~\ref{lem:div-elliptic}(1) for $n\varkappa$, the chain rule and the Leibniz rule give the claim.

(2) Let $\boldsymbol\gamma$ lie in the support of~$\Psi$, and take class representatives integral above~$p$ (Definition~\ref{def:row-integral}). The proof of Lemma~\ref{lem:siz-vacuum}(2) makes $\omega^{\mathcal{X}}_j(y,y')v_j(\boldsymbol\gamma)$ the translate by $(y,y')\gamma_j$, with $\pi_{01}\gamma_j$ integral above~$p$ by~(G1), of a unit times $I^{1/2}$ times a uniform mean of translates of~$v^\circ_j$ by vectors integral above~$p$, with roots of unity as coefficients. The weights $1/I$ of this mean are units at~$p$, and the splitting characters are unit-valued (formula in the proof of Lemma~\ref{lem:siz-conjugate}(3)). So part~(1) with $\varkappa=\pi_{01}$, $c'=\bar\pi_{01}$ and Lemma~\ref{lem:nor-schur}(2),(3) make $\mathfrak S_j(v)$ $\iota$-integral. A class sum, the number of classes times a mean at a uniformly distributed class, has weights~$1$ ((G4), Lemma~\ref{lem:tr-marked}(1)). Condition~(G2), the integrality of~$R_{\mathrm{br}}$ and Lemma~\ref{lem:siz-branching}(3) give the claim.
\end{proof}

\subsection{The level prime}

This subsection bounds the denominators of the chain at the level prime~$N$, on combinations of ramified columns given by a matrix of small determinant (Lemma~\ref{lem:siz-level}). Fix $\iota\colon\C\to\Qbar_N$. For $\tau\in\mathcal{P}$ let $w_\tau$ be the place of~$E$ induced by $\iota\circ\tau$, above the prime of~$K$ on which $v_\iota$ is positive, and let $\Sigma_\iota=\{\bar w_\tau:\tau\in\mathcal{P}\}$ and $\Sigma_\iota^+=\Sigma_\iota\cap\Sigma_N$. Here $\bar w_\tau\in\Sigma^+_\iota$ exactly when $\tau\in I_\iota$ (Lemma~\ref{lem:siz-branching}(3)), and the component at~$\bar w_\tau$ acts on the $\tau$-factor of a weight (Definition~\ref{def:nor-chain}(3)). Identify $\U(\mathcal{X}_j)(F_v)$ with $\GL_{\dim\mathcal{X}_j}(\Q_N)$ through the component at $w\in\Sigma_\iota$. Let $\mathbf d_j$ be $\diag(1,\dots,1,N)$ at~$\Sigma^+_\iota$ and~$1$ elsewhere on~$\Sigma_\iota$, and $\mathbf u_j=\diag(1,\dots,1,N)^{-1}$ at all of~$\Sigma_\iota$. Conjugation by~$\mathbf d_j$ carries~$\mathsf K_j$ at these places to $H=\prod_w\{g\in\GL_{\dim\mathcal{X}_j}(\Z_N):ge_{\mathrm{last}}\equiv e_{\mathrm{last}}\bmod N\}$. For~$\mathbf s$ with $\mathbf s^{-1}\mathsf K_j\mathbf s$ integral let $\mathcal V_\iota(\mathbf s)$ be the set of~$\phi$ with $\rho(\mathbf s)^{-1}\phi$ integral at $(N,\iota)$, so that $\mathcal V_\iota(1)=\mathcal{V}_\iota$. Let $\psi_0$ be a nontrivial character of $\Q_N/\Z_N$ and $\psi_N(\alpha)=\prod_w\psi_0(\alpha_w/N)$ for tuples of residues. On forms of level~$\mathsf K_j$ define the character-weighted sum of translations at~$N$ by $\mathcal F_j=\rho(\mathbf u_j)\sum_y\psi_N(y)\,\rho(\mathbf d_j\mathbf k_y\mathbf d_j^{-1})$. The sum is over the tuples $y=(y_w)_{w\in\Sigma_\iota}$ of vectors of $\F_N^{\dim\mathcal{X}_j}$ with nonzero last entries, $\psi_N(y)=\psi_N((y_{w,\mathrm{last}})_w)$, and $\mathbf k_y$ is an integral invertible matrix with last row and last column congruent to~$y$.

\begin{lemma}[The level prime]\label{lem:siz-level}
For every finite family $\phi_1,\dots,\phi_s$ of $\iota$-integral ramified columns there is a matrix $(a_{ij})\in M_s(O_\iota)$, independent of~$\vartheta$ and~$\Psi$, with $v_\iota(\det(a_{ij}))\le4mn_Fb\,n_0$. For all~$i$, every twist~$\vartheta$ of conductor prime to~$N$ and every finitely supported~$\Psi$ satisfying~(G1)--(G5) for~$\vartheta$, it satisfies $v_\iota\bigl(\mathcal D_\vartheta(\Psi)\sum_ja_{ij}\phi_j\bigr)\ge-3mn_Fb$ at every point.
\end{lemma}

\begin{proof}
By~(G5) the paired translations give the operator~$\mathcal F_0$. A limiting closing probability bounds the index of the chain of submodules defined by its powers. Lemma~\ref{lem:siz-jets}(1) bounds the remaining denominators.

On the forms $\rho(\mathbf d_0)^{-1}\phi$, of level~$H$ at~$\Sigma_\iota$, $\mathcal F_0$ acts as $\rho(\mathbf u_0)\sum_y\psi_N(y)\rho(\mathbf k_y)$, with $\mathbf k_y\in\alpha\,n(\xi)H$ for $y=\alpha(\xi,1)$, $n(\xi)$ unipotent of last column $(\xi,1)$, and $\mathbf u_0n(\xi)=n(N\xi)\mathbf u_0$. For a Haar-distributed $\mathbf a\in H$ the coset $\mathbf a\mathbf u_0H$, uniformly distributed in $H\mathbf u_0H/H$ (Lemma~\ref{lem:gau-uniform}(4)), is $n(N\xi)\mathbf u_0H$ exactly for the residue~$\xi$ of $N^{-1}$ times the upper right block of~$\mathbf a$. So $\mathcal F_0$ is a $\psi_N$-weighted sum of central translations times $\sum_{\xi}\rho(n(N\xi)\mathbf u_0)=N^{n_F(\dim\mathcal{X}_0-1)}\E[\rho(\mathbf a\mathbf u_0)]$, the Hecke operator of $H\mathbf u_0H$. It preserves the level and maps $\mathcal V_\iota(\mathbf d_0)$ into $\mathcal V_\iota(\mathbf d_0\mathbf u_0)$.

Let $\mathcal{V}^{(0)}=\mathcal{V}_\iota$ and $\mathcal{V}^{(i+1)}=\{\phi\in\mathcal{V}^{(i)}:\mathcal F_0^i\phi\in\mathcal V_\iota(\mathbf d_0)\}$ for $0\le i\le m/2$. With $O$, $q_O$, $e_O$, $\operatorname{ix}$ as in Section~\ref{sec:index}, the lift of a closed bridge on the torus of the columns to the cover of a submodule~$\mathcal{V}'$ is a closed path with limiting probability $q_O^{-e_O\operatorname{ix}(\mathcal{V}')}$, and the normalized lengths of successive quotients add along chains (Remark~\ref{rem:idx-return}). By the mapping properties of~$\mathcal F_0$ established above, $\mathcal{V}^{(i+1)}$ is the preimage under~$\mathcal F_0^i$ of $\mathcal V_\iota(\mathbf s)\cap\mathcal V_\iota(\mathbf d_0)$, where $\mathbf s=1$ or~$\mathbf d_0\mathbf u_0$. Thus the quotient $\mathcal{V}^{(i)}/\mathcal{V}^{(i+1)}$ embeds in the quotient of $\mathcal V_\iota(\mathbf s)$ by this intersection, so the normalized length of the former is at most that of the latter. The intersection contains the forms whose coordinates in the frame~$\mathbf s$ (monomials of degree~$a$ in $k$ variables at each $\tau\in\mathcal{T}$, at each class) are divisible by~$N$ to their total last-coordinate degrees, and a uniformly distributed residue of $\mathcal V_\iota(\mathbf s)$ (Remark~\ref{rem:idx-return}) has independent uniformly distributed coordinates, so it lies there with probability $q_O^{-e_O\delta}$, $\delta$ the sum of these degrees. Moreover, $\delta=n_0Ta/k$, as at a uniformly distributed coordinate the $k$ exponents at each $\tau\in\mathcal{T}$ are exchangeable with sum~$a$, so each has mean~$a/k$. So the lift of a closed bridge to the cover defined by~$\mathcal{V}^{(m/2+1)}$ is a closed path with limiting probability at least $q_O^{-e_O(m/2+1)n_0Ta/k}$, and Lemma~\ref{lem:idx-exponent}(3), with $O'=O_\iota$, gives $(a_{ij})$ with all $\sum_ja_{ij}\phi_j\in\mathcal{V}^{(m/2+1)}$ and $v_\iota(\det(a_{ij}))\le(m/2+1)n_0Ta/k\le4mn_Fbn_0$, as $T\le n_F$, $a\le2xb$ (Lemma~\ref{lem:sizes}(4)) and $k\ge x^5/2$~\eqref{eq:dat-ranks}.

Let $Y_j(\varphi)$ be the $j$-th integral for one tuple of the datum, with the local function~$\varphi$ in place of the vacuum vector at~$\Sigma_\iota$, composed with $\rho(\mathbf d_j)^{-1}$ and~$\rho(\mathbf d_{j+1})$, and $\mathbf 1_y$ the indicator of the integral matrices with last column congruent to~$y$. By~(G5), at an even step~$j$ the paired translations act by $c_j\rho(\mathbf u_{j+2})\sum_yY_{j+1}(\widehat{\mathbf 1}_y)Y_j(\mathbf 1_y)$, where $\widehat{\mathbf 1}_y(A)=\mathbf 1_{\mathrm{int}}(A)\psi_N(\mathrm{row}_{\mathrm{last}}(A)\,y)$ and $c_j$ is a nonnegative power of~$\sqrt N$ times two values at determinants of splitting characters, of total valuation at least $-4n_Fb$ by the infinity type and $w_j(\tau)\le2b$ (Lemma~\ref{lem:sizes}(4)), the characters being unramified above~$N$ (\eqref{eq:row-mu}, Lemma~\ref{lem:row-splitting}). On ramified columns, central characters and covariance reduce the sum to an integer times the term at $y=e_{\mathrm{last}}$, and a manipulation of indicators, which we omit, gives
\begin{equation*}
 \rho(\mathbf u_{j+1})Y_j(\widehat{\mathbf 1}_{e_{\mathrm{last}}})=\mathcal F_{j+1}Y_j(\mathbf 1_{e_{\mathrm{last}}})=N^{n_F(\dim\mathcal{X}_{j+1}-\dim\mathcal{X}_j)/2}\,Y_j(\mathbf 1_{e_{\mathrm{last}}})\,\mathcal F_j\,.
\end{equation*}
So the chain is a product of the~$c_j$, of integers and of nonnegative powers of~$N$, times the composite of the $Y_j(\mathbf 1_{e_{\mathrm{last}}})$ applied to $\mathcal F_0^{m/2}\phi\in\mathcal V_\iota(\mathbf d_0)$. By Fourier inversion (Lemma~\ref{lem:dict-phase}(1)), the indicator $\mathbf 1_{e_{\mathrm{last}}}(A)$ is the mean of $\boldsymbol\chi(\mathrm{col}_{\mathrm{last}}(A)-e_{\mathrm{last}})$ at a uniformly distributed character~$\boldsymbol\chi$ of the residues of the last column, a group of order $N^{n_Fn_{j+1}}$. Each~$\boldsymbol\chi$ acts as a translation with denominator~$N$ at the~$w_\tau$, which Lemma~\ref{lem:siz-jets}(1) makes integral, with $p=N$, $c'=\bar\pi_{01}$ and $\varkappa$ in the prime of~$K$ below the~$w_\tau$ and prime to its conjugate, so that $v_\iota(\bar\varkappa)=0$. Each lift thus lowers valuations by at most $n_Fn_{j+1}\le n_Fb$, and the terminal form~$\Phi$ has $v_\iota(\rho(\mathbf d_m)^{-1}\Phi)\ge-3mn_Fb$ at points integral above~$N$. Finally, $R_{\mathrm{br}}\Phi(\diag(\gamma',\cdot\,))$ transforms under $\U(1)(F)$ through the weights~$\beta_\tau$ (Lemma~\ref{lem:siz-branching}(1)). So moving the last entry of~$\mathbf d_m^{-1}$, of valuation $-\ind_{I_\iota}(\tau)$ at~$\bar w_\tau$, into a global element (weak approximation) changes valuations by $v_\iota(d_N)$ (Lemma~\ref{lem:siz-branching}(3)), which gives the claim.
\end{proof}

\subsection{Construction of the projected rows}

\begin{lemma}[Short integral columns]\label{lem:siz-generators}
There is a finite set~$\mathfrak C_0$ spanning~$\mathcal{V}_{\mathrm{ram}}$ of columns integral at every $(\ell,\iota)$ with $\log^+\norm{\phi(\gamma)}_\sigma^2\le B$ for all $\phi\in\mathfrak C_0$, $\gamma\in\U(\mathcal{X}_0)(\A_{F,f})$ and~$\sigma$.
\end{lemma}

\begin{proof}
For a class $c\in\mathcal C$ with representative~$h_c$, the lattice $\Lambda_c=\mathcal{X}_0\cap h_c\widehat\calO_E^{\,k}$ (Section~\ref{subsec:tr-marked}) lies in the genus of $\widehat\calO_E^{\,k}$. So, as in the proof of Lemma~\ref{lem:siz-classes}, Lemma~\ref{lem:gau-covering}(3) gives $v_1,\dots,v_k\in\Lambda_c$, independent over~$E$, with $\abs{\tau(v_i)}\le R_0=36n_Fk\,N_1d$. The coefficients~$C_\alpha$, $\abs\alpha=a$, of $(\sum_iX_iv_i)^{\otimes a}$ are integral symmetrized tensors spanning~$\Sym^a$. They are means over independent uniformly distributed exit angles, $C_\alpha=\E\bigl[e^{-i\sum_i\alpha_i\boldsymbol\phi_i}(\sum_ie^{i\boldsymbol\phi_i}v_i)^{\otimes a}\bigr]$ by~\eqref{eq:gau-polydisc}, so they have norm at most $(kR_0)^a$. The columns supported on one class with value $\bigotimes_{\tau\in\mathcal{T}}C_{\alpha_\tau}$ at~$h_c$ (the stabilizers are trivial, Lemma~\ref{lem:tr-marked}(1)) span~$\mathcal{V}$ and have $\log\norm{\phi(\gamma)}_\sigma^2\le2Ta\log(kR_0)$. They are integral, as their values at representatives integral above~$\ell$ are symmetrized tensors of $\ell$-integral vectors. Their images under $\prod_{w\in\Sigma_N}(1-z_w)$ span~$\mathcal{V}_{\mathrm{ram}}$, and $2n_F\log2+2Ta\log(kR_0)=O(n_Fa\log x)\le B$.
\end{proof}

For $g\in G$ and $\phi\in\mathcal{V}_{\mathrm{ram}}$ put, with $c_\Theta$ and~$\Psi_\vartheta$ as in Proposition~\ref{prop:fc-period-identity},
\begin{equation}\label{eq:siz-rows}
 \Pi_g\phi=\abs G\,\rho(e)\rho(g)P^\circ(c_\Theta\phi)\in\mathcal{W}\,,\qquad\mathcal Z_\vartheta(\phi)=\Theta_\vartheta P^\circ(c_\Theta\phi)=\mathcal D_\vartheta(\Psi_\vartheta)\phi\,,
\end{equation}
and let $\rho_m(g)$ be right translation of forms on~$\U(\mathcal{Y}_m)$ by the element acting at the places in~$\Sigma_{01}$ as an integral lift of~$g$ on the first $r$ coordinates and trivially elsewhere, and $\rho_m(e)$ the corresponding action of~$e$.

\begin{lemma}[Projected rows]\label{lem:siz-equivariance}
Let $\vartheta$ be a twist, $g\in G$ and $\phi\in\mathcal{V}_{\mathrm{ram}}$.
\begin{enumerate}
\item The operators satisfy $\Theta_\vartheta\rho(g)=\rho_m(g)\Theta_\vartheta$, so that $\Theta_\vartheta\rho(e)=\E[\alpha_{\mathbf u}\rho_m(\mathbf u)]\Theta_\vartheta$ for $\mathbf u$ uniformly distributed on~$G$ and $\Theta_\vartheta\Pi_g\phi=\sum_{u\in G}\alpha_u\,\rho_m(ug)\mathcal Z_\vartheta(\phi)$, where $\alpha_u=\sum_{\pi\in\Pi_{\mathrm{typ}}}\dim\pi\,\tr\pi(u^{-1})$ (Definition~\ref{def:tr-good-types}). The $\alpha_u$ are algebraic integers and the $\rho_m(u)$ preserve integrality, so if $q\,\mathcal Z_\vartheta(\phi)$ is integral at $(\ell,\iota)$ for some $q\in\Q$, so is $q\,\Theta_\vartheta\Pi_g\phi$.
\item For every~$\sigma$, the norm of~$\mathcal{H}_\vartheta$ satisfies $\norm{\Theta_\vartheta\Pi_g\phi}_\sigma\le\abs G\,\norm{\mathcal Z_\vartheta(\phi)}_\sigma$.
\item The group~$G$ satisfies $2\log\abs G\le44n_Fr^2\mathcal{L}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At $w\in\Sigma_{01}$ the Schwartz function of the $j$-th integral is the indicator of the matrices congruent to the block inclusion $\mathcal{Y}_j\hookrightarrow\mathcal{Y}_{j+1}$ (Definition~\ref{def:nor-levels}), fixed by the Weil action of the block lifts $\tilde g_j,\tilde g_{j+1}$ of~$g$, as $X\mapsto\tilde g_{j+1}^{-1}X\tilde g_j$ is integral and the splitting characters agree on equal determinants. Each integral, a mean at a Haar-distributed point, therefore intertwines them by the invariance of its law. By induction $\Theta_\vartheta\rho(g)=\rho_m(g)\Theta_\vartheta$, and expanding $\abs G\,e=\sum_u\alpha_uu$ gives the formulas, the~$\alpha_u$ being sums of roots of unity and $\rho_m(u)$ a translation by an element integral and invertible everywhere. (2) By the inversion invariance of the law of~$\mathbf u$, the conjugate $\E[\sigma(\alpha_{\mathbf u})\rho_m(\mathbf u)]$ of~$\rho_m(e)$ is a self-adjoint idempotent ($\rho_m(\mathbf u)$ rational unitary, $\alpha_{u^{-1}}=\overline{\alpha_u}$, $\sigma$ commuting with complex conjugation on cyclotomic numbers), a conditional expectation of Gaussian variables (Lemma~\ref{lem:dict-schur}(1)), which does not increase second moments. Moreover, $\rho_m(g)$ permutes the classes with their weights and acts by rational unitary matrices. (3) Lemma~\ref{lem:sizes}(5) gives $\abs G\le(p_0p_1)^{n_Fr^2}\le b^{22n_Fr^2}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
By Proposition~\ref{prop:selection}, $D>0$. Put $l_p=3L_p$ for the primes $p<x_1$ not split in~$K$, $l_N=4mn_Fb$, and $l_p=0$ otherwise, so that $\sum_pl_p\log p\le B$ (Lemma~\ref{lem:nor-gains}(5)). With the~$\mathcal G_p$ of Proposition~\ref{prop:divisibility}, zero for $p\ge x_1$ by part~(3) there and set to zero for $p=N$ and split~$p$, put $q_*=\prod_pp^{\lfloor l_p-\mathcal G_p\rfloor}\in\Q_{>0}$.

For a prime~$p$, $\iota\colon\C\to\Qbar_p$, a twist~$\vartheta$ of conductor prime to~$p$ and integral ramified columns $\phi_1,\dots,\phi_s$, there is $(a_{ij})\in M_s(O_\iota)$, independent of~$\vartheta$, with $v_\iota(\det(a_{ij}))\le n_0l_p$ and all $q_*\mathcal Z_\vartheta(\sum_ja_{ij}\phi_j)$ integral at $(p,\iota)$, as $\mathcal Z_\vartheta=\mathcal D_\vartheta(\Psi_\vartheta)$~\eqref{eq:siz-rows} and $v_p(q_*)=-\lceil\mathcal G_p-l_p\rceil$: by Proposition~\ref{prop:index}(3) for nonsplit $p<x_1$ (valuations $\ge\mathcal G_p-2L_p\ge\lceil\mathcal G_p-3L_p\rceil$, as $L_p\ge1$), by Lemma~\ref{lem:siz-level} for $p=N$ (valuations $\ge-3mn_Fb\ge-\lfloor4mn_Fb\rfloor$), and by Lemma~\ref{lem:siz-jets}(2) with the identity matrix otherwise.

For $g\in G$, $\phi\in\mathfrak C_0$ and $y=q_*\Pi_g\phi$, Lemma~\ref{lem:siz-equivariance}(2),(3), the class sum~\eqref{eq:row-sigma}, Lemma~\ref{lem:siz-classes} for~$\mathcal{Y}_m$, Proposition~\ref{prop:size} with $\beta=B$ (Lemma~\ref{lem:siz-generators}) and $2\log q_*\le2\sum_p(l_p-\mathcal G_p)\log p$ give $\log\norm{\Theta_1y}_\sigma^2\le h_0+4B+O(n_Fr^2\mathcal{L})+x^{O(1)}$, where
\begin{equation*}
 h_0=m\Bigl[Ts_0(a)+k\sum_{\tau\in\mathcal{P}}s_0(u_\tau)\Bigr]-Ta\log N-2\sum_p\mathcal G_p\log p\,.
\end{equation*}

By Proposition~\ref{prop:divisibility}(3), $2\sum_p\mathcal G_p\log p=m\sum_{\tau\in\mathcal{T}}A_\tau(a)+mk\sum_{\tau\in\mathcal{P}}A_\tau(w_\tau)$, so~\eqref{eq:cmp-height}, \eqref{eq:dat-R} and~\eqref{eq:cmp-centring} give
\begin{equation*}
 h_0-h+m\mathcal{R}=mT\bigl[s_0(a)-a(\log a-1-\ell_d-\bar w)\bigr]-Ta\log N=T\bigl\{mr_a+a\bigl[m(\bar w+\lambda_E)-\log N\bigr]\bigr\}\,.
\end{equation*}
By Lemma~\ref{lem:auxiliary-primes}(3), the level prime satisfies $\log N\ge m\bar w+(m-1)\lambda_E-15\mathcal{L}/2$, which cancels the term $ma(\bar w+\lambda_E)$ of~\eqref{eq:cmp-centring} up to $a(\lambda_E+15\mathcal{L}/2)=O(a\mathcal{L})$, where $\lambda_E=O(\mathcal{L})$ by Lemma~\ref{lem:sizes}(2),(5). With $r_a\le1+\mathcal{L}$ and $T\le n_F$ this gives $h_0-h+m\mathcal{R}\le n_F\{m(1+\mathcal{L})+O(a\mathcal{L})\}\le B$, so $\log\norm{\Theta_1y}_\sigma^2\le h-m\mathcal{R}+5B+O(n_Fr^2\mathcal{L})+x^{O(1)}\le h-m\mathcal{R}+\mathcal{L} B=V_0/D_1$.

With $G_0$ of Proposition~\ref{prop:selection}, $\abs{G_0}n_0\le5D\log(1+b^2)$, and the sum~$\mathcal{W}_0$ of the spaces $\rho(e)\rho(g)P(\mathcal{V}_{\mathrm{ram}})$, $g\in G_0$, has dimension at least $(1-4b^{-2})D$. As $q_*\Pi_g\phi$ is a nonzero multiple of $\rho(e)\rho(g)P\phi$ and $\mathfrak C_0$ spans~$\mathcal{V}_{\mathrm{ram}}$, a basis $y_1,\dots,y_{D_1}$ of~$\mathcal{W}_0$ among the $q_*\Pi_g\phi$, $g\in G_0$, $\phi\in\mathfrak C_0$, satisfies~\eqref{eq:cmp-upper}. Given $p$, $\iota$ and~$\vartheta$ of conductor prime to~$p$, the local integrality statement above, applied for each $g\in G_0$ to the~$\phi_i$ with $y_i=q_*\Pi_g\phi_i$, gives a block diagonal matrix~$(c_{ij})$ with $v_\iota(\det(c_{ij}))\le\abs{G_0}n_0l_p$ and, by Lemma~\ref{lem:siz-equivariance}(1), all $\Theta_\vartheta(\sum_jc_{ij}y_j)$ integral at $(p,\iota)$. So Definition~\ref{def:cmp-index} holds with $\nu_p=\abs{G_0}n_0l_p\log p$, and $\sum_p\nu_p\le\abs{G_0}n_0B\le\Delta$.

By Lemma~\ref{lem:gau-determinant} the moment divided by~$D_1!$ is the Gram determinant of the $\Theta_1y_i$ for $\inner\cdot\cdot_\sigma$. For the Gaussian variables $\mathbf x_i=\inner Z{\sigma[\Theta_1y_i]}$, with $Z$ a standard Gaussian vector in~$\mathcal{H}_1^{\mathrm{val}}$, Lemma~\ref{lem:dict-schur} makes the $i$-th vector multiply this determinant by the conditional variance of~$\mathbf x_i$ given the earlier ones, at most $\E\abs{\mathbf x_i}^2=\norm{\Theta_1y_i}_\sigma^2$ (Lemma~\ref{lem:gau-moments}(1)) as the residual is centered and independent of them. By induction and the bound $\log\norm{\Theta_1y}_\sigma^2\le V_0/D_1$ above, the moment divided by~$D_1!$ is at most $\prod_{i\le D_1}\norm{\Theta_1y_i}_\sigma^2\le e^{V_0}$, which is~\eqref{eq:cmp-V0}.
\end{proof}

\section{Projected moments and Haar means}\label{sec:projections}
We establish two twist-independent inputs for the lower bound (Proposition~\ref{prop:lower}). Projected determinants are Gaussian moments. Squared norms of theta lifts are Haar means. Sections~\ref{subsec:prj-heights} and~\ref{subsec:chs-measure} treat the dependence on the twist: they bound the heights of ratios of twisted and untwisted quantities, and they express the squared norms of the rank-one lifts through an integral measure.

\subsection{Characters and source spaces for the theta lifts}\label{subsec:prj-pairs}

\begin{lemma}\label{lem:dict-partial-hecke}
Let $\nu$ and~$S$ be as in Definition~\ref{def:row-hecke}. For $n\ge1$ let $\lambda(n)$ be the sum of $\nu(\mathfrak a)=\prod_w\nu(\varpi_w)^{\ord_w\mathfrak a}$ over the integral ideals~$\mathfrak a$ of norm~$n$ prime to~$S$, and put $\lambda(n)=0$ for $n\le0$. Let $W$ be the winding number of the closed bridge of duration $1/(2\pi t)$ on~$\R/\Z$. For $\re z>1$, with absolute convergence,
\begin{equation}\label{eq:dict-partial-hecke}
 L^S(z,\nu)=\frac{\pi^{z/2}}{\Gamma(z/2)}\int_0^\infty\Bigl(\sum_{n\in\Z}e^{-\pi n^2t}\Bigr)\E\bigl[\lambda(W)\bigm|W\in\Z\bigr]\,t^{z/2}\,\frac{\dd t}{t}\,.
\end{equation}
\end{lemma}

\begin{proof}
Apply~\eqref{eq:circle-law} with $q=1$, integrate term by term, and compare with the Euler product~\eqref{eq:row-hecke} (unique factorization~\cite[Ch.~I, \S3]{Neukirch1999}).
\end{proof}

For nontrivial~$\nu$, $L^S(1,\nu)$ is the limit of~\eqref{eq:dict-partial-hecke} as real $z\downarrow1$ (Definition~\ref{def:row-hecke}).

For a character~$\mu$ of $[\U(1)]$, $\mu^{\mathrm{BC}}$ is its base change (Section~\ref{subsec:row-characters}). At split $v=w\bar w$, $\U(1)(F_v)=E_w^\times$ via the $w$-coordinate. Suppose that the finite unit character of~$\mu$ is $\prod_{w\in\Sigma}\psi_w\circ\mathrm{red}_w$, where $\mathrm{red}_w\colon\calO_{E_w}^\times\to k_w^\times$ is the reduction and no two places of~$\Sigma$ are conjugate. Extend the family $(\psi_w)_w$ of characters of the residue-field units by $\psi_w=1$ off~$\Sigma$. For a twist~$\vartheta$ denote this family by~$\psi^\natural_\vartheta$. It is supported on~$Q_\vartheta$. For $\mu^0_j\vartheta$ of~\eqref{eq:row-mu} the family is $\omega^j\psi^\natural_\vartheta$ ($\omega_w=1$ off~$\Sigma_{01}$). The places above $p_0p_1$ form the set $S_{01}=\Sigma_{01}\cup\bar\Sigma_{01}$. Fix injections $t_p\colon\overline\F_p^\times\to\C^\times$, and let $g_q\in\F_q^\times$ satisfy $t_p(g_q)=e^{2\pi i/(q-1)}$. Under this identification, the element of~$\F_q^\times$ corresponding to a character~$\chi$ of~$\F_q^\times$ is $\mathrm{nm}(\chi)=t_p^{-1}(\chi(g_q))$. So $\mathrm{nm}$ preserves orders, and $t_p(\mathrm{nm}(\chi))=e^{2\pi ic/(q-1)}$ if $\chi=t_p^{\,c}$. Residue fields above~$p$ lie in~$\overline\F_p$, with $k_w=\F_{p_i}$ for $w\in\Sigma_{01}$. We use~$t_p$ to extend the characteristic polynomials of Definition~\ref{def:tr-good-types} to $\GL_n(\F_q)$ for every power~$q$ of~$p$ and every $n\ge1$. For the cuspidal representation attached to a character~$\chi$ of~$\F_{q^n}^\times$ with $n$ distinct conjugates, the polynomial is the minimal polynomial of~$\mathrm{nm}(\chi)$ over~$\F_q$.

\begin{lemma}\label{lem:prj-type-characters}
(1) For $w\in\Sigma_{01}$, the character~$\omega_w$ has order~$B_{\mathrm t}$. For every such~$w$ and $0<\abs j\le8m$, the character satisfies $\omega_w^j\ne1$. For every such~$w$, every $0<\abs j\le m$ and every prime~$\ell$, the prime-to-$\ell$ part of the order of~$\omega_w^j$ is at least $64m^{21}$. (2) A twist~$\vartheta$ is unramified above $p_0p_1$. It belongs to~$\mathfrak X_m$ (Definition~\ref{def:row-twist}) if and only if $\psi^\natural_{\vartheta,w}$ has order greater than~$m$ for every $w\in Q_\vartheta$.
\end{lemma}

\begin{proof}
(1) The character~$\omega_w$ is the $B_{\mathrm t}$-th power of a character of order $B_{\mathrm t}^2=Q_x\mid p_i-1$ (Lemma~\ref{lem:auxiliary-primes}). As $2^{4(e_2+6)}3^{e_2+6}\mid B_{\mathrm t}$ ($16\cdot3\mid M$) and $2^{e_2}=m^{22}$, $B_{\mathrm t}>8m$ and the $2$- and $3$-parts of the order of~$\omega_w^j$, $0<\abs j\le m$, one of them prime to~$\ell$, are at least $2^{e_2+6}/m=64m^{21}$. (2) The set~$Q_\vartheta$ avoids~$S_{01}$. The character~$\vartheta^i$ ramifies at $w\in Q_\vartheta$ exactly when $(\psi^\natural_{\vartheta,w})^i\ne1$.
\end{proof}

\begin{definition}\label{def:prj-pairs}
(1) Let $\mathcal P_{\mathrm c}$ consist of the pairs $(\nu,z)$ where $\nu$ is a character of $[\U(1)]$ of weight $(-c_\tau)_{\tau\in\mathcal{P}}$ whose characters on the residue-field units are nontrivial exactly on~$\Sigma_{01}$, and $z$ is an integer with $1\le z\le t_r$ and $z\le c_\tau\le4b$. (2) For $1\le j\le m$, let $\mathcal P_{1,j}$ consist of the pairs $(\nu,z)$ where $z$ is an integer with $m<z\le r$, $\nu$ is a character of $[\U(1)]$ of weight $(-c_\tau)_{\tau\in\mathcal{P}}$ with characters~$\omega^j$ on the residue-field units, and $w_j(\tau)+r-t_r\le c_\tau\le w_j(\tau)$. (3) For $(\nu,z)\in\mathcal P_{\mathrm c}$ and a twist~$\vartheta$, $R_{\nu,z}(\vartheta)$ is the ratio of winding transforms (Lemma~\ref{lem:dict-partial-hecke})
\begin{equation}\label{eq:prj-ratio}
 R_{\nu,z}(\vartheta)=\Abs{L^{S_{01}\cup Q_\vartheta\cup\bar Q_\vartheta}\bigl(z,((\nu\vartheta)^{\mathrm{BC}})^{-1}\bigr)}\Big/\Abs{L^{S_{01}}\bigl(z,(\nu^{\mathrm{BC}})^{-1}\bigr)}\,.
\end{equation}
The set~$\bar Q_\vartheta$ consists of the conjugates of the places of~$Q_\vartheta$. (4) Put $G_*=\prod_{w\in\Sigma_{01}}\abs{\GL_{rt_r}(k_w)}$. Put $c_\ell=v_\ell(G_*)+2^{-\ell}$.
\end{definition}

We have $\mathcal P_{1,j}\subseteq\mathcal P_{\mathrm c}$. Indeed, $\omega^j$ is nontrivial exactly on~$\Sigma_{01}$ by Lemma~\ref{lem:prj-type-characters}(1), and $z\le r\le t_r$ and $z\le3r^8-4r\le c_\tau\le\beta_1+(2m+1)r^8\le4b$ by Lemma~\ref{lem:sizes}(1),(4).

\begin{lemma}\label{lem:prj-edge}
(1) Let $\chi$ be a unitary Hecke character of~$E$ such that neither~$\chi$ nor~$\chi^2$ is $\abs\cdot_E^{i\alpha}$ with $\alpha\in\R$. Let $S$ be a finite set of finite places containing those where~$\chi$ ramifies. The winding transform $L^S(s,\chi)$ is holomorphic and nonzero at~$1$. (2) Let $(\nu,z)\in\mathcal P_{\mathrm c}$. Let $\vartheta$ be a twist. Let $S'$ be a finite conjugation-stable set of finite places containing $S_{01}\cup Q_\vartheta$. The winding transform $L^{S'}(z,((\nu\vartheta)^{\mathrm{BC}})^{-1})$ is real and positive. Hence $R_{\nu,z}(\vartheta)>0$. The absolute values in~\eqref{eq:prj-ratio} may therefore be omitted.
\end{lemma}

\begin{proof}
(1) The winding transform $L^S(s,\chi)$ of a unitary Hecke character~$\chi$ continues meromorphically to~$\C$, entire unless $\chi=\abs\cdot_E^{i\alpha}$, and $\zeta^S_E=L^S(\cdot,1)$ has a simple pole at~$1$~\cite[Main Theorem~4.4.1]{Tate1967}.
For real $s>1$ the product $(\zeta_E^S(s))^3\abs{L^S(s,\chi)}^4\abs{L^S(s,\chi^2)}$ is at least one~\cite{Hecke1920,Davenport1980}.
Indeed, writing $\chi(\varpi_w)=e^{i\phi_w}$ and $q_w=\abs{k_w}$, the term of degree $n\ge1$ at $w\notin S$ in its logarithm is
$q_w^{-ns}(3+4\cos(n\phi_w)+\cos(2n\phi_w))/n=2q_w^{-ns}(1+\cos(n\phi_w))^2/n$.
By Tate's theorem, both character factors are holomorphic at one.
A zero of $L^S(s,\chi)$ there would make the product $O(s-1)$, since $\zeta_E^S$ has a simple pole.

(2) At each chosen complex place, $\chi=((\nu\vartheta)^{\mathrm{BC}})^{-1}$ has component $\xi\mapsto(\xi/\bar\xi)^{c_\tau}$.
Since $c_\tau\ge1$, both $\chi$ and $\chi^2$ are nontrivial on the unit circle, where every imaginary power of the idele norm is trivial.
For real $s>1$, $L^{S'}(s,\chi)/\zeta_E^{S'}(s)=\E\chi(\mathbf A)$ for a random integral ideal~$\mathbf A$ prime to~$S'$ with $\Prob(\mathbf A=\mathfrak b)$ proportional to $\Nm\mathfrak b^{-s}$.
Its prime exponents are independent by the Euler product.
At an inert place a uniformizer comes from~$F$ by Lemma~\ref{lem:tr-unramified}, and $\chi$ is trivial on its idele because base change evaluates $x/\bar x$.
At a split pair the two character values are conjugate and the residue cardinalities agree.
Consequently $\E\chi(\mathbf A)=\abs{\E\chi(\mathbf B)}^2>0$, where $\mathbf B$ is the part of $\mathbf A$ at one place of each split pair and the Euler product for this expectation converges to a nonzero value.
At~$s=1$ the right limit is nonnegative and is nonzero by~(1). Thus the two winding transforms in~\eqref{eq:prj-ratio} have positive limits at one, for $\nu\vartheta$ with $S'=S_{01}\cup Q_\vartheta\cup\bar Q_\vartheta$ and for~$\nu$ with $S'=S_{01}$.
\end{proof}

\begin{definition}\label{def:sep-source}
For $1\le j\le m$, $\mathcal Z_j$ is~$E^r$ with the form $\sum_{i\le k+j-1}\bar v_iv'_i-\sum_{i>k+j-1}\bar v_iv'_i$, of signature $(k+j-1,m-j)$ at every real place, and $\mathrm{hc}_i(\tau)=k/2-1-i$ for $0\le i<k-1$, $\mathrm{hc}_i(\tau)=r^8-w_{i+2-k}(\tau)$ for $k-1\le i<r$ (Section~\ref{sec:translate}). Let $\mathcal A(\mathcal Z_j)$ be the space of automorphic forms on~$\U(\mathcal Z_j)$ with a finite second moment at a Haar-distributed point of $[\U(\mathcal Z_j)]$ that are invariant under the elements of the stabilizer of~$\widehat\calO_E^{\,r}$ congruent to~$1$ modulo every $w\in\Sigma_{01}$ and satisfy the following condition at each real place. There they generate the discrete series with Harish-Chandra parameter $(\mathrm{hc}_i(\tau))_i$ (for $j=m$, the irreducible representation with this infinitesimal character), and they are highest-weight vectors of its lowest $K$-type. Put $S_j=\rho(e)\mathcal A(\mathcal Z_j)$, where $\rho$ is the right translation and $e$ is as in Definition~\ref{def:row-rows}.
\end{definition}

The data~$\mathcal D$ for a theta lift consist of a finite set~$Q_{\mathcal D}$ of places as in Definition~\ref{def:row-twist}, integers $n_{\mathcal D},t_{\mathcal D}\ge1$, a source~$\mathcal{Y}_{\mathcal D}$ of dimension~$n_{\mathcal D}$ with a diagonal form with entries~$\pm1$, the target $\mathcal{X}_{\mathcal D}=E^{n_{\mathcal D}+t_{\mathcal D}}$ with the form $\sum_i\bar v_iv'_i$, a character~$\mu_{\mathcal D}$ of $[\U(1)]$ with characters~$\psi_{\mathcal D}$ on the residue-field units supported on $\Sigma_{01}\cup Q_{\mathcal D}$, and polynomials $P_w\in k_w[X]$, $w\in\Sigma_{01}$. The associated lift is that of Definition~\ref{def:gen-single-lift}, or of Section~\ref{subsec:chs-measure} for the rank-one data below.

\begin{definition}\label{def:prj-apt}
For $1\le j\le m$ and a twist~$\vartheta$, the data for the $j$-th lift at~$\vartheta$ are $(Q_\vartheta,r,t_r,\mathcal Z_j,\mu^0_j\vartheta)$ with the polynomials of a representation in~$\Pi_{\mathrm{typ}}$ (Definition~\ref{def:tr-good-types}). The rank-one data at~$\vartheta$ attached to $(\nu,z)\in\mathcal P_{1,j}$ are $(Q_\vartheta,1,2z-1,\langle1\rangle,\nu\vartheta)$ with all $P_w=X-1$. We shall use the following four conditions on the data~$\mathcal D$ for the twist~$\vartheta$. (1) $Q_{\mathcal D}=Q_\vartheta$ and $\psi_{\mathcal D}=\omega^j\psi^\natural_\vartheta$ for some $1\le j\le m$. (2) $n_{\mathcal D}\le r$ and $t_{\mathcal D}\le t_r$ are odd. (3) Each~$P_w$ is monic and squarefree of degree~$n_{\mathcal D}$, prime to~$X$ and to $X-\mathrm{nm}(\psi_{\mathcal D,w})$. (4) For $i=0,1$ some $w\in\Sigma_i$ has either $n_{\mathcal D}=r$ and $P_w$ irreducible with a root generating $\F_{p_i^r}^\times$, or $n_{\mathcal D}=1$ and $P_w=X-1$.
\end{definition}

\begin{lemma}\label{lem:prj-apt}
For $1\le j\le m$ and every twist~$\vartheta$, including $\vartheta=1$, conditions~(1) to~(4) of Definition~\ref{def:prj-apt} hold both for the data for the $j$-th lift at~$\vartheta$ with the polynomials of any $\pi\in\Pi_{\mathrm{typ}}$ and for the rank-one data at~$\vartheta$ attached to any $(\nu,z)\in\mathcal P_{1,j}$.
\end{lemma}

\begin{proof}
At $w\in\Sigma_{01}$ the character on~$k_w^\times$ is~$\omega_w^j$ (Lemma~\ref{lem:prj-type-characters}(2)). The integers $r$, $t_r=5r$ and $2z-1$ are odd, with $2z-1<2r\le t_r$. The polynomials of $\pi\in\Pi_{\mathrm{typ}}$ are prime to $X(X^{B_{\mathrm t}}-1)$, of which $\mathrm{nm}(\omega_w^j)$ is a root, and primitive at a place of each~$\Sigma_i$. Finally, $\mathrm{nm}(\omega_w^j)\ne1$ by Lemma~\ref{lem:prj-type-characters}(1).
\end{proof}

\begin{lemma}\label{lem:prj-stabilizers}
Let $\mathcal{X}=E^n$ with the form $\sum_i\bar v_iv'_i$, $\mathsf K$ an open compact subgroup of the stabilizer of~$\widehat\calO_E^{\,n}$, $\Gamma_c$ the groups of~\eqref{eq:row-class-sum}, and $A_*=\prod_{w\in\Sigma_{01}}\abs{\GL_{6r}(k_w)}$. (1) If~$\mathsf K$ is congruent to~$1$ modulo some $w_0\in\Sigma_0$ and some $w_1\in\Sigma_1$, every~$\Gamma_c$ is trivial. (2) If $n\le6r$, every $\abs{\Gamma_c}$ divides~$A_*$, and $A_*\mid G_*$. (3) For algebraic modular forms $\phi,\phi'$ of level~$\mathsf K$, integral at $(\ell,\iota\circ\mathrm{conj})$ and at $(\ell,\iota)$ respectively, $A_*\inner{\phi}{\phi'}$ is integral at $(\ell,\iota)$ if $n\le6r$, and $\inner{\phi}{\phi'}$ is so under the hypothesis of~(1).
\end{lemma}

\begin{proof}
The group~$\Gamma_c$ is finite and embeds in $\GL_n(\calO_w)$ for $w\in\Sigma_{01}$. A subgroup of order prime to~$p_i$ of elements congruent to~$1$ modulo some $w\in\Sigma_i$ is trivial: the mean of a uniform element is, by invariance, the projection onto the fixed vectors, congruent to~$1$, and an idempotent congruent to~$1$ is~$1$. (1) Applied to $\langle\gamma^{p_0^a}\rangle$, $p_0^a$ the $p_0$-part of the order of~$\gamma$, this makes every order a power of~$p_0$, likewise of~$p_1$. (2) Likewise reduction into $\prod_{w\in\Sigma_{01}}\GL_n(k_w)$ is injective, and we use Lagrange's theorem~\cite[Ch.~I, \S2]{Lang2002} and $6r\le rt_r$. (3) The terms of~\eqref{eq:row-class-sum} are integral (Lemma~\ref{lem:sep-fock} for the Gram matrix of~\eqref{eq:row-lattice}, also after a determinant twist of the weight), and $A_*/\abs{\Gamma_c}\in\Z$, or~$1$ under~(1).
\end{proof}

\subsection{Hecke operators and projections}\label{subsec:prj-split}

Let $w$ be a place of~$E$ above a split place~$v$ of~$F$, $q=\abs{k_w}$, $\mathsf K_w=\GL_n(\calO_w)$ and $\U(\mathcal{X})(F_v)=\GL_n(E_w)$, $n=\dim\mathcal{X}$. For $\alpha\in\GL_n(E_w)$, the cosets $h\mathsf K_w$ in $\mathsf K_w\alpha\mathsf K_w$ are $\deg T_{\alpha}$ in number. On $\mathsf K_w$-fixed forms the Hecke operator of~$\alpha$ is the sum over these cosets, $(T_{\alpha}\phi)(y)=\sum_{h}\phi(yh)=\deg T_{\alpha}\,\E[\phi(y\mathbf h)]$, where $\mathbf h\mathsf K_w$ is the coset reached first by Walsh Brownian motion on a star with one edge per coset (Proposition~\ref{prop:dict-star}). The cosets of $T^{(i)}_w=T_{\diag(\varpi_wI_i,I_{n-i})}$ are the $(n-i)$-dimensional subspaces of~$k_w^n$, $\qbinom niq$ in number.

\begin{lemma}\label{lem:prj-commute}
Let $\varrho$ be a smooth representation of $\GL_n(E_w)$, with $T_{\alpha}=\sum_{h}\varrho(h)$ on its $\mathsf K_w$-fixed vectors. Form $\mathbf X_{\alpha}=\boldsymbol\kappa_1\alpha\boldsymbol\kappa_2$ and~$\mathbf X_{\beta}$ with independent Haar-distributed points of~$\mathsf K_w$. (1) We have $T_{\alpha}=\deg T_{\alpha}\E[\varrho(\mathbf X_{\alpha})]$ and $T_{\alpha}T_{\beta}=\deg T_{\alpha}\deg T_{\beta}\E[\varrho(\mathbf X_{\alpha}\mathbf X_{\beta})]$. The products $\mathbf X_{\alpha}\mathbf X_{\beta}$ and $\mathbf X_{\beta}\mathbf X_{\alpha}$ have the same law, so $T_{\alpha}T_{\beta}=T_{\beta}T_{\alpha}$. (2) If $\varrho$ is unitary, then $T_{\alpha}^*=T_{\alpha^{-1}}$. Hence $(T^{(i)}_w)^*=(T^{(n)}_w)^{-1}T^{(n-i)}_w$, and the $T^{(i)}_w$ are commuting normal operators.
\end{lemma}

\begin{proof}
(1) The coset $\boldsymbol\kappa_1\alpha\mathsf K_w$ is uniform (Lemma~\ref{lem:gau-uniform}(4)), and transposition, which preserves~$\mathsf K_w$, its Haar law and every double coset (each contains a diagonal matrix), fixes the law of $\mathbf X_{\alpha}\mathbf X_{\beta}$, a combination of the bi-invariant laws of the double cosets~\cite[Theorem~6]{MITIntegration}, while mapping $\mathbf X_{\alpha}\mathbf X_{\beta}$ to a variable with the law of $\mathbf X_{\beta}\mathbf X_{\alpha}$. (2) The inverse $\mathbf X_{\alpha}^{-1}$ has the law of~$\mathbf X_{\alpha^{-1}}$, and $\deg T_{\alpha}=\deg T_{\alpha^{-1}}$.
\end{proof}

The polynomial of the Hecke operators is $H_w(X)=\sum_i(-1)^iq^{\binom i2}T^{(i)}_wX^i$. A $\mathsf K_w$-fixed form with $H_w(X)\phi=\Phi_w(X)\phi$ is a \textbf{spherical eigenform} with polynomial~$\Phi_w$. These definitions apply to every Hermitian space over~$E$, with its dimension in place of~$n$. Let $\dim\mathcal{Y}=R<n$, and let $\mathcal{X}=E^n$ with the form $\sum_i\bar v_iv'_i$ (here and below). Let $I_\varphi$ be the theta lift~\eqref{eq:row-theta} of $(\mathcal{Y},\mathcal{X})$, with levels $\GL_R(\calO_w)$ and $\GL_n(\calO_w)$ at~$w$, where $\varphi_v$ is the indicator of $c_0M_{n\times R}(\calO_w)$ for some $c_0\in E_w^\times$. Suppose that, for unramified unitary characters $\chi_1,\chi_2$,
\begin{equation}\label{eq:prj-split-model}
 \omega(u,u')\varphi'(\xi)=\chi_2(\det u)\chi_1(\det u')\abs{\det u}_w^{n/2}\abs{\det u'}_w^{-R/2}\varphi'(u'^{-1}\xi u)\,.
\end{equation}
Put $c_w=q^{R/2}\chi_1(\varpi_w)$, $d_w=q^{n/2}\chi_2(\varpi_w)^{-1}$, $X_w=(c_wq^{n-R-1})^{-1}$ and $H=H_w(X_w)$. For~(3), at each $w'\in\Sigma_{01}$ the source level is principal and the target level fixes the first $R$ coordinate vectors modulo~$w'$. There $\varphi_{w'}$ is the indicator of the matrices congruent to their inclusion, on which $\omega(\mathsf k,\tilde{\mathsf k})$ acts by $\psi_{w'}(\det\bar{\mathsf k})$ when $\mathsf k$ reduces to~$\bar{\mathsf k}$ and $\tilde{\mathsf k}$ to $\diag(\bar{\mathsf k},1)$.

\begin{proposition}\label{prop:prj-split-polynomial}
(1) For a spherical eigenform~$y$ on~$\U(\mathcal{Y})$ at~$w$ with polynomial~$\Phi_w$,
\begin{equation}\label{eq:prj-split-poly}
 H_w(X)\,I_\varphi y=\prod_{j=0}^{n-R-1}(1-c_wq^jX)\;\Phi_w\bigl(q^{n-R}c_wX/d_w\bigr)\,I_\varphi y\,.
\end{equation}
(2) We have $HI_\varphi=0$. (3) We have $I_\varphi\circ\rho(\mathsf k)=\prod_{w'}\psi_{w'}(\det\bar{\mathsf k}_{w'})^{-1}\rho(\tilde{\mathsf k})\circ I_\varphi$. (4) Let $\mathcal Z\subseteq\ker H$, and let $e_{\mathcal Z}$ be a self-adjoint idempotent commuting with the Hecke operators at~$w$ with $\mathcal Z\subseteq\image e_{\mathcal Z}$. Put $\mathcal K_w=\image e_{\mathcal Z}\cap\ker H$, and define~$U_w$ by $\det(X-H^*H)=X^{\dim\ker H}U_w(X)$. If $y'\perp\mathcal K_w\cap\mathcal Z^\perp$, then $\mathrm{pr}_{\mathcal Z}y'=\mathrm{pr}_{\mathcal K_w}y'=e_{\mathcal Z}U_w(H^*H)y'/U_w(0)$.
\end{proposition}

\begin{proof}
The expression $T^{(i)}_wI_\varphi$ is the theta lift of the number of cosets times the mean of $\omega(1,\mathbf h)\varphi_v$ over a uniform coset. A dilation reduces to $c_0=1$, and then $\omega(1,h)\varphi_v(\xi)=c_w^i\varphi_v(h^{-1}\xi)$ is~$c_w^i$ if $\xi$ is integral with the column space~$V_\xi$ of its reduction in $h\calO_w^n/\varpi_w\calO_w^n$, and~$0$ otherwise. So $H_w(X)$ multiplies $\varphi_v(\xi)$ by $\Psi(V_\xi,c_wX)$, $\Psi(V,x)=\sum_{S\supseteq V}(-1)^{\eta_{S}}q^{\binom{\eta_{S}}2}x^{\eta_{S}}$ over the subspaces of~$k_w^n$, $\eta_{S}$ the codimension. The sum is a function~$\Psi_\eta$ of $\eta=\eta_V$. We have $\Psi_\eta(x)=\prod_{j<\eta}(1-q^jx)$. For a uniform vector~$\mathbf C$, $\Prob(\mathbf C\in S)=q^{-\eta_{S}}$, so $\Psi(V,x/q)$ is the mean of $\Psi(V+\langle\mathbf C\rangle,x)$, and $V+\langle\mathbf C\rangle$ is~$V$ with probability~$q^{-\eta}$, of codimension $\eta-1$ otherwise: $\Psi_\eta(x/q)=q^{-\eta}\Psi_\eta(x)+(1-q^{-\eta})\Psi_{\eta-1}(x)$, $\Psi_0=1$. The product obeys this equation, with the same coefficient $(-1)^\eta q^{\binom\eta2}$ of~$x^\eta$ (from $S=V$), and the equation fixes the lower coefficients, as $q^{-i}\ne q^{-\eta}$ for $i<\eta$, so the identity follows by induction on~$\eta$. Iterating, $\Psi(V,q^{-a})$ is the probability that $V$ and $a$ independent uniform vectors span~$k_w^n$, zero for $V=V_\xi$, $a=n-R-1$, as $\dim V_\xi\le R$: this is~(2). For~(1), the same computation for the rows of~$\xi$, after a change of variable under the Haar law, shows that the polynomial $H'_w(Y)$ of~$\U(\mathcal{Y})$ multiplies $\varphi_v(\xi)$ by $\Psi_{R-\varrho}(d_wY)$, $\varrho=\dim V_\xi$, and $\Psi_{n-\varrho}(x)=\Psi_{n-R}(x)\Psi_{R-\varrho}(q^{n-R}x)$ gives~(1). (3) is a change of variable under the Haar law, and~(4) the spectral theorem for~$H^*H$~\cite{HornJohnson1985}, as $\mathcal K_w=\mathcal Z\oplus(\mathcal K_w\cap\mathcal Z^\perp)$.
\end{proof}

By~\eqref{eq:nor-split}, \eqref{eq:prj-split-model} holds with $\chi_1$ and~$\chi_2^{-1}$ the components at~$w$ of the splitting characters of~$\mathcal{Y}$ and~$\mathcal{X}$, which at $w'\in\Sigma_{01}$ give $\psi_{w'}(\det\bar{\mathsf k})=\chi_1(\det\tilde{\mathsf k})\chi_2(\det\mathsf k)$. For the data~$\mathcal D$ these splitting characters are $\alpha^{\mathrm{BC}}\upsilon^{-R}$ and~$\mu_{\mathcal D}^{\mathrm{BC}}$ by~\eqref{eq:row-splitting} and Lemma~\ref{lem:row-splitting}, with $R=n_{\mathcal D}$, $n=n_{\mathcal D}+t_{\mathcal D}$ and $\alpha=(\upsilon_{\U(1)})^{R_-}$, where $R_-$ is the number of negative entries of~$\mathcal{Y}_{\mathcal D}$. Hence, where $\upsilon$ is unramified, $c_w=q^{R/2}(\alpha^{\mathrm{BC}}\upsilon^{-R})(\varpi_w)$ and $d_w=q^{n/2}\mu_{\mathcal D}^{\mathrm{BC}}(\varpi_w)$, of absolute values $q^{R/2}$ and~$q^{n/2}$, and $\psi_{w'}=\psi_{\mathcal D,w'}^{-1}$. For the rank-one data $R=1$, $R_-=0$ and $n=2z$.

\begin{lemma}\label{lem:prj-projection}
Let $\mathcal Z$ be an $l$-dimensional subspace of a Hermitian space~$\mathcal{H}$. Let $y_i,y'_j\in\mathcal{H}$ for $i,j\le l$. Let $Z_1,\dots,Z_l$ be independent standard Gaussian vectors of~$\mathcal Z$. Then
\begin{equation}\label{eq:prj-projection}
 \det\bigl(\inner{y_i}{\mathrm{pr}_{\mathcal Z}y'_j}\bigr)_{i,j\le l}=\frac1{l!}\,\E\Bigl[\overline{\det\bigl(\inner{Z_k}{y_i}\bigr)}\det\bigl(\inner{Z_k}{y'_j}\bigr)\Bigr]\,.
\end{equation}
\end{lemma}

\begin{proof}
A Gaussian vector~$Z$ of~$\mathcal Z$ has $\inner Zy=\inner Z{\mathrm{pr}_{\mathcal Z}y}$, a conditional expectation (Lemma~\ref{lem:dict-schur}(1)), so this is Lemma~\ref{lem:gau-determinant} in~$\mathcal Z$.
\end{proof}

\begin{definition}\label{def:prj-tested}
Fix data~$\mathcal D$ for a theta lift into the space~$\mathcal{H}$ of algebraic modular forms on~$\U(\mathcal{X}_{\mathcal D})$. Let $\mathcal Z\subseteq\mathcal{H}$ be a subspace of dimension~$l$. Let $S_{\mathcal D}$ be the union of $\Sigma_{01}\cup Q_{\mathcal D}$, their conjugates, and the finite places at which~$\upsilon$ is ramified. Let $e_{\mathcal Z}$ be a self-adjoint idempotent commuting with the Hecke operators at the split places outside~$S_{\mathcal D}$. The orthogonality conditions on a vector~$y'$ for $(\mathcal Z,e_{\mathcal Z})$ are $y'\perp\mathcal Z^\perp\cap\image e_{\mathcal Z}\cap\ker H_w(X_w)$ at every split $w\notin S_{\mathcal D}$. At $(\ell,\iota)$ consider the determinants of the matrices of projected pairings, namely $\det(\inner{y_i}{\mathrm{pr}_{\mathcal Z}y'_j})$, with every~$y_i$ integral at $(\ell,\iota')$ for all~$\iota'$ and every~$y'_j$ integral at $(\ell,\iota)$ and satisfying these orthogonality conditions. Each determinant has the Gaussian expression~\eqref{eq:prj-projection}.
\end{definition}

We use two choices of $(\mathcal Z,e_{\mathcal Z})$. For the $j$-th lift, $\mathcal Z$ is its image, and $e_{\mathcal Z}$ is the image of~$e$ under $\bar{\mathsf k}\mapsto\psi_{\mathcal D}(\det\bar{\mathsf k})\rho(\tilde{\mathsf k})$ (Proposition~\ref{prop:prj-split-polynomial}(3)), a sum of isotypic projectors (Lemma~\ref{lem:tw-types}(1)), as in Section~\ref{subsec:tw-columns}. For the rank-one data, $\mathcal Z$ is the line of the lift of the constant function, and $e_{\mathcal Z}$ is the projection onto the invariants. In both cases the Schwartz functions are vacuum vectors at split places outside~$S_{\mathcal D}$ and are as in Proposition~\ref{prop:prj-split-polynomial}(3) at~$\Sigma_{01}$. Hence $\mathcal Z\subseteq\image e_{\mathcal Z}\cap\ker H_w(X_w)$, and on vectors satisfying the orthogonality conditions $\mathrm{pr}_{\mathcal Z}$ is $e_{\mathcal Z}$ times a polynomial in Hecke operators (Proposition~\ref{prop:prj-split-polynomial}, Lemma~\ref{lem:prj-commute}(2)).

\subsection{Haar means of doubled kernels and local masses}\label{subsec:prj-rallis}

Let $F_v$ be a nonarchimedean local field with ring~$\calO_v$, uniformizer~$\varpi$ and residue field of order~$q$, and let $n=2z$. The measures give $\calO_v^n$ and~$\calO_v^\times$ volume one. For unitary~$\chi$ put $\delta_u\varphi'(\xi)=\abs u^z\varphi'(u\xi)$ and $J_\chi(\varphi')=\int_{F_v^\times}\chi(u)\inner{\varphi'}{\delta_u\varphi'}\,\dd^\times u$. The functions $\varphi^\circ$ and~$\varphi^\star$ are the indicators of~$\calO_v^n$ and of $\epsilon_1+\varpi\calO_v^n$, where $\epsilon_1=(1,0,\dots,0)$.

\begin{lemma}\label{lem:prj-local-integrals}
(1) If $\chi$ is trivial on $1+\varpi\calO_v$, then $J_\chi(\varphi^\star)=q^{-n}/(q-1)$. (2) If $\chi$ is unramified, then $J_\chi(\varphi^\circ)=\sum_{j\in\Z}\chi(\varpi)^jq^{-z\abs j}=(1-q^{-2z})/((1-\chi(\varpi)q^{-z})(1-\chi(\varpi)^{-1}q^{-z}))$. (3) The quotient of $\vol(1+\varpi\calO_v)^2$ by the index in $\GL_n(\calO_v)$ of the stabilizer of $\langle\epsilon_1\rangle$ modulo~$\varpi$ is $((q-1)(q^n-1))^{-1}$. (4) Let $z\ge2$, let $\mu$ be a character of $[\U(1)]$, and let $S$ be a finite set of places of~$F$ containing the archimedean ones and those above which~$\mu^{\mathrm{BC}}$ ramifies. Every finite place is split or inert (Lemma~\ref{lem:tr-unramified}). Put $J_v=J_{\chi_v}(\varphi^\circ)$ at split $v=w\bar w$, with $\chi_v$ unramified and $\chi_v(\varpi)=\mu^{\mathrm{BC}}(\varpi_w)$, and $J_v=1$ at inert~$v$. Then $\prod_{v\notin S}J_v=L_E^{S_E}(z,\mu^{\mathrm{BC}})/\zeta_F^S(2z)$, where $S_E$ is the set of places of~$E$ above~$S$.
\end{lemma}

\begin{proof}
(2) For $u\in\varpi^j\calO_v^\times$, $\inner{\varphi^\circ}{\delta_u\varphi^\circ}$ is $\abs u^z$ times the probability $q^{-n\max(-j,0)}$ that $u\boldsymbol\xi$ is integral for a Haar-distributed $\boldsymbol\xi\in\calO_v^n$. (1) Only $u\in1+\varpi\calO_v$ contribute. (3) A Haar-distributed point of $\GL_n(\calO_v)$ moves $\langle\epsilon_1\rangle$ to a uniform one of the $(q^n-1)/(q-1)$ lines (Lemma~\ref{lem:gau-uniform}(4)), so the index is the reciprocal of the probability of fixing it. (4) Compare Euler factors, using $\mu^{\mathrm{BC}}(\bar\varpi_w)=\mu^{\mathrm{BC}}(\varpi_w)^{-1}$ at split~$v$. At inert~$v$ the place of~$E$ above~$v$ has residue field of order~$q^2$ and uniformizer~$\varpi$, and $\mu^{\mathrm{BC}}(\varpi)=1$ as $\mu^{\mathrm{BC}}$ is trivial on~$\A_F^\times$, so the factors of $L_E$ and of $\zeta_F(2z)$ agree.
\end{proof}

Theta kernels and integrals~\eqref{eq:row-theta} of Hermitian spaces $(\mathcal{Y},\mathcal{Y}')$ use a unitary additive character, the splitting characters of~\eqref{eq:row-splitting} and self-dual measures. For functions $y,y'$ on~$[\U(\mathcal{Y})]$ we put $\inner{y'}{y(\cdot\,u)}=\int_{[\U(\mathcal{Y})]}\overline{y'(u_1)}\,y(u_1u)\,\dd u_1$.

\begin{proposition}[Rallis inner product identity]\label{prop:prj-rallis}
Suppose $\dim\mathcal{Y}'>2\dim\mathcal{Y}$. Let $y,y'$ be continuous rapidly decreasing functions on~$[\U(\mathcal{Y})]$. One of them is a smooth $K_\infty$-finite cuspidal automorphic form. Let $\varphi,\varphi'$ be factorizable $K_\infty$-finite Schwartz functions. Let $\mathbf x$ be a Haar-distributed point of $[\U(\mathcal{Y}')]$. The integral in~\eqref{eq:prj-rallis} converges absolutely. There is a constant $C_{\mathcal{Y}'}>0$ depending only on the measures such that
\begin{equation}\label{eq:prj-rallis}
 \vol\bigl([\U(\mathcal{Y}')]\bigr)\,\E\bigl[\overline{(I_{\varphi'}y')(\mathbf x)}\,(I_\varphi y)(\mathbf x)\bigr]=C_{\mathcal{Y}'}\int_{\U(\mathcal{Y})(\A_F)}\inner{\varphi'}{\omega(u,1)\varphi}\,\inner{y'}{y(\cdot\,u)}\,\dd u\,.
\end{equation}
If $\dim\mathcal{Y}=1$ and $y=y'=1$, the integral is $\vol([\U(1)])\prod_v\int_{\U(1)(F_v)}\inner{\varphi'_v}{\omega_v(u,1)\varphi_v}\,\dd u$. When $\dim\mathcal{Y}=1$, $y=y'=1$, and the data at~$v$ are unramified with $\varphi_v=\varphi'_v$ the vacuum vector, the factor is~$1$ at inert~$v$. At split~$v$, under the same hypotheses, it is $J_{\chi_2}(\varphi^\circ)$, with $\chi_2$ as in~\eqref{eq:prj-split-model} for $(\mathcal{Y},\mathcal{Y}')$.
\end{proposition}

\begin{proof}
Let $\omega^\sharp$ be the Weil representation of $\U(\mathcal{Y}\oplus(-\mathcal{Y}))\times\U(\mathcal{Y}')$ for the splitting character~$\chi_{\mathcal{Y}'}$ of $(\mathcal{Y},\mathcal{Y}')$ and the trivial one on $\mathcal{Y}\oplus(-\mathcal{Y})$. We realize it so that the stabilizer~$Q$ of $\mathcal{Y}^{\mathrm{diag}}=\{(v,v)\}$ multiplies $\Phi(0)$ by a character. Its theta kernel is~$\theta_\Phi$, and we put $f_\Phi(g)=(\omega^\sharp(g)\Phi)(0)$. We use two facts. (a) Suppose that $\dim\mathcal{Y}'>2\dim\mathcal{Y}$ and that at some place there is a regular null frame and $\U(\mathcal{Y}')$ is transitive on the regular frames of each Gram matrix. Then the mean of $\theta_\Phi(g,\mathbf x)$ at a Haar-distributed point~$\mathbf x$ of $[\U(\mathcal{Y}')]$ converges absolutely. It is a fixed positive multiple of the Siegel Eisenstein series $\mathrm{Eis}_\Phi(g)=\sum_{\gamma\in Q(F)\backslash\U(\mathcal{Y}\oplus(-\mathcal{Y}))(F)}f_\Phi(\gamma\,g)$, whose series of absolute values has moderate growth~\cite[\S52, Theorem~5]{Weil1965}, \cite[\S3.1]{GanQiuTakeda2014}, \cite[II.1.5]{MWSpectral}. (b) Some $\Phi_{\varphi,\varphi'}$, sesquilinear in $(\varphi,\varphi')$, has~\cite[\S\S11.3--11.5]{GanQiuTakeda2014} $\Phi_{\varphi,\varphi'}(0)=\inner{\varphi'}{\varphi}$, $\omega^\sharp((u_1,u_2),u')\Phi_{\varphi,\varphi'}=\chi_{\mathcal{Y}'}(\det u_2)^{-1}\Phi_{\omega(u_1,u')\varphi,\,\omega(u_2,u')\varphi'}$ and $\theta_{\Phi_{\varphi,\varphi'}}((u_1,u_2),u')=\chi_{\mathcal{Y}'}(\det u_2)^{-1}\theta_\varphi(u_1,u')\overline{\theta_{\varphi'}(u_2,u')}$.

Both conditions on the place in~(a) hold at a split place. There regular null frames exist as $2\dim\mathcal{Y}<\dim\mathcal{Y}'$, and two regular frames $(A_1,A_2)$ with Gram matrix $S=A_2^{\mathrm T}A_1$ are moved to $A_1=\bigl(\begin{smallmatrix}1\\0\end{smallmatrix}\bigr)$, whose stabilizer moves $A_2^{\mathrm T}=(S,Y_0)$ to all $(S,SY_1+Y_0Y_2)$.

By~(b) the two kernels, sums over bridges on two tori, that is, over one bridge on the product torus (see~\eqref{eq:row-winding}), multiply to $\chi_{\mathcal{Y}'}(\det u_2)\theta_\Phi$, $\Phi=\Phi_{\varphi,\varphi'}$. By~(a) and Fubini's theorem (Cauchy--Schwarz gives moderate growth), the left-hand side of~\eqref{eq:prj-rallis} is a positive multiple of the mean, at a Haar-distributed point of $[\U(\mathcal{Y})]^2$, of $\chi_{\mathcal{Y}'}(\det u_2)\mathrm{Eis}_\Phi((u_1,u_2))\overline{y'(u_2)}y(u_1)$, which unfolds over the Lagrangians $L=\gamma^{-1}\mathcal{Y}^{\mathrm{diag}}$, sorted by the orbits of $\U(\mathcal{Y})^2$, by the tower property (Proposition~\ref{prop:dict-unfold}(2)). The orbits are those of the doubling method, in every dimension~\cite[Part~A]{GelbartPSRallis1987}: if $X=L\cap(\mathcal{Y}\oplus0)$ and $X'=L\cap(0\oplus\mathcal{Y})$ are nonzero, $L$ is stable under $N_X\times1$ and $1\times N_{X'}$, $N_X$ the unipotent radical of the stabilizer of~$X$, with $\gamma$-conjugates in $Q(\A_F)$ fixing~$f_\Phi$. Otherwise, $L$ is the graph of some $\gamma_0\in\U(\mathcal{Y})(F)$, and the graphs form one orbit with diagonal stabilizer. In the first case the mean at a Haar-distributed point of the compact fiber~$[N_X]$ (or~$[N_{X'}]$) is a constant term of the cuspidal one of $y,y'$: zero. In the second case put $u_1=u_2u$. By~(b) and unitarity, $f_\Phi((u_2u,u_2))=\chi_{\mathcal{Y}'}(\det u_2)^{-1}\inner{\varphi'}{\omega(u,1)\varphi}$. The mean of $\overline{y'(u_2)}y(u_2u)$ at a Haar-distributed~$u_2$ is $\inner{y'}{y(\cdot\,u)}/\vol([\U(\mathcal{Y})])$. Together these give~\eqref{eq:prj-rallis}. For $\dim\mathcal{Y}=1$, $E_w^\times$ acts at split~$v$ by $\chi_2(u)\delta_u$, and the compact $\U(1)(F_v)$ fixes the vacuum vector at inert~$v$.
\end{proof}

For the rank-one data $\chi_2(\varpi_w)=\mu_{\mathcal D}^{\mathrm{BC}}(\varpi_w)^{-1}$, so by Lemma~\ref{lem:prj-local-integrals}(4) the unramified factors multiply to $L_E^{S_E}(z,(\mu_{\mathcal D}^{\mathrm{BC}})^{-1})/\zeta_F^S(2z)$.

\subsection{Level indices and two height bounds}\label{subsec:prj-heights}

\begin{lemma}\label{lem:prj-level-index}
Let $w$ be a finite place of~$E$, with $q=\abs{k_w}$, and write $\abs{\GL_i}=\abs{\GL_i(k_w)}$. Put $u_m=mrt_r+\binom m2t_r^2$ and $d_q=\abs{\GL_{r+t_r}}/\abs{\GL_{t_r}}$. Let $\mathsf B_m\subset\GL_{r+mt_r}(k_w)$ be the block upper triangular group with diagonal blocks of sizes $r,t_r,\dots,t_r$ ($m$ blocks~$t_r$). Then
\begin{equation*}
 [\GL_{r+mt_r}(k_w):\mathsf B_m]=\frac{\abs{\GL_{r+mt_r}}}{\abs{\GL_r}\abs{\GL_{t_r}}^mq^{u_m}}\,,\qquad\frac{[\GL_{r+mt_r}(k_w):\mathsf B_m]\,\abs{\GL_r}\abs{\GL_{r+t_r}}^m}{d_q^m\abs{\GL_{r+mt_r}}}=q^{-u_m}\,.
\end{equation*}
For a twist~$\vartheta$, the product of the last quotient over $w\in Q_\vartheta$ is $q_\vartheta^{-u_m}$. For twists of conductor prime to~$\ell$, the families $q_{\theta_{\ell,\iota}}^{\pm u_m}$ have the logarithmic height bound~$0$ with common multiplier~$1$ (Definition~\ref{def:cmp-height}).
\end{lemma}

\begin{proof}
A block upper triangular matrix is invertible exactly when each diagonal block is invertible. Given these blocks, a uniform element of~$\mathsf B_m$ has $mrt_r$ free entries in the first block row and $\binom m2t_r^2$ in the remaining block rows, all independent and uniform in~$k_w$. This gives the first index. Substituting $d_q=\abs{\GL_{r+t_r}}/\abs{\GL_{t_r}}$ cancels the diagonal factors, leaving $q^{-u_m}$. Multiplying over the places of~$Q_\vartheta$ gives $q_\vartheta^{-u_m}$. At each $(\ell,\iota)$ the conductor norm $q_{\theta_{\ell,\iota}}$ is prime to~$\ell$, so its positive and negative powers have $\ell$-adic absolute value one. In~\eqref{eq:cmp-witness} take $\Omega=1$, $\mathfrak h_\infty=0$ and $\mathfrak h_p=0$ for every prime~$p$.
\end{proof}

\begin{lemma}\label{lem:prj-exchange}
Let $(\nu,z_0)\in\mathcal P_{\mathrm c}$. Let $j'$ be an integer with $1\le\abs{j'}\le m$. Let $(\theta_{\ell,\iota})$ be a family of twists in~$\mathfrak X_m$ with $\theta_{\ell,\iota}$ of conductor prime to~$\ell$. Let $\varkappa(\vartheta)\ne0$ satisfy
\begin{equation*}
 \abs{\varkappa(\vartheta)}^2=C_\varkappa\Nm(\Sigma_{01}\cup Q_\vartheta)^{z_0^2}\prod_{z=1}^{z_0}L^{S_{01}\cup Q_\vartheta\cup\bar Q_\vartheta}(z,((\nu\vartheta^{j'})^{\mathrm{BC}})^{-1})^2\,.
\end{equation*}
Here $C_\varkappa>0$ is independent of~$\vartheta$ and $\Nm(\Sigma)=\prod_{w\in\Sigma}\abs{k_w}$. If, for every integer $z$ with $1\le z\le z_0$, the families $R_{\nu,z}(\theta_{\ell,\iota}^{j'})^{-1}$ have the logarithmic height bound~$C_\star$, then $\abs{\varkappa(1)/\varkappa(\theta_{\ell,\iota})}^2$ has the logarithmic height bound $2z_0C_\star$.
\end{lemma}

\begin{proof}
Write $\theta=\theta_{\ell,\iota}$. Since $\theta\in\mathfrak X_m$ and $1\le\abs{j'}\le m$, the character $\theta^{\abs{j'}}$ is ramified at each place of~$Q_\theta$, and taking its inverse preserves ramification. At all other places $\theta^{j'}$ is unramified, so we may use $Q_{\theta^{j'}}=Q_\theta$. The places of~$Q_\theta$ are disjoint from~$\Sigma_{01}$. Dividing the two scalar identities cancels $C_\varkappa$ and $\Nm(\Sigma_{01})^{z_0^2}$. By~\eqref{eq:prj-ratio} and Lemma~\ref{lem:prj-edge}, including at $z=1$, the quotient is $q_\theta^{-z_0^2}\prod_{z=1}^{z_0}R_{\nu,z}(\theta^{j'})^{-2}$. The factor $q_\theta^{-z_0^2}$ has common multiplier~$1$ with $\mathfrak h_\infty=0$ and all $\mathfrak h_p=0$ in~\eqref{eq:cmp-witness}, since $q_\theta$ is prime to~$\ell$, and its collision ratio in~\eqref{eq:cmp-collision-reading} is one. Multiplying its common multiplier by the square of the multiplier for the reciprocal ratio at each of the $z_0$ points gives the bound $2z_0C_\star$ (Section~\ref{subsec:cmp-heights}).
\end{proof}

\begin{proposition}\label{prop:prj-row-determinant}
Let $y_1,\dots,y_{D_1}\in\mathcal{W}$ have logarithmic index at most~$\Delta$ (Definition~\ref{def:cmp-index}). Let $V_0$ bound the logarithms of the moments $\E\abs{\det(\inner{Z_k}{\sigma[\Theta_1y_i]})_{k,i\le D_1}}^2/D_1!$, $\sigma\in\Aut\C$, for independent standard Gaussian vectors~$Z_k$ in~$\mathcal{H}_1^{\mathrm{val}}$ (Section~\ref{subsec:row-theta}). Suppose that the Gram determinant $H_y(\vartheta)=\E\abs{\det(\inner{Z_k}{\Theta_\vartheta y_i})}^2/D_1!$ of the~$\Theta_\vartheta y_i$ (Lemma~\ref{lem:gau-determinant}), now with independent standard Gaussian vectors~$Z_k$ in~$\mathcal{H}_\vartheta^{\mathrm{val}}$, is nonzero at $\vartheta=1$. (1) For every family $(\theta_{\ell,\iota})$ of twists of conductor prime to~$\ell$, $H_y(\theta_{\ell,\iota})/H_y(1)$ has the logarithmic height bound $V_0+2\Delta$, with common multiplier $H_y(1)$. (2) Suppose that $y_{D_1+1},\dots,y_D$ complete these rows to a basis of~$\mathcal{W}$ on which~$\Theta_1$ is injective, with $\log\norm{\Theta_1y_i}^2_\sigma\le A_1$ for all~$\sigma$. Suppose also that some $c_\iota\ne0$ makes the $c_\iota\Theta_{\theta_{\ell,\iota}}y_i$, $i>D_1$, integral at $(\ell,\iota)$ and at $(\ell,\iota\circ\mathrm{conj})$, and that the family $(c_\iota\bar c_\iota)^{-1}$ has the logarithmic height bound~$C_c$. Then the same ratio for $y_1,\dots,y_D$ has the logarithmic height bound $V_0+2\Delta+(D-D_1)(A_1+C_c)$.
\end{proposition}

\begin{proof}
At $(\ell,\iota)$, with $\vartheta=\theta_{\ell,\iota}$, Definition~\ref{def:cmp-index} gives matrices $c,c'$ with $\abs{\iota\det c}_\ell,\abs{(\iota\circ\mathrm{conj})\det c'}_\ell\ge e^{-\nu_\ell}$, $\sum_\ell\nu_\ell\le\Delta$, making $\Theta_\vartheta(\sum_kc_{ik}y_k)$ integral at $(\ell,\iota)$ and $\Theta_\vartheta(\sum_kc'_{ik}y_k)$ at $(\ell,\iota\circ\mathrm{conj})$. On $\Theta_\vartheta\mathcal{W}$, which transforms under the group~$\mathsf J^\flat_m$ of Section~\ref{subsec:row-theta} by a unitary character (induction on the blocks, Definition~\ref{def:nor-levels}(3)), \eqref{eq:row-metric} is a class sum with trivial stabilizers (Lemma~\ref{lem:prj-stabilizers}(1)). The inner products of the two families therefore form an integral matrix of determinant $\overline{\det c'}\,H_y(\vartheta)\det c$, and $\abs{\iota H_y(\vartheta)}_\ell\le e^{2\nu_\ell}$. As the weights of~\eqref{eq:row-sigma} are rational, $\sigma(H_y(1))$ is the mixed moment of the $\sigma'[\Theta_1y_i]$ and the $\sigma[\Theta_1y_i]$, $\sigma'=\mathrm{conj}\circ\sigma\circ\mathrm{conj}$, at most~$e^{V_0}$ by the Cauchy--Schwarz inequality of Lemma~\ref{lem:gau-determinant}, which proves~(1). In~(2), Lemma~\ref{lem:dict-schur} makes the moment of $y_1,\dots,y_D$ that of $y_1,\dots,y_{D_1}$ times the conditional variances of the Gaussian variables $\inner Z{\sigma[\Theta_1y_i]}$, $i>D_1$, given the earlier ones. Each conditional variance is at most $\norm{\Theta_1y_i}^2_\sigma$. The vectors $c_\iota\Theta_\vartheta y_i$ join the integral families.
\end{proof}

\subsection{Torsion moments and the integral measure}\label{subsec:chs-measure}

Here $\overline\Z$ denotes the algebraic integers and $q_w=\abs{k_w}$ for a finite place~$w$ of~$E$.

Fix $(\nu,z)\in\mathcal P_{\mathrm c}$ (Definition~\ref{def:prj-pairs}), with $\nu$ of weight $(-c_\tau)_\tau$. Let $Q$ be a finite set of places of~$E$, split over~$F$, pairwise non-conjugate and not above $p_0p_1NN_1$, and $q_Q=\prod_{w\in Q}q_w$. The twists unramified outside~$Q$ (Definition~\ref{def:row-twist}) form the character group~$\widehat{\mathrm{Cl}}_Q$ of the finite group $\mathrm{Cl}_Q=\U(1)(F)\backslash\U(1)(\A_F)/\U(1)(F\otimes\R)\,\mathsf U_Q$. Here $\mathsf U_Q$ is the product of the maximal compact subgroups of the $\U(1)(F_v)$, each replaced, below a place $w\in Q$, by its elements congruent to one modulo~$w$. For $\vartheta\in\widehat{\mathrm{Cl}}_Q$ let $Q_\vartheta$ be the set of $w\in Q$ at which $\vartheta$ is ramified, and $\alpha_w(\vartheta)=(\nu\vartheta)^{\mathrm{BC}}(\varpi_w)$ for $w\in Q\setminus Q_\vartheta$.

Let $E_0$, $\omega_0$ and~$z_0$ be as in Section~\ref{subsec:nor-period} and $\theta_{\mathrm{hp}}$ as in Definition~\ref{def:nor-theta}, with $\theta_{\mathrm{hp}}(z_0)=0$ and $\theta_{\mathrm{hp}}(0)=1$. Bridges to torsion points~$y$ of $\C/\Lambda_{\mathrm{id}}$ have duration $t=\covol(\Lambda_{\mathrm{id}})/\pi$. These bridges, their lifted endpoints~$W$, their normalized moments $\partial^j(U_y\theta_{\mathrm{hp}})(0)$ in the coordinate of~$\omega_0$ and their joint moments along linear forms are those of~\eqref{eq:div-generating} and~\eqref{eq:div-joint}.

\begin{lemma}[Torsion moments]\label{lem:chs-torsion}
Let $N_{\mathrm{tor}}\ge1$ and $\delta\ge0$ be integers. There is a positive integer~$n_\theta$, depending only on $N_{\mathrm{tor}}$ and~$\delta$, such that for every integer $q\ge1$, every torsion point~$y$ with $N_{\mathrm{tor}}q\,y=0$ and every $0\le j\le\delta$ the normalized moment of order~$j$ of the bridge to~$y$ satisfies $n_\theta\,\partial^j(U_y\theta_{\mathrm{hp}})(0)\in\overline\Z[1/q]$ (for $j=0$ one can take $n_\theta=1$). For fixed linear forms $\ell_1,\dots,\ell_{n''}$ on~$\C^{n'}$ with algebraic coefficients, one positive integer depending only on $N_{\mathrm{tor}}$, $\delta$ and the~$\ell_i$ likewise clears the joint moments of order at most~$\delta$ of the products $\prod_{i\le n''}(U_{y_i}\theta_{\mathrm{hp}})\circ\ell_i$ with $N_{\mathrm{tor}}q\,y_i=0$.
\end{lemma}

\begin{proof}
Put $l=N_{\mathrm{tor}}q$ and $ly_0=y$. With the elliptic functions $\mathcal E_1(u)=\theta_{\mathrm{hp}}(lu)/\theta_{\mathrm{hp}}(u)^{l^2}$ and $\mathcal E_2=(U_{y_0}\theta_{\mathrm{hp}}/\theta_{\mathrm{hp}})^{l^2}$, Lemma~\ref{lem:nor-winding} and $H(ly_0,lu)=l^2H(y_0,u)$ give
\begin{equation}\label{eq:chs-translation}
 \frac{(U_y\theta_{\mathrm{hp}})(lu)}{\theta_{\mathrm{hp}}(u)^{l^2}}=\mathcal E_1(u-y_0)\,\mathcal E_2(u)\,.
\end{equation}
The numerator is the normalized moment generating function of $l\overline W/t$ for the bridge to~$y$, the denominator that of $\sum_{j'\le l^2}\overline{W_{j'}}/t$ for $l^2$ independent closed bridges~\eqref{eq:div-joint}.

By independence, the moments of this sum are multinomial sums of products of moments of single closed bridges, which are the $\theta_{\mathrm{hp}}^{(i')}(0)$ (Lemma~\ref{lem:nor-winding}(2) at $y=0$). These numbers are algebraic (Lemma~\ref{lem:siz-conjugate}(1)), so there is an integer $A\ge1$ with $A^{i}\theta_{\mathrm{hp}}^{(i)}(0)\in\overline\Z$ for $i\le\delta$. Then $A^i\partial^i(\theta_{\mathrm{hp}}^{\,l^2})(0)\in\overline\Z$ for $i\le\delta$.

The derivatives of the elliptic factor at~$0$ along the vector field dual to~$\omega_0$ are algebraic integers. We use four facts. Let $\mathcal E$ be the smooth proper model of~$E_0$ over the integers of a number field~$K''$ over which $E_0$ has good reduction everywhere, $\omega_0$ being a good differential. (a) Properness extends every point of $E_0(K'')$ to a section. Translation by that section is an automorphism of~$\mathcal E$ by the group law of~\cite[2.1.2]{KatzMazur1985}. (b) A rational function without poles along the prime divisors meeting an open set is regular on it~\cite[Tag~031T, part~(2)]{StacksNormal}. (c) Near the identity section over~$\widehat\calO_{\mathfrak P}$, regular functions are power series in a formal parameter~$s$, and $\omega_0=\omega'(s)\,\dd s$ with $\omega'(0)$ a unit. (d) A Galois-invariant principal divisor is that of a function over~$K''$ (Hilbert's Theorem~90).

By Lemma~\ref{lem:nor-winding}(1), $\mathcal E_1$ has divisor $\sum_{ly'=z_0}(y')-l^2(z_0)$ and $\mathcal E_1(0)=1$, and $\mathcal E_2$ has divisor $l^2(y_0+z_0)-l^2(z_0)$. The translates of~$\mathcal E_2$ by the multiples of~$y_0$ have product~$\pm1$~\eqref{eq:div-orbit}. So by~(d) both functions are defined over~$K''$ for $K''$ large. The point~$z_0$ does not reduce to the identity at any finite place~$\mathfrak P$. For $\mathfrak P\nmid2$, the points of order two have distinct reductions~\cite[Ch.~VII, \S3]{Silverman2009}. For $\mathfrak P\mid2$, the reduction is ordinary, since $2$ splits in~$K$~\cite[Ch.~13, \S4]{Lang1987}, so the kernel of reduction on $E_0[2]$ has order two~\cite[Ch.~V, \S3]{Silverman2009}. Being stable under~$\calO_K$, this kernel is $E_0[\mathfrak p_2]$ or $E_0[\bar{\mathfrak p}_2]$, whereas $z_0$ has nonzero components in both (Section~\ref{subsec:nor-period}). As $ly'=z_0$, no~$y'$ reduces to the identity either. So $\mathcal E_1$ has vertical order zero, as $\mathcal E_1(0)=1$, and so do $\mathcal E_1(\cdot-y_0)$ and~$\mathcal E_2$, by~(a) and the product of translates. Then (b) and~(c) conclude.

Hence, by Leibniz's rule in~\eqref{eq:chs-translation}, $(Al)^j\partial^j(U_y\theta_{\mathrm{hp}})(0)\in\overline\Z$ for $j\le\delta$, and $n_\theta=(N_{\mathrm{tor}}A)^{\delta}$ serves, $q$ being a unit in $\overline\Z[1/q]$. For $j=0$ the value is that of the elliptic factor at~$0$, so $n_\theta=1$ serves. The products follow by the chain and Leibniz rules.
\end{proof}

Let $\mathbb X_{2z}$ be $E^{2z}$ with the form $\sum_i\bar v_iv'_i$, $\U_{2z}=\U(\mathbb X_{2z})$ and $\U(1)=\U(\langle1\rangle)$. Let $\varphi_Q$ be the Schwartz function equal to the Fock monomial $\prod_\tau Z_{\tau,1}^{\,c_\tau-z}$ at the real places, to~$\varphi^\star$ of Lemma~\ref{lem:prj-local-integrals} below $\Sigma_{01}\cup Q$, and to the vacuum vector elsewhere. For $\vartheta\in\widehat{\mathrm{Cl}}_Q$ let $\Xi_Q(\vartheta)=I_{\varphi_Q}1$ be the lift of the constant function by the theta kernel~\eqref{eq:row-theta} of $(\langle1\rangle,\mathbb X_{2z})$ with~$\varphi_Q$ and the characters $1$ and $\nu\vartheta\,\upsilon_{\U(1)}^{\,z}$ (splitting characters $\upsilon^{-1}$ and~$(\nu\vartheta)^{\mathrm{BC}}$, \eqref{eq:row-splitting}). For $(\nu,z)\in\mathcal P_{1,j}$ and $Q=Q_\vartheta$, these are the rank-one data at~$\vartheta$ (Definition~\ref{def:prj-apt}). Put $\mathcal D_Q=\prod_{w\in Q}(q_w-1)(q_w^{2z}-1)$, and let $\theta^\circ$ and~$I^\circ$ be formed with the trivial splitting character of~$\mathbb X_{2z}$. A character of $[\U(1)]$ trivial at the split places is trivial~\cite[Main Theorem~4.4.1]{Tate1967}. Hence, by~\eqref{eq:nor-split}, $\Xi_Q(\vartheta)=I^\circ_{\varphi_Q}((\nu\vartheta)^{-1})$. By Lemma~\ref{lem:gau-quotient}(1), this means that $\Xi_Q(\vartheta)(x)=\vol[\U(1)]\,\E\bigl[(\nu\vartheta)(\mathbf t)^{-1}\,\theta^\circ_{\varphi_Q}(\mathbf t,x)\bigr]$ for a Haar-distributed point~$\mathbf t$ of $[\U(1)]$.

\begin{proposition}[Integral measure]\label{prop:chs-measure}
Let $(\nu,z)\in\mathcal P_{\mathrm c}$. There is a real number $\kappa_\nu>0$, depending only on $(\nu,z)$, such that for every~$Q$ the function
\begin{equation*}
 \mathcal B_Q(\vartheta)=\kappa_\nu\,\mathcal D_Q\,\vol[\U_{2z}]\;\E\abs{\Xi_Q(\vartheta)(\mathbf x)}^2=\kappa_\nu\,\mathcal D_Q\,\norm{\Xi_Q(\vartheta)}^2\qquad(\vartheta\in\widehat{\mathrm{Cl}}_Q)\,,
\end{equation*}
with $\mathbf x$ a Haar-distributed point of $[\U_{2z}]$, has the following properties.
\begin{enumerate}[label=(\arabic*)]
\item For a uniformly distributed twist~$\boldsymbol\vartheta$ of $\widehat{\mathrm{Cl}}_Q$ and every $\mathfrak c\in\mathrm{Cl}_Q$, $\E\bigl[\mathcal B_Q(\boldsymbol\vartheta)\overline{\boldsymbol\vartheta(\mathfrak c)}\bigr]\in\overline\Z[1/q_Q]$.
\item The number $\mathcal B_\varnothing(1)$ is positive. For every $\vartheta\in\widehat{\mathrm{Cl}}_Q$, $\mathcal B_Q(\vartheta)=\mathcal B_\varnothing(1)\,R_{\nu,z}(\vartheta)\prod_{w\in Q\setminus Q_\vartheta}\prod_\pm\bigl(1-\alpha_w(\vartheta)^{\pm1}q_w^{-z}\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
With independent Haar-distributed $\mathbf t_1,\mathbf t_2$ in $[\U(1)]$, $\abs{\Xi_Q(\vartheta)(x)}^2$ is $\vol[\U(1)]^2$ times the mean of $\vartheta(\mathbf c)^{-1}\nu(\mathbf t_1)^{-1}\overline{\nu(\mathbf t_2)^{-1}}$ times $\theta^\circ_{\varphi_Q}(\mathbf t_1,x)\overline{\theta^\circ_{\varphi_Q}(\mathbf t_2,x)}$, $\mathbf c$ the class of $\mathbf t_1\mathbf t_2^{-1}$ in~$\mathrm{Cl}_Q$. As the twist enters only through $\vartheta(\mathbf c)^{-1}$, the mean in~(1) is (Lemma~\ref{lem:dict-phase}(1)) $\kappa_\nu\mathcal D_Q\vol[\U_{2z}]\vol[\U(1)]^2$ times the mean of the other factors, at an independent Haar-distributed~$\mathbf x$, restricted to $\{\mathbf c=\mathfrak c^{-1}\}$. With principal levels below~$\Sigma_{01}$ (Lemma~\ref{lem:prj-stabilizers}(1)) and, below $w\in Q$, the stabilizer in~$\U_{2z}$ of the line of the first basis vector modulo~$w$, which translates~$\varphi^\star$ by a residue unit and so preserves $\abs{\Xi_Q(\vartheta)}^2$, the classes of $\mathbf t_1,\mathbf t_2,\mathbf x$ are uniform on finite sets of representatives~\eqref{eq:row-class-sum}, and Schur orthogonality at the Haar-distributed component of~$\mathbf x$ in $\U_{2z}(F\otimes\R)$ (Lemma~\ref{lem:gau-uniform}(3), \eqref{eq:gau-monomials}) gives
\begin{equation}\label{eq:chs-coefficients}
 \mathcal D_Q\norm{\Xi_Q(\vartheta)}^2=v_0\sum_{\mathfrak c\in\mathrm{Cl}_Q}\vartheta(\mathfrak c)^{-1}\sum_{\mathfrak t_1\mathfrak t_2^{-1}\mapsto\mathfrak c}\nu(\mathfrak t_1)^{-1}\,\overline{\nu(\mathfrak t_2)^{-1}}\sum_{\mathfrak x,\beta}r_\beta\,\theta_\beta(\mathfrak t_1,\mathfrak x)\,\overline{\theta_\beta(\mathfrak t_2,\mathfrak x)}\,,
\end{equation}
over class representatives $\mathfrak t_i$ of~$\U(1)$ and~$\mathfrak x$ of~$\U_{2z}$, with rationals $r_\beta>0$, the kernels~$\theta_\beta$ of~\eqref{eq:row-generating} for~$\theta^\circ$, and $v_0>0$ independent of~$Q$ (Lemma~\ref{lem:prj-local-integrals}(3)).

Up to a fixed scale, $\theta_\beta(\mathfrak t,\mathfrak x)$ is $\partial^\beta$ at zero of the kernel of $\omega(u_1,u_2)\varphi_Q$ at fixed representatives for $Q=\varnothing$, with $u_1,u_2$ in the level groups for $Q=\varnothing$. Below $w\in Q$ this vector is, up to a root of unity, the indicator of $\xi_0+\varpi_w\calO_w^{2z}$, $\xi_0$ primitive, that is (Lemma~\ref{lem:dict-phase}(1)), the mean of $\mathbf a(\cdot-\xi_0)$ times the vacuum vector for a uniform character~$\mathbf a$ of~$\calO_w^{2z}$ trivial on $\varpi_w\calO_w^{2z}$: $q_w^{-2z}$ times a combination with roots of unity of Heisenberg translates of the vacuum vector by points killed by~$q_w$~\eqref{eq:nor-heisenberg}. At the other places where it differs from the vacuum vector, it is one of finitely many such combinations with algebraic coefficients (Lemma~\ref{lem:siz-conjugate}(3)). Since a multiple of the vacuum vector is a $\pm1$-combination of translates of products of the $\theta_{\mathrm{hp}}\circ\ell_c$ (Lemma~\ref{lem:nor-vacuum}(2)) and Weyl operators at the finite adeles act as translations~$U_y$ by torsion points up to roots of unity~\eqref{eq:nor-translate}, $\theta_\beta(\mathfrak t,\mathfrak x)$ is, up to a fixed scale, a combination of joint moments along fixed linear forms of bridges to torsion points killed by $N_{\mathrm{tor},0}q_Q$, $N_{\mathrm{tor},0}$ fixed, with coefficients fixed algebraic numbers times roots of unity and powers of~$q_w^{-1}$. So Lemma~\ref{lem:chs-torsion} gives $c_\star\in\C^\times$, independent of $Q$ and~$\vartheta$, with $c_\star\theta_\beta(\mathfrak t,\mathfrak x)\in\overline\Z[1/q_Q]$. Each $\nu(\mathfrak t)^{-1}$ is the value of~$\nu^{-1}$ at a fixed representative for $Q=\varnothing$, algebraic by Lemma~\ref{lem:siz-conjugate}(3), times its value at an element of the level group for $Q=\varnothing$, a root of unity as $\nu$ has finite order on that compact group. Hence~\eqref{eq:chs-coefficients} gives~(1) with $\kappa_\nu=h\abs{c_\star}^2/v_0$, where the fixed integer $h\ge1$ clears the denominators of the~$r_\beta$ and of these fixed algebraic numbers.

For $z\ge2$, Proposition~\ref{prop:prj-rallis} for $(\langle1\rangle,\mathbb X_{2z})$ and $y=y'=1$ gives $\norm{\Xi_Q(\vartheta)}^2=C\prod_vJ_v$ with $C>0$ and $J_v=\int_{\U(1)(F_v)}\inner{\varphi_{Q,v}}{\omega_v(u,1)\varphi_{Q,v}}\,\dd u$. For $z=1$ we use the Siegel--Weil formula in the following form. For a Hermitian line~$\mathcal Y$, a definite Hermitian plane~$\mathcal Y'$ over~$E$, a character~$\lambda$ of $[\U(\mathcal Y)]$ and a factorizable~$\varphi$, the squared norm of the theta lift of~$\lambda$ is a positive constant, independent of $\varphi$ and~$\lambda$, times the value at $s_0=1/2$ of the doubling zeta integral of $\varphi\otimes\overline\varphi$ and~$\lambda$, a product of local integrals with sections $u\mapsto\inner{\varphi_v}{\omega_v(u,1)\varphi_v}$~\cite[Theorem~7.1, Propositions~11.1(ii) and~11.2, \S\S11.3 and~11.6]{GanQiuTakeda2014} (here $(n,m,r)=(1,2,0)$, $\epsilon_0=0$ as $E\ne F$, and $\lambda$ is cuspidal with no lower lifts).
Applied to $\lambda=(\nu\vartheta)^{-1}$ and~$\theta^\circ$, it gives the same for $z=1$, as the split local integrals converge absolutely near~$s_0$ and the unramified product is holomorphic at $s=1$ (Lemma~\ref{lem:prj-edge}(1)). The convergence holds because the matrix coefficient decays like $q_w^{-\abs{j'}}$ along $(\varpi_w^{j'},1)$ (Lemma~\ref{lem:prj-local-integrals}(2)), faster than the section grows. For every~$z$, the local integrals~$J_v$ are given by Lemma~\ref{lem:prj-local-integrals}(1) at~$\Sigma_{01}\cup Q$, where $J_v=q_w^{-2z}/(q_w-1)$, at the real places, where the compact torus fixes~$\varphi_Q$, and by the unramified computation after Proposition~\ref{prop:prj-rallis}. As $(q_w-1)(q_w^{2z}-1)\cdot q_w^{-2z}/(q_w-1)=1-q_w^{-2z}$ is the inverse Euler factor of $\zeta_F(2z)$ at~$w\in Q$, it follows that $\mathcal D_Q\norm{\Xi_Q(\vartheta)}^2$ is a positive constant independent of $Q$ and~$\vartheta$ times $L^{S_{01}\cup Q\cup\bar Q}(z,((\nu\vartheta)^{\mathrm{BC}})^{-1})$, which is positive by Lemma~\ref{lem:prj-edge}(2). Removing the Euler factors at $Q\setminus Q_\vartheta$ and its conjugates, where $(\nu\vartheta)^{\mathrm{BC}}(\varpi_{\bar w})=\alpha_w(\vartheta)^{-1}$, and dividing by the value at $(\varnothing,1)$ give~(2), by~\eqref{eq:prj-ratio}.
\end{proof}

\section{Separation by periods at a Haar-distributed point}\label{sec:separation}
This section proves that periods at a Haar-distributed point against the lifts~$\mathcal G_i$ and the sums~$\theta^{\rm tab}_j(\xi)$ of conjugated theta kernels separate~$S_j$ (Proposition~\ref{prop:sep-separation}). Both families are built from Brownian bridges on tori. The proof uses planar Brownian motion stopped on a circle, a uniform angle and positive second moments. The section also bounds Gram determinants on the direct sum~$\mathbb T$ (Proposition~\ref{prop:sep-determinants}). The quadratic forms of Hecke operators at standard Gaussian vectors have the same joint law on~$S_j$ and on the space of rows (Proposition~\ref{prop:sep-modules}; see also Proposition~\ref{prop:sep-dimension}).

Throughout this section and Sections~\ref{sec:genus} and~\ref{sec:volume}, lowercase fraktur letters denote elements and classes of adelic and real groups and maps between these groups, except for Lie algebras and ideals.

We recall four facts that are used throughout the section.

\emph{Rallis's inner product identity} (Proposition~\ref{prop:prj-rallis}). Let $\dim\mathcal{Y}'>2\dim\mathcal{Y}$, let $\varphi,\varphi'$ be factorizable $K_\infty$-finite Schwartz functions, and let $y,y'$ be continuous rapidly decreasing functions on $[\U(\mathcal{Y})]$, one of them a smooth $K_\infty$-finite cusp form. Then for a Haar-distributed point~$\mathbf x$ of $[\U(\mathcal{Y}')]$ and some $C_{\mathcal{Y}'}>0$, $\vol([\U(\mathcal{Y}')])\,\E[\overline{(I_{\varphi'}y')(\mathbf x)}\,(I_\varphi y)(\mathbf x)]=C_{\mathcal{Y}'}\int_{\U(\mathcal{Y})(\A_F)}\inner{\varphi'}{\omega(u,1)\varphi}\inner{y'}{y(\cdot\,u)}\,\dd u$.

\emph{Unramified local integrals}~\cite{GanQiuTakeda2014}. Suppose that all data are unramified at~$v$ and that the lattice stabilizer $\mathsf K^\circ_v\subseteq\U(\mathbb V_1)(F_v)$ has volume one. The vacuum coefficient of $(\mathbb V_1,\mathbb V_2)$ takes a value $c^\circ_v(\mathcal D)$ on each double coset~$\mathcal D$ of~$\mathsf K^\circ_v$. Where absolutely convergent, its integral against the unit spherical coefficient of an unramified~$\Pi_v$ is $\sum_{\mathcal D}c^\circ_v(\mathcal D)\lambda_{\Pi_v}(T_{\mathcal D})=L_v(s_0+\frac12,\Pi_v\times\chi_v)/d_v(s_0,\chi_v)$. Here $s_0=(\dim\mathbb V_2-\dim\mathbb V_1)/2$, $\chi_v$ is the splitting character, and $d_v(s_0,\chi_v)$ is its normalizing product of zeta factors, at the arguments $2s_0+1,\dots,2s_0+\dim\mathbb V_1$. The number $\lambda_{\Pi_v}(T_{\mathcal D})$ is the spherical eigenvalue of the Hecke operator $T_{\mathcal D}\phi(y)=\sum_{\mathsf h}\phi(y\mathsf h)$ over the cosets $\mathsf h\mathsf K^\circ_v\subseteq\mathcal D$. This operator is the number of these cosets times the mean at the exit edge of Walsh Brownian motion on a star with one edge per coset (Proposition~\ref{prop:dict-star}(2)).

\emph{Holomorphic discrete series.} Let $\kappa$ be holomorphic for an order~$\mathsf{pos}$, and let $\pi_\kappa$, $M_\kappa$, $\mathcal N_\kappa$ be as in Section~\ref{subsec:sep-carrier}. The Harish-Chandra module induced from the $K$-type~$\kappa$ with the lowering operators acting by zero is irreducible, hence that of~$\pi_\kappa$. Indeed, a highest weight vector of a proper submodule has positive degree in the opposite noncompact roots by Poincar\'e--Birkhoff--Witt, against~\cite[Theorem~14.1(ii),(iii),(v)]{EtingofLieGroups} and the condition that each negative entry of~$\kappa$ exceeds each positive one by at least~$n$. This condition puts every positive-block entry of $\kappa+\rho$ below every negative-block one, where $\rho$ is the half-sum of the positive roots for~$\mathsf{pos}$. For square-integrable~$\pi_\kappa$, $M_\kappa*M_\kappa=\mathcal N_\kappa M_\kappa$ and $M_\kappa$ integrates to zero over the cosets of the real points of unipotent radicals of proper parabolic subgroups~\cite{HarishChandra1966}. In a discrete series of Harish-Chandra parameter~$\lambda$ the $K$-type of highest weight $\lambda+\rho_n-\rho_c$ ($\rho_n,\rho_c$ the half-sums of the positive noncompact and compact roots) occurs once, every other one having highest weight this plus a sum of noncompact roots positive for~$\lambda$ (Blattner's formula~\cite{Schmid1975}).

\emph{Growth.} Theta kernels of the pairs used here have moderate growth (Lemma~\ref{lem:fc-convergence}(1)). A function of moderate growth with a finite $K_\infty$-type, an infinitesimal character and vanishing constant terms decreases rapidly on Siegel sets, and smooth $K_\infty$-finite cusp forms of a fixed level and infinitesimal character span a finite-dimensional space~\cite{BorelJacquet1979}.

\subsection{Gaussian Gram matrices of minors}\label{subsec:sep-fock}

Let $\kappa=(\kappa_1\ge\dots\ge\kappa_n\ge0)$ be a partition. Put $\kappa_{n+1}=0$. Let $V_\kappa$ be the span of the products of flag minors of shape~$\kappa$ of $X\in\mathrm{Mat}_n(\C)$. Its standard monomials $(Q_i)_i$ are a basis of its integral polynomials (Section~\ref{subsec:row-tower}, Lemma~\ref{inp:nor-gl}(2)). Define $P_0=\prod_q(\det X_{[q]})^{\kappa_q-\kappa_{q+1}}$, where $X_{[q]}$ is the leading principal submatrix of order~$q$. By Cauchy--Binet $V_\kappa$ is stable under $X\mapsto gX$. Let $\Gamma_{\rm W}$ be the coefficient matrix of the kernel~$P_0(Y^*X)$ in this basis, so that
\begin{equation}\label{eq:sep-weyl-gram}
 P_0(Y^*X)=\sum_{i,i'}Q_i(X)\,(\Gamma_{\rm W})_{ii'}\,\overline{Q_{i'}(Y)}\qquad(X,Y\in\mathrm{Mat}_n(\C))\,.
\end{equation}

\begin{lemma}[Fock Gram identity]\label{lem:sep-fock}
Let $Z$ be a standard Gaussian vector of $\mathrm{Mat}_n(\C)$. Put $\Gamma_{\rm F}=(\E[\overline{Q_i(Z)}\,Q_{i'}(Z)])_{i,i'}$. Put $c_{\mathrm{hook}}=\E\abs{P_0(Z)}^2$. The matrices $\Gamma_{\rm W}$, $\Gamma_{\rm F}$ and the number~$c_{\mathrm{hook}}$ are integral. The matrix~$\Gamma_{\rm W}$ is symmetric. They satisfy
\begin{equation}\label{eq:sep-fock}
 \Gamma_{\rm W}\,\Gamma_{\rm F}=c_{\mathrm{hook}}\,I\,,\qquad\text{so that}\quad c_{\mathrm{hook}}\,\Gamma_{\rm W}^{-1}=\Gamma_{\rm F}\quad\text{is integral}\,.
\end{equation}
The same holds for tuples of matrices, with Kronecker products and the product of the numbers~$c_{\mathrm{hook}}$.
\end{lemma}

\begin{proof}
The matrix~$\Gamma_{\rm F}$ and the number~$c_{\mathrm{hook}}$ are integral by~\eqref{eq:gau-monomials}. By~\eqref{eq:sep-weyl-gram} in the integral basis and its conjugate, $\Gamma_{\rm W}$ is integral and symmetric. By~\eqref{eq:sep-weyl-gram}, \eqref{eq:sep-fock} is the reproducing identity $\E[\overline{P_0(X^*Z)}\,\phi(Z)]=c_{\mathrm{hook}}\,\phi(X)$, $\phi\in V_\kappa$. To prove the identity at $X=I$, observe that uniform phases on the rows of~$Z$ preserve its law. Products of flag minors with different row degrees are therefore orthogonal. The only one of maximal degree in each initial set of rows is $\pm P_0$. It is also the only one not vanishing at~$I$. The identity follows at $X=I$. Invariance under $Z\mapsto\mathsf kZ$, $\mathsf k\in\U(n)$, extends it to unitary~$X$. The difference $\Delta\in V_\kappa$ of the two sides thus vanishes on~$\U(n)$. By Lemma~\ref{lem:gau-unitary}, $Z=\mathbf Q\mathbf R$, with $\mathbf Q$ Haar-distributed and $\mathbf R$ upper triangular. For upper triangular~$B$, $\Delta(XB)=\Delta(X)P_0(B)$. Thus $\Delta(Z)=0$ almost surely. Equation~\eqref{eq:gau-monomials} gives $\Delta=0$.
\end{proof}

The invariant inner product with $\norm{P_0}=1$ is $c_{\mathrm{hook}}^{-1}$ times the Fock inner product $\E[\overline{\phi(Z)}\phi'(Z)]$. The lattice $V_\kappa(\Z)$ of~\eqref{eq:row-lattice} is the dual of the lattice of integral polynomials, so its basis dual to the standard monomials has Gram matrix $G_\kappa=c_{\mathrm{hook}}\Gamma_{\rm F}^{-1}=\Gamma_{\rm W}$. In this basis the $i$-th coordinate of~$v$ is $\inner{Q_i}{v}$, and $c_{\mathrm{hook}}\,Q_i$ has the integer coordinates of the $i$-th column of~$\Gamma_{\rm F}$.

Fix $1\le j\le m$ and number basis vectors from~$0$. Put $\mathcal D_-=I_{2m}\perp(-I_m)$ and $\mathcal Z_j^{\rm pad}=\mathcal Z_j\perp\langle-1\rangle^{j}\perp\langle1\rangle^{3m-j}$. The latter has rank $r+3m$. The positive basis vectors of~$\mathcal Z_j$ (Definition~\ref{def:sep-source}) are $0,\dots,k+j-2$. At a real place~$\tau$, let $X_\tau$ be the matrix of Fock variables of $(\mathcal D_-,\mathcal Z_j^{\rm pad})$ between basis vectors of the same sign. Its square block between the $m$ negative vectors of~$\mathcal D_-$ and the $m$ negative vectors of~$\mathcal Z_j^{\rm pad}$, those of $\langle-1\rangle^j$ first, is~$X_\tau^-$. For $1\le q\le k+j-2$, let $X^+_{\tau,q}$ be the square submatrix of~$X_\tau$ formed by the $2m$ columns corresponding to the positive vectors of~$\mathcal D_-$ and the first $2m$ of the rows $q,\dots,k+j-2$ of~$\mathcal Z_j$ followed by those of $\langle1\rangle^{3m-j}$. With $\mathrm{hc}_i(\tau)$ of Definition~\ref{def:sep-source}, put $\kappa^+_\tau(q)=\mathrm{hc}_{q-1}(\tau)-\mathrm{hc}_q(\tau)-1$, which vanishes for $q<k-1$, and
\begin{gather*}
 n^+_\tau=\sum_q\kappa^+_\tau(q)=u_\tau-r^8+2jr^8-k/2-j+1\,,\qquad d_0=r^8-(t_r+1)/2\,,\\
 d_\tau=n^+_\tau+d_0=w_j(\tau)-j-(t_r+k-1)/2\,,\qquad n_{\rm fl}=6m+1\,,\qquad n^-_\tau=d_\tau+r+3m+n_{\rm fl}+m\,.
\end{gather*}
As $u_\tau\le r^8+2b$, Lemma~\ref{lem:sizes}(2)--(4),~(6) give $2n^-_\tau\le5b$ and $d_0\ge300n_*$, where $n_*=2n_Ft_r^3$. The exponents are nonnegative integers: $\kappa^+_\tau(k-1)=u_\tau+r^8-k/2$ is positive by~\eqref{eq:dat-order} and $k\le r$ (Lemma~\ref{lem:sizes}(3)), $\kappa^+_\tau(q)=2r^8-1$ for $q\ge k$, and $n^-_\tau>d_0>0$. Here $k/2$ and~$d_0$ are integers, as $k$ and $t_r+1$ are even. The product of powers of minors we use is
\begin{equation*}\label{eq:sep-line}
 \mathsf P^{\rm line}_j=\prod_{\tau\in\mathcal{P}}\bigl(\det X^-_\tau\bigr)^{n^-_\tau}\prod_{q=1}^{k+j-2}\bigl(\det X^+_{\tau,q}\bigr)^{\kappa^+_\tau(q)}\,.
\end{equation*}
Kernels built from this polynomial carry $\upsilon_{\U(1)}^m$ on~$\mathcal D_-$ and, on~$\mathcal Z_j^{\rm pad}$ and its enlargements (as in~\eqref{eq:row-splitting}), the character
\begin{equation*}\label{eq:sep-car-char}
 \chi_{{\rm car},j}=\mu^\flat\,\upsilon_{\U(1)}^{\,m+j+(t_r+k-1)/2-2jr^8}
\end{equation*}
of weight $(m-d_\tau)_\tau$ and trivial finite unit character (Lemmas~\ref{lem:row-characters}, \ref{lem:row-splitting}).

\begin{lemma}\label{lem:sep-line}
For $1\le j\le m$, the polynomial~$\mathsf P^{\rm line}_j$ is nonzero. For each such~$j$ and a standard Gaussian vector~$Z$ of its variables, $\norm{\mathsf P^{\rm line}_j}^2=\E\abs{\mathsf P^{\rm line}_j(Z)}^2>0$.
\end{lemma}

\begin{proof}
Each minor is a determinant of independent standard Gaussian variables. Given the other columns, the remaining column lies in their span with probability zero. Thus each minor is almost surely nonzero.
\end{proof}

\subsection{Direct sums and Gram determinants}\label{subsec:sep-determinants}

For a diagonal Hermitian space $\mathbb V=E^n$, the group $\mathsf K_{\mathbb V}(\bar\pi_{01}^2)$, or $\mathsf K(\bar\pi_{01}^2)$, consists of the elements of the stabilizer of $\widehat\calO_E^{\,n}$ in $\U(\mathbb V)(\A_{F,f})$ that are congruent to~$1$ modulo~$w^2$ at every $w\in\Sigma_{01}$. Its classes are the finitely many double cosets $\U(\mathbb V)(F)\,c\,\mathsf K(\bar\pi_{01}^2)$. Put $R_0=\calO_E/(\bar\pi_{01}^2)=\prod_{w\in\Sigma_{01}}\calO_{E_w}/(w^2)$ and $\psi'(x)=\prod_{w\in\Sigma_{01}}\psi_{E,w}(x/(\varpi_E\bar\pi_{01}^2))$, with $\psi_E$ of Section~\ref{subsec:nor-weil} and $\varpi_E$ generating the different~\eqref{eq:dat-different}. The second expression of~$R_0$ is the Chinese remainder theorem: $\bar\pi_{01}$ has valuation one at each $w\in\Sigma_{01}$ and zero at the other finite places of~$E$, as $\pi_{01}\bar\pi_{01}=p_0p_1$ with distinct primes $p_0,p_1$ that split completely in~$E$ (Lemma~\ref{lem:auxiliary-primes}).

\begin{definition}[Direct sums and theta kernels]\label{def:sep-table}
Put $l=t_r-9m-1$.
\begin{enumerate}
\item Let the index~$i$ run over triples $(U,c,J)$ consisting of a matrix $U\in\mathrm{Mat}_{3m\times(r+3m)}(R_0)$, a class~$c$ of $\U(I_{n_{\rm fl}})$ (with a fixed representative and a fixed invertible~$Y_c$ over~$E$ with rows in its lattice), and sets $J_{\tau,\nu}$ of $2m$ of the $n_{\rm fl}$ coordinates ($\tau\in\mathcal{P}$, $1\le\nu\le d_0$).
\item Equip $\mathbb V^{\rm tab}_j=\bigotimes_{\tau\in\mathcal{P}}V_{\kappa^{\rm tab}_j}$ with the invariant inner product and the lattice of~\eqref{eq:row-lattice}. Here $\kappa^{\rm tab}_j$ is the partition with parts $(2(m-j-q)+1)r^8+q+j-m-(t_r+1)/2$, $1\le q\le m-j$, and $c_{\mathrm{hook}}$ is the product of the numbers of Lemma~\ref{lem:sep-fock}. Form the direct sum $\mathbb T_0=\bigoplus_{c'}\mathbb V^{\rm tab}_j$ over the classes~$c'$ of $\U(I_l)$ (fixed representatives), and the orthogonal sum $\mathbb T=\bigoplus_i\mathbb T_0$ over the triples~$i$, with entries $\zeta(i,c')$ and components $\zeta(i,\cdot)$.
\item For $\xi\in\mathbb T_0$ put $\theta^{\rm tab}_j(\xi)(\mathfrak g)=\sum_{c'}\overline{\theta_{\xi,c'}(\mathfrak g,c')}$, a finite sum of conjugated expectations over lifted endpoints of Brownian bridges on tori~\eqref{eq:row-winding}. Here $\theta_{\xi,c'}$ is the theta kernel~\eqref{eq:row-theta} of $(\mathcal Z_j,I_l)$ with $\upsilon_{\U(1)}^{m-j}$ and $\upsilon_{\U(1)}^{m/2-j}$ attached. Its datum is, at $w\in\Sigma_{01}$, the indicator of the integral matrices congruent modulo~$w^2$ to the inclusion of~$\mathcal Z_j$ into the first $r$ coordinates, the vacuum vector at the other finite places, and at each~$\tau$ the Gaussian times $\overline{\xi(c')}$ (coefficients conjugated) in the Fock variables between~$I_l$ and the negative vectors of~$\mathcal Z_j$. In these variables the $q$-th column of the flag minors is the vector $r-q$.
\end{enumerate}
\end{definition}

For a prime~$\ell$ and $\iota\colon\C\to\overline\Q_\ell$, let $\mathbb B_{\ell,\iota}$ be the lattice of $\zeta\in\mathbb T$ such that for each~$i$ the algebraic modular form on $\U(I_l)$ with the values $\overline{\zeta(i,c')}$ at the representatives is integral at $(\ell,\iota\circ\mathrm{conj})$ (Definition~\ref{def:row-integral}). These values come from isometries integral above~$\ell$, which preserve the lattice of~$\mathbb V^{\rm tab}_j$, and $G_\kappa$ is real. Hence $\mathbb B_{\ell,\iota}$ consists of the vectors whose coordinates are integral at~$\iota$ in a basis $(e_\mu)$ of~$\mathbb T$ with Gram matrix block diagonal with blocks~$G_\kappa$. For $\sigma\in\Aut\C$, the norm $\norm{\zeta}_\sigma$ is the norm after applying~$\sigma$ to the coordinates~\eqref{eq:row-sigma}. The $\mu$-th coordinate of~$\zeta$ is $\inner{e^\#_\mu}{\zeta}$, and determinants are those of~\eqref{eq:cmp-one-arrow} with $\beta_0=c_{\mathrm{hook}}$. Below, $\mathcal{H}$, $\mathcal Z\subseteq\mathcal{H}$ of dimension~$n_{\mathcal Z}$ and $e_{\mathcal Z}$ are as in Definition~\ref{def:prj-tested}, and $u'\colon\mathbb T\to\mathcal{H}$ is linear, with $u'^*$ injective on~$\mathcal Z$. Assume that every vector of $u'u'^*\mathcal Z$ satisfies the orthogonality conditions for $(\mathcal Z,e_{\mathcal Z})$. Further, $(e'_\nu)$ is an orthonormal basis of~$\mathcal Z$, and $Z_1,\dots,Z_{n_{\mathcal Z}}$ are independent standard Gaussian vectors of~$\mathbb T$.

\begin{proposition}\label{prop:sep-determinants}
Let $\Delta$ be the Gram determinant of the vectors $\sqrt{c_{\mathrm{hook}}}\,u'^*e'_\nu$. By Lemma~\ref{lem:gau-determinant},
\begin{equation*}
 \Delta=\det(c_{\mathrm{hook}}\,\mathrm{pr}_{\mathcal Z}u'u'^*|_{\mathcal Z})=\frac1{n_{\mathcal Z}!}\,\E\abs{\det(\inner{Z_\mu}{\sqrt{c_{\mathrm{hook}}}\,u'^*e'_\nu})_{\mu,\nu}}^2\,.
\end{equation*}
Let $\beta\ge0$.
\begin{enumerate}
\item If $u'$ maps $\mathbb B_{\ell,\iota'}$ into forms integral at $(\ell,\iota')$ for every $\iota'\colon\C\to\overline\Q_\ell$, and the determinants of the projected pairings of Definition~\ref{def:prj-tested} for $(\mathcal Z,e_{\mathcal Z})$ at $(\ell,\iota)$ have $\ell$-adic absolute value at most $e^{n_{\mathcal Z}r\beta}$, then $\abs{\iota\Delta}_\ell\le e^{n_{\mathcal Z}r\beta}$.
\item If $\mathcal Z\subseteq\mathcal K_w$ for one place~$w$ as in Proposition~\ref{prop:prj-split-polynomial}(4), and $c_{\mathrm{hook}}\norm{u'\zeta}_\sigma^2\le e^\beta\norm{\zeta}_\sigma^2$ for all $\zeta\in\mathbb T$ and $\sigma\in\Aut\C$, then $\abs{\sigma\Delta}\le e^{\beta n_{\mathcal Z}}$ for every~$\sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first assertion is Lemma~\ref{lem:gau-determinant} for the Gram matrix of the vectors $\sqrt{c_{\mathrm{hook}}}\,u'^*e'_\nu$. For $n_{\mathcal Z}>0$ the operator $c_{\mathrm{hook}}\,\mathrm{pr}_{\mathcal Z}u'u'^*|_{\mathcal Z}$ is conjugate to $c_{\mathrm{hook}}\,u'^*\mathrm{pr}_{\mathcal Z}u'$ on $\mathcal E=u'^*\mathcal Z$. (1) Take a basis $(v_\nu)$ of~$\mathcal E$ normalized by Cramer's rule at a maximal minor of largest $\iota$-adic absolute value. Its vectors lie in~$\mathbb B_{\ell,\iota}$, and the entries $\inner{u'(c_{\mathrm{hook}}\,e^\#_\mu)}{\mathrm{pr}_{\mathcal Z}u'v_\nu}$, with $c_{\mathrm{hook}}\,e^\#_\mu$ integral (Lemma~\ref{lem:sep-fock}), give a determinant of Definition~\ref{def:prj-tested}. (2) As $\mathrm{pr}_{\mathcal K_w}=\mathrm{pr}_{\mathcal Z}$ on vectors satisfying the orthogonality conditions (Proposition~\ref{prop:prj-split-polynomial}(4)), $\sigma(\Delta)$ is the determinant of $c_{\mathrm{hook}}\,\sigma'(u')^*\sigma(\mathrm{pr}_{\mathcal K_w})\sigma(u')$ on~$\sigma(\mathcal E)$, where $\sigma'=\mathrm{conj}\circ\sigma\circ\mathrm{conj}$. The map $\sigma(\mathrm{pr}_{\mathcal K_w})$ is an orthogonal projection, because $\mathcal K_w$ is defined over a field on which $\sigma$ commutes with complex conjugation. This field is generated by cyclotomic numbers, entries in~$E$ and a power of $q_w^{1/2}$ times a value of a unitary Hecke character, whose conjugates have modulus one. So $\sigma(\Delta)=\det(\inner{Bg_\nu}{Cg_{\nu'}})$ for $B=\sqrt{c_{\mathrm{hook}}}\,\sigma(\mathrm{pr}_{\mathcal K_w})\sigma'(u')$, $C=\sqrt{c_{\mathrm{hook}}}\,\sigma(\mathrm{pr}_{\mathcal K_w})\sigma(u')$ and an orthonormal basis $(g_\nu)$ of~$\sigma(\mathcal E)$. By Lemma~\ref{lem:gau-determinant} and Cauchy--Schwarz, its absolute value is at most $\prod_\nu\norm{Bg_\nu}\norm{Cg_\nu}\le e^{\beta n_{\mathcal Z}}$ (Lemma~\ref{lem:dict-schur}(2)).
\end{proof}

The space~$S_j$ is a Hermitian space for the inner product $\vol([\U(\mathcal Z_j)])\,\E[\overline{v(\mathbf x)}v'(\mathbf x)]$, where $\mathbf x$ is a Haar-distributed point of $[\U(\mathcal Z_j)]$ (Lemma~\ref{lem:gau-quotient}(1)).

\begin{proposition}\label{prop:sep-dimension}
\begin{enumerate}
\item For $1\le j\le m$, $\dim S_j=D$.
\item If $u\colon S_j\to\mathcal{H}$ and $u'\colon\mathbb T\to\mathcal{H}$ are linear maps into a Hermitian space with $u^*u'=\varkappa A$, $\varkappa\ne0$ and $A\colon\mathbb T\to S_j$ surjective, then $u$ is injective and $\dim u(S_j)=D$.
\end{enumerate}
\end{proposition}

For a finite place~$v$ below no place of~$\Sigma_{01}$, $\mathsf K_v$ is the stabilizer of~$\Lambda^{\mathcal{Y}}_0$ in $\U(\mathcal{Y}_0)(F_v)$, of volume one, and the indicator of a double coset~$\mathcal D$ in the algebra~$\mathcal H_v$ of compactly supported $\mathsf K_v$-bi-invariant functions acts on $\mathsf K_v$-fixed forms by the Hecke operator~$T_{\mathcal D}$ defined at the beginning of the section. The restricted tensor product~$\mathcal H^{\Sigma_{01}}$ of the~$\mathcal H_v$ acts on~$\mathcal{W}$, and on~$S_j$ through the finite-place isometries in the proof of Proposition~\ref{prop:sep-modules}. The sum in~\eqref{eq:sep-modules} runs over the pairs of a simple generic global parameter~$\psi$ of the unitary groups of rank~$r$~\cite{Mok2015}, discrete at each real place~$v$ with the infinitesimal character of~$p_v$ in~\eqref{eq:tr-hc}, and a full finite tensor $\pi_f=\bigotimes_{v<\infty}\pi_v$ of $\U(\mathcal{Y}_0)(\A_{F,f})$ with $\pi_v$ in the local packet of~$\psi$ at every finite~$v$ and $e\,\pi_f^{\mathsf K^1}\ne0$.

\begin{proposition}[Hecke modules on the two signatures]\label{prop:sep-modules}
Let $1\le j\le m$.
\begin{enumerate}
\item There are isomorphisms of $\mathcal H^{\Sigma_{01}}$-modules
\begin{equation}\label{eq:sep-modules}
 \mathcal{W}\;\simeq\;\bigoplus_{(\psi,\pi_f)}e\,\pi_f^{\mathsf K^1}\;\simeq\;S_j\,,
\end{equation}
where $\mathcal H^{\Sigma_{01}}$ acts on $e\,\pi_f^{\mathsf K^1}$ through~$\pi_f$.
\item Let $Z$ and~$Z'$ be standard Gaussian vectors of~$\mathcal{W}$ and of~$S_j$, and let $T=(T_{\mathcal D_1},\dots,T_{\mathcal D_n})$ be finitely many Hecke operators. The families $(\inner{Z}{P(T)Z})_P$ and $(\inner{Z'}{P(T)Z'})_P$, indexed by the polynomials~$P$, have the same joint law. So $\tr P(T)|_{\mathcal{W}}=\E\inner{Z}{P(T)Z}=\E\inner{Z'}{P(T)Z'}=\tr P(T)|_{S_j}$, and every element of~$\mathcal H^{\Sigma_{01}}$ has the same determinant on~$\mathcal{W}$ and on~$S_j$.
\end{enumerate}
\end{proposition}

\begin{proof}
A discrete automorphic representation of $\U(\mathcal Z_j)$, $\U(\mathcal{Y}_0)$ or $\U(\mathcal{X}')$ \textbf{contributes} if its real components are the prescribed ones (Definition~\ref{def:sep-source}, Section~\ref{subsec:row-rows}, $F_\lambda$ for~$\mathcal{X}'$) and $e$ does not vanish on its vectors fixed by the level.

At every finite place integral isometries identify the three groups, their levels and the actions of~$G$ (Lemma~\ref{lem:tr-good}(1)), uniquely up to the stabilizer, which preserves the uniform law of the cosets in a double coset: at a split $v=w\bar w$, with $w\in\Sigma_{01}$ if $v$ lies below a place in~$\Sigma_{01}$, the identity on the $w$-component and $\diag(I_{k+j-1},-I_{m-j})$ on the $\bar w$-component; at an inert~$v$ (Lemma~\ref{lem:tr-unramified}) a unit~$\epsilon_v$ with $\epsilon_v\bar\epsilon_v=-1$~\cite[Ch.~V, \S2]{Serre1979} on the negative vectors.

The proof of Lemma~\ref{lem:tr-good}(2), with base change~\cite[\S5.1, Cor.~5.3]{Labesse2011} and a supercuspidal component at a place with a primitive polynomial (Definition~\ref{def:tr-good-types}), makes the contributing representations cuspidal with simple generic parameter~\cite{Mok2015}. On $\U(\mathcal Z_j)$, $j<m$, its one new input is that the pseudocoefficient~\cite[Prop.~4]{ClozelDelorme1990} of the prescribed discrete series has nonnegative trace on the unitary dual. This trace is one or zero on discrete series representations, and it vanishes on the irreducible representations whose infinitesimal character differs from that of the prescribed one. So it suffices that every unitary representation with this infinitesimal character is a discrete series representation. By~\eqref{eq:tr-hc}, \eqref{eq:row-weights} and $u_\tau\ge r^8$~\eqref{eq:dat-order}, every string of consecutive entries of the parameter $p_v=(\mathrm{hc}_i(\tau))_i$, positive on $i\le k+j-2$, lies in one sign block. Hence no unitary representation with this infinitesimal character is cohomologically induced~\cite{SalamancaRiba1999} from a Levi subgroup with a noncompact block~\cite{KnappVogan1995}.

For simple generic~$\psi$ the reduced component group is trivial, so the multiplicity formula for pure inner twists~\cite[Theorem~2.6]{ChenZou2021} and the real packets~\cite[Theorem~A.4]{Atobe2020} (at a real place~$v$, the discrete series with the infinitesimal character of~$p_v$) give each pair $(\psi,\pi_f)$ exactly one contributing representation on each group, and there are no others, since every contributing representation is cuspidal with a simple generic parameter.

The lowest $K$-type occurs once by Blattner's formula~\cite{Schmid1975}, so unit highest weight vectors of it and isometric embeddings of the~$\pi_f$ (unique up to a phase by Schur's lemma, contributing representations being orthogonal) give~\eqref{eq:sep-modules} by unitary maps commuting with~$e$ and~$\mathcal H^{\Sigma_{01}}$. Such a $\Phi\colon\mathcal{W}\to S_j$ carries the law of~$Z$ to that of~$Z'$ and conjugates each~$P(T)$, which gives~(2), with $\E\inner{Z}{AZ}=\tr A$ (Lemma~\ref{lem:gau-moments}(2)).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sep-dimension}]
(1) Proposition~\ref{prop:sep-modules}(2) with $P=1$ gives $\dim S_j=\E\norm{Z'}^2=\E\norm{Z}^2=\dim\mathcal{W}=D$ (Definition~\ref{def:row-rows}). (2) If $S_j=0$, then $D=0$ by~(1), and there is nothing to prove. Otherwise, Lemma~\ref{lem:one-arrow} with $\mathcal{H}_1=S_j$ and $\mathcal{H}_2=\mathbb T$ shows that $u$ is injective, so $\dim u(S_j)=\dim S_j=D$ by~(1).
\end{proof}

\subsection{Holomorphic weights, exit angles and the auxiliary cusp form}\label{subsec:sep-carrier}

\begin{proposition}\label{prop:dict-gram}
\begin{enumerate}
\item Let $\mathbf z$ be a Haar-distributed point of a compact abelian group~$A$, $\xi\mapsto\psi_\xi$ a map from a countable set~$\mathcal Q$ to its continuous characters, and $\alpha\colon\mathcal Q\to\C$ with $\sum_\xi\abs{\alpha(\xi)}<\infty$. Then $\phi=\sum_\xi\alpha(\xi)\psi_\xi$ converges absolutely and uniformly, and for every continuous character~$\psi$ of~$A$
\begin{equation*}\label{eq:dict-central}
 \E\bigl[\phi(\mathbf z)\overline{\psi(\mathbf z)}\bigr]=\sum_{\xi:\,\psi_\xi=\psi}\alpha(\xi)\,.
\end{equation*}
\end{enumerate}
\end{proposition}

\begin{proof}
Integrate term by term, by the orthogonality of characters at a Haar-distributed point (Lemma~\ref{lem:dict-phase}(1)).
\end{proof}

Let $\mathbb V=E^n$ be a diagonal Hermitian space of this section with $p_+$ positive and $p_-$ negative basis vectors. We give $\U(\mathbb V)_\infty=\U(\mathbb V)(F\otimes_\Q\R)$ a fixed Haar measure and put $\norm y_{\max}=\max_\tau\norm{y_\tau}_{\op}$. A weight is a family of integral weights of the diagonal tori at the $\tau\in\mathcal{P}$. The Fock variables at~$\tau$ of a pair $(\mathbb V,\mathbb V')$ are indexed by the pairs $(e,e')$ of basis vectors. They are \textbf{holomorphic} when $e$ and~$e'$ have the same sign.

\begin{lemma}[Weights of Fock monomials]\label{lem:sep-weights}
Let $\mathbb V,\mathbb V'$ have signatures $(p_+,p_-)$ and $(p'_+,p'_-)$ and attached characters of weights $\mathrm{wt}_\tau(\chi)$ and $\mathrm{wt}_\tau(\chi')$. Let a monomial in the Fock variables at~$\tau$ have degrees $\delta^+_e$ and~$\delta^-_e$ in the holomorphic and in the other variables involving a basis vector~$e$ of~$\mathbb V$ or~$\mathbb V'$. Then the diagonal torus of $\U(\mathbb V')(F_\tau)$ acts on it with weight $\mathrm{wt}_\tau(\chi)-p_-+\delta^+_{e'}-\delta^-_{e'}$ at a positive~$e'$, and with $p_+$ in place of~$p_-$ at a negative one. The diagonal torus of $\U(\mathbb V)(F_\tau)$ acts on it with weight $p'_--\mathrm{wt}_\tau(\chi')-\delta^+_e+\delta^-_e$ at a positive~$e$, and with $p'_+$ in place of~$p'_-$ at a negative one.
\end{lemma}

\begin{proof}
Rotations of a matrix-entry line preserve the Gaussian law of its Fock variable, so the torus acts on monomials by substitution times characters. For definite spaces the weights are~\eqref{eq:nor-fock}. For a matrix entry $(e,e')$ of opposite signs, the corresponding line has the conjugate Fock structure of a definite pair, which reverses the weights of its variable and of its vacuum vector. The splitting characters~\eqref{eq:row-splitting} add their weights.
\end{proof}

Let now $\mathbb V$ be $\mathcal Z_j$ or~$\mathcal D_-$ and $\mathsf{pos}$ an order of its basis with the positive vectors first. A weight is holomorphic for~$\mathsf{pos}$ if at every~$\tau$ it is dominant on each sign block and each negative entry exceeds each positive one by at least~$n$. Then $\pi_\kappa$ is the holomorphic discrete series of $\U(\mathbb V)_\infty$ with lowest $K$-type of highest weight~$\kappa$ for~$\mathsf{pos}$, $e_\kappa$ a unit vector of weight~$\kappa$ in it, $\mathcal N_\kappa=\int\abs{M_\kappa}^2$, and the \textbf{matrix coefficient} of $e_\kappa$, $M_\kappa(y)=\inner{e_\kappa}{\pi_\kappa(y)e_\kappa}$ is the product over~$\tau$ of the leading principal minors of~$y_\tau$ for~$\mathsf{pos}$ to the successive differences of~$\kappa_\tau$. For a \textbf{scalar} weight, $\kappa_{\tau,\pm}$ on the two blocks,
\begin{equation}\label{eq:sep-scalar}
 M_\kappa(y)=\prod_\tau\det(y_{\tau,++})^{\kappa_{\tau,+}-\kappa_{\tau,-}}\det(y_\tau)^{\kappa_{\tau,-}}\,,\qquad\abs{\det y_{\tau,++}}=\prod_\nu\cosh\alpha_{\tau,\nu}=\det(I-z_\tau z_\tau^*)^{-1/2}\,,
\end{equation}
the ball coordinate $z_\tau=y_{\tau,-+}y_{\tau,++}^{-1}$ having singular values $\tanh\alpha_{\tau,\nu}$. The \textbf{lowering operators} are the noncompact root vectors of the weights $e_+-e_-$, where $e_\pm$ has sign~$\pm$. The weights of~$\pi_\kappa$ are $\kappa$ minus sums of positive compact roots plus sums of the $e_--e_+$. So~$e_\kappa$ is killed by the compact raising and the lowering operators, which span the strictly upper triangular matrices for~$\mathsf{pos}$. Also $\inner{e_\kappa}{\pi_\kappa(X)v}=0$ for $X$ strictly lower triangular and $v$ smooth, as the adjoint of~$\pi_\kappa(X)$ is minus the operator of a strictly upper triangular matrix. This gives the formula for~$M_\kappa$ as a product of minors, as follows. The $K$-finite vector~$e_\kappa$ of the irreducible unitary representation~$\pi_\kappa$ is weakly analytic~\cite{HarishChandra1953} (on the special unitary groups, the centers acting by characters). So $M_\kappa$ is real-analytic and extends to a holomorphic function near~$1$ on the complex general linear groups. By the identity theorem the extension is invariant there under lower unipotent matrices on the left and upper unipotent matrices on the right, and it has weight~$\kappa$ under the diagonal ones. Hence it takes the value~$t^\kappa$ at the product of a lower unipotent matrix, a diagonal matrix~$t$ and an upper unipotent matrix near~$1$. So does the product of minors, which is real-analytic on $\U(\mathbb V)_\infty$ because the only minors that can carry negative exponents, $\det y_{\tau,++}$ and $\det y_\tau$, do not vanish there. The two functions agree near~$1$, hence on the connected group $\U(\mathbb V)_\infty$.

\begin{lemma}[Highest weight vectors]\label{lem:sep-highest}
Let $\kappa$ be holomorphic for~$\mathsf{pos}$ and~$e$ a smooth unit vector of weight~$\kappa$ in a unitary representation~$\varrho$ of $\U(\mathbb V)_\infty$, killed by the compact raising operators for~$\mathsf{pos}$ and by the lowering operators. Then $\inner{e}{\varrho(y)e}=M_\kappa(y)$, and for every continuous linear functional~$l$ on the smooth vectors of~$\varrho$, $l(\varrho(y)e)=l'(\pi_\kappa(y)e_\kappa)$ with $l'$ continuous on the smooth vectors of~$\pi_\kappa$.
\end{lemma}

\begin{proof}
By the irreducibility recalled at the beginning of the section, the Harish-Chandra module generated by~$e$ is that of~$\pi_\kappa$, whose invariant inner product is unique up to a scalar. So the centered Gaussian processes indexed by the translates of~$e$ and of~$e_\kappa$ have the same covariance kernel $M_\kappa(x^{-1}y)$. This gives an isometric intertwiner from~$\pi_\kappa$ onto the closed span of the translates of~$e$, continuous on smooth vectors, and $l'$ is~$l$ composed with it.
\end{proof}

A continuous~$h$ on $[\U(\mathbb V)]$, or on $\U(\mathbb V)_\infty$ with $\mathfrak g=1$, is \textbf{holomorphic of weight~$\kappa$} if $h(\mathfrak gy)=l_{\mathfrak g}(\pi_\kappa(y)e_\kappa)$ for continuous linear functionals~$l_{\mathfrak g}$ on the smooth vectors of~$\pi_\kappa$. By Lemma~\ref{lem:sep-highest}, the theta distribution being continuous on smooth vectors, a theta kernel in the variable of $\U(\mathbb V)$, or its integral against a bounded function over a compact quotient, is holomorphic of weight~$\kappa$ when its real Schwartz function satisfies the hypotheses of that lemma. Let $h$ and~$h'$ be two such functions, for pairs $(\mathbb V,\mathbb V_1)$ and $(\mathbb V,\mathbb V_2)$ and weights $\kappa$ and~$\kappa'$. At a real place the Fock model of $(\mathbb V,\mathbb V_1\perp\mathbb V_2)$ is the tensor product of those of the two pairs, on which $\U(\mathbb V)_\infty$ acts by the tensor product of the two Weil representations, as the splittings are compatible with orthogonal sums~\cite{Kudla1994}. The product $hh'$ is the corresponding function for this pair, with the tensor product of the two real Schwartz functions. This tensor product is smooth, and the Lie algebra acts on it by derivations. So it satisfies the hypotheses of Lemma~\ref{lem:sep-highest} for $\kappa+\kappa'$, and $hh'$ is holomorphic of weight $\kappa+\kappa'$. The formula for~$M_\kappa$ gives $M_{\kappa+\kappa'}=M_\kappa M_{\kappa'}$. When the other space is definite, the lowering operators act on Fock polynomials by sums of products of a derivative in a holomorphic and one in another variable (Lemma~\ref{lem:sep-weights}), so they kill the polynomials in variables of one kind.

For $\mathfrak g\in\U(\mathbb V)(\A_F)$ let $\lambda_1(\mathfrak g)$ be the first successive minimum of the image of the standard lattice under~$\mathfrak g_f$ for the norm $v\mapsto(\sum_\tau\norm{\mathfrak g_\tau^{-1}v}^2)^{1/2}$. Put $\lambda^{\rm c}(\mathfrak g)=\min(1,\lambda_1(\mathfrak g))$. On $H=\U(\mathcal D_-)$ we write $\lambda^{\rm c}_H$ for it.

\begin{lemma}[Large values]\label{lem:sep-large-value}
\begin{enumerate}
\item If $h$ is holomorphic on $\{\im z>-1\}$, $\abs{h}\le S$, $h(z+1)=h(z)$ and $h(z)\to0$ as $\im z\to\infty$ uniformly in $\re z$, then $\abs{h(0)}\le e^{-2\pi}S$.
\item Let $\Lambda\subset\mathbb V$ be an $\calO_E$-lattice with $\calO_E$-valued form, $0\ne\epsilon_0\in\calO_E$ with $\bar\epsilon_0=-\epsilon_0$, and $0\ne v_0\in\mathfrak g_f\Lambda$ with $\sum_\tau s_\tau<1$, $s_\tau=\abs{\tau(\epsilon_0)}\norm{\mathfrak g_\tau^{-1}v_0}^2$. Then $(v_0,v_0)=0$, the transvections $n(\lambda)\colon x\mapsto x+\lambda\epsilon_0(v_0,x)v_0$, $\lambda\in F$, form a subgroup of $\U(\mathbb V)(F)$, and $n(1)$ preserves $\mathfrak g_f\Lambda$ and is the identity modulo~$\epsilon_0$. Hence, if a function~$v$ on $[\U(\mathbb V)]$ is invariant under the elements of $\U(\mathbb V)(\A_{F,f})$ that preserve~$\Lambda$ and are congruent to~$1$ modulo~$\epsilon_0$, then $\lambda\mapsto v(n_\infty(\lambda)\mathfrak g)$ has period~$1$, where $n_\infty$ is the real transvection.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The function~$h$ has the form $h(z)=g(e^{2\pi i(z+i)})$ for a bounded holomorphic~$g$ on the unit disk with $g(0)=0$. For a planar Brownian motion started at $e^{-2\pi}$, the image of~$0$, and stopped at its exit point~$W$ from the disk of radius $\varrho<1$, \eqref{eq:gau-stopping} gives $e^{2\pi}g(e^{-2\pi})=\E[g(W)/W]$, of modulus at most $S/\varrho$. Let $\varrho\to1$. (2) By the AM-GM inequality, as $\abs{\tau(v_0,v_0)}\le\norm{\mathfrak g_\tau^{-1}v_0}^2$ and $\prod_\tau\abs{\tau(\epsilon_0)}\ge1$, the norm of $(v_0,v_0)\in\calO_F$ is below one in absolute value, and the rest follows from $\bar\epsilon_0=-\epsilon_0$ and $(v_0,\mathfrak g_f\Lambda)\subseteq\calO_E$.
\end{proof}

Let $\mathsf K_{\mathcal D_-}$ be the stabilizer of $\widehat\calO_E^{\,3m}$ in $H(\A_{F,f})$. Let $\mathcal G$ be the theta lift of the constant~$1$: the volume of $[\U(\langle-1\rangle^m)]$ times the mean, at a Haar-distributed point of this compact quotient, of the theta kernel of $(\langle-1\rangle^m,\mathcal D_-)$ with $\upsilon_{\U(1)}^m$ on $\langle-1\rangle^m$ and the trivial character on~$\mathcal D_-$. Its datum is the vacuum vector at the finite places and the Gaussian times $\det(X_{\tau,--})^{2m}$ at the real places, where $X_{--}$ is the block of Fock variables between negative vectors.

\begin{lemma}[The auxiliary cusp form]\label{lem:sep-carrier}
\begin{enumerate}
\item For a Haar-distributed point~$\mathbf u$ of~$[H]$, the second moment satisfies $\E\abs{\mathcal G(\mathbf u)}^2>0$.
\item The form~$\mathcal G$ is $\mathsf K_{\mathcal D_-}$-invariant and holomorphic of the scalar weight $(0,3m)$. Its constant terms along proper parabolic subgroups over~$F$ vanish. For every $\gamma\ge0$, the function $\abs{\mathcal G}(\lambda^{\rm c}_H)^{-\gamma}$ is bounded.
\item The supremum $S_{\mathcal G}=\sup\abs{\mathcal G}$ lies in $(0,\infty)$. There is $\mathfrak u_*\in H(\A_F)$ with $\abs{\mathcal G(\mathfrak u_*)}>S_{\mathcal G}/2$. Every~$\mathfrak u$ with $\abs{\mathcal G(\mathfrak u)}\ge\abs{\mathcal G(\mathfrak u_*)}$ satisfies $\lambda^{\rm c}_H(\mathfrak u)\ge\varrho_1:=(5bx_1)^{-1/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Rallis's inner product identity (Proposition~\ref{prop:prj-rallis}), as $\U(\langle-1\rangle^m)$ is anisotropic and $3m>2m$, the mean square of~$\mathcal G$ is a positive multiple of the product over~$v$ of the integrals of $\inner{\phi_v}{\omega(\mathsf k,1)\phi_v}$ over $\mathsf k\in\U(m)(F_v)$. At a real place $\phi_v$ is invariant (Lemma~\ref{lem:sep-weights}), and the integral is $\vol(\U(m))\,\E\abs{\det(Z_{--})^{2m}}^2>0$. At a finite place it is $L_v(m+\frac12,\chi_v)/d_v(m,\chi_v)$, by the formula for unramified local integrals~\cite{GanQiuTakeda2014} and Lemma~\ref{lem:tr-unramified}. The product of these factors converges to a nonzero number, as $L_v$ has inverse roots of modulus at most $q_w^{-(m+2)/2}$ and the zeta factors of $d_v(m,\chi_v)$ have the arguments $2m+1,\dots,3m$, all greater than one.

(2) Lemmas~\ref{lem:sep-weights} and~\ref{lem:sep-highest} give the weight and the holomorphy, the source being definite. Consider the stabilizer of an isotropic subspace~$X$ of dimension $n_X\ge1$, and an isotropic subspace~$X'$ in duality with~$X$. In the mixed model, the center of the unipotent radical acts on $\phi(\xi,\cdot)$, $\xi\in\Hom(\langle-1\rangle^m,X')$, by the character paired with~$\xi^*\xi$. As $\langle-1\rangle^m$ is definite, the mean of the kernel at a Haar-distributed point of the compact quotient of the center keeps only the term $\xi=0$ (Proposition~\ref{prop:dict-gram}(1), \cite[\S4.1]{Tate1967}). The integral of this term equals its mean under a Haar-distributed rotation of~$\U(m)$ at a real place. This rotation acts by $(\det)^{2m}$ times types $(\det V)^{2m}\otimes S_\eta V\otimes(S_{\eta'}V)^*$, $V=\C^m$, for partitions $\eta,\eta'$ with at most $m-n_X$ nonzero parts in~$\eta'$~\cite[\S6.1]{FultonHarris1991}. None of these types has invariants, as $\eta'_m=0<2m+\eta_m$, so this mean (Lemma~\ref{lem:gau-uniform}(2)) and the constant term vanish. The bound is the rapid decrease on Siegel sets~\cite{BorelJacquet1979}.

(3) Let $\lambda^{\rm c}_H(\mathfrak u)<\varrho_1$ and $\epsilon_0=\pm\sqrt{-d}$. Then $\sum_\tau s_\tau<1/(5b)$, as $\sqrt d\le x_1$, so $\lambda\mapsto\mathcal G(n_\infty(\lambda)\mathfrak u)$ has period~$1$ (Lemma~\ref{lem:sep-large-value}(2)). After conjugation by a rotation, $\mathfrak u_\tau^{-1}n_\infty(z)\mathfrak u_\tau$ is the product of an element of $\U(2m,m)$ and an upper triangular matrix for the order with the positive vectors first. The diagonal entries of this matrix are $(1+s_\tau\im z)^{1/2}$ at one positive basis vector, its inverse at one negative basis vector, and~$1$ elsewhere. So holomorphy of weight $(0,3m)$ extends this function to $\{\im z>-1\}$, bounded by $S_{\mathcal G}\prod_\tau(1+s_\tau\im z)^{-3m/2}\le eS_{\mathcal G}$ ($3m\le5b$) and tending to~$0$ at~$i\infty$. Lemma~\ref{lem:sep-large-value}(1) gives $\abs{\mathcal G(\mathfrak u)}\le e^{1-2\pi}S_{\mathcal G}<S_{\mathcal G}/2$.
\end{proof}

We fix~$\mathfrak u_*$.

\begin{definition}[Theta lifts of the auxiliary cusp form]\label{def:sep-lifts}
For a triple $i=(U,c,J)$, $\mathfrak g\in\U(\mathcal Z_j)(\A_F)$ and a Haar-distributed point~$\mathbf u$ of~$[H]$, put $\mathcal G_i(\mathfrak g)=\vol([H])\,\E[\mathcal G(\mathbf u)\,\theta_i(\mathbf u,(\mathfrak g,1,c))]$. Here $(\mathfrak g,1,c)$ acts by~$\mathfrak g$ on~$\mathcal Z_j$, trivially on the added summands and by the representative of~$c$ on~$I_{n_{\rm fl}}$. The kernel~$\theta_i$, a finite sum of expectations over lifted endpoints of Brownian bridges on tori~\eqref{eq:row-winding}, is the theta kernel of $(\mathcal D_-,\mathcal Z_j^{\rm pad}\perp I_{n_{\rm fl}})$ with $\upsilon_{\U(1)}^m$, $\chi_{{\rm car},j}$ and~$1$ attached to the three spaces. Its datum is $\ind(Y)\psi'_w(\tr(\bar YU_w))\ind_{\mathsf e}(Y')$ at $w\in\Sigma_{01}$, the vacuum vector at the other finite places, and at the real places the Gaussian times $\mathsf P^{\rm line}_j\prod_{\tau,\nu}\det(\tau(Y_c)X'_\tau)_{J_{\tau,\nu},+}$. In the datum at~$w$, $Y$ and~$Y'$ are the components in $\Hom(\mathcal D_-,\mathcal Z_j^{\rm pad})$ and $\Hom(\mathcal D_-,I_{n_{\rm fl}})$, $\bar Y$ is the reduction modulo~$w^2$, $\ind$ is the indicator of the integral matrices, and $\ind_{\mathsf e}$ is that of the matrices congruent modulo~$w^2$ to the inclusion~$\mathsf e$ of~$\mathcal D_-$ into the first $3m$ coordinates. At the real places, the minors of the holomorphic variables~$X'_\tau$ of $(\mathcal D_-,I_{n_{\rm fl}})$ are taken in the rows~$J_{\tau,\nu}$ and the columns corresponding to the positive vectors of~$\mathcal D_-$.
\end{definition}

The mean converges absolutely by Lemma~\ref{lem:sep-carrier}(2) and the moderate growth of theta kernels (Lemma~\ref{lem:fc-convergence}(1)).

\subsection{Reproduction by a uniform angle and convolution}\label{subsec:sep-reproducing}

In Lemma~\ref{lem:sep-cuspidal}, $\kappa$ is holomorphic for~$\mathsf{pos}$, $(\gamma_\phi)_{\phi\in\R}$ is a one-parameter subgroup of the diagonal torus at the real places with $\gamma_{2\pi}=1$ whose eigenvectors in~$\pi_\kappa$ for the character $\chi_\kappa(\gamma_\phi)$ of~$e_\kappa$ are the multiples of~$e_\kappa$, and $\boldsymbol\phi$ is uniformly distributed on $[0,2\pi)$.

\begin{lemma}[Circle averages and convolution]\label{lem:sep-cuspidal}
\begin{enumerate}
\item If $h$ is holomorphic of weight~$\kappa$, then $\E[\overline{\chi_\kappa(\gamma_{\boldsymbol\phi})}h(\mathfrak g\gamma_{\boldsymbol\phi}y)]=h(\mathfrak g)M_\kappa(y)$, and $\int h(\mathfrak gy)\overline{M_\kappa(y)}\,\dd y=\mathcal N_\kappa h(\mathfrak g)$ if $h(\mathfrak g\,\cdot)M_\kappa$ is integrable.
\item If $\int\abs{M_\kappa}<\infty$ and $\psi$ on $[\U(\mathbb V)]$ is continuous, rapidly decreasing and invariant under an open compact subgroup~$\mathsf K$, then $\mathcal B_\kappa\psi(\mathfrak g)=\int\psi(\mathfrak gy)M_\kappa(y)\,\dd y$ is a smooth, $K_\infty$-finite, square-integrable, $\mathsf K$-invariant cusp form, $\mathcal B_\kappa^2\psi=\mathcal N_\kappa\mathcal B_\kappa\psi$, and $\inner{\psi}{\mathcal B_\kappa f}=\inner{\mathcal B_\kappa\psi}{f}$ for bounded~$f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{lem:gau-uniform}(2) for the circle, the mean of $\overline{\chi_\kappa(\gamma_{\boldsymbol\phi})}\pi_\kappa(\gamma_{\boldsymbol\phi})$ is the orthogonal projection onto~$\C e_\kappa$. Apply~$l_{\mathfrak g}$, then integrate against~$\overline{M_\kappa}$ with $y\mapsto\gamma_\phi y$. (2) Schur orthogonality, in the form $M_\kappa*M_\kappa=\mathcal N_\kappa M_\kappa$, gives $\mathcal B_\kappa^2=\mathcal N_\kappa\mathcal B_\kappa$, and $M_\kappa(y^{-1})=\overline{M_\kappa(y)}$ gives the adjointness. The constant terms of $\mathcal B_\kappa\psi$ are integrals of~$M_\kappa$ over cosets of real points of unipotent radicals, which vanish~\cite{HarishChandra1966}, and the other properties are immediate.
\end{proof}

Write $\kappa_{\rm fl}=(-d_0,n_{\rm fl})$ and $\kappa_{\rm c}=(-(n^-_\tau+m),0)_\tau$, which are scalar weights of~$H_\infty$. For $\mathfrak u\in H_\infty$ and $y\in\U(\mathcal Z_j)_\infty$ put
\begin{equation*}
 \mathsf k_j(\mathfrak u,y)=\E\bigl[\overline{\mathsf P^{\rm line}_j(Z)}\,(\omega(\mathfrak u,y^{\rm pad})\mathsf P^{\rm line}_j)(Z)\bigr]=\inner{\mathsf P^{\rm line}_j}{\omega(\mathfrak u,y^{\rm pad})\mathsf P^{\rm line}_j}\,,
\end{equation*}
a Gaussian second moment in the Fock model~$\omega$ of $(\mathcal D_-,\mathcal Z_j^{\rm pad})$ with $\upsilon_{\U(1)}^m$ and~$\chi_{{\rm car},j}$ attached. Here $Z$ is a standard Gaussian vector in the Fock variables, and $y^{\rm pad}$ acts trivially on the added summands.

\begin{lemma}[Moments of extremal coefficients]\label{lem:sep-moment}
\begin{enumerate}
\item The integral of $\norm{\mathfrak u}_{\max}^{6n_*}\abs{M_{\kappa_{\rm fl}}(\mathfrak u)}$ over~$H_\infty$ is at most $(5b)^{7n_*}\mathcal N_{\kappa_{\rm c}}$, and $0<\mathcal N_{\kappa_{\rm c}}<\infty$.
\item If $\kappa,\kappa'$ are weights of $\U(\mathcal Z_j)_\infty$, dominant on each sign block for an order~$\mathsf{pos}$ with the positive vectors first, with entries of absolute value at most~$5b$ and every positive entry plus $300n_*$ at most every negative entry, then $0<\mathcal N_\kappa<\infty$ and $\int\norm{y}_{\max}^{6n_*}\abs{M_{\kappa'}(y)}\,\dd y\le(5b)^{7n_*}\mathcal N_\kappa$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the ball model $y=h(z)\mathsf k$, with $h(z)$ the positive definite element of ball coordinate~$z$, Haar measure is a constant times $\prod_\tau\det(I-z_\tau z_\tau^*)^{-p_+-p_-}\dd z\,\dd\mathsf k$. So integrals are $c_{\mathcal V}$ times means of the integrand times the density at a uniform point $(\mathbf z,\boldsymbol{\mathsf k})$ of the product~$\mathcal V$ of matrix balls and compact groups. This is the formula~\cite[Theorem~6]{MITIntegration} for the maximal compact subgroup. At each~$\tau$ the ball coordinate identifies $\U(p_+,p_-)/(\U(p_+)\times\U(p_-))$ with the matrix ball $\{I-z^*z>0\}$, on which $y$ acts by $w=(y_{-+}+y_{--}z)B^{-1}$, where $B=y_{++}+y_{+-}z$. With $A=y_{--}-wy_{+-}$ one has $\dd w=A\,\dd z\,B^{-1}$, $I-w^*w=(B^*)^{-1}(I-z^*z)B^{-1}$ and $I-ww^*=A(I-zz^*)A^*$. So the real Jacobian $\abs{\det A}^{2p_+}\abs{\det B}^{-2p_-}$ is $(\det(I-ww^*)/\det(I-zz^*))^{p_++p_-}$, and $\det(I-zz^*)^{-p_+-p_-}\dd z$ is invariant. Moreover, $\norm{y_\tau}_{\op}\le2\det(I-z_\tau z_\tau^*)^{-1/2}$ and $\abs{M_\kappa}\le1$.

(1) By~\eqref{eq:sep-scalar}, the integrand times the density is at most $2^{6n_*}$ times powers of the $\det(I-z_\tau z_\tau^*)$ with exponents $(d_0+n_{\rm fl}-6n_*)/2-3m\ge0$, as $d_0\ge300n_*$. So the left-hand side is at most $2^{6n_*}c_{\mathcal V}$. The integrand of~$\mathcal N_{\kappa_{\rm c}}$ times the density has the exponents $n^-_\tau-2m\ge0$, so $\mathcal N_{\kappa_{\rm c}}\le c_{\mathcal V}$, and it is at least $e^{-n_Fm}$ if all $\norm{\mathbf z_\tau}_{\op}\le(10b)^{-1/2}$, an event of probability $(10b)^{-2n_Fm^2}$ (dilation). Hence $\mathcal N_{\kappa_{\rm c}}>0$ and $2^{6n_*}c_{\mathcal V}\le2^{6n_*}e^{n_Fm}(10b)^{2n_Fm^2}\mathcal N_{\kappa_{\rm c}}\le(5b)^{7n_*}\mathcal N_{\kappa_{\rm c}}$, as $2n_Fm^2\le n_*$.

(2) Splitting off scalar weights $(0,c_\tau)$, $c_\tau\le300n_*-r$, leaves holomorphic weights, so $\abs{M_{\kappa'}}\le\prod_\tau\det(I-z_\tau z_\tau^*)^{c_\tau/2}$. With $c_\tau=6n_*+2r$ where $\norm y_{\max}$ is attained and~$2r$ elsewhere, the left-hand side is at most $2^{6n_*}c_{\mathcal V}$, and $\mathcal N_\kappa\le c_{\mathcal V}$. For the lower bound put $\delta=(200(15b)^5)^{-1}$, and suppose that $\norm{\mathbf z_\tau}_{\op}\le\delta/8$ and $\norm{\boldsymbol{\mathsf k}_\tau-1}_{\op}\le\delta/4$ for all~$\tau$. The eigenvalues of $h(\mathbf z_\tau)$ other than~$1$ are $e^{\pm\alpha}$ with $\tanh\alpha\le\delta/8$, so $\norm{h(\mathbf z_\tau)-1}_{\op}\le\delta/4$ and $\norm{y_\tau-1}_{\op}\le\delta/2$. Each leading principal minor of~$y_\tau$, of order $q\le r$, is the determinant of~$1$ plus a matrix of operator norm at most $\delta/2$, whose eigenvalues~$\mu$ satisfy $\abs{\log\abs{1+\mu}}\le\delta$, so its modulus has a logarithm of absolute value at most $q\delta$. The exponents of these minors in~$M_\kappa$ have absolute value at most $10b$, so $\abs{\log\abs{M_\kappa(y)}}\le10n_Fr^2b\delta<\log2$, as $n_Fr^2\le r^5\le b$ (Lemma~\ref{lem:sizes}(1)--(3)). Hence $\abs{M_\kappa}\ge\frac12$ on this event. Its probability is at least $(\delta/(16re^2))^{2n_Fr^2}$, by dilation for the~$\mathbf z_\tau$ and because $\boldsymbol{\mathsf k}_\tau$ is the unitary polar factor of a standard Gaussian matrix (left invariance). This factor is within~$\delta/4$ of~$1$ when the entries of the Gaussian matrix minus those of~$1$ have modulus at most $\delta/(16r)$, each with probability at least $(\delta/(16r))^2e^{-4}$: the Gaussian matrix is then within $\delta/16$ of~$1$, and its polar factor within twice that distance. So $\mathcal N_\kappa\ge\frac14c_{\mathcal V}(\delta/(16re^2))^{2n_Fr^2}$, and $4\cdot2^{6n_*}(16re^2/\delta)^{2n_Fr^2}<(5b)^{7n_*}$.
\end{proof}

\begin{lemma}[The archimedean kernel]\label{lem:sep-kernel}
The integral $\mathcal K_0(y)=\int_{H_\infty}\mathcal G(\mathfrak u_*\mathfrak u)\,\mathsf k_j(\mathfrak u,y)\,M_{\kappa_{\rm fl}}(\mathfrak u)\,\dd\mathfrak u$ converges absolutely, $\mathcal K_0(1)=\mathcal G(\mathfrak u_*)\norm{\mathsf P^{\rm line}_j}^2\mathcal N_{\kappa_{\rm c}}\ne0$, and $\sup_y\abs{\mathcal K_0(y)}\le2(5b)^{7n_*}\abs{\mathcal K_0(1)}$.
\end{lemma}

\begin{proof}
Convergence, and the bound given $\mathcal K_0(1)$, follow from $\abs{\mathsf k_j}\le\norm{\mathsf P^{\rm line}_j}^2$, $\abs{\mathcal G}<2\abs{\mathcal G(\mathfrak u_*)}$ and Lemma~\ref{lem:sep-moment}(1). By Lemma~\ref{lem:sep-weights}, $\mathsf P^{\rm line}_j$ has the weight $(d_0,-3m-n_{\rm fl})$. So $\mathsf k_j(\cdot,1)M_{\kappa_{\rm fl}}M_{(0,3m)}$ is bi-invariant, and it is determined by its values at the real boosts~$a_\alpha$ in the planes of the pairs $e^\pm_\nu$ of basis vectors of~$\mathcal D_-$. Such a boost maps positions (real parts of the matrix-entry coordinates, the variables of the Schr\"odinger model) to positions. On the positions of the entries $(e^\pm_\nu,e')$, for a basis vector~$e'$ of~$\mathcal Z_j^{\rm pad}$, it acts by the hyperbolic rotation~$A_\alpha$. Let $\zeta$ be the variable of one of these entries, with the Fock factor of the other entry in its vacuum vector, and let $W$ be a standard Gaussian vector of~$\R^2$. By the Bargmann transform (Section~\ref{subsec:row-kernel}),
\begin{equation*}
 \inner{e^{s\zeta}}{\omega(a_\alpha)e^{t\zeta}}=\E\bigl[e^{-(\abs{A_\alpha W}^2-\abs W^2)/4+\bar sW_1+t(A_\alpha W)_1-(\bar s^2+t^2)/2}\bigr]=e^{\bar st/\cosh\alpha}/\cosh\alpha\,,
\end{equation*}
as $\det\frac12(I+A_\alpha^2)=\cosh^2\alpha$. So $\omega(a_\alpha)\zeta^d$ is $(\cosh\alpha)^{-1-d}\zeta^d$ plus a vector orthogonal to the polynomials whose Fock factor for the other entry remains in its vacuum vector. For each~$e'$, $\mathsf P^{\rm line}_j$ involves only the variable of the sign of~$e'$, and its total degree in the variables of the~$e^\pm_\nu$ is $n^+_\tau+n^-_\tau$. Hence
\begin{equation*}\label{eq:sep-boost}
 \inner{\mathsf P^{\rm line}_j}{\omega(a_\alpha)\mathsf P^{\rm line}_j}=\norm{\mathsf P^{\rm line}_j}^2\prod_{\tau,\nu}(\cosh\alpha_{\tau,\nu})^{-(r+3m+n^+_\tau+n^-_\tau)}
\end{equation*}
and, by~\eqref{eq:sep-scalar}, $\mathsf k_j(\cdot,1)M_{\kappa_{\rm fl}}M_{(0,3m)}=\norm{\mathsf P^{\rm line}_j}^2\abs{M_{\kappa_{\rm c}}}^2$, as $(r+3m)+n^+_\tau+n^-_\tau+d_0+n_{\rm fl}+3m=2(n^-_\tau+m)$. We average $\mathfrak u\mapsto\gamma_\phi\mathfrak u$, with $\gamma_\phi=\diag(I_{2m},e^{i\phi}I_m)$, over a uniformly distributed angle inside the integral, which Fubini's theorem allows as $n^-_\tau\ge7m/2$. Then Lemma~\ref{lem:sep-cuspidal}(1) for~$\mathcal G$ gives $\mathcal K_0(1)=\mathcal G(\mathfrak u_*)\norm{\mathsf P^{\rm line}_j}^2\mathcal N_{\kappa_{\rm c}}$, which is nonzero by Lemmas~\ref{lem:sep-line}, \ref{lem:sep-moment}(1) and~\ref{lem:sep-carrier}(3).
\end{proof}

\begin{lemma}[Injectivity of theta lifts]\label{lem:sep-injective}
Let $\mathbb V_1$ be $\mathcal Z_j$ or~$\mathcal D_-$, $\mathbb V_2$ definite with $\dim\mathbb V_2>2\dim\mathbb V_1$, $\kappa$ holomorphic for an order~$\mathsf{pos}$ with $\int\abs{M_\kappa}<\infty$, and $\varphi=\bigotimes_v\varphi_v$ a Schwartz function for the pair equal at $w\in\Sigma_{01}$ to the indicator of the integral matrices congruent modulo~$w^2$ to a fixed matrix of rank $\dim\mathbb V_1$ modulo~$w$, to the vacuum vector at the other finite places, and with $\inner{\varphi_\infty}{\omega(y,1)\varphi_\infty}=c_\infty M_\kappa(y)$, $c_\infty>0$. If $\psi$ on $[\U(\mathbb V_1)]$ is continuous, rapidly decreasing and $\mathsf K(\bar\pi_{01}^2)$-invariant with $I_\varphi\psi=0$, then $\mathcal B_\kappa\psi=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sep-cuspidal}(2) and the finite dimensionality of the spaces of cusp forms~\cite{BorelJacquet1979}, $f=\mathcal B_\kappa\psi$ is a finite sum of isotypic cusp forms~$f_\Pi$ with $\mathcal B_\kappa f_\Pi=\mathcal N_\kappa f_\Pi$. By Rallis's inner product identity (Proposition~\ref{prop:prj-rallis}), the mixed second moment of $I_\varphi f'$ and $I_\varphi f_\Pi$ at a Haar-distributed point is $C\inner{f'}{R_\varphi f_\Pi}$ with $C>0$, where $R_\varphi$ is the product of the local convolutions with $\inner{\varphi_v}{\omega(u,1)\varphi_v}$. Each of these convolutions acts on~$f_\Pi$ by a nonzero scalar. At $w\in\Sigma_{01}$ the coefficient is a positive multiple of the indicator of the elements congruent to~$1$ modulo~$w^2$, as two points of the support share a unit minor. So the convolution is a positive multiple of the mean at a Haar-distributed point of that group, the projection onto its fixed vectors (Lemma~\ref{lem:gau-uniform}(2)). At the real places it is $c_\infty\mathcal N_\kappa$. At the other places, let $Z_v(\Pi_v)$ be the unramified local integral recalled at the beginning of the section, for~$\Pi_v$, and let $Z^0_v(s)$ be its formula for the trivial representation, with~$s$ in place of~$s_0$. It is a power series in~$q_v^{-s}$ with nonnegative coefficients, analytic for $s>s_0-\frac12$, hence absolutely convergent at~$s_0$ (Pringsheim). So the vacuum coefficient~$c^\circ_v\ge0$, which is one on~$\mathsf K_v$, is $Z^0_v(s_0)$ times the density of a law. For~$\mathbf u_v$ of that law, the same formula gives $Z_v(\Pi_v)=Z^0_v(s_0)\E[\omega_{\Pi_v}(\mathbf u_v)]=L_v(s_0+\frac12,\Pi_v\times\chi_v)/d_v(s_0,\chi_v)$, where the unit spherical coefficient~$\omega_{\Pi_v}$ has modulus at most one and equals one on~$\mathsf K_v$. Thus $\abs{Z_v(\Pi_v)-1}\le Z^0_v(s_0)\Prob(\mathbf u_v\notin\mathsf K_v)=Z^0_v(s_0)-1$. As $Z^0_v(s_0)$ has inverse roots of modulus at most $q_w^{-3/2}$ ($\dim\mathbb V_2>2\dim\mathbb V_1$), the product $\prod_vZ_v(\Pi_v)$ converges to a nonzero number. Hence $R_\varphi f_\Pi=c_\Pi f_\Pi$, with $c_\Pi>0$ as second moments are positive ($f'=f_\Pi$). Finally, $f'=\psi$ gives, by $I_\varphi\psi=0$ and Lemma~\ref{lem:sep-cuspidal}(2), $0=\sum_\Pi c_\Pi\inner{\psi}{f_\Pi}=\sum_\Pi c_\Pi\mathcal N_\kappa^{-1}\norm{f_\Pi}^2$.
\end{proof}

For a class~$c$ of $\U(I_{n_{\rm fl}})$ and~$J$ as in Definition~\ref{def:sep-table}(1), let $\theta^{\rm fl}_{c,J}$ be the theta kernel on~$[H]$ at~$c$ of $(\mathcal D_-,I_{n_{\rm fl}})$ with $\upsilon_{\U(1)}^m$ and~$1$ attached. Its datum is $\ind_{\mathsf e}$ of Definition~\ref{def:sep-lifts} at $w\in\Sigma_{01}$, the vacuum vector at the other finite places and the Gaussian times $\prod_{\tau,\nu}\det(\tau(Y_c)X'_\tau)_{J_{\tau,\nu},+}$ at the real places. The periods of a function~$\psi$ on~$[H]$ against these kernels are $\vol([H])\,\E[\psi(\mathbf u)\theta^{\rm fl}_{c,J}(\mathbf u)]$, where $\mathbf u$ is a Haar-distributed point of~$[H]$.

\begin{proposition}[Reproduction by periods against theta kernels]\label{prop:sep-reproducing}
There are numbers $a_{c,J}$, depending only on~$\mathfrak u_*$ and these data, such that every continuous rapidly decreasing $\mathsf K(\bar\pi_{01}^2)$-invariant~$\psi$ on~$[H]$ satisfies
\begin{equation}\label{eq:sep-reproducing}
 \int_{H_\infty}\psi(\mathfrak u_*\mathfrak u)\,M_{\kappa_{\rm fl}}(\mathfrak u)\,\dd\mathfrak u=\vol([H])\sum_{c,J}a_{c,J}\,\E\bigl[\psi(\mathbf u)\,\theta^{\rm fl}_{c,J}(\mathbf u)\bigr]\,.
\end{equation}
\end{proposition}

\begin{proof}
Let $I^{\rm fl}$ be the theta lift to~$\U(I_{n_{\rm fl}})$ with the finite data above and, at the real places, the Gaussian times $\phi_0=\prod_\tau\det(X'_\tau)_{J_0,+}^{d_0}$, where $J_0$ is a fixed set of $2m$ rows. Lemmas~\ref{lem:sep-weights} and~\ref{lem:sep-highest} give $\inner{\phi_0}{\omega(\mathfrak u)\phi_0}=\norm{\phi_0}^2M_{\kappa_{\rm fl}}(\mathfrak u)$, the target being definite, and this coefficient is integrable by Lemma~\ref{lem:sep-moment}(1). For a rotation $\mathsf k\in\U(I_{n_{\rm fl}})(F\otimes_\Q\R)$, expanding the rows of $\mathsf k_\tau X'_\tau$ in those of $\tau(Y_c)X'_\tau$ writes $\omega(\mathsf k)\phi_0$ through the polynomials of the~$\theta^{\rm fl}_{c,J}$. So, by rational invariance and the finiteness of the classes, $I^{\rm fl}\psi=0$ when the periods of~$\psi$ against the~$\theta^{\rm fl}_{c,J}$ vanish. Then $\mathcal B_{\kappa_{\rm fl}}\psi(\mathfrak u_*)=0$ by Lemma~\ref{lem:sep-injective} ($n_{\rm fl}=6m+1>2\cdot3m$, full-rank datum). Hence the left-hand side of~\eqref{eq:sep-reproducing}, which is $\mathcal B_{\kappa_{\rm fl}}\psi(\mathfrak u_*)$, is a combination of these periods.
\end{proof}

\subsection{Approximation at points without short vectors}\label{subsec:sep-approx}

\begin{lemma}[Finite Fourier inversion]\label{lem:sep-fourier}
Let $R$ be a finite commutative ring, $\psi_R$ a character of $(R,+)$ whose kernel contains no nonzero ideal, and $\mathbf U$ uniformly distributed on $\mathrm{Mat}_{n'\times n}(R)$. For $Y,Y_0\in\mathrm{Mat}_{n\times n'}(R)$,
\begin{equation*}\label{eq:sep-fourier}
 \ind_{Y_0}(Y)=\E\bigl[\psi_R\bigl(\tr((Y-Y_0)\mathbf U)\bigr)\bigr]\,.
\end{equation*}
The character~$\psi'$ of~$R_0$ has this property.
\end{lemma}

\begin{proof}
For $Y\ne Y_0$ the character $U\mapsto\psi_R(\tr((Y-Y_0)U))$ is nontrivial, as $yR\not\subseteq\ker\psi_R$ for an entry $y\ne0$ of $Y-Y_0$, so its mean vanishes (Lemma~\ref{lem:dict-phase}(1)). A nonzero ideal of~$R_0$ contains the elements supported at one $w\in\Sigma_{01}$ with component in $w\calO_{E_w}/(w^2)$. On them $\psi'$ is $\psi_{E,w}$ on $w^{-1}\varpi_E^{-1}\calO_{E_w}$, which is nontrivial, as the annihilator of~$\psi_{E,w}$ is the inverse different.
\end{proof}

\begin{lemma}[Lattice packing]\label{lem:sep-packing}
\begin{enumerate}
\item If $L\subset\R^n$ and $L'\subset\R^{n'}$ are lattices and $T_0$ is linear of rank $n_0\ge1$ with $T_0L\subseteq L'$, then $\norm{T_0}_{\HS}\ge\lambda_1(L')\lambda_1(L^\vee)/\sqrt{n_0}$, with $\lambda_1$ the first successive minimum and $L^\vee$ the dual lattice.
\item If $\mathcal F\subset\R^n$ is closed under differences and its nonzero points have length at least~$\varrho>0$, then $\sum_{z\in\mathcal F\setminus0}\abs z^{-2Q}\le5^n\varrho^{-2Q}/(1-2^{n-2Q})$ for $2Q>n$.
\item Let $\Lambda$ be an $\calO_E$-lattice in a diagonal space with sign matrix~$S$, self-dual at every finite place, and~$\mathfrak u$ a point of its unitary group. The dual of~$\Lambda$ for $\inner{x}{x'}_{\mathfrak u}=\sum_\tau\re\inner{\mathfrak u_\tau^{-1}x}{\mathfrak u_\tau^{-1}x'}$ has first successive minimum at least $2\lambda^{\rm c}(\mathfrak u)/(N_1d)$ if $\Lambda$ is $\mathfrak u_f$ times the standard lattice, and at least $2/(N_1d)$ in the identity frame of a definite space.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A lattice of rank~$n_0$ and minimum~$\lambda$ has covolume at least $(\lambda/\sqrt{n_0})^{n_0}$, as a cube of side $\lambda/\sqrt{n_0}$ has Haar probability at most one in its torus. The product of the nonzero singular values of~$T_0$ is $\covol(T_0L)\covol(L^\vee\cap(\ker T_0)^\perp)$, and the AM-GM inequality concludes. (2) Disjoint balls of radius $\varrho/2$ about the points of length below $2^{\nu+1}\varrho$, of probabilities at least $(5\cdot2^\nu)^{-n}$ under the uniform law of the ball of radius $(2^{\nu+1}+\frac12)\varrho$, number at most $5^n2^{\nu n}$. Sum over these shells. (3) For the involution $\sigma=\mathfrak uS\mathfrak u^{-1}$ we have $\mathrm{Tr}_{E/\Q}((\sigma x,x'))=2\inner{x}{x'}_{\mathfrak u}$. So the dual is $\sigma(2\mathfrak D_E^{-1}\Lambda)$, of minimum at least $2\lambda_1(\Lambda)/(N_1d)$, as $N_1d\in\mathfrak D_E$~\eqref{eq:dat-different}. When $\Lambda$ is $\mathfrak u_f$ times the standard lattice, $\lambda_1(\Lambda)\ge\lambda^{\rm c}(\mathfrak u)$ by the definition of~$\lambda^{\rm c}$. In the identity frame of a definite space, $S=I$ and $\lambda_1(\Lambda)\ge1$.
\end{proof}

Put $\varrho_0=(5b^{24})^{-1/2}$, $Q_0=2n_*$ and $\varrho_*=b^7x$.

\begin{lemma}[Approximation by a theta kernel on the enlarged space]\label{lem:sep-padded}
Let $\mathfrak g\in\U(\mathcal Z_j)(\A_F)$ with $\lambda^{\rm c}(\mathfrak g)\ge\varrho_0$. There is a finite Schwartz function~$\Psi_{\mathfrak g}$ for $(\mathcal D_-,\mathcal Z_j^{\rm pad})$, invariant under $\mathsf K(\bar\pi_{01}^2)$ on~$\U(\mathcal D_-)$, such that the theta kernel $\theta_{\mathfrak g}$ of that pair with $\upsilon_{\U(1)}^m$ and~$\chi_{{\rm car},j}$ attached, finite datum~$\Psi_{\mathfrak g}$ and the Gaussian times $\mathsf P^{\rm line}_j$ satisfies, for all $\mathfrak u\in H_\infty$ and $y\in\U(\mathcal Z_j)_\infty$,
\begin{equation}\label{eq:sep-padded}
 \bigl\lvert\theta_{\mathfrak g}\bigl(\mathfrak u_*\mathfrak u,(\mathfrak gy,1)\bigr)-\mathsf k_j(\mathfrak u,y)\bigr\rvert\le\delta_*\norm{\mathsf P^{\rm line}_j}^2\norm{\mathfrak u}_{\max}^{6n_*}\norm{y}_{\max}^{6n_*}\,,
\end{equation}
where $\delta_*=(100(\deg\mathsf P^{\rm line}_j+2Q_0)/\varrho_*^2)^{Q_0}\le b^{-24n_*}$.
\end{lemma}

\begin{proof}
Let $\theta_U$ be the kernel with the Gaussian times $\mathsf P^{\rm line}_j$ and the datum $\phi_U(Y)=\ind(Y)\psi'_w(\tr(\bar YU_w))$ at $w\in\Sigma_{01}$, the vacuum vector elsewhere. Put $\Psi_{\mathfrak g}=\E[\overline{\theta_{\mathbf U}(\mathfrak u_*,(\mathfrak g,1))}\,\phi_{\mathbf U}]$ for $\mathbf U$ uniformly distributed on $\mathrm{Mat}_{3m\times(r+3m)}(R_0)$. Then $\theta_{\mathfrak g}$ is the mean over~$\mathbf U$ of a theta value at the base points times one at the translated points. Poisson summation for such a product of winding sums (for Gaussians, the equality of the two sums~\eqref{eq:torus-kernel} for the transition density on a torus) gives a sum over the rational points~$z$ of the phase space of the correlations $\inner{\phi}{U(z)\phi'}$ under the Heisenberg translations~\eqref{eq:nor-heisenberg}.

The mean over~$\mathbf U$ and the finite data restrict the shifts~$z$. At $w\in\Sigma_{01}$, in the model on matrices of the component at~$w$, let $a$ be the component of~$z$ at~$w$ in the frames moved by~$\mathfrak u_*$ and~$\mathfrak g$. The modulations multiply the correlation by $\psi'_w(\tr(\bar a\mathbf U_w))$, whose mean over~$\mathbf U$ is the indicator of $a\equiv0$ modulo~$w^2$ (Lemma~\ref{lem:sep-fourier}). Elsewhere the vacuum vector and the indicators of integral matrices make the positions of~$z$ integral and its momenta integral up to the inverse different. So the shifts with nonzero coefficients are divisible by~$\bar\pi_{01}^2$, and $N_1d\in\mathfrak D_E$~\eqref{eq:dat-different} clears their denominators. The zero shift gives $\mathsf k_j(\mathfrak u,y)$. The other shifts have coefficients of modulus at most one, and their components at the real places are nonzero maps between the lattice in~$\mathcal D_-$ moved by~$\mathfrak u_*$ and the lattice in~$\mathcal Z_j^{\rm pad}$ moved by~$\mathfrak g$. These lattices have first minima at least~$\varrho_1$ (Lemma~\ref{lem:sep-carrier}(3)) and~$\varrho_0$. Divided by $\bar\pi_{01}^2$ and multiplied by $N_1d$, such a map sends the first lattice into the second, and it has rank at most $6n_Fm$. As $\abs{\tau(\bar\pi_{01})}^2=p_0p_1$ at every~$\tau$, Lemma~\ref{lem:sep-packing}(1),~(3) shows that the shift has length at least $p_0p_1\varrho_0\varrho_1x^{-O(1)}$, where $x^{-O(1)}$ accounts for $(N_1d)^2$ and $\sqrt{6n_Fm}$ (Lemma~\ref{lem:sizes}(2),~(3)). As $p_0p_1\ge b^{20}$ (Lemma~\ref{lem:sizes}(5)) and $\varrho_0\varrho_1=b^{-25/2}/(5\sqrt{x_1})$, this length is at least $b^{15/2}x^{-O(1)}/(5\sqrt{x_1})$. It is at least $\varrho_*=b^7x$, as the ratio $b^{1/2}x^{-O(1)}/(5\sqrt{x_1})$ of the two bounds exceeds one by Lemma~\ref{lem:sizes}(1), in the form $x^{A_0}x_1^{A_0}\le b^{\eta_0}$ with $\eta_0<\frac12$.

In the Fock model $\inner{\Phi}{U(z)\Phi'}=\E[\overline{\Phi(Z)}\Phi'(Z-z)e^{\inner zZ-\abs z^2/2}]$, and Gaussian integration by parts makes $Z_{\nu}$ and~$\partial_{\nu}$ adjoint, of norm at most $\sqrt{s+1}$ in degree~$s$. For $X_{\nu}=Z_{\nu}+\partial_{\nu}$ we have $[X_{\nu},U(z)]=2\re(z_{\nu})U(z)$. We commute the quadrature $X_{z/\abs z}$ in the direction of~$z$ across~$U(z)$ $2Q_0$ times, through $\omega(\mathfrak u,y^{\rm pad})$, which maps it to a quadrature of norm at most $\norm{\mathfrak u}_{\max}\norm y_{\max}$. This gives
\begin{equation*}
 \abs{\inner{\Phi}{U(z)\omega(\mathfrak u,y^{\rm pad})\Phi}}\le\norm{\Phi}^2(4(\deg\Phi+2Q_0))^{Q_0}(\norm{\mathfrak u}_{\max}\norm y_{\max})^{2Q_0}\abs z^{-2Q_0}\,.
\end{equation*}
The shifts lie in a lattice of real dimension $6n_Fm(r+3m)<Q_0$ whose nonzero points have length at least~$\varrho_*$. So $\sum_{z\ne0}\abs z^{-2Q_0}\le(5/\varrho_*)^{2Q_0}$ (Lemma~\ref{lem:sep-packing}(2)), which proves~\eqref{eq:sep-padded}, as $2Q_0\le6n_*$. Finally, $\delta_*\le b^{-12Q_0}$, as $\deg\mathsf P^{\rm line}_j\le10n_Fmb$ gives $100(\deg\mathsf P^{\rm line}_j+2Q_0)\le b^2x^2$.
\end{proof}

\begin{lemma}[Approximation by theta lifts]\label{lem:sep-approx}
Let $\epsilon_*=2(5b)^{7n_*}\delta_*\abs{\mathcal K_0(1)}$. Then $(4(5b)^{7n_*}+1)\epsilon_*<\abs{\mathcal K_0(1)}$, and for every~$\mathfrak g$ with $\lambda^{\rm c}(\mathfrak g)\ge\varrho_0$ there are numbers $c_i(\mathfrak g)$, one for each triple~$i$, with
\begin{equation*}\label{eq:sep-approx}
 \Bigl\lvert\sum_ic_i(\mathfrak g)\,\mathcal G_i(\mathfrak gy)-\mathcal K_0(y)\Bigr\rvert\le\epsilon_*\norm{y}_{\max}^{6n_*}\qquad(y\in\U(\mathcal Z_j)_\infty)\,.
\end{equation*}
\end{lemma}

\begin{proof}
The first claim is $10(5b)^{14n_*}\delta_*<1$, which holds as $\delta_*\le b^{-24n_*}$. Integrating~\eqref{eq:sep-padded} against $\abs{\mathcal G(\mathfrak u_*\mathfrak u)M_{\kappa_{\rm fl}}(\mathfrak u)}$, as in the proof of Lemma~\ref{lem:sep-kernel}, shows that $\int\mathcal G(\mathfrak u_*\mathfrak u)\theta_{\mathfrak g}(\mathfrak u_*\mathfrak u,(\mathfrak gy,1))M_{\kappa_{\rm fl}}(\mathfrak u)\,\dd\mathfrak u$ lies within $\epsilon_*\norm y_{\max}^{6n_*}$ of $\mathcal K_0(y)$. Proposition~\ref{prop:sep-reproducing} for $\psi=\mathcal G\,\theta_{\mathfrak g}(\cdot,(\mathfrak gy,1))$ (Lemma~\ref{lem:sep-carrier}(2) and the moderate growth of theta kernels) writes this integral as a combination of periods against the~$\theta^{\rm fl}_{c,J}$. As $\theta_U\theta^{\rm fl}_{c,J}$ is the kernel~$\theta_i$ of Definition~\ref{def:sep-lifts} for $i=(U,c,J)$, the integral is $\sum_ic_i(\mathfrak g)\mathcal G_i(\mathfrak gy)$ with $c_i(\mathfrak g)=a_{c,J}\abs{R_0}^{-3m(r+3m)}\overline{\theta_U(\mathfrak u_*,(\mathfrak g,1))}$, which is independent of~$y$.
\end{proof}

\subsection{Separation at a Haar-distributed point}\label{subsec:sep-separation}

\begin{proposition}[Separation]\label{prop:sep-separation}
Let $1\le j\le m$ and let $\mathbf x$ be a Haar-distributed point of $[\U(\mathcal Z_j)]$. If $v\in S_j$ satisfies
\begin{equation}\label{eq:sep-separation}
 \E\bigl[\,\overline{v(\mathbf x)\,\mathcal G_i(\mathbf x)}\;\theta^{\rm tab}_j(\xi)(\mathbf x)\bigr]=0\qquad\text{for every triple }i\text{ and every }\xi\in\mathbb T_0\,,
\end{equation}
then $v=0$.
\end{proposition}

\begin{proof}
Suppose $v\ne0$. The bound below shows that $\abs v$ exceeds half its supremum only at points without short vectors. At such points, \eqref{eq:sep-separation} implies~\eqref{eq:sep-vanishing}. A circle average then contradicts Lemma~\ref{lem:sep-approx}.

Let $\mathsf{pos}$ reverse each sign block of the basis of~$\mathcal Z_j$ ($\mathsf{pos}_q=k+j-2-q$ for $q\le k+j-2$, $\mathsf{pos}_q=r+k+j-2-q$ otherwise). By Blattner's formula~\cite{Schmid1975}, $\bar v$ is holomorphic of weight~$\kappa_v$, the lowest $K$-type of the discrete series of parameter $-\mathrm{hc}(\tau)$. By Lemma~\ref{lem:sep-weights} the lifts~$\mathcal G_i$, highest weight vectors for~$\mathsf{pos}$ as the rows of the~$X^+_{\tau,q}$ in~$\mathcal Z_j$ are final segments of the positive block, have the weight $\kappa_v-\kappa_{\rm sm}$, with $\kappa_{\rm sm}$, independent of~$\tau$, the weight of the kernels~$\theta_{\xi,c'}$ before conjugation, which are holomorphic (Lemma~\ref{lem:sep-highest}: definite target, polynomials in the negative variables). Both weights are dominant for~$\mathsf{pos}$ with entries of absolute value at most $w_m(\tau)-r^8+r\le5b$ (Lemma~\ref{lem:sizes}(4),~(6)), and their least negative entry exceeds their largest positive one by $2r^8+r-1$ and by $r^8+(t_r+1)/2-9m-2$, both at least $300n_*=75000n_Fr^3$ as $n_F\le r^3$ (Lemma~\ref{lem:sizes}(2)). Hence Lemma~\ref{lem:sep-moment}(2) applies to $\kappa=\kappa_v$ and $\kappa'=\kappa_{\rm sm}$.

We show that the lifts~$\mathcal G_i$ are holomorphic of weight $\kappa_v-\kappa_{\rm sm}$ in the form needed for the circle average: $\mathcal G_i(\mathfrak gy)=l_{i,\mathfrak g}(\omega(1,y^{\rm pad})e_{\rm car})$ for $y\in\U(\mathcal Z_j)_\infty$, with $l_{i,\mathfrak g}$ continuous for the norm $\norm\cdot_\lambda$ defined in the proof of Lemma~\ref{lem:vol-seesaw} and one vector~$e_{\rm car}$ of the completed Fock model (finite Gaussian second moment) of $(\mathcal D_-,\mathcal Z_j^{\rm pad})$ at the real places, smooth for $\U(\mathcal Z_j)_\infty$, of weight $\kappa_v-\kappa_{\rm sm}$ for its diagonal torus, and killed by its compact raising operators for~$\mathsf{pos}$ and by its lowering operators, all acting through $y\mapsto y^{\rm pad}$.

The kernel~$\theta_i$ is the product of~$\theta^{\rm fl}_{c,J}$ and the kernel~$\theta_U$ of $(\mathcal D_-,\mathcal Z_j^{\rm pad})$ with the data $\ind(Y)\allowbreak\psi'_w(\tr(\bar YU_w))$ at $w\in\Sigma_{01}$, the vacuum vector elsewhere and the Gaussian times~$\mathsf P^{\rm line}_j$, so $\mathcal G_i(\mathfrak g)$ is the theta lift by~$\theta_U$ of $\mathcal G^{\rm fl}_{c,J}=\mathcal G\,\theta^{\rm fl}_{c,J}$ at $(\mathfrak g,1)$. Let $l_{i,\mathfrak g}(\phi)$ be this integral with a real datum~$\phi$ in place of~$\mathsf P^{\rm line}_j$. As $\theta^{\rm fl}_{c,J}$ is holomorphic of weight~$\kappa_{\rm fl}$ (Lemmas~\ref{lem:sep-weights} and~\ref{lem:sep-highest}: definite target, products of maximal minors of holomorphic variables), $\mathcal G^{\rm fl}_{c,J}$ is bounded, rapidly decreasing and holomorphic of the scalar weight $\kappa_{\rm pr}=\kappa_{\rm fl}+(0,3m)=(-d_0,9m+1)$. As $\abs{M_{\kappa_{\rm pr}}(\mathfrak u)}\le\prod_\tau(2/\norm{\mathfrak u_\tau}_{\op})^{d_0}$ by~\eqref{eq:sep-scalar} and $d_0>5r^4+r^2+5$, it is fixed by right convolution with $\mathcal N_{\kappa_{\rm pr}}^{-1}\overline{M_{\kappa_{\rm pr}}}$ (Lemma~\ref{lem:sep-cuspidal}(1)), and this convolution moves onto the real datum, as in the proof of Lemma~\ref{lem:vol-seesaw} and in the proof of Lemma~\ref{lem:fc-convergence}(2), as the projection $\mathsf E'=\mathsf E_{\pi_{\kappa_{\rm pr}}^\vee}$ acting through $\omega(\cdot,1)$ (Section~\ref{subsec:fc-real}). Thus $e_{\rm car}=\mathsf E'\mathsf P^{\rm line}_j$ gives the form above, and it remains to check its properties.

Lemma~\ref{lem:fc-theta-real}(1) applies at each~$\tau$ to the pair $(\mathcal D_-,\mathcal Z_j^{\rm pad})$, of dimensions $3m$ and $3m+r$, and to~$\pi_{\kappa_{\rm pr}}$. By~\eqref{eq:row-splitting} the exponents are $\mathsf a=2m-3m=-m$ and $\mathsf a'=2(m-d_\tau)-(r+3m)$. By Blattner's formula~\cite{Schmid1975}, if $\lambda$ is the Harish-Chandra parameter of~$\pi_{\kappa_{\rm pr}}$, then $2\lambda$ is $15m+3,\dots,17m+1$ with negative signs and $-2d_0-m+1,\dots,-2d_0+3m-1$ with positive ones (steps of two), so the entries of $2\lambda-\mathsf a'$, $2d_\tau+r+16m+3,\dots,2d_\tau+r+18m+1$ and $2n^+_\tau+r+1,\dots,2n^+_\tau+r+4m-1$, all exceed~$r$. Keeping all signs and adding $r$ positive ones gives the signature $(r+2m,m)$ of~$\mathcal Z_j^{\rm pad}$. The matrix coefficients of the chosen highest weight vectors are integrable, $M_{\kappa_{\rm pr}}$ by the bound above and that of the representation~$\pi'$ of the lemma by Lemma~\ref{lem:fc-decay}, as in the proof of Lemma~\ref{lem:fc-theta-real}(2), since for the Harish-Chandra parameter~$\lambda'$ of~$\pi'$ the entries of $2\lambda'-\mathsf a$, namely those of $2\lambda-\mathsf a'$ and $r-1,r-3,\dots,1-r$ with positive signs, are at least $d_0+6m+2$ apart in half-parameters when their signs differ. So the $\pi_{\kappa_{\rm pr}}^\vee$-isotypic part of the completed Fock model is $\pi_{\kappa_{\rm pr}}^\vee\hat\otimes\pi'$.

As the negative-sign entries of~$\pi'$ are its largest, Blattner's formula gives~$\pi'$ the type of highest weight $\Lambda'_\tau=((n^+_\tau)^{2m},0^r;(n^-_\tau-m)^m)$ once, its other types having highest weight~$\Lambda'$ plus nonempty sums of the weights $e_--e_+$. Under the maximal compact subgroup of $\U(\mathcal Z_j^{\rm pad})_\infty$, $\mathsf P^{\rm line}_j$ lies in the type~$\Lambda'$: by Lemma~\ref{lem:sep-weights} the vacuum vector has weight~$0$ on the positive vectors and $-m$ on the negative ones, $\det X^-_\tau$ transforms by the determinant on the negative vectors, and the products of $n^+_\tau$ maximal minors of the $2m$ columns corresponding to the positive vectors of~$\mathcal D_-$ span the irreducible type $((n^+_\tau)^{2m},0^r)$ (Cauchy decomposition~\cite[\S6.1]{FultonHarris1991}). As $\mathsf E'$ commutes with $\U(\mathcal Z_j^{\rm pad})_\infty$, $e_{\rm car}=v_{\pi_{\kappa_{\rm pr}}^\vee}\otimes w'$ with $w'$ in the type~$\Lambda'$ of~$\pi'$, finite under the maximal compact subgroup and hence smooth. The lowering operators of $\U(\mathcal Z_j^{\rm pad})_\infty$, among which are those of $\U(\mathcal Z_j)_\infty$, kill~$w'$: they raise by one the sum of the positive-block entries of a weight, which on~$\pi'$ is at most its value $2mn^+_\tau$ on~$\Lambda'$. With~$\mathsf P^{\rm line}_j$, $e_{\rm car}$ has the weight $\kappa_v-\kappa_{\rm sm}$ and is killed by the compact raising operators for~$\mathsf{pos}$. The lowering operators do not kill $\mathsf P^{\rm line}_j$ itself, as they also act by multiplication by quadratic polynomials, $\mathcal D_-$ being indefinite. The lifts see only its projection~$e_{\rm car}$.

The circle~$\gamma_\phi$ with diagonal entries $e^{i\mathsf{pos}_q\phi}$ satisfies the hypothesis of Lemma~\ref{lem:sep-cuspidal} for~$\kappa_v$, $\mathsf{pos}$ being positive on the negative compact roots and on the weights $e_{q_-}-e_{q_+}$, and $v(\mathfrak g\gamma_\phi)=\overline{\chi_{\kappa_v}(\gamma_\phi)}v(\mathfrak g)$.

By the proof of Proposition~\ref{prop:sep-modules}, $v$ is a bounded cusp form. At~$\mathfrak x$ with $\lambda^{\rm c}(\mathfrak x)<\varrho_0$ the argument of Lemma~\ref{lem:sep-carrier}(3) applies with $\epsilon_0=\pm p_0p_1\sqrt{-d}$, as $\abs{\tau(\epsilon_0)}\le b^{23}$ gives $\sum_\tau s_\tau<1/(5b)$ and $v$ has principal level at the places in~$\Sigma_{01}$, except that $\kappa_v$ is not scalar: the diagonal of the triangular factor of $\mathfrak x_\tau^{-1}n_\infty(z)\mathfrak x_\tau$ for~$\mathsf{pos}$, by the rank-one determinant formula, rises on the positive block and falls back on the negative one, and bounding each entry of~$\kappa_v$ by an extreme entry of its block ($\max_+\kappa_v-\min_-\kappa_v\le-1$, $\max\kappa_v-\min\kappa_v\le10b$) bounds the extension of $\lambda\mapsto\bar v(n_\infty(\lambda)\mathfrak x)$ by $\sup\abs v\prod_\tau(1+s_\tau\im z)^{-1/2}$ for $\im z\ge0$ and by $e^2\sup\abs v$ below, as $-5b\sum_\tau\log(1-s_\tau)\le2$. Lemma~\ref{lem:sep-large-value}(1) gives $\abs{v(\mathfrak x)}\le e^{2-2\pi}\sup\abs v<\sup\abs v/2$. Hence $\abs{v(\mathfrak z_*)}>\sup\abs v/2$ implies $\lambda^{\rm c}(\mathfrak z_*\gamma_\phi)\ge\varrho_0$ for all~$\phi$.

For $\lambda^{\rm c}(\mathfrak x)\ge\varrho_0$ let $\mathcal K_{\mathfrak x}(y)=\sum_ic_i(\mathfrak x)\mathcal G_i(\mathfrak xy)$ (Lemma~\ref{lem:sep-approx}) and $\psi_{\mathfrak x}=v\sum_ic_i(\mathfrak x)\mathcal G_i$. By~\eqref{eq:sep-separation}, $\E[\psi_{\mathfrak x}(\mathbf x)\overline{\theta^{\rm tab}_j(\xi)(\mathbf x)}]=0$ for all~$\xi$. As the $\overline{\xi(c')}$ run through~$\mathbb V^{\rm tab}_j$, stable under $\U(I_l)(F\otimes\R)$, rational invariance and the finite level give $I^{\rm sm}\psi_{\mathfrak x}=0$ for the lift to $\U(I_l)$ with the data of Definition~\ref{def:sep-table}(3) and a fixed nonzero real $\Phi\in\mathbb V^{\rm tab}_j$, whose real Schwartz function has the coefficient $\norm{\Phi}^2M_{\kappa_{\rm sm}}$ (by the weight calculation for the data of Definition~\ref{def:sep-table}(3) and Lemma~\ref{lem:sep-highest}). Lemma~\ref{lem:sep-injective} ($\mathbb V_2=I_l$, $l=5r-9m-1>2r$, Lemma~\ref{lem:sep-moment}(2)) gives $\mathcal B_{\kappa_{\rm sm}}\psi_{\mathfrak x}=0$, that is,
\begin{equation}\label{eq:sep-vanishing}
 \int_{\U(\mathcal Z_j)_\infty}v(\mathfrak xy)\,\mathcal K_{\mathfrak x}(y)\,M_{\kappa_{\rm sm}}(y)\,\dd y=0\,.
\end{equation}

Let $\abs{v(\mathfrak z_*)}>\sup\abs v/2$ and $\mathfrak x=\mathfrak z_*\gamma_\phi$. As $\abs{\mathcal K_{\mathfrak x}-\mathcal K_{\mathfrak z_*}}\le2\epsilon_*\norm y_{\max}^{6n_*}$ (Lemma~\ref{lem:sep-approx}) and $\abs v<2\abs{v(\mathfrak z_*)}$, \eqref{eq:sep-vanishing} and Lemma~\ref{lem:sep-moment}(2) bound $\abs{\int v(\mathfrak z_*\gamma_\phi y)\mathcal K_{\mathfrak z_*}(y)M_{\kappa_{\rm sm}}(y)\,\dd y}$ by $4\epsilon_*(5b)^{7n_*}\mathcal N_{\kappa_v}\abs{v(\mathfrak z_*)}$. Multiply by $\chi_{\kappa_v}(\gamma_\phi)$ and average over a uniformly distributed angle inside the integral (Fubini, by Lemmas~\ref{lem:sep-kernel} and~\ref{lem:sep-approx}): by Lemma~\ref{lem:sep-cuspidal}(1) for~$\bar v$ the mean of $\chi_{\kappa_v}(\gamma_{\boldsymbol\phi})v(\mathfrak z_*\gamma_{\boldsymbol\phi}y)$ is $v(\mathfrak z_*)\overline{M_{\kappa_v}(y)}$. By the representation of the lifts~$\mathcal G_i$ above, $\mathcal K_{\mathfrak z_*}(y)M_{\kappa_{\rm sm}}(y)$ is the value at $\varrho(y)(e_{\rm car}\otimes e_{\kappa_{\rm sm}})$, $\varrho(y)=\omega(1,y^{\rm pad})\otimes\pi_{\kappa_{\rm sm}}(y)$, of $\sum_ic_i(\mathfrak z_*)\,l_{i,\mathfrak z_*}\otimes\inner{e_{\kappa_{\rm sm}}}{\cdot}$, continuous for~$\norm\cdot_\lambda$ in the first factor, and, up to a scalar, $e_{\rm car}\otimes e_{\kappa_{\rm sm}}$ satisfies the hypotheses of Lemma~\ref{lem:sep-highest} for~$\kappa_v$. Hence, by Schur orthogonality~\cite{HarishChandra1966}, the integral of $\overline{M_{\kappa_v}(y)}\,\varrho(y)(e_{\rm car}\otimes e_{\kappa_{\rm sm}})$ is $\mathcal N_{\kappa_v}e_{\rm car}\otimes e_{\kappa_{\rm sm}}$, it converges for~$\norm\cdot_\lambda$ as $\abs{M_{\kappa_v}(y)}\le\prod_\tau(2/\norm{y_\tau}_{\op})^{2r^8}$ (Lemma~\ref{lem:fc-decay}, as in the proof of Lemma~\ref{lem:fc-convergence}(2)), and applying the functional under the integral makes the mean of the multiplied integral $v(\mathfrak z_*)\mathcal N_{\kappa_v}\mathcal K_{\mathfrak z_*}(1)$. Hence $\abs{\mathcal K_{\mathfrak z_*}(1)}\le4(5b)^{7n_*}\epsilon_*$ and $\abs{\mathcal K_0(1)}\le(4(5b)^{7n_*}+1)\epsilon_*$, against Lemma~\ref{lem:sep-approx}.
\end{proof}

\section{The two theta lifts of the constant function}\label{sec:genus}

This section proves Proposition~\ref{prop:single-lift}. The ratio of the Gram determinants of the theta lifts~$u_j(\vartheta)$ is governed by a scalar~$\varkappa_\vartheta$ (Lemma~\ref{lem:one-arrow}). We express this scalar through two theta lifts of the constant function. These periods are random variables of a Haar-distributed point of $[\U(\mathcal M_j)]$. By Siegel--Weil, their second moments are Euler products. At the selected split places, the local factors are probabilities of congruences at Haar-distributed matrices. The periods lie on one line of~$L^2$ by theta correspondences and Arthur's multiplicity formula, written as a mean at a shared uniform label. Consequently $\abs{\varkappa_\vartheta}^2$ is a constant multiple of a product~$\Pi_j(\vartheta)$ of winding integrals. The prime sum~$\mathcal{U}$ enters through a $p$-adic lower bound for an angular moment of a product of twelve theta functions. The moment is taken at exit angles of planar Brownian motions stopped on circles.

\subsection{Theta lifts, winding integrals and genus data}\label{subsec:gen-data}

Throughout, $1\le j\le m$ is fixed, $I_n$ is $E^n$ with the form $\sum_i\bar v_iv'_i$, $-I_n$ is its negative, and characters attached to spaces as in~\eqref{eq:row-splitting} multiply over orthogonal sums. For $\vartheta_0\in\mathfrak X_m$ and $1\le i\le m$, the twists $\vartheta_0^i$ and~$\vartheta_0$ are ramified at the same places (Definition~\ref{def:row-twist}). We take $Q_{\vartheta_0^i}=Q_{\vartheta_0}$. The space~$S_j$ (Definition~\ref{def:sep-source}) has dimension $D>0$ (Propositions~\ref{prop:sep-dimension} and~\ref{prop:tr-dimension}). Put $n_{\rm aux}=r+t_r$ and call $e_1,\dots,e_r\in I_{n_{\rm aux}}$ \textbf{distinguished}. For a twist~$\vartheta$ identify $\U(I_{n_{\rm aux}})(F_v)$ with $\GL_{n_{\rm aux}}(E_w)$ at $w\in\Sigma_{01}\cup Q_\vartheta$.

\begin{definition}[Theta lifts to the definite group]\label{def:gen-single-lift}
For a twist~$\vartheta$, $\mathsf K^{\rm aux}_\vartheta$ is the group of elements of the stabilizer of $\calO_E^{\,n_{\rm aux}}$ whose reduction fixes $e_1,\dots,e_r$ at $w\in\Sigma_{01}$ and preserves $\langle e_{r+1},\dots,e_{n_{\rm aux}}\rangle$ at $w\in Q_\vartheta$. It carries the character $\chi^{\rm aux}_\vartheta(g)=\prod_{w\in Q_\vartheta}\vartheta_w(\det\bar g_{w,0})^{-1}$, where $\bar g_{w,0}$ is the distinguished block of the reduction of~$g_w$. Let $\mathcal{H}^{\rm aux}_{j,\vartheta}$ be the space of algebraic modular forms $\phi\colon\U(I_{n_{\rm aux}})(\A_{F,f})\to V_{\kappa^{\rm aux}_j}$ with $\phi(\gamma yg)=\varrho_{\kappa^{\rm aux}_j}(\bar\gamma_\infty)\phi(y)\chi^{\rm aux}_\vartheta(g)$ and the inner product~\eqref{eq:row-class-sum} at~$\mathsf K^{\rm aux}_\vartheta$, that of~\eqref{eq:row-metric}. The theta lift $u_j(\vartheta)\colon S_j\to\mathcal{H}^{\rm aux}_{j,\vartheta}$ sends~$v$ to the form with function~\eqref{eq:row-scalar}
\begin{equation}\label{eq:gen-single-lift}
 u\longmapsto\vol([\U(\mathcal Z_j)])\,\E\bigl[v(\mathbf x)\,\theta_{\varphi^{\rm aux}}(\mathbf x,u)\bigr]\qquad(u\in\U(I_{n_{\rm aux}})(\A_F))\,,
\end{equation}
where $\mathbf x$ is a Haar-distributed point of $[\U(\mathcal Z_j)]$. This function is the theta lift~\eqref{eq:row-theta} for $(\mathcal Z_j,I_{n_{\rm aux}})$ with $\upsilon_{\U(1)}^{m-j}$ and $\mu^0_j\vartheta\,\upsilon_{\U(1)}^{\lfloor n_{\rm aux}/2\rfloor}$ attached. At the real places, $\varphi^{\rm aux}$ is the joint harmonic specified in Section~\ref{subsec:fc-real} for the lowest $K$-types of the type~$\pi$ of~$S_j$ and of~$\theta(\pi)$, of weight~$\kappa^{\rm aux}_j$. Lemma~\ref{lem:fc-theta-real}(1) applies. The entries $2\mathrm{hc}_i(\tau)+2w_j(\tau)$ exceed~$t_r$ in absolute value and have the signs of~$\mathcal Z_j$, and at most one sign change, a gap of~$2r^8$, makes $a_\pi$ integrable by Lemma~\ref{lem:fc-decay}. At the finite places, $\varphi^{\rm aux}$ is the indicator of the integral matrices reducing to the inclusion of the distinguished coordinates at~$\Sigma_{01}$, the function $X\mapsto\vartheta_w(\det\bar X_0)$ on integral matrices at $w\in Q_\vartheta$, and the vacuum vector elsewhere. Here $\bar X_0$ is the reduced distinguished block, and the value is zero if $\bar X_0$ is singular. For an orthonormal basis $(s_b)$ of~$S_j$, let $\lambda_j(\vartheta)$ be the \textbf{Gram determinant} of the vectors $u_j(\vartheta)s_b$. With independent standard Gaussian vectors $Z_1,\dots,Z_D$ of $\mathcal{H}^{\rm aux}_{j,\vartheta}$, it satisfies
\begin{equation}\label{eq:gen-lambda}
 \lambda_j(\vartheta)=\frac1{D!}\,\E\Bigl\lvert\det\bigl(\inner{Z_a}{u_j(\vartheta)s_b}\bigr)_{a,b\le D}\Bigr\rvert^2=\det\bigl(u_j(\vartheta)^*u_j(\vartheta)\bigr)\quad\text{(Lemma~\ref{lem:gau-determinant})}\,.
\end{equation}
\end{definition}

These are the data for the $j$-th lift (Definition~\ref{def:prj-apt}). Put $n_+=r+9m+1$, $n_-=3m$, $n_{\mathcal M}=n_++n_-$, $l_1=(n_+-n_-)/2$, $l=t_r-9m-1$,
\begin{equation}\label{eq:gen-spaces}
 \mathcal D_+=I_{n_+}\,,\qquad\mathcal D_-=I_{2m}\perp(-I_m)\,,\qquad\mathcal M_j=\mathcal Z_j\perp(-I_j)\perp I_{3m-j}\perp I_{6m+1}\perp I_{3m}\,,
\end{equation}
and, for a twist~$\vartheta$ and $\tau\in\mathcal{P}$,
\begin{equation}\label{eq:gen-characters}
 \beta=\mu^0_j\vartheta\,\upsilon_{\U(1)}^{\,j+\frac{t_r+k-1}2},\quad\alpha=\upsilon_{\U(1)}^m\beta,\quad\nu_1=\bigl(\mu^0_j\vartheta\,\upsilon_{\U(1)}^{\,j+\frac{t_r-11m-1}2}\bigr)^{-1},\quad d_\tau=w_j(\tau)-j-\tfrac{t_r+k-1}2\,.
\end{equation}

\begin{lemma}\label{lem:gen-data}
The integers $n_\pm$ are even, $l_1=(k+7m)/2$, $n_{\rm aux}=n_++l$ and $l>2r$. The spaces $\mathcal M_j$ and $\mathcal D_+\perp\mathcal D_-$ have signature $(n_++2m,m)$ at every real place, so the Witt index $i_{\mathcal M}$ of $\mathcal M_j$ is at most~$m$, $n_{\mathcal M}-i_{\mathcal M}>n_+>n_-$ and $2n_-<n_{\mathcal M}<2n_+$. The character $\alpha$ has weight $(m-d_\tau)_\tau$ and the finite unit character of $\mu^0_j\vartheta$, the integers~$d_\tau$ are nonnegative, and $\alpha^{-1}\upsilon_{\U(1)}^{n_{\mathcal M}/2}=\nu_1$ has weight $(d_\tau+2m+l_1)_\tau$.
\end{lemma}

\begin{proof}
As $r$ is a power of~$3$ and $m$ of~$2$, $t_r=5r$ is odd and $k=r+1-m$ even. The bound $l>2r$ is Lemma~\ref{lem:sizes}(3), the weights follow from~\eqref{eq:row-mu} and Lemma~\ref{lem:row-splitting}, and $d_\tau\ge0$ as $w_j(\tau)\ge r^8$.
\end{proof}

\begin{definition}\label{def:gen-hecke}
For a finite set~$\Sigma$ of finite places of~$E$, no two conjugate, put $\bar\Sigma=\{\bar w:w\in\Sigma\}$ and $\Nm(\Sigma)=\prod_{w\in\Sigma}\abs{k_w}$. Let $\nu$ be a unitary Hecke character of~$E$ unramified outside $\Sigma\cup\bar\Sigma$. Its winding integrals $L^{\Sigma\cup\bar\Sigma}(z,\nu)$ of~\eqref{eq:dict-partial-hecke}, at $z=1$ their limit (Lemma~\ref{lem:dict-partial-hecke}), are the partial $L$-values of Definition~\ref{def:row-hecke}. For $n\ge0$ such that these values are finite and nonzero for $1\le z\le n$, put
\begin{equation}\label{eq:gen-hecke}
 \Pi_\Sigma(\nu,n)=\Nm(\Sigma)^{n^2}\prod_{z=1}^n\Abs{L^{\Sigma\cup\bar\Sigma}(z,\nu)}^2\,,\qquad\Pi_\Sigma(\nu,-n)=\Pi_\Sigma(\nu,n)^{-1}\,,
\end{equation}
and $\Pi_\Sigma(\nu,n)=\Pi_\Sigma(\nu^{\rm BC},n)$ for a character~$\nu$ of $\U(1)(F)\backslash\U(1)(\A_F)$. For a twist~$\vartheta$ put $\Sigma_\vartheta=\Sigma_{01}\cup Q_\vartheta$ and
\begin{equation}\label{eq:gen-Pi}
 \Pi_j(\vartheta)=\Pi_{\Sigma_\vartheta}(\nu_1,l_1)\,\Pi_{\Sigma_\vartheta}(\nu_2,m)\,\Pi_{\Sigma_\vartheta}(\nu_3,m/2)\,,\qquad\nu_2=(\chi_{\mathrm t}^{\,j}\vartheta)^{-1}\upsilon_{\U(1)}^m\,,\quad\nu_3=\chi_{\mathrm t}^{\,j}\vartheta\,\upsilon_{\U(1)}^{m/2}\,.
\end{equation}
\end{definition}

As $\nu_1,\nu_2,\nu_3$ have nonzero weight, $\Pi_j(\vartheta)$ is finite and positive (Lemma~\ref{lem:prj-edge}(1) at $z=1$).

\begin{lemma}\label{lem:gen-classification}
\begin{enumerate}
\item[(a)] Hermitian spaces over~$E$ of equal dimension and real signatures, whose determinants differ by a norm from $E\otimes_FF_v$ at every place~$v$, are isometric.
\item[(b)] At every finite place of~$F$, unimodular Hermitian lattices of equal rank are isometric, those of even rank are orthogonal sums of hyperbolic planes, and every orthonormal family in the standard lattice extends to an orthonormal basis.
\item[(c)] A permutation of the standard bases is an isometry $\mathcal M_j\simeq\mathcal D_-\perp\mathcal D_+$ of the standard lattices, and $\mathcal D_-\perp(-\mathcal D_-)\simeq\mathbb H^{n_-}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the Hasse norm theorem for the cyclic extension $E/F$~\cite[Ch.~VI, \S4]{Neukirch1999} with Landherr's theorem~\cite[Prop.~4.1]{Deligne1982}. At inert~$v$, (b) is the classification of unimodular lattices over the unramified $E_v/F_v$ (Lemma~\ref{lem:tr-unramified})~\cite{Jacobowitz1962}, an orthonormal family spanning a unimodular summand. At split~$v$ a unimodular Hermitian matrix is a pair $(G_1,G_1^*)$ with $G_1$ invertible over~$\calO_v$, and $P=(G_1^{-1},1)$ gives $P^*GP=1$. (c) The vectors $e+e'$ and $(e-e')/(2(e,e))$ span a hyperbolic plane for corresponding basis vectors $e$, $e'$ of $\pm\mathcal D_-$.
\end{proof}

We order the basis of $\mathcal M_j$ with $I_{3m}$ first. At a split place~$w$ the groups $\U(\mathcal D_\pm)(F_v)$, $\U(\mathcal M_j)(F_v)$ become $\GL_{n_\pm}(E_w)$, $\GL_{n_{\mathcal M}}(E_w)$, and the Schr\"odinger models are realized on $n_+\times n_{\mathcal M}$ and $n_{\mathcal M}\times n_-$ matrices. For a twist~$\vartheta$ let $\mathfrak m_\vartheta=\prod_{w\in\Sigma_{01}}w^2\prod_{w\in Q_\vartheta}w$, $R_\vartheta=\calO_E/\mathfrak m_\vartheta$, $\lambda_\vartheta$ the character of $R_\vartheta^\times$ inverse to the finite unit character of $(\mu^0_j\vartheta)^{\rm BC}$ at~$\Sigma_\vartheta$, $Y_0$ the inclusion of the first $n_-$ coordinates and $X_0$ the projection onto the last~$n_+$.

\begin{definition}[Theta lifts of the constant function]\label{def:gen-periods}
Fix a twist~$\vartheta$.
\begin{enumerate}
\item Take a pair of functions $\varphi^{\rm fin}_+$ on $n_+\times n_{\mathcal M}$ and $\varphi^{\rm fin}_-$ on $n_{\mathcal M}\times n_-$ matrices over~$R_\vartheta$, supported on $\{X_0k^{-1}\}$ and $\{kY_0\}$, $k\in\GL_{n_{\mathcal M}}(R_\vartheta)$, with
\begin{equation}\label{eq:gen-partner}
 \varphi^{\rm fin}_+(X_0k^{-1})=\lambda_\vartheta(\det k)\,\varphi^{\rm fin}_-(kY_0)\qquad(k\in\GL_{n_{\mathcal M}}(R_\vartheta))\,.
\end{equation}
As a reference pair take $\varphi^0_+(aX_0)=\lambda_\vartheta(\det a)^{-1}$, $\varphi^0_-(Y_0b)=\lambda_\vartheta(\det b)^{-1}$, zero elsewhere.
\item Fix a family $(\eta_{\tau,i})_{\tau\in\mathcal{P},\,i\le d_\tau}$ of complex $2m\times(n_++2m)$ matrices. In the reference family all $\eta_{\tau,i}=(I_{2m}\;0)$.
\item The functions $\Phi_+$ and $\Phi_-$ are the theta lifts~\eqref{eq:row-theta} of the constant function, for a Haar-distributed point~$\mathbf g'$ of $[\U(\mathcal D_\pm)]$ (the winding sum being integrable by Proposition~\ref{prop:gen-doubling}(i)),
\begin{equation}\label{eq:gen-periods}
 \Phi_\pm(\mathfrak g)=\vol([\U(\mathcal D_\pm)])\,\E\bigl[\theta_{\varphi_\pm}(\mathbf g',\mathfrak g)\bigr]\qquad(\mathfrak g\in\U(\mathcal M_j)(\A_F))\,,
\end{equation}
for $(\mathcal D_+,\mathcal M_j)$ with $\beta$, $\alpha$ attached and $(\mathcal D_-,\mathcal M_j)$ with $\upsilon_{\U(1)}^m$, $\alpha$ attached, $\varphi_\pm$ being the Fock vector of $\prod_i\det\binom{\eta_{\tau,i}}{Z_\tau}$, resp.\ $\prod_i\det(\eta_{\tau,i}Y_\tau)\det(Y^-_\tau)^{d_\tau+n_++m}$, at a real place~$\tau$ ($Z_\tau$, $Y_\tau$ the blocks of Fock variables between positive directions, $Y^-_\tau$ that between negative ones), $X\mapsto\varphi^{\rm fin}_\pm(X\bmod\mathfrak m_\vartheta)$ on integral matrices at $w\in\Sigma_\vartheta$, and the vacuum vector elsewhere. The functions~$\Phi^0_\pm$ are the periods of the reference family of matrices and the reference pair of functions.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:gen-partner}
\begin{enumerate}
\item[(a)] The reference pair satisfies Definition~\ref{def:gen-periods}(1), and every such pair is a combination of the pairs $(\varphi^0_+(\,\cdot\,k_L),\varphi^0_-(k_L^{-1}\,\cdot\,))$, $L$ running over the direct summands of rank~$n_-$ of $R_\vartheta^{n_{\mathcal M}}$ and $k_L\in\SL_{n_{\mathcal M}}(R_\vartheta)$ mapping $\image Y_0$ to~$L$. An element of $\U(\mathcal M_j)(\A_{F,f})$, trivial outside $\Sigma_\vartheta\cup\bar\Sigma_\vartheta$ and integral there, carries the Schwartz functions of the reference pair to those of the $L$-th pair.
\item[(b)] For a character~$\chi$ of $R_\vartheta^\times$, extended by zero, and a function~$f$ of $n_+\times n_-$ matrices with $f(Yb)=f(Y)$ for $b\in\GL_{n_-}(R_\vartheta)$, the functions $\Phi(Y,z)=\chi(\det z)f(z^{-1}Y)$ and $\Psi\binom XZ=\chi(\det X)f(Z)$ ($z$ and~$X$ square, zero if singular) satisfy~\eqref{eq:gen-partner} with $\chi^{-1}$ for~$\lambda_\vartheta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The~$k_L$ exist. As $R_\vartheta$ is a finite product of local rings, $L$ is free, so $L=\image Y$ for an $n_{\mathcal M}\times n_-$ matrix~$Y$ with a left inverse. Over each residue field of~$R_\vartheta$ the columns of~$Y$ extend to a basis. The Chinese remainder theorem lifts the added columns to a matrix~$C$ with $\det(Y\;C)$ in no maximal ideal, hence a unit. Dividing one column of~$C$ by this unit ($n_+\ge1$) makes $(Y\;C)$ an element~$k_L$ of $\SL_{n_{\mathcal M}}(R_\vartheta)$. For $\mathbf K$ uniform on $\GL_{n_{\mathcal M}}(R_\vartheta)$, \eqref{eq:gen-partner} is an almost sure identity at~$\mathbf K$, all values having positive probability. The summand $\mathbf L=\mathbf K\image Y_0=\ker(X_0\mathbf K^{-1})$ is uniform (Lemma~\ref{lem:gau-uniform}(4)). Given $\mathbf L=L$, we have $\mathbf K=k_L\mathbf P$ with $\mathbf P$ uniform on the stabilizer of $\image Y_0$, of diagonal blocks $\mathbf b$,~$\mathbf h$, so $\mathbf KY_0=k_LY_0\mathbf b$ and $X_0\mathbf K^{-1}=\mathbf h^{-1}X_0k_L^{-1}$. There the $L$-th pair has the values $\lambda_\vartheta(\det\mathbf h)$, $\lambda_\vartheta(\det\mathbf b)^{-1}$ and the others vanish, so for $k_L=1$ both sides of~\eqref{eq:gen-partner} agree. A pair as in Definition~\ref{def:gen-periods}(1) takes $c_L=\varphi^{\rm fin}_-(k_LY_0)$ times these values, by~\eqref{eq:gen-partner} at $k_L\diag(\mathbf b,1)$ and $k_L\diag(1,\mathbf h)$, and summing over the values of~$\mathbf L$ gives the combination. An integral lift of $k_L$ at~$\Sigma_\vartheta$, with its inverse adjoint at the conjugate places, is the element. (b) is the identity $\det z=\det X/\det g$, $z^{-1}Y=-ZX^{-1}$ for $gY_0=\binom XZ$, $X_0g^{-1}=(Y,z)$ (complementary minors, block inversion).
\end{proof}

\subsection{Lift images and the choice of twists}\label{subsec:gen-twists}

For $1\le j\le m$ and a twist~$\vartheta$, take $\mathcal Z=u_j(\vartheta)(S_j)$, where $S_j$ and $u_j(\vartheta)$ are given by Definitions~\ref{def:sep-source} and~\ref{def:gen-single-lift}. Here $r_{\mathcal Z}=r$, and $e_{\mathcal Z}$ is the sum of isotypic projectors described after Definition~\ref{def:prj-tested} (see also Section~\ref{subsec:tw-columns}). For $(\nu,z)\in\mathcal P_{1,j}$ (Definition~\ref{def:prj-pairs}(2)), take instead the line spanned by the theta lift of the constant function for the rank-one data at~$\vartheta$ attached to~$(\nu,z)$ (Definition~\ref{def:prj-apt}). Here $r_{\mathcal Z}=1$, and $e_{\mathcal Z}$ is the projection onto the invariants described after Definition~\ref{def:prj-tested}. In the notation of Section~\ref{subsec:tw-columns}, this is the product of the local isotypic projectors for $P_w=X-1$ at all $w\in\Sigma_{01}$.

\begin{proposition}[One twist for all tests]\label{prop:twists}
For all sufficiently large~$x$ there are real numbers $\gamma_j(\ell)\ge0$, for $1\le j\le m$ and primes~$\ell$, and a family $(\theta_{\ell,\iota})_{(\ell,\iota)\in\mathcal I}$ of twists in~$\mathfrak X_m$ (Definition~\ref{def:row-twist}), $\theta_{\ell,\iota}$ of conductor prime to~$\ell$, such that for every $1\le j\le m$:
\begin{enumerate}
\item if $(\ell,\iota)\in\mathcal I$, $\vartheta=\theta_{\ell,\iota}^{\,j}$, and $\mathcal Z$, of dimension~$s$, is either $u_j(\vartheta)(S_j)$ or the line above for some $(\nu,z)\in\mathcal P_{1,j}$ at~$\vartheta$, then every determinant of the projected pairings for $(\mathcal Z,e_{\mathcal Z})$ at $(\ell,\iota)$ (Definition~\ref{def:prj-tested}), which has the Gaussian expression of Lemma~\ref{lem:prj-projection}, satisfies
\begin{equation}\label{eq:tw-denominator}
 \log\Abs{\iota\det\bigl(\inner{y_a}{\mathrm{pr}_{\mathcal Z}\,y'_b}\bigr)_{a,b\le s}}_\ell\le s\,r_{\mathcal Z}\,\gamma_j(\ell)\,;
\end{equation}
\item for every $(\nu,z)\in\mathcal P_{\mathrm c}$, the families $(R_{\nu,z}(\theta_{\ell,\iota}^{\,j})^{-1})$ and $(R_{\nu,z}(\theta_{\ell,\iota}^{-j})^{-1})$, indexed by~$\mathcal I$, have the logarithmic height bound $x^{O(1)}$ (Definitions~\ref{def:prj-pairs}(1) and~\ref{def:cmp-height}) with common multiplier $\Omega=1$, $\mathfrak h_\infty=0$ and $\mathfrak h_\ell=C_Rc_\ell\log\ell$, where $C_R$ is the absolute constant of Proposition~\ref{prop:chs-one-character};
\item for every finite set~$\mathcal Q$ of primes, $\sum_{\ell\in\mathcal Q}\gamma_j(\ell)\le B_0$ and $\sum_{\ell\in\mathcal Q}c_\ell\log\ell\le x^{O(1)}$.
\end{enumerate}
The implied constants are absolute.
\end{proposition}

Proposition~\ref{prop:twists} is proved in Sections~\ref{sec:transports} to~\ref{sec:twist}, where the numbers $\gamma_j(\ell)$ are those of Definition~\ref{def:tw-allowance}.

\subsection{One root of unity for several powers}\label{subsec:tw-roots}

The proof of Proposition~\ref{prop:twists} finds its twists by the following lemma, a first-moment argument over uniformly distributed roots of unity of $\ell$-power order. Here $v_\ell$ is the valuation of~$\Qbar_\ell$ with $v_\ell(\ell)=1$ and $\overline{\Z}_\ell$ its valuation ring.

For $n\ge1$ let $\mu^{\mathrm{pr}}_{\ell^n}\subset\Qbar_\ell$ be the set of primitive $\ell^n$-th roots of unity and $\delta_n=1/\varphi(\ell^n)$.

\begin{lemma}\label{lem:tw-roots}
Let $\ell$ be a prime, $L_0\ge0$ an integer, and $r_0,\kappa,\epsilon>0$ ($\epsilon$ is the \textbf{tolerance}). There is $\bar n\ge1$, depending only on $\ell,m,L_0,r_0,\epsilon,\kappa$, such that:
\begin{enumerate}
\item if $I$ is finite and $\Phi_i\in\overline{\Z}_\ell[X]$, $1\le j_i\le m$, $\kappa_i\ge0$ and $u_i\in\overline{\Z}_\ell$ ($i\in I$) satisfy $v_\ell(u_i-1)\ge r_0$, $v_\ell\Phi_i(u_i)\le\kappa_i$ and $\sum_i\kappa_i\le\kappa$, and $\Phi_0\in\overline{\Z}_\ell[X]$ is monic of degree at most~$L_0$, then for some $n\le\bar n$ a uniformly distributed element~$\boldsymbol\zeta$ of $\mu^{\mathrm{pr}}_{\ell^n}$ satisfies with positive probability
\begin{equation}\label{eq:tw-roots}
 v_\ell\Phi_i(\boldsymbol\zeta^{j_i})\le\kappa_i+\epsilon\quad(i\in I)\,,\qquad\sum_{i\in I}v_\ell\Phi_i(\boldsymbol\zeta^{j_i})\le\sum_{i\in I}\kappa_i+\epsilon\,,\qquad v_\ell\Phi_0(\boldsymbol\zeta)\le\epsilon\,;
\end{equation}
\item if $q\ge1$ and the data of~(1) are given with $\Phi_i\in\overline{\Z}_\ell[X_1,\dots,X_q]$, $u_i\in\overline{\Z}_\ell^{\,q}$, $v_\ell(u_{i,c}-1)\ge r_0$ for all~$c$, and monic $\Phi_{0,c}\in\overline{\Z}_\ell[X]$ of degree at most~$L_0$ ($1\le c\le q$) in place of~$\Phi_0$, then there are $\zeta_1,\dots,\zeta_q$ with $\zeta_c^{\ell^{\bar n'}}=1$ such that $v_\ell\Phi_{0,c}(\zeta_c)\le\epsilon$ and $v_\ell\Phi_i(\zeta_1^{j_i},\dots,\zeta_q^{j_i})\le\kappa_i+\epsilon$ for all $c$ and~$i$. Here $\bar n'$ is the integer of~(1) for $\ell,m,L_0,r_0,\epsilon/q,\kappa+\epsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $z\in\mu^{\mathrm{pr}}_{\ell^n}$, $v_\ell(z-1)=\delta_n$. For a nonzero polynomial $\Phi\in\overline{\Z}_\ell[X]$, write $\Phi=\mathrm{lc}(\Phi)\prod_\alpha(X-\alpha)$ and let $\mathrm w_\Phi(t)=v_\ell(\mathrm{lc}(\Phi))+\sum_\alpha\min(t,v_\ell(\alpha-1))$. Then $\mathrm w_\Phi(0)\ge0$ by Gauss's lemma. If $v_\ell(u-1)\ge t$, then $v_\ell\Phi(u)\ge\mathrm w_\Phi(t)$. If $v_\ell(z-1)=\delta_n$, the excess $v_\ell\Phi(z)-\mathrm w_\Phi(\delta_n)$ is the sum of the $v_\ell(z-\alpha)-\delta_n\ge0$ over the roots with $v_\ell(\alpha-1)=\delta_n$. Let $N_{\Phi,n}$ count these roots with multiplicity. Then $\sum_{\delta_n\le r_0}N_{\Phi_i,n}\delta_n\le\mathrm w_{\Phi_i}(r_0)-\mathrm w_{\Phi_i}(0)\le\kappa_i$ and $\sum_nN_{\Phi_0,n}\delta_n\le L_0$. For $t\ge0$ we also have $\mathrm w_{\Phi_0}(t)\le L_0t$.

Choose $n_0$ so that, for $n\ge n_0$, we have $n_i=n-v_\ell(j_i)\ge1$, $\delta_{n_i}\le r_0$ and $L_0\delta_n\le\epsilon/2$. Let $\boldsymbol\zeta$ be uniform on $\mu^{\mathrm{pr}}_{\ell^n}$. Then $\boldsymbol\zeta^{j_i}$ is uniform on $\mu^{\mathrm{pr}}_{\ell^{n_i}}$, since $z\mapsto z^{j_i}$ has fibers of equal size. For each root~$\alpha$ of~$\Phi_i$ with $v_\ell(\alpha-1)=\delta_{n_i}$ choose $z_\alpha\in\mu^{\mathrm{pr}}_{\ell^{n_i}}$ maximizing $v_\ell(z_\alpha-\alpha)$, and do the same for~$\Phi_0$ with $n$ in place of~$n_i$. Let~$\mathbf B$ be the event that $\boldsymbol\zeta^{j_i}=z_\alpha$ for such a root of some~$\Phi_i$ or that $\boldsymbol\zeta=z_\alpha$ for such a root of~$\Phi_0$, so that $\Prob(\mathbf B)\le\Pi_n:=N_{\Phi_0,n}\delta_n+\sum_iN_{\Phi_i,n_i}\delta_{n_i}$. Off~$\mathbf B$, $v_\ell(\boldsymbol\zeta^{j_i}-\alpha)\le v_\ell(\boldsymbol\zeta^{j_i}-z_\alpha)$ by the ultrametric inequality. Let $\mathbf u$ be uniform on~$\mu_{\ell^N}$. Fix $z_0\in\mu_{\ell^N}$. The element $\mathbf uz_0^{-1}$ is uniform on~$\mu_{\ell^N}$. For every integer $0\le k\le N$, it lies in~$\mu_{\ell^k}$ with probability $\ell^{k-N}$. Hence $\E[v_\ell(\mathbf u-z_0);\mathbf u\ne z_0]=\sum_{k=1}^N\varphi(\ell^k)\ell^{-N}\delta_k=N\ell^{-N}$. Given primitivity, this is at most $N\delta_N$, since the probability of primitivity is $1-\ell^{-1}$. So the total excess~$\mathbf V$ has $\E[\mathbf V\ind_{\mathbf B^c}]\le n\Pi_n$, and as $\mathrm w_{\Phi_i}(\delta_{n_i})\le\kappa_i$ and $\mathrm w_{\Phi_0}(\delta_n)\le\epsilon/2$, by Markov's inequality~\eqref{eq:tw-roots} fails with probability at most $(1+2n/\epsilon)\Pi_n$.

As $n\mapsto n_i$ is injective, $\sum_{n\ge n_0}\Pi_n\le L_0+\kappa$. The series $\sum_n(1+2n/\epsilon)^{-1}$ diverges, so there is a least~$\bar n$ with $W=\sum_{n_0\le n\le\bar n}(1+2n/\epsilon)^{-1}>L_0+\kappa$. For a random order $\mathbf n\in[n_0,\bar n]$ with $\Prob(\mathbf n=n)=(1+2n/\epsilon)^{-1}/W$, \eqref{eq:tw-roots} fails with probability at most $W^{-1}\sum_n\Pi_n<1$, which gives~(1). For~(2) we draw $\zeta_1,\dots,\zeta_q$ in turn. The $c$-th draw applies~(1), with tolerance~$\epsilon/q$, to the polynomials in one variable obtained by substituting the earlier~$\zeta_{c'}^{j_i}$ and the later~$u_{i,c'}$ for the other variables. Each draw succeeds with positive conditional probability given the earlier ones. The first two inequalities of~\eqref{eq:tw-roots} keep the values $v_\ell\Phi_i$ at most $\kappa_i+(c-1)\epsilon/q$ before the $c$-th draw, with sum at most $\kappa+\epsilon$.
\end{proof}

\subsection{Second moments: Siegel--Weil and doubling}\label{subsec:gen-doubling}

Let $\mathbf x$ be a Haar-distributed point of $[\U(V_2)]$, $n_2=\dim V_2$, and, for $\mathcal D$ of dimension~$r_1$, $\iota\colon\U(\mathcal D)\times\U(\mathcal D)\to\U(r_1,r_1)$, the unitary group of $\mathcal D\perp(-\mathcal D)$.

\begin{lemma}[Siegel--Weil]\label{lem:gen-siegel-weil}
Let $V_2$ have Witt index $i_2$, $r_1\ge1$, $\varphi$ a factorizable Schwartz function for $(\U(r_1,r_1),\U(V_2))$, finite under a maximal compact subgroup at the real places, $\Phi_\varphi(\cdot,s)$ the standard section with $\Phi_\varphi(\mathfrak u,s_1)=(\omega(\mathfrak u)\varphi)(0)$, $s_1=(n_2-r_1)/2$, and $\mathrm{Eis}(\mathfrak u,s,\Phi_\varphi)$ the Siegel Eisenstein series. Suppose $n_2-i_2>r_1$, or that $V_2$ is anisotropic and $n_2=r_1$. The function $\theta_\varphi(\mathfrak u,\mathbf x)$ is integrable. The Eisenstein series $\mathrm{Eis}$ is holomorphic at~$s_1$. Moreover,
\begin{equation}\label{eq:gen-siegel-weil}
 \E\bigl[\theta_\varphi(\mathfrak u,\mathbf x)\bigr]=\kappa_{\rm SW}\,\mathrm{Eis}(\mathfrak u,s_1,\Phi_\varphi)\qquad(\mathfrak u\in\U(r_1,r_1)(\A_F))\,,
\end{equation}
with $\kappa_{\rm SW}=1$ if $n_2>r_1$ and $\kappa_{\rm SW}=1/2$ if $n_2=r_1$.
\end{lemma}

This is~\cite[\S52, Thm.~5]{Weil1965} for $n_2>2r_1$. Otherwise, it is~\cite[Theorem~2, pp.~236--237]{Yamana2013Unitary} with $(m,n,r,\delta)=(n_2,r_1,i_2,1)$, whose Eisenstein value is once, resp.\ twice (anisotropic, $n_2=r_1$), the mean for the probability measure~\cite[\S1.3, p.~1007]{Yamana2011},~\cite[\S3.1, Theorem~7.1]{GanQiuTakeda2014}. Finite Hermite sums pass from polynomial Fock vectors to $K_\infty$-finite data.

For $\varphi=\otimes_v\varphi_v$ and $\mathfrak g'\in\U(\mathcal D)(F_v)$, $\Omega_v(\mathfrak g')=\inner{\varphi_v}{\omega(\mathfrak g')\varphi_v}$ is the doubled section on the graph of~$\mathfrak g'$. At a real place it is the Gaussian second moment $\E[\overline{\varphi_v(Z)}(\omega(\mathfrak g')\varphi_v)(Z)]$ of the Fock model.

\begin{lemma}\label{lem:gen-majorants}
\begin{enumerate}
\item[(a)] At a real place, let $t_i\ge0$ be the Cartan parameters of~$\mathfrak g'$. For $K$-finite~$\varphi_v$, we have $\abs{\Omega_v(\mathfrak g')}\le C_\varphi\prod_i(\cosh t_i)^{-n_2}$. The Haar measure has density $O(\exp(2r_1\sum_it_i))$.
\item[(b)] At a finite place with unramified data, let $a_i$ be the Cartan exponents of~$\mathfrak g'$. Put $L_a=\sum_i\abs{a_i}$. Let $q_w$ be the residue cardinality above~$v$. Then $\abs{\Omega_v(\mathfrak g')}\le q_w^{-n_2L_a/4}$. If $n_2/4-r_1+1>1$, the product over~$v$ of the integrals $\int\abs{\Omega_v}$ converges.
\item[(c)] Suppose that at one place~$w$ the finite component of~$\varphi$ is supported on frames with injective reduction. Then on every Siegel set the winding sum satisfies $\theta_\varphi(\mathfrak g',\mathfrak g)=O_J((1+a_1)^{-J})$ for every~$J$, where $a_1$ is the largest expanding parameter, uniformly for $\mathfrak g$ in compact sets and $\varphi$ in compact families. For a fixed finite component of~$\varphi$, the implied constant is at most a Schwartz seminorm of its real component times a power of the height of~$\mathfrak g$ (Lemma~\ref{lem:fc-convergence}(1)). Hence the mean of the winding sum at a Haar-distributed point~$\mathbf g'$ of $[\U(\mathcal D)]$ converges absolutely and locally uniformly in~$\mathfrak g$, and the mean of its absolute value is at most such a seminorm times a power of the height. If the integrals in~(a),(b) are finite, the truncations of this mean converge in $L^2([\U(V_2)])$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For the vacuum vector, in the Schr\"odinger model of the isotropic lines of the hyperbolic planes of~$\mathcal D$ tensored with~$V_2$, dilated by the Cartan torus, $\Omega_v(\mathfrak g')=\prod_ie^{n_2t_i}\E[e^{-(e^{2t_i}-1)\abs Z^2/2}]=\prod_i(\cosh t_i)^{-n_2}$ by the gamma law of~$\abs Z^2$, $Z$ standard Gaussian in~$\C^{n_2}$ (Lemma~\ref{lem:gau-moments}(4)). A $K$-finite (polynomial) Fock vector adds polynomial factors, bounded in mean under the tilted Gaussian law, of variance $2/(1+e^{2t_i})$, even dilated by~$e^{t_i}$, and the density bound counts restricted roots. (b) At a split place $\abs{\Omega_v(\mathfrak g')}=q_w^{-n_2L_a/2}$ is $\abs{\det\mathfrak g'}^{n_2/2}$ times the probability that $\mathbf X\mathfrak g'$ is integral for a Haar-distributed $\mathbf X\in\mathrm M_{n_2\times r_1}(\calO_w)$ (independent uniform entries). At an inert place the mean of the Heisenberg translations by a Haar-distributed element~$\boldsymbol\lambda$ of the self-dual lattice~$\Lambda$ is the projection onto the vacuum vector (Lemma~\ref{lem:gau-uniform}(2)), so $\abs{\Omega_v}^2=q_w^{-n_2L_a/2}$ is the probability that $\boldsymbol\lambda\in\mathfrak g'\Lambda$. The double coset of~$\mathfrak g'$ has volume the reciprocal of the probability that $\mathfrak g'^{-1}\boldsymbol\kappa\mathfrak g'$ is integral for a Haar-distributed~$\boldsymbol\kappa$ in the hyperspecial group, congruences of total depth at most $(r_1-1)L_a$. As at most $(2L+1)^{r_1}$ exponent vectors have $L_a=L$, $\int\abs{\Omega_v}\le1+\sum_{L\ge1}C_{r_1}(2L+1)^{r_1}q_w^{-(n_2/4-r_1+1)L}$. (c) In the mixed model of a rational maximal isotropic flag, injectivity at~$w$ forces a nonzero first column in a fixed lattice, which the torus of a Siegel set stretches by about~$a_1$, and Schwartz decay gives the bound. The function that decays is the datum translated by~$\mathfrak g$ and by the compact part of~$\mathfrak g'$, so the implied constant is a Schwartz seminorm of the real component of this translate. By rational invariance we may take the finite component of~$\mathfrak g$ in a fixed compact set, where the finite component of the translate takes finitely many values. A Schwartz seminorm of a real translate is at most a power of the norm of the translation times a Schwartz seminorm, as in the proof of Lemma~\ref{lem:fc-convergence}(1). This gives the power of the height. The bound for the mean of the absolute value follows, as the Haar measure of a Siegel set has a density that is at most a power of~$a_1$. Finitely many Siegel sets suffice~\cite[Theorem~5.1]{PlatonovRapinchuk1994},~\cite[Th\'eor\`eme~13.1]{BorelArithmetic}, and dominated convergence with the unfolded majorant $\vol([\U(\mathcal D)])\prod_v\int\abs{\Omega_v}$ gives the $L^2$ limit.
\end{proof}

At a split place~$w$ fix an exponent $e^{\mathrm{box}}_w\ge1$. We use the following local Schwartz functions on $\mathrm M_{n_2\times r_1}(E_w)$. Up to reordering the coordinates and transposing, each is a character of the determinant of the top $r_1\times r_1$ block times the indicator of the integral matrices with invertible top block and remaining rows divisible by $\varpi_w^{e^{\mathrm{box}}_w}$. The base data of these theta lifts at~$\Sigma_\vartheta$ are of this form, with $e^{\mathrm{box}}_w=2$ on~$\Sigma_{01}$ and $1$ on~$Q_\vartheta$. Let $c_r(q)=\prod_{i\le r}(1-q^{-i})$, the probability that a uniform $r\times r$ matrix over~$\F_q$ is invertible. Let $r_1$, $n_2$ be even, $\Sigma$ a nonempty set of split places, no two conjugate, $S=\Sigma\cup\bar\Sigma$, $\varphi=\otimes_v\varphi_v$ a Fock vector of a polynomial at the real places, the vacuum vector at the finite places outside~$S$ and a local Schwartz function of this form with exponent $e^{\mathrm{box}}_w$ at $w\in\Sigma$, $\xi=(\chi_2^{-1}\upsilon_{\U(1)}^{n_2/2})^{\rm BC}$ for the character~$\chi_2$ attached to~$V_2$, and $\Phi(\mathfrak g)=\vol([\U(\mathcal D)])\,\E[\theta_\varphi(\mathbf g',\mathfrak g)]$ for a Haar-distributed point~$\mathbf g'$ of $[\U(\mathcal D)]$.

\begin{proposition}[Doubling norms]\label{prop:gen-doubling}
In (i) and~(ii) let $n_2-i_2>r_1$, and let $\mathcal D$ be definite or $n_2>4r_1$.
\begin{enumerate}[label=(\roman*)]
\item The mean defining~$\Phi$ converges absolutely. The function~$\Phi$ is square-integrable. In the unfolding of $\E\abs{\Phi(\mathbf x)}^2$, only the open orbit of $\U(\mathcal D)\times\U(\mathcal D)$ on the Siegel flag variety contributes.
\item Let each local factor~$\varphi_w$, $w\in\Sigma$, be fixed by $\GL_{r_1}(\calO_w)\subset\U(\mathcal D)(F_v)$ under the Weil representation (otherwise $\Phi=0$). With $s_1=(n_2-r_1)/2$, the $L$-values continued, and $b^S_{r_1}=\prod_{v\notin S}b_{r_1,v}$ the partial normalizing factor of the Siegel Eisenstein series of $\U(r_1,r_1)$,
\begin{equation}\label{eq:gen-doubling}
 \E\abs{\Phi(\mathbf x)}^2=c_{\rm H}\vol([\U(\mathcal D)])\,Z_\infty\prod_{w\in\Sigma}q_w^{-e^{\mathrm{box}}_wr_1(n_2-r_1)}c_{r_1}(q_w)\cdot\frac{\prod_{i=0}^{r_1-1}L^S(n_2/2-i,\xi)}{b^S_{r_1}(s_1)}\,,
\end{equation}
where the factor at $w\in\Sigma$ is the probability that a Haar-distributed integral matrix lies in the support of~$\varphi_w$ and $c_{\rm H}>0$ depends only on the measures. The number $Z_\infty\ge0$, the product of the real doubling integrals, is finite and independent of the finite data and of weight-zero twists of the splitting characters. It is positive if $\mathcal D$ is definite and, at every real place~$v$, $\varphi_v$ is nonzero and $\U(\mathcal D)(F_v)$-invariant.
\item Let $r_1=n_2$ and $\mathcal D$ be definite. If $V_2$ is anisotropic and the~$\varphi_w$ are fixed as in~(ii), \eqref{eq:gen-doubling} holds with $s_1=0$ and $c_{\rm H}/2$ for~$c_{\rm H}$, the first factor of $b^S_{r_1}(0)$ being $L^S_F(1,\varepsilon_{E/F})$, finite and nonzero, and the others convergent. Suppose instead that $V_2$ is isotropic, that $\varphi_w$ is supported on invertible matrices at one $w\in\Sigma$, and that the constant is replaced by a pure tensor~$y$ in an irreducible representation~$\pi$ of multiplicity one in $L^2([\U(\mathcal D)])$. Then $\Phi_y(\mathfrak g)=\vol([\U(\mathcal D)])\,\E[y(\mathbf g')\theta_\varphi(\mathbf g',\mathfrak g)]$ is rapidly decreasing, and for unit local vectors~$y_v$ we have $\E\abs{\Phi_y(\mathbf x)}^2=c'_{\rm H}\prod_v\int_{\U(\mathcal D)(F_v)}\inner{y_v}{\pi(\mathfrak g')y_v}\Omega_v(\mathfrak g')\,\dd\mathfrak g'$, where $c'_{\rm H}>0$ is $\inner yy$ times a constant depending only on the measures.
\end{enumerate}
\end{proposition}

\begin{proof}
(i), (ii) For indefinite~$\mathcal D$ the support of~$\varphi_w$ forces injective reduction, so Lemma~\ref{lem:gen-majorants} applies. For independent Haar-distributed points $\mathbf g_1,\mathbf g_2$ of $[\U(\mathcal D)]$, the second moment is $\vol([\U(\mathcal D)])^2$ times the mean of the product of two winding sums, the winding sum $\theta_{\varphi\otimes\bar\varphi}(\iota(\mathbf g_1,\mathbf g_2),\mathbf x)$ of the doubled pair $(\mathcal D\perp(-\mathcal D),V_2)$, which is $\kappa_{\rm SW}$ times a Siegel Eisenstein value (Lemma~\ref{lem:gen-siegel-weil}). At $w\in\Sigma$ the doubled section lives on the graph of $\GL_{r_1}(\calO_w)$, compact in the dense open orbit, so only that orbit contributes~\cite[Part~A]{GelbartPSRallis1987}. It unfolds by the tower property (Lemma~\ref{lem:gau-quotient}(2), for definite~$\mathcal D$ first for large $\re s$) to $\kappa_{\rm SW}\vol([\U(\mathcal D)])\int\prod_v\Omega_v$. At $w\in\Sigma$ the function $\varphi_w$ transforms under $\GL_{r_1}(\calO_w)$ by a character of the determinant, trivial by hypothesis (if it is not, the invariance of the Haar law of~$\mathbf g'$ gives $\Phi=0$), so $\Omega_w$, supported on this group, is there the constant $\E\abs{\varphi_w(\mathbf X)}^2$ for a Haar-distributed integral matrix~$\mathbf X$. Its entries are independent and uniform on~$\calO_w$, which gives the probability of the support $q_w^{-e^{\mathrm{box}}_wr_1(n_2-r_1)}c_{r_1}(q_w)$. At $v\notin S$ the local factor is $\prod_{i<r_1}L_v(n_2/2-i,\xi)/b_{r_1,v}(s_1)$~\cite[\S11.6]{GanQiuTakeda2014}. The real factors are finite by Lemma~\ref{lem:gen-majorants}(a), depend only on the weights, and, for definite~$\mathcal D$ and invariant~$\varphi_v$, are the Gaussian second moments $\E\abs{\varphi_v(Z)}^2$. For a nonzero real-place polynomial this moment is positive since the Gaussian measure has full support.

(iii) In the anisotropic case (ii) applies with $\kappa_{\rm SW}=1/2$ (Lemma~\ref{lem:gen-siegel-weil}), $L_F(1,\varepsilon_{E/F})$ being the quotient of the residues of $\zeta_E$ and~$\zeta_F$. In the isotropic case the invertible block at~$w$ forbids a zero first column in the mixed model of every rational isotropic flag, so $\Phi_y$ decays rapidly as in Lemma~\ref{lem:gen-majorants}(c). In the normalization of~\cite[\S\S3.2--3.5, 3.7, Thm.~7.3(ii)]{GanQiuTakeda2014}, the Siegel Eisenstein value at~$s=0$ is twice the residue of the regularized theta integral at the pole of the auxiliary spherical series. The resulting factor~$1/2$ in the residue is included in~$c'_{\rm H}$. Against $y\otimes\bar y$ the part above height~$T$ is $O(T^{A-J})$ for every $J>A$, by three facts. The translates of the Schwartz function lie in a bounded subset of a finite-dimensional space, since $[\U(\mathcal D)]$ is compact. The regularized kernel decays uniformly~\cite[\S3.2]{GanQiuTakeda2014}. On a circle around the pole enclosing no other pole and no zero of the eigenvalue, the auxiliary series have moderate growth with one exponent~$A$. Indeed, by~\cite[\S2.3, part~(1), and \S\S3.1, 7.1]{BernsteinLapid2024} their values on the circle form a compact set in the locally convex inductive limit of the spaces of uniform moderate growth. Write $h\ge1$ for the height on a Siegel domain used to bound the functions by powers of~$h$. If there were no common bound, we could choose functions~$f_j$ in this set and points~$x_j$ of the domain with $\abs{f_j(x_j)}>j h(x_j)^j$ for every $j\ge1$. But $f\mapsto\sup_{j\ge1}h(x_j)^{-j}\abs{f(x_j)}$ is a continuous seminorm on each space of fixed growth exponent, hence on the inductive limit. It is bounded on the compact set. The residue at the simple pole~$s_0$ is the mean of $(s-s_0)$ times the function at the exit point $s_0+\varrho e^{i\boldsymbol\phi}$ of a planar Brownian motion from~$s_0$ stopped on that circle~\eqref{eq:gau-stopping}. Fubini's theorem for~$\boldsymbol\phi$ and the Haar-distributed points, with this bound, carries the residue through the integral. The residue is then a positive multiple of the ordinary integral, the multiple depending only on the measures, which unfolds ($\vol([\U(\mathcal D)])\,\E[y(\mathbf g\mathfrak g')\overline{y(\mathbf g)}]=\inner{y}{R(\mathfrak g')y}$) to the product of local doubling integrals for a pure tensor of multiplicity one.
\end{proof}

For the values left of the center, let $\mathbf c$ be a Haar-distributed point of the compact group~$C_E^1$ of idele classes of norm one and, for $\lambda>0$, $a_{\lambda}$ the idele equal to $\lambda^{1/(2n_F)}$ at the complex places and to~$1$ elsewhere. With $\abs x_\tau=x\bar x$, the measure $\dd^\times x=\prod_v\dd^\times x_v$ gives $\calO_w^\times$ mass one, satisfies $\int_{\C^\times}\abs x^{2s}e^{-2\pi\abs x^2}\dd^\times x_\tau=\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$, and is $\dd c\,\dd\lambda/\lambda$ in $x=a_{\lambda}c$.

\begin{lemma}\label{lem:gen-winding-functional}\label{lem:gen-functional}
Let $\nu$ be a unitary Hecke character of~$E$, ramified exactly at a finite set~$S$ of finite places, trivial there on the units congruent to one, and equal to $x\mapsto(x/\bar x)^{c_\tau}$ at each $\tau\in\mathcal{P}$, with $c_\tau\ne0$. Let $\Phi=\otimes_v\Phi_v$ be $P_\tau(x)e^{-2\pi\abs x^2}$ at~$\tau$, $\ind_{\calO_w}$ at $w\notin S$ and $\overline{\nu_w}\ind_{\calO_w^\times}$ at $w\in S$, where $P_\tau(x)$ is $\bar x^{\,2c_\tau}$ if $c_\tau>0$ and $x^{-2c_\tau}$ if $c_\tau<0$. Let $\hat\Phi$ be its Fourier transform for the character~$\psi_E$ of Section~\ref{subsec:nor-weil} and the self-dual measure, and put
\begin{equation}\label{eq:gen-winding-kernel}
 K_{\Phi,\nu}(\lambda)=\vol(C_E^1)\,\E\Bigl[\nu(\mathbf c)\sum_{x\in E^\times}\Phi(xa_{\lambda}\mathbf c)\Bigr]\qquad(\lambda>0)\,.
\end{equation}
\begin{enumerate}
\item The kernels satisfy $K_{\Phi,\nu}(\lambda)=\lambda^{-1}K_{\hat\Phi,\bar\nu}(1/\lambda)$. Both kernels decrease faster than every power as $\lambda\to\infty$.
\item For every $s\in\C$, the integral converging absolutely and continuing $L^S(s,\nu)$ from $\re s>1$,
\begin{equation}\label{eq:gen-winding-functional}
 \prod_{\tau\in\mathcal{P}}\Gamma_\C(s+\abs{c_\tau})\;L^S(s,\nu)=\int_1^\infty\bigl(\lambda^sK_{\Phi,\nu}(\lambda)+\lambda^{1-s}K_{\hat\Phi,\bar\nu}(\lambda)\bigr)\frac{\dd\lambda}{\lambda}\,,
\end{equation}
\item For integers $1\le z\le\min_\tau\abs{c_\tau}$, $L^S(z,\nu)$ and $L^S(1-z,\nu)$ are finite and nonzero and $\abs{L^S(1-z,\nu)}=C_z\prod_{w\in S}\abs{k_w}^{z-1/2}\abs{L^S(z,\nu)}$ with $C_z>0$ depending only on~$E$, $z$, $(\abs{c_\tau})_\tau$. Consequently, for $S=\Sigma\cup\bar\Sigma$ as in Definition~\ref{def:gen-hecke} and $1\le n\le\min_\tau\abs{c_\tau}$,
\begin{equation}\label{eq:gen-functional}
 \prod_{z=1-n}^{n}\Abs{L^{\Sigma\cup\bar\Sigma}(z,\nu)}=C\,\Pi_\Sigma(\nu,n)\,,\qquad C=\prod_{z=1}^nC_z\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The local transforms are $\hat\Phi_\tau=(-1)^{c_\tau}\overline{P_\tau}e^{-2\pi\abs x^2}$ and $\hat\Phi_w=\abs{\calO_w/\mathfrak D_{E_w}}^{-1/2}\ind_{\mathfrak D_{E_w}^{-1}}$ for $w\notin S$. For $w\in S$, $\hat\Phi_w$ is a function with $\hat\Phi_w(uy)=\nu_w(u)\hat\Phi_w(y)$ on units, supported on $\ord_wy=-1-\ord_w\mathfrak D_{E_w}$ and of modulus $\abs{k_w}^{-1/2}\abs{\calO_w/\mathfrak D_{E_w}}^{-1/2}$ there (a Gauss sum, Lemma~\ref{lem:vol-gauss-sum}). Both $\Phi(0)$ and $\hat\Phi(0)$ vanish.

(1) is Poisson summation on $\A_E/E$~\cite[\S4.2]{Tate1967} at $a_{\lambda}\mathbf c$, as $\mathbf c^{-1}$ is again Haar-distributed. On each coset of the sublattice where the finite factor is constant, the archimedean sum is the Gaussian winding mass $2^{-n_F}p^\Lambda_{1/(4\pi)}$ of the image coset times the moment $\E[\prod_\tau P_\tau(W_\tau)\mid W\in\cdot\,]$ of the lifted endpoint $W=W_{1/(4\pi)}$~\eqref{eq:winding-formula}. The identity is then~\eqref{eq:torus-kernel}, and the decay is that of a Gaussian lattice sum. (2) For $\re s>1$ the product of the local integrals of $\Phi_v\nu_v\abs x_v^s$, namely $\Gamma_\C(s+\abs{c_\tau})$, the Euler factors and~$1$ at~$S$, unfolds (Lemma~\ref{lem:gau-quotient}(2) on~$C_E^1$) to $\int_0^\infty\lambda^sK_{\Phi,\nu}(\lambda)\,\dd\lambda/\lambda$. It remains to split at $\lambda=1$ and apply~(1).

(3) As $\hat{\hat\Phi}(x)=\Phi(-x)$, the right-hand side of~\eqref{eq:gen-winding-functional} is invariant under $(\Phi,\nu,s)\mapsto(\hat\Phi,\bar\nu,1-s)$, so for $z\ge1$ (at $z=1$ by continuity) the left-hand side at $1-z$ is the product of the local integrals of $\hat\Phi\bar\nu\abs x^z$. Their moduli are $\Gamma_\C(z+\abs{c_\tau})$, $\abs{\calO_w/\mathfrak D_{E_w}}^{z-1/2}$ times the Euler factor at $w\notin S$, and $(\abs{k_w}\abs{\calO_w/\mathfrak D_{E_w}})^{z-1/2}$ at $w\in S$. As $L^S(z,\bar\nu)=\overline{L^S(z,\nu)}$, this gives the relation with $C_z=\prod_w\abs{\calO_w/\mathfrak D_{E_w}}^{z-1/2}\prod_\tau\Gamma_\C(z+\abs{c_\tau})/\Gamma_\C(1-z+\abs{c_\tau})$. The values are nonzero by the Euler product for $z\ge2$ and by Lemma~\ref{lem:prj-edge}(1) at $z=1$, and $\prod_{w\in S}\abs{k_w}=\Nm(\Sigma)^2$, $\sum_{z\le n}(2z-1)=n^2$ give~\eqref{eq:gen-functional}.
\end{proof}

\subsection{Local lines and multiplicity one}\label{subsec:gen-lines}

At $w\in\Sigma_\vartheta$ let
\begin{equation}\label{eq:gen-local-characters}
 \chi_+=\beta^{\rm BC}_w\upsilon_w^{-n_+}\,,\qquad\chi_-=(\alpha/\beta)^{\rm BC}_w\upsilon_w^{-n_-}\,,\qquad\chi_0=\chi_+\chi_-=\alpha^{\rm BC}_w\upsilon_w^{-n_{\mathcal M}}
\end{equation}
be the components of the splitting characters of $\mathcal D_+$, $\mathcal D_-$, $\mathcal M_j$~\eqref{eq:row-splitting}. The character $\chi_0$ is $\lambda_\vartheta^{-1}$ on the units, and the same formulas define Hecke characters~$\chi_\pm$. For locally constant compactly supported $\phi$ on the full-rank $n_+\times n_{\mathcal M}$ and $\psi$ on the full-rank $n_{\mathcal M}\times n_-$ matrices, and $\mathfrak g\in\GL_{n_{\mathcal M}}(E_w)$, put
\begin{align*}
 J_+\phi(\mathfrak g)&=\chi_+(\det\mathfrak g)^{-1}\abs{\det\mathfrak g}^{n_+/2}\int_{\GL_{n_+}(E_w)}\phi(yX_0\mathfrak g)\,\chi_0(\det y)^{-1}\abs{\det y}^{n_{\mathcal M}/2}\,\dd y\,,\\
 J_-\psi(\mathfrak g)&=\chi_-(\det\mathfrak g)\abs{\det\mathfrak g}^{-n_-/2}\int_{\GL_{n_-}(E_w)}\psi(\mathfrak g^{-1}Y_0y)\,\chi_0(\det y)^{-1}\abs{\det y}^{n_{\mathcal M}/2}\,\dd y\,.
\end{align*}

\begin{lemma}[Local lines]\label{lem:gen-local-lines}
\begin{enumerate}[label=(\alph*)]
\item At $w\in\Sigma_\vartheta$, $J_\pm$ converge and transform under block upper triangular matrices, with diagonal blocks $B\in\GL_{n_-}$ and $A\in\GL_{n_+}$, by $\abs{\det B}^{n_+/2}\abs{\det A}^{-n_-/2}$ times $\chi_+(\det B)^{-1}\chi_-(\det A)$. The local functions of a pair as in Definition~\ref{def:gen-periods}(1) satisfy $J_+\phi=J_-\psi$, and every functional invariant under the Weil action of the integrating group factors through $J_+$, resp.~$J_-$.
\item If $\Phi^0_+\ne0$, the random variables $\Phi^0_\pm(\mathbf x)$, $\mathbf x$ a Haar-distributed point of $[\U(\mathcal M_j)]$, lie in the discrete spectrum of $L^2([\U(\mathcal M_j)])$, and every irreducible~$\pi$ onto which one of them projects is: at a real place~$\tau$ the unitary highest weight module whose highest weight, expressed through conjugate matrices, is
\begin{equation}\label{eq:gen-highest-weight}
 \lambda_\tau=\bigl(d_\tau^{\,2m},0^{n_+};(n_++d_\tau)^m\bigr)\qquad(\text{$\beta$ having weight $-d_\tau$ at~$\tau$ by Lemma~\ref{lem:gen-data}})\,;
\end{equation}
at a finite place outside $\Sigma_\vartheta\cup\bar\Sigma_\vartheta$ the spherical representation whose base change has parameter $\Psi=\chi_+^{-1}[n_-]\boxplus\chi_-[n_+]$, $[s]$ being the $s$-dimensional representation of the Arthur~$\SL_2$; at $w\in\Sigma_\vartheta$ the normalized induction of $(\chi_+^{-1}\circ\det)\otimes(\chi_-\circ\det)$ from the block parabolic, which is irreducible. In each irreducible subspace isomorphic to~$\pi$ the two projections lie on one line of $\bigotimes_v\pi_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The $J_\pm$ are Haar integrals of the split Weil actions, so invariance of Haar measure gives the transformation law ($X_0p=AX_0$, $p^{-1}Y_0=Y_0B^{-1}$, $\chi_0=\chi_+\chi_-$). At an integral representative~$g$ of a coset of the parabolic, the support condition forces the integrating matrix into the integral group, so $J_+\phi(g)=\chi_+(\det g)^{-1}\phi(X_0g)$ and $J_-\psi(g)=\chi_-(\det g)\psi(g^{-1}Y_0)$, equal by~\eqref{eq:gen-partner}. On a chart of the frame bundle with a fixed invertible minor, an invariant functional, its character removed, is translation invariant in one factor, hence a multiple of Haar measure.

(b) At each real place both vectors have compact weight~$\lambda_\tau$. Both are killed by the compact raising operators. A Casimir identity and positivity of second moments carry the vanishing of the noncompact lowering operators from~$\Phi^0_+$ to~$\Phi^0_-$. On the Fock model of an $n_{\mathcal M}\times r_1$ array, with $T_{ac}=\sum_uz_{au}\partial_{cu}$, $S_{uv}=\sum_az_{au}\partial_{av}$ and $E_0=\tr T$, one has $\sum T_{ac}T_{ca}-\sum S_{uv}S_{vu}=(n_{\mathcal M}-r_1)E_0$. After $(z,\partial)\mapsto(\partial,-z)$ on the negative coordinates, $\mathfrak{gl}_{n_{\mathcal M}}$ and the integrating algebra act by $-T^t+d_\tau$, $S+h$ on the definite and by $T+h+d_\tau$, $-S^t-h$ on the indefinite side, where $h=m-d_\tau$. The integrating generators kill the periods, since a derivative of a mean at a Haar-distributed point along a one-parameter subgroup vanishes by the invariance of the Haar law (Lemma~\ref{lem:gen-majorants}(c)). So the Casimir element $C_N=\sum E_{ac}E_{ca}$ ($E_{ac}$ the matrix units) acts by $n_+h^2-n_+h(n_--2d_\tau)+n_{\mathcal M}d_\tau^2$ on~$\Phi^0_+$ and by $n_-h^2-n_-h(n_++2h+2d_\tau)+n_{\mathcal M}(h+d_\tau)^2$ on~$\Phi^0_-$, equal as $n_{\mathcal M}=n_++n_-$. As right translations preserve the Haar law, $E_{ac}^*=-E_{ca}$ ($a$ positive, $c$ negative) on $L^2$ of~$\mathbf x$, so the sum of second moments $\sum_{a+,c-}\E\abs{(E_{ac}v)(\mathbf x)}^2=\frac12\E\bigl[\overline{v(\mathbf x)}\,\bigl((C_K+\sum_{a+,c-}(E_{aa}-E_{cc})-C_N)v\bigr)(\mathbf x)\bigr]$ ($C_K$ the compact part) is the same multiple of $\E\abs{v(\mathbf x)}^2$ for both. Since it vanishes for~$\Phi^0_+$, a polynomial in variables corresponding to positive coordinates, each term vanishes for~$\Phi^0_-$: $E_{ac}\Phi^0_-=0$, and highest weight lines are one-dimensional (Poincar\'e--Birkhoff--Witt).

The fixed infinitesimal character confines the real parameter of a continuous family~\cite[VI.2.1 and VI.2.6]{MWSpectral} to finitely many points, so the spectrum is discrete. At the finite places $\pi_v$ is a local theta lift of the trivial representation, given at split places by~\cite[Thm.~1]{Minguez2008} and at inert places, where the unimodular lattices split (Lemma~\ref{lem:gen-classification}(b)), by~\cite[Def.~2.8, Thm.~1.1(1)]{Liu2021} (conductor-zero additive character, trivial splitting, any residue characteristic), both giving~$\Psi$. At~$\Sigma_\vartheta$ the quotient factors through $J_\pm$, with image the induction, irreducible by~\cite[\S0.2, Corollary, p.~51]{Bernstein1984}, and the $J_\pm$ give one intertwiner, a scalar.
\end{proof}

\begin{lemma}[Multiplicity one]\label{lem:gen-multiplicity-one}
An irreducible~$\pi$ in the discrete spectrum of $L^2([\U(\mathcal M_j)])$ whose base change has the parameter~$\Psi$ of Lemma~\ref{lem:gen-local-lines} at almost all places occurs at most once. The same holds on $\U(\mathcal D_-)$ for the parameter $\upsilon^{4m}[m]\boxplus\upsilon^m[2m]$ and on $\U(I_{3m})$ for $\upsilon^{2m}[m]\boxplus\upsilon^{-m}[2m]$.
\end{lemma}

\begin{proof}
Let $n$ be the dimension of the space, even by Lemma~\ref{lem:gen-data}, $R>n$, and $\U(2R+1)$ the quasi-split unitary group of a skew-Hermitian space with $R$ hyperbolic planes and an anisotropic line, with splitting characters $1$ and~$\upsilon$. (i) Li's stable-range inequality~\cite[Thm.~3.1]{ChenZou2021} (even source dimension below the Witt index~$R$ of the quasi-split odd target, compatible splitting characters) bounds the multiplicity of~$\pi$ by that of the restricted tensor product $\theta(\pi)$ of its local theta lifts in the discrete spectrum of $\U(2R+1)$. (ii) By~\cite[Thm.~3.3 and (4.2)]{ChenZou2021} and~\cite[Theorem~4.4]{JacquetShalika1981II}, $\theta(\pi)$ has the parameter $(\chi_+^{-1}\upsilon^{-1})[n_-]\boxplus(\chi_-\upsilon^{-1})[n_+]\boxplus1[2R+1-n]$, with blocks of distinct dimensions and the parities of an elliptic parameter.

(iii) Its local packets have no repeated member: $\Prob(a(\mathbf V)\simeq a(\mathbf V'),\,\mathbf V\ne\mathbf V')=0$ for independent uniform occurrences $\mathbf V,\mathbf V'$ in a local packet, $a$ giving their representations. At finite nonsplit places the parameter is trivial on the Deligne~$\SL_2$, so the packets are the Aubert duals of tempered packets~\cite[Thm.~5.9]{LiuLoShahidi2024}. Tempered packets have no repeated member~\cite[Thm.~2.5.1(b)]{Mok2015}, and the Aubert involution is injective on irreducibles~\cite[Theorem~3.1(4),(6), with the sign convention following (6)]{Ban2002Aubert}. Split packets are singletons, the group being a general linear group there. At a real place~$\tau$ the parameter $u^{2d_\tau+n_+-1}[n_-]\oplus u^{-m-1}[n_+]\oplus1[2R+1-n]$, $u(x)=x/\abs x$, has singular infinitesimal character, and~\cite[Thm.~1.3]{MoeglinRenard2019}, which covers every Arthur packet of a real unitary group, singular infinitesimal character included, gives multiplicity one.

(iv) Arthur's multiplicity formula for quasi-split unitary groups~\cite[Thm.~2.5.2]{Mok2015} assumes the stabilization of the twisted trace formula. Halleck-Dub{\'e}~\cite[Thm.~1.4, \S1.14, Thm.~16.6]{HalleckDube2026} proves the weighted fundamental lemmas and explains why they suffice for global stabilization even with finitely many exceptional places. The proof of the multiplicity formula uses the stabilization only for test functions that are arbitrary at a finite set of places, and we take this set to contain the exceptional places. Then the weighted fundamental lemma is used only at hyperspecial places outside this set, and at the added places the local characters enter the mean below in the same way as at the other places. The formula writes the multiplicity of~$\theta(\pi)$ as a sum over the families of labels of packet members isomorphic to its local components. Each term is the mean $\E[\overline{\varepsilon_\psi(\mathbf s)}\prod_v\eta_v(\mathbf s)]$ at one uniformly distributed element~$\mathbf s$ of the component group~$\mathcal S_\psi$, shared by all places, where $\varepsilon_\psi$ is the sign character and $\eta_v$ the composite of the label at~$v$ with $\mathcal S_\psi\to\mathcal S_{\psi_v}$. Such a mean is $1$ or~$0$ (Lemma~\ref{lem:dict-phase}(1)). By~(iii) at most one family occurs, so the multiplicity of $\theta(\pi)$, and by~(i) that of~$\pi$, is at most one. The other two groups are treated in the same way with the stated parameters, whose blocks again have distinct even lengths and characters trivial on the ideles of~$F$, and whose real exponent and length pairs are $(4m-1,m)$, $(m-1,2m)$, resp.\ $(2m-1,m)$, $(-m-1,2m)$, followed by $(0,2R+1-3m)$.
\end{proof}

\subsection{Proportionality of the two theta lifts}\label{subsec:gen-periods}

\begin{lemma}\label{lem:dict-common-scalar}
Let $\mathbf v,\mathbf v'$ be independent random elements with the same law. Let $F_1,F_2$ be measurable with $\E\abs{F_i(\mathbf v)}^2<\infty$ for $i=1,2$. Suppose $\E\abs{F_2(\mathbf v)}^2>0$. Put $c_\star=\E[F_1(\mathbf v)\overline{F_2(\mathbf v)}]/\E\abs{F_2(\mathbf v)}^2$. Then
\begin{equation}\label{eq:dict-two-copies}
 \tfrac12\E\abs{F_1(\mathbf v)F_2(\mathbf v')-F_1(\mathbf v')F_2(\mathbf v)}^2=\E\abs{F_2(\mathbf v)}^2\,\E\abs{F_1(\mathbf v)-c_\star F_2(\mathbf v)}^2\,,
\end{equation}
so the two-copy expression vanishes if and only if $F_1(\mathbf v)=c_\star F_2(\mathbf v)$ almost surely.
\end{lemma}

\begin{proof}
Expand both sides and use independence.
\end{proof}

\begin{proposition}[Proportionality of the theta lifts]\label{prop:gen-proportionality}
For every twist~$\vartheta$, family of matrices and pair of functions (Definition~\ref{def:gen-periods}), $\Phi_-=\gamma_1(\vartheta)\Phi_+$ on $\U(\mathcal M_j)(\A_F)$, where, for a Haar-distributed point~$\mathbf x$ of $[\U(\mathcal M_j)]$,
\begin{equation}\label{eq:gen-gamma1}
 \gamma_1(\vartheta)=\frac{\E\bigl[\overline{\Phi^0_+(\mathbf x)}\,\Phi^0_-(\mathbf x)\bigr]}{\E\abs{\Phi^0_+(\mathbf x)}^2}\,,\qquad\E\abs{\Phi^0_+(\mathbf x)}^2>0\,,\qquad\abs{\gamma_1(\vartheta)}^2=\frac{C_{\rm out}}{\Pi_{\Sigma_\vartheta}(\nu_1,l_1)}\,,
\end{equation}
and $C_{\rm out}\ge0$ does not depend on~$\vartheta$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:gen-doubling} applies to $(\mathcal D_\pm,\mathcal M_j)$ with the base data (Lemma~\ref{lem:gen-data}), $\xi=\nu_1^{\rm BC}$ and a nonzero invariant definite real vector. The reference pair is fixed by $\GL_{n_\pm}(\calO_w)$ at $w\in\Sigma_\vartheta$: these groups act, as in~$J_\pm$, by translation times $\chi_0(\det)^{-1}$, translation multiplies the reference pair by $\lambda_\vartheta(\det)^{-1}$, and $\chi_0=\lambda_\vartheta^{-1}$ on the units. In the quotient of the two moments all factors except the $L$-values at $1-l_1,\dots,l_1$ cancel or do not depend on~$\vartheta$. Indeed, at $w\in\Sigma_\vartheta$ the factor $c_{r_1}$ of the probability of the support times $b_{r_1,w}(s_1)=c_{n_{\mathcal M}-r_1}/c_{n_{\mathcal M}}$ (at~$q_w$) is, for $r_1=n_\pm$ alike, the probability $c_{n_+}c_{n_-}/c_{n_{\mathcal M}}$ that the upper left $n_-\times n_-$ block of a uniform element of $\GL_{n_{\mathcal M}}(k_w)$ is invertible (given this block, a uniform matrix has a uniform Schur complement). Lemma~\ref{lem:gen-winding-functional}(3), for $\nu_1^{\rm BC}$ tame and ramified exactly at $\Sigma_\vartheta\cup\bar\Sigma_\vartheta$ (Lemma~\ref{lem:prj-type-characters}), gives $\E\abs{\Phi^0_-(\mathbf x)}^2=C_{\rm out}\E\abs{\Phi^0_+(\mathbf x)}^2/\Pi_{\Sigma_\vartheta}(\nu_1,l_1)$ with $\E\abs{\Phi^0_+(\mathbf x)}^2>0$. By Lemma~\ref{lem:dict-common-scalar}, with $F_1=\Phi^0_-$, $F_2=\Phi^0_+$ and an independent copy of~$\mathbf x$, the identity $\Phi^0_-=\gamma_1(\vartheta)\Phi^0_+$ is the vanishing of the two-copy expression, that is, $\Phi^0_\pm(\mathbf x)$ lie on one line of~$L^2$. For $\Phi^0_-\ne0$ this is Lemma~\ref{lem:gen-local-lines}(b) with Lemma~\ref{lem:gen-multiplicity-one}, and it holds everywhere by continuity (Lemma~\ref{lem:gau-quotient}(3)).

For a general family of matrices, both real polynomials are one polynomial in the $\wedge^{2m}\eta_{\tau,i}$ (as $\det(\eta Y)$ and $\det\binom\eta Z$ pair $\wedge^{2m}\eta$ with the column product of~$Y$ and with $\wedge^{2m}\ker Z$), on which $k\in\mathrm{SU}(n_++2m)$ acts on both sides by $\wedge^{2m}k$. The translates of $((\wedge^{2m}k)e_1\wedge\dots\wedge e_{2m},\cdot\,)^{d}$ span the degree-$d$ Pl\"ucker polynomials, by the Gaussian reproducing formula $h(Y')=c'\,\E[h(\mathbf Y)\det(\mathbf Y^*Y')^{d}]$, $c'\ne0$, for a standard Gaussian matrix~$\mathbf Y$ (Lemma~\ref{lem:gau-reproducing}, averaged over a Haar-distributed element of $\U(2m)$). Thus the polynomials attached to any such family are linear combinations of translates of the polynomials attached to the reference family, with the same coefficients for both periods. Lemma~\ref{lem:gen-partner}(a) gives the corresponding statement for the pairs of Definition~\ref{def:gen-periods}(1).
\end{proof}

Let $\mathcal G$ be the auxiliary cusp form of Lemma~\ref{lem:sep-carrier} on $\U(\mathcal D_-)$ and, for a twist~$\vartheta$, let $\vartheta'=\chi_{\mathrm t}^{\,j}\vartheta$, of weight zero, with tame base change ramified exactly at $\Sigma_\vartheta\cup\bar\Sigma_\vartheta$. Let $\Xi_{\vartheta'}=\vartheta'(\det)\,\Xi_1$ be the theta lift of the constant from $\U(I_m)$ to $\U(I_{3m})$ with the vacuum vector at the finite places, the Gaussian at the real places, and $\vartheta'$, $1$ attached to $I_m$, $I_{3m}$. Let $\Upsilon_{\vartheta'}$ be the class sum over $[\U(I_{3m})]$ of the functions $\Xi_{\vartheta'}(c)\,\theta(\cdot,c)$ on $\U(\mathcal D_-)(\A_F)$. Here $\theta$ is the kernel of $(\mathcal D_-,I_{3m})$ with $\upsilon_{\U(1)}^m$, $\vartheta'$ attached, the vacuum vector outside~$\Sigma_\vartheta$, the Gaussian at the real places and the local Schwartz function supported on invertible integral matrices and given there by $X\mapsto\vartheta'^{\rm BC}_w(\det\bar X)$ at $w\in\Sigma_\vartheta$. Let $\mathbf x_-$ be a Haar-distributed point of $[\U(\mathcal D_-)]$.

\begin{proposition}[The auxiliary cusp form as a class sum]\label{prop:gen-fixed-carrier}
For every twist~$\vartheta$, $\Upsilon_{\vartheta'}\ne0$ and $\mathcal G=\gamma_2(\vartheta')\Upsilon_{\vartheta'}$, where $\gamma_2(\vartheta')=\E[\overline{\Upsilon_{\vartheta'}(\mathbf x_-)}\,\mathcal G(\mathbf x_-)]/\E\abs{\Upsilon_{\vartheta'}(\mathbf x_-)}^2$ and, with $C_m>0$ independent of~$\vartheta$,
\begin{equation}\label{eq:gen-gamma2}
 \abs{\gamma_2(\vartheta')}^2=\frac{C_m}{\Pi_{\Sigma_\vartheta}(\vartheta'^{-1}\upsilon_{\U(1)}^m,m)\,\Pi_{\Sigma_\vartheta}(\vartheta'\upsilon_{\U(1)}^{m/2},m/2)}\,.
\end{equation}
\end{proposition}

\begin{proof}
We use the following fact. Let $\sigma$ be an irreducible representation of $\U(\mathcal{Y})(\A_F)$ on automorphic forms. Suppose that, for the Schwartz functions of a subspace stable under both groups, the theta lifts to~$\U(\mathcal{Y}')$ of the forms of~$\sigma$ lie in $L^2([\U(\mathcal{Y}')])$, and that one of them projects nontrivially onto an irreducible subspace~$\pi$. Pairing the lifts with~$\pi$ gives a nonzero functional on the subspace tensored with $\sigma$ and~$\bar\pi$, invariant under both groups. So $\pi_v$ is a local theta lift of~$\sigma_v^\vee$ at every finite place~$v$ at which the subspace contains all local Schwartz functions.

The form $\Xi_1$ is nonzero by Proposition~\ref{prop:prj-rallis}, as $3m>2m$. Its finite data are vacuum vectors and its splitting characters $\upsilon^{-m}$, $\upsilon^{-3m}$ are unramified, so $\Xi_1$ is fixed by the stabilizer of $\widehat\calO_E^{\,3m}$. At a real place the compact group $\U(3m)$ acts on the Gaussian, hence on~$\Xi_1$, by a character. Let $\pi$ be an irreducible subspace of $L^2([\U(I_{3m})])$ onto which $\Xi_1$ projects nontrivially. By the fact above, for all Schwartz functions and $\sigma$ trivial, $\pi_v$ is, at a finite place~$v$, the spherical local theta lift of the trivial representation. It is given by~\cite[Thm.~1]{Minguez2008} at split~$v$ and by~\cite[Def.~2.8, Thm.~1.1(1)]{Liu2021} at inert~$v$, and its base change has the parameter $\upsilon^{2m}[m]\boxplus\upsilon^{-m}[2m]$. At a real place $\pi_\tau$ is the character of~$\U(3m)$ above. These components do not depend on~$\pi$, so Lemma~\ref{lem:gen-multiplicity-one} leaves one such~$\pi$. It contains~$\Xi_1$, which is a pure tensor since the spherical vectors of each~$\pi_v$ form a line. Multiplication by $\vartheta'(\det)$ and complex conjugation preserve multiplicities, so $\Xi_{\vartheta'}$ and $y=\overline{\Xi_{\vartheta'}}$ are also pure tensors in irreducible representations of multiplicity one.

Both $\mathcal G$ and $\Upsilon_{\vartheta'}$ are fixed by~$\mathsf K_{\mathcal D_-}$. For~$\mathcal G$ this is Lemma~\ref{lem:sep-carrier}(2). For~$\Upsilon_{\vartheta'}$ the data are vacuum vectors with unramified characters outside $\Sigma_\vartheta\cup\bar\Sigma_\vartheta$. At $w\in\Sigma_\vartheta$ an element $\mathsf k\in\GL_{3m}(\calO_w)$ of $\U(\mathcal D_-)(F_v)$ multiplies the local Schwartz function by $\vartheta'^{\rm BC}_w(\det\mathsf k)$ and acts through the inverse of the splitting character $\upsilon^{-3m}\vartheta'^{\rm BC}$ of~$I_{3m}$~\eqref{eq:nor-split}, and the two factors cancel. Both functions are holomorphic of the weight $\kappa=(0^{2m};(3m)^m)$: $\mathcal G$ by Lemma~\ref{lem:sep-carrier}(2), and $\Upsilon_{\vartheta'}$ because its real datum is the Gaussian, of this weight by Lemma~\ref{lem:sep-weights} as $\vartheta'$ has weight zero. Both are square-integrable, $\Upsilon_{\vartheta'}$ being rapidly decreasing (Proposition~\ref{prop:gen-doubling}(iii)). Their projections onto the continuous spectrum are again holomorphic of weight~$\kappa$, hence have the infinitesimal character of~$\pi_\kappa$ (Lemma~\ref{lem:sep-highest}). The continuous families take it at finitely many values of their real parameter~\cite[VI.2.1 and VI.2.6]{MWSpectral}, so these projections vanish. Let $\pi'$ be an irreducible subspace onto which $\mathcal G$ or $\Upsilon_{\vartheta'}$ projects nontrivially. Its real components are~$\pi_\kappa$, by Lemma~\ref{lem:sep-highest} for the projection, and its finite components are spherical. The form~$\mathcal G$ is the lift of the constant with the splitting characters $\upsilon^m$ of $\langle-1\rangle^m$ and $\upsilon^{-3m}$ of~$\mathcal D_-$, and all such lifts are square-integrable (Proposition~\ref{prop:prj-rallis}). So the fact above and the same citations give the base change parameter $\upsilon^{4m}[m]\boxplus\upsilon^m[2m]$ at every finite place. For~$\Upsilon_{\vartheta'}$ we apply the fact twice, to the Schwartz functions whose component at one place of~$\Sigma_{01}$, and then at another, is supported on invertible matrices. Their lifts decrease rapidly as in Proposition~\ref{prop:gen-doubling}(iii). So $\pi'_v$ is the equal-rank local theta lift of the contragredient of the component $\vartheta'_v(\det)\pi_v$ of~$\Xi_{\vartheta'}$. By~\cite[Thm.~1]{Minguez2008} with equal ranks at split~$v$, $\Sigma_\vartheta$ included, and by~\cite[Def.~2.8, Thm.~1.1(1)]{Liu2021} at inert~$v$, where $\vartheta'$ is unramified, this lift is $\vartheta'_v(\det)\pi_v$ twisted by $\upsilon^{2m}(\vartheta'^{\rm BC})^{-1}$. This character is the splitting character $\upsilon^{-m}$ of~$\mathcal D_-$ over that of~$I_{3m}$, so the parameter is again $\upsilon^{4m}[m]\boxplus\upsilon^m[2m]$. Thus all these~$\pi'$ are isomorphic, Lemma~\ref{lem:gen-multiplicity-one} leaves one of them, and it contains $\mathcal G$ and~$\Upsilon_{\vartheta'}$. In it the $\mathsf K_{\mathcal D_-}$-fixed vectors that are holomorphic of weight~$\kappa$ form a line, as the lowest $K$-type of~$\pi_\kappa$ occurs once~\cite{Schmid1975}. Hence $\mathcal G\in\C\,\Upsilon_{\vartheta'}$ if $\Upsilon_{\vartheta'}\ne0$.

Taking the pair $(I_{3m},\mathcal D_-)$ in this order conjugates the Weil representation, so $\Upsilon_{\vartheta'}$ is the conjugate of the function~$\Phi_y$ of Proposition~\ref{prop:gen-doubling}(iii) for the conjugate data. In the proof of that proposition, $c'_{\rm H}$ is the factor relating the residue to the ordinary integral, which depends only on the measures, times~$\inner yy$ when the local vectors~$y_v$ are unit vectors. As $\abs{\vartheta'}=1$, $\inner yy=\inner{\Xi_1}{\Xi_1}$, so $c'_{\rm H}$ does not depend on~$\vartheta$. At $w\in\Sigma_\vartheta$ the local integral is the probability $c_{3m}(q_w)$ that a Haar-distributed integral matrix is invertible, the phases of~$y_w$ and of the local Schwartz function canceling. Hence $\E\abs{\Upsilon_{\vartheta'}(\mathbf x_-)}^2$ is a positive factor independent of~$\vartheta$ times $\prod_{w\in\Sigma_\vartheta}c_{3m}(q_w)$ times the values of $L^S(z,(\vartheta'\upsilon_{\U(1)}^{m/2})^{\rm BC})$, $1-m/2\le z\le m/2$, and of $L^S(z,(\vartheta'^{-1}\upsilon_{\U(1)}^m)^{\rm BC})$, $1-m\le z\le m$, over $b^S_{3m}(0)$. At the place~$v$ below $w\in\Sigma_\vartheta$, $b_{3m,v}(0)=\prod_{i=1}^{3m}(1-q_w^{-i})^{-1}=c_{3m}(q_w)^{-1}$, as for $b_{r_1,w}(s_1)$ in the proof of Proposition~\ref{prop:gen-proportionality}. Hence $\prod_{w\in\Sigma_\vartheta}c_{3m}(q_w)/b^S_{3m}(0)$ is the reciprocal of the complete product $b_{3m}(0)$, which does not depend on~$\vartheta$. By Lemma~\ref{lem:gen-winding-functional}(3), $\E\abs{\Upsilon_{\vartheta'}(\mathbf x_-)}^2$ is therefore a fixed positive multiple of the denominator of~\eqref{eq:gen-gamma2}. So $\Upsilon_{\vartheta'}\ne0$, and $\abs{\gamma_2}^2=\E\abs{\mathcal G(\mathbf x_-)}^2/\E\abs{\Upsilon_{\vartheta'}(\mathbf x_-)}^2$ with $\mathcal G\ne0$ (Lemma~\ref{lem:sep-carrier}(1)).
\end{proof}

Let $\mathcal G_i$ be the lifts of the auxiliary cusp form of Definition~\ref{def:sep-lifts}. Write $\mathcal M_j=\mathcal Z_j\perp(-I_j)\perp\mathcal W^+$ with $\mathcal W^+=I_{3m-j}\perp I_{6m+1}\perp I_{3m}$, and identify the coordinates of~$\mathcal D_+$ with those of~$\mathcal M_j$ outside~$I_{3m}$, which are those of $\mathcal Z_j^{\rm pad}\perp I_{n_{\rm fl}}$ (Section~\ref{subsec:sep-fock}), in this order. For a triple~$i$ (Definition~\ref{def:sep-table}(1)) let $u$ be its residue matrix modulo~$\bar\pi_{01}^2$ and $h_i$ its class of $\U(I_{6m+1})$, the first two entries of the triple there. Write $Y_{h_i}$ for the fixed invertible matrix of that class. At $w\in\Sigma_{01}$ let $\varpi$ generate~$w$, and let $L_i$ be the lattice of row vectors generated by $\varpi\calO_w^{\,n_+}$, the last $n_{\rm fl}$ standard row vectors and lifts of the rows of~$u$ extended by zero to the last $n_{\rm fl}$ coordinates. Let $\mathsf K_{\mathcal D_+}$ be the stabilizer of $\widehat\calO_E^{\,n_+}$ in $\U(\mathcal D_+)(\A_{F,f})$, and $\mathsf K_i$ the group of its elements~$s$ that fix the standard basis vectors $e_{r+1},\dots,e_{n_+}$ of~$\mathcal D_+$ modulo~$\mathfrak m_\vartheta$ and satisfy $\rho s\equiv\rho$ modulo~$\varpi^2$ for $\rho\in L_i$ at every $w\in\Sigma_{01}$. The vector $c_{\rm line}(\vartheta,i,\mathfrak k)$, for a class~$\mathfrak k$ of $\U(\mathcal D_+)$ at level~$\mathsf K_i$, consists of the tableau coordinates (indexed by~$\mathsf t$) of
\begin{equation}\label{eq:gen-line}
 \theta_{(-I_j,\mathcal D_+)}(1,\mathfrak k)\sum_{c}\Xi_{\vartheta'}(c)\,\theta_{(\mathcal W^+,\mathcal D_+)}\bigl[f_u,\mathsf Q_{\mathsf t}\bigr]\bigl((1,h_i,c),\mathfrak k\bigr)\,,
\end{equation}
summed over the classes of $\U(I_{3m})$ as in~$\Upsilon_{\vartheta'}$, with $\beta$ attached to~$\mathcal D_+$ and to~$\mathcal W^+$ and $\upsilon_{\U(1)}^{j}$ to~$-I_j$. The first kernel has the Gaussian at the real places. On the columns of $-I_j$, $I_{3m-j}$ and~$I_{6m+1}$ the finite data of both kernels are the indicators of the integral matrices congruent to the inclusion modulo~$\mathfrak m_\vartheta$, and outside~$\Sigma_\vartheta$ they are the vacuum vector. On its last $3m$ columns the second kernel has the vacuum vector at~$Q_\vartheta$ and, at~$\Sigma_{01}$, the function
\begin{equation*}
 f_u(Y)=\sum_{k\in\GL_{3m}(R_0)}\psi'\bigl(\tr(u\bar Y_{\rm pad}k)\bigr)\ind_{\mathsf e}(Y_{\rm fl}k)
\end{equation*}
of the integral $n_+\times3m$ matrices~$Y$, where $Y_{\rm pad}$ and~$Y_{\rm fl}$ are the first $r+3m$ and the last $n_{\rm fl}$ rows, $R_0=\calO_E/\bar\pi_{01}^2$, $\psi'$ is the character of Lemma~\ref{lem:sep-fourier} and $\ind_{\mathsf e}$ is as in Definition~\ref{def:sep-lifts}. The real polynomial of the second kernel is~$\mathsf Q_{\mathsf t}$, the $\mathsf t$-th hook-normalized Fock coordinate (Lemma~\ref{lem:sep-fock}), in the variables of the columns of~$\mathcal Z_j$, of the Fock vector of~$\Phi_+$ (Definition~\ref{def:gen-periods}) for the following family of matrices~$\eta_{\tau,i}$. At each~$\tau$ it consists of the row selections of the minors $\det X^+_{\tau,q}$ of~$\mathsf P^{\rm line}_j$, each repeated as often as its exponent, and of the $J_{\tau,\nu}$-rows of $\tau(Y_{h_i})$ placed on the coordinates of~$I_{n_{\rm fl}}$. For a function $\mathfrak k\mapsto y(\mathfrak k)$ with values in that tableau space, let the weighted sum $K_{\rm coset}(y)$ be $c_+$ times the sum, over the classes~$\mathfrak k$ at level~$\mathsf K_i$, of the kernels at $(\cdot,\mathfrak k)$ of $(\mathcal Z_j,\mathcal D_+)$ with $\upsilon_{\U(1)}^{m-j}$, $\beta$ attached and the real polynomial with coordinates~$y(\mathfrak k)$. Here $c_+$ is the Haar measure of $\U(\mathcal D_+)(F\otimes_\Q\R)\,\mathsf K_{\mathcal D_+}$ for the measure of~\eqref{eq:gen-periods}. The finite datum of these kernels is the vacuum vector outside~$\Sigma_\vartheta$ and, at~$\Sigma_\vartheta$, the function $X\mapsto\lambda_\vartheta^{-1}(\det X_0)$, $X_0$ the first $r$ rows, on the integral $n_+\times r$ matrices congruent modulo~$\mathfrak m_\vartheta$ to the first $r$ columns of an element of~$\mathsf K_i$, and zero on the others.

\begin{lemma}\label{lem:gen-coset-scalar}
For every twist~$\vartheta$ and triple~$i$, $\mathcal G_i=\gamma(\vartheta)\,K_{\rm coset}\bigl(c_{\rm line}(\vartheta,i,\cdot)\bigr)$ on $\U(\mathcal Z_j)(\A_F)$, with $\gamma(\vartheta)=\gamma_1(\vartheta)\gamma_2(\vartheta')/\abs{\GL_{3m}(R_0)}$ and $\abs{\gamma(\vartheta)}^2=C_j/\Pi_j(\vartheta)$, $C_j\ge0$ independent of~$\vartheta$.
\end{lemma}

\begin{proof}
By Definition~\ref{def:sep-lifts} and Proposition~\ref{prop:gen-fixed-carrier},
\begin{equation*}
 \mathcal G_i(\mathfrak g)=\gamma_2(\vartheta')\vol([\U(\mathcal D_-)])\,\E\bigl[\Upsilon_{\vartheta'}(\mathbf x_-)\,\theta_i(\mathbf x_-,(\mathfrak g,1,h_i))\bigr]\,,
\end{equation*}
with the kernel~$\theta_i$ of Definition~\ref{def:sep-lifts}. Inserting the class sum defining~$\Upsilon_{\vartheta'}$ gives kernels of $(\mathcal D_-,\mathcal M_j)$ at $(c,\mathfrak g,1,h_i)$, with $\upsilon_{\U(1)}^m$ and $\chi_{{\rm car},j}\vartheta'=\alpha$ attached~\eqref{eq:row-mu}. Let $X$ and $Z$ be the rows of~$I_{3m}$ and of $\mathcal Z_j^{\rm pad}\perp I_{n_{\rm fl}}$, with $Z_{\rm pad}$ and~$Z_{\rm fl}$ as for~$Y$ above. As $\vartheta'^{\rm BC}=\lambda_\vartheta^{-1}$ on the units at~$\Sigma_\vartheta$ (Lemmas~\ref{lem:row-characters} and~\ref{lem:row-splitting}), the finite datum there is $\lambda_\vartheta^{-1}(\det X)g(Z)$, where $g(Z)=\psi'(\tr(u\bar Z_{\rm pad}))\ind_{\mathsf e}(Z_{\rm fl})$ at~$\Sigma_{01}$ and $g=1$ at~$Q_\vartheta$. As $n^-_\tau=d_\tau+n_++m$ and $d_\tau=n^+_\tau+d_0$, the real polynomial, that of~$\theta_i$, is the Fock vector of~$\Phi_-$ (Definition~\ref{def:gen-periods}) for the list defining~$\mathsf Q_{\mathsf t}$. Replacing~$g$ by~$f_u$, the sum of the functions $g(\cdot\,k)$ over $k\in\GL_{3m}(R_0)$, multiplies the integral by $\abs{\GL_{3m}(R_0)}$. Indeed, an integral lift of~$k$ in $\U(\mathcal D_-)$ acts on the datum by $g\mapsto g(\cdot\,k)$, its character canceling $\lambda_\vartheta^{-1}(\det k)$ as in the proof of Proposition~\ref{prop:gen-proportionality}, and it preserves the Haar law and~$\mathcal G$, which is $\mathsf K_{\mathcal D_-}$-invariant (Lemma~\ref{lem:sep-carrier}(2)). As $f_u(Yb)=f_u(Y)$ for $b\in\GL_{3m}(R_0)$, Lemma~\ref{lem:gen-partner}(b) ($\chi=\lambda_\vartheta^{-1}$, $f=f_u$) and Proposition~\ref{prop:gen-proportionality} give
\begin{equation*}
 \abs{\GL_{3m}(R_0)}\,\mathcal G_i(\mathfrak g)=\gamma_2(\vartheta')\sum_c\Xi_{\vartheta'}(c)\Phi_-((c,\mathfrak g,1,h_i))=\gamma_1(\vartheta)\gamma_2(\vartheta')\sum_c\Xi_{\vartheta'}(c)\Phi_+((c,\mathfrak g,1,h_i))\,,
\end{equation*}
where the datum of~$\Phi_+$ at~$\Sigma_\vartheta$ is $\Phi(Y,z)=\lambda_\vartheta^{-1}(\det z)f_u(z^{-1}Y)$.

For $s\in\mathsf K_i$ the last $n_{\rm fl}$ rows of~$s$ and the rows of $(u\;0)s$ are congruent modulo~$\varpi^2$ to those of the identity and of $(u\;0)$, so $f_u(sY)=f_u(Y)$. Hence~$\Phi$ is the sum of the translates $\omega(\kappa)\varphi_1$, $\kappa$ running over representatives of the cosets of~$\mathsf K_i$ in~$\mathsf K_{\mathcal D_+}$, of the $\mathsf K_i$-invariant function $\varphi_1(Y,z)=\lambda_\vartheta^{-1}(\det z)f_u(Y)$ on the matrices~$z$ congruent modulo~$\mathfrak m_\vartheta$ to elements of~$\mathsf K_i$, zero elsewhere. Translates have the same period. The real vector of~$\Phi_+$ transforms under $\U(\mathcal D_+)(F\otimes_\Q\R)$ by a character, as each determinant has degree one in each row of~$Z_\tau$, and this character is trivial on the diagonal torus (Lemma~\ref{lem:sep-weights}), hence trivial. So the period of~$\varphi_1$ is the Haar measure of $\U(\mathcal D_+)(F\otimes_\Q\R)\,\mathsf K_i$, which is $c_+/[\mathsf K_{\mathcal D_+}:\mathsf K_i]$, times the sum over the classes~$\mathfrak k$ at level~$\mathsf K_i$, whose stabilizers are trivial (Lemma~\ref{lem:prj-stabilizers}(1)), of the kernels with datum~$\varphi_1$ at $(\mathfrak k,(c,\mathfrak g,1,h_i))$. The function~$\varphi_1$ is the product of its restrictions to the columns of~$\mathcal Z_j$, $-I_j$ and~$\mathcal W^+$, which are the data above, and $\upsilon_{\U(1)}^{m-j}\upsilon_{\U(1)}^j\beta=\alpha$. Contracting the~$\mathsf Q_{\mathsf t}$ against the tableau basis (Lemma~\ref{lem:sep-fock}) therefore identifies $\sum_c\Xi_{\vartheta'}(c)\Phi_+((c,\mathfrak g,1,h_i))$ with $K_{\rm coset}(c_{\rm line}(\vartheta,i,\cdot))(\mathfrak g)$. The modulus follows from~\eqref{eq:gen-gamma1}, \eqref{eq:gen-gamma2} and~\eqref{eq:gen-Pi}.
\end{proof}

\subsection{Comparison maps}\label{subsec:gen-comparison}

The second map $\Gamma_\vartheta$ of Lemma~\ref{lem:one-arrow} is a sum of point functions: for $y\in\U(I_n)(\A_{F,f})$ and a vector~$v$ of the weight, $\delta_{y,v}$ is the form supported on the double coset of~$y$ with $\inner{\delta_{y,v}}{\phi}=\inner{v}{\phi(y)}$~\eqref{eq:row-class-sum}. We write $p_{01}=p_0p_1$, $\varsigma$ for the derivative scale of Lemma~\ref{lem:nor-scale}, and $\mathbb T$ for the direct sum of Definition~\ref{def:sep-table}.

\begin{lemma}\label{lem:tw-cayley}
Let $\mathcal{X}$ be a Hermitian space over~$E$, $\Lambda_\mathcal{X}$ an $\calO_E$-lattice in~$\mathcal{X}$, $\ell$ a prime and $y\in\U(\mathcal{X})(\A_{F,f})$. There is $\gamma\in\U(\mathcal{X})(F)$ such that $(\gamma y)_v$ preserves $\Lambda_\mathcal{X}\otimes_{\calO_F}\calO_{F_v}$ for every place $v\mid\ell$ of~$F$.
\end{lemma}

\begin{proof}
By the Cayley transform $X\mapsto(1-X)(1+X)^{-1}$ the connected group~$\U(\mathcal{X})$ is an $F$-rational variety, so $\U(\mathcal{X})(F)$ is dense in $\prod_{v\mid\ell}\U(\mathcal{X})(F_v)$ by weak approximation in the affine space of skew-Hermitian matrices. Take~$\gamma$ so close to the~$y_v^{-1}$ that each $\gamma y_v$ lies in the open stabilizer of the local lattice.
\end{proof}

\begin{lemma}\label{lem:gen-integral-scalar}
Let $\vartheta$ be a twist.
\begin{enumerate}
\item[(a)] Let $\theta$ be the kernel of a definite pair of dimensions $u_1,v_1$, $n_1=u_1v_1$, with the Fock vector of a homogeneous integral polynomial of degree~$h$ and a finite datum integral away from~$q_\vartheta$. Suppose that the finite datum is supported on the standard lattice and constant on the cosets of its product with an ideal of depth $b_{\rm dep}\ge1$ at~$\Sigma_{01}$ and of depth at most one at~$Q_\vartheta$, and trivial elsewhere. Let $U=p_{01}^{b_{\rm dep}}$ and $C(u_1,v_1,h)=U^{2n_Fn_1}c_{\rm vac}^{\,n_1}(Ud\varsigma)^{h}$, with $c_{\rm vac}$ of Lemma~\ref{lem:nor-vacuum}. Then $C(u_1,v_1,h)\theta$ is integral on arguments integral above~$p$ at every prime $p\nmid q_\vartheta$, $p=d$ included. If $b_{\rm dep}=2$, $u_1,v_1\le40k$, $Q_\vartheta=\varnothing$, $h\le p_{01}$, and $M_1$, $B_1$ bound all conjugates of the finite datum and of the polynomial on the polydisk of radius~$p_{01}^4$, all conjugates of the values of $C(u_1,v_1,h)\theta$ at finite adelic arguments are at most $e^{O(x_1)}M_1B_1$.
\item[(b)] There are integers $d'\le(10m+1)\sum_\tau d_\tau$ and $1\le H\le(d'!)^3$, depending only on~$j$, such that $H\mathsf Q_{\mathsf t}$ is homogeneous of degree~$d'$ in the variables outside the first columns, with coefficients in the ring generated by the conjugates of the entries of~$Y_{h_i}$, for every~$\mathsf t$. If these entries and variables have conjugates at most $p_{01}^4$, $(\mathsf Q_{\mathsf t})_{\mathsf t}$ has norm at most $p_{01}^{80m\sum_\tau d_\tau}$.
\item[(c)] For every class of a self-dual lattice in~$I_{l'}$, the lattice of the class contains an $E$-basis of~$E^{l'}$ whose entries have all conjugates at most $6dN_1(n_Fl')^2$, less than $p_{01}^4$ for $l'=6m+1$.
\item[(d)] There is $c_j\ne0$, depending only on~$j$, such that for every twist~$\vartheta$, triple~$i$ and class~$\mathfrak k$ the vector $\overline{c_j\,c_{\rm line}(\vartheta,i,\mathfrak k)}$ is integral above every $p\nmid q_\vartheta$ and, if $Q_\vartheta=\varnothing$, has squared norm at most $e^{rB_0}$ at every $\sigma\in\Aut\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $\iota\colon\C\to\Qbar_p$ with $p\nmid q_\vartheta$. At $w\in\Sigma_{01}$ let $L$ be the standard lattice of the Schr\"odinger model, of rank~$n_1$, and $L^\vee$ its dual. For $a\in L$, $\ind_{a+\varpi^{b_{\rm dep}}L}$ is the translate by~$a$ of the mean of the modulations $U(p^\vee)\ind_L$~\eqref{eq:nor-heisenberg} at a uniformly distributed $p^\vee\in\varpi^{-b_{\rm dep}}L^\vee/L^\vee$ (Lemma~\ref{lem:dict-phase}(1)). So the datum at~$w$ is $[L:\varpi^{b_{\rm dep}}L]^{-1}$ times a combination of Heisenberg translates of the vacuum vector by vectors~$\gamma$ with $\varpi^{b_{\rm dep}}\gamma$ integral, the coefficients being its values times roots of unity. The same holds at~$Q_\vartheta$ with depth one. The indices multiply to $U^{n_Fn_1}$ over~$\Sigma_{01}$ and to a unit at~$p$ over~$Q_\vartheta$. Hence $U^{n_Fn_1}c_{\rm vac}^{\,n_1}$ times the finite datum is an $\iota$-integral combination of vectors $U_f(\gamma)v^\circ$~\eqref{eq:siz-moved} with $U\gamma$ integral above~$p$, and the Weil action at arguments integral above~$p$ keeps this form, as in the proof of Lemma~\ref{lem:siz-jets}(2). For a homogeneous polynomial~$\mathsf P$ of degree~$h$, $(Ud\varsigma)^h\mathsf P(\partial)H_v(0)=\mathsf P(\partial)\bigl[v^\sharp(Ud\varsigma_1\,\cdot\,)\bigr](0)$ (Lemma~\ref{lem:nor-scale}). For $p\ne d$ this is integral by Lemma~\ref{lem:siz-jets}(1) with $\varkappa=U$ and $c'=Ud$. For $p=d$, which is prime to $2N_1U$, Lemma~\ref{lem:nor-vacuum}(2) and~\eqref{eq:nor-translate} write $v^\sharp$ as a combination with root-of-unity coefficients of products of translates $U_y\theta_{\rm hp}=S_y\theta_{\rm hp}$ along the Parseval frame of~\eqref{eq:nor-frame}, at torsion points~$y$ of order prime to~$d$. By Lemma~\ref{lem:div-elliptic}(1) and its proof, $S_y$ and~$\wp_0$ are power series over~$O$ in a parameter on which $\dd/\dd z$ acts integrally, and $(\log\theta_{\rm hp})''=A-\wp_0$ with $v(A)\ge-\frac12$. So the $k$-th derivative of $U_y\theta_{\rm hp}$ at~$0$, an integral polynomial in the cumulants, which have $v\ge-\frac12$ in order two and $v\ge0$ in higher orders, has $v\ge-k/4$. In the variable of $v^\sharp(Ud\varsigma_1\,\cdot\,)$ the frame forms have coefficients of valuation at least $v(d)=1$, $\varsigma_1$ being a unit at~$d$ (Lemmas~\ref{lem:nor-scale} and~\ref{lem:nor-period}(2)). This gives the integrality, a fortiori with the factor $U^{2n_Fn_1}$.

For the bound we may assume that $\sigma$ fixes~$K$, composing with complex conjugation. The combination above, times $U^{n_Fn_1}$, has coefficients of absolute sum at most $M_1U^{3n_Fn_1}$ after~$\sigma$. The Weil action at a finite adelic argument maps its vectors to vectors~$v$ of the form~\eqref{eq:siz-moved}. For each of these, Lemma~\ref{lem:siz-vacuum} gives $\sigma\bigl(\mathsf P(\partial)[v^\sharp(Ud\varsigma_1\,\cdot\,)](0)\bigr)=\mathsf P^\sigma(\partial)[\mathsf J(s\,\cdot\,)](0)$ with $s=c_\sigma\sigma(Ud/\bar\pi_{01})$ and $\sup_ze^{-\abs z^2}\abs{\mathsf J(z)}^2\le\exp(x^{O(1)})$, as $n_1\le(40k)^2\le x^{12}$. Here $\abs s^2=\mathrm{rd}_E\,e^{-\ell_d}U^2d^2/(2\pi)$ (Lemma~\ref{lem:auxiliary-primes}(3)), so $\abs s\sqrt{2h+2}\le p_{01}^4$ for $U=p_{01}^2$ and $h\le p_{01}$ (Lemma~\ref{lem:sizes}(2),(5)). Lemma~\ref{lem:gau-reproducing}(1) then bounds the derivative by $(2h+2)^{n_Fn_1}\exp(x^{O(1)})B_1$. The factors other than $M_1B_1$ have logarithm $x^{O(1)}\le x_1$ (Lemma~\ref{lem:sizes}(1)).

(b) At each~$\tau$ the determinant product is $\prod_i\det\binom{\eta_{\tau,i}}{Z_\tau}$ (Definition~\ref{def:gen-periods}) for the family of matrices associated to~$\mathsf P^{\rm line}_j$. As $\det(\eta Y_\tau)$ is $\det X^+_{\tau,q}$ or a minor of~$\tau(Y_{h_i})$, $\kappa^+_\tau(q)$ of the~$\eta_{\tau,i}$ are the coordinate rows of the vectors $q,\dots,k+j-2$ of~$\mathcal Z_j$ and of $2m+q+1-k-j$ vectors of $I_{3m-j}$, for $k-1\le q\le k+j-2$, and $d_0$ are rows of~$\tau(Y_{h_i})$ placed on $I_{6m+1}$. The first columns are those of the $k+j-1$ positive vectors of~$\mathcal Z_j$, so the rows of~$Z_\tau$ meet the first $h$ of them, $h=q\ge k-1$, resp.\ $h=k+j-1$. Laplace expansion along these $h$ columns writes each determinant as a sum of flag minors of height~$h$ in the first columns times integral polynomials in~$\eta_{\tau,i}$ and the other variables, of degree $n_+-h\le10m+1$ in the latter. Straightening (Lemma~\ref{inp:nor-gl}(2)) writes the product as $\sum_{\mathsf t}Q_{\mathsf t}v_{\mathsf t}$, over the standard monomials~$Q_{\mathsf t}$ of the shape~$\kappa$ with these column heights, with $v_{\mathsf t}$ homogeneous of degree $d'=\sum(n_+-h)\le(10m+1)\sum_\tau d_\tau$ in the other variables and coefficients in the ring of the statement. By Lemma~\ref{lem:sep-fock} and the remark after it, $\mathsf Q=\Gamma_{\rm W}^{-1}v$, and the norm of $(\mathsf Q_{\mathsf t})_{\mathsf t}$ is $(\mathsf Q^*\Gamma_{\rm W}\mathsf Q)^{1/2}$, the invariant norm of the product.

Let $\kappa^\vee$ be the shape with the column heights $n_+-h$, of $d'$ boxes, and pad the first columns to a square matrix~$X$ of order~$n_+$. For invertible $X$, $Y$ put $X'=X^{-{\rm t}}w_0$ and $Y'=Y^{-{\rm t}}w_0$, where $w_0$ reverses the order of the columns. Jacobi's identity for complementary minors gives $\det(Y^*X)_{[h]}=\det(Y^*X)\det(Y'^*X')_{[n_+-h]}$ for leading principal minors, and shows that $\det X$ times a flag minor of~$X'$ of height $n_+-h$ is, up to sign, a flag minor of~$X$ of height~$h$. With $N_\kappa$ the number of columns of~$\kappa$, the standard monomials $Q^\vee_l$ of shape~$\kappa^\vee$ therefore satisfy $(\det X)^{N_\kappa}Q^\vee_l(X')=\sum_iJ_{il}Q_i(X)$, with $J$ and $J^{-1}$ integral by Lemma~\ref{inp:nor-gl}(2). The defining identity~\eqref{eq:sep-weyl-gram} for both shapes then gives $\Gamma_{\rm W}=J\Gamma^\vee_{\rm W}J^{\rm t}$, so $H\Gamma_{\rm W}^{-1}=(J^{-1})^{\rm t}\Gamma^\vee_{\rm F}J^{-1}$ is integral for the number $H=\E\abs{P^\vee_0(Z)}^2$ of~$\kappa^\vee$ (Lemma~\ref{lem:sep-fock}), and $H\mathsf Q=H\Gamma_{\rm W}^{-1}v$ has the stated properties, the shapes depending only on~$j$. Expanding the minors of~$P^\vee_0$, its coefficients have absolute sum at most $d'!$ and its monomials have $\E\abs{Z^\alpha}^2=\alpha!\le d'!$~\eqref{eq:gau-monomials}, so $1\le H\le(d'!)^3$.

For the norm, the Laplace expansion of a determinant has at most $n_+^{\,n_+-h}$ terms. Their cofactors have order $n_++2m-h\le12m+1$, hence modulus at most $(12m+1)!\,p_{01}^{4(12m+1)}$. Products of flag minors have invariant norm at most one, the multiplication onto~$V_\kappa$ being the orthogonal projection onto the Cartan component, an isometry on it as it fixes~$P_0$. As $n_+\le p_{01}$ and $(12m+1)!\le p_{01}^{12m+1}$, each of the $\sum_\tau d_\tau$ determinants contributes at most $p_{01}^{70m+6}\le p_{01}^{80m}$.

(c) Let $L$ be the lattice of the class. It is self-dual at every finite place, so in the identity frame its dual for $\inner{x}{x'}=\sum_{\tau\in\mathcal{P}}\re\inner{x}{x'}_\tau$ has first successive minimum at least $2/(dN_1)$ (Lemma~\ref{lem:sep-packing}(3)). Lemma~\ref{lem:gau-covering}(3) in dimension $2n_Fl'$, with $\Delta_L=dN_1/2$, shows that the vectors of~$L$ of length at most $18n_Fl'dN_1$ span $L\otimes_\Z\R$. Among them are $2n_Fl'$ vectors linearly independent over~$\Q$, which span $E^{l'}$ over~$\Q$, so $l'$ of them form an $E$-basis. The squared length of a vector is the sum over $\tau\in\mathcal{P}$ of the squared moduli of the $\tau$-conjugates of its entries, and its other conjugates are their complex conjugates. So all conjugates of the entries are at most $18n_Fl'dN_1\le6dN_1(n_Fl')^2$. For $l'=6m+1$ this bound is $x^{O(1)}$, hence less than $p_{01}^4$ (Lemma~\ref{lem:sizes}(1),(2),(3),(5)).

(d) Take $c_j=G_*^2H\,C(m,3m,0)\overline{C(j,n_+,0)}C(12m+1-j,n_+,d')\xi_{\rm pol}$, with $b_{\rm dep}=2$, $G_*$ of Definition~\ref{def:prj-pairs}, and $\xi_{\rm pol}$ of modulus one such that $\xi_{\rm pol}$ times the kernel of $(-I_j,\mathcal D_+)$ is the conjugate of the kernel of $(I_j,\mathcal D_+)$ for the conjugate data, a negative space conjugating the Weil representation. In~\eqref{eq:gen-line}, $c_{\rm line}$ is this kernel times a class sum over the classes~$c$ of $\U(I_{3m})$, and $\Xi_{\vartheta'}(c)=\vartheta'(\det c)\Xi_1(c)$, a root of unity times a class sum over the classes of $\U(I_m)$ of kernels of $(I_m,I_{3m})$. The weights $1/\abs{\Gamma_c}$ of both class sums are cleared by~$G_*$, as $\abs{\Gamma_c}$ divides~$G_*$ (Lemma~\ref{lem:prj-stabilizers}(2)). As in Definition~\ref{def:row-integral}, integrality at~$\iota$ is tested at class representatives integral above~$p$ (Lemma~\ref{lem:tw-cayley}). There $C(m,3m,0)$ clears the kernels of $(I_m,I_{3m})$ by~(a), and $\overline{C(j,n_+,0)}$ the conjugated kernel of $(I_j,\mathcal D_+)$, by~(a) at $\iota\circ{\rm conj}$. The datum~$f_u$ is a sum of at most $\abs{\GL_{3m}(R_0)}$ roots of unity, supported on integral matrices and constant on the cosets of depth two. With $Y_{h_i}$ integral above~$p$, (a) and~(b) show that $HC(12m+1-j,n_+,d')$ clears the second kernel, which gives the integrality.

For $Q_\vartheta=\varnothing$ we take the rows of~$Y_{h_i}$ from the basis of~(c), with conjugates below~$p_{01}^4$. Pairing $(\mathsf Q_{\mathsf t})_{\mathsf t}$ with a unit vector, (b) and (a) with $M_1=\abs{\GL_{3m}(R_0)}\le p_{01}^{18n_Fm^2}$ and $B_1=Hp_{01}^{80m\sum_\tau d_\tau}$ bound each normalized kernel by $e^{O(x_1)}M_1B_1$. The squared norm of $\overline{c_jc_{\rm line}}$ is therefore at most $e^{O(x_1)}$ times $(G_*N_{\rm cl}M_1H)^2p_{01}^{160m\sum_\tau d_\tau}$, where $N_{\rm cl}$ is the product of the two numbers of classes. Here $\log G_*\le25n_Fr^4\log p_{01}$, $\log N_{\rm cl}\le x^{O(1)}$ (Lemma~\ref{lem:siz-classes}), $d_\tau\le2b$, $d'\le22mn_Fb$ and $\log H\le3d'\log d'$ (Lemma~\ref{lem:sizes}(4),(5)). The logarithm is thus at most $8000\,mn_Fb\mathcal{L}+O(x_1)$, which is below $rB_0\ge n_Fxb\mathcal{L}^3/m$ as $m^2\le4x$ (Lemma~\ref{lem:sizes}(3),(4) and~\eqref{eq:cmp-height}).
\end{proof}

Let $i$ be a triple with residue matrix~$u$. The coordinates of~$I_{n_{\rm aux}}$ are those of the big block~$I_{n_+}$ followed by those of the small block~$I_l$, so that $e_1,\dots,e_r$ are the first $r$ coordinates of the big block. Let $\eta_{\rm b}$ and~$\eta_{\rm s}$ be the inclusions of $r$ rows as the first $r$ rows of the big and of the small block, and $\sigma$ the permutation matrix exchanging these two sets of coordinates. At $w\in\Sigma_{01}$, with $\varpi$ and~$L_i$ as before Lemma~\ref{lem:gen-coset-scalar} and $R_1$ a matrix whose rows form a basis of~$L_i$, put
\begin{equation}\label{eq:gen-points}
 W_i=\begin{pmatrix}R_1&-R_1\eta_{\rm b}\eta_{\rm s}^{\rm t}\\0&\diag(\varpi\text{ on }\eta_{\rm s},\ 1\text{ elsewhere})\end{pmatrix}\,.
\end{equation}
By block inversion $\varpi W_i^{-1}$ is integral, and $\varpi W_i^{-1}\sigma$, with its inverse adjoint at~$\bar w$, defines $\mathfrak l_i\in\U(I_{n_{\rm aux}})(\A_{F,f})$, independent of~$\vartheta$. An integral~$X$ satisfies $W_iX\equiv\varpi\binom0{\eta_{\rm s}}$ modulo~$\varpi^2$ exactly when, for some $Y\in\GL_r(\calO_w)$ congruent to~$1$ modulo~$\varpi$, the small rows of~$XY$ are congruent to~$\eta_{\rm s}$ and $R_1((XY)_{\rm big}-\eta_{\rm b})$ to~$0$ modulo~$\varpi^2$, and this~$Y$ is unique modulo~$\varpi^2$. Indeed, the congruence says that $X_{\eta_{\rm s}}=\eta_{\rm s}^{\rm t}X_{\rm small}\equiv1$ modulo~$\varpi$, that the other small rows vanish modulo~$\varpi^2$ and that $R_1(X_{\rm big}-\eta_{\rm b}X_{\eta_{\rm s}})\equiv0$ modulo~$\varpi^2$, and it forces $Y\equiv X_{\eta_{\rm s}}^{-1}$ modulo~$\varpi^2$. Modulo~$\varpi$ the rows of~$R_1$ span the reduction of~$L_i$, which is spanned by those of the $3m$ extended rows of~$u$ and of the last $n_{\rm fl}$ standard rows. So $R_1$ has rank at most $3m+n_{\rm fl}=9m+1$ modulo~$\varpi$, and some $Q_i\in\GL_{n_+}(\calO_w)$ makes all columns of $R_1Q_i$ divisible by~$\varpi$ except at most $9m+1$, the \textbf{exceptional} ones. With $\kappa^\pm_\tau(e)$ the numbers of columns of height~$e$ in the positive and negative parts of~$\kappa^{\rm aux}_j$, let $b_{\rm div}=\sum_\tau\bigl((9m+1)\sum_{e<n_+}\kappa^+_\tau(e)+l\sum_{e<l}\kappa^-_\tau(e)\bigr)$.

\begin{lemma}\label{lem:gen-testing}
Let $(r_0,n,N')$ be $(r,n_{\rm aux},n_+)$ or $(1,2z,20)$ with $m<z\le r$, so that $n>2r_0+2N'+3$. In the first case let $\mathcal Y_0=\mathcal Z_j$ and let $\theta$ be the kernel of the theta lift~\eqref{eq:gen-single-lift}. In the second let $\mathcal Y_0=\langle1\rangle$ and let $\theta$ be the kernel of the lift for the rank-one data at~$\vartheta$ attached to $(\nu,z)\in\mathcal P_{1,j}$ (Definition~\ref{def:prj-apt}, Section~\ref{subsec:chs-measure}). Denote the corresponding data by~$\mathcal D$ and let $S_{\mathcal D}$ be the set of Definition~\ref{def:prj-tested}. The characters and the Schwartz function of~$\theta$ are the \textbf{prescribed data}. Let $\Xi$ be an algebraic modular form on $\U(I_n)$ at the level of this lift, in the image of its idempotent~$e_{\mathcal Z}$ (Section~\ref{subsec:prj-split}) and killed by $H_w(X_w)$ at a split $w\notin S_{\mathcal D}$. Suppose that the theta integral of~$\Xi$ in the reverse direction $\mathfrak g\mapsto\vol([\U(I_n)])\,\E[\Xi(\mathbf u)\overline{\theta(\mathfrak g,\mathbf u)}]$ vanishes, where $\mathbf u$ is a Haar-distributed point of $[\U(I_n)]$. Write $I_n=I_{N'}\perp I_{n-N'}$, and let $\theta^{\rm sm}$ be a theta kernel of $(\mathcal Y_0,I_{n-N'})$ with the prescribed character on~$\mathcal Y_0$, any character on $I_{n-N'}$, a Fock polynomial at the real places, any finite datum at the places of~$\Sigma_\vartheta$ and the vacuum vector elsewhere. Then for $\mathfrak g\in\U(\mathcal Y_0)(\A_F)$, for $y\in\U(I_n)(\A_F)$ with components in the level of~$\Xi$ at the inert places, and for a Haar-distributed point~$\mathbf h$ of $[\U(I_{n-N'})]$,
\begin{equation*}
 \E\bigl[\Xi\bigl(\diag(1,\mathbf h)\,y\bigr)\,\overline{\theta^{\rm sm}(\mathfrak g,\mathbf h)}\bigr]=0\,.
\end{equation*}
In the first case every class of $\U(I_{n_+})$ has a representative~$\mathfrak k$ with components in the stabilizer of the standard lattice at the inert places, and the mean vanishes at $y=\diag(\mathfrak k,1)\,\mathfrak l_i$~\eqref{eq:gen-points}.
\end{lemma}

\begin{proof}
We first show that this integral vanishes for every Fock polynomial at the real places and every finite datum at the places of~$\Sigma_\vartheta$, the data elsewhere being prescribed, changing the data at one place at a time. At the real places the joint harmonic type has a single theta partner (Lemma~\ref{lem:fc-theta-real}(1), in range by Definition~\ref{def:gen-single-lift} and, in rank one, as $c_\tau\ge z$ in Definition~\ref{def:prj-pairs}), so the vanishing extends to every Fock polynomial. At $w'\in\Sigma_\vartheta$ we use the model on $M=\mathrm M_{n\times r_0}(E_{w'})$ of~\eqref{eq:nor-split}, with ring~$\calO$ and uniformizer~$\varpi$. Let $\mathsf e\in M$ be the inclusion of the prescribed coordinates ($e_1,\dots,e_{r_0}$, resp.\ $\epsilon_1$), and $D(\phi)$ the integral with~$\phi$ at~$w'$ and the data fixed so far elsewhere. It is conjugate-linear, equivariant under the source group, and $D(\omega(1,\mathsf k)\phi)=\chi(\mathsf k)^{-1}D(\phi)$ for $\mathsf k$ in the level of~$\Xi$, where $\chi$ is the character of the level. The indicators of the boxes $B=Z+\delta\,\mathrm M_{n\times r_0}(\calO)$, $Z\in M$, $\delta\in E_{w'}^\times$, span the Schwartz functions. Let $d$ be diagonal with entries~$\varpi$ off the prescribed coordinates if $w'\in Q_\vartheta$ in the first case, and $d=1$ otherwise. Let $L$ be the \textbf{saturation} of the $\calO$-module spanned by the columns of $\binom{dZ}{\delta I_{r_0}}$, that is, the set of integral vectors in their $E_{w'}$-span, a direct summand of $\calO^{n+r_0}$ of rank~$r_0$.

Suppose first that every integral row vector vanishing on~$L$ vanishes modulo~$\varpi$ on the prescribed coordinates. The reductions of~$L$ and of its annihilator, a summand of rank~$n$, are orthogonal complements, so $L$ has a basis $\binom{P_1}{P_2}$ with $P_1\equiv\mathsf e$ and $P_2\equiv0$ modulo~$\varpi$. Then $\binom{dZ}{\delta I_{r_0}}=\binom{P_1}{P_2}A$ with $A=\delta P_2^{-1}$, and the source change by~$A$ moves~$B$ to $B'=d^{-1}P_1+\Lambda'$, where $\Lambda'=\mathrm M_{n\times r_0}(\calO)P_2\subseteq\varpi\,\mathrm M_{n\times r_0}(\calO)$. So $B'$ lies in the support of the prescribed datum~$\phi_0$, which is the sum, over the cosets $C=Z'+\Lambda'$ in this support, of $\phi_0(Z')\ind_C$. The matrix $\mathsf k_{Z'}=Z'\mathsf e^{\rm t}+1-\mathsf e\mathsf e^{\rm t}$ maps $\mathsf e+\Lambda'$ onto~$C$ and lies in the level, with $\overline{\phi_0(Z')}\chi(\mathsf k_{Z'})^{-1}=1$. Hence the terms of $D(\phi_0)=0$ are all equal to $D(\ind_{\mathsf e+\Lambda'})$, which therefore vanishes, and so do $D(\ind_{B'})$ and~$D(\ind_B)$.

Otherwise, some integral row vector vanishing on~$L$ has a restriction~$v\not\equiv0$ to the prescribed coordinates. Let $\tilde v$ be the row of its first $n$ entries times~$d$, so that $\tilde vZ\in\delta\calO^{1\times r_0}$. For every integral column~$x$ with $1+vx\in\calO^\times$, the matrix $\mathsf k_x=1+\mathsf ex\tilde v$ has determinant $1+vx$ and fixes~$B$, and $\mathsf k_x\mathsf k_{x'}=\mathsf k_{x+x'+x(vx')}$. At $w'\in Q_\vartheta$ the~$\mathsf k_x$ lie in the level, on which $\chi$ is $\psi_{\mathcal D,w'}^{-1}$ of the determinant of the reduced prescribed block (Definition~\ref{def:gen-single-lift}, resp.\ Proposition~\ref{prop:prj-split-polynomial}(3)). As $1+vx$ takes every unit value and $\psi_{\mathcal D,w'}$ is nontrivial, $D(\ind_B)=\chi(\mathsf k_x)^{-1}D(\ind_B)$ forces $D(\ind_B)=0$. At $w'\in\Sigma_{01}$, $\mathsf k_x$ is $\tilde{\mathsf h}_x=\diag(1+xv,1)$ times an element of the level fixing~$\mathsf e$ modulo~$\varpi$, and $\tilde{\mathsf h}_x$ normalizes the level. So $D(\ind_B)$ does not change when $\Xi$ is replaced by the mean of $\rho(\tilde{\mathsf h}^{-1})\Xi$ over a uniformly distributed~$\mathsf h$ in the image~$H_v$ of the~$\mathsf k_x$ in $\GL_{r_0}(k_{w'})$, the pointwise stabilizer of the hyperplane $\ker v$. With $R(\mathsf h)=\psi_{\mathcal D,w'}(\det\mathsf h)\rho(\tilde{\mathsf h})$, through which $e_{\mathcal Z}$ is defined, this mean is $\E[\psi_{\mathcal D,w'}(\det\mathsf h)^{-1}R(\mathsf h)]\Xi$. It is the projection onto the vectors fixed by the unipotent radical of the stabilizer of $\ker v$ on which the factor $\GL_1$ of its Levi subgroup acts by~$\psi_{\mathcal D,w'}$. By Frobenius reciprocity, a constituent of~$R$ with such a vector lies in a representation induced from one of this Levi subgroup with this factor. By~\cite{Green1955} its characteristic polynomial is then divisible by $X-\mathrm{nm}(\psi_{\mathcal D,w'})$, whereas the constituents in the image of~$e_{\mathcal Z}$ have characteristic polynomials prime to it (Definition~\ref{def:prj-apt}(3), Lemma~\ref{lem:prj-apt}). So the mean and $D(\ind_B)$ vanish.

Let $\mathcal Y_a=\mathcal Y_0\perp\mathbb H^a$ for $1\le a\le N'$, with $\upsilon_{\U(1)}^a$ attached to~$\mathbb H^a$, which keeps the splitting character, the vacuum vector at the added planes, and $s'=r_0+2a$. By induction on~$a$ the theta integral~$D$ in the reverse direction to $\U(\mathcal Y_a)$ vanishes. Its constant terms are the corresponding integrals in lower rank, the Haar mean over the compact quotient of the center of a unipotent radical keeping the tuples of zero Gram matrix (Proposition~\ref{prop:dict-gram}(1)). So it is cuspidal, hence bounded~\cite{BorelJacquet1979}. The integral of $H_w(X)^*\Xi$ is that of~$\Xi$ with the Hecke operators of $\U(I_n)$ applied to the vacuum vector at~$w$ (Lemma~\ref{lem:prj-commute}(2)), and $\ker H_w(X_w)=\ker H_w(X_w)^*$, these operators being commuting and normal. In the proof of Proposition~\ref{prop:prj-split-polynomial}, for the pair $(\mathcal Y_a,I_n)$ with its number~$c'_w$, the identity $\Psi_{n-\varrho}(x)=\Psi_{n-s'}(x)\Psi_{s'-\varrho}(q_w^{n-s'}x)$ thus shows that $H'_w(\overline{X'})D=0$ for the Hecke polynomial~$H'_w$ of $\U(\mathcal Y_a)$ and $X'=q_w^{n-s'}c'_wX_w/d_w$. Here $\Psi_{n-s'}(c'_wX_w)\ne0$, its factors $1-c'_wq_w^iX_w$ having $\abs{c'_wq_w^iX_w}\le q_w^{-a}$. As $\abs{c'_w}=q_w^{s'/2}$, $\abs{X_w}=q_w^{1+r_0/2-n}$ and $\abs{d_w}=q_w^{n/2}$, we get $q_w^{s'+1}\abs{X'}=q_w^{r_0+a+2-n/2}\le1$. The operators $T^{(i)}_w$ of $H'_w$ are $\qbinom{s'}{i}{q_w}$ times means at uniform cosets (Proposition~\ref{prop:dict-star}), which do not increase the supremum. By the $q$-binomial theorem the nonidentity terms of $H'_w(\overline{X'})$ have coefficients of absolute sum $\prod_{i<s'}(1+q_w^i\abs{X'})-1\le e^{1/(q_w(q_w-1))}-1<1$. Hence $\sup\abs D\le(e^{1/2}-1)\sup\abs D$, and $D=0$.

At a split place outside $\Sigma_\vartheta\cup\bar\Sigma_\vartheta$ the Hecke operators of $\U(I_n)$ act on the vacuum vector through those of $\U(\mathcal Y_{N'})$, with $a=N'$: by the proof of Proposition~\ref{prop:prj-split-polynomial} both multiply its value at~$\xi$ by functions of the rank~$\varrho$ of the reduction of~$\xi$, and the polynomials $\Psi_{s'-\varrho}$, of distinct degrees, span the functions of~$\varrho$. So the theta integral of every Hecke translate of~$\Xi$ to $\U(\mathcal Y_{N'})$ vanishes. The theta integral with the vacuum vector translated by an element at this place, averaged over the stabilizer of the vacuum vector on both sides, is such an integral, and it vanishes too.

With a first-block vector of nonzero theta value, the Fourier coefficient at~$I_{N'}$ of the theta integral to $\U(\mathcal Y_{N'})$ unfolds by the tower property over one orbit of frames with stabilizer $\U(I_{n-N'})$ (Lemma~\ref{lem:gen-classification}(b), Proposition~\ref{prop:dict-unfold}). The data at the real places, at~$\Sigma_\vartheta$ and at the split places localize the frame at~$y$, and the vacuum vector at the inert places keeps it in their level. By continuity the mean in the statement vanishes. Finally, at an inert place~$v$ the determinant maps the stabilizer onto the compact group $\U(1)(F_v)$, so a class of $\U(I_{n_+})$ has a representative whose components at the inert places are special unitary up to the stabilizer. Strong approximation for the special unitary group with respect to a place of~$\Sigma_{01}$~\cite[Theorem~7.12]{PlatonovRapinchuk1994} gives a rational element moving these components into the stabilizer and keeping the others in it, except at that place. As $\mathfrak l_i$ is trivial outside $\Sigma_{01}\cup\bar\Sigma_{01}$, the point $\diag(\mathfrak k,1)\mathfrak l_i$ has components in the level of~$\Xi$ at the inert places.
\end{proof}

\begin{proposition}[Comparison maps]\label{prop:gen-comparison}
Let $c_{\mathrm{hook}}$ be the hook number of Lemma~\ref{lem:sep-fock} for the small block. There are a surjective linear map $A_j\colon\mathbb T\to S_j$ and, for every twist~$\vartheta$, a linear map $\Gamma_\vartheta\colon\mathbb T\to\mathcal{H}^{\rm aux}_{j,\vartheta}$ and $\varkappa_\vartheta\in\C^\times$ such that:
\begin{enumerate}[label=(\alph*)]
\item The maps satisfy $u_j(\vartheta)^*\Gamma_\vartheta=\varkappa_\vartheta A_j$. The scalars satisfy $\abs{\varkappa_\vartheta/\varkappa_1}^2=\Pi_j(\vartheta)/\Pi_j(1)$.
\item For every prime $\ell\nmid q_\vartheta$ and $\iota\colon\C\to\Qbar_\ell$, $\Gamma_\vartheta$ maps the lattice $\mathbb B_{\ell,\iota}$ (defined after Definition~\ref{def:sep-table}) into forms integral at $(\ell,\iota)$.
\item The map~$u_j(\vartheta)$ is injective. Every vector of $\Gamma_\vartheta A_j^*S_j$ satisfies the orthogonality conditions of Definition~\ref{def:prj-tested} for $(\mathcal Z,e_{\mathcal Z})$ with $\mathcal Z=u_j(\vartheta)(S_j)$.
\item For $\zeta\in\mathbb T$ and $\sigma\in\Aut\C$, the norms satisfy $c_{\mathrm{hook}}\norm{\Gamma_1\zeta}_\sigma^2\le e^{O(rB_0)}\norm{\zeta}_\sigma^2$.
\item With $\gamma(\vartheta)$ of Lemma~\ref{lem:gen-coset-scalar}, there are $b_i\ne0$ independent of~$\vartheta$ such that, for $v\in S_j$, $\zeta\in\mathbb T$ and a Haar-distributed point~$\mathbf x$ of $[\U(\mathcal Z_j)]$,
\begin{equation}\label{eq:gen-period-formula}
 \overline{\gamma(\vartheta)}\,\inner{v}{u_j(\vartheta)^*\Gamma_\vartheta\zeta}=\vol([\U(\mathcal Z_j)])\sum_ib_i\,\E\Bigl[\overline{v(\mathbf x)\,\mathcal G_i(\mathbf x)}\;\theta^{\rm tab}_j\bigl(\zeta(i,\cdot)\bigr)(\mathbf x)\Bigr]\,.
\end{equation}
The function~$\theta^{\rm tab}_j$ is the sum of conjugated theta kernels of Definition~\ref{def:sep-table}.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Gamma_\vartheta\zeta$ be $p_{01}^{b_{\rm div}}$ times the sum, over~$i$, the classes~$\mathfrak k$ of $\U(I_{n_+})$ at level~$\mathsf K_i$ and the classes~$c$ of $\U(I_l)$ at level $\bar\pi_{01}^2$, of the point functions at $\diag(\mathfrak k,c)\mathfrak l_i$ with vector the Cartan product of $\overline{c_j\,c_{\rm line}(\vartheta,i,\mathfrak k)}$ and $\zeta(i,c)$ and the prescribed residue columns and rows. The representatives~$\mathfrak k$ are those of Lemma~\ref{lem:gen-testing}, and $K_{\rm coset}$ is taken at them. To define the Cartan product, put $P_w=\dim V_{\kappa^{\rm aux}_j}\,\E\bigl[\inner{w}{\varrho_{\kappa^{\rm aux}_j}(\bar{\mathbf k})v^+}\,\omega(\mathbf k)\varphi^{\rm aux}\bigr]$ for $w\in V_{\kappa^{\rm aux}_j}$, where $\mathbf k$ is Haar-distributed on $\U(I_{n_{\rm aux}})(F\otimes_\Q\R)$ and $\varphi^{\rm aux}$ stands for its real component. By Schur orthogonality, as in~\eqref{eq:row-scalar}, $w\mapsto P_w$ is conjugate linear and bijective onto the span of the translates of~$\varphi^{\rm aux}$. For~$\alpha$ in the tableau space, of shape~$\lambda$, and $\beta\in\mathbb V^{\rm tab}_j$ let $P_\alpha$ be the polynomial with coordinates~$\alpha$, as in~$K_{\rm coset}$, and~$P'_\beta$ the real polynomial of the kernels~$\theta_{\beta,c}$ of Definition~\ref{def:sep-table}(3). The lowering operators of $(\mathcal Z_j,I_{n_{\rm aux}})$ (Section~\ref{subsec:fc-real}), sums over the rows of~$I_{n_{\rm aux}}$ of products of two derivatives in one row, kill $P_\alpha P'_\beta$, whose two factors involve disjoint rows. As a combination of products of flag minors in initial columns, $P_\alpha P'_\beta$ is a highest weight vector for the maximal compact subgroup of $\U(\mathcal Z_j)(F\otimes_\Q\R)$. Its weight is the weight~$\kappa_v$ of~$\bar v$, that of~$\varphi^{\rm aux}$, as the kernels of~$K_{\rm coset}$ have the weight $\kappa_v-\kappa_{\rm sm}$ of the lifts~$\mathcal G_i$ (Lemma~\ref{lem:sep-weights}) and the kernels~$\theta_{\beta,c}$ the weight~$\kappa_{\rm sm}$ (proof of Proposition~\ref{prop:sep-separation}). So $P_\alpha P'_\beta$ lies in the span of the translates of~$\varphi^{\rm aux}$~\cite{Howe1989}. For the highest weight vector~$\alpha$ and the lowest weight vector~$\beta$ it is a highest weight vector of $\U(I_{n_{\rm aux}})(F\otimes_\Q\R)$. Within the blocks, $\U(I_l)$ acts on the variables of~$P'_\beta$ through the conjugate representation. Across them, the raising operators differentiate the variables of~$P_\alpha$ in a row of~$I_l$ and those of~$P'_\beta$ in a row of~$I_{n_+}$. Hence, at each~$\tau$, $\kappa^{\rm aux}_j$ is $\lambda$ on the coordinates of~$I_{n_+}$ followed by minus the reversed partition~$\mu$, padded with zeros, on those of~$I_l$.

By Section~\ref{subsec:row-tower} and Lemma~\ref{lem:nor-schur}, with $g$ acting by $X\mapsto g^{\rm t}X$, $V_{\kappa^{\rm aux}_j}$ consists at each~$\tau$ of the $\det(X)^{-s}P$, $s=\mu_1$, where $P$ is in the span of the products of flag minors of an $n_{\rm aux}\times n_{\rm aux}$ matrix~$X$ of the following shape: its columns are those of~$\lambda$, of height at most $k+j-1<n_+$, and one of height $n_{\rm aux}-e$ for each column of~$\mu$, of height $e\le m-j$. The substitution $X=\diag(Y_{\rm b},Y_{\rm s})$, with blocks of sizes~$n_+$ and~$l$, maps a flag minor of height $h\le n_+$ to the minor of~$Y_{\rm b}$ with the same rows, zero if one of them is small, and one of height $n_++h'$ to $\det Y_{\rm b}$ times the minor of~$Y_{\rm s}$ with its small rows, zero if a big row is missing. By straightening (Lemma~\ref{inp:nor-gl}(2)) this map~$\mathrm{Res}$, equivariant under $\U(I_{n_+})\times\U(I_l)$, takes the standard monomials to integral combinations of the products of a standard monomial of the tableau space and $\det(Y_{\rm s})^{-s}$ times a standard monomial of the shape with one column of height $l-e$ for each column of~$\mu$, the latter spanning a space~$V'$. The substitution $Y\mapsto(Yw_0)^{-{\rm t}}$, where $w_0$ reverses the order of the columns, is a linear map~$J$ of~$\mathbb V^{\rm tab}_j$ onto~$V'$ intertwining $\varrho(g)$ with $\varrho(g^{-{\rm t}})$ and taking standard monomials to standard monomials up to sign. Indeed, Jacobi's identity for complementary minors turns a flag minor of $(Yw_0)^{-{\rm t}}$ into $\pm(\det Y)^{-1}$ times the flag minor of~$Y$ with the complementary rows. The complements of the columns of a semistandard tableau, in reverse order, form a semistandard tableau. As $J$ maps the highest weight vector to one of lowest weight, of norm one, $J$ is an isometry. The \textbf{Cartan product} of~$\alpha'$ and~$\beta$ is $w=\mathrm{Res}^*(\alpha'\otimes J\beta)$, so that $\inner{Q}{w}=\inner{\mathrm{Res}\,Q}{\alpha'\otimes J\beta}$. As $\mathrm{Res}$ maps~$v^+$ to the product of the highest weight vectors and the type generated by~$v^+$ under $\U(I_{n_+})\times\U(I_l)$ occurs once in~$V_{\kappa^{\rm aux}_j}$, $\mathrm{Res}^*$ maps this product to~$v^+$ and is isometric (Schur's lemma), so $\norm w=\norm{\alpha'}\,\norm\beta$, and $w$ is integral at an embedding when~$\alpha'$ and~$\beta$ are. The Weil representation acts on~$P_\alpha$ and~$P'_\beta$ through the substitutions that define the actions on the tableau space and on~$\mathbb V^{\rm tab}_j$ (proof of Lemma~\ref{lem:fc-theta-real}). So, by Schur's lemma, the Cartan product~$w$ of~$\bar\alpha$ and~$\beta$ satisfies $P_w=c_{\rm C}P_\alpha P'_\beta$, with $c_{\rm C}\ne0$ depending only on the weights.

For~(b), let $\ell\nmid q_\vartheta$, $\iota\colon\C\to\Qbar_\ell$ and $\zeta\in\mathbb B_{\ell,\iota}$. Moving~$\mathfrak k$ and~$c$ by rational elements on the left changes $c_{\rm line}(\vartheta,i,\mathfrak k)$ and the value of the algebraic modular form of~$\zeta(i,\cdot)$ by the corresponding isometries, by the rational invariance of theta kernels. It changes the point and the vector of each point function by the same element of $\U(I_{n_+})(F)\times\U(I_l)(F)$, the Cartan product being equivariant. So we may take~$\mathfrak k$ and~$c$ integral with integral inverses above~$\ell$ (weak approximation, as before Definition~\ref{def:row-integral}). Then $\bar\alpha=\overline{c_jc_{\rm line}(\vartheta,i,\mathfrak k)}$ and $\beta=\zeta(i,c)$ are integral at~$\iota$ (Lemma~\ref{lem:gen-integral-scalar}(d), definition of~$\mathbb B_{\ell,\iota}$), and so is their Cartan product~$w$. The value of a point function at an integral representative $\gamma y$ of the double coset of $y=\diag(\mathfrak k,c)\mathfrak l_i$, $\gamma\in\U(I_{n_{\rm aux}})(F)$, is a sum of roots of unity times vectors $\varrho(\bar\gamma'')\varrho(\bar\gamma)w$, with~$\gamma''$ in a finite group of rational elements integral above~$\ell$. If $\ell\ne p_0,p_1$, we take $\gamma=1$. Let $\ell=p_0$, say. Weak approximation gives~$\gamma$ with $\gamma_w=LAR$ at the places $w\in\Sigma_0$, where $L\in\GL_{n_{\rm aux}}(\calO_w)$, $A=\varpi^{-1}W_i$ and $R=\diag(\mathfrak k_w,c_w)^{-1}$. Then $\gamma y$ is integral with integral inverse above~$\ell$, as $\gamma_wy_w=L\sigma$. As $\bar\gamma^{\rm t}=\gamma^{-1}$, $\inner{Q}{\varrho(\bar\gamma)w}$ is the bilinear pairing of $\mathrm{Res}(\det(\gamma)^sQ(\gamma^{-{\rm t}}X))$ with $\bar\alpha\otimes J\beta$, for every standard monomial~$Q$. At~$\tau$, $\iota\circ\tau$ induces a place $w\in\Sigma_0$ or its conjugate~$\bar w$, where the entries of~$\gamma^{-{\rm t}}$ are those of $L^{-{\rm t}}A^{-{\rm t}}R^{-{\rm t}}$, resp.\ of~$LAR$. The integral~$L$ on the left and the integral block diagonal~$R$ on the right keep integral combinations of standard monomials integral. Write $A=\diag(\varpi^{-1}R_1,\varpi^{-1}D)N$, with $N$ unipotent integral and $D$ the lower right block of~$W_i$, and let $\rho_i\le9m+1$ be the rank of~$R_1$ modulo~$\varpi$, so that $\det A$ has valuation $-N_i$, $N_i=\rho_i+l-r$. After $X\mapsto AX$, a minor of a column of~$\lambda$ is a combination of minors of~$\varpi^{-1}R_1$, of valuation at least~$-\rho_i$, and a complemented minor is $\det(\varpi^{-1}R_1Y_{\rm b})$ times a minor of $\varpi^{-1}DY_{\rm s}$, of valuation at least~$-N_i$. With $\det(\gamma)^s$ at~$\bar w$, of valuation~$sN_i$, the exponent of the denominator is at most~$\rho_i$ for each column of~$\lambda$. After $X\mapsto A^{-{\rm t}}X$, with $A^{-{\rm t}}=\bigl(\begin{smallmatrix}\varpi R_1^{-{\rm t}}&0\\\eta_{\rm s}\eta_{\rm b}^{\rm t}&\varpi D^{-1}\end{smallmatrix}\bigr)$ integral, the minors of the columns of~$\lambda$ are integral. Expanded along its last~$h'$ columns, a complemented minor of height $n_++h'$ has terms of valuation at least $\rho_i+h'-r$: a minor of rows of $\varpi R_1^{-{\rm t}}$ completed by $t$ rows of~$\eta_{\rm b}^{\rm t}$, of valuation at least $\rho_i-t$, times $h'$ entries of $\varpi D^{-1}$, at least $h'-r+t$ of them divisible by~$\varpi$. With $\det(\gamma)^s$ at~$w$, of valuation~$-sN_i$, and $h'=l-e$, the exponent of the denominator is at most the sum of the heights~$e<l$ of the columns of~$\mu$. Summed over~$\tau$, these exponents are at most~$b_{\rm div}$, so $p_{01}^{b_{\rm div}}$ clears the denominators, which proves~(b).

Lemma~\ref{lem:gen-integral-scalar}(d) also gives~(d) by Cauchy--Schwarz, the Cartan product having norm $\norm\alpha\,\norm\beta$, as $c_{\mathrm{hook}}$, $p_{01}^{b_{\rm div}}$ and the class counts are $e^{O(rB_0)}$ (Lemmas~\ref{lem:sizes} and~\ref{lem:siz-classes}).

For~(e), fix~$i$, a class~$\mathfrak k$ at level~$\mathsf K_i$ and a class~$c$, put $y=\diag(\mathfrak k,c)\mathfrak l_i$, $\alpha=c_j\,c_{\rm line}(\vartheta,i,\mathfrak k)$ and $\beta=\zeta(i,c)$, and let $w$ be the Cartan product of~$\bar\alpha$ and~$\beta$. By the defining property of point functions, by~\eqref{eq:row-scalar} and by Schur orthogonality, $\inner{u_j(\vartheta)v}{\delta_{y,w}}=\inner{(u_j(\vartheta)v)(y)}{w}$ is $\vol([\U(\mathcal Z_j)])\,\E[\overline{v(\mathbf x)\,\theta_{P_w}(\mathbf x,y)}]$, where $\theta_{P_w}$ is the kernel of~\eqref{eq:gen-single-lift} with $P_w=c_{\rm C}P_\alpha P'_\beta$ in place of~$\varphi^{\rm aux}$ at the real places. At~$\Sigma_{01}$, by~\eqref{eq:nor-split} and the solutions of~\eqref{eq:gen-points}, $\omega(\mathfrak l_i)$ maps the datum of Definition~\ref{def:gen-single-lift} to $c_i\sum_Y\varphi_{\rm b}(X_{\rm big}Y)\,\varphi_{\rm s}(X_{\rm small}Y)$. Here $c_i$ is the product over~$\Sigma_{01}$ of $\chi_{\mathcal Z_j}(\det\mathfrak l_i)\abs{\det\mathfrak l_i}^{-r/2}$, with the splitting character~$\chi_{\mathcal Z_j}$ of~$\mathcal Z_j$, which does not involve~$\vartheta$. The sum runs over the families of $Y\in\GL_r(\calO_w)$, $w\in\Sigma_{01}$, congruent to~$1$ modulo~$\varpi$ and taken modulo~$\varpi^2$, which are $q_i=\prod_{w\in\Sigma_{01}}q_w^{r^2}$ in number. Further, $\varphi_{\rm b}$ is the datum of~$K_{\rm coset}$ and~$\varphi_{\rm s}$ that of the kernels~$\theta_{\beta,c}$. At~$Q_\vartheta$ the datum of Definition~\ref{def:gen-single-lift} is the product of the datum of~$K_{\rm coset}$, as $\lambda_\vartheta^{-1}=\vartheta_w$ on the units, and the vacuum vector. The characters~$\beta$ and~$\upsilon_{\U(1)}^{m/2-j}$ attached to~$I_{n_+}$ and~$I_l$ multiply to that of~$I_{n_{\rm aux}}$, as $(t_r+k-1)/2=(n_{\rm aux}-m)/2$, and the splittings are compatible with orthogonal sums~\cite{Kudla1994}. Moreover, $\omega(Y)$ is the substitution $X\mapsto XY$, the character attached to~$I_{n_{\rm aux}}$ being tame at~$\Sigma_{01}$, and right translation by~$Y$ preserves the Haar law and~$v$ (Definition~\ref{def:sep-source}). Hence
\begin{equation*}
 \inner{(u_j(\vartheta)v)(y)}{w}=\vol([\U(\mathcal Z_j)])\,q_i\,\overline{c_ic_{\rm C}}\;\E\bigl[\overline{v(\mathbf x)\,\theta_{\mathfrak k}(\mathbf x)\,\theta_{\beta,c}(\mathbf x,c)}\bigr]\,,
\end{equation*}
where $\theta_{\mathfrak k}$ is the kernel of~$K_{\rm coset}$ at $(\cdot,\mathfrak k)$ with real polynomial~$P_\alpha$. Summing over~$\mathfrak k$ replaces~$\theta_{\mathfrak k}$ by $c_jK_{\rm coset}(c_{\rm line}(\vartheta,i,\cdot))/c_+$, and $\gamma(\vartheta)K_{\rm coset}(c_{\rm line}(\vartheta,i,\cdot))=\mathcal G_i$ by Lemma~\ref{lem:gen-coset-scalar}. Summing over~$c$ gives $\theta^{\rm tab}_j(\zeta(i,\cdot))$. As $\inner{v}{u_j(\vartheta)^*\Gamma_\vartheta\zeta}=\inner{u_j(\vartheta)v}{\Gamma_\vartheta\zeta}$, this proves~\eqref{eq:gen-period-formula} with $b_i=p_{01}^{b_{\rm div}}q_i\,\overline{c_jc_{\rm C}c_i}/c_+$, which is nonzero and does not depend on~$\vartheta$. The means converge absolutely, as $v$ is a bounded cusp form and the kernels have moderate growth.

For~(a), a vector orthogonal to the image of the map~$A^{\rm per}$ given by the right-hand side of~\eqref{eq:gen-period-formula}, which does not depend on~$\vartheta$, satisfies the hypothesis of Proposition~\ref{prop:sep-separation}. Hence $A^{\rm per}=\overline{\gamma(\vartheta)}\,u_j(\vartheta)^*\Gamma_\vartheta$ is onto, $\gamma(\vartheta)\ne0$, and $A_j=A^{\rm per}/\overline{\gamma(1)}$, $\varkappa_\vartheta=\overline{\gamma(1)/\gamma(\vartheta)}$ will do.

For~(c), injectivity follows from~(a), Lemma~\ref{lem:one-arrow} and Proposition~\ref{prop:sep-dimension}(2). A form~$\Xi$ in the image of~$e$, in $\ker H_w(X_w)$ and orthogonal to $u_j(\vartheta)S_j$ has vanishing theta integral in the reverse direction ($e$ is self-adjoint). The representatives~$\mathfrak k$ are those of Lemma~\ref{lem:gen-testing}, with components in the stabilizer of the standard lattice at the inert places, and the Cartan product is equivariant under $\U(I_l)$ in its second argument. That lemma with $y=\diag(\mathfrak k,1)\mathfrak l_i$ and the kernels of Definition~\ref{def:sep-table}, whose class sums at level $\bar\pi_{01}^2$ are means over $[\U(I_l)]$ (Lemma~\ref{lem:prj-stabilizers}(1)), Lemma~\ref{lem:sep-fock} and~\eqref{eq:gen-period-formula} then give $\inner{A_j^*v}{\Gamma_\vartheta^*\Xi}=0$.
\end{proof}

\subsection{One Taylor coefficient of a twelve-variable theta product}\label{subsec:gen-taylor}

For a prime~$p$ and $\tau\in\mathcal P$, let $[-n]\tau$ be as in~\eqref{eq:dat-A} and put
\begin{equation}\label{eq:gen-local-ask}
 f_p(y,\tau)=\frac{1-\chi_d(p)}2\sum_{\substack{e\ge1\\ e\text{ odd or }p=d}}\Bigl(\frac y{p^e}-w_{[-p^e]\tau}\Bigr)_+\,,\qquad f(p)=\sum_{\tau\in\mathcal{P}}f_p(w_\tau,\tau)\,.
\end{equation}
For a column $x_0\in(\calO_E/\bar\pi_{01}\calO_E)^{12}$, let $J_{x_0}(Z)$ be the generating function~\eqref{eq:row-generating} at the identity for the pair~$(I_1,I_{12})$, with the indicator of~$x_0$ at~$\Sigma_{01}$ and the vacuum vector elsewhere. We rescale the Fock coordinates $Z=(Z_{\tau,i})_{\tau\in\mathcal P,\,1\le i\le12}$ by~$\varsigma_{\rm F}=\bar\pi_{01}\varsigma$. By~\eqref{eq:gau-polydisc}, the Taylor coefficient $[Z^\alpha]J_{x_0}=\varsigma_{\rm F}^{\abs\alpha}\theta_{Z^\alpha\otimes\ind_{x_0}}/\alpha!$ is an angular moment of~$J_{x_0}$ at the exit angles of independent planar Brownian motions stopped on the unit circle, one for each coordinate.

Let $\iota\colon\C\hookrightarrow\C_p$ be a field embedding, $\calO$ the valuation ring of~$\C_p$ and $v_p$ the valuation with $v_p(p)=1$. Put $\eps_p=1/(p-1)$ and let $\rho_p$ be $1/(p^2-1)$, $1/(2(p-1))$ or $1/(p-1)$ according as $p$ is inert, ramified or split in~$K$. For the half-period~$z_0$ of Section~\ref{subsec:nor-period} and the coordinate~$z$ with $\omega_0=\dd z$, write $X(z)=\wp_0(z)=\wp(z+z_0)-\wp(z_0)$ as in Section~\ref{subsec:div-elliptic}. Choose $a_1$ with $a_1^2=12\wp(z_0)$. As $\wp''(z_0)=2$, the differential equation of~$\wp$ gives $(X')^2=4X^3+a_1^2X^2+4X$, so that
\begin{equation*}
 \phi(z)=\tfrac12\bigl(X'(z)-a_1X(z)\bigr)\qquad\text{satisfies}\qquad
 \phi^2+a_1X\phi=X^3+X\,.
\end{equation*}
The invariant differential of this Weierstrass equation is~$\dd z$ and its discriminant $a_1^4-64=g_2^3-27g_3^2$ is a unit by Lemma~\ref{lem:nor-period}(1), so $a_1$ is integral. At $z=0$, $(X,\phi)=(0,0)$ and the partial derivative of $X^3+X-\phi^2-a_1X\phi$ with respect to~$X$ is one. Hence $\phi$ is a parameter at the identity over~$\calO$, also at~$p=2$, with $\phi'(0)=1$. Its only pole, at~$z_0$, has order three, and the sections $z_0$ and~$0$ are disjoint on the smooth model by the proof of Lemma~\ref{lem:chs-torsion}.

Each isomorphism $\C\to\Qbar_p$ in Definition~\ref{def:cmp-height} gives an embedding~$\iota$ by composition with the inclusion $\Qbar_p\subset\C_p$. For the application of Lemma~\ref{lem:div-elliptic}(2) at $y=0$, only the restriction of~$\iota$ to~$\Qbar$ matters, as the curve and its differential are defined over~$\Qbar$ and the Taylor coefficients of~$\theta_{\rm hp}$ at zero are algebraic (Lemmas~\ref{lem:nor-period} and~\ref{lem:siz-conjugate}(1)). This restriction takes values in~$\Qbar_p$ and extends to an isomorphism $\C\to\Qbar_p$, as $\C$ and $\Qbar_p$ have the same transcendence degree over~$\Qbar$.

\begin{lemma}\label{lem:gen-formal}
For every integer $n\ge0$, there is a series $g\in\calO[[\phi]]$ with $\abs{n!\,[z^n]g}_p\ge p^{(\rho_p-\eps_p)n}$.
\end{lemma}

\begin{proof}
Let $A_n$ be the maximum of $\abs{n!\,[z^n]g}_p$ over $g\in\calO[[\phi]]$, attained at one of the powers $\phi^i$, $0\le i\le n$, by truncation and the ultrametric inequality. The formal group law expresses $g(z+u)$ as a power series in $\phi(z)$ and $\phi(u)$ with coefficients in~$\calO$. Comparing the coefficients of $z^nu^l$ and multiplying by $n!l!$ gives $A_{n+l}\le A_nA_l$.

If $p$ is nonsplit, Lemma~\ref{lem:div-elliptic}(2) gives $\xi(\mathfrak c\pi_p Z)=\pi_p\psi(Z)$, with $\mathfrak c$ a unit and $v_p(\pi_p)=\rho_p$. In the residue field, $\psi(Z)=\sum_{l\ge0}(-1)^l Z^{q_p^l}$ by the congruence $\psi+\psi^{q_p}\equiv Z\pmod{\varpi_p}$. So for $n=q_p^l$, $\abs{[z^n]\xi}_p=p^{\rho_p(n-1)}$ and, by Legendre's formula, $v_p(n!)=\eps_p(n-1)$. As $\xi\in\calO[[\phi]]$, $A_np^{(\eps_p-\rho_p)n}\ge p^{\eps_p-\rho_p}$ for these~$n$.

If $p$ splits in~$K$, the reduction is ordinary (proof of Lemma~\ref{lem:nor-period}(1)), so the reduced formal group has height one. For $n=p^l$, let $F_n(T_1,\dots,T_n)$ denote addition of $n$ points in the parameter~$\phi$. As $\phi'(0)=1$, comparing the coefficients of $z_1\cdots z_n$ in $F_n(\phi(z_1),\dots,\phi(z_n))=\phi(z_1+\cdots+z_n)$ gives $[T_1\cdots T_n]F_n=n![z^n]\phi(z)$. The cyclic shift of the variables preserves~$F_n$ and fixes only the monomial $T_1\cdots T_n$ in degree~$n$. Every other orbit in that degree has cardinality divisible by~$p$, so $n![z^n]\phi(z)\equiv[T^n]F_n(T,\dots,T)\pmod p$. The reduction of $[p](T)$ has order~$p$ at zero, so that of $F_n(T,\dots,T)=[p^l](T)$ has order~$p^l$. Hence $A_{p^l}\ge1$.

In either case, $b_n=A_np^{(\eps_p-\rho_p)n}$ satisfies $b_n\ge1$ for arbitrarily large~$n$. If $b_l<1$ for some $l\ge1$, writing $n=ql+s$ with $0\le s<l$ gives $b_n\le b_l^q\max_{0\le i<l}b_i\to0$ as $n\to\infty$, a contradiction.
\end{proof}

\begin{proposition}[One Taylor coefficient]\label{prop:gen-rank-twelve}
Let $n=(n_\tau)_{\tau\in\mathcal P}$ be a family of integers with $w_\tau\le n_\tau\le w_\tau+N_1+(2m+1)r^8$ for every~$\tau$. There exists $t_*\in\C^\times$ with $\log\abs{\sigma t_*}\le B_0/4$ for all $\sigma\in\Aut\C$ and with the following property. For every prime~$p$ and every field embedding $\iota\colon\C\hookrightarrow\C_p$, there are a column~$x_0$ modulo~$\bar\pi_{01}$ and a multi-index~$\alpha$ with $\sum_{i=1}^{12}\alpha_{\tau,i}=n_\tau$ for each~$\tau$ such that
\begin{equation}\label{eq:gen-rank-twelve}
 \Abs{\iota\Bigl(c_{\rm vac}^{12}\prod_\tau n_\tau!\;[Z^\alpha]J_{x_0}\big/t_*\Bigr)}_p\ge p^{-f(p)}\,.
\end{equation}
\end{proposition}

\begin{proof}
For each of the twelve matrix entries we use a product of elliptic theta functions along the same linear forms.

Put $\zeta=\zeta_{N_1}$, $c_K=(1+\sqrt{-d})/2$, $N_K=c_K\bar c_K=(1+d)/4$ and $R'=3\sum_\tau n_\tau$. We need vectors $v_i\in\mathfrak a_E$ with multiplicities $c_i\ge R'$ such that
\begin{equation*}
 \sum_i c_i\,\sigma(v_i)\overline{\tau(v_i)}=p_{01}\ind_{\sigma=\tau}
 \qquad(\sigma,\tau\in\mathcal P)\,.
\end{equation*}
The $N_1$ powers of~$\zeta$ give this identity with $N_1$ in place of~$p_{01}$. For a second family, choose $0\le t_0<N_1$ with $N_Kt_0^2+t_0+1=N_1h_0$ for some integer~$h_0$. Indeed, $t\mapsto N_Kt^2+t$ permutes the residue classes modulo~$N_1$, as every prime dividing~$N_1$ divides~$N_K$ and hence $1+N_K(t+t')$ is a unit modulo~$N_1$ for all integers $t,t'$. Put $\beta=\bar c_K+N_Kt_0$, so that $\beta\bar\beta=N_KN_1h_0$. For each prime $s\mid N_1$, put $\zeta_s=\zeta^{N_1/s}$, let $P_s$ be the product of the prime divisors of~$N_1$ other than~$s$, and take the vectors
\begin{equation*}
 \zeta^{j'}\left(\ind_{k'=0}\zeta_s^{i'}+
       \frac{\beta P_s}{N_1}(\zeta_s^{i'}-\zeta_s^{k'})\right)
 \qquad (0\le j'<N_1/s,\quad 0\le i',k'<s)\,.
\end{equation*}
For fixed~$s$ and $\sigma\ne\tau$, the sum over $i',k'$ vanishes if $\sigma(\zeta_s)\ne\tau(\zeta_s)$, and otherwise the sum over~$j'$ vanishes. For $\sigma=\tau$, the sum is $N_1+(1+2N_Kt_0)P_s+2s N_Kh_0 P_s^2$. Summing over~$s$ gives an integer $N_2\le10d^2N_1^5$ with $N_2\equiv P_s\pmod s$ for every prime $s\mid N_1$, so $\gcd(N_1,N_2)=1$. By Lemma~\ref{lem:sizes}, $p_{01}-R'(N_1+N_2)\ge(N_1-1)(N_2-1)$. Write the left side as a nonnegative integral combination of $N_1$ and~$N_2$, taking the coefficient of~$N_2$ in $[0,N_1-1]$ in the required class modulo~$N_1$. Adding $R'$ to each coefficient gives the two multiplicities.

By the cyclotomic product formula, $N_1/\Phi'_{N_1}(\zeta)$ is, up to a unit, the product of $1-\zeta^{N_1/s}$ over the primes $s\mid N_1$. Hence for $p\mid N_1$, the valuation of $\Phi'_{N_1}(\zeta)$ is $\delta_p=v_p(N_1)-1/(p-1)$. At a place above~$p$ containing~$c_K$, $\beta$ is a unit. For $s=p$, $\zeta_s^{i'}-\zeta_s^{k'}$ is divisible by $1-\zeta_p$, of valuation $1/(p-1)$, and for $s\ne p$, $p\mid P_s$. So every $v_i$ has valuation at least $-\delta_p$. At the conjugate places, $\beta$ is divisible by $N_1$ locally as $\bar\beta$ is a unit. Hence $v_i\in\mathfrak a_E$ by~\eqref{eq:nor-alpha}.

Put $\mu_{i\tau}=\iota(\varsigma_1\overline{\tau(v_i)})$. The matrix $(\mu_{i\tau})$ is integral and has a row of units. For $p\nmid N_1$, take $v_i=1$ (Lemma~\ref{lem:nor-scale}). For $p\mid N_1$, as all $\tau$ fix~$K$, the formula for $\varsigma_0^{n_Fh_E}$ in the proof of that lemma gives $v_p(\iota\varsigma_1)=\delta_p$ if $v_p(\iota\bar c_K)>0$, and zero otherwise. In the first case, the vector with $s=p$, $j'=i'=0$ and $k'=1$ satisfies $v_p(\iota(\overline{\tau(v_i)}))=-\delta_p$ for all~$\tau$, as $\iota(\bar\beta)$ and $P_p$ are units. In the second case $v_i=1$ will do.

For one matrix entry, with variables $Z=(Z_\tau)_{\tau\in\mathcal P}$, apply~$\iota$ to the Taylor coefficients of the elliptic functions and put $L_i(Z)=\sum_\tau\mu_{i\tau}Z_\tau$, $\Theta(Z)=\prod_i\theta_{\rm hp}(L_i(Z))^{c_i}$. Let $\mathcal A$ be the ring of power series in the $\phi(L_i)$ with coefficients in~$\calO$. For a multi-index $\nu=(\nu_\tau)_{\tau\in\mathcal P}$ and an integer $h\ge1$, write $\abs\nu=\sum_\tau\nu_\tau$, $\nu!=\prod_\tau\nu_\tau!$ and put
\begin{equation*}
 S(\nu)=\max_{H\in\mathcal A}\abs{[Z^\nu]H\Theta}_p\,,\qquad
 S^{(h)}(\nu)=\max_{\nu^{(1)}+\cdots+\nu^{(h)}=\nu}\prod_{i=1}^h S(\nu^{(i)})\,.
\end{equation*}
As $\phi(0)=0$, only monomials in the $\phi(L_i)$ of total degree at most~$\abs\nu$ contribute to the coefficient of~$Z^\nu$, and one of them attains the first maximum by the ultrametric inequality. In particular, $S(0)=1$. Combining decompositions of~$\nu$ and~$\nu'$ gives $S^{(h+h')}(\nu+\nu')\ge S^{(h)}(\nu)S^{(h')}(\nu')$.

By the four-square theorem applied to $p^s-2$ and compactness of~$\Z_p^4$, there are $t_1,\dots,t_4\in\Z_p$ with $\sum_h t_h^2=-2$. For each integer~$t$, the ratio $\theta_{\rm hp}(tz)/\theta_{\rm hp}(z)^{t^2}$ is a unit in~$\calO[[\phi]]$ by the argument for $\mathcal E_1$ in the proof of Lemma~\ref{lem:chs-torsion}, as $\theta_{\rm hp}$ is even and $\theta_{\rm hp}(0)=1$. This extends to $t\in\Z_p$ by approximation by integers, as the binomial expansion makes each coefficient in~$\phi$ continuous in~$t$. Taking the product of the ratios for $t=t_h$ at the forms $L_i$ with multiplicities $c_i$ gives $\Theta^{-1}=H\Theta\prod_{h=1}^4\Theta(t_hZ)$ for some $H\in\mathcal A$. As $\abs{t_h}_p\le1$, convolution gives $\abs{[Z^\nu]\Theta^{-1}}_p\le S^{(5)}(\nu)$ and, on writing $G=(G\Theta)\Theta^{-1}$, $\abs{[Z^\nu]G}_p\le S^{(6)}(\nu)$ for every $G\in\mathcal A$. Choose a row~$i$ with $\mu_{i\tau}$ a unit for every~$\tau$. For $G=g(L_i)$ with $g$ as in Lemma~\ref{lem:gen-formal} for $n=\abs\nu$, the multinomial formula gives
\begin{equation}\label{eq:gen-M6}
 S^{(6)}(\nu)\ge p^{(\rho_p-\eps_p)\abs\nu+\sum_\tau v_p(\nu_\tau!)}\,.
\end{equation}
If $p$ splits in~$K$, then $\rho_p=\eps_p$ and $f(p)=0$, so~\eqref{eq:gen-M12} below follows from $S^{(12)}(n)\ge S^{(6)}(n)S^{(6)}(0)$.

For $p$ nonsplit, $S^{(6)}(\nu)\ge1$ for every~$\nu$. Indeed, $p\nmid N_1p_{01}$ and $\iota(\varsigma_1)$ is a unit. For each~$\tau$, the series
\begin{equation*}
 P_\tau(Z)=\frac{\sum_i c_i\,\iota(\tau(v_i))\phi(L_i(Z))}
                  {p_{01}\,\iota(\varsigma_1)}\ \in\mathcal A
\end{equation*}
has linear term $Z_\tau$ by the Gram identity and $\phi'(0)=1$. Taking $G=\prod_\tau P_\tau^{\nu_\tau}\in\mathcal A$ gives the bound, as $[Z^\nu]G=1$.

Suppose now that $p$ is inert. The coefficient~$u_1$ of~\eqref{eq:div-expansion} satisfies $v_p(u_1)=\eps_p-1$. Indeed, by~\eqref{eq:div-logarithm} with $q_p=p^2$, $\xi=\mathfrak c^{-1}z+O(z^{p^2})$. For $g\in\calO[[\xi]]$, the coefficient $[z^p]g$ is therefore integral, so $[z^{p-1}]g'=p[z^p]g$ vanishes modulo the maximal ideal. The invariant derivative preserves $\calO[[\xi]]$, and
\begin{equation*}
 (X^uX')'=(4u+6)X^{u+2}+(u+1)a_1^2X^{u+1}+(4u+2)X^u\,.
\end{equation*}
If $[z^{p-1}]X$ vanished modulo the maximal ideal, the recurrence would give $[z^{p-1}]X^l\equiv0$ modulo that ideal for $1\le l\le(p-1)/2$, as $4u+6$ is a unit for $0\le u\le(p-5)/2$. But $[z^{p-1}]X^{(p-1)/2}=1$ since $X=z^2+O(z^3)$. So $[z^{p-1}]X$ is a unit. By Lemma~\ref{lem:div-elliptic}(1), $(\log\theta_{\rm hp})''=A-X$ with $A=\theta_{\rm hp}''(0)$, giving $v_p([z^{p+1}]\log\theta_{\rm hp})=-1$. The substitution $z=\mathfrak c\pi_p Z$ changes this valuation to $(p+1)\rho_p-1=\eps_p-1$. As $\Xi_0(0)=1$ and $p+1$ is a unit, $[Z^{p+1}]\log\Xi_0$ is integral, so comparison of the coefficients of $Z^{p+1}$ in the logarithm of~\eqref{eq:div-expansion} gives the asserted valuation of~$u_1$.

By~\eqref{eq:div-expansion}, $\Theta_p(Z)=\Theta(\pi_p Z)=V(Z)\exp(\kappa\Psi(Z))$, where $\kappa=u_1$, $V\in\calO[[Z]]^\times$ and
\begin{equation*}
 \Psi=\sum_i c_i\left(\psi(L_i/\mathfrak c)^{p+1}
                  +\frac{u_2}{u_1}\psi(L_i/\mathfrak c)^{p+p^2}\right)\,.
\end{equation*}
By the bound on $v_p(u_2)$ in Lemma~\ref{lem:div-elliptic}(2), $\Psi$ is integral. Modulo the maximal ideal, $\psi(W)=\sum_{l\ge0}(-1)^l W^{p^{2l}}$ and $\psi'=1$, so only the terms of exponent $p+1$ contribute to $\partial_\rho\Psi$. The only possible monomials in the reduction are $Z_\sigma^{p^e}$ for positive odd~$e$, the coefficient of each being a unit multiple of $\sum_i c_i\mu_{i\sigma}^{p^e}\mu_{i\rho}$. Let $\sigma_1$ be the embedding of~$E$ indexed by $1\in\mathcal P$, so that $\tau(v_i)=\sigma_1(v_i^{[\tau]})$. By Lemma~\ref{lem:nor-frobenius}, applied with $\iota\circ\sigma_1$ and $c_i$ copies of each~$v_i$, the sum is nonzero modulo the maximal ideal exactly when $\rho=[-p^e]\sigma$.

Consider the directed graph on $\mathcal P$ with an edge $\sigma\to[-p^e]\sigma$ of length~$e$ for each positive odd~$e$. Select at most one edge from each~$\sigma$. For a selected edge of length $i_\sigma$ and multiplicity $y_\sigma\ge1$, put $b^{\rm out}_\sigma=p^{i_\sigma}y_\sigma$, and put $b^{\rm out}_\sigma=y_\sigma=0$ if no edge is selected from~$\sigma$. Let $b^{\rm in}_\rho$ be the sum of the multiplicities of the selected edges ending at~$\rho$ and put $b'=b^{\rm out}+b^{\rm in}$. Suppose $b'\le n$ coordinatewise and that, for each selected edge $\sigma\to\rho$, no shorter edge from any $\sigma'$ with $y_{\sigma'}>0$ ends at~$\rho$.

If at least one edge is selected, give $Z_\sigma$ weight one for $y_\sigma>0$ and weight $p^{\max_{y_\sigma>0}i_\sigma}$ otherwise. For each selected edge $\sigma\to\rho$, the unique monomial of least weight in the reduction of $\partial_\rho\Psi$ is $Z_\sigma^{p^{i_\sigma}}$, as no shorter edge from a selected source ends at~$\rho$ and $\sigma\mapsto[-p^e]\sigma$ is a permutation for each~$e$. For a multi-index~$\nu$, put $Q_\nu=\kappa^{-\abs\nu}\Theta_p^{-1}\partial^\nu\Theta_p$. With $\mathbf e_\rho$ the coordinate vector at~$\rho$, differentiation gives
\begin{equation*}
 Q_{\nu+\mathbf e_\rho}=(\partial_\rho\Psi)Q_\nu+
 \kappa^{-1}\left(\partial_\rho Q_\nu+Q_\nu V^{-1}\partial_\rho V\right)\,.
\end{equation*}
As $Q_0=1$ and $v_p(\kappa^{-1})>0$, induction gives $Q_\nu\in\calO[[Z]]$ with reduction $\prod_\rho(\partial_\rho\Psi)^{\nu_\rho}$ modulo the maximal ideal. For $\nu=b^{\rm in}$, the unique monomial of least weight in this product is $Z^{b^{\rm out}}$, so $[Z^{b^{\rm out}}]Q_\nu$ is a unit. Comparing coefficients of $Z^{b^{\rm out}}$ in $Q_\nu=\kappa^{-\abs\nu}\Theta_p^{-1}\partial^\nu\Theta_p$ and using the bound for the coefficients of $\Theta^{-1}$, we obtain, for some $\gamma+\eta=b^{\rm out}$,
\begin{equation*}
 1\le p^{(\eps_p-1)\abs{\nu}-\rho_p\abs{b'}-v_p(\nu!)} S^{(5)}(\gamma)S(\eta+\nu)\,,
\end{equation*}
since $(\eta+\nu)!/\eta!$ is an integer multiple of~$\nu!$. As $\gamma+\eta+\nu=b'$, the definition of $S^{(6)}$ gives
\begin{equation}\label{eq:gen-arrows}
 \log_pS^{(6)}(b')\ge \rho_p\abs{b'}+(1-\eps_p)\abs{b^{\rm in}}+\sum_\tau v_p(b^{\rm in}_\tau!)\,.
\end{equation}
With no edges selected, $b'=b^{\rm in}=0$ and~\eqref{eq:gen-arrows} holds with equality, also for~$p=d$.

Put $C_{\rm w}=\lceil4b/k\rceil$, $n'_\tau=\max(n_\tau-C_{\rm w},0)$ and $D_\tau=((n'_\tau+1)\cdots(n'_\tau+C_{\rm w}))^2$. We claim
\begin{equation}\label{eq:gen-M12}
 \log_pS^{(12)}(n)\ge\sum_\tau v_p(n_\tau!)-f(p)-\sum_\tau v_p(D_\tau)\,.
\end{equation}
To prove~\eqref{eq:gen-M12} for nonsplit~$p$, we divide the twelve matrix entries into two groups of six. Assigning the order $b'$ of~\eqref{eq:gen-arrows} to the first group and $n-b'$ to the second gives $S^{(12)}(n)\ge S^{(6)}(b')S^{(6)}(n-b')$. Put $L=N_1+(2m+1)r^8$. By Lemma~\ref{lem:sizes}, $L\le x^{42}<C_{\rm w}$ and $n_\tau\le2b$ for sufficiently large~$x$.

Suppose first that $p>k$. Then $p$ is inert as $d<k$. Put $q_\tau=\lfloor n'_\tau/p\rfloor$ and $y_\tau=\min(q_\tau,n_{[-p]\tau})$. For $y_\tau>0$, select the edge of length one from~$\tau$ with multiplicity~$y_\tau$. As $\tau\mapsto[-p]\tau$ is a permutation, at most one selected edge ends at~$\tau$, with multiplicity at most $n_\tau$ and at most $2b/p\le C_{\rm w}$. So $b'_\tau=py_\tau+b^{\rm in}_\tau\le n'_\tau+\min(n_\tau,C_{\rm w})=n_\tau$. As $\rho_p(p+1)=\eps_p$, \eqref{eq:gen-arrows} for the first six entries and $S^{(6)}(n-b')\ge1$ for the other six give $\log_p S^{(12)}(n)\ge\sum_\tau y_\tau$. By Legendre's formula,
\begin{equation*}
 v_p(n_\tau!)=v_p(n_\tau!/n'_\tau!)+q_\tau+v_p(q_\tau!)\,.
\end{equation*}
The quotient $n_\tau!/n'_\tau!$ divides $\sqrt{D_\tau}$, as does $q_\tau!$ since $q_\tau\le C_{\rm w}$ and $C_{\rm w}!$ divides the product of any $C_{\rm w}$ consecutive positive integers. As $n'_\tau\le w_\tau$,
\begin{equation*}
 q_\tau-y_\tau\le (w_\tau/p-w_{[-p]\tau})_+\le f_p(w_\tau,\tau)\,.
\end{equation*}
Summing over~$\tau$ gives~\eqref{eq:gen-M12}.

Suppose now that $p\le k$. For $p$ inert, select the edges of odd length $e<e_2$ with both endpoints in the set~$\mathcal S$ of Lemma~\ref{lem:separated-classes}, giving the edge from~$\sigma$ of length~$e$ multiplicity $\lfloor n_\sigma/p^e\rfloor$ and omitting edges of multiplicity zero. Among any $2e_2+1$ consecutive terms of an orbit under multiplication by~$-p$, at most two belong to~$\mathcal S$. Indeed, if $\sigma,(-p)^i\sigma,(-p)^{i'}\sigma\in\mathcal S$ for $0<i<i'\le2e_2$, then $((-p)^i)^{i'}=((-p)^{i'})^i$ and Lemma~\ref{lem:separated-classes}(2) gives equality of the three classes. But a repetition would give $(-p)^i\equiv1\pmod{2^{e_2}}$ for some $1\le i\le2e_2$. For odd~$i$, this implies $2^{e_2}\le p+1$. For even~$i$, repeatedly factoring differences of squares gives
\begin{equation*}
 v_2(p^i-1)=v_2(p-1)+v_2(p+1)+v_2(i)-1
        \le \log_2(p+1)+v_2(i)\,.
\end{equation*}
In either case, $2^{e_2}\le2e_2(p+1)$, contrary to $2^{e_2}\ge x^{11}$, $e_2=O(\log x)$ and $p\le3x^5$. So no two selected edges share an endpoint, and a shorter edge from another selected source to the same target would likewise give three terms of the orbit in~$\mathcal S$. For each selected edge $\sigma\to\rho$, $w_\sigma=w_\rho=a/x$, so $y_\sigma\le(a/x+L)/p\le a/x\le n_\rho$. Hence $b'\le n$. For $p=d$ we select no edges. No two members of~$\mathcal S$ have ratio $-d^e$ for $e\ge1$, as they are congruent modulo~$M$ and $-d^e\not\equiv1\pmod M$.

Put $R=n-b'$ and $h_p=\eps_p-\rho_p$. For every integer $0\le t\le2b$, Legendre's formula gives $0\le \eps_p t-v_p(t!)\le1+\log_p(2b+1)$. We use the lower bound for $v_p(t!)$ at $t=b^{\rm in}_\tau,R_\tau$ and the upper bound at $t=n_\tau$. As $\abs{b^{\rm in}}=\sum_\tau y_\tau$, adding~\eqref{eq:gen-arrows} for~$b'$ to the base-$p$ logarithm of~\eqref{eq:gen-M6} for~$R$ gives
\begin{equation*}
 \log_p S^{(12)}(n)-\sum_\tau v_p(n_\tau!)
 \ge \sum_\tau\left(-h_p n_\tau+y_\tau-2(1+\log_p(2b+1))\right)\,.
\end{equation*}
Write $\lambda=(1-\chi_d(p))/2$. Summing over the exponents in~\eqref{eq:gen-local-ask} gives $h_p=\lambda\sum_e p^{-e}$, so $h_pw_\tau-f_p(w_\tau,\tau)=\lambda\sum_e\min(w_\tau/p^e,w_{[-p^e]\tau})$. For $e<e_2$, the summand is at most $a/x_1$ unless both classes belong to~$\mathcal S$, which for fixed~$\tau$ occurs at most once. In that case $w_\tau/p^e\le y_\tau+1$. The sum over $e\ge e_2$ is at most $4b/p^{e_2}$. Since $n_\tau-w_\tau\le L$,
\begin{align*}
 &h_p n_\tau-y_\tau+2(1+\log_p(2b+1))-f_p(w_\tau,\tau)\\
 &\qquad\le L/(p-1)+1+e_2a/x_1+4b/p^{e_2}+2(1+\log_p(2b+1))\\
 &\qquad\le2\lfloor C_{\rm w}/p\rfloor\le v_p(D_\tau)\,.
\end{align*}
The middle line is $o(b/x^{10})$ uniformly in $p\le k$ by Lemma~\ref{lem:sizes}, $e_2=O(\log x)$ and $p^{e_2}\ge x^{11}$, while $C_{\rm w}/p\ge4b/(9x^{10})$. Summing over~$\tau$ proves~\eqref{eq:gen-M12}.

Choose $\alpha^{(1)}+\cdots+\alpha^{(12)}=n$ with $\prod_{h=1}^{12}S(\alpha^{(h)})=S^{(12)}(n)$, and put $\alpha_{\tau,h}=\alpha^{(h)}_\tau$. For each~$h$, let $\prod_i\phi(L_i)^{e_{ih}}$ be a monomial attaining $S(\alpha^{(h)})$ with $\sum_i e_{ih}\le\abs{\alpha^{(h)}}$. Each function $f_{ih}=\phi^{e_{ih}}\theta_{\rm hp}^{c_i}$ is entire, since $\phi$ has a triple pole at the simple zero of $\theta_{\rm hp}$ and $3e_{ih}\le3\sum_\tau n_\tau\le c_i$. In the period coordinates $z=(z_{\tau,h})$, write $z_h=(z_{\tau,h})_\tau$ and put
\begin{equation*}
 \ell_i(z_h)=\bar\pi_{01}^{-1}\sum_\tau\overline{\tau(v_i)}z_{\tau,h}\,,\qquad F_0(z)=\prod_{i,h}f_{ih}(\ell_i(z_h))\,.
\end{equation*}
For $Z_h=(Z_{\tau,h})_\tau$, the image of $\ell_i(\bar\pi_{01}\varsigma_1 Z_h)$ under~$\iota$ is $L_i(Z_h)$. By~\eqref{eq:nor-alpha}, $\ell_i(\Omega_0\bar\pi_{01}\underline l)=\Omega_0\tr_{E/K}(\bar v_i l)\in\Lambda_{\rm id}$ for $l\in\mathfrak a_E$, and the Gram identity divided by $\pi_{01}\bar\pi_{01}=p_{01}$ gives the polarization for each matrix entry.

To check the sign, put $B(\omega,\omega')=\im(\bar\omega\omega')/\covol(\Lambda_{\rm id})$. For $\omega\in\Lambda_{\rm id}$, the sign of Definition~\ref{def:nor-theta} is $(-1)^{B(c_K\omega,\omega)}$. Indeed, modulo~$2$ the action of $c_K$ on $\calO_K/2\calO_K=\F_2\times\F_2$ is projection onto one factor, so by unimodularity of~$B$ the unique class with negative sign is the sum of the two nonzero coordinate vectors, namely the class of~$2z_0$. As the forms $\ell_i$ commute with~$c_K$, the Gram identity gives, at $\lambda=\Omega_0\underline l\in\bar\pi_{01}\Lambda_0$, the exponent $\im H_{\mathcal P}(c_K\lambda,\lambda)=-\tr_{F/\Q}(\bar ll)$. This gives the vacuum sign by Section~\ref{subsec:nor-vacuum}. As $\phi$ is elliptic, $F_0$ belongs to the same theta space on $(\bar\pi_{01}\Lambda_0)^{12}$ as the normalized vacuum vector $\mathsf v=(c_{\rm vac}v_{\rm vac})^{\otimes12}$.

For every torsion point~$y$, $(U_y f_{ih})(0)$ is integral. Indeed, with $e=e_{ih}$, $c=c_i$ and $\theta=\theta_{\rm hp}$, $f_{ih}=\phi^e\theta^c$ and $U_y f_{ih}=\phi(\cdot-y)^e(U_y\theta)^c$. Choose $l\ge1$ with $ly=0$ on the torus and take $y_0=y/l$ for a representative of~$y$. By~\eqref{eq:chs-translation},
\begin{equation*}
 \frac{(U_y f_{ih})(lu)}{\theta(u)^{cl^2}}
 =\phi\bigl(l(u-y_0)\bigr)^e
    \bigl(\mathcal E_1(u-y_0)\mathcal E_2(u)\bigr)^c\,,
 \qquad
 \mathcal E_1(u)=\frac{\theta(lu)}{\theta(u)^{l^2}}\,,\quad
 \mathcal E_2=(U_{y_0}\theta/\theta)^{l^2}\,.
\end{equation*}
The factor $\phi(l(u-y_0))^e\mathcal E_1(u-y_0)^c=f_{ih}(l(u-y_0))/\theta(u-y_0)^{cl^2}$ can have a pole only at $y_0+z_0$, of order at most $cl^2$, as $f_{ih}$ is entire. The divisor $cl^2[y_0+z_0]-cl^2[z_0]$ of $\mathcal E_2^c$ leaves $z_0$ as the only possible pole of the quotient on the left. Both $\mathcal E_1$ and $\mathcal E_2$ have vertical order zero by the proof of Lemma~\ref{lem:chs-torsion}. As translation extends to an automorphism of the smooth model~\cite[2.1.2]{KatzMazur1985} and multiplication by~$l$ is surjective on each special fiber, the pullback of~$\phi$ is regular at the generic point of each such fiber, even at primes dividing~$l$. The identity section is disjoint from~$z_0$, so by normality the quotient is regular there. Its value is $(U_y f_{ih})(0)$, as $\theta(0)=1$. By the Gram identity, each torsion translate of~$F_0$ is a product of such translates, so its value at zero is integral.

On this theta space, put $\ell_\alpha(G)=[Z^\alpha]G(\bar\pi_{01}\varsigma_1 Z)$. As the twelve factors indexed by~$h$ depend on disjoint sets of variables, $\abs{\iota(\ell_\alpha(F_0))}_p=\prod_h S(\alpha^{(h)})=S^{(12)}(n)$. By unimodularity of~$\Lambda_0$, the quotient of the dual lattice by the period lattice is $H'=(\pi_{01}^{-1}\Lambda_0/\bar\pi_{01}\Lambda_0)^{12}$, of order $p_{01}^{24n_F}$. For any choice of representatives of~$H'$, Lemma~\ref{lem:div-vacuum} gives
\begin{equation*}
 \sum_{y\in H'}\ell_\alpha(U_y\mathsf v)\,U_y^{-1}F_0
    =p_{01}^{12n_F}\ell_\alpha(F_0)\mathsf v\,.
\end{equation*}
Since $\mathsf v\ne0$ and the torsion points are dense, we may fix a torsion point~$y_*$ with $v_0=(U_{y_*}\mathsf v)(0)\ne0$. We apply $U_{y_*}$ to both sides and evaluate at zero. As the factors from the translation cocycle are roots of unity and the torsion translates of~$F_0$ take integral values at zero, each $(U_{y_*}U_y^{-1}F_0)(0)$ is integral. The ultrametric inequality gives
\begin{equation*}
 \max_{y\in H'}\abs{\iota(\ell_\alpha(U_y\mathsf v))}_p
 \ge\abs{\iota(p_{01}^{12n_F}v_0)}_p\,S^{(12)}(n)\,.
\end{equation*}
By~\eqref{eq:nor-translate}, $U_y\mathsf v$ is obtained by translation at the finite places. Outside $\Sigma_{01}\cup\bar\Sigma_{01}$, the translating vector belongs to the vacuum lattice. At $w\mid\bar\pi_{01}$, the position component is integral, and multiplication by a uniformizer carries the dual component into the dual lattice. By~\eqref{eq:nor-heisenberg}, the translated vector on the integral lattice is, up to a root of unity, a character of the additive group of residue columns, so its coefficients in the basis of point indicators are roots of unity. By Lemma~\ref{lem:nor-scale} and the ultrametric inequality, some column~$x_0$ satisfies
\begin{equation*}
 \Abs{\iota\bigl(c_{\rm vac}^{12}[Z^\alpha]J_{x_0}\bigr)}_p
 \ge\abs{\iota(p_{01}^{12n_F}v_0)}_p\,S^{(12)}(n)\,.
\end{equation*}
The same argument applies at $p_0$ and $p_1$ since the expansion in indicators involves no division by the order of the group. Multiplying the coefficient by $\prod_\tau n_\tau!$ and applying~\eqref{eq:gen-M12} gives~\eqref{eq:gen-rank-twelve} with
\begin{equation*}
 t_*=v_0\,p_{01}^{24n_F}\prod_\tau D_\tau\,.
\end{equation*}
Indeed, $\abs{p_{01}^{24n_F}}_p\le\abs{p_{01}^{12n_F}}_p$. By Lemma~\ref{lem:nor-vacuum}(3), $\log\abs{\sigma v_0}\le O_d(N_1^2)$ for every $\sigma\in\Aut\C$. Since $B_0=n_Fa\mathcal L^3/(mk)$, $a\ge xb$, $m\le2\sqrt x$ and $\log b=\mathcal L$, Lemma~\ref{lem:sizes} gives $\log\abs{\sigma t_*}\le O_d(N_1^2)+24n_F\log p_{01}+2n_F C_{\rm w}\log(3b)\le B_0/4$ for sufficiently large~$x$.
\end{proof}

\subsection{The rank-one scalar}\label{subsec:gen-rank-one}

Let $P=(\nu,z)$ consist of a character~$\nu$ of $\U(1)(F)\backslash\U(1)(\A_F)$ of weight $(-c_\tau)_\tau$, with finite unit character tame at~$\Sigma_{01}$ and trivial elsewhere, and an integer $2\le z\le\min_\tau c_\tau$. This includes all $(\nu,z)\in\mathcal P_{\mathrm c}$ with $z\ge2$ (Definition~\ref{def:prj-pairs}), in particular all $(\nu,z)\in\mathcal P_{1,j}$. Indeed, for the latter $z\le r\le c_\tau\le w_j(\tau)\le4b$ by Lemma~\ref{lem:sizes}(4),(6), and $\omega_w^{\,j}\ne1$ as $j\le m<B_{\mathrm t}$. For a twist~$\xi$, $X_{P,\xi}=\Xi_{Q_\xi}(\xi)$ (Section~\ref{subsec:chs-measure}) is the lift of the constant function from $\langle1\rangle$ to $\U(I_{2z})$ with $\nu\xi\upsilon_{\U(1)}^{\,z}$ attached, $c_{\rm vac}^{2z}$ times the Fock monomial $\prod_\tau(\varsigma_{\rm F}Z_{\tau,1})^{c_\tau-z}$ (Lemma~\ref{lem:nor-scale}), $\varphi^\star$ of Lemma~\ref{lem:prj-local-integrals} at $\Sigma_{01}\cup Q_\xi$ and the vacuum vector elsewhere. The Haar measure gives volume one to $\U(1)(F\otimes\R)\mathsf K^{(1)}_\xi$, where the source level $\mathsf K^{(1)}_\xi$ consists of the elements of $\prod_v\U(1)(\calO_v)$ congruent to~$1$ modulo~$w$ at $w\in\Sigma_{01}\cup Q_\xi$. Its classes, $N_T$ in number for $\xi=1$, have trivial stabilizers (Lemma~\ref{lem:prj-stabilizers}(1)). So, by Section~\ref{subsec:chs-measure},
\begin{equation*}
 X_{P,\xi}=c_{\rm vac}^{2z}\sum_{\mathfrak t}(\nu\xi)(\mathfrak t)^{-1}\,\theta^\circ(\mathfrak t,\cdot)
\end{equation*}
over representatives~$\mathfrak t$ of these classes, where $\theta^\circ$ is the kernel of these data without the factor~$c_{\rm vac}^{2z}$ and with the trivial splitting character of~$I_{2z}$. We regard $X_{P,\xi}$ as an algebraic modular form through~\eqref{eq:row-scalar}. Norms and inner products of forms on $\U(I_{2z})$ are the class sums~\eqref{eq:row-class-sum} at the level of this lift: the elements of the stabilizer of the standard lattice whose reduction fixes~$\epsilon_1$ at $w\in\Sigma_{01}$ and the line $\langle\epsilon_1\rangle$ at $w\in Q_\xi$, acting on~$X_{P,\xi}$ by a character. For $P\in\mathcal P_{1,j}$ they are those of the space~$\mathcal{H}$ of Definition~\ref{def:prj-tested}. Put
\begin{equation}\label{eq:gen-rank-one-norm}
 I_{P}(\xi)=G_*\,\delta_{P}^{\,2}\,\norm{X_{P,\xi}}^2\,,\qquad\delta_{P}=p_{01}^{4n_Fz}(p_{01}d)^{\sum_\tau(c_\tau-z)}\,.
\end{equation}
For $P\in\mathcal P_{\mathrm c}$, a count of unit indices at~$Q_\xi$ (Lemma~\ref{lem:prj-local-integrals}(3)) and Proposition~\ref{prop:chs-measure}(2) give $I_{P}(\xi)>0$ and $I_{P}(\xi)/I_{P}(1)=R_{\nu,z}(\xi)$, a ratio of winding integrals (Definitions~\ref{def:prj-pairs} and~\ref{def:gen-hecke}). For $P\in\mathcal P_{1,j}$, $\C X_{P,\vartheta}$ is the line of Section~\ref{subsec:gen-twists}. If $\nu$ has parallel weight $-z$, that is, if $c_\tau=z$ for every~$\tau$, then $I_{P}(1)$ is integral at every $(p,\iota)$, and $\log\abs{\sigma I_{P}(1)}=O(x_1)$ for $\sigma\in\Aut\C$, uniformly in~$\nu$ and in $2\le z\le r$. Indeed, $I_P(1)=G_*\sum_y\abs{\Gamma_y}^{-1}\abs{\delta_PX_{P,1}(y)}^2$ over representatives~$y$ of the classes, where $\abs{\Gamma_y}$ divides~$G_*$ (Lemma~\ref{lem:prj-stabilizers}(2)). We take $\mathfrak t$ and~$y$ integral above~$p$ (Lemma~\ref{lem:tw-cayley}). Lemma~\ref{lem:gen-integral-scalar}(a) for $(\langle1\rangle,I_{2z})$ and $h=0$, with $b_{\rm dep}=1$, resp.\ $b_{\rm dep}=2$ and $M_1=B_1=1$, shows that $\delta_Pc_{\rm vac}^{2z}\theta^\circ(\mathfrak t,y)$ is integral at every~$\iota$ and has conjugates at most~$e^{O(x_1)}$, as $\delta_P\ge1$. A character~$\lambda$ of $[\U(1)]$ of finite order on~$\mathsf K^{(1)}_1$, such as~$\nu$, has $\abs{\sigma\lambda(\mathfrak t)}=\abs{\iota\lambda(\mathfrak t)}_p=1$. Indeed, $\mathfrak t^{N_T}=\gamma\mathfrak k$ with $\gamma\in\U(1)(F)$ and $\mathfrak k\in\U(1)(F\otimes\R)\mathsf K^{(1)}_1$, so $\lambda(\mathfrak t)^{N_T}$ is a root of unity times a product of integral powers of the $\tau(\gamma)$. These have modulus one under every~$\sigma$, as $\gamma\bar\gamma=1$, and are units at~$\iota$, as $\gamma$ is a unit above~$p$. So $\delta_PX_{P,1}(y)$ and its complex conjugate are integral at every~$\iota$, and the bound follows, as $G_*$ and the numbers of classes have logarithms at most $x^{O(1)}\le x_1$ (Lemmas~\ref{lem:siz-classes} and~\ref{lem:sizes}(1)).

\begin{proposition}[The rank-one scalar]\label{prop:gen-rank-one}
For $(\nu,z)\in\mathcal P_{1,j}$ (Definition~\ref{def:prj-pairs}) and the family $(\theta_{\ell,\iota})$ of Proposition~\ref{prop:twists}, the inverse ratios of winding integrals $R_{\nu,z}(\theta_{\ell,\iota}^{\,j})^{-1}$, $(\ell,\iota)\in\mathcal I$, have the logarithmic height bound $4B_0-\mathcal{U}$ with the same multiplier for all $(\ell,\iota)$.
\end{proposition}

\begin{proof}
Write $P=(\nu,z)$, $\vartheta=\theta_{\ell,\iota}^{\,j}$ and $p=\ell$.

For $\sigma$ fixing~$K$, the transport of theta germs (Lemma~\ref{lem:siz-conjugate}), the derivative scale (Lemma~\ref{lem:nor-scale}), the Gaussian second moment $\prod_\tau a_\tau!$ of the highest Fock monomial~\eqref{eq:gau-monomials} and Schur orthogonality (Lemma~\ref{lem:gau-uniform}(3)) give
\begin{equation}\label{eq:gen-transport}
 \log\abs{\sigma\norm{X_{P,1}}^2}=C_{\sigma,z}+\sum_\tau s_0(a_\tau)+\log\dim W_a+\log\Abs{L^{S_{01}}(z,\nu_\sigma^{-1})}\,,\qquad a_\tau=c_\tau-z\,.
\end{equation}
The number~$C_{\sigma,z}$ depends only on $\sigma$ and~$z$. The space~$W_a$ is the compact type. The character~$\nu_\sigma$ is the transported character. The function~$s_0$ is defined in~\eqref{eq:cmp-s0}. As the winding integral at $z\ge2$ has logarithm of modulus below~$2n_F$, $c_\tau-z\ge u_\tau$ and $s_0$ increases, $\norm{X_{P,1}}^2$ has the logarithmic height bound $B_0-\sum_\tau s_0(u_\tau)$, with the common multiplier $I_{P'}(1)/\norm{X_{P,1}}^2$ for a pair~$P'$ of the same rank with character of parallel weight~$-z$. In this common multiplier $C_{\sigma,z}$ cancels, since~\eqref{eq:gen-transport} holds for~$P'$ with the same~$z$. For $\sigma$ not fixing~$K$, $\mathrm{conj}\circ\sigma$ fixes~$K$ and gives the same absolute values.

Proposition~\ref{prop:gen-rank-twelve} with $n_\tau=c_\tau-z\in[w_\tau,w_\tau+N_1+(2m+1)r^8]$ gives~$t_*$, and $x_0$, $\alpha$ at each $(p,\iota)$. Let $\mathrm{Cl}_T$ be the group of classes of~$\U(1)$ at~$\mathsf K^{(1)}_1$, and $\mathcal X$ its group of characters, the characters of weight zero tame at~$\Sigma_{01}$ and unramified elsewhere. Let $P_2=(\nu_2,2)$ be the pair of rank four with $\nu_2$ of parallel weight $-2$ and with finite unit character $\prod_{w\in\Sigma_{01}}\omega_w$, and $P_3(\psi)=(\psi\upsilon_{\U(1)}^{-2},2)$, $P_1(\psi)=(\psi\upsilon_{\U(1)}^{10-z},z-10)$ for $\psi\in\mathcal X$, of ranks $4$ and $2z-20$ and with characters of parallel weights $-2$ and $10-z$, respectively. Each $I_{P'}(1)$ is positive as in Proposition~\ref{prop:chs-measure}(2), the Euler product at the real point $z\ge2$ being positive as in the proof of Lemma~\ref{lem:prj-edge}(2). Let $V$ be an $N_T$-th root of $\prod_{\psi\in\mathcal X}I_{P_3(\psi)}(1)I_{P_1(\psi)}(1)t_*I_{P_2}(1)$. Then $\log\abs{\sigma V}\le B_0/2$ by the bounds just proved for these parallel weights and for~$t_*$, as $O(x_1)\le B_0/12$ (Lemma~\ref{lem:sizes}(1),(4)). For $\psi\in\mathcal X$, the $N_T$ numbers $I_{P_3(\psi/\psi_1)}(1)I_{P_1(\psi_1)}(1)t_*I_{P_2}(1)$, $\psi_1\in\mathcal X$, have product~$V^{N_T}$, so one of them has $\iota$-absolute value at least $\abs{\iota V}_p$.

We fix $(p,\iota)$ and use only the fact that the conductor of~$\vartheta$ is prime to~$p$, so the construction also applies to $\iota\circ\mathrm{conj}$ and the same~$\vartheta$. Write $I_{2z}=I_{12}\perp I_4\perp I_4\perp I_{2z-20}$, and let~$B$ run over the pairs $P_2$, $P_3(\psi_3)$, $P_1(\psi_1)$ of the last three blocks, with $\psi_3,\psi_1\in\mathcal X$ chosen below, forms $X_B=X_{P_2,\vartheta}$, $X_{P_3(\psi_3),1}$, $X_{P_1(\psi_1),1}$, ranks~$2z_B$ and characters $\mu_B=\nu_2\vartheta$, $\psi_3\upsilon_{\U(1)}^{-2}$, $\psi_1\upsilon_{\U(1)}^{10-z}$. Let $\mathfrak x_0\in\U(I_{2z})(\A_{F,f})$ be trivial outside the places above $\Sigma_{01}\cup Q_\vartheta$. At $w\in\Sigma_{01}$ it lies in $\GL_{2z}(\calO_w)$, with first column reducing to~$x_0$ on the first block and to the first basis vector on the others. At $w\in Q_\vartheta$ it is the transposition of the coordinates $1$ and~$13$ followed by~$\varpi_w^{-1}$ on all blocks but the second. By~\eqref{eq:nor-split}, $\omega(1,\mathfrak x_0)$ maps the datum of~$X_{P,\vartheta}$ at $w\in\Sigma_{01}$, resp.\ $w\in Q_\vartheta$, to~$\kappa_w$ times the tensor product of $\ind_{x_0+\varpi_w\calO_w^{12}}$, resp.\ the vacuum vector, on the first block and the data of the~$X_B$. Here $\kappa_w=1$ at~$\Sigma_{01}$, and $\kappa_w=\upsilon_w(\det\mathfrak x_{0,w})^{-1}q_w^{2-z}$ at~$Q_\vartheta$ has $\abs{\iota\kappa_w}_p=1$. Indeed, $p\nmid q_w$, and $\upsilon(\varpi_w)^{h_E}=\prod_\tau\abs{\tau(\gamma)}/\tau(\gamma)$ for a generator~$\gamma$ of~$w^{h_E}$, a unit above~$p$, where $h_E$ is the class number of~$E$ (Lemma~\ref{lem:row-splitting}). As the Weil representation of a definite pair is a tensor product over the matrix entries (Section~\ref{subsec:nor-weil}), for $\mathfrak k_B\in\U(I_{2z_B})(\A_{F,f})$ and $y=\diag(1,\mathfrak k_{P_2},\mathfrak k_{P_3},\mathfrak k_{P_1})\,\mathfrak x_0$
\begin{equation*}
 \theta^\circ_\alpha(\mathfrak t,y)=\kappa\,s(\mathfrak t)\prod_B\theta^\circ_B(\mathfrak t,\mathfrak k_B)\,,\qquad\kappa=\prod_{w\in Q_\vartheta}\kappa_w\,.
\end{equation*}
Here $\theta^\circ_B$ is the kernel of~$X_B$, $\theta^\circ_\alpha$ is~$\theta^\circ$ with the Fock polynomial $(\prod_\tau n_\tau!/\alpha!)(\varsigma_{\rm F}Z)^\alpha$ in place of the monomial, and $s(\mathfrak t)$ is the kernel of the first block at $(\mathfrak t,1)$ with this polynomial, $\ind_{x_0}$ at~$\Sigma_{01}$ and the vacuum vector elsewhere. So $s(1)=\prod_\tau n_\tau!\,[Z^\alpha]J_{x_0}$. The polynomial represents the vector $v_\alpha=(\prod_\tau n_\tau!/\alpha!)Z^\alpha$ of the weight of~$X_{P,\vartheta}$, which pairs to~$\ind_{\beta=\alpha}$ with the standard monomials~$Z^\beta$. So $v_\alpha$ lies in the lattice~\eqref{eq:row-lattice}, and $\inner{v_\alpha}{X_{P,\vartheta}(y)}=c_{\rm vac}^{2z}\sum_{\mathfrak t}(\nu\vartheta)(\mathfrak t)^{-1}\theta^\circ_\alpha(\mathfrak t,y)$, as after~\eqref{eq:row-scalar}.

For $\mathfrak u\in\U(1)(\A_F)$, acting on~$I_n$ by scalars, $\omega(\mathfrak u,\mathfrak u)$ commutes with the Heisenberg translations, as $\mathfrak uM\mathfrak u^{-1}=M$. So it is a scalar~$\eta(\mathfrak u)$ (Section~\ref{subsec:row-kernel}), depending on the characters, and every kernel~$\theta$ of $(\langle1\rangle,I_n)$ satisfies $\theta(\mathfrak g\mathfrak u,y\mathfrak u)=\eta(\mathfrak u)\theta(\mathfrak g,y)$. The form $X=c_{\rm vac}^n\sum_{\mathfrak t}\mu(\mathfrak t)^{-1}\theta^\circ(\mathfrak t,\cdot)$ for a character~$\mu$ of parallel weight~$-n/2$ therefore satisfies $X(\mathfrak k\mathfrak u)=\eta(\mathfrak u)\mu(\mathfrak u)^{-1}X(\mathfrak k)$ for finite~$\mathfrak u$. Hence $D(\mathfrak g)=\sum_{\mathfrak k}\abs{\Gamma_{\mathfrak k}}^{-1}\overline{X(\mathfrak k)}\,\theta^\circ(\mathfrak g,\mathfrak k)$, over representatives~$\mathfrak k$ of the classes, satisfies $D(\mathfrak g\mathfrak u)=\mu(\mathfrak u)D(\mathfrak g)$, also for $\mathfrak u\in\U(1)(F\otimes\R)$, as $\mu^{-1}\theta^\circ(\cdot,\mathfrak k)$ is invariant under this group. Summing $\mu^{-1}D=D(1)$ over the classes of~$\mathfrak t$ shows that $c_{\rm vac}^nD(1)$ is $\norm X^2$ divided by their number. For~$X_B$ this number is~$N_T$, except for $B=P_2$, where it is $N_Tq'_\vartheta$ with $q'_\vartheta=\prod_{w\in Q_\vartheta}(q_w-1)$.

Let $\mathfrak k_B$ run over representatives, integral above~$p$, of the classes at the level of~$X_B$, those of rank four with components in the stabilizer of the standard lattice at the inert places. They exist by Lemma~\ref{lem:tw-cayley} and strong approximation for the special unitary group with respect to a place of~$\Sigma_{01}$ not above~$p$~\cite[Theorem~7.12]{PlatonovRapinchuk1994}, as the determinant maps that stabilizer onto $\U(1)(F_v)$ at an inert place~$v$. With the point functions~$\delta_{y,v_\alpha}$ at the level of~$X_{P,\vartheta}$ (before Lemma~\ref{lem:gen-integral-scalar}), we put
\begin{equation*}
 \Xi=\sum_{\mathfrak k}\Bigl(\prod_B\frac{G_*\delta_B^{\,2}X_B(\mathfrak k_B)}{\abs{\Gamma_{\mathfrak k_B}}}\Bigr)\,\delta_{y,v_\alpha}\,,\qquad y=\diag(1,\mathfrak k_{P_2},\mathfrak k_{P_3},\mathfrak k_{P_1})\,\mathfrak x_0\,.
\end{equation*}
It is integral at~$(p,\iota')$ for every~$\iota'$: $\abs{\Gamma_{\mathfrak k_B}}$ divides~$G_*$, $\delta_BX_B(\mathfrak k_B)$ is integral by the same argument for a character of parallel weight~$-n/2$ in rank~$n$ (at~$Q_\vartheta$ as $p\nmid q_\vartheta$, $\vartheta$ having finite order), and $y$ is integral above~$p$. By the factorization and the identity for~$D$, $\inner{\Xi}{X_{P,\vartheta}}$ is $\kappa\,c_{\rm vac}^{12}N_T^{-3}q'^{-1}_\vartheta I_{P_2}(\vartheta)I_{P_3(\psi_3)}(1)I_{P_1(\psi_1)}(1)$ times the sum over~$\mathfrak t$ of $(\nu\vartheta)^{-1}s\prod_B\mu_B=\psi\chi_Ps$, where $\psi=\psi_3\psi_1$ and $\chi_P=\nu^{-1}\nu_2\upsilon_{\U(1)}^{8-z}$. The function~$\chi_Ps$ is defined on~$\mathrm{Cl}_T$. Indeed, $\chi_P$ is trivial on~$\mathsf K^{(1)}_1$, which fixes the data of~$s$. Also $\U(1)(F\otimes\R)$ acts on the homogeneous Fock polynomials of each block by characters that depend only on the degree and multiply over the blocks. It acts on the Fock vectors of~$X_{P,\vartheta}$ and~$X_B$ by $\nu\vartheta$ and~$\mu_B$, hence on that of~$s$ by~$\chi_P^{-1}$. So the sum over~$\mathfrak t$ is $q'_\vartheta\hat s(\psi)$, with $\hat s(\psi)=\sum_{\mathfrak c\in\mathrm{Cl}_T}(\psi\chi_Ps)(\mathfrak c)$. As $\sum_{\psi\in\mathcal X}\psi(\mathfrak c)$ is~$N_T$ at the identity and~$0$ elsewhere (Lemma~\ref{lem:dict-phase}(1)), $N_Ts(1)=\sum_\psi\hat s(\psi)$. We choose~$\psi$ with $\abs{\iota\hat s(\psi)}_p\ge\abs{\iota(N_Ts(1))}_p$, then $\psi_1$ as above, and $\psi_3=\psi/\psi_1$. With $I_{P_2}(\vartheta)=R_{P_2}(\vartheta)I_{P_2}(1)$, $\abs{\iota\kappa}_p=1$ and~\eqref{eq:gen-rank-twelve}, this gives
\begin{equation}\label{eq:gen-test}
 \abs{\iota V}_p\,p^{-f(p)}\le\Abs{\iota\bigl(N_T^2\,\inner{\Xi}{X_{P,\vartheta}}/R_{P_2}(\vartheta)\bigr)}_p\,.
\end{equation}

Let $\Xi'_0$ be the vector~$\Xi$ constructed above, for $\iota\circ\mathrm{conj}$ and the same~$\vartheta$, and $\eta$ the scalar above for the kernel~$\theta$ of~$X_{P,\vartheta}$ with its own characters. As $X_{P,\vartheta}$ is a multiple of $\sum_{\mathfrak t}\theta(\mathfrak t,\cdot)$ (Section~\ref{subsec:chs-measure}), it has central character~$\eta$. The central characters of the forms with the level and character of~$X_{P,\vartheta}$ form one coset of the characters of~$\mathrm{Cl}_T$, as $\U(1)(F)$ and the elements of~$\mathsf K^{(1)}_1$ act on them by fixed scalars. So, with $\rho$ the right translation and representatives~$\mathfrak t_{\mathfrak c}$ of the $\mathfrak c\in\mathrm{Cl}_T$ integral above~$p$, $e_\eta=N_T^{-1}\sum_{\mathfrak c}\eta(\mathfrak t_{\mathfrak c})^{-1}\rho(\mathfrak t_{\mathfrak c})$ is the orthogonal projection onto central character~$\eta$. It commutes with~$e_{\mathcal Z}$ and~$H_w(X_w)$ and fixes~$X_{P,\vartheta}$. The sum of the $N_T$ central translates $\Xi'=N_Te_\eta\Xi'_0$ is integral at~$(p,\iota)$, as $\abs{\iota\eta(\mathfrak t_{\mathfrak c})}_p=1$ like $\abs{\iota\nu(\mathfrak t)}_p$, and $\inner{\Xi'}{X_{P,\vartheta}}=N_T\inner{\Xi'_0}{X_{P,\vartheta}}$.

Let $\Xi''\in\mathcal{H}$ be orthogonal to $\mathcal Z=\C X_{P,\vartheta}$, in the image of~$e_{\mathcal Z}$ and in $\ker H_w(X_w)$ at a split $w\notin S_{\mathcal D}$, where $\mathcal D$ denotes the data for~$X_{P,\vartheta}$ and $S_{\mathcal D}$ is as in Definition~\ref{def:prj-tested}, and put $\Xi'''=e_\eta\Xi''$. It has the same properties, and its theta integral in the reverse direction (Lemma~\ref{lem:gen-testing}) is invariant under right translation by $\U(1)(\A_F)$: by finite~$\mathfrak u$ by the identity for~$\eta$, and by $\U(1)(F\otimes\R)$ as this group fixes the real datum (proof of Proposition~\ref{prop:chs-measure}). So the integral is constant, a multiple of $\inner{X_{P,\vartheta}}{\Xi'''}=0$. Now $\inner{\Xi'_0}{\Xi'''}$ is a combination, over $\mathfrak k_{P_2}$, $\mathfrak k_{P_3}$ and~$\mathfrak t$, of the sums over~$\mathfrak k_{P_1}$ of $\abs{\Gamma_{\mathfrak k_{P_1}}}^{-1}\inner{v_\alpha}{\Xi'''(\diag(1,\mathfrak k_{P_1})y)}\overline{\theta^\circ_{P_1}(\mathfrak t,\mathfrak k_{P_1})}$, with $y=\diag(1,\mathfrak k_{P_2},\mathfrak k_{P_3},1)\,\mathfrak x_0$. Each sum is a multiple of a combination of the means of Lemma~\ref{lem:gen-testing} for $(1,2z,20)$, $\theta^{\rm sm}=\theta^\circ_{P_1}$, $\mathfrak g=\mathfrak t$ and the points $(y_\infty,y)$ with $y_\infty\in\U(I_{20})(F\otimes\R)$, which vanish. Indeed, $v_\alpha$ is a combination of translates of~$v^+$ by $\U(I_{20})(F\otimes\R)$. On these, $\rho(\overline{\diag(1,h)})$, $h\in\U(I_{2z-20})(F\otimes\R)$, acts by the conjugate of the scalar by which $\omega(1,h)$ acts on the vacuum vector of the last block (after~\eqref{eq:row-scalar}). Also $\mathfrak x_0^{-1}\diag(1,\mathfrak k)\,\mathfrak x_0$ lies in the level of~$X_{P,\vartheta}$ for~$\mathfrak k$ in that of~$X_{P_1(\psi_1),1}$, and has there the character of~$\mathfrak k$ on~$\theta^\circ_{P_1}$. So the integrands of these means are invariant under $\U(I_{2z-20})(F\otimes\R)$ and that level, and the means are multiples of the sums. Hence $\inner{\Xi'}{\Xi''}=N_T\inner{\Xi'_0}{\Xi'''}=0$, and $\Xi'$ satisfies the orthogonality conditions of Definition~\ref{def:prj-tested}.

Proposition~\ref{prop:twists}(1) for~$\mathcal Z$ ($s=r_{\mathcal Z}=1$), $y_1=\Xi$ and $y'_1=\Xi'$ bounds the $\iota$-absolute value of $\inner{\Xi}{X_{P,\vartheta}}\inner{X_{P,\vartheta}}{\Xi'}/\norm{X_{P,\vartheta}}^2$ by~$e^{\gamma_j(p)}$. Multiplying~\eqref{eq:gen-test} at~$\iota$ for~$\Xi$ and at $\iota\circ\mathrm{conj}$ for~$\Xi'_0$, with $R_{P_2}(\vartheta)$ real, we obtain
\begin{equation}\label{eq:gen-fit}
 \Abs{\iota\Bigl(V\bar V\,\frac{R_{P_2}(\vartheta)^2}{N_T^3\,\norm{X_{P,\vartheta}}^2}\Bigr)}_p\le e^{\gamma_j(p)+2f(p)\log p}\,.
\end{equation}

The ratio $R_{\nu,z}(\vartheta)^{-1}=\norm{X_{P,1}}^2/\norm{X_{P,\vartheta}}^2$ is the quantity in~\eqref{eq:gen-fit} times $\norm{X_{P,1}}^2$, $R_{P_2}(\vartheta)^{-2}$, $N_T^3$ and $(V\bar V)^{-1}$. With the common multipliers $V\bar V$, $I_{P'}(1)/\norm{X_{P,1}}^2$ and that of Proposition~\ref{prop:twists}(2) for $R_{P_2}(\vartheta)^{-2}$, the archimedean bounds add to $2B_0+x^{O(1)}-\sum_\tau s_0(u_\tau)$ and the finite ones to $B_0+\sum_p2f(p)\log p=B_0+\sum_\tau A_\tau(w_\tau)$ (Proposition~\ref{prop:twists}(3), grouping the prime powers in~\eqref{eq:dat-A}), which gives $4B_0-\mathcal{U}$ as $\mathcal{U}=\sum_\tau\{s_0(u_\tau)-A_\tau(w_\tau)\}$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:single-lift}}\label{subsec:gen-proof}

\begin{proof}[Proof of Proposition~\ref{prop:single-lift}]
Fix $j$ and $(\ell,\iota)$, and let $\vartheta=\theta_{\ell,\iota}^{\,j}$, of conductor prime to~$\ell$. By Proposition~\ref{prop:gen-comparison}(a),(c), Lemma~\ref{lem:one-arrow} applies with $u=u_j(\vartheta)$, $u'=\Gamma_\vartheta$, $A=A_j$, $\varkappa=\varkappa_\vartheta$, $D'=D$ and $\beta_0=c_{\mathrm{hook}}$, and~\eqref{eq:cmp-ratio} gives
\begin{equation}\label{eq:gen-ratio}
 \frac{\lambda_j(1)}{\lambda_j(\vartheta)}=\Bigl(\frac{\Pi_j(1)}{\Pi_j(\vartheta)}\Bigr)^{D}\frac{G_\vartheta}{G_1}
\end{equation}
for the Gram determinants $G_\vartheta=\det(c_{\mathrm{hook}}\,\mathrm{pr}_\vartheta\Gamma_\vartheta\Gamma_\vartheta^*|_{u_j(\vartheta)S_j})>0$ of Proposition~\ref{prop:sep-determinants}, where $\mathrm{pr}_\vartheta$ is the projection onto $u_j(\vartheta)S_j$.

As $\Gamma_\vartheta\Gamma_\vartheta^*u_j(\vartheta)S_j=\Gamma_\vartheta A_j^*S_j$ satisfies the orthogonality conditions of Definition~\ref{def:prj-tested} and is integral (Proposition~\ref{prop:gen-comparison}(b),(c), the vectors $c_{\mathrm{hook}}\,e^\#_\mu$ of Definition~\ref{def:sep-table} having integer coordinates), Propositions~\ref{prop:sep-determinants}(1) and~\ref{prop:twists}(1) give $\log\abs{\iota\,G_\vartheta}_\ell\le Dr\gamma_j(\ell)$. At the trivial twist (Lemma~\ref{lem:tw-lifts}), Propositions~\ref{prop:sep-determinants}(2) and~\ref{prop:gen-comparison}(d) give $\log\abs{\sigma\,G_1}\le O(DrB_0)$. Hence $G_\vartheta/G_1$ has the logarithmic height bound $O(DrB_0)$ (Proposition~\ref{prop:twists}(3)).

By Definitions~\ref{def:gen-hecke} and~\ref{def:prj-pairs}, $\Pi_{\Sigma_{01}}((\nu^\circ)^{-1},n)/\Pi_{\Sigma_\xi}((\nu^\circ\xi)^{-1},n)=q_\xi^{-n^2}\prod_{z\le n}R_{\nu^\circ,z}(\xi)^{-2}$, with $\abs{q_\vartheta^{-n^2}}=1$ at~$\iota$, and the factors of~\eqref{eq:gen-Pi} have this form for $(\xi,\nu^\circ)$ equal to $(\vartheta,\mu^0_j\upsilon_{\U(1)}^{\,j+(t_r-11m-1)/2})$, $(\vartheta,\chi_{\mathrm t}^{\,j}\upsilon_{\U(1)}^{-m})$, $(\vartheta^{-1},\chi_{\mathrm t}^{-j}\upsilon_{\U(1)}^{-m/2})$, of weights $-(d_\tau+2m+l_1)$, $-m$, $-m/2$ (Lemma~\ref{lem:prj-type-characters}). The $k/2$ values of the first factor with $7m/2<z\le l_1$ come from pairs in~$\mathcal P_{1,j}$ ($m<z\le r$ and $w_j(\tau)+r-t_r\le c_\tau\le w_j(\tau)$), and each of their squared inverse ratios is bounded by $2(4B_0-\mathcal{U})$ (Proposition~\ref{prop:gen-rank-one}). The other $5m$ come from pairs in~$\mathcal P_{\mathrm c}$ ($z\le c_\tau\le4b$, Lemma~\ref{lem:sizes}), and their squared inverse ratios are bounded by $x^{O(1)}$ (Proposition~\ref{prop:twists}(2)). So $\Pi_j(1)/\Pi_j(\vartheta)$ has the logarithmic height bound $k(4B_0-\mathcal{U})+m\,x^{O(1)}$. With~\eqref{eq:gen-ratio}, the family $\lambda_j(1)/\lambda_j(\theta_{\ell,\iota}^{\,j})$ has the bound $D(O(rB_0)+4kB_0+m\,x^{O(1)}-k\,\mathcal{U})\le Dk\,(B_0\mathcal{L}-\mathcal{U})$ for large~$x$, as $r\le2k$, $m\,x^{O(1)}\le kB_0$ (Lemma~\ref{lem:sizes}) and $\mathcal{L}\to\infty$.
\end{proof}

\section{Factorization and completion of the determinant moment}\label{sec:volume}
This section proves Propositions~\ref{prop:factorization} and~\ref{prop:completion} on $z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$. This is the determinant of the covariance of the Gaussian field $y\mapsto\inner{Z}{\Theta_\vartheta y}$. The map~$\Theta_\vartheta$ composes $m$ theta lifts. Each theta lift is a volume times the mean of a winding sum at a Haar-distributed point (Lemmas~\ref{lem:gau-moments}(1) and~\ref{lem:gau-quotient}(1)). Squares of theta lifts and integrals in the reverse direction have two composites. These composites are the two orders of integration of one product of winding sums at independent Haar-distributed points. The squares factor the covariance and give the completing vectors.

We use the set~$\Sigma_{01}$ of~\eqref{eq:row-places} throughout. The ramified places of a twist~$\vartheta$ are indexed by~$Q_\vartheta$, and its conductor has norm~$q_\vartheta$ (Definition~\ref{def:row-twist}), and $\Sigma_\vartheta=\Sigma_{01}\cup Q_\vartheta$ is a set of split places no two of which are conjugate (Definition~\ref{def:gen-hecke}). We put $R^{(\beta)}_\vartheta=\calO_E/(\bar\pi_{01}^{\,\beta}\prod_{w\in Q_\vartheta}w)$, a ring of order $(p_0p_1)^{n_F\beta}q_\vartheta$. By the Chinese remainder theorem $R^{(1)}_\vartheta=\prod_{w\in\Sigma_\vartheta}k_w$. The finite unit characters of $\mu^\flat$, $\chi_{\mathrm t}$, $\upsilon_{\U(1)}$ and of every twist are trivial on the units congruent to one at every place of~$\Sigma_\vartheta$ (Lemmas~\ref{lem:row-characters} and~\ref{lem:row-splitting}, Definition~\ref{def:row-twist}), and hence so are those of all products of their powers. The products of Definition~\ref{def:gen-hecke} satisfy $\Pi_\Sigma(\nu^{-1},n)=\Pi_\Sigma(\nu,n)$. Constants \textbf{independent of the twist} may depend on the data of Section~\ref{sec:data}.

\subsection{Triangles, arrays and squares}\label{subsec:vol-arrays}
By Lemmas~\ref{lem:tr-unramified} and~\ref{lem:gen-classification}(a), an orthogonal sum of lines $\langle\pm1\rangle$, hyperbolic planes and the line $\langle-N\rangle\simeq\langle-1\rangle$, such as each~$\mathcal{Y}_j$, is determined up to isometry by its rank and its number of negative lines. For integers $i,n,\mathsf a\ge0$ put
\begin{equation}\label{eq:vol-signs}
 \sgn_i(n,\mathsf a)=(-1)^{\,i+\mathsf a+\min((\mathsf a-i)_+,\,n)}\,,\qquad\mathsf a(l)=\max(l+1-k,0)\quad(0\le l\le r)\,,
\end{equation}
where $v_+=\max(v,0)$. The coordinate number~$l$ of a base block of rank $r$ or $r+1$ has the label $\mathsf a(l)$, so the first $k$ coordinates have label~$0$ and the others the labels $1,\dots,m-1$ (and~$m$).

\begin{definition}\label{def:vol-arrays}
\emph{(a) The triangle.} For $0\le i\le m$ and $0\le n\le m-i$ let $\mathbb V_{i,n}$ be $E^{\,r+nt_r}$ with the diagonal form whose entry at a coordinate $l<r$ is $\sgn_i(n,\mathsf a(l))$ and whose other entries are~$1$. Its lattice is the sum of the image of the lattice of~$\mathcal{Y}_0$ (Definition~\ref{def:nor-levels}) under a fixed isometry $\mathcal{Y}_0\simeq\mathbb V_{0,0}$ and the standard lattice of the added coordinates. Let $\mathcal F_{i,n}$ be the space of square-integrable forms on $\U(\mathbb V_{i,n})$ of the real type obtained from that of the rows by the theta correspondence (Lemma~\ref{lem:fc-theta-real}), invariant under the elements of the lattice stabilizer congruent to~$1$ modulo every $w\in\Sigma_\vartheta$. The map $\mathcal A_{i,n}\colon\mathcal F_{i,n}\to\mathcal F_{i,n+1}$ is the theta lift~\eqref{eq:row-theta} for $(\mathbb V_{i,n},\mathbb V_{i,n+1})$, a volume times the mean of a winding sum at a Haar-distributed point. The character $\mu^0_{i+n+1}\vartheta^{i+n+1}\upsilon_{\U(1)}^{\lfloor n_{\mathrm s}/2\rfloor}$ is attached as in~\eqref{eq:row-splitting} to each space, where $n_{\mathrm s}$ is the dimension of the space. The Schwartz function is the prescribed joint harmonic (Section~\ref{subsec:fc-real}) of the real types at the real places, the indicator of the residue class of the inclusion matrix modulo $R^{(1)}_\vartheta$ at~$\Sigma_\vartheta$, and the vacuum vector elsewhere. The map $\mathcal D_{i,n}\colon\mathcal F_{i,n+1}\to\mathcal F_{i+1,n}$ is the theta integral in the reverse direction, taken over $[\U(\mathbb V_{i,n+1})]$ against the kernel for $(\mathbb V_{i+1,n},\mathbb V_{i,n+1})$. This kernel has the character $(\mu^0_{i+1}\vartheta^{i+1})^{-1}\upsilon_{\U(1)}^{\lceil n_{\mathrm s}/2\rceil}$, the joint harmonic transforming like $v_\pi$ and~$v_{\pi'^\vee}$ for the real types $\pi,\pi'$ of the two spaces, and the finite data of Lemma~\ref{lem:vol-squares}. As $\mathbb V_{i,0}=(-1)^i\mathbb V_{0,0}$, the groups $\U(\mathbb V_{i,0})$ and $\U(\mathbb V_{0,0})$ coincide, which gives an identification $\mathcal J_i\colon\mathcal F_{0,0}\to\mathcal F_{i,0}$. On $\mathcal{W}\subset\mathcal F_{0,0}$ put
\begin{equation}\label{eq:vol-chains}
 \Theta_{i,n}=\mathcal A_{i,n-1}\cdots\mathcal A_{i,0}\mathcal J_i\,,\qquad g_n=\abs{\GL_{r+nt_r}(R^{(1)}_\vartheta)}\,,\qquad\tilde\Theta_{i,n}=\Bigl(\prod_{l<n}g_l\Bigr)\Theta_{i,n}\,.
\end{equation}
\emph{(b) The arrays.} For $\kappa\in\{0,1\}$ and $0\le i,n\le m$ let $\mathbb W^\kappa_{i,n}$ be $E^{\,r+\kappa+i(t_r+\kappa)+n(t_r-\kappa)}$ with the diagonal form whose entry at a coordinate $l<r+\kappa$ is $\sgn_0(n,\mathsf a(l))$ and whose other entries are~$1$. Its lattice is the standard one, except that $\mathbb W^0_{0,n}$ carries the image of the unimodular lattice~$\Lambda^{\mathcal{Y}}_n$ (Definition~\ref{def:nor-levels}) under a fixed isometry $\mathcal{Y}_n\simeq\mathbb W^0_{0,n}$, and $\mathbb W^1_{0,0}=\mathbb W^0_{0,0}\perp\langle1\rangle$ (the last coordinate) carries the sum of the lattice of~$\mathbb W^0_{0,0}$ and~$\calO_E$. To each space of an edge, of dimension~$n_{\mathrm s}$, we attach, as in~\eqref{eq:row-splitting}, the character $\mu^0_{n+1}\vartheta^{(1-\kappa)(n+1)}\upsilon_{\U(1)}^{\lfloor n_{\mathrm s}/2\rfloor}$ on the \textbf{vertical} edge $(i,n)\to(i,n+1)$ and the character $\mu^0_{i+1}\vartheta^{\kappa(i+1)}\upsilon_{\U(1)}^{\lceil n_{\mathrm s}/2\rceil}$ on the \textbf{horizontal} edge $(i,n)\to(i+1,n)$. Thus the \textbf{twisted} edges are the vertical edges of the first array and the horizontal edges of the second. The theta integral in the reverse direction along an edge, which arises in the bilinear periods of Section~\ref{subsec:vol-scalar} as the transpose of the lift along that edge (Fubini's theorem), has the kernel and the characters of that lift. The levels are principal modulo $\bar\pi_{01}^{\,\beta_1}$ at~$\Sigma_{01}$, with $\beta_1$ as in~\eqref{eq:dat-order}, while at~$Q_\vartheta$ they are principal at the vertices $(0,n)$ of the first array and unrestricted elsewhere.
\end{definition}

On each path of a square of the arrays, the end point met by the vertical edge carries the exponent of~$\upsilon_{\U(1)}$ half its rank rounded down, and the end point met by the horizontal edge half its rank rounded up. As the sum of the two end point ranks is even, the two exponents add to half of it, the exponent required on the receiving space in the equal-rank calculation in the proof of Proposition~\ref{prop:vol-exchange}. The square of the arrays at $(i,n)$, with corners $(i,n)$ and $(i+1,n+1)$, has the character $\nu_{\mathrm{sq}}=(\mu^0_{i+1}\mu^0_{n+1}\vartheta^{(1-\kappa)(n+1)+\kappa(i+1)})^{-1}$ defined before Proposition~\ref{prop:vol-exchange}, of weight $w_{i+1}(\tau)+w_{n+1}(\tau)$, twisted on its vertical edges in the first array and on its horizontal edges in the second.

By~\eqref{eq:vol-signs}, $\mathbb V_{0,n}\simeq\mathbb W^0_{0,n}\simeq\mathcal{Y}_n$, with $\lfloor(m-n)/2\rfloor$ negative lines, and $\mathbb W^\kappa_{i,n}$ has $\lfloor(m-n+\kappa)/2\rfloor$ negative lines. Hence $\mathbb W^1_{0,0}\simeq\mathcal{Y}_0\perp\langle1\rangle$, the vertices with $n=m$ are definite, and $\mathbb W^1_{j,j}\simeq\mathbb W^0_{j,j}\perp\langle(-1)^j\rangle$. As reduction maps the lattice stabilizer at $w\in\Sigma_\vartheta$ onto $\GL_{r+nt_r}(k_w)$ with kernel the principal subgroup, $g_n\mathcal A_{0,n}$ is the theta lift~$I_n$ of~\eqref{eq:row-Ij}, and~\eqref{eq:vol-chains} gives $\tilde\Theta_{0,m}=I_{m-1}\cdots I_0$ on~$\mathcal{W}$. The real types of the vertical edges of the column $i=0$ come by the theta correspondence from those at $(0,0)$ (Lemma~\ref{lem:fc-theta-real}(1)). The types of the other edges are described before Lemma~\ref{lem:vol-seesaw}. At $(0,0)$ of the first array the type is that of the rows. At $(0,0)$ of the second array it is the discrete series of $\U(\mathcal{Y}_0\perp\langle1\rangle)(F_\tau)$ with Harish-Chandra parameter~$\lambda$ satisfying $2\lambda=(2\mathsf p_i+1)_{0\le i\le r}$, where the~$\mathsf p_i$ and their signs are as in Lemma~\ref{lem:fc-theta-real}(2) at $j=0$, extended to $i=r$ by $\mathsf p_r=r^8-w_{m+1}(\tau)$, with $w_{m+1}(\tau)=u_\tau+2(m+1)r^8$, and a positive sign.

A \textbf{square} is a pair of composites between two vertices through two different intermediate vertices. In the triangle, for $i+n+2\le m$, these are $\mathcal A_{i+1,n}\mathcal D_{i,n}$ and $\mathcal D_{i,n+1}\mathcal A_{i,n+1}$, through the ranks $r+nt_r$ and $r+(n+2)t_r$. The \textbf{adjoint square} consists of $\mathcal A_{i,n+1}\mathcal D_{i,n}^*$ and $\mathcal D_{i,n+1}^*\mathcal A_{i+1,n}$, both through the rank $r+(n+1)t_r$. By~\eqref{eq:row-mu} the character of the lift (index $i+n+2$) divided by that of the reverse integral (the conjugate of index $i+1$) is $(v_0\vartheta)^{n+1}$, where $v_0=\upsilon_{\U(1)}^{-2r^8}\chi_{\mathrm t}$. Let $\nu_{n,\vartheta}=((v_0\vartheta)^{n+1})^{-1}$ for $0\le n<m$. It has weight $(n+1)2r^8$, and its finite unit character is nontrivial exactly on~$\Sigma_\vartheta$ ($\omega_w$ has order $B_{\mathrm t}>m$, $\vartheta\in\mathfrak X_m$) and trivial on the units congruent to one at the places of~$\Sigma_\vartheta$. The pairs $(v_0^{\,n+1},t_r)$ and, for $i+n+2\le2m$, $(\mu^0_{i+1}\mu^0_{n+1},t_r)$ belong to~$\mathcal P_{\mathrm c}$ (Definition~\ref{def:prj-pairs}(1), Lemma~\ref{lem:prj-type-characters}(1)), as $t_r\le(n+1)2r^8\le4b$ and $t_r\le w_{i+1}(\tau)+w_{n+1}(\tau)\le2(r^8+\beta_1)+4mr^8\le4b$ (Lemma~\ref{lem:sizes}(4),(6)). In every square, of the triangle or of the arrays, the edges at an end point give the two intermediate spaces, whose ranks have the same parity, splitting characters~\eqref{eq:row-splitting} with product $(\nu_{\mathrm{sq}}^{\mathrm{BC}})^{-1}$, where $\nu_{\mathrm{sq}}=\nu_{n,\vartheta}$ in the triangle. The end points are the sources of the two edges to the larger intermediate space, and the smaller one is the source of its two edges. This is the relation $\chi_+\chi_-=\chi_0$ of Section~\ref{subsec:vol-plane}.

\begin{lemma}[Matrix Gauss sums]\label{lem:vol-gauss-sum}
Let $R$ be a finite product of finite fields. Let $l\ge1$. Let $\psi$ and~$\chi$ be an additive and a multiplicative character of~$R$, each nontrivial on every factor. Let $\mathbf X$ be uniformly distributed on $\GL_l(R)$. For $A\in\mathrm{Mat}_l(R)$ put $G_l(A)=\abs{\GL_l(R)}\,\E[\chi(\det\mathbf X)\,\psi(\tr\mathbf XA)]$. Then
\begin{equation*}
 G_l(A)=\begin{cases}\chi(\det A)^{-1}\,G_l(1_l)&\text{if }A\in\GL_l(R)\,,\\0&\text{otherwise,}\end{cases}\qquad\abs{G_l(1_l)}^2=\abs R^{l^2}\,.
\end{equation*}
\end{lemma}

\begin{proof}
For invertible~$A$, the law of~$\mathbf X$ is invariant under $\mathbf X\mapsto\mathbf XA^{-1}$. This gives the first case. For singular~$A$, the law is invariant under $\mathbf X\mapsto h\mathbf X$ for $h\in\GL_l(R)$ with $Ah=A$. This multiplies the mean by $\chi(\det h)$. For a suitable~$h$ this value differs from~$1$ (Lemma~\ref{lem:dict-phase}(2)). Let $\mathbf X'$ be an independent copy of~$\mathbf X$. Let $\mathbf Y$ be uniformly distributed on $\mathrm{Mat}_l(R)$, independently of~$\mathbf X$ and~$\mathbf X'$. The formula gives $\E\abs{G_l(\mathbf Y)}^2=\abs{G_l(1_l)}^2\Prob(\mathbf Y\in\GL_l(R))$. By $\E[\psi(\tr B\mathbf Y)]=\ind\{B=0\}$ (Lemma~\ref{lem:dict-phase}(1)), averaging first over~$\mathbf Y$ gives $\E\abs{G_l(\mathbf Y)}^2=\abs{\GL_l(R)}^2\Prob(\mathbf X=\mathbf X')=\abs{\GL_l(R)}$. Comparing the two expressions gives the modulus.
\end{proof}

\subsection{Removing a hyperbolic plane}\label{subsec:vol-plane}

Fix a nonempty set~$\Sigma$ of split places, no two conjugate and none above a prime dividing~$N_1$. Fix also a character~$\nu$ of $\U(1)(F)\backslash\U(1)(\A_F)$, of weight $(c_\tau)_\tau$, whose finite unit character is trivial outside~$\Sigma$ and, at each $w\in\Sigma$, a nontrivial character~$\chi_w$ that is trivial on the units congruent to one. For a receiving space~$\mathcal N$ of rank~$n$, integrating spaces $\mathbb M'$ and~$\mathbb M''$ of ranks $n'$ and $n''=n-n'$, and $S\in\mathrm{Mat}_{n''\times n}(\calO_w)$, the \textbf{test vectors} at $w\in\Sigma$ are the following functions, which satisfy the relation in Section~\ref{subsec:vol-exchange}
\begin{equation}\label{eq:vol-standard-tests}
 \Phi_{S}(X)=\ind_{\mathrm{Mat}_{n'\times n}(\calO_w)}(X)\,\chi_w^{-1}\Bigl(\det\binom{S}{X}\Bigr)\,,\qquad\Psi_{S}(Y)=\ind_{\mathrm{Mat}_{n\times n''}(\calO_w)}(Y)\,\chi_w^{-1}(\det SY)\,,
\end{equation}
where $\chi_w^{-1}$ is extended by zero and the matrices are written in bases of the lattices. The functions $P'(\varphi'_\infty)$ and $P''(\varphi''_\infty)$ are the theta lifts of the constant function from $\U(\mathbb M')$ and $\U(\mathbb M'')$, with real data $\varphi'_\infty$, $\varphi''_\infty$, the test vectors~\eqref{eq:vol-standard-tests} or their translates at~$\Sigma$, vacuum vectors elsewhere, and the following splitting characters. For both periods that of~$\mathcal N$ is $\chi_0=(\nu^{\mathrm{BC}})^{-1}$, the character that~\eqref{eq:row-splitting} gives when $\nu^{-1}\upsilon_{\U(1)}^{\,n/2}$ is attached to~$\mathcal N$. Those of $\mathbb M'$ and~$\mathbb M''$, written $\chi_+$ and~$\chi_-$, are unramified outside~$\Sigma$ and satisfy $\chi_+\chi_-=\chi_0$. Here the pair defining~$P'$ has source~$\mathcal N$ and that defining~$P''$ has source~$\mathbb M''$ in~\eqref{eq:nor-split}, as in~\eqref{eq:vol-standard-tests}. Note that $\Pi_\Sigma(\nu,j)>0$ for every integer~$j$ (Lemma~\ref{lem:prj-edge}). Adjoining a hyperbolic plane~$\mathbb H$ to the receiving space and to~$\mathbb M'$ ($S$ extended by zero) gives periods $P'^{+}$, $P''^{+}$ on $\U(\mathcal N\perp\mathbb H)$. Their \textbf{constant terms} are their means at a Haar-distributed point of the compact quotient of the unipotent radical of the stabilizer of an isotropic line of~$\mathbb H$, restricted to $\U(\mathcal N)$. For an idele~$t$ of~$E$ let $\mathfrak g_t$ be the unitary element that fixes~$\mathcal N$, multiplies by~$t$ a vector~$e$ of this line, and multiplies by~$\bar t^{-1}$ the isotropic vector~$f$ of~$\mathbb H$ with $(e,f)=1$.

\begin{lemma}[Removing a hyperbolic plane]\label{lem:vol-plane}
Let $\mathcal N$ have even rank~$n$ and $q_{\mathcal N}$ negative lines, let $n'+n''=n$, put $z=n'-n/2$, and assume $c_\tau\ge n/2-q_{\mathcal N}\ge1$ for all~$\tau$. Then:
\begin{enumerate}
\item the constant term of $P''^{+}(\varphi''_\infty)$ is $P''(\varphi''_\infty|_0)$, where $\varphi|_0$ is the restriction of a real datum to the zero value of the new coordinates in the mixed model;
\item the constant term of $P'^{+}(\varphi'_\infty)$ is $\gamma\,P'(\mathcal K\varphi'_\infty)$, where the cone operator~$\mathcal K$ maps Schwartz functions to Schwartz functions and does not depend on the finite data, and
\begin{equation}\label{eq:vol-plane}
 \abs\gamma^2=C_{\mathcal N}\,\frac{\Pi_\Sigma(\nu,z+1)}{\Pi_\Sigma(\nu,z)}\,,
\end{equation}
with $C_{\mathcal N}>0$ independent of~$\Sigma$ and of the finite components of~$\nu$;
\item the mean defining the constant term of $P'^{+}(\varphi'_\infty)$, taken at $\mathfrak g_t\mathfrak h$ with $t$ an idele of~$E$ and $\mathfrak h\in\U(\mathcal N)(\A_F)$, is $\chi_0(t)\chi_+(t)^{-1}\abs t^{n''/2}$ times the constant term at~$\mathfrak h$;
\item if $z\ge0$, then for every Schwartz real datum~$\varphi_\infty$ of $(\mathbb M',\mathcal N)$ there is a Schwartz real datum~$\varphi^+_\infty$ of the pair with the planes adjoined, independent of the finite data and of the finite components of~$\nu$, such that $P'(\mathcal K\varphi^+_\infty)=P'(\varphi_\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $e,f$ be a basis of the plane added to~$\mathcal N$ spanning its lattice, with $(e,e)=(f,f)=0$ and $(e,f)=1$, and take the constant term along $\ell=Ee$. We use the mixed model in which the windings along~$\ell$, vectors~$x$ of the integrating space, are positions. The self-dual lattice splits along it, so vacuum vectors restrict to vacuum vectors. At the places above~$2$, all split as $-d\equiv1\pmod8$, the vacuum vectors are the indicators of $\mathbb L\cap X$, where $X$ is the maximal isotropic subspace used in this model (Section~\ref{subsec:nor-weil}). The radical fixes~$x$, and its center multiplies the term of~$x$ by a character of $(x,x)$, so the mean over the center keeps the isotropic~$x$ (Proposition~\ref{prop:dict-gram}(1)). For $x\ne0$ the other coordinates of the radical translate the other windings by the isotropic space $x\otimes\mathcal N$, and their mean keeps the other windings orthogonal to this space, integrated along it. On the small side the kept matrices~$Y$ at $w\in\Sigma$ have in their kernel a nonzero vector given by~$x$, so $\Psi_S$ vanishes on them. The term $x=0$ is $P''$ with the restricted data, which proves~(1).

On the large side the term $x=0$ vanishes, as $\binom SX$ then has a zero column at $w\in\Sigma$. The nonzero isotropic~$x$ form one orbit (Witt's theorem~\cite{Scharlau1985}). Let $e',f'$ be the analogous basis of the plane added to~$\mathbb M'$. The stabilizer of~$Ee'$ has the Levi component $E^\times\times\U(\mathbb M')$, whose first factor multiplies~$e'$. Unfolding along the isotropic lines (Proposition~\ref{prop:dict-unfold}(2)), with an Iwasawa decomposition, writes the constant term at $\mathfrak h\in\U(\mathcal N)$ as an integral over~$k$ in a maximal compact subgroup and over $\beta\in E^\times\backslash\A_E^\times$. At each real place we take for this subgroup the unitary elements that preserve a positive definite form for which $e'$ and~$f'$ are orthonormal and orthogonal to~$\mathbb M'$, the form being chosen so that they form a maximal compact subgroup. The integrand is $\nu^{\mathrm{BC}}(\beta)\abs\beta^{z+1}$ times the theta lift from $\U(\mathbb M')$, at~$\mathfrak h$, of $\Xi_k(\beta)=\sum_{\alpha\in E^\times}\varphi_k(\alpha\beta e')$. Here $\varphi_k$ is the datum translated by~$k$ and restricted to the kept windings, a function of the winding along~$\ell$ and of the windings of $(\mathbb M',\mathcal N)$. The exponent $z+1$ comes from the modulus of the stabilizer and from the Weil representation.

At the finite places $\varphi_k$ does not depend on~$k$, as the integral points of the integrating group act on the test vectors by a character that cancels the splitting character of~$\mathcal N$. It is the product of a function $f_v(\beta)$ of the winding $\beta e'$ and of a datum of $(\mathbb M',\mathcal N)$. At the places not below~$\Sigma$, $f_v$ is the indicator of $\alpha_{E,v}\calO_{E_v}$, with $\alpha_E$ as in~\eqref{eq:nor-alpha}. Its Tate integral against $\nu^{\mathrm{BC}}\abs\cdot^s$ is $\nu^{\mathrm{BC}}(\alpha_{E,v})\abs{\alpha_{E,v}}^s$ times the factors of~\eqref{eq:row-hecke} above~$v$~\cite{Tate1967}. At $w\in\Sigma$ index the columns of the matrices by $e$, a basis of~$\mathcal N$ and~$f$, and their rows by $e'$, a basis of~$\mathbb M'$ and~$f'$. The winding $\beta e'$ is the column $\beta_we'$ at~$e$ together with the variable~$\beta_{\bar w}$ dual to the entry~$y$ at $(f',f)$, the other entries of the column at~$f$ being integrated. The kept windings have zero row at~$f'$ in the columns of~$\mathcal N$, and their row at~$e'$ is integrated. Expanding $\det\binom SX$ along the column at~$e$ and then along the row at~$f'$ gives $\pm\beta_wy\det\binom S{X_0}$, with $X_0$ the block of the rows of~$\mathbb M'$ and the columns of~$\mathcal N$. So $f_v(\beta)=\chi_w(\pm1)\,g(\beta_w)\,\hat g(\beta_{\bar w})$ with $g=\ind_{\calO_w^\times}\chi_w^{-1}$, and the datum of $(\mathbb M',\mathcal N)$ is $\Phi_S(X_0)$. The Fourier transform $\hat g$ is taken for the character pairing the two matrix models, of conductor~$\calO_w$ in these bases as the lattice is self-dual and $\alpha_E$ is a unit at~$w$.

The Tate integral of~$f_v$ is that of~$g$ at~$w$, which is one as~$\nu$ is~$\chi_w$ on units, times that of~$\hat g$ at~$\bar w$. The value $\hat g(\xi)$ is a multiple of the mean of $\chi_w^{-1}(\mathbf u)\psi_w(\xi\mathbf u)$ at a Haar-distributed unit~$\mathbf u$. This mean vanishes if $\ord_w\xi\ge0$, as $\chi_w\ne1$. It also vanishes if $\ord_w\xi\le-2$, as $\chi_w$ is trivial on $1+\mathfrak p_w$ and the law of~$\mathbf u$ is invariant under $\mathbf u\mapsto\mathbf u(1+\mathbf y)$ for~$\mathbf y$ Haar-distributed on~$\mathfrak p_w$. If $\ord_w\xi=-1$, then $\hat g(\xi)$ is $q_w^{-1}$ times a Gauss sum of modulus $q_w^{1/2}$ (Lemma~\ref{lem:vol-gauss-sum}). As $\hat g$ transforms under units by~$\chi_w$, and $\nu^{\mathrm{BC}}$ is~$\chi_w^{-1}$ on the units at~$\bar w$, the factor at~$\bar w$ has modulus $q_w^{s-1/2}$. At the real places the integral over~$k$ and over~$\C^\times$, a Mellin transform of the mean at a Haar-distributed angle (Lemma~\ref{lem:gau-uniform}(2)), defines an operator~$\mathcal K_s$ on the real data. For $\re s>0$ it maps Schwartz functions to Schwartz functions, and it does not depend on the finite data.

For $\re s>1$ the sums over~$\alpha$ unfold with absolute convergence. The integral with $\abs\beta^s$ in place of $\abs\beta^{z+1}$ is then $\gamma(s)P'(\mathcal K_s\varphi'_\infty)$, where $\gamma(s)$ is a factor fixed by the measures times the product of the finite Tate integrals. By the local computations, $\abs{\gamma(s)}^2=C_{\mathcal N}(s)\Nm(\Sigma)^{2s-1}\abs{L^{\Sigma\cup\bar\Sigma}(s,\nu^{\mathrm{BC}})}^2$. Here $C_{\mathcal N}(s)>0$ is the squared fixed factor times the product of the $\abs{\alpha_{E,v}}^{2s}$ over the places above~$N_1$. It depends neither on~$\Sigma$, as no place of~$\Sigma$ lies above~$N_1$, nor on the finite components of~$\nu$.

For every~$s$ the integral over~$\beta$ converges absolutely. Indeed, at $w\in\Sigma$ both~$f_v$ and its Fourier transform vanish at~$0$, as $g(0)=0$ and $\int g=0$. At fixed values of the real variables of $(\mathbb M',\mathcal N)$, Poisson summation on $\A_E/E$~\cite[\S4.2]{Tate1967}, the two expansions of a winding sum as in~\eqref{eq:torus-kernel}, therefore gives $\Xi_k(\beta)=\abs\beta^{-1}\hat\Xi_k(\beta^{-1})$, where $\hat\Xi_k$ is formed with the Fourier transform of~$\varphi_k$ along~$\ell$. As the finite supports lie in a fixed lattice, every Schwartz seminorm of~$\Xi_k(\beta)$ in these variables is $O_J(\min(\abs\beta^{-J},\abs\beta^J))$ for every~$J$, uniformly in~$k$. The test vectors force injective reduction. So Lemma~\ref{lem:gen-majorants}(c), applied to the bounded, hence relatively compact, family of normalized data, bounds the theta lifts by the same function. This justifies the unfolding and makes the integral an entire function of~$s$. For $z\ge0$ both sides of the identity for $\re s>1$ are holomorphic for $\re s>0$, as $L^{\Sigma\cup\bar\Sigma}(s,\nu^{\mathrm{BC}})$ is entire ($\nu^{\mathrm{BC}}$ is ramified, Definition~\ref{def:row-hecke}). The identity therefore holds at $s_*=z+1$, and Definition~\ref{def:gen-hecke} gives~\eqref{eq:vol-plane} with $\mathcal K=\mathcal K_{s_*}$ and $C_{\mathcal N}=C_{\mathcal N}(s_*)$. For $z<0$ the relation between~$\Xi_k$ and~$\hat\Xi_k$ turns the integral at $s=z+1$ into the same integral for the transformed data and $(\nu^{\mathrm{BC}})^{-1}$ at $s_*=1-s=-z$. There the same computation applies, with $\hat g$ at~$w$ and $g(-\,\cdot)$ at~$\bar w$.

(3) In the mixed model along~$\ell$ the element~$\mathfrak g_t$ acts on a datum by $\varphi\mapsto\chi_+(t)^{-1}\abs t^{n'/2+1}\varphi(t\,\cdot\,)$, the dilation by~$t$ of the winding along~$\ell$. At a split place this is~\eqref{eq:nor-split}, for the integrating space of rank $n'+2$, after the Fourier transform in the column at~$f$. The two operators conjugate the Heisenberg translations alike, and for $t\in E^\times$ both preserve the sum over the rational windings. So their quotient is a character of $E^\times\backslash\A_E^\times$ that is trivial at the split places, hence trivial (Definition~\ref{def:nor-chain}(3)). Thus $\mathfrak g_t$ replaces $\Xi_k(\beta)$ by $\chi_+(t)^{-1}\abs t^{n'/2+1}\,\Xi_k(t\beta)$ in the integral over~$\beta$ with the exponent $z+1$, which converges absolutely. The substitution $\beta\mapsto\beta t^{-1}$ gives the factor $\chi_+(t)^{-1}\nu^{\mathrm{BC}}(t)^{-1}\abs t^{n'/2-z}$. This is the factor of~(3), as $\chi_0=(\nu^{\mathrm{BC}})^{-1}$ and $n'/2-z=n''/2$.

(4) Here $\mathcal K=\mathcal K_{z+1}$. Let $\omega_0$ and~$\omega_{00}$ be the Weil representations of $(\mathbb M'\perp\mathbb H,\mathcal N)$ and of $(\mathbb M',\mathcal N)$ at the real places, with the splitting characters above. In the mixed model along~$\ell$ the integrating group acts by $\varphi(x,\cdot)\mapsto\omega_0(h)\varphi(h^{-1}x,\cdot)$. As in~(3), this holds at the split places by~\eqref{eq:nor-split}, and then at all places (Definition~\ref{def:nor-chain}(3)). For~$\omega_0$ we use the mixed model whose positions are the components along~$f'$ of the windings of $(\mathbb M'\perp\mathbb H,\mathcal N)$. In this model the restriction of a datum to the kept windings, which have zero component along~$f'$, is its value at the position~$0$, a datum of $(\mathbb M',\mathcal N)$. An element of the maximal compact subgroup that preserves the line of~$e'$ is a product $m_\varsigma k_0$, where $m_\varsigma$ multiplies $e'$ and~$f'$ by a number~$\varsigma$ of modulus one and $k_0$ lies in $\U(\mathbb M')$. On the values at the position~$0$ it acts by $\chi_0(\varsigma)\,\omega_{00}(k_0)$, for the same reasons.

At a real place the nonzero isotropic vectors of $\mathbb M'\perp\mathbb H$ are the $a\,k^{-1}e'$ with $a>0$ and $k$ in the maximal compact subgroup (Witt's theorem~\cite{Scharlau1985} and the Iwasawa decomposition). As $(a,k)\mapsto a\,k^{-1}e'$ is a submersion onto the cone of these vectors, there is a smooth map $x\mapsto k_x$ from a neighborhood of~$e'$ to this subgroup such that $k_xx$ is a positive multiple of~$e'$ for isotropic~$x$. Let $b\ge0$ be a smooth function with compact support in this neighborhood and $b(e')>0$, and $b'$ a Schwartz function of the position of~$\omega_0$ with $b'(0)=1$. Taking products over the real places, put $\tilde\varphi(x,\cdot)=b(x)\,\omega_0(k_x)^{-1}(b'\otimes\varphi_\infty)$. This is a Schwartz function: it is smooth with compact support in~$x$, as the Weil representation acts smoothly on the Schwartz functions, its Lie algebra acting by polynomial differential operators~\cite{Howe1989}.

Let $k$ lie in the maximal compact subgroup and let $x=\beta k^{-1}e'$ lie in the support of~$b$. Then $kk_x^{-1}$ maps~$e'$ to a multiple of~$e'$ with the argument of~$\beta$, so it is $m_\varsigma k_0$ with $\varsigma=\beta/\abs\beta$. Hence the translate of~$\tilde\varphi$ by~$k$, at the winding~$\beta e'$ and restricted to the kept windings, is $b(\beta k^{-1}e')\,\chi_0(\beta/\abs\beta)\,\omega_{00}(k_0)\varphi_\infty$. As $\chi_0=(\nu^{\mathrm{BC}})^{-1}$ and $\nu^{\mathrm{BC}}$ is trivial on the positive numbers, $\mathcal K\tilde\varphi$ is the integral of $\abs\beta^{z+1}b(\beta k^{-1}e')\,\omega_{00}(k_0)\varphi_\infty$ over a compact set of pairs $(k,\beta)$. The period~$P'$ is a continuous linear function of the real datum (Lemma~\ref{lem:gen-majorants}(c)), and the operators $\omega_{00}(k_0)$ do not change it, by the invariance of the Haar law of the integrating point. So $P'(\mathcal K\tilde\varphi)=c_bP'(\varphi_\infty)$, where $c_b>0$ is the integral of $\abs\beta^{z+1}b(\beta k^{-1}e')$, and we take $\varphi^+_\infty=\tilde\varphi/c_b$.
\end{proof}

\subsection{The exchange identity}\label{subsec:vol-exchange}

With fixed forms at the end points a composite around a square is a period of a theta lift of the constant function into the receiving space~$\mathcal N$ of the end points. Let $\mathbb M''$, of rank~$n''$, be the smaller integrating space and $\mathbb M^-$ its opposite. Adjoining $n''+1$ planes gives the receiving space $\mathcal N^{\mathrm{top}}=\mathbb H^{n''}\perp\mathcal N_1$, where $\mathcal N_1=\mathbb H\perp\mathcal N$, and the integrating spaces $\mathbb M^-\perp\mathcal N_1$ and~$\mathbb M^-$ (Lemma~\ref{lem:gen-classification}). The \textbf{Fourier coefficient}~$Q_{T}$ of a period~$Q$ of Hermitian index~$T$ of size~$n''$ is its mean against the character of index~$T$ at a Haar-distributed point of the compact quotient of the center of the unipotent radical of the stabilizer of a maximal isotropic subspace of $\mathbb H^{n''}$. It keeps the winding numbers with Gram matrix~$T$ (Proposition~\ref{prop:dict-gram}(1)), as the mean over the integrating point converges absolutely and locally uniformly (Lemma~\ref{lem:gen-majorants}(c)) and may be taken last.

Let $R=R^{(\beta)}_\vartheta$ be the residue ring of the levels of a square ($\beta=1$ in the triangle, $\beta_1$ in the arrays), $n'\ge n''$ its intermediate ranks, $n'-n''=2z$ and $n_{\mathrm{sq}}=n'+n''$. For $\mathsf X\in\mathrm{Mat}_{n'\times n_{\mathrm{sq}}}(R)$ let $\mathrm{ld}(\mathsf X)$ be a fixed linear test at a fixed input of the composite through the larger intermediate space, with the point indicator of~$\mathsf X$ as joint finite datum at~$\Sigma_\vartheta$. For $\mathsf Y\in\mathrm{Mat}_{n_{\mathrm{sq}}\times n''}(R)$ let $\mathrm{dl}(\mathsf Y)$ be the same through the smaller one. Let $\nu_{\mathrm{sq}}$ be the inverse of the quotient of the character attached to the lift by the character whose conjugate is attached to the reverse integral, on either path, and $\chi_{\mathrm{sq}}$ its finite unit character at~$\Sigma_\vartheta$. Consider pairs of functions $\varphi^{\mathrm{fin}}_1$ on split surjections and $\varphi^{\mathrm{fin}}_2$ on split injections satisfying the relation
\begin{equation*}
 \varphi^{\mathrm{fin}}_1(\mathsf X_{\mathsf k})=\chi_{\mathrm{sq}}(\det\mathsf k)\,\varphi^{\mathrm{fin}}_2(\mathsf Y_{\mathsf k})\,,\qquad\mathsf X_{\mathsf k}=(0,1_{n'})\mathsf k^{-1}\,,\quad\mathsf Y_{\mathsf k}=\mathsf k\binom{1_{n''}}{0}\qquad(\mathsf k\in\GL_{n_{\mathrm{sq}}}(R))\,.
\end{equation*}
This is well posed, since the stabilizer of such a pair is block unipotent.

\begin{proposition}[Exchange identity]\label{prop:vol-exchange}
Consider a square as above. Assume that the receiving space of the end points has $q_{\mathrm{sq}}$ negative lines with $1\le n_{\mathrm{sq}}/2-q_{\mathrm{sq}}\le c_\tau$ for the weight $(c_\tau)_\tau$ of $\nu_{\mathrm{sq}}$, and that it has as many negative lines as the two intermediate spaces together. Assume also that the finite unit character of $\nu_{\mathrm{sq}}$ is trivial outside~$\Sigma_\vartheta$ and, at every place of~$\Sigma_\vartheta$, nontrivial and trivial on the units congruent to one, and that the real types at the four vertices are in the range of Lemma~\ref{lem:fc-theta-real}(1). Then $\mathrm{ld}(\mathsf u_1\mathsf X)=\chi_{\mathrm{sq}}(\det\mathsf u_1)\,\mathrm{ld}(\mathsf X)$ and $\mathrm{dl}(\mathsf Y\mathsf u_2)=\chi_{\mathrm{sq}}(\det\mathsf u_2)\,\mathrm{dl}(\mathsf Y)$ for invertible $\mathsf u_1,\mathsf u_2$, and for every pair of functions satisfying the relation above
\begin{equation}\label{eq:vol-exchange}
 \sum_{\mathsf Y}\varphi^{\mathrm{fin}}_2(\mathsf Y)\,\mathrm{dl}(\mathsf Y)=\frac{\varkappa_{\mathrm{sq}}}{\gamma_{\mathrm{sq}}(\vartheta)}\sum_{\mathsf X}\varphi^{\mathrm{fin}}_1(\mathsf X)\,\mathrm{ld}(\mathsf X)\,,\qquad\abs{\gamma_{\mathrm{sq}}(\vartheta)}^2=C_{\mathrm{sq}}\,\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},z)\,,
\end{equation}
where $\varkappa_{\mathrm{sq}}\in\C$ does not depend on~$\vartheta$, on the input or on the test, and $C_{\mathrm{sq}}>0$ does not depend on~$\vartheta$.
\end{proposition}

\begin{proof}
The equivariance is the invariance of the Haar law of the intermediate point under the translations that the Weil representation turns into $\mathsf X\mapsto\mathsf u_1\mathsf X$ and $\mathsf Y\mapsto\mathsf Y\mathsf u_2$. Both sides of~\eqref{eq:vol-exchange} are means of the input times the conjugate test times two winding sums at independent Haar-distributed points. The input and the test are bounded and rapidly decreasing, as in the proof of Lemma~\ref{lem:fc-convergence}(2). The product of the two winding sums is the winding sum of the intermediate space and~$\mathcal N$ at the pair of the end points, and its finite datum has injective reduction at~$\Sigma_\vartheta$. So the mean of its absolute value over the intermediate point is at most a Schwartz seminorm of the real datum times a power of the heights of the end points (Lemma~\ref{lem:gen-majorants}(c)), and Fubini's theorem applies. Integrating first over the intermediate point leaves $P'$ and~$P''$ on~$\mathcal N$, with the real data $\varphi'_\infty$ and~$\varphi''_\infty$ of the two composites, at the pairs of end points. So it suffices to prove that the input times the conjugate test has equal means against $P''(\varphi''_\infty)$ and $(\varkappa_{\mathrm{sq}}/\gamma_{\mathrm{sq}})P'(\varphi'_\infty)$.

To obtain a vanishing criterion, fix the real data and $\varkappa\in\C$. Let $Q(\varphi^{\mathrm{fin}}_1,\varphi^{\mathrm{fin}}_2)$ be $P'$ on $\U(\mathcal N^{\mathrm{top}})$ with~$\varphi^{\mathrm{fin}}_1$ minus $\varkappa$ times~$P''$ with~$\varphi^{\mathrm{fin}}_2$. Let $\epsilon_1,\dots,\epsilon_{n''}$ be the isotropic vectors of the coefficient, $\epsilon^\vee_i$ the dual isotropic vectors of~$\mathbb H^{n''}$, and $e_+,e_-$ isotropic vectors spanning the plane of~$\mathcal N_1$, with $(e_+,e_-)=1$. All of them span the lattices. Put $\mathcal I=\sum_iE\epsilon_i$ and $\mathcal I_\pm=\mathcal I\oplus Ee_\pm$, and let $\mathsf P$ be the stabilizer of~$\mathcal I$, so that $Q_T$ is a mean over the center~$\mathsf Z$ of its unipotent radical, against the character~$\psi_T$ of index~$T$. We use the mixed model in which the windings along~$\mathcal I$, families $x=(x_i)$ of $n''$ vectors of the integrating space, are positions. As the Weil representation conjugates the operators~\eqref{eq:nor-heisenberg}, an element~$\mathfrak z$ of~$\mathsf Z$ multiplies the term of~$x$ by $\psi_F(\tfrac12\langle\!\langle x(\mathfrak z-1),x\rangle\!\rangle)^{\pm1}$, with a fixed sign. This depends only on the Gram matrix of~$x$, and $\psi_T$ is this character when the Gram matrix is~$T$. Write $\Sigma_F$ for the places of~$F$ below~$\Sigma_\vartheta$ and $\Sigma_E=\Sigma_\vartheta\cup\bar\Sigma_\vartheta$ for all places of~$E$ above~$\Sigma_F$. The test vectors~\eqref{eq:vol-standard-tests} considered here are those in which the rows of~$S$ are the pairings with the~$\epsilon_i$. For $\varepsilon=\pm$ and $y\in\mathcal I\otimes\A_E$ let $\mathfrak s_\varepsilon(y)$ be the unitary element that fixes the~$\epsilon_i$, $e_{-\varepsilon}$ and~$\mathcal N$, maps $e_\varepsilon$ to $e_\varepsilon+y$ and maps each $\epsilon^\vee_i$ into $\epsilon^\vee_i+\A_Ee_{-\varepsilon}$. The commutator of $\mathfrak s_+(y)$ and $\mathfrak s_-(y')$ lies in~$\mathsf Z$, and $\beta_T(y,y')$ denotes the value of~$\psi_T$ at it. The commutator minus one maps~$v$ to $(y,v)y'-(y',v)y$, so $\beta_T(y,y')=\psi_E(\jmath\,T(y,y'))^{\pm1}$ by~\eqref{eq:nor-symplectic}, where $T(y,y')=\sum_{i,j}\bar y_iT_{ij}y'_j$ and the sign is fixed. This is a continuous bicharacter, nondegenerate if $\det T\ne0$, with $\beta_T(ya,y')=\beta_T(y,y'\bar a)$ for $a\in\A_E^\times$ and $\beta_T(y',y)=\beta_T(y,y')^{-1}$. Here a lattice is an open compact module over the integers in $\mathcal I\otimes\A_E$ at the finite places outside~$\Sigma_E$, or at all finite places for the lattices~$L(\mathfrak x)$ below. Its annihilator~$L^T$ for the pairing~$\beta_T$ consists of the~$y$ with $\beta_T(y,y')=1$ for all $y'\in L$. We call~$T$ \textbf{integral} on~$L$ if $L\subseteq L^T$, with \textbf{index} $[L^T:L]$, and \textbf{unimodular} on~$L$ if $L^T=L$. If $T$ is integral on $L'\supsetneq L$, its index on~$L'$ is smaller than on~$L$, as $L\subsetneq L'\subseteq L'^T\subseteq L^T$. As $\psi_E$ is trivial exactly on the inverse different, which $\jmath\alpha_E\bar\alpha_E$ generates~\eqref{eq:nor-alpha}, $L^T$ is $\alpha_E$ times the dual of $\alpha_E^{-1}L$ for the Hermitian form~$T$ in the usual sense. So $T$ is unimodular on~$L$ exactly when the form~$T$ is unimodular on $\alpha_E^{-1}L$ in the usual sense. The factor~$\alpha_E$ is that of the vacuum vectors, which are supported on $\alpha_E$ times the integral windings (Section~\ref{subsec:nor-weil}). For $\mathfrak x\in\mathsf P(\A_F)$ let $L(\mathfrak x)$ be the image under~$\mathfrak x$ of the lattice of~$\mathcal I$ at all finite places.

Suppose that, for the test vectors, $Q_T(\mathfrak x)=0$ for all nondegenerate~$T$ and all $\mathfrak x\in\mathsf P(\A_F)$ whose components at~$\Sigma_F$ fix the~$\epsilon_i$, such that either the real signature of~$T$ differs from that of~$\mathbb M^-$, or $T$ has that signature and is unimodular on $L(\mathfrak x)$. We show that then $Q=0$ for all pairs satisfying the relation preceding Proposition~\ref{prop:vol-exchange}. We use that $Q$ is continuous (Lemma~\ref{lem:gen-majorants}(c)) and invariant under rational points on the left (Section~\ref{subsec:row-kernel}), and that the stabilizers of the lattice at the finite places outside~$\Sigma_F$ fix it on the right. Indeed, the data there are vacuum vectors, the splitting characters are unramified there (Lemma~\ref{lem:row-splitting}, Section~\ref{subsec:vol-plane}), and such stabilizers fix the vacuum vectors (Section~\ref{subsec:nor-weil}).

At $w\in\Sigma_\vartheta$, integration over the frames against the determinant character sends the two functions in such a pair to the same section of a normalized induction of unitary characters from the block parabolic with blocks of sizes~$n''$ and $n'_1=n''+n_{\mathrm{sq}}+2$. Both periods depend on the tests through this section. This is the proof of Lemma~\ref{lem:gen-local-lines}(a), with $n_+=n'_1$, $n_-=n''$, the splitting characters $\chi_+$, $\chi_-$ of the two integrating spaces and $\chi_0=\chi_+\chi_-$ of~$\mathcal N^{\mathrm{top}}$, which is $\chi_w^{-1}$ on the units (Section~\ref{subsec:vol-plane}). The induction is irreducible~\cite[\S0.2, Corollary, p.~51]{Bernstein1984}. Right translation at~$w$ translates the section, so it suffices to prove $Q=0$ for one nonzero section at each~$w$. We take the mean~$\Psi^{\rm G}$ of the translates of~$\Psi_S$ by the elements of~$\mathsf Z$ at~$w$ that add $\varpi_w^{-1}\sum_i\epsilon_i\tilde{\mathbf v}_{ij}$ to~$\epsilon^\vee_j$, against $\chi_w(\det\mathbf v)$, for a uniformly distributed invertible residue matrix~$\mathbf v$ with integral lift~$\tilde{\mathbf v}$. At the frames $(\epsilon^\vee_j+\varpi_w^{-1}\epsilon_j)_j\,y$, $y\in\GL_{n''}(E_w)$, only $\mathbf v=1$ and the integral invertible~$y$ contribute, with the value $\chi_w^{-1}(\det y)$ up to a constant. So $\Psi^{\rm G}$ is nonzero, and so is its section, whose integrand is constant on the integral group there. The test vectors are fixed by the integral points of~$\mathsf Z$ at~$w$, so at a point with trivial components at~$\Sigma_F$, $Q_T$ vanishes unless $T$ is integral on the lattice of~$\mathcal I$ at~$w$. For such~$T$ the mean multiplies~$Q_T$ by the mean of Lemma~\ref{lem:vol-gauss-sum} at the reduced index, and the product vanishes unless $T$ is unimodular there ($\alpha_E$ is a unit at~$w$). Finally, let $\mathfrak x$ be any point. Weak approximation for $\U(\mathcal N^{\mathrm{top}})$, a rational variety by the Cayley map (as before Definition~\ref{def:row-integral}), gives rational points~$\gamma_i$ converging to~$\mathfrak x$ at the real places and at~$\Sigma_F$. The points equal to~$\gamma_i$ there and to~$\mathfrak x$ at the finite places outside~$\Sigma_F$ converge to~$\mathfrak x$, and $Q$, formed with the~$\Psi^{\rm G}$, takes at them its values at the points $\gamma_i^{-1}\mathfrak x$ with the components at the real places and at~$\Sigma_F$ replaced by~$1$. As $Q$ is continuous, and vanishes at a point where all its coefficients along~$\mathsf Z$ vanish (uniqueness of Fourier coefficients on the compact quotient of~$\mathsf Z$), it suffices to prove the following. \emph{For the test vectors, $Q_T(\mathfrak x)=0$ for every nondegenerate~$T$ that is unimodular on the lattice of~$\mathcal I$ at~$\Sigma_E$ and every~$\mathfrak x$ with trivial components at the real places and at~$\Sigma_F$.}

Let $\mathcal X_\epsilon$ be the set of points whose components at~$\Sigma_F$ fix the~$\epsilon_i$ and whose real components lie in~$\mathsf P$. For $\varepsilon=\pm$ let $\mathsf Z_\varepsilon$ be the center of the unipotent radical of the stabilizer of~$\mathcal I_\varepsilon$. It is the product of~$\mathsf Z$, of the $\mathfrak s_{-\varepsilon}(y)$ and of the elements that add a multiple of~$e_\varepsilon$ to~$e_{-\varepsilon}$ and fix the other vectors named above and~$\mathcal N$. Its elements fix the~$\epsilon_i$, so left translation by $\mathsf Z_\pm(\A_F)$, like right translation at the finite places outside~$\Sigma_F$, preserves~$\mathcal X_\epsilon$. For $t\in F$ and a continuous function~$f$ invariant under rational points on the left, let $f^\varepsilon_{t,T}$ be its mean over the compact quotient of~$\mathsf Z_\varepsilon$ against the character equal to~$\psi_T$ on~$\mathsf Z$, trivial on the $\mathfrak s_{-\varepsilon}(y)$, and equal to $\psi_F(t\,\cdot\,)$ on the third factor, a copy of~$\A_F$. Let $\mathsf R_\varepsilon$ be the unipotent radical of the stabilizer of the line~$Ee_\varepsilon$. Its elements fix~$e_\varepsilon$, preserve~$\mathcal I_\varepsilon$ and act trivially on $\mathcal I_\varepsilon/Ee_\varepsilon$.

We claim that, for the test vectors and $\mathfrak x\in\mathcal X_\epsilon$, a nonzero $Q^\varepsilon_{t,T}(\mathfrak x)$ has $t=0$, and that $Q^\varepsilon_{0,T}(\mathfrak n\mathfrak x)=Q^\varepsilon_{0,T}(\mathfrak x)$ for all $\mathfrak n\in\mathsf R_\varepsilon(\A_F)$. Fix $w_0\in\Sigma_\vartheta$. There the group is the general linear group of $V=\mathcal N^{\mathrm{top}}\otimes_EE_{w_0}$, and it acts on the tests of columns by $\Psi\mapsto\Psi(\mathfrak g^{-1}\,\cdot\,)$, up to a character of~$\det\mathfrak g$. Let $\lambda$ be the row of the pairings with the~$\epsilon_i$ on~$V$, so that $\Psi_S(Y)$ is $\chi_{w_0}^{-1}(\det\lambda(Y))$ on the integral frames~$Y$. As $\mathfrak x\in\mathcal X_\epsilon$, $\lambda\circ\mathfrak x_{w_0}=\lambda$, and $u=\mathfrak x_{w_0}^{-1}e_\varepsilon$ has $\lambda(u)=0$. Let $\Lambda(\Psi)$ be the value at~$\mathfrak x$ of the coefficient $Q^\varepsilon_{t,T}$ formed with~$\Psi$ on the small side and a test with the same section on the large side. For~$\mathfrak g$ in the group at~$w_0$ and $\mathfrak g'=\mathfrak x_{w_0}^{-1}\mathfrak g\,\mathfrak x_{w_0}$, the value of this coefficient at $\mathfrak g\mathfrak x$ is $\Lambda(\Psi(\mathfrak g'^{-1}\,\cdot\,))$ if $\det\mathfrak g=1$. The maps $1+e_\varepsilon z\lambda$, for rows~$z$, are components at~$w_0$ of elements $\mathfrak s_{-\varepsilon}(y)$, on which the character is trivial. So $\Lambda(\Psi\circ(1+uz\lambda))=\Lambda(\Psi)$ for all tests~$\Psi$ and all~$z$. Let $\ell$ be a linear form on~$V$ with $\ell(u)=0$, and let $\mathbf t$ be a Haar-distributed integral frame. Taking $z=\ell(\mathbf t)$, we get $\Lambda(\Psi)=\Lambda(\E[\Psi\circ(1+u\,\ell(\mathbf t)\lambda)])$, a finite mean as the tests are locally constant with compact support, for $\Psi=\Psi_S$ and for $\Psi=\Psi_S\circ(1+u\ell)$. The two means are the same function. Indeed, at a frame~$Y$ they are the means of $\Psi_S(Y+u\rho)$ at $\rho=\ell(\mathbf t)\lambda(Y)$ and at $\rho=\ell(Y)+\ell(\mathbf t)\lambda(Y)$, and $\Psi_S(Y+u\rho)$ is $\chi_{w_0}^{-1}(\det\lambda(Y))$ if $Y+u\rho$ is integral and~$0$ otherwise. If no $Y+u\rho$ is integral, or $\det\lambda(Y)$ is not a unit, both vanish. Otherwise, $Y_0=Y+u\rho_0$ is integral for some~$\rho_0$, $\lambda(Y)=\lambda(Y_0)$ is invertible over the integers, $\ell(Y)=\ell(Y_0)$, and the translation $\mathbf t\mapsto\mathbf t+Y_0\lambda(Y)^{-1}$ of the integral frames carries the first mean to the second. Hence $\Lambda(\Psi_S\circ(1+u\ell))=\Lambda(\Psi_S)$. So the coefficient at~$\mathfrak x$ is unchanged under left translation by the maps $y\mapsto y+c(y)e_\varepsilon$ of~$V$, for all linear forms~$c$ with $c(e_\varepsilon)=0$. Among them are the components at~$w_0$ of the elements of the third factor of~$\mathsf Z_\varepsilon$, which multiply the coefficient by the values of a character that is nontrivial if $t\ne0$. So $t=0$ if $Q^\varepsilon_{t,T}(\mathfrak x)\ne0$. The maps also contain the center of $\mathsf R_\varepsilon$ at~$w_0$ and map onto half of its abelian quotient there. Rational elements of~$\mathsf R_\varepsilon$ normalize~$\mathsf Z_\varepsilon$ and preserve the character with $t=0$, by the last sentence of the preceding paragraph. So $Q^\varepsilon_{0,T}(\mathfrak n\mathfrak x)=Q^\varepsilon_{0,T}(\mathfrak x)$ for~$\mathfrak n$ in the product of $\mathsf R_\varepsilon(F)$ and these maps. This product is a subgroup, as the maps form a normal subgroup at the place~$v_0$ below~$w_0$. Its closure contains the adelic center and maps onto the abelian quotient, as $F+F_{v_0}$ is dense in~$\A_F$ and $E+E_w$ in~$\A_E$ for each place~$w$ (a character of~$\A_E$ trivial on~$E$ is $\psi_E(a\,\cdot\,)$ with $a\in E$~\cite[\S4.1]{Tate1967}). So it is dense in $\mathsf R_\varepsilon(\A_F)$, and the coefficient is continuous. This proves the claim.

Let $f$ be continuous and invariant under rational points on the left, with coefficients~$f_T$ defined as for~$Q$, and let $\det T\ne0$. The function $\mathfrak z\mapsto f_T(\mathfrak z\mathfrak x)$ on~$\mathsf Z_\varepsilon(\A_F)$ is invariant under rational points, and its Fourier coefficients are the coefficients of~$f$ along~$\mathsf Z_\varepsilon$, at~$\mathfrak x$, for the characters extending~$\psi_T$. The rational element $\mathfrak s_\varepsilon(y)$, $y\in\mathcal I$, normalizes~$\mathsf Z_\varepsilon$, and conjugation by it multiplies such a character by $\beta_T(y,\,\cdot\,)^{\pm1}$ on the factor of the $\mathfrak s_{-\varepsilon}$. The characters of the compact quotient of this factor are the $y'\mapsto\psi_E(\ell(y'))$ with $\ell$ an $E$-linear form on~$\mathcal I$~\cite[\S4.1]{Tate1967}, and $\det T\ne0$. So a unique~$y\in\mathcal I$ makes the character trivial there, and the coefficient is then $f^\varepsilon_{t,T}(\mathfrak s_\varepsilon(y)\mathfrak x)$ for some $t\in F$. First, by uniqueness of Fourier coefficients, $f_T(\mathfrak x)=0$ as soon as $f^\varepsilon_{t,T}(\mathfrak s_\varepsilon(y)\mathfrak x)=0$ for all $t\in F$ and $y\in\mathcal I$. Second, $f^\varepsilon_{0,T}(\mathfrak x)$ is the mean of $f_T(\mathfrak z\mathfrak x)$ at a Haar-distributed point~$\mathfrak z$ of the compact quotient of the product of the other two factors of~$\mathsf Z_\varepsilon$. Rational points and points at the places above a single $v\in\Sigma_F$ are dense in this product, and $f_T(\mathfrak z\mathfrak x)$ does not change when a rational point is added to~$\mathfrak z$. So $f^\varepsilon_{0,T}(\mathfrak x)=0$ as soon as $f_T(\mathfrak z\mathfrak x)=0$ for all~$\mathfrak z$ in~$\mathsf Z_\varepsilon$ at the places above a single $v\in\Sigma_F$.

Fix a nondegenerate~$T$ that is unimodular on the lattice of~$\mathcal I$ at~$\Sigma_E$. For $\mathfrak x\in\mathcal X_\epsilon$ let $L_\varepsilon(\mathfrak x)$ be the image in $\mathcal I_\varepsilon/Ee_\varepsilon\cong\mathcal I$, at the finite places outside~$\Sigma_E$, of the intersection of~$\mathcal I_\varepsilon$ with the image under~$\mathfrak x$ of the lattice of~$\mathcal N^{\mathrm{top}}$. We prove, by induction on $n\ge1$, the statement $(\mathrm H_n)$: for the test vectors, $Q^\varepsilon_{t,T}(\mathfrak x)=0$ for $\varepsilon=\pm$, all $t\in F$ and all $\mathfrak x\in\mathcal X_\epsilon$ such that $T$ is not integral on $L_\varepsilon(\mathfrak x)$ or has index less than~$n$ on it. This suffices: a point~$\mathfrak x$ with trivial components at the real places and at~$\Sigma_F$ lies in~$\mathcal X_\epsilon$, as do the $\mathfrak s_\varepsilon(y)\mathfrak x$ with $y\in\mathcal I$, and the first reduction gives $Q_T(\mathfrak x)=0$.

Assume $(\mathrm H_j)$ for $j<n$, and let $\varepsilon$, $t$, $\mathfrak x$ be as in $(\mathrm H_n)$ with $Q^\varepsilon_{t,T}(\mathfrak x)\ne0$. By the claim, $t=0$ and the coefficient is invariant under $\mathsf R_\varepsilon(\A_F)$ on the left. The lattice of~$\mathcal N^{\mathrm{top}}$ is unimodular, so at a finite place outside~$\Sigma_F$ every point is the product of an element of the stabilizer of the flag $Ee_\varepsilon\subset\mathcal I_\varepsilon$ and an element of the stabilizer of the lattice. Indeed, in the image of the lattice one completes a basis of its intersection with~$\mathcal I_\varepsilon$, adapted to the flag, by dual isotropic vectors, the trace of~$E/F$ being onto the integers at the unramified places (Lemma~\ref{lem:tr-unramified}). The complement is unimodular, hence isometric to the standard one (Lemma~\ref{lem:gen-classification}(b)). The stabilizer of the flag is the product of~$\mathsf R_\varepsilon$ and of the elements that scale~$e_\varepsilon$ by some~$a$ and $e_{-\varepsilon}$ by~$\bar a^{-1}$ and preserve~$\mathcal I$ and the orthogonal complement of the plane. So the finite component of~$\mathfrak x$ away from~$\Sigma_F$ is $\mathfrak n\mathfrak u\mathfrak k$, with $\mathfrak n$ in~$\mathsf R_\varepsilon$, $\mathfrak u$ such an element for an idele~$a$, and $\mathfrak k$ in the stabilizer of the lattice, and $L=L_\varepsilon(\mathfrak x)$ is the image under~$\mathfrak u$ of the lattice of~$\mathcal I$. Let $\mathfrak x'$ be $\mathfrak x$ with this component replaced by~$\mathfrak u$. It belongs to $\mathcal X_\epsilon\cap\mathsf P(\A_F)$. As the stabilizers of the lattice at the finite places outside~$\Sigma_F$ fix~$Q$ on the right, $Q^\varepsilon_{0,T}(\mathfrak x')\ne0$.

First, $T$ is integral on~$L$. Indeed, for $y,y'$ in the lattice of~$\mathcal I$, the commutator~$\mathfrak c$ of $\mathfrak s_+(y)$ and $\mathfrak s_-(y')$ at the finite places outside~$\Sigma_F$ preserves the lattice, and $\mathfrak u\mathfrak c\mathfrak u^{-1}$ is the commutator of $\mathfrak s_+(\mathfrak uy)$ and $\mathfrak s_-(\mathfrak uy')$, the scalings of~$e_\pm$ canceling. So $Q^\varepsilon_{0,T}(\mathfrak x')=Q^\varepsilon_{0,T}(\mathfrak x'\mathfrak c)=\beta_T(\mathfrak uy,\mathfrak uy')\,Q^\varepsilon_{0,T}(\mathfrak x')$, and $\beta_T$ is trivial on $L\times L$. For $n=1$ this contradicts the choice of~$\mathfrak x$. For $n>1$ let $j<n$ be the index of~$T$ on~$L$. We use $(\mathrm H_j)$ in the following form. \emph{Let $\varepsilon'=\pm$, and let $\mathfrak y\in\mathcal X_\epsilon$ satisfy $L_{\varepsilon'}(\mathfrak y)=L+\widehat\calO_Ey_0$ for some~$y_0$. If $Q^{\varepsilon'}_{t',T}(\mathfrak y)\ne0$ for some~$t'$, then $y_0\in L$.} Otherwise, the lattice is larger than~$L$, so $T$ is not integral on it or has index less than~$j$.

Next, $L^T=L$. Let $y\in L^T$, and let $\mathfrak s=\mathfrak s_\varepsilon(\mathfrak u^{-1}y)$ at the finite places outside~$\Sigma_F$, so that $\mathfrak u\mathfrak s\mathfrak u^{-1}=\mathfrak s_\varepsilon(ya^{-1})$ and $L_\varepsilon(\mathfrak x'\mathfrak s)=L+\widehat\calO_Ey$. It suffices to show that $Q^\varepsilon_{0,T}(\mathfrak x'\mathfrak s)=Q^\varepsilon_{0,T}(\mathfrak x')$, which is nonzero, for then $y\in L$ by the form of $(\mathrm H_j)$ above. Let $f$ be the difference of~$Q$ and its right translate by~$\mathfrak s$. By the second reduction and then the first, applied to~$f$, $f^\varepsilon_{0,T}(\mathfrak x')=0$ follows if $f^{-\varepsilon}_{t',T}(\mathfrak y)=0$ for all $t'\in F$ and all $\mathfrak y=\mathfrak s_{-\varepsilon}(y')\mathfrak z\mathfrak x'$, with $y'\in\mathcal I$ and $\mathfrak z$ in~$\mathsf Z_\varepsilon$ at the places above a single $v\in\Sigma_F$. Such a~$\mathfrak y$ belongs to~$\mathcal X_\epsilon$, its finite component away from~$\Sigma_F$ is $\mathfrak s_{-\varepsilon}(y')\mathfrak u$, and $L_{-\varepsilon}(\mathfrak y)=L+\widehat\calO_Ey'\bar a^{-1}$. If $Q^{-\varepsilon}_{t',T}(\mathfrak y)=0$, then also $Q^{-\varepsilon}_{t',T}(\mathfrak y\mathfrak s)=0$, as $\mathfrak y\mathfrak s$ is a left translate of~$\mathfrak y$ by an element of~$\mathsf Z_{-\varepsilon}$, namely by $\mathfrak s_{-\varepsilon}(y')\,\mathfrak s_\varepsilon(ya^{-1})\,\mathfrak s_{-\varepsilon}(y')^{-1}$. If $Q^{-\varepsilon}_{t',T}(\mathfrak y)\ne0$, then $y'\bar a^{-1}\in L$. That element is the product of $\mathfrak s_\varepsilon(ya^{-1})$, on which the character of the coefficient is trivial, and of a commutator in~$\mathsf Z$, at which $\psi_T$ takes the value $\beta_T(ya^{-1},y')^{\pm1}=\beta_T(y,y'\bar a^{-1})^{\pm1}=1$, as $y\in L^T$. So $Q^{-\varepsilon}_{t',T}(\mathfrak y\mathfrak s)=Q^{-\varepsilon}_{t',T}(\mathfrak y)$ in both cases, and $f^{-\varepsilon}_{t',T}(\mathfrak y)=0$.

Finally, let $\mathfrak z$ lie in~$\mathsf Z_\varepsilon$ at the places above a single $v\in\Sigma_F$. The point $\mathfrak z\mathfrak x'$ lies in $\mathsf P(\A_F)$, its components at~$\Sigma_F$ fix the~$\epsilon_i$, and $L(\mathfrak z\mathfrak x')$ is~$L$ at the finite places outside~$\Sigma_E$ and the lattice of~$\mathcal I$ at~$\Sigma_E$. So $T$ is unimodular on it, and $Q_T(\mathfrak z\mathfrak x')=0$ by the assumption on~$Q$, whatever the real signature of~$T$. By the second reduction, $Q^\varepsilon_{0,T}(\mathfrak x')=0$, a contradiction. This proves $(\mathrm H_n)$. By the claim, the coefficients of~$Q$ along~$\mathsf Z_\varepsilon$ at the points in~$\mathcal X_\epsilon$ vanish at the nondegenerate indices. Functions with this property are the adelic counterparts of singular modular forms~\cite{Freitag1991} (see also~\cite{Li1997}).

For $w\in\Sigma_\vartheta$ and $j\ge1$ put $\varphi_{\mathrm{sq},j,w}(X)=\ind_{\GL_{2j}(\calO_w)}(X)\,\chi_{\mathrm{sq}}^{-1}(\det X)$. Consider the equal-rank pair $(\mathcal N_1,\mathcal N_1)$, of rank $2j_0=n_{\mathrm{sq}}+2$, with $\nu_{\mathrm{sq}}^{-1}\upsilon_{\U(1)}^{\,j_0}$ attached to both factors, the test vector $\varphi_{\mathrm{sq},j_0,w}$ at $w\in\Sigma_\vartheta$ and the vacuum vector elsewhere. We show that some Schwartz real datum~$\varphi_1$, depending only on the weight of~$\nu_{\mathrm{sq}}$, makes the theta lift of the constant function a constant~$c_{\mathrm{sq}}$ with $\abs{c_{\mathrm{sq}}}^2=C_1\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},j_0)$, where $C_1>0$ is independent of~$\vartheta$. Moreover, with this test that lift is constant for every Schwartz real datum.

Let $l=n_{\mathrm{sq}}/2-q_{\mathrm{sq}}$ and, for $l\le j'\le j_0$, let $\mathcal N^{(j')}$ be the sum of the definite space~$E^{2l}$ and of $j'-l$ hyperbolic planes, so that $\mathcal N^{(j_0)}\simeq\mathcal N_1$ (Lemma~\ref{lem:gen-classification}). For a Schwartz real datum~$\varphi$ let $P'_{j'}(\varphi)$ be the theta lift of the constant function on the pair $(\mathcal N^{(j')},\mathcal N^{(j')})$, with $\nu_{\mathrm{sq}}^{-1}\upsilon_{\U(1)}^{\,j'}$ attached to both factors, the test vector $\varphi_{\mathrm{sq},j',w}$ at each $w\in\Sigma_\vartheta$ and the vacuum vector elsewhere. It is $P'$ of Section~\ref{subsec:vol-plane} with $n''=0$ and $z=j'$, where $\Phi_S=\varphi_{\mathrm{sq},j',w}$ and $\chi_+=\chi_0$.

We claim that $P'_{j'}(\varphi)$ is constant for $j'>l$. At $w\in\Sigma_\vartheta$ the integrating and the receiving group are both $\GL_{2j'}(E_w)$. By~\eqref{eq:nor-split} they act on a test supported on the invertible matrices by left and by right translation, times $\eta_1^{-1}$ and~$\eta_1$ of the determinant, for the character $\eta_1=\chi_0^{-1}\abs\cdot^{j'}$. The lift at a point is a functional of this test that the integrating group preserves, as the Haar law of the integrating point is invariant. So it is a multiple of the Haar integral of the test against $\eta_1\circ\det$ (uniqueness of Haar measure), which the receiving group preserves as well. Hence the lift is invariant under $\GL_{2j'}(E_w)$ on the right. It is continuous (Lemma~\ref{lem:gen-majorants}(c)) and invariant under rational points on the left, so strong approximation for the special unitary group~\cite[Theorem~7.12]{PlatonovRapinchuk1994} makes it a function $f\circ\det$, with $f$ continuous on $\U(1)(\A_F)$. Such a function is its own constant term along an isotropic line of a plane of~$\mathcal N^{(j')}$, as unipotent elements have determinant one. By Lemma~\ref{lem:vol-plane}(3), where the factor is~$1$, and as $\det\mathfrak g_t=t/\bar t$, we get $f(t/\bar t)=f(1)$ for every idele~$t$ of~$E$. By Hilbert's theorem~90 at each place~\cite[Ch.~X, Prop.~2]{Serre1979} these quotients are dense in $\U(1)(\A_F)$, so $f$ is constant.

Next, we choose the real data. On $\mathcal N^{(l)}=E^{2l}$ let $\varphi^{(l)}$ be the Gaussian times the determinant to the power $c_\tau-l$ at each real place~$\tau$. It is a Fock polynomial that both unitary groups fix, by~\eqref{eq:nor-fock} for this pair, with $c_\tau$ for the weight and both dimensions equal to~$2l$. By Lemma~\ref{lem:vol-plane}(4) there are Schwartz real data $\varphi^{(j')}$, $l<j'\le j_0$, depending only on the weight of~$\nu_{\mathrm{sq}}$, such that $P'_{j'}(\mathcal K\varphi^{(j'+1)})=P'_{j'}(\varphi^{(j')})$ for $l\le j'<j_0$. Put $\varphi_1=\varphi^{(j_0)}$. By the claim and Lemma~\ref{lem:vol-plane}(2), the constant $P'_{j'+1}(\varphi^{(j'+1)})$ is $\gamma_{j'}P'_{j'}(\varphi^{(j')})$ at every point, where $\abs{\gamma_{j'}}^2$ is $\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},j'+1)/\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},j')$ times a positive factor that does not depend on~$\vartheta$. In particular, $P'_l(\varphi^{(l)})$ is constant as well. So $c_{\mathrm{sq}}=P'_{j_0}(\varphi_1)$ is a constant, and $\abs{c_{\mathrm{sq}}}^2$ is $\abs{P'_l(\varphi^{(l)})}^2\,\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},j_0)/\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},l)$ times a positive factor that does not depend on~$\vartheta$.

Finally, the squared modulus of the constant $P'_l(\varphi^{(l)})$ is its mean square at a Haar-distributed point (Lemma~\ref{lem:gau-quotient}(1)). By Fubini's theorem for two independent Haar-distributed points, this is the mean of the doubled kernel, half a central value of a Siegel Eisenstein series (Lemma~\ref{lem:gen-siegel-weil}, anisotropic case, Proposition~\ref{prop:gen-doubling}(iii)). It is therefore a positive multiple of $\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},l)$ (Lemma~\ref{lem:gen-functional}). The determinant character of $\varphi_{\mathrm{sq},l,w}$ cancels the Weil splitting character on $\GL_{2l}(\calO_w)$, as required in Proposition~\ref{prop:gen-doubling}(iii). Here $r_1=n_2=2l$, and at each $w\in\Sigma_\vartheta$ the probability of the support $c_{2l}(q_w)$ of~\eqref{eq:gen-doubling} is the inverse of the factor $b_{2l,v}(0)=\prod_{k=1}^{2l}(1-q_w^{-k})^{-1}$ that $b^S_{2l}(0)$ omits at the place~$v$ below~$w$. As $Z_\infty$ is positive and does not depend on the twist, the factor in front of $\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},l)$ does not depend on~$\vartheta$. This gives $\abs{c_{\mathrm{sq}}}^2=C_1\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},j_0)$.

After adjoining $n''+1$ planes, let $x_0=\binom{1_{n''}}{0}$ be the frame of~$\mathbb M^-$ in $\mathbb M^-\perp\mathcal N_1$. At the real places the positions of the small mixed model are the families $x_0b_0$, with $b_0$ a square matrix. Its other variables are those of the small pair on~$\mathcal N_1$, for which we use the mixed model along the line~$Ee_+$ of the plane of~$\mathcal N_1$. Let $\rho$ be a Schwartz function of the winding along this line with $\rho(0)=1$, and $\beta''$ a smooth function of~$b_0$ with compact support near~$1$ whose integral, for the measure of the mixed model, is one. The small real datum is $\beta''(b_0)\,\rho\otimes\varphi''_\infty$ at~$x_0b_0$.

For frames~$x$ near~$x_0$ let $p(x)$ be the orthogonal projection of~$x_0$ to the span of~$x$, and $k(p)$ a unitary matrix, smooth in~$p$ with $k(x_0)=1$, carrying the span of~$x_0$ to that of~$p$. It exists by a smooth local form of Witt's theorem: the spans near that of~$x_0$ form one orbit, and the orbit map is a submersion. Then $x=k(p)x_0b_0$ with $p=p(x)$ and a matrix~$b_0$ near~$1$, and $(p,b_0)$ are smooth coordinates of~$x$. An element~$h$ of the integrating group moves the positions, and the value at~$x$ of the translate of a datum by~$h$ is the image of its value at~$h^{-1}x$ under an operator~$\omega_1(h)$ on the values. As in the proof of Lemma~\ref{lem:vol-plane}(4), $\omega_1$ is the Weil representation of the large pair on~$\mathcal N_1$. Its space is the tensor product of the space of the values of the small model and of that of the data of the equal-rank pair (see the tensor product decomposition below). Let $\beta_{\mathrm G}\ge0$ be a smooth function of~$p$ with compact support near~$x_0$ and $\beta_{\mathrm G}(x_0)>0$. The large real datum at $x=k(p)x_0b_0$ is
\begin{equation*}
 \beta_{\mathrm G}(p)\,\beta''(b_0)\,\chi_0(\det b_0)\abs{\det b_0}^{-j_0}\;\omega_1(k(p))\bigl(\rho\otimes\varphi''_\infty\otimes\varphi_1\bigr)\,,
\end{equation*}
and it vanishes at the other positions. It is a Schwartz function, as in the proof of Lemma~\ref{lem:vol-plane}(4): in the coordinates $(p,b_0)$ it is smooth with compact support, with values in the Schwartz functions.

Take the test vectors of the vanishing criterion, in which~$S$ is nonzero only in the $n''$ columns paired with the isotropic vectors of the coefficient, a point~$\mathfrak x$ as in the criterion, and an index~$T$ of the signature of~$\mathbb M^-$ that is unimodular on~$L(\mathfrak x)$. The Hermitian form~$T$ is then unimodular on the lattice $\alpha_E^{-1}L(\mathfrak x)$ at every finite place, as is the form of~$\mathbb M^-$ on its lattice, and the two have the same real signature. So the space of~$T$ is isometric to~$\mathbb M^-$ (Lemma~\ref{lem:gen-classification}(a), units being norms at the inert places, which are unramified by Lemma~\ref{lem:tr-unramified}). Hence $T$ is the Gram matrix of a rational frame $x_T=x_0a_T$ of~$\mathbb M^-$, with $a_T\in\GL_{n''}(E)$. The stabilizers of~$x_T$ are $\U(\mathcal N_1)$ and~$1$, and the rational families of Gram matrix~$T$ form one orbit (Witt's theorem~\cite{Scharlau1985}). Both coefficients therefore unfold to integrals over the orbit of~$x_T$ (Proposition~\ref{prop:dict-unfold}(2)), provided the integrals converge absolutely, as we show below. Write $\mathfrak x=\mathfrak n\mathfrak m$, with $\mathfrak n$ in the unipotent radical of~$\mathsf P$ and~$\mathfrak m$ in $\GL(\mathcal I)\times\U(\mathcal N_1)$, of components~$b$ and~$\mathfrak h$. The components of~$b$ at~$\Sigma_E$ are~$1$.

The windings of the large pair are the pairs of a winding of $(\mathcal N^{\mathrm{top}},\mathbb M^-)$ and one of $(\mathcal N^{\mathrm{top}},\mathcal N_1)$, and by~\eqref{eq:nor-symplectic} the adjoint identifies the windings of the small pair with those of $(\mathcal N^{\mathrm{top}},\mathbb M^-)$. So the large Weil representation~$\omega'$ acts on the tensor product of the space of the small one,~$\omega''$, and of that of the Weil representation~$\omega_{\mathrm{sq}}$ of $(\mathcal N^{\mathrm{top}},\mathcal N_1)$, formed with the splitting character~$\chi_0$ on both spaces and with source~$\mathcal N^{\mathrm{top}}$. The Heisenberg translations act factor by factor. Where the polarizations differ, the spaces are identified by the partial Fourier transform that changes the polarization, with the dual measures of Definition~\ref{def:nor-levels}(2). The winding sum is then the product of the two winding sums, by Poisson summation~\cite{Weil1964}. The mixed model of~$\omega'$ is the product of the two mixed models, and the values of~$\omega_{\mathrm{sq}}$ at the position~$0$ are the data of the equal-rank pair $(\mathcal N_1,\mathcal N_1)$, with its Weil representation and its winding sum. On these values the matrix~$b$ of $\GL(\mathcal I)$ acts by a scalar $\eta(\det b)$, for a continuous character~$\eta$ of~$\A_E^\times$. The unipotent radical of~$\mathsf P$ acts on them trivially, as it acts on the values at a position~$x$ through the Gram matrix of~$x$ and a Heisenberg translation that is linear in~$x$ (as in the proof of Lemma~\ref{lem:vol-plane}). We claim that $\eta=\chi_0^{-1}\abs{\cdot}^{j_0}$, and that $g\in\U(\mathcal N^{\mathrm{top}})(\A_F)$, $h_2\in\U(\mathcal N_1)(\A_F)$ and $h_1\in\U(\mathbb M^-)(\A_F)$ act in~$\omega'$ by
\begin{equation*}
 \omega''(g)\otimes\omega_{\mathrm{sq}}(g)\,,\qquad1\otimes\omega_{\mathrm{sq}}(h_2)\,,\qquad\eta(\det h_1)^{-1}\,\omega''(h_1)\otimes1\,.
\end{equation*}
The character~$\chi_0$ is trivial on~$\A_F^\times$, unramified at the finite places outside~$\Sigma_E$ and equal to~$\chi_w^{-1}$ on the units at $w\in\Sigma_\vartheta$. So $\eta$ is then unramified at the finite places outside~$\Sigma_E$, and equal on the units to~$\chi_w$ at~$w$ and to~$\chi_w^{-1}$ at~$\bar w$.

Consider first a place $v=w\bar w$ of~$F$ split in~$E$. The adjoint exchanges the components at~$w$ and~$\bar w$. So the model of~$\omega''$ on $\Hom(\mathbb M''_w,\mathcal N^{\mathrm{top}}_w)$ is the Fourier transform of its model on $\Hom(\mathcal N^{\mathrm{top}}_w,\mathbb M^-_w)$, which is a factor of the model of~$\omega'$. Let $n_{\mathrm{top}}$ be the rank of~$\mathcal N^{\mathrm{top}}$. By~\eqref{eq:nor-split}, $g$ acts in~$\omega'$ by $\chi_+(\det g)^{-1}\abs{\det g}^{n''/2+j_0}\phi(\mathsf Mg)$ and in~$\omega_{\mathrm{sq}}$ by $\chi_0(\det g)^{-1}\abs{\det g}^{j_0}\phi(\mathsf Mg)$. So it acts on the other factor by $\chi_-(\det g)\abs{\det g}^{n''/2}\phi(\mathsf Mg)$, as $\chi_+\chi_-=\chi_0$. This is the Fourier transform of its action $\chi_-(\det g)\abs{\det g}^{-n''/2}\phi(g^{-1}\mathsf M)$ in~$\omega''$. The element~$h_2$ acts by the same formula in~$\omega'$ and in~$\omega_{\mathrm{sq}}$. An element~$h_1$ with component~$a$ at~$w$ acts in~$\omega'$ by $\chi_0(\det a)\abs{\det a}^{-n_{\mathrm{top}}/2}\phi(a^{-1}\mathsf M)$. This is the Fourier transform of $\chi_0(\det a)\abs{\det a}^{n_{\mathrm{top}}/2}\phi(\mathsf Ma)$, which is $\chi_0(\det a)^2$ times its action in~$\omega''$. The mixed model of~$\omega_{\mathrm{sq}}$ is its Fourier transform in the columns of the~$\epsilon^\vee_i$, and there $b$ acts at the position~$0$ by $\chi_0^{-1}(\det b)\abs{\det b}^{j_0}$. As $\det h_1$ has the components $\det a$ and $(\det a)^{-1}$ at~$w$ and~$\bar w$, and $\chi_0$ is trivial on~$F_v^\times$, this is the claim at~$v$.

In general, operators that conjugate the Heisenberg translations alike are proportional (Section~\ref{subsec:row-kernel}). So the three operators are those displayed times scalars, which are continuous characters of the three groups. Let $\eta'$ be the quotient of~$\eta$ by $\chi_0^{-1}\abs{\cdot}^{j_0}$. These four characters are trivial at the split places. They are also trivial at the rational points, which preserve the winding sums, first for~$\eta'$ and then for the three groups. By strong approximation at a split place~\cite[Theorem~7.12]{PlatonovRapinchuk1994} the characters of the three groups are trivial on the special unitary groups, so they are characters of $\U(1)(F)\backslash\U(1)(\A_F)$ composed with the determinant. A character of $\U(1)(F)\backslash\U(1)(\A_F)$ or of $E^\times\backslash\A_E^\times$ that is trivial at the split places is trivial, by the pole of~$\zeta_E$ at~$1$~\cite[Main Theorem~4.4.1]{Tate1967}, as in Definition~\ref{def:nor-chain}(3). This proves the claim. The same argument applies to the operators by which the two groups $\U(\mathcal N_1)$ act on the values of~$\omega_{\mathrm{sq}}$. They do not depend on the position, and the winding sum of~$\omega_{\mathrm{sq}}$ is the sum over the rational positions of the winding sum of that pair at the values. So they are the operators of its representation, with the receiving space as source.

Let $\Lambda^{\mathrm{top}}$ and~$\Lambda^-$ be the lattices of~$\mathcal N^{\mathrm{top}}$ and~$\mathbb M^-$. The adjoint is conjugate-linear, so it carries the self-dual lattice of the small pair to $\bar\alpha_E\Hom(\Lambda^{\mathrm{top}},\Lambda^-)$, while the corresponding part of the self-dual lattice of the large pair is $\alpha_E\Hom(\Lambda^{\mathrm{top}},\Lambda^-)$ (Section~\ref{subsec:nor-weil}). Let $s\in\U(\mathbb M^-)(\A_F)$ act by the scalar $\alpha_E/\bar\alpha_E$, which is~$1$ at the places not above~$N_1$. It carries the first lattice to the second. Translating the small datum by~$s$ does not change $P''$, as the Haar law of the integrating point is invariant. From now on the small datum is the translated one. Let $\xi$ be a family of $n''$ adelic vectors of~$\mathbb M^-$, identified with its matrix in the basis~$x_0$. It is a position of both mixed models. We write $d_v(\xi_v)$ for the scalar by which the large datum at~$\xi_v$ differs from the small one tensored with the datum of the equal-rank pair.

At a finite place outside~$\Sigma_F$ the vectors that the translations of a self-dual lattice~$\mathbb L$ multiply by~$\epsilon_{\mathbb L}$ form a line, and vacuum vectors restrict to vacuum vectors at the position~$0$ (Section~\ref{subsec:nor-weil}, proof of Lemma~\ref{lem:vol-plane}). So the large vacuum vector at~$\xi$ is a constant $d_v\ne0$ times the small one tensored with the vacuum vector of the equal-rank pair, and both vanish unless $\alpha_{E,v}^{-1}\xi_v$ is integral. Here $d_v=1$ at the split places not above~$N_1$, where the vacuum vectors are indicators of integral matrices, and at almost every inert place. Also, $\abs{d_v}$ does not depend on~$\vartheta$. Indeed, the vacuum vectors and the identification of the spaces do not depend on~$\vartheta$, and the operator of~$s$ depends on it through a scalar of modulus one.

At $w\in\Sigma_\vartheta$ the mixed models arise from the matrix models of~\eqref{eq:vol-standard-tests} by the Fourier transform in the entries on which the test vectors depend through integrality only. This transform preserves the indicator of the integral matrices. The columns of the~$\epsilon_i$ in~$X$ are then~$\xi_w$ in the rows of~$\mathbb M^-$ and zero in those of~$\mathcal N_1$. Expanding along them gives $\det\binom SX=\pm\det\xi_w\det X_1$, with $X_1$ the block of the rows and columns of~$\mathcal N_1$. Likewise $\det SY$ is $\det\xi_{\bar w}$ times a unit fixed by the bases. So both test vectors vanish at~$\xi$ unless $\xi_w$ and~$\xi_{\bar w}$ are integral, and when both are invertible over the integers
\begin{equation*}
 d_v(\xi_v)=c_w\,\chi_w^{-1}(\det\xi_w)\,\chi_w(\det\xi_{\bar w})\,,
\end{equation*}
with a constant~$c_w$ of modulus one, the datum of the equal-rank pair being $\varphi_{\mathrm{sq},j_0,w}(X_1)$. At a real place the factor $\chi_0(\det b_0)\abs{\det b_0}^{-j_0}$ of the large datum is $\eta_v(\det b_0)^{-1}$, by the claim. At the frames $\xi_v=x_0b_0$ of~$\mathbb M^-$ near~$x_0$ we have $p=x_0$ and $k(p)=1$. So $d_v(\xi_v)=\eta_v(\det\xi_v)^{-1}$ there, apart from the constant $\beta_{\mathrm G}(x_0)$.

In either model, the value at a position~$x$ of a datum translated by~$\mathfrak x$ is the image of the value of the datum at~$xb$ under an operator that depends only on~$\mathfrak x$ and~$x$. Both data have compact support in the positions, and at each place the families with a given nondegenerate Gram matrix form one closed orbit of the integrating group (Witt's theorem~\cite{Scharlau1985}). So both integrands have compact support modulo the stabilizers of~$x_T$. The small orbit integral therefore converges absolutely. So does the large one, by the factorization below, as the mean of the absolute value of the winding sum of the equal-rank pair converges locally uniformly (Lemma~\ref{lem:gen-majorants}(c)). By the claim, the operator of the large model at~$x_T$ is the tensor product of the operator of the small model at~$x_T$ and of $\eta(\det b)$ times the operator of~$\mathfrak h$ in the representation of that pair. In the large orbit integral the position is $h^{-1}x_Tb$, with $h\in\U(\mathbb M^-\perp\mathcal N_1)(\A_F)$. At a finite place~$v$ the datum vanishes at this position unless $\alpha_{E,v}^{-1}h^{-1}x_Tb$ is integral. The Gram matrix of this family is that of the form~$T$ on $\alpha_E^{-1}L(\mathfrak x)$, which is unimodular. So the family spans a unimodular summand of the lattice, with unimodular complement of the rank of~$\mathcal N_1$. Hence $h$ is the product of some $\diag(h_1,h_2)$, with $h_1\in\U(\mathbb M^-)$ and $h_2\in\U(\mathcal N_1)$, and of an element of the lattice stabilizer (Lemma~\ref{lem:gen-classification}(b)). This element fixes the datum, by Section~\ref{subsec:nor-weil} at the finite places outside~$\Sigma_F$ and as in the proof of Lemma~\ref{lem:vol-plane} at~$\Sigma_F$. Up to a factor that depends only on the three groups and their lattices, the Haar measures are products of local measures for which the lattice stabilizers have volume one at the finite places, as in Definition~\ref{def:nor-levels}(2). So at~$v$ the integral over~$h$ is the integral over $(h_1,h_2)$. At the real places, where the large datum does not vanish, the position $h^{-1}x_Tb$ is some $k(p)x_0b_0$, so $hk(p)$ preserves the span of~$x_0$. So it is some $\diag(h_1,h_2)$, and $k(p)^{-1}h^{-1}x_Tb=h_1^{-1}x_Tb$. Hence the large coefficient is a constant~$C$ times the integral, over $h_1\in\U(\mathbb M^-)(\A_F)$ and $h_2\in[\U(\mathcal N_1)]$, of the term at $\diag(h_1,h_2)$ without the factor~$\beta_{\mathrm G}$. Here $C$ is a product of fixed volumes and of the integral of~$\beta_{\mathrm G}$ over the spans for the invariant measure. Indeed, at a real place the Haar measure of the integrating group is the product of this measure and of the Haar measure of $\U(\mathbb M^-)\times\U(\mathcal N_1)$, both groups being unimodular. The constant~$C$ is positive, finite and independent of~$\vartheta$, $\mathfrak x$ and~$T$.

At $\diag(h_1,h_2)$ the position is $\xi=h_1^{-1}x_Tb$, the position of the small term at~$h_1$. Both data vanish at~$\xi$ unless $\alpha_{E,v}^{-1}\xi_v$ is integral at every finite place~$v$. It then has a unimodular Gram matrix, so it is invertible over the integers. By the preceding paragraphs the large term is then the product of the small term at~$h_1$, of the winding sum of the equal-rank pair at $(\mathfrak h,h_2)$, and of
\begin{equation*}
 \eta(\det b)\,\eta(\det h_1)^{-1}\prod_vd_v(\xi_v)=\prod_v\eta_v(\det\xi_v)\,d_v(\xi_v)\,.
\end{equation*}
The equality holds as $\det\xi=(\det h_1)^{-1}\det a_T\det b$ and $\eta(\det a_T)=1$. The factor at~$v$ is $d_v\,\eta_v(\alpha_{E,v})^{n''}$ for finite $v\notin\Sigma_F$, $c_w$ for $v\in\Sigma_F$ below~$w\in\Sigma_\vartheta$, by the values of~$\eta$ on the units, and~$1$ at a real place. The integral over~$h_2$ of the winding sum of the equal-rank pair is~$c_{\mathrm{sq}}$ for every~$\mathfrak h$. Therefore the large coefficient at~$\mathfrak x$ is the small one times
\begin{equation*}
 \varkappa=C\,c_{\mathrm{sq}}\,\eta(\alpha_E)^{n''}\prod_vd_v\prod_{w\in\Sigma_\vartheta}c_w\,,
\end{equation*}
where the first product runs over the finite places outside~$\Sigma_F$. Those with $d_v\ne1$ lie in a finite set of places, inert or above~$N_1$, that does not depend on~$\vartheta$. Neither do the~$\abs{d_v}$ nor $\abs{\eta(\alpha_E)}=\prod_v\abs{\alpha_{E,v}}^{j_0}$. So $\abs\varkappa^2$ is $\abs{c_{\mathrm{sq}}}^2$ times a positive factor that does not depend on~$\vartheta$.

At an index of another real signature both coefficients vanish on~$\mathsf P(\A_F)$, as the real data are supported on frames whose Gram matrices have the signature of~$\mathbb M^-$. The vanishing criterion then shows that, for all pairs on~$\mathcal N^{\mathrm{top}}$ satisfying the relation preceding Proposition~\ref{prop:vol-exchange}, $P'$ is $\varkappa$ times~$P''$. By the value of $\abs{c_{\mathrm{sq}}}^2$ found above, $\abs\varkappa^2$ is $\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},j_0)$ times a positive factor that does not depend on~$\vartheta$.

The identity on~$\mathcal N^{\mathrm{top}}$ holds for the test vectors $\Phi_S$, $\Psi_S$ of~\eqref{eq:vol-standard-tests} in which~$S$ is nonzero only in the columns of~$\mathcal N$, as these satisfy the same relation. For them we take constant terms plane by plane (Lemma~\ref{lem:vol-plane}(1),(2)), along the lines $E\epsilon^\vee_i$ for the planes of~$\mathbb H^{n''}$ and then along~$Ee_+$. The windings along~$\epsilon^\vee_i$ are dual to those along~$\epsilon_i$. So the restriction of the small datum to the zero winding along~$\epsilon^\vee_i$ is its integral over the $i$-th vector of the position. As $\beta''$ has integral one and $\rho(0)=1$, the small side becomes $P''(\varphi''_\infty)$ on~$\mathcal N$. The large side becomes $\prod_i\gamma_i\,P'(\Phi^\flat)$, where $\Phi^\flat$ is the image of the large real datum under $n''+1$ cone operators, a Schwartz function that does not depend on~$\vartheta$. When $i$ planes have been adjoined to~$\mathcal N$, the lemma applies with $z+i$ in place of~$z$, for $0\le i\le n''$, and $z+n''+1=j_0$. So $\prod_i\abs{\gamma_i}^2$ is $\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},j_0)/\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},z)$ times a positive factor that does not depend on~$\vartheta$. Hence, on $\U(\mathcal N)(\A_F)$,
\begin{equation*}
 P''(\varphi''_\infty)=\gamma_{\mathrm{sq}}(\vartheta)^{-1}\,P'(\Phi^\flat)\,,\qquad\gamma_{\mathrm{sq}}(\vartheta)=\varkappa\Big/\prod_i\gamma_i\,,\qquad\abs{\gamma_{\mathrm{sq}}(\vartheta)}^2=C_{\mathrm{sq}}\,\Pi_{\Sigma_\vartheta}(\nu_{\mathrm{sq}},z)\,,
\end{equation*}
for these tests and for their right translates at~$\Sigma_\vartheta$. As in the earlier argument at the places in~$\Sigma_\vartheta$, with $n'$ in place of~$n'_1$, both periods on~$\mathcal N$ depend on a pair of functions satisfying the relation preceding Proposition~\ref{prop:vol-exchange} through its section, right translation at~$w$ translates the section, and the induction is irreducible. The section of~$\Psi_S$ is nonzero when a minor of size~$n''$ of~$S$ is a unit, as its integrand at an integral frame~$Y$ with $SY=1$ is constant on the integral group. So the displayed identity holds for all such pairs.

It remains to replace~$\Phi^\flat$ by the real datum~$\varphi'_\infty$ of the composite through the larger intermediate space, the product of the prescribed polynomials of its two edges. Fix the twist, the input, the test and the pair of functions. For a Schwartz real datum~$\Phi$ of the large pair on~$\mathcal N$ let $\Lambda(\Phi)$ be the mean of the input times the conjugate test against $P'$ with real datum~$\Phi$. By the bound of the first paragraph, $\Lambda$ is continuous on the Schwartz functions. Let $\mathsf P_1$ and~$\mathsf P_2$ be polynomials in the Fock variables of the two edges. By Fubini's theorem, $\Lambda(\mathsf P_1\otimes\mathsf P_2)$ is the integral over the intermediate point of the product of two forms on the intermediate group: the theta lifts of the input and of the conjugate test along the two edges, with the real data $\mathsf P_1$ and~$\mathsf P_2$. Let $f$ and~$f'$ be these two forms for the prescribed polynomials. The beginning of the proof of Lemma~\ref{lem:vol-seesaw}, up to the formula for $\mathsf A_{\mathsf P,\Psi}y$, rests on Section~\ref{subsec:fc-real} only. It uses that the form integrated is fixed by the projection of its type, that the corresponding projection of the Fock space has an image $v\otimes\theta$ with $\theta$ irreducible (Lemma~\ref{lem:fc-theta-real}(1)), and that the prescribed polynomial has a nonzero image. This holds on both edges, the real types being in range by hypothesis. On the second edge the form integrated is the conjugate test, of the contragredient type, and the Fock space is the complex conjugate of that of a lift. So the two forms for $\mathsf P_1$ and~$\mathsf P_2$ are $\int\alpha_1(\mathfrak r)f(\cdot\,\mathfrak r)\,\dd\mathfrak r$ and $\int\alpha_2(\mathfrak r)f'(\cdot\,\mathfrak r)\,\dd\mathfrak r$. Here $\alpha_1$ and~$\alpha_2$ are smooth functions with compact support on the real points of the intermediate group. They depend only on the polynomials and the types, and we choose them linearly in the polynomials.

Let $\sigma$ be the type at the intermediate vertex and $a_\sigma$ the product of the matrix coefficients of its chosen highest weight vectors over the real places. The form~$f$ has the type~$\sigma$ and $f'$ the contragredient type, so $f$ and~$\overline{f'}$ are fixed by~$\mathsf E_\sigma$, and both are bounded (Lemma~\ref{lem:fc-convergence}(2) and its proof). On the $\sigma$-isotypic part, $\mathsf E_\sigma$ projects each copy of~$\sigma$ onto the line of~$v_\sigma$ (Section~\ref{subsec:fc-real}), so $\mathsf E_\sigma\,\mathfrak r\,\mathsf E_\sigma=a_\sigma(\mathfrak r)\,\mathsf E_\sigma$ there for the right translation by a real point~$\mathfrak r$. Hence $\int f(\mathfrak m\mathfrak r)f'(\mathfrak m)\,\dd\mathfrak m=a_\sigma(\mathfrak r)\int f(\mathfrak m)f'(\mathfrak m)\,\dd\mathfrak m$. The substitution $\mathfrak m\mapsto\mathfrak m\mathfrak r_2^{-1}$ in the integral of $f(\mathfrak m\mathfrak r_1)f'(\mathfrak m\mathfrak r_2)$ then gives
\begin{equation*}
 \Lambda(\mathsf P_1\otimes\mathsf P_2)=c(\mathsf P_1,\mathsf P_2)\,\Lambda(\varphi'_\infty)\,,\qquad c(\mathsf P_1,\mathsf P_2)=\iint\alpha_1(\mathfrak r_1)\,\alpha_2(\mathfrak r_2)\,a_\sigma(\mathfrak r_2^{-1}\mathfrak r_1)\,\dd\mathfrak r_1\,\dd\mathfrak r_2\,.
\end{equation*}
The number $c(\mathsf P_1,\mathsf P_2)$ depends only on the polynomials and the types, and it is bilinear. We extend~$c$ linearly to the combinations of such products. The partial sums~$\Phi_N$ of the Hermite expansion of~$\Phi^\flat$ are such combinations, and they converge to~$\Phi^\flat$ in the Schwartz space~\cite[Theorem~V.13]{ReedSimon1980}. So $\Lambda(\Phi^\flat)=\lim_Nc(\Phi_N)\,\Lambda(\varphi'_\infty)$. If $\Lambda(\varphi'_\infty)\ne0$ for one choice of the twist, the input, the test and the pair of functions, then $c(\Phi_N)$ converges to a number~$\varkappa_{\mathrm{sq}}$, and $\Lambda(\Phi^\flat)=\varkappa_{\mathrm{sq}}\Lambda(\varphi'_\infty)$ for every choice. Otherwise, both sides vanish for every choice, and we put $\varkappa_{\mathrm{sq}}=0$. Together with the displayed identity, integrated against the input times the conjugate test, this is~\eqref{eq:vol-exchange}.
\end{proof}

\subsection{First arrows and the two square identities}\label{subsec:vol-squares}

The triangle begins with the $m$ first arrows $\mathcal A_{i,0}\mathcal J_i$, $0\le i<m$. Put $\mathsf S_i=g_0(\mathcal A_{i,0}\mathcal J_i)^*(\mathcal A_{i,0}\mathcal J_i)$ on~$\mathcal{W}$, their covariance operators up to the factor~$g_0$, and $a_\vartheta=\prod_{w\in Q_\vartheta}\abs{\GL_{r+t_r}(k_w)}/\abs{\GL_{t_r}(k_w)}$.

\begin{lemma}[First arrows on two signatures]\label{lem:vol-first-arrows}
Let $0\le i<m$, $j=i+1$, and let $u_j(\vartheta^j)\colon S_j\to\mathcal{H}^{\mathrm{aux}}_{j,\vartheta^j}$ be the theta lift of Definition~\ref{def:gen-single-lift}. There are an operator $\mathcal Q_{i,\vartheta}$ of the unramified Hecke algebra away from $\Sigma_\vartheta\cup\bar\Sigma_\vartheta$, acting on~$\mathcal{W}$ and on the space~$S_j$ of Definition~\ref{def:sep-source}, and constants $C_i,C'_j$ independent of~$\vartheta$, with
\begin{equation*}
 \mathsf S_i=C_i\,\mathcal Q_{i,\vartheta}\big|_{\mathcal{W}}\,,\qquad u_j(\vartheta^j)^*u_j(\vartheta^j)=C'_j\,a_\vartheta\,\mathcal Q_{i,\vartheta}\big|_{S_j}\,.
\end{equation*}
In particular, $\mathsf S_i$ maps~$\mathcal{W}$ into itself. If $D>0$, then $C_i,C'_j\ne0$. In this case both operators are invertible. Moreover, $\abs{\det\mathsf S_i}=\abs{C_i/(C'_ja_\vartheta)}^D\lambda_j(\vartheta^j)$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:prj-rallis} (rank~$r$ into rank $6r>2r$, cuspidal sources) each covariance operator is a product of local convolutions by matrix coefficients of the data. At the real places and at~$\Sigma_{01}$ these are twist-independent scalars (Lemma~\ref{lem:prj-level-index}). At $w\in Q_\vartheta$ the coefficient at~$\mathfrak g$ is, up to a character, the probability that a Haar-distributed integral matrix, whose reduction is uniformly distributed (Lemma~\ref{lem:gau-uniform}(4)), lies in the support of the datum before and after~$\mathfrak g$. This gives the factor $q_w^{-(r+t_r)r}$ for~$\mathsf S_i$ (one residue class) and the factor $[\GL_{r+t_r}(k_w):B_{r,t_r}]\abs{\GL_r(k_w)}q_w^{-r^2}$ for the theta lift (an invertible distinguished block, and the flag level of its metric), where $B_{r,t_r}$ is block upper triangular. The quotient of the second factor by the first is the factor of~$a_\vartheta$ at~$w$. At the other places there is one convolution common to both, absolutely convergent as $6r/4-r+1>1$ (Lemma~\ref{lem:gen-majorants}(b)). Together these factors give a Hecke operator~$\mathcal Q_{i,\vartheta}$ (Proposition~\ref{prop:dict-star}). Let $D>0$. Then $C'_j\ne0$ as $u_j(\vartheta^j)$ is injective (Proposition~\ref{prop:gen-comparison}(a),(c)), and $C_i\ne0$ as the local factors at $\vartheta=1$ are nonzero (the real one by Lemma~\ref{lem:fc-theta-real}(1)). As $\Sigma_{01}\subseteq\Sigma_\vartheta$, Proposition~\ref{prop:sep-modules}(2) gives each $P(\mathcal Q_{i,\vartheta})$, $P$ a polynomial, the same Gaussian mean $\E\inner{Z}{P(\mathcal Q_{i,\vartheta})Z}=\tr P(\mathcal Q_{i,\vartheta})$ on~$\mathcal{W}$ and on~$S_j$, also for types at~$\Sigma_{01}$ of dimension greater than one. So the determinants agree.
\end{proof}

Let $\psi$ be an additive character of $R^{(1)}_\vartheta$ nontrivial on every factor, and $r_n=r+nt_r$.

\begin{lemma}[The two square identities]\label{lem:vol-squares}
Assume $D>0$. The operators~$\mathcal D_{i,n}$ can be chosen so that $\mathcal D_{i,0}^*\mathcal J_{i+1}=\mathcal A_{i,0}\mathcal J_i$, hence $\mathcal D_{i,0}\mathcal A_{i,0}\mathcal J_i=\mathcal J_{i+1}\mathsf S_i/g_0$ on~$\mathcal{W}$, and so that for $i+n+2\le m$
\begin{align}
 g_n\,\mathcal A_{i+1,n}\mathcal D_{i,n}&=\frac{\alpha_{i,n}}{\gamma_{i,n}(\vartheta)}\,g_{n+2}\,\mathcal D_{i,n+1}\mathcal A_{i,n+1}\,,&\abs{\gamma_{i,n}(\vartheta)}^2&=C_{i,n}\,\Pi_{\Sigma_\vartheta}(\nu_{n,\vartheta},t_r)\,,\label{eq:vol-square-one}\\
 \mathcal A_{i,n+1}\mathcal D_{i,n}^*&=\gamma'_{i,n}(\vartheta)\,\mathcal D_{i,n+1}^*\mathcal A_{i+1,n}\,,&\abs{\gamma'_{i,n}(\vartheta)}^2&=C''_{i,n}\,\abs{R^{(1)}_\vartheta}^{t_r^2}\,,\label{eq:vol-square-two}
\end{align}
with constants $\alpha_{i,n}\in\C$, $C_{i,n}>0$ and $C''_{i,n}\ge0$ independent of~$\vartheta$. Moreover, for $i+n+1\le m$,
\begin{equation}\label{eq:vol-chain-forms}
 \Theta_{i+1,n}\,\frac{\mathsf S_i}{g_0}=\beta_{i,n}\,\mathcal D_{i,n}\Theta_{i,n+1}\,,\quad\beta_{i,n}=\prod_{l<n}\frac{\alpha_{i,l}\,g_{l+2}}{\gamma_{i,l}(\vartheta)\,g_l}\,,\qquad\Theta_{i,n+1}=\Bigl(\prod_{l<n}\gamma'_{i,l}(\vartheta)\Bigr)\mathcal D_{i,n}^*\Theta_{i+1,n}\,,
\end{equation}
every $\Theta_{i,n}$ is injective on~$\mathcal{W}$, and all $\alpha_{i,l}$ and $\gamma'_{i,l}(\vartheta)$ are nonzero.
\end{lemma}

\begin{proof}
Write $R=R^{(1)}_\vartheta$. Conjugating the kernel of~$\mathcal A_{i,0}$ by a unit~$\eta$ with $\eta\bar{\eta}=-1$ at~$\Sigma_\vartheta$ gives an operator~$\mathcal D_{i,0}$ with $\mathcal D_{i,0}^*\mathcal J_{i+1}=\mathcal A_{i,0}\mathcal J_i$.

For the first square, let $p$ be the point function of~$\mathcal D_{i,n}$. Give $\mathcal D_{i,n+1}$, on matrices $V=(v_{ab})$ with blocks cut by $r_{n+2}=r_{n+1}+t_r$ and $r_{n+1}=r_n+t_r$, the point function
\begin{equation}\label{eq:vol-extension}
 p^+\begin{pmatrix}v_{11}&v_{12}\\v_{21}&v_{22}\end{pmatrix}=\ind_{v_{21}=0,\ v_{22}=1_{t_r}}\,\abs{R}^{-r_{n+1}t_r}\,p(-v_{11})\,,
\end{equation}
a mean over a uniformly distributed free block~$\mathbf v_{12}$. Proposition~\ref{prop:vol-exchange} applies, with $z=t_r$ and the character~$\nu_{n,\vartheta}$, whose finite unit character satisfies its hypothesis (Section~\ref{subsec:vol-arrays}). Both diagonals have the same number $q_{\mathrm{sq}}\le2r$ of negative lines by~\eqref{eq:vol-signs}, the added coordinates being positive, so $1\le r_n+t_r-q_{\mathrm{sq}}\le(n+1)2r^8$. The real types are in range as $2r^8-t_r-2>t_r$, with integrable matrix coefficients of the chosen highest weight vectors as in the proof of Lemma~\ref{lem:fc-theta-real}(2), since opposite signs are at least $r^8-t_r$ apart in half-parameters and the ranks are at most~$2r^2$. Consider the joint data $\sum_vp(v)\delta_{\mathsf Y(v)}$, with $\mathsf Y(v)$ of blocks $(v,1,0)$, and $\chi_{\mathrm{sq}}(\epsilon_0)\sum_Vp^+(V)\delta_{(\iota\mid V)}$, where $\iota$ is the inclusion matrix of~$\mathcal A_{i,n+1}$ and $\epsilon_0=(-1)^{r_nr_{n+1}}$ is the determinant of $\mathsf Y(v)$ completed by coordinate vectors. Summed against $\chi_{\mathrm{sq}}\circ\det$ over the translates $\mathsf Y\mapsto\mathsf Yg$, $g\in\GL_{r_n}(R)$, resp.\ $\mathsf X\mapsto g\mathsf X$, $g\in\GL_{r_{n+2}}(R)$, they give the pair of functions $\varphi_2$, $\varphi_1$ below with $a=r_{n+1}$, $b=r_n$ and $q=p$. By the equivariance in Proposition~\ref{prop:vol-exchange} these sums return $g_n$, resp.\ $g_{n+2}$, times the undisplaced values. The shears fixing~$\iota$, of determinant one, make~$\mathrm{ld}$ constant in the uniformly distributed free block. Hence~\eqref{eq:vol-exchange} becomes~\eqref{eq:vol-square-one} with $\alpha_{i,n}=\chi_{\mathrm{sq}}(\epsilon_0)\varkappa_{\mathrm{sq}}$.

For both squares we check the relation preceding Proposition~\ref{prop:vol-exchange} as follows. Let $a,b\ge0$, $t=t_r$, let $q$ be a function on $\mathrm{Mat}_{a\times b}(R)$, and let $q^+$ on $\mathrm{Mat}_{(a+t)\times(b+t)}(R)$ be given by~\eqref{eq:vol-extension} with blocks cut by $a+t$ and $b+t$ and with $\abs R^{-at}$ in place of $\abs R^{-r_{n+1}t_r}$, a mean over the free block. Order the coordinates of $R^{a+b+t}$ in blocks of sizes $a$, $b$, $t$, and put $\iota_a=\binom{1_a}{0}$. Then
\begin{align*}
 \varphi_2(\mathsf Y)&=\sum_{g\in\GL_b(R)}\chi_{\mathrm{sq}}(\det g)\sum_vq(v)\,\ind\Bigl[\mathsf Yg=\Bigl(\begin{smallmatrix}v\\1_b\\0\end{smallmatrix}\Bigr)\Bigr]\,,\\
 \varphi_1(\mathsf X)&=\chi_{\mathrm{sq}}\bigl((-1)^{ab}\bigr)\sum_{g\in\GL_{a+t}(R)}\chi_{\mathrm{sq}}(\det g)\sum_Vq^+(V)\,\ind[g\mathsf X=(\iota_a\mid V)]
\end{align*}
satisfy that relation, with $n''=b$ and $n'=a+t$. Indeed, both vanish at $(\mathsf X_{\mathsf k},\mathsf Y_{\mathsf k})$ unless the kernel of~$\mathsf X_{\mathsf k}$, spanned by the columns of~$\mathsf Y_{\mathsf k}$, is the graph $\{(c\beta,\beta,0)\}$ of some $c\in\mathrm{Mat}_{a\times b}(R)$. For~$\varphi_1$ this holds as the kernel of $(\iota_a\mid V)$ is the graph of~$-v_{11}$ when $v_{21}=0$ and $v_{22}=1_t$. Then $\mathsf Y_{\mathsf k}$ has the blocks $(cY_2,Y_2,0)$ with $Y_2$ invertible, and $\mathsf X_{\mathsf k}$ has the blocks $(X_1,-X_1c,X_3)$ with $M=(X_1\mid X_3)$ invertible. The only~$g$ contributing to $\varphi_2(\mathsf Y_{\mathsf k})$ is $Y_2^{-1}$. Those contributing to $\varphi_1(\mathsf X_{\mathsf k})$ are the $uM^{-1}$ with $u$ block unitriangular, $\abs R^{at}$ of them. So $\varphi_2(\mathsf Y_{\mathsf k})=\chi_{\mathrm{sq}}(\det Y_2)^{-1}q(c)$ and $\varphi_1(\mathsf X_{\mathsf k})=\chi_{\mathrm{sq}}((-1)^{ab}\det M)^{-1}q(c)$. As $\mathsf X_{\mathsf k}$ consists of the last rows of~$\mathsf k^{-1}$, block elimination gives $\det\mathsf k=(-1)^{ab}\det Y_2/\det M$, whence $\varphi_1(\mathsf X_{\mathsf k})=\chi_{\mathrm{sq}}(\det\mathsf k)\,\varphi_2(\mathsf Y_{\mathsf k})$.

The adjoint square has $z=0$. The conjugate of the kernel of a reverse integral, expressed through the finite Fourier transform $\hat\phi(y)=\sum_{u}\phi(u)\psi(\tr yu)$, has the multiplier~\eqref{eq:nor-split} of the same splitting characters. So this square has the character~$\nu_{n,\vartheta}$ and the vertices of the first, and Proposition~\ref{prop:vol-exchange} applies. The adjoints of the reverse integrals have the data $c_1\widehat{\bar p}$ and $c_2\widehat{\overline{p^+}}$, with $\abs{c_1}^2=\abs R^{-r_nr_{n+1}}$ and $\abs{c_2}^2=\abs R^{-r_{n+1}r_{n+2}}$, as the transform in~$l$ entries divided by $\abs R^{l/2}$ is unitary (Lemma~\ref{lem:sep-fourier}). As the free block of~\eqref{eq:vol-extension} is uniformly distributed, $\widehat{\overline{p^+}}$ vanishes off $y_{21}=0$ (Lemma~\ref{lem:dict-phase}(1)), where it equals $\widehat{\bar p}(-y_{11})\psi(\tr y_{22})$. On the path $\mathcal D_{i,n+1}^*\mathcal A_{i+1,n}$ the joint datum is $(\iota''\mid y)$, with $\iota''$ the inclusion matrix of~$\mathcal A_{i+1,n}$. The block unitriangular $u=\bigl(\begin{smallmatrix}1&s\\0&h\end{smallmatrix}\bigr)$ fixes~$\iota''$, and on $y_{21}=0$ it replaces $y_{12},y_{22}$ by $y_{12}+sy_{22},hy_{22}$. By the equivariance in Proposition~\ref{prop:vol-exchange}, the evaluation is therefore multiplied by $\chi_{\mathrm{sq}}(\det h)$ when $y_{22}$ is replaced by $hy_{22}$, and does not depend on~$y_{12}$ when $y_{22}$ is invertible. It vanishes when $y_{22}$ is singular, as some~$h$ with $hy_{22}=y_{22}$ has $\chi_{\mathrm{sq}}(\det h)\ne1$ ($\chi_{\mathrm{sq}}$ being nontrivial at each place of~$\Sigma_\vartheta$). So the sum over~$y_{22}$ is the Gauss sum $G_{t_r}(1_{t_r})$ of Lemma~\ref{lem:vol-gauss-sum} times the value at $y_{22}=1_{t_r}$, and this path is $G_{t_r}(1_{t_r})\abs R^{r_nt_r}$ times the path with the datum~$q^+$ of the check above, for $a=r_n$, $b=r_{n+1}$ and $q=\widehat{\bar p}$. On the path $\mathcal A_{i,n+1}\mathcal D_{i,n}^*$ the joint datum is $\Bigl(\begin{smallmatrix}y'\\1_{r_{n+1}}\\0\end{smallmatrix}\Bigr)$, with $y'$ the variable of~$\widehat{\bar p}$. Thus the two functions satisfy the required relation, and Proposition~\ref{prop:vol-exchange} with $z=0$, where $\Pi_{\Sigma_\vartheta}(\nu_{n,\vartheta},0)=1$, relates the two paths by a twist-independent factor. As $\abs{G_{t_r}(1_{t_r})}^2=\abs R^{t_r^2}$, $\abs{\gamma'_{i,n}}^2$ is a constant times $\abs R^{-t_r(2r_n+t_r)-r_n(r_n+t_r)+(r_n+t_r)(r_n+2t_r)}=\abs R^{t_r^2}$.

The identities~\eqref{eq:vol-chain-forms} follow by induction from the base and~\eqref{eq:vol-square-one}, \eqref{eq:vol-square-two}. The first and the invertibility of~$\mathsf S_i$ on~$\mathcal{W}$ (Lemma~\ref{lem:vol-first-arrows}) give the injectivity of every~$\Theta_{i,n}$, whence $\alpha_{i,l}$, $\gamma'_{i,l}(\vartheta)$ and~$C''_{i,l}$ are nonzero.
\end{proof}

\subsection{Separation by restriction}\label{subsec:vol-separation}

Restriction along the embedding $\mathfrak g\mapsto\mathfrak g\oplus1$ at a real translate brings forms from the base $\U(\mathcal{Y}_0\perp\langle1\rangle)$ of the second array to~$\mathcal A_0$. At a real place~$\tau$ let $a_\lambda$ and~$a_{\lambda'}$ be the normalized coefficients of the unit highest vectors of the lowest $K$-types of the rows (Section~\ref{sec:translate}) and of the contragredient of the type at $(0,0)$ of the second array. Norms are taken in a weight basis of the type of the rows (Section~\ref{subsec:tr-bessel}), extended by the unit vector of~$\langle1\rangle$ to a weight basis of the second type. Put $\beta_*=(p_0p_1)^{\lceil x\rceil/2}$ and $v_1=\vol\{\mathfrak g:\norm{\mathfrak g-1}_{\op}\le1\}$ in $\U(\mathcal{Y}_0)(F_\tau)$.

\begin{lemma}[A lower bound at a real place]\label{lem:vol-restriction-bound}
There is $\mathfrak t_\tau\in\U(\mathcal{Y}_0\perp\langle1\rangle)(F_\tau)$ with $\norm{\mathfrak t_\tau}_{\op}^2\le\beta_*$ and
\begin{equation*}
 \Bigl\lvert\int_{\U(\mathcal{Y}_0)(F_\tau)}a_\lambda(\mathfrak g)\,\overline{a_{\lambda'}\bigl(\mathfrak t_\tau^{-1}(\mathfrak g\oplus1)\mathfrak t_\tau\bigr)}\,\dd\mathfrak g\Bigr\rvert\ge\beta_*^{-Cr^2}\,v_1\,.
\end{equation*}
\end{lemma}

\begin{proof}
The lowest weight~$\Lambda$ of the rows vanishes on the first $k-1$ coordinates, which are positive. On the other $m$ coordinates it consists of integers $\Lambda_0>\dots>\Lambda_{m-1}$ in $[-3u_\tau,-u_\tau]$ with signs $(-1)^i$ (proof of Proposition~\ref{prop:tr-bessel}). The same computation of $\Lambda=\lambda+\rho-2\rho_{\mathrm c}$ (proof of Lemma~\ref{lem:fc-decay}), with the parameter of the type at $(0,0)$ given in Section~\ref{subsec:vol-arrays}, shows that the weight~$\Lambda'$ of the highest vector of~$a_{\lambda'}$ vanishes on the same $k-1$ coordinates. On the other $m+1$ coordinates it consists of integers $\Lambda'_0>\dots>\Lambda'_m$ in $[u_\tau,3u_\tau]$ with signs $(-1)^l$. The entries of both Harish-Chandra parameters have absolute values at most~$3u_\tau$, and entries of opposite signs differ by at least~$2r^8$ (Lemma~\ref{lem:fc-theta-real}(2) at $j=0$, and $\mathsf p_i-\mathsf p_r=2(m-a'_i)r^8$ for $i\ge k-1$).

As $m$ is even, $\prod_l(X-\Lambda'_l)/\prod_i(X-\Lambda_i)=X-\delta-\sum_i(-1)^i\xi_i^2/(X-\Lambda_i)$ with real~$\xi_i$. So the matrix $\bigl(\begin{smallmatrix}\diag(\Lambda_i)&\xi\\ \xi^{\mathrm T}S&\delta\end{smallmatrix}\bigr)$, self-adjoint for $\diag(S,1)$ with $S=\diag((-1)^i)$, has the eigenvalues~$\Lambda'_l$, and its eigenvectors have signed squared norms of sign $(-1)^l$. Normalized, they are the images of the coordinate vectors of weights~$\Lambda'_l$ under some~$\mathfrak t_\tau$ that is the identity on the first $k-1$ coordinates, with $\norm{\mathfrak t_\tau^{\pm1}}_{\op}\le(r+1)^2(6u_\tau)^{2m+1}\le\beta_*^{1/2}$. So $\mathfrak t_\tau\Lambda'\mathfrak t_\tau^{-1}$ is zero on the first $k-1$ coordinates and equals this matrix on the remaining coordinates, and its compression to $\mathcal{Y}_0(F_\tau)$ is~$\Lambda$. For $\mathfrak g\in\U(\mathcal{Y}_0)(F_\tau)$ and $\mathfrak g'=\mathfrak t_\tau^{-1}(\mathfrak g\oplus1)\mathfrak t_\tau$ this gives $\tr(\Lambda'(\mathfrak g'-1))=\tr(\Lambda(\mathfrak g-1))$. If $\norm{\mathfrak g-1}_{\op}<1$, it also gives $\tr(\Lambda'\log\mathfrak g')=\tr(\Lambda\log\mathfrak g)$, as the logarithms are power series in $\mathfrak g-1$ and in $\mathfrak g'-1=\mathfrak t_\tau^{-1}((\mathfrak g-1)\oplus0)\mathfrak t_\tau$.

Put $T_0=(2r+1)^2\log\beta_*$, $\delta_0=10^{-14}/T_0$ and $h(\mathfrak g)=a_\lambda(\mathfrak g)\overline{a_{\lambda'}(\mathfrak g')}$. Let $\Omega$ be the set of~$\mathfrak g$ at which the entries of $\mathfrak g$ and~$\mathfrak g'$ at pairs of coordinates of opposite signs have squared moduli adding to at most~$\delta_0^2$. In Cartan coordinates (Lemma~\ref{lem:fc-decay}) these entries of~$\mathfrak g$ have squared moduli adding to $2\sum_i\sinh^2s_i\le2\prod_i\cosh^2s_i-2$, and likewise for~$\mathfrak g'$. So off~$\Omega$, Lemma~\ref{lem:tr-coefficient}(1) with $H_*=2r^8$ and $\abs{a_\lambda},\abs{a_{\lambda'}}\le1$ give
\begin{equation*}
 \abs{h(\mathfrak g)}\le\bigl(1+\delta_0^2/4\bigr)^{-r^8/2}\min\bigl(1,(2/\norm{\mathfrak g}_{\op})^{r^8}\bigr)\le e^{-110T_0}\min\bigl(1,(2/\norm{\mathfrak g}_{\op})^{r^8}\bigr)\,,
\end{equation*}
as $r^8\ge10^{32}T_0^3$ (Lemma~\ref{lem:sizes}(3),(5) and $\log b=x^{\eps}$).

On~$\Omega$ we have $\norm{\mathfrak g}_{\op}\le2$, as the blocks of~$\mathfrak g$ for the two signs satisfy $\mathfrak g_{++}^*\mathfrak g_{++}=1+\mathfrak g_{-+}^*\mathfrak g_{-+}$ and $\mathfrak g_{--}^*\mathfrak g_{--}=1+\mathfrak g_{+-}^*\mathfrak g_{+-}$. We add the identities of Lemma~\ref{lem:tr-coefficient}(2) at~$\mathfrak g$ with $w=-\Lambda$ and at~$\mathfrak g'$ with $w=\Lambda'$, whose trace terms cancel. On the coordinates after the first $k-1$, the entries of $-\Lambda$ and~$\Lambda'$ lie in $[u_\tau,3u_\tau]$. Thus the corresponding rows of $\mathfrak g-1$ and $\mathfrak g'-1$ have squared Frobenius norms adding to at most $6\delta_0^2$. Write $\mathfrak g$ in blocks $\mathfrak g_{11},\mathfrak g_{12},\mathfrak g_{21},\mathfrak g_{22}$ of sizes determined by the first $k-1$ and the last $m$ coordinates. The relations $\mathfrak g_{11}\mathfrak g_{21}^*+\mathfrak g_{12}S\mathfrak g_{22}^*=0$ and $\mathfrak g_{11}\mathfrak g_{11}^*+\mathfrak g_{12}S\mathfrak g_{12}^*=1$ give $\norm{\mathfrak g_{12}}_{\mathrm F}\le4\sqrt6\,\delta_0$ and a unitary matrix $\mathfrak u\in\U(k-1)$, the polar factor of~$\mathfrak g_{11}$, with $\norm{\mathfrak g_{11}-\mathfrak u}_{\mathrm F}\le96\delta_0^2$. Hence $\mathfrak g_1=(\mathfrak u^{-1}\oplus1)\mathfrak g$ satisfies $\norm{\mathfrak g_1-1}_{\mathrm F}\le11\delta_0$. As the upper left $(k-1)\times(k-1)$ block of~$\mathfrak g'$ is~$\mathfrak g_{11}$, the same holds for $\mathfrak g'_1=(\mathfrak u^{-1}\oplus1)\mathfrak g'=\mathfrak t_\tau^{-1}(\mathfrak g_1\oplus1)\mathfrak t_\tau$. The group $\U(k-1)$ acting on the first $k-1$ coordinates fixes the two highest vectors, which are highest weight vectors of weight~$0$ for it, so $h(\mathfrak g)=h(\mathfrak g_1)$.

By Weyl's dimension formula, $T_0$ exceeds the logarithms of the dimensions of the two lowest $K$-types, whose weights lie in $[-3u_\tau,3u_\tau]$, as $1+6u_\tau\le\beta_*$. As also $T_0\ge(r+1)^2$ and $11\delta_0<10^{-12}/T_0$, Lemma~\ref{lem:tr-coefficient}(3) applies at~$\mathfrak g_1$ and at~$\mathfrak g'_1$. Since $\tr(\Lambda\log\mathfrak g_1)=\tr(\Lambda'\log\mathfrak g'_1)$ is imaginary, the lemma shows that $h(\mathfrak g_1)$ is the product of a number within $c/10+e^{-100T_0}$ of $c=e^{-q_\mu(\mathfrak g_1-1)/4}$ and the conjugate of a number within $c'/10+e^{-100T_0}$ of $c'=e^{-q_{\mu'}(\mathfrak g'_1-1)/4}$. Here $\mu,\mu'$ are the two Harish-Chandra parameters, and $c,c'\in(0,1]$. Hence $\re h\ge\frac34cc'-3e^{-100T_0}$ on~$\Omega$. On the ball $\norm{\mathfrak g-1}_{\op}\le\beta_*^{-8}$ the same holds with $\mathfrak g_1=\mathfrak g$, since $\norm{\mathfrak g-1}_{\mathrm F}$ and $\norm{\mathfrak g'-1}_{\mathrm F}$ are at most $\sqrt{r+1}\,\beta_*^{-7}$. There $c,c'\ge e^{-1/100}$, as the entries of $\mu,\mu'$ are at most~$3u_\tau$ in absolute value, so that $\re h\ge1/2$.

For $s\ge1$ and $0<\eta\le1$ let $A_s$ be the set of~$\mathfrak g$ with $\norm{\mathfrak g}_{\op}\le s$. Points of~$A_s$ at mutual operator distances above~$\eta/s$ are centers of disjoint balls of radius $\eta/(2s)$ in $\mathrm{Mat}_r(\C)\simeq\R^{2r^2}$ inside the ball of radius $s+\eta/(2s)$. So a maximal set of such points has at most $(1+2s^2/\eta)^{2r^2}$ elements. As $\norm{\mathfrak g^{-1}}_{\op}=\norm{\mathfrak g}_{\op}$, the left translates by these points of $\{\norm{\mathfrak g-1}_{\op}\le\eta\}$ cover~$A_s$. Hence $\vol A_s\le(1+2s^2)^{2r^2}v_1$. As $A_2$ contains the set of volume~$v_1$, the ball $\norm{\mathfrak g-1}_{\op}\le\beta_*^{-8}$ has volume at least $(\beta_*^{-8}/9)^{2r^2}v_1\ge\beta_*^{-17r^2}v_1$. Summed over~$A_4$ and the shells $2^j<\norm{\mathfrak g}_{\op}\le2^{j+1}$, $j\ge2$, the bound off~$\Omega$ integrates to at most $2^{12r^2}e^{-110T_0}v_1$, and $\vol\Omega\le\vol A_2\le9^{2r^2}v_1$. As $e^{-100T_0}\le\beta_*^{-400r^2}$, we obtain
\begin{equation*}
 \re\int h\ge v_1\bigl(\beta_*^{-17r^2}/2-3\cdot9^{2r^2}e^{-100T_0}-2^{12r^2}e^{-110T_0}\bigr)\ge\beta_*^{-18r^2}v_1\,.
\end{equation*}
\end{proof}

Write $\mathfrak t=(\mathfrak t_\tau)_\tau$, and let $\mathsf K(\bar\pi_{01}^{\beta_1})$ be the subgroup of the stabilizer of the lattice $\Lambda^{\mathcal{Y}}_0\oplus\widehat\calO_E$ of $\mathcal{Y}_0\perp\langle1\rangle$ congruent to~$1$ modulo $\bar\pi_{01}^{\,\beta_1}$.

\begin{proposition}[Separation]\label{prop:vol-separation}
Let $y\in\mathcal A_0$ and let $\mathbf x$ be a Haar-distributed point of $[\U(\mathcal{Y}_0)]$. If $\E\bigl[\overline{y(\mathbf x)}\,\phi\bigl((\mathbf x\oplus1)(\mathfrak t,1)\bigr)\bigr]=0$ for every square-integrable form~$\phi$ on $\U(\mathcal{Y}_0\perp\langle1\rangle)$ of level $\mathsf K(\bar\pi_{01}^{\beta_1})$ and of the contragredient of the type of the vertex $(0,0)$ of the second array, then $y=0$.
\end{proposition}

\begin{proof}
The hypothesis says that the integrals of these products vanish (Lemma~\ref{lem:gau-quotient}(1)). Suppose $y\ne0$. By Lemma~\ref{lem:fc-convergence}(2) the form~$y$ is bounded, cuspidal and rapidly decreasing. Take $\mathfrak x_*$ with $\abs{y(\mathfrak x_*)}>\norm y_\infty/2$, and let $Y_*=\exp(x^{C_*})$, where the absolute constant~$C_*$ is so large that $Y_*\ge(8n_Fr)^{4n_Fr}\abs{\disc E}^r\,p_0p_1\,\beta_*^{Cr^4n_F}$, with $C\ge1$ as in Lemma~\ref{lem:vol-restriction-bound} (Lemma~\ref{lem:sizes}(2),(3),(5)). Then $(p_0p_1)^{\beta_1/2}\ge Y_*^{6n_Fr+2}$ (Lemma~\ref{lem:sizes}(1),(4),(5)).

We first show that $\abs{y(\mathfrak x\mathfrak u)-y(\mathfrak x)}\le\norm y_\infty/4$ for all~$\mathfrak x$ and all real points~$\mathfrak u$ with $\norm{\mathfrak u_\tau-1}_{\op}\le Y_*^{-2}$ at every~$\tau$. Let $\pi$ be the type of the rows at~$\tau$ and $v_\pi$ the unit highest vector of its lowest $K$-type, so that $a_\lambda(h)=\inner{v_\pi}{\pi(h)v_\pi}$. As $y$ is fixed by~$\mathsf E_\pi$ (Section~\ref{subsec:row-rows}), $y(\mathfrak x\mathfrak u_\tau)-y(\mathfrak x)=\deg(\pi)\int(\overline{a_\lambda(\mathfrak u_\tau^{-1}h)}-\overline{a_\lambda(h)})\,y(\mathfrak xh)\,\dd h$. Here $\abs{a_\lambda(\mathfrak u_\tau^{-1}h)-a_\lambda(h)}\le\norm{\pi(\mathfrak u_\tau)v_\pi-v_\pi}\le\norm{\dd\pi(X)v_\pi}$ for $X=\log\mathfrak u_\tau$, of Frobenius norm at most $2\sqrt r\,Y_*^{-2}$. For an orthonormal basis~$(X_j)$ of the Lie algebra for the Frobenius inner product, as the $\dd\pi(X_j)$ are skew-adjoint, $\sum_j\norm{\dd\pi(X_j)v_\pi}^2=2c_K-c_G$. Here $c_K=\abs{\Lambda+\rho_{\mathrm c}}^2-\abs{\rho_{\mathrm c}}^2$ and~$c_G$ are the eigenvalues of the Casimir elements of the maximal compact subgroup and of the group for the trace form, and $\abs{c_G}\le\abs\mu^2+\abs\rho^2$ (notation of Lemma~\ref{lem:tr-coefficient}). As the entries of $\Lambda$ and~$\mu$ have absolute values at most~$3u_\tau$ (proof of Lemma~\ref{lem:vol-restriction-bound}) and $r\le u_\tau$, this gives $\norm{\dd\pi(X)v_\pi}\le8u_\tau\sqrt r\norm X_{\mathrm F}\le16u_\tau rY_*^{-2}$. We use this bound on $\norm h_{\op}\le8$, of volume at most $129^{2r^2}v_1$, and elsewhere the bound $(4/\norm h_{\op})^{2r^8}$ for both coefficients (Lemma~\ref{lem:tr-coefficient}(1), $H_*=2r^8$). Volumes are bounded as in the proof of Lemma~\ref{lem:vol-restriction-bound}, which also gives $\abs{a_\lambda}\ge1/2$ on $\norm{\mathfrak g-1}_{\op}\le\beta_*^{-8}$. Schur orthogonality, $\int\abs{a_\lambda}^2=1/\deg(\pi)$~\cite{HarishChandra1966}, therefore gives $\deg(\pi)v_1\le4\beta_*^{17r^2}$. As $u_\tau\le2b$ (Lemma~\ref{lem:sizes}(4)), the change at~$\tau$ is at most $4\beta_*^{17r^2}(2^{15r^2}\cdot32brY_*^{-2}+2^{-r^8})\norm y_\infty\le\norm y_\infty/(4n_F)$.

Next, let $L=\mathcal{Y}_0(F)\cap\mathfrak x_{*,f}\Lambda^{\mathcal{Y}}_0$, unimodular as $\Lambda^{\mathcal{Y}}_0$ is (Definition~\ref{def:nor-levels}), with the norm $\abs\ell=(\sum_\tau\norm{\mathfrak x_{*,\tau}^{-1}\ell}^2)^{1/2}$ and its inner product~$\inner\cdot\cdot$ on $\mathcal{Y}_0\otimes_\Q\R$. Let $\lambda_1\le\dots\le\lambda_{2n_Fr}$ be the successive minima of~$L$, attained at independent vectors $\ell_1,\dots,\ell_{2n_Fr}$. The dual lattice of~$L$ for $\inner\cdot\cdot$ is $\sigma(2\mathfrak D_E^{-1}L)$ for an isometry~$\sigma$ (proof of Lemma~\ref{lem:sep-packing}(3)). So its minima are at most the~$2\lambda_i$, and as its covolume is $1/\covol(L)$, we get $\covol(L)=2^{-n_Fr}\abs{\disc E}^{r/2}$. For each~$i$, some~$\ell_a$ with $a\le i$ has a nonzero integral pairing with one of $2n_Fr+1-i$ independent dual vectors of lengths at most $2\lambda_{2n_Fr+1-i}$, so $\lambda_i\lambda_{2n_Fr+1-i}\ge1/2$. Minkowski's second theorem~\cite[Ch.~VIII]{Cassels1959} bounds $\lambda_1\cdots\lambda_{2n_Fr}$ by $2^{2n_Fr}\covol(L)$ divided by the volume of the unit ball. As the other $n_Fr-1$ pairs have products at least~$1/2$, this gives $\lambda_i\lambda_{2n_Fr+1-i}\le C_L=2^{2n_Fr}\abs{\disc E}^{r/2}(2n_Fr)^{n_Fr}$.

Put $R_*=8(2n_Fr)^2p_0p_1C_LY_*^2$ and suppose that $\lambda_1<R_*^{-2n_Fr}$. If $\lambda_{i+1}<R_*\lambda_i$ for all $i\le n_Fr$, then $\lambda_{n_Fr+1}<R_*^{n_Fr}\lambda_1<1/\sqrt2$, against $\lambda_{n_Fr}\lambda_{n_Fr+1}\ge1/2$. So the least~$k$ with $\lambda_{k+1}\ge R_*\lambda_k$ satisfies $k\le n_Fr$ and $\lambda_k<R_*^{-n_Fr-1}$. The vectors of~$L$ shorter than~$\lambda_{k+1}$ span the real span of $\ell_1,\dots,\ell_k$. Multiplication by~$\zeta_{N_1}$ and by~$\sqrt{-d}$ multiplies lengths by at most $\sqrt d<R_*$, so the rational points of this span form an $E$-subspace~$\mathcal I$. For $\ell,\ell'\in L$, the AM--GM inequality bounds the absolute value of the norm of $(\ell,\ell')\in\calO_E$ by $(\abs\ell\abs{\ell'}/n_F)^{2n_F}$. Hence $\mathcal I$ is isotropic, as $\lambda_k<1$, and $\ell_1,\dots,\ell_{2n_Fr-k}$ lie in~$\mathcal I^\perp$, as $\lambda_k\lambda_{2n_Fr-k}\le C_L\lambda_k/\lambda_{k+1}\le C_L/R_*<1$.

Let $U_{\mathcal I}$ be the unipotent radical of the stabilizer of~$\mathcal I$ in $\U(\mathcal{Y}_0)$. Its Lie algebra~$\mathfrak n$ consists of the~$X$ with $X\mathcal{Y}_0\subseteq\mathcal I^\perp$, $X\mathcal I^\perp\subseteq\mathcal I$ and $X\mathcal I=0$. The ideal $\mathfrak z\subseteq\mathfrak n$ given by $X\mathcal{Y}_0\subseteq\mathcal I$ and $X\mathcal I^\perp=0$ is central and contains $[\mathfrak n,\mathfrak n]$, so $\exp X\exp X'=\exp(X+X'+[X,X']/2)$. The $X\in\mathfrak n$ with $XL\subseteq2p_0p_1L$ have $\exp X=1+X+X^2/2\in\mathfrak x_{*,f}\mathsf K^1\mathfrak x_{*,f}^{-1}$. Among them are the $(w,\cdot)u-(u,\cdot)w$ with $w=2p_0p_1\ell_i$, $i\le k$, and $u=\ell_j$, $j\le2n_Fr-k$, of operator norms at most $4p_0p_1\lambda_k\lambda_{2n_Fr-k}$ at every~$\tau$ in the frames moved by~$\mathfrak x_*$. They span~$\mathfrak n_\R$ modulo~$\mathfrak z_\R$, as their restrictions $x\mapsto-(u,x)w$ to~$\mathcal I^\perp$ span the $E\otimes\R$-linear maps $\mathcal I^\perp_\R/\mathcal I_\R\to\mathcal I_\R$. Also among them are the $\alpha(w',\cdot)w-\bar\alpha(w,\cdot)w'$ with $w,w'\in\{\ell_1,\dots,\ell_k\}$ and $\alpha\in2p_0p_1\{1,\sqrt{-d}\}$, of norms at most $4p_0p_1\sqrt d\lambda_k^2$, which span~$\mathfrak z_\R$. A lattice spanned by~$l$ independent vectors of norms at most~$s$ has covering radius at most $ls/2$, and here $l\le(2n_Fr)^2$. So every $X\in\mathfrak n_\R$ is $X_1+X_2+X_0+[X_1,X]/2$, with $X_1$ and $X_2\in\mathfrak z$ of this kind and $\norm{X_0}_{\op}\le2(2n_Fr)^2p_0p_1(\lambda_k\lambda_{2n_Fr-k}+\sqrt d\lambda_k^2)\le Y_*^{-2}/2$ at every~$\tau$. Then $\exp X=\exp X_1\exp X_2\exp X_0$ and $\norm{\exp X_0-1}_{\op}\le Y_*^{-2}$.

As $U_{\mathcal I}(F)$ is dense in $U_{\mathcal I}(\A_{F,f})$, every $\mathfrak u\in U_{\mathcal I}(\A_F)$ is therefore $\gamma\mathfrak u_0$ with $\gamma\in U_{\mathcal I}(F)$, $\mathfrak u_{0,f}\in\mathfrak x_{*,f}\mathsf K^1\mathfrak x_{*,f}^{-1}$ and $\norm{\mathfrak x_{*,\tau}^{-1}\mathfrak u_{0,\tau}\mathfrak x_{*,\tau}-1}_{\op}\le Y_*^{-2}$ at every~$\tau$. By the bound for real translates, $y(\mathfrak u\mathfrak x_*)=y(\mathfrak u_0\mathfrak x_*)$ lies within $\norm y_\infty/4$ of $y(\mathfrak x_*)$. So the mean of $y(\mathbf u\mathfrak x_*)$ at a Haar-distributed point~$\mathbf u$ of $U_{\mathcal I}(F)\backslash U_{\mathcal I}(\A_F)$, which vanishes as $y$ is cuspidal, has modulus at least $\abs{y(\mathfrak x_*)}-\norm y_\infty/4>0$. This contradiction shows that $\lambda_1\ge R_*^{-2n_Fr}\ge Y_*^{-6n_Fr}$.

Now let~$e$ be the unit vector of~$\langle1\rangle$, $\iota(\mathfrak g)=\mathfrak g\oplus1$, $L'=L\oplus\calO_Ee$ with the norm $\abs\ell=(\sum_\tau\norm{\iota(\mathfrak x_{*,\tau})^{-1}\ell}^2)^{1/2}$, and~$c_*$ the volume of $\iota^{-1}(\mathsf K(\bar\pi_{01}^{\beta_1}))$, a subgroup of~$\mathsf K^1$. For a real point~$v$ of $\U(\mathcal{Y}_0)$ put $\mathfrak r=\iota(v)\mathfrak t$ and
\begin{equation*}
 f_v(\mathfrak h)=\ind_{\mathsf K(\bar\pi_{01}^{\beta_1})}\bigl(\iota(\mathfrak x_{*,f})^{-1}\mathfrak h_f\bigr)\prod_\tau a_{\lambda'}\bigl(\mathfrak r_\tau^{-1}\iota(\mathfrak x_{*,\tau})^{-1}\mathfrak h_\tau\bigr)\,,\qquad\phi_v(\mathfrak h)=\sum_{\gamma\in\U(\mathcal{Y}_0\perp\langle1\rangle)(F)}f_v(\gamma\mathfrak h)\,.
\end{equation*}
The series converges absolutely, by Lemma~\ref{lem:tr-coefficient}(1) and a count of lattice points as below. As $a_{\lambda'}$ is integrable and integrates to zero over conjugates of the real points of unipotent radicals~\cite{HarishChandra1966}, $\phi_v$ is cuspidal, hence bounded and square-integrable~\cite{BorelJacquet1979}. It has level $\mathsf K(\bar\pi_{01}^{\beta_1})$, and it is fixed by the projections of the contragredient of the type at $(0,0)$, as each left translate of~$a_{\lambda'}$ is. So the integral of $\overline{y(\mathfrak g)}\,\phi_v(\iota(\mathfrak g)(\mathfrak t,1))$ over $[\U(\mathcal{Y}_0)]$ vanishes. As the stabilizer of~$e$ is $\iota(\U(\mathcal{Y}_0))$, Proposition~\ref{prop:dict-unfold}(2) writes this integral as the sum, over the vectors $\xi=\gamma_\xi e$ with $\gamma_\xi\in\U(\mathcal{Y}_0\perp\langle1\rangle)(F)$, of $T_\xi(v)=\int\overline{y(\mathfrak g)}\,f_v(\gamma_\xi\iota(\mathfrak g)(\mathfrak t,1))\,\dd\mathfrak g$ over $\U(\mathcal{Y}_0)(\A_F)$, the bounds below giving absolute convergence.

For $\xi=e$ take $\gamma_e=1$. As $y$ is invariant under $\iota^{-1}(\mathsf K(\bar\pi_{01}^{\beta_1}))$, the term $T_e(v)$ is $c_*$ times the integral of $\overline{y(\mathfrak x_*\mathfrak g)}\prod_\tau a_{\lambda'}(\mathfrak t_\tau^{-1}\iota(v_\tau^{-1}\mathfrak g_\tau)\mathfrak t_\tau)$ over the real points~$\mathfrak g$. At each~$\tau$, $\deg(\pi)\int\overline{a_\lambda(h)}\,y(\mathfrak xh\mathfrak g)\,\dd h=a_\lambda(\mathfrak g)y(\mathfrak x)$, as $\mathsf E_\pi$ projects each copy of~$\pi$ onto the multiples of the highest vector of its lowest $K$-type (Section~\ref{subsec:fc-real}). Hence Fubini's theorem and the substitution $\mathfrak g\mapsto v\mathfrak g$ give
\begin{equation*}
 \int T_e(v)\prod_\tau\deg(\pi)a_\lambda(v_\tau)\,\dd v_\tau=c_*\,\overline{y(\mathfrak x_*)}\prod_\tau\overline{\int a_\lambda(\mathfrak g)\,\overline{a_{\lambda'}\bigl(\mathfrak t_\tau^{-1}\iota(\mathfrak g)\mathfrak t_\tau\bigr)}\,\dd\mathfrak g}\,,
\end{equation*}
of modulus at least $c_*\norm y_\infty\beta_*^{-Cr^2n_F}v_1^{n_F}/2$ by Lemma~\ref{lem:vol-restriction-bound}.

Let $\xi\ne e$. The finite factor of the integrand of~$T_\xi(v)$ vanishes unless $\iota(\mathfrak x_{*,f})^{-1}\xi\in e+\bar\pi_{01}^{\beta_1}(\Lambda^{\mathcal{Y}}_0\oplus\widehat\calO_E)$, that is, unless $\delta=\xi-e$ lies in $\bar\pi_{01}^{\beta_1}L'$, and its integral is at most~$c_*$. Then $\abs\delta\ge(p_0p_1)^{\beta_1/2}\min(1,\lambda_1)\ge Y_*^2$, as $\abs{\tau(\bar\pi_{01})}^2=p_0p_1$ and the nonzero vectors of~$\calO_Ee$ have length at least one. At~$\tau$, as~$\mathfrak g$ runs over $\U(\mathcal{Y}_0)(F_\tau)$, the element $\mathfrak t_\tau^{-1}\iota(v_\tau^{-1}\mathfrak x_{*,\tau}^{-1})\gamma_\xi\iota(\mathfrak g)\mathfrak t_\tau$ runs over the~$\mathfrak h$ sending $\eta=\mathfrak t_\tau^{-1}e$ to $\eta'=\mathfrak t_\tau^{-1}\iota(v_\tau^{-1}\mathfrak x_{*,\tau}^{-1})\xi$. For a vector~$z$ with $(z,z)=1$, an element of the maximal compact subgroup followed by a boost in the plane of the positive and negative parts of~$z$ sends~$e$ to~$z$ and has norm at most $\sqrt2\abs z$. So these~$\mathfrak h$ are the $\mathfrak h_1\mathfrak t_\tau^{-1}\iota(\mathfrak g)\mathfrak t_\tau$ with $\norm{\mathfrak h_1^{\pm1}}_{\op}\le2\abs\eta\abs{\eta'}$, and $\norm{\mathfrak h}_{\op}\ge\max(\abs{\eta'}/\abs\eta,\norm{\mathfrak g}_{\op}/(2\beta_*\abs\eta\abs{\eta'}))$. Lemma~\ref{lem:tr-coefficient}(1) for~$a_{\lambda'}$ ($H_*=2r^8$) and the volume bounds then bound the real integral by $2(12\beta_*\abs\eta\abs{\eta'})^{4r^2}v_1\min(1,(2\abs\eta/\abs{\eta'})^{r^8})$. Here $\abs\eta\le\beta_*^{1/2}$ and $\abs{\eta'}\le2\beta_*^{1/2}\norm{v_\tau}_{\op}\abs\delta$, and $\abs{\eta'}\ge\abs\delta/(2\sqrt{n_F}\beta_*^{1/2}\norm{v_\tau}_{\op})$ at some~$\tau$. Summing over~$\delta$ by Lemma~\ref{lem:sep-packing}(2), with $2Q=r^8-4n_Fr^2>2n_F(r+1)$, we obtain, by the choice of~$Y_*$,
\begin{equation*}
 \sum_{\xi\ne e}\abs{T_\xi(v)}\le\norm y_\infty\,c_*v_1^{n_F}\,Y_*^{-r^8/2}\prod_\tau\norm{v_\tau}_{\op}^{r^8+4r^2}\,.
\end{equation*}
We integrate the vanishing sum $\sum_\xi T_\xi(v)$ against $\prod_\tau\deg(\pi)a_\lambda(v_\tau)\,\dd v_\tau$ (Fubini's theorem). Then the modulus of the term of $\xi=e$ is at most $\norm y_\infty c_*v_1^{n_F}Y_*^{-r^8/2}\prod_\tau\int\deg(\pi)\abs{a_\lambda(h)}\norm h_{\op}^{r^8+4r^2}\,\dd h$. By Lemma~\ref{lem:tr-coefficient}(1), the volume bounds and $\deg(\pi)v_1\le4\beta_*^{17r^2}$, each factor is at most $2^{3r^8+2}\beta_*^{17r^2}$. So this bound is at most $\norm y_\infty c_*v_1^{n_F}Y_*^{-r^8/4}$, below the lower bound $c_*\norm y_\infty\beta_*^{-Cr^2n_F}v_1^{n_F}/2$. This contradiction proves $y=0$.
\end{proof}

\subsection{One scalar for the completing vectors}\label{subsec:vol-scalar}

Write $R=R^{(\beta_1)}_\vartheta$, and let $n_*=2(r+mt_r)$ and $b_*=\beta_1r^4$, which bound the ranks along the paths used and, at each real place, the numbers of boxes of their weights. Let $u_\vartheta$ be the finite idele that equals~$\alpha_E$ (Section~\ref{subsec:nor-weil}) times a local generator of the modulus $\bar\pi_{01}^{\,\beta_1}\prod_{w\in Q_\vartheta}w$ of~$R$ at the places of~$\Sigma_\vartheta$, and~$\alpha_E$ elsewhere. The norm-one finite idele $f_\vartheta=\bar u_\vartheta/u_\vartheta$ implements the change of polarization in a line coordinate (Lemma~\ref{lem:vol-flip}). For $0\le j\le m$, take the paths in the two arrays that run vertically from $(0,m)$ to $(0,j)$ and then lift horizontally to $(j,j)$. Let $\mathcal E'$ be the space of forms of the prescribed type on the definite group of $\mathbb W^1_{0,m}$ that are invariant under the subgroup $\mathsf K(\bar\pi_{01}^{\beta_1})$ of its lattice stabilizer congruent to~$1$ modulo $\bar\pi_{01}^{\,\beta_1}$. Consider a test~$\phi'$ on the definite group of $\mathbb W^0_{0,m}\simeq\mathcal{Y}_m$, an input $\phi\in\mathcal E'$, a finite combination~$\mathsf L$ of point evaluations on tuples~$\mathsf V$ of edge matrices over~$R$ along the two paths, and a real translate~$\mathfrak g_\infty$. Define the period for these paths by
\begin{equation*}
 \mathrm{Per}^{(j)}_\vartheta(\phi',\phi;\mathsf L,\mathfrak g_\infty)=\mathsf L\Bigl(\mathsf V\mapsto\int_{[\U(\mathbb W^0_{j,j})]}(\mathsf V\phi')(\mathfrak x)\,(\mathsf V\phi)\bigl(\diag(\mathfrak x,f_\vartheta^{\,j})\,\mathfrak g_\infty\bigr)\,\dd\mathfrak x\Bigr)\,,
\end{equation*}
where $\mathsf V\phi'$ and $\mathsf V\phi$ are the images along the paths with the edge matrices of~$\mathsf V$ (Definition~\ref{def:vol-arrays}(b)). For an edge~$e$, let $\chi_e$ be the finite unit character at~$\Sigma_\vartheta$ of the character of~$e$, as $\chi_{\mathrm{sq}}$ is that of~$\nu_{\mathrm{sq}}$. Let $\mathfrak L_j$ consist of the combinations~$\mathsf L$ with at most $\abs R^{n_*^2(4m+2m^2)}$ terms and roots of unity as coefficients, subject to two further conditions. Every tuple with a nonzero coefficient must have split injective matrices on the twisted edges. The coefficients must satisfy the following transformation law. Consider changes of basis~$\mathsf k$ at the vertices that lie in the levels at the two vertices $(0,m)$ and, for each~$a$, are related by $\mathsf k\mapsto\diag(\mathsf k,1)$ at the two vertices $(a,a)$. Let $\mathsf k_{\mathrm{in}}$ and~$\mathsf k_{\mathrm{out}}$ be the changes at the start and at the end of an edge~$e$. The law requires that the tuple with the matrices $\mathsf k_{\mathrm{out}}^{-1}\mathsf V_e\mathsf k_{\mathrm{in}}$ have the coefficient of~$\mathsf V$ times $\prod_e\chi_e(\det\mathsf k_{\mathrm{out}})^{-1}\chi_e(\det\mathsf k_{\mathrm{in}})$. By~\eqref{eq:nor-split} the point evaluation at~$\mathsf V$ changes by the inverse factor, so each term is constant along the orbits.

For $j=m$ both arguments are definite. The definite images at $(m,m)$ are horizontal lifts of the duals of the vertical lifts of the base types. They admit one line of invariant pairings. Indeed, along a horizontal path the target constituent is the dual Schur module twisted by $\det^{\lceil n_{\mathrm s}/2\rceil-w}$, where $n_{\mathrm s}$ is the dimension of the source and $-w$ the weight of~$\mu^0_{i+1}$ (Lemma~\ref{lem:fc-schur-pairing}(1)). By Lemma~\ref{lem:fc-theta-real}(1), the moves of the old entries canceling as $m$ is even, minus twice the Harish-Chandra parameter of the first array at $(m,m)$ consists of the entries $2\mathsf p_i$, $i<r$, with strings of length~$t_r$ centered at $\pm2w_l(\tau)$ for $1\le l\le m$. Twice the Harish-Chandra parameter of the second array at $(m,m)$ consists of the entries $-2\mathsf p_i-1$, $i\le r$, with strings of lengths $t_r-1$ and $t_r+1$ centered at $2w_l(\tau)$ and $-2w_l(\tau)$ for $1\le l\le m$. As $2r^8>t_r+1$, the two lists alternate strictly, beginning and ending with the second (inside each cluster and in the central strings, the further entries $2w_l(\tau)-2r^8-1$ and $2r^8-2w_l(\tau)$ separating the clusters). After the Weyl shifts this is the interlacing of Lemma~\ref{inp:nor-gl}(1), and the branching rule~\cite[\S25.3]{FultonHarris1991} gives the line. All entries of these lists have absolute value at most $2w_m(\tau)+2r^8+1\le3b$ (Lemma~\ref{lem:sizes}(4),(6)).

Fix a real place~$\tau$ and put $n=\dim\mathbb W^0_{m,m}$. As in Section~\ref{subsec:row-tower}, we realize the two types at~$\tau$ as $V_\kappa\otimes{\det}^{e_1}$ and $V_{\kappa'}\otimes{\det}^{e_2}$, on the polynomials in an $n\times n$ matrix~$X$ and an $(n+1)\times(n+1)$ matrix~$X'$ of variables, with $\kappa_n=\kappa'_{n+1}=0$. Adding $s$ columns of height~$n$ to~$\kappa$ and $-s$ to~$e_1$ would multiply the standard monomials and~$v^+$ by $(\det X)^s$, so the lattice~\eqref{eq:row-lattice} and the invariant norm do not depend on this choice. The highest weights have entries of absolute value at most $3b/2+n_*/2\le2b$, so $\abs{e_1},\abs{e_2}\le2b$ and $\abs\kappa,\abs{\kappa'}\le4bn_*\le b_*$ (Lemma~\ref{lem:sizes}(3),(4),(6)). Put $c=-e_1-e_2$ and $\lambda_i=c-\kappa_{n+1-i}$ for $i\le n$. Then $\lambda$ is the highest weight of the dual of the first type twisted by ${\det}^{-e_2}$, and the interlacing says $\kappa'_i\ge\lambda_i\ge\kappa'_{i+1}$. Let $\underline X'$ be the first $n$ rows of~$X'$ and $x'$ its last row, and let the subscript ${\le}q$ select the first $q$ columns of a matrix. The polynomial
\begin{equation*}
 F_\tau=(X'_{n+1,1})^{\kappa'_1-\lambda_1}\prod_{p=1}^{n}\det\bigl(X_{\le n-p}\ \ \underline X'_{\le p}\bigr)^{\lambda_p-\kappa'_{p+1}}\prod_{p=2}^{n}\det\begin{pmatrix}X_{\le n+1-p}&\underline X'_{\le p}\\0&x'_{\le p}\end{pmatrix}^{\kappa'_p-\lambda_p}
\end{equation*}
has nonnegative exponents by the interlacing, and it is nonzero, as each factor is. Laplace expansion along the columns from~$X$ writes the $n\times n$, respectively $(n+1)\times(n+1)$, determinant of index~$p$ as an integral combination of products of a flag minor of~$X$ of height $n-p$, respectively $n+1-p$, and a flag minor of~$X'$ of height~$p$. Counting the factors of each height, $F_\tau$ is an integral polynomial of $V_\kappa\otimes V_{\kappa'}$. Under $(X,X')\mapsto(gX,\diag(g,1)X')$, $g\in\GL_n(\C)$, each determinant is multiplied by~$\det g$, the entry $X'_{n+1,1}$ is fixed, and the exponents of the determinants add up to $\lambda_1=c$. As $\U(n)$ acts on $V_\kappa\otimes V_{\kappa'}$ through $X\mapsto k^{\mathrm T}X$, $X'\mapsto\diag(k^{\mathrm T},1)X'$ and the character ${\det}^{e_1+e_2}$, $F_\tau$ is invariant. Let $F=\bigotimes_\tau F_\tau$ and $B(v,w)=\inner{F}{v\otimes w}$ for the invariant inner products, so that $B\ne0$ is an invariant pairing. For the lexicographic order of monomials with the variables of~$X$ before those of~$X'$, the products $Q_a(X)Q'_b(X')$ of standard monomials have distinct leading monomials with coefficient one (Lemma~\ref{inp:nor-gl}(2)). Removing the term of the largest leading monomial at each step, we find $F_\tau=\sum_{a,b}\beta_{ab}Q_aQ'_b$ with integers~$\beta_{ab}$. So $B(v,w)$ is an integral combination of products of a coordinate of~$v$ and a coordinate of~$w$ in the bases of the lattices~\eqref{eq:row-lattice}, and it is integral at every $(\ell,\iota)$ at which $v$ and~$w$ have integral coordinates. As $F_\tau$ has degree $\abs{\kappa'}-\abs\lambda$ in~$x'$, moving~$w$ by $\diag(1,t)$ at~$\tau$, $\abs t=1$, multiplies $B(v,w)$ by~$t^{h_\tau}$, where $h_\tau=e_2+\abs{\kappa'}-\abs\lambda$ satisfies $\abs{h_\tau}\le b_*+\lceil20b\rceil$. Finally, the $j$-th column of~$X$ enters $\kappa_j$ factors of~$F_\tau$ and that of~$X'$ enters~$\kappa'_j$. By Hadamard's inequality, $\abs{F_\tau(X,X')}$ is at most the product over~$j$ of the norms of these columns raised to the powers $\kappa_j$ and~$\kappa'_j$. For a standard Gaussian vector~$z$ of~$\C^l$ and $i\ge0$, \eqref{eq:gau-monomials} gives $\E\abs z^{2i}=l(l+1)\cdots(l+i-1)$. For independent standard Gaussian matrices $Z$ and~$Z'$, the normalization of Section~\ref{subsec:row-tower} thus gives $\norm{F_\tau}^2\le\E\abs{F_\tau(Z,Z')}^2\le(n_*+b_*)^{2b_*}$. By the Cauchy--Schwarz inequality, $\abs{B(v,w)}\le(n_*+b_*)^{n_Fb_*}\norm v\norm w$ for the invariant norms.

Let $\mathrm{Per}_\vartheta(\phi',\phi;\mathsf L)$ be the normalized class sum on $(m,m)$ of the two definite images paired by~$B$, the second evaluated at $\diag(\mathfrak x,f_\vartheta^{\,m})$ as in the period~$\mathrm{Per}^{(m)}_\vartheta$. It is a finite sum by~\eqref{eq:row-class-sum}.

\begin{lemma}[Definite periods]\label{lem:vol-definite-periods}
\begin{enumerate}
\item There is an integer $N_*\ge1$ with $\log N_*\le x^{O(1)}b^2$, independent of $\vartheta$, $\mathsf L$, $\phi'$ and~$\phi$, such that $N_*\mathrm{Per}_\vartheta(\phi',\phi;\mathsf L)$ is integral at every $(\ell,\iota)$ with $\ell\nmid q_\vartheta$ whenever $\phi'$ and~$\phi$ have integral coordinates there.
\item If the values of $\sigma\phi'$ and $\sigma\phi$ have squared invariant norms at most $M_1$ and~$M_2$ at every point, then $\abs{\sigma\,\mathrm{Per}_1(\phi',\phi;\mathsf L)}\le e^{x^{O(1)}b^2}\sqrt{M_1M_2}$ for every $\sigma\in\Aut\C$.
\item The space $\mathcal E'$ is spanned by forms with integral coordinates whose values have squared invariant norm at most $e^{x^{O(1)}b}$ at every point, after any $\sigma\in\Aut\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
Class stabilizers are trivial (Lemma~\ref{lem:prj-stabilizers}(1)), so the joint mean at a Haar-distributed point is one class sum~\eqref{eq:row-class-sum}. Part~(2): the Schur derivatives are Gaussian moments $\E[H(Z)\mathsf P(\overline Z)]$ (Lemma~\ref{lem:gau-reproducing}), bounded by~\eqref{eq:gau-factorials}, and Lemmas~\ref{lem:siz-classes} and~\ref{lem:siz-vacuum} bound the number of classes and the vacuum vectors. The bound for~$B$ above holds for the conjugated values, as the~$\beta_{ab}$ are integers. Part~(1) follows from the integrality statement of Lemma~\ref{lem:gen-integral-scalar}(a), which holds for definite pairs of all dimensions and every depth $b_{\rm dep}\ge1$, here with $b_{\rm dep}=\beta_1$. Our vacuum vectors and Schur derivatives differ from those of that lemma by powers of the algebraic integer~$\bar\pi_{01}$ (Lemma~\ref{lem:fc-schur-pairing}(2)). The pairing~$B$ is integral. The denominators of $f_\vartheta^{\pm m}$ divide $(q_\vartheta(p_0p_1)^{\beta_1}N_1)^m$. Above~$\ell$ they are those of $\varepsilon^{\pm1}$ for $\varepsilon=(\bar u/u)^m$, where $u\in E^\times$ has the orders of~$u_\vartheta$ at the places above~$\ell$. The rational point $\diag(1,\varepsilon)$ moves $\diag(\mathfrak x,f_\vartheta^{\,m})$ to a point integral above~$\ell$ and multiplies the pairing by $\prod_\tau\tau(\bar\varepsilon)^{h_\tau}$, with $\abs{h_\tau}\le b_*+\lceil20b\rceil$. Part~(3) follows from Zariski density of the vectors $\varrho(U_{\mathfrak x})v$ ($U_{\mathfrak x}$ trace-dual bases, $v$ flag evaluations at roots of unity) by Lemma~\ref{lem:gen-integral-scalar}(c).
\end{proof}

For a nowhere vanishing function~$\tilde c$ on~$\mathfrak X_m$ and a real number~$A_1$, let $\mathcal A_0(\tilde c)$ be the set of the $y\in\mathcal A_0$ with two properties. First, for every $\vartheta\in\mathfrak X_m$ the vector $(\tilde c(\vartheta)/\tilde c(1))\,\Theta_\vartheta y$ is integral at every $(\ell,\iota)$ with $\ell\nmid q_\vartheta$. Second, for every $\sigma\in\Aut\C$ every value of $\sigma\Theta_1y$ has squared invariant norm at most $e^{A_1}$, the norm of a conjugated value being taken as in~\eqref{eq:row-sigma}.

\begin{lemma}[Spanning]\label{lem:vol-spanning}
Let $A_1\ge x^Cb^2$, with $C$ large enough for Lemma~\ref{lem:vol-definite-periods}. Let $\mathrm{res}\colon\mathcal E'\to\mathcal A_0$ be a surjective linear map, $\beta_0\in\C$ a number and~$\tilde c$ a nowhere vanishing function on~$\mathfrak X_m$. Suppose that, for every $\vartheta\in\mathfrak X_m$, every $\phi\in\mathcal E'$ and every test~$\phi'$ of level~$\mathsf J_m$ (Section~\ref{subsec:row-theta}) supported on one class, with $\mathsf L=\mathsf L_\vartheta\in\mathfrak L_m$,
\begin{equation}\label{eq:vol-common-scalar}
 [\mathsf K^{\mathcal{Y}}_m:\mathsf J_m]\int\phi'(\mathfrak x)\,(\Theta_\vartheta\,\mathrm{res}\,\phi)(\mathfrak x)\,\dd\mathfrak x=\frac{\beta_0}{\tilde c(\vartheta)}\,\mathrm{Per}_\vartheta(\phi',\phi;\mathsf L_\vartheta)\,.
\end{equation}
Then $\mathcal A_0(\tilde c)$ spans~$\mathcal A_0$.
\end{lemma}

\begin{proof}
If $\beta_0=0$, then $\Theta_\vartheta=0$ on~$\mathcal A_0$ for every $\vartheta\in\mathfrak X_m$, $\vartheta=1$ included, so $\mathcal A_0(\tilde c)=\mathcal A_0$. Otherwise, let~$\phi'$ be supported on the class of~$\mathfrak x$ with dual value~$v$. Schur orthogonality at a Haar-distributed point of the compact real group (Lemma~\ref{lem:gau-uniform}(3)) makes the left-hand side of~\eqref{eq:vol-common-scalar} equal to $v^{\mathrm T}U\,(\Theta_\vartheta\,\mathrm{res}\,\phi)(\mathfrak x)/d_{\mathrm W}$, where $U$ is the integral complementary-minor pairing and $d_{\mathrm W}$ the dimension of the type. Lemma~\ref{lem:sep-fock} gives an integral~$U'$ with $U'U=c_{\mathrm{hook}}\,1$, where $c_{\mathrm{hook}}$ is the product of the Gaussian second moments $\E\abs{P_0(Z)}^2$ of the unit highest coefficients. Let $\mathrm{st}(\kappa)$ be the number of standard tableaux of shape~$\kappa$. By the expansion $e^{\tr(Y^*X)}=\sum_\kappa\mathrm{st}(\kappa)\tr\varrho_\kappa(Y^*X)/\abs\kappa!$ of the Fock reproducing kernel~\cite{FultonHarris1991}, these moments are $\abs\kappa!/\mathrm{st}(\kappa)\le\abs\kappa!$, so that $\log c_{\mathrm{hook}}\le n_Fb_*\log(2b_*)$. With the rows of~$U'$ as~$v^{\mathrm T}$, Lemma~\ref{lem:vol-definite-periods} puts $\tilde c(1)N_*c_{\mathrm{hook}}\,\mathrm{res}\,\phi/(\beta_0d_{\mathrm W})$ in $\mathcal A_0(\tilde c)$ for every~$\phi$ of its spanning set, as $(c_{\mathrm{hook}}N_*)^2e^{x^{O(1)}b^2}\le e^{A_1}$. These vectors span, $\mathrm{res}$ being onto.
\end{proof}

We consider Hermitian spaces~$\mathcal S$ over~$E$ of rank~$n$ with a diagonal form of entries~$\pm1$ and the standard lattice. For a sign~$s$, let $L_{\pm s}$ be the line~$E$ with the form $\pm s\,\bar vv'$ and the lattice~$\calO_E$. For two such spaces, $\theta_{\mathcal S_1,\mathcal S_2}[c_1,c_2;D,\mathsf P]$ denotes the kernel~\eqref{eq:row-theta} of the pair $(\mathcal S_1,\mathcal S_2)$ with the following data. The characters $c_1,c_2$ are attached to the two spaces as in~\eqref{eq:row-splitting}. At the places of~$\Sigma_\vartheta$ the finite datum is~$D$, a function of the residue class modulo~$R$ of the integral matrices in the model on $\Hom(\mathcal S_{1,w},\mathcal S_{2,w})$. At the other finite places it is the vacuum vector, and at the real places the Fock polynomial~$\mathsf P$.

\begin{lemma}[Flip of a line]\label{lem:vol-flip}
Let $\nu,\nu'$ be characters of $\U(1)(F)\backslash\U(1)(\A_F)$ and $\zeta$ a norm-one finite idele. There are a character~$\psi$ of $(R,+)$ whose kernel contains no nonzero ideal and $c\in\C^\times$, with $\abs c^2\abs R^{n}$ independent of the twist, such that for all functions~$D$ on $\mathrm{Mat}_{n\times1}(R)$, all polynomials~$\mathsf P$ and all $\mathfrak h\in\U(\mathcal S)(\A_F)$
\begin{equation}\label{eq:vol-flip}
 \theta_{L_{-s},\mathcal S}[1,\nu;D,\mathsf P](\zeta,\mathfrak h)=c\,\theta_{\mathcal S,L_s}\bigl[\nu',\upsilon_{\U(1)};\hat D,\mathsf P^\flat\bigr](\mathfrak h,\zeta f_\vartheta)\,,\qquad\hat D(\eta)=\sum_{\xi}D(\xi)\,\psi(\eta\xi)\,,
\end{equation}
for $\eta\in\mathrm{Mat}_{1\times n}(R)$, where $\mathsf P^\flat$ is obtained from~$\mathsf P$ by replacing the Fock variable of each matrix entry by that of the transposed entry times the sign of its coordinate in~$\mathcal S$.
\end{lemma}

\begin{proof}
For $A\in\Hom(L_{-s},\mathcal S)$ let $A^\dagger\in\Hom(\mathcal S,L_s)$ be $v\mapsto(A1,v)$. Both symplectic forms~\eqref{eq:nor-symplectic} are $s\tr_{E/F}(\jmath\,(A1,A'1))$, so this $F$-linear bijection is symplectic. As $\zeta\bar{\zeta}=1$, it carries the action $A\mapsto\mathfrak hA\zeta^{-1}$ of $(\zeta,\mathfrak h)$ to the action $A^\dagger\mapsto\zeta A^\dagger\mathfrak h^{-1}$ of $(\mathfrak h,\zeta)$. So both sides are winding sums of one Weil representation in two models. The winding sum of a Schwartz function in one model is that of its image in the other under the partial Fourier transform that changes the polarization, with the dual measures of Definition~\ref{def:nor-levels}(2). These measures are Weil's normalization, for which this is Poisson summation~\cite{Weil1964}. We compute the image place by place. Let $w\in\Sigma_\vartheta$. The idele~$\alpha_E$ is a unit at~$w$, because $p_0$, $p_1$ and the places of~$Q_\vartheta$ are prime to~$N_1$ (Definition~\ref{def:row-twist}). The Hermitian form pairs the components at $w$ and~$\bar w$. Hence $\dagger$ carries the model on the columns $\Hom(L_{-s,w},\mathcal S_w)$ to the polarization complementary to the rows $\Hom(\mathcal S_w,L_{s,w})$, and the image is the Fourier transform from columns to rows for the pairing $\psi_{E,w}(-s\jmath\,\eta\xi)$, the signs of the coordinates canceling. This transform carries a function of the residue class of an integral column to a function on the dual lattice that is constant on the classes of its dilate by the modulus. The dilation of the row by the component of~$f_\vartheta$ at~$w$, which is the action of the line point~$f_\vartheta$ by~\eqref{eq:nor-split}, brings this function to the integral rows, up to a unit that is absorbed in~$\psi$. This gives~$\hat D$ for a character~$\psi$ induced by $\psi_{E,w}$, whose kernel contains no nonzero ideal as $\jmath\alpha_E\bar\alpha_E$ generates the inverse different~\eqref{eq:nor-alpha} and $u_\vartheta/\alpha_E$ the modulus. At the other finite places $\dagger$ carries the self-dual lattice $\alpha_E\Hom(\calO_E,\Lambda)$, $\Lambda$ the lattice of~$\mathcal S$, to $\bar\alpha_E\Hom(\Lambda,\calO_E)$, which is the self-dual lattice $\alpha_E\Hom(\Lambda,\calO_E)$ moved by the line point $\bar\alpha_E/\alpha_E$. The vacuum vector, the common eigenvector of the translations by a self-dual lattice, follows, which gives the remaining factor of~$f_\vartheta$. At the real places $\dagger$ sends the coordinate~$\lambda$ of a matrix entry to $\epsilon\bar\lambda$ on the transposed entry, $\epsilon$ the sign of its coordinate in~$\mathcal S$. The two matrix entries have opposite signs, so one Fock variable is a conjugated coordinate and the other a coordinate (Section~\ref{subsec:fc-real}), the Fock variable of the transposed entry is $\epsilon$ times that of the original entry, and $\mathsf P$ goes to~$\mathsf P^\flat$.

By~\eqref{eq:nor-split} and Lemma~\ref{lem:row-splitting}, $\U(\mathcal S)$ acts on both sides through $\upsilon^{-1}\circ\det$. On the left it acts as target group, through the splitting character~$\upsilon^{-1}$ of the line with the trivial character. On the right it acts as source group, through the inverse of the splitting character $\upsilon^{-1}\upsilon^2=\upsilon$ of the line with~$\upsilon_{\U(1)}$. The characters attached to~$\mathcal S$ act only through the fixed line point, so replacing the character $\nu^{-1}\upsilon_{\U(1)}^{\,n}$ that the transform attaches to~$\mathcal S$ by~$\nu'$ multiplies the right-hand side by a number of modulus one. Finally, all the maps used are unitary except the passage from~$D$ to~$\hat D$ on the residue classes. Let $\mathbf x,\mathbf x'$ be independent and uniformly distributed on $\mathrm{Mat}_{n\times1}(R)$, and~$\mathbf y$ an independent uniformly distributed row. Lemma~\ref{lem:sep-fourier} gives $\E[\psi(\mathbf y(\mathbf x-\mathbf x'))\mid\mathbf x,\mathbf x']=\ind\{\mathbf x=\mathbf x'\}$, so $\abs R^{-n/2}\hat D$ has the norm of~$D$ for the counting measures. Hence $\abs c^2\abs R^n$ is the product over the finite places of the ratios of the squared norms in the two models of the indicators of the residue classes at~$\Sigma_\vartheta$ and of the vacuum vectors elsewhere. A place $w\in Q_\vartheta$ lies over no prime dividing~$N_1$, hence not over~$2$ (Definition~\ref{def:row-twist}, \eqref{eq:dat-conductor}). There the vacuum vector of the twist~$1$ is the indicator of the integral matrices, so for every twist the ratio at~$w$ is that of their volumes. Therefore $\abs c^2\abs R^n$ does not depend on the twist.
\end{proof}

The real types of the arrays are in the range of Lemma~\ref{lem:fc-theta-real}(1). At a real place~$\tau$, let $\pi^\kappa_{0,n}$ be the dual of the type at $(0,n)$ of the array~$\kappa$ that the vertical lifts give from $(0,0)$ (Section~\ref{subsec:vol-arrays}), and $\pi^\kappa_{i,n}$ its image under the horizontal lifts. In the periods, the forms at $(i,n)$ have the type~$\pi^\kappa_{i,n}$. The horizontal edge $(i,n)\to(i+1,n)$ lifts~$\pi^\kappa_{i,n}$, and the vertical edge $(i,n)\to(i,n+1)$ lifts its dual, so that the transpose carries $\pi^\kappa_{i,n+1}$ to~$\pi^\kappa_{i,n}$. By~\eqref{eq:row-splitting} and~\eqref{eq:row-mu}, the character $\mu^0_l\upsilon_{\U(1)}^{e}$ times a power of~$\vartheta$ gives a space of dimension~$n_{\mathrm s}$ the splitting exponent $2e-n_{\mathrm s}-2w_l(\tau)$. Put $\epsilon=(i+n)\bmod2$. The ranks of the first array have the parity of $1+i+n$. So on its horizontal edges the source and target exponents are $1-\epsilon-2w_{i+1}(\tau)$ and $\epsilon-2w_{i+1}(\tau)$, and on its vertical edges $\epsilon-1-2w_{n+1}(\tau)$ and $-\epsilon-2w_{n+1}(\tau)$. On the second array all ranks are even, and both exponents are $-2w_{i+1}(\tau)$, respectively $-2w_{n+1}(\tau)$. By Lemma~\ref{lem:fc-theta-real}(1), a lift shifts the entries of twice the Harish-Chandra parameter by the source exponent minus the target exponent and adds the string of length the rank increment centered at the source exponent. Starting from Lemma~\ref{lem:fc-theta-real}(2) and the base type of the second array, induction along the edges gives the following description of twice the Harish-Chandra parameter of~$\pi^\kappa_{i,n}$. For $\kappa=0$ this list consists of the entries $\epsilon-2\mathsf p_l$, $l<r$, and of strings of length~$t_r$ centered at $\epsilon+2w_{l'}(\tau)$, $1\le l'\le n$, and at $\epsilon-2w_{l''}(\tau)$, $1\le l''\le i$. For $\kappa=1$ it consists of the entries $-1-2\mathsf p_l$, $l\le r$, and of strings of lengths $t_r-1$ and $t_r+1$ centered at $2w_{l'}(\tau)$ and $-2w_{l''}(\tau)$. The entry of index~$l$ has the sign $\sgn_0(n,\mathsf a(l))$, and the strings have positive signs. Each step satisfies the hypotheses of Lemma~\ref{lem:fc-theta-real}(1). On a horizontal edge let $\lambda$ be the Harish-Chandra parameter of~$\pi^\kappa_{i,n}$ and $\mathsf a'$ the target exponent. The entries of $2\lambda-\mathsf a'$ are those of~$2\lambda$ plus $2w_{i+1}(\tau)-\epsilon$, respectively $2w_{i+1}(\tau)$. As $\abs{2\mathsf p_l}\le k$ for $l<k-1$, $\mathsf p_l<0$ for $l\ge k-1$, $w_1(\tau)\ge3r^8$ by~\eqref{eq:dat-order} and $w_{i+1}(\tau)-w_{l''}(\tau)\ge2r^8$, they are at least $4r^8-t_r>t_r+1$. So every sign is kept, and the signature rule holds, as the base signs of the two vertices agree. On a vertical edge take $\lambda$ to be the Harish-Chandra parameter of the dual of~$\pi^\kappa_{i,n}$ and $\mathsf a'$ the target exponent there. The entries of $2\lambda-\mathsf a'$ are those of~$2\lambda$ plus $2w_{n+1}(\tau)+\epsilon$, respectively $2w_{n+1}(\tau)$. At an index $l\ge k-1$, where $\mathsf p_l=r^8-w_{\mathsf a(l)+1}(\tau)$, this is $2r^8(1+2(n-\mathsf a(l)))+\kappa$, of absolute value at least $2r^8-1>t_r$, and the other entries of $2\lambda-\mathsf a'$ are at least $4r^8-t_r$. So the sign changes exactly at the indices with $\mathsf a(l)>n$, which turns $\sgn_0(n,\cdot)$ into $\sgn_0(n+1,\cdot)$, and the lift is the dual of~$\pi^\kappa_{i,n+1}$. Finally, entries of opposite signs are at least $4r^8$ apart, so the matrix coefficients of the chosen highest weight vectors are integrable as in the proof of Lemma~\ref{lem:fc-theta-real}(2), the ranks being at most $n_*\le2r^2$.

Let $\mathcal S\to\mathcal T$ be an edge of the arrays, with its characters, real types and prescribed real data. Let $\mathcal T'\to\mathcal S'$ be an edge of the arrays, with its characters, real types and prescribed real data. Let $\mathsf P$ be a polynomial in the Fock variables of $\Hom(\mathcal S,\mathcal T)$. Let $\Psi$ be a finite datum on the first edge. For $y$ and an argument~$\mathfrak h$ of $\U(\mathcal T)(\A_F)$, the theta lift along the first edge is
\begin{equation*}
 (\mathsf A_{\mathsf P,\Psi}y)(\mathfrak h)=\int_{[\U(\mathcal S)]}y(\mathfrak x)\,\theta_{\mathcal S,\mathcal T}[\mathsf P,\Psi](\mathfrak x,\mathfrak h)\,\dd\mathfrak x\,.
\end{equation*}
Let $\mathsf P'$ be a polynomial in the Fock variables of $\Hom(\mathcal T',\mathcal S')$. Let $\Psi'$ be a finite datum on the second edge. For $y'$ and an argument~$\mathfrak h'$ of $\U(\mathcal T')(\A_F)$, the transposed theta lift along the second edge is
\begin{equation*}
 (\mathsf D_{\mathsf P',\Psi'}y')(\mathfrak h')=\int_{[\U(\mathcal S')]}y'(\mathfrak x')\,\theta_{\mathcal T',\mathcal S'}[\mathsf P',\Psi'](\mathfrak h',\mathfrak x')\,\dd\mathfrak x'\,.
\end{equation*}
Omitting~$\mathsf P$ or~$\mathsf P'$ means that the prescribed real datum is used.

Let $\mathfrak j\colon\U(\mathcal S)(\A_F)\to\U(\mathcal T')(\A_F)$ be a continuous map. Let $\mathfrak j'\colon\U(\mathcal S')(\A_F)\to\U(\mathcal T)(\A_F)$ be a continuous map. For every $\gamma\in\U(\mathcal S)(F)$ and every $\mathfrak x\in\U(\mathcal S)(\A_F)$, suppose that
\begin{equation*}
 \mathfrak j(\gamma\mathfrak x)\in\U(\mathcal T')(F)\,\mathfrak j(\mathfrak x)\,.
\end{equation*}
Suppose also that there is $C>0$ such that for every~$\mathfrak x$,
\begin{equation*}
 \mathrm{ht}(\mathfrak j(\mathfrak x))\le C\,\mathrm{ht}(\mathfrak x)^C\,.
\end{equation*}
The heights are those of Lemma~\ref{lem:fc-convergence}(1). For every $\gamma'\in\U(\mathcal S')(F)$ and every $\mathfrak x'\in\U(\mathcal S')(\A_F)$, suppose that
\begin{equation*}
 \mathfrak j'(\gamma'\mathfrak x')\in\U(\mathcal T)(F)\,\mathfrak j'(\mathfrak x')\,.
\end{equation*}
Suppose also that there is $C'>0$ such that for every~$\mathfrak x'$,
\begin{equation*}
 \mathrm{ht}(\mathfrak j'(\mathfrak x'))\le C'\,\mathrm{ht}(\mathfrak x')^{C'}\,.
\end{equation*}

A weight on $\U(\mathcal S)(\A_F)$ or on $\U(\mathcal S')(\A_F)$ is a continuous function that is invariant under left translation by the rational points and bounded by a power of the height. Let $O$ be a set. For each $\mathsf t\in O$, let $\mathsf L_{\mathsf t}$ be a finite combination of terms~$i$ with coefficients~$\eta_{\mathsf t,i}$. Each term has forms $y_{\mathsf t,i}$ on~$\mathcal S$ and $y'_{\mathsf t,i}$ on~$\mathcal S'$ of the prescribed types. These forms are bounded and rapidly decreasing. Each term also has finite data $\Psi_{\mathsf t,i}$ and~$\Psi'_{\mathsf t,i}$ on the two edges.

Let $\mathsf W=(\mathsf W_{\mathsf t,i})$ be a family of weights on $\U(\mathcal S)(\A_F)$. Let $\mathsf W'=(\mathsf W'_{\mathsf t,i})$ be a family of weights on $\U(\mathcal S')(\A_F)$. Let $\mathfrak r$ be a real argument of $\U(\mathcal T')$. Let $\mathfrak r'$ be a real argument of $\U(\mathcal T)$. Put
\begin{align*}
 \mathrm{Per}_{\mathsf D}(\mathsf W;\mathsf t,\mathfrak r)&=\sum_i\eta_{\mathsf t,i}\int_{[\U(\mathcal S)]}\mathsf W_{\mathsf t,i}\,y_{\mathsf t,i}\,(\mathsf D_{\Psi'_{\mathsf t,i}}y'_{\mathsf t,i})(\mathfrak j(\cdot)\,\mathfrak r)\,,\\
 \mathrm{Per}_{\mathsf A}(\mathsf W';\mathsf t,\mathfrak r')&=\sum_i\eta_{\mathsf t,i}\int_{[\U(\mathcal S')]}\mathsf W'_{\mathsf t,i}\,y'_{\mathsf t,i}\,(\mathsf A_{\Psi_{\mathsf t,i}}y_{\mathsf t,i})(\mathfrak j'(\cdot)\,\mathfrak r')\,.
\end{align*}

\begin{lemma}[See-saw of periods]\label{lem:vol-seesaw}
Let $\mathsf W=(\mathsf W_{\mathsf t,i})$ be weights on $\U(\mathcal S)(\A_F)$ and $\Phi$ a function on~$O$. Suppose that every polynomial~$\mathsf P'$ of a set spanning the polynomials in the Fock variables of $\Hom(\mathcal T',\mathcal S')$ has a polynomial~$\mathsf P$ in those of $\Hom(\mathcal S,\mathcal T)$ and weights $\mathsf W'=(\mathsf W'_{\mathsf t,i})$ on $\U(\mathcal S')(\A_F)$ such that:
\begin{enumerate}
\item For all $\mathsf t,i,\mathfrak x,\mathfrak x'$, the weights and kernels satisfy
\begin{equation*}
 \mathsf W_{\mathsf t,i}(\mathfrak x)\,\theta_{\mathcal T',\mathcal S'}[\mathsf P',\Psi'_{\mathsf t,i}](\mathfrak j(\mathfrak x),\mathfrak x')=\mathsf W'_{\mathsf t,i}(\mathfrak x')\,\theta_{\mathcal S,\mathcal T}[\mathsf P,\Psi_{\mathsf t,i}](\mathfrak x,\mathfrak j'(\mathfrak x'))\,;
\end{equation*}
\item for every real argument~$\mathfrak r'$ of $\U(\mathcal T)$ there is $\beta_{\mathsf P'}(\mathfrak r')$ with $\mathrm{Per}_{\mathsf A}(\mathsf W';\mathsf t,\mathfrak r')=\beta_{\mathsf P'}(\mathfrak r')\,\Phi(\mathsf t)$ for all~$\mathsf t$.
\end{enumerate}
Then for every real argument~$\mathfrak r$ of $\U(\mathcal T')$ there is $\beta(\mathfrak r)$ with $\mathrm{Per}_{\mathsf D}(\mathsf W;\mathsf t,\mathfrak r)=\beta(\mathfrak r)\,\Phi(\mathsf t)$ for all~$\mathsf t$.
\end{lemma}

\begin{proof}
Integrated against $y_{\mathsf t,i}(\mathfrak x)\,y'_{\mathsf t,i}(\mathfrak x')$, both sides of~(1) are means at independent Haar-distributed points of one product of a weight, two forms and a winding sum, and the proof compares the two orders of integration.

At the real places let $a_\pi$ be the matrix coefficient of the chosen highest weight vector in the lowest $K$-type of~$\pi$ of the forms on~$\mathcal S$, which are fixed by the convolution~$\mathsf E$ with $\deg(\pi)\overline{a_\pi}$ (Section~\ref{subsec:fc-real}), and $\mathsf E'=\deg(\pi)\int\overline{a_\pi(\mathfrak g)}\,\omega(\mathfrak g^{-1},1)\,\dd\mathfrak g$ on the Fock space. We first show that $\mathsf A_{\varphi,\Psi}y=0$ for every Schwartz datum~$\varphi$ with $\mathsf E'\varphi=0$. As in the proof of Lemma~\ref{lem:fc-convergence}(2), $y=\mathsf Ey$ and Fubini's theorem give $(\mathsf A_{\varphi,\Psi}y)(\mathfrak h)=\int y(\mathfrak x)\deg(\pi)\allowbreak\int\overline{a_\pi(\mathfrak g)}\,\theta(\omega(\mathfrak x\mathfrak g^{-1},\mathfrak h)\varphi)\,\dd\mathfrak g\,\dd\mathfrak x$. Put $\norm{u}_\lambda^2=\sum_{l\ge0}(1+l)^{2\lambda}\,\E\abs{u_l(Z)}^2$, with $u_l$ the homogeneous part of degree~$l$ of a Fock function~$u$, $Z$ a standard Gaussian vector and $\lambda$ a large fixed integer. For this norm the winding sums are continuous with a power of the heights (Lemma~\ref{lem:fc-convergence}(1)). The real translations have norms $O((1+\norm{\mathfrak g}_{\op})^{2\lambda})$, as the Weil representation conjugates the operator $u\mapsto\sum_ll\,u_l$ into a quadratic expression in the Heisenberg operators. Also $(1+\norm{\mathfrak g}_{\op})^{2\lambda}a_\pi$ is integrable (Lemma~\ref{lem:fc-decay}, as in the proof of Lemma~\ref{lem:fc-convergence}(2)). So the inner integral is $\theta(\omega(\mathfrak x,\mathfrak h)\mathsf E'\varphi)$, with $\mathsf E'\varphi$ in the completion for $\norm\cdot_\lambda$, which embeds in the Fock space, so the inner integral vanishes. Now let $\mathsf P$ be a polynomial and $\mathsf P_0$ the prescribed one, the prescribed joint harmonic of the lowest $K$-types of~$\pi$ and~$\theta(\pi)$. By Lemma~\ref{lem:fc-theta-real}(1), the real types of the arrays being in range (before the lemma), the image of~$\mathsf E'=\mathsf E_{\pi^\vee}$ is $v\otimes\theta(\pi)$, with $v$ a fixed vector and $\theta(\pi)$ the theta lift, an irreducible unitary representation of $\U(\mathcal T)_\infty$. The polynomial $\mathsf P_0$ gives $v\otimes w_0$ with $w_0\ne0$, and $\mathsf P$ gives $v\otimes w_{\mathsf P}$ with $w_{\mathsf P}$ finite under the maximal compact subgroup~$K'$ of $\U(\mathcal T)_\infty$, as polynomials are finite under the maximal compact subgroups and $\mathsf E'$ commutes with $\U(\mathcal T)_\infty$. The $K'$-finite vectors of~$\theta(\pi)$ form an algebraically irreducible module over the Lie algebra and~$K'$~\cite{HarishChandra1953}, and the vectors $\theta(\pi)(\alpha)w_0$, for $\alpha\in C_c^\infty(\U(\mathcal T)_\infty)$ finite under~$K'$ on both sides, form a nonzero submodule, so $w_{\mathsf P}=\theta(\pi)(\alpha_{\mathsf P})w_0$ for such an~$\alpha_{\mathsf P}$, which depends only on~$\mathsf P$ and the types. Then $\varphi=\mathsf P-\int\alpha_{\mathsf P}(\mathfrak r')\,\omega(1,\mathfrak r')\mathsf P_0\,\dd\mathfrak r'$ has $\mathsf E'\varphi=0$, and as right translation of a lift by~$\mathfrak r'$ is the action of~$\mathfrak r'$ on its datum,
\begin{equation*}
 \mathsf A_{\mathsf P,\Psi}y=\int\alpha_{\mathsf P}(\mathfrak r')\,(\mathsf A_\Psi y)(\cdot\,\mathfrak r')\,\dd\mathfrak r'
\end{equation*}
for every finite datum~$\Psi$ and every form~$y$ of the prescribed type.

Let $\mathsf P'$, $\mathsf P$ and~$\mathsf W'$ be as in the hypothesis. By Lemma~\ref{lem:fc-convergence}(1) the kernels are bounded by a Schwartz seminorm of the real datum times a power of the heights. So, with the rapid decrease of the forms and the bounds on the weights and on~$\mathfrak j$, the function $\mathsf W_{\mathsf t,i}(\mathfrak x)\,y_{\mathsf t,i}(\mathfrak x)\,y'_{\mathsf t,i}(\mathfrak x')\,\allowbreak\theta_{\mathcal T',\mathcal S'}[\mathsf P',\Psi'_{\mathsf t,i}](\mathfrak j(\mathfrak x),\mathfrak x')$, which is invariant under rational points in both variables, is absolutely integrable on $[\U(\mathcal S)]\times[\U(\mathcal S')]$. Its integral is the period with the datum~$\mathsf P'$ at the real argument~$1$. By~(1), Fubini's theorem and the preceding formula for $\mathsf A_{\mathsf P,\Psi}y$, the lifted forms being bounded, it is
\begin{equation*}
 \int_{[\U(\mathcal S')]}\mathsf W'_{\mathsf t,i}y'_{\mathsf t,i}\,(\mathsf A_{\mathsf P,\Psi_{\mathsf t,i}}y_{\mathsf t,i})(\mathfrak j'(\cdot))=\int\alpha_{\mathsf P}(\mathfrak r')\int_{[\U(\mathcal S')]}\mathsf W'_{\mathsf t,i}y'_{\mathsf t,i}\,(\mathsf A_{\Psi_{\mathsf t,i}}y_{\mathsf t,i})(\mathfrak j'(\cdot)\,\mathfrak r')\,\dd\mathfrak r'\,,
\end{equation*}
and by~(2) the combination with the coefficients~$\eta_{\mathsf t,i}$ is $\bigl(\int\alpha_{\mathsf P}\beta_{\mathsf P'}\bigr)\Phi(\mathsf t)$. Here $\beta_{\mathsf P'}$ is continuous, being a combined period at a point~$\mathsf t_0$ with $\Phi(\mathsf t_0)\ne0$ divided by $\Phi(\mathsf t_0)$ (if $\Phi=0$, all these numbers vanish).

So the combined periods with the datum~$\mathsf P'$ at the real argument~$1$ are multiples of~$\Phi$ with a factor independent of~$\mathsf t$, for $\mathsf P'$ in the spanning set and hence for every polynomial. By the Schwartz-seminorm bound above they depend linearly and continuously on the real datum of the reverse integral in the Schwartz topology, the polynomials are dense in the Schwartz space~\cite[Theorem~V.13]{ReedSimon1980}, and the multiples of~$\Phi$ form a closed subspace of the functions on~$O$ for pointwise convergence. So the same holds for every Schwartz datum, in particular for the prescribed datum moved by~$\mathfrak r$, which gives $\mathrm{Per}_{\mathsf D}(\mathsf W;\mathsf t,\mathfrak r)$.
\end{proof}

\begin{proposition}[One scalar for all completing vectors]\label{prop:vol-common-scalar}
The map $\Theta_1$ is injective on~$\mathcal A_0$, and there are a surjection $\mathrm{res}\colon\mathcal E'\to\mathcal A_0$, a number~$\beta_0$ and a nowhere vanishing function~$\tilde c$ on~$\mathfrak X_m$ such that~\eqref{eq:vol-common-scalar} holds with $\mathsf L_\vartheta\in\mathfrak L_m$. For the family $(\theta_{\ell,\iota})$ of Proposition~\ref{prop:twists}, the family $\abs{\tilde c(1)/\tilde c(\theta_{\ell,\iota})}^2$ has the logarithmic height bound $m^2t_r\,x^{O(1)}$.
\end{proposition}

\begin{proof}
Take $z=0$ for the row space and $z=1$ for the forms on $\U(\mathcal{Y}_0\perp\langle1\rangle)$ against which Proposition~\ref{prop:vol-separation} tests. The base rank is $s=r+z$, the increment is $t=t_r-z$, and the first target has rank $s+t=6r>2s$. At each $w\in\Sigma_{01}$ use the full-rank inclusion modulo~$w$ for the original row lift and modulo~$w^{\beta_1}$ for the second base. At infinity use the prescribed joint harmonic. The source forms are cuspidal: convolution with the integrable discrete-series coefficient fixes its line, and its integral on every coset of a proper unipotent radical vanishes, as in Lemmas~\ref{lem:fc-convergence} and~\ref{lem:sep-cuspidal}. This also applies after negating the base signature. The extra end parameter for $z=1$ has the same separation $2r^8$ from its neighbor, and adding one to each entry of twice the Harish-Chandra parameter preserves the separation.

Apply Proposition~\ref{prop:prj-rallis} to the first lift on each orthogonal cuspidal summand at this level and real type. At a place below~$\Sigma_{01}$ the graph coefficient of the inclusion indicator is a positive constant on the principal subgroup and zero off it. Indeed, if $X$ and $Xg$ lie in the inclusion coset, their top square blocks are integral and invertible. Thus $g$ and $g^{-1}$ are integral, and reduction of the top blocks gives $g=1$ modulo the prescribed power. Conversely, this subgroup fixes the indicator and its determinant character there. The resulting operator is a positive scalar on its entire fixed space. The real factor is nonzero by the nonzero projection of the joint harmonic in Lemma~\ref{lem:fc-theta-real}(1).

At each remaining finite place the extension is unramified by Lemma~\ref{lem:tr-unramified}, the lattice is unimodular and the vector and section are spherical. With hyperspecial mass one, the spherical doubling formula writes the local integral $Z_v$ as the standard local $L$-factor divided by its spherical normalizer, at $s_0=(6r-s)/2$~\cite[\S11.6, before (11.3)]{GanQiuTakeda2014}. The factors of the inverse normalizer have the form $1-\eta q_v^{-u}$ with $\abs\eta=1$ and $u>0$ at this point. The standard local factor is the reciprocal of an Euler polynomial. Lemma~\ref{lem:gen-majorants}(b) gives absolute convergence, also in a neighborhood of $s_0$: varying the real parameter by $\delta$ changes the bound of that lemma by at most $q_w^{\abs\delta L_a}$, with $6r/4-s>0$. Clearing the Euler polynomial therefore gives a finite $Z_v\ne0$. On the hyperspecial subgroup the integrand is one. Off that subgroup its absolute value is bounded by $\abs{\Omega_v}$ since the coefficient of a unit spherical vector has modulus at most one. Hence $\sum_v\abs{Z_v-1}<\infty$ by the convergent product of $1+\int_{g\notin\mathsf K_v}\abs{\Omega_v(g)}\,\dd g$ in that lemma, and $\prod_vZ_v\ne0$. Distinct orthogonal cuspidal summands have zero cross terms in the Rallis integral. On each summand the covariance is a nonzero scalar times the identity on the prescribed level and real line, so the first covariance is injective on the full base space.

For each $z$ use vertical lifts $A_{i,n}$ at offset $i$ and position $n$, with base signs $\sgn_i(n,\mathsf a)$ of~\eqref{eq:vol-signs} on the original $r+z$ coordinates and positive signs on the added coordinates. Identify the base levels when the form is negated. Take the adjoint datum for the first reverse integral $D_{i,0}$, so that $B_i=D_{i,0}A_{i,0}$ is the injective first covariance established above up to a nonzero normalization. For the next reverse integral extend the point function by~\eqref{eq:vol-extension}, using a block of size $t$. The graph and its annihilator have opposite off-diagonal blocks; summation over the unused block cancels its averaging denominator. Proposition~\ref{prop:vol-exchange} then gives $A_{i+1,n}D_{i,n}=c_{i,n}D_{i,n+1}A_{i,n+1}$ with the positive node indices absorbed in $c_{i,n}$. Its signature condition holds in both triangles. For $\mathsf a>i$ the signs at $(i,n+1)$ and $(i+1,n)$ agree, while for $\mathsf a\le i$ they are opposite and constant in $n$, so the sums of negative indices agree across the square. At base rank $s_n=r+z+nt$ its receiving negative index is at most $2(r+1)$, and $1\le s_n+t-q_{\mathrm{sq}}\le(n+1)2r^8$. The latter is the angular weight since the two fixed characters differ by $n+1$ weight steps. Their quotient at each $w\in\Sigma_{01}$ is $\omega_w^{\pm(n+1)}\ne1$ by its order, a character trivial on the units congruent to one. The added string has length $t$, and the inherited opposite-sign entries are separated from it by at least $2r^8-(t+2)>t$, as in Lemma~\ref{lem:fc-theta-real}.

Let $T_{i,n}$ be the composite of $n$ vertical lifts from the base, with $T_{i,0}=1$. The square identity gives by induction
\begin{equation*}
 T_{i+1,n}B_i=\left(\prod_{l<n}c_{i,l}\right)D_{i,n}T_{i,n+1}\,.
\end{equation*}
If $T_{i,n+1}y=0$, the right-hand side vanishes whatever the value of the product, so injectivity at length~$n$ gives $B_i y=0$, whence $y=0$. For $z=0$ this gives injectivity of $\Theta_1$ on $\mathcal A_0$. For $z=1$ the transpose of this injective chain, under the perfect pairings of the finite-dimensional levels with their contragredients, is surjective onto the full second base. This transpose is the composite of the reverse integrals in the second array from $(0,m)$ to $(0,0)$ at the twist~$1$, defined on~$\mathcal E'$. Let $\mathrm{res}\colon\mathcal E'\to\mathcal A_0$ be this composite followed by restriction along $\mathfrak g\mapsto\mathfrak g\oplus1$ at~$\mathfrak t$ and orthogonal projection to~$\mathcal A_0$. Then $\mathrm{res}$ has the same image as restriction and projection applied to all the bottom tests. Proposition~\ref{prop:vol-separation} says that the annihilator of that image in $\mathcal A_0$ is zero, so $\mathrm{res}$ is surjective.

By Fubini's theorem the lifts of~$\Theta_\vartheta$ act on the test by their transposes. The integral on the left-hand side of~\eqref{eq:vol-common-scalar} is unchanged by the mean over a Haar-distributed element~$\mathsf k$ of the integral group at~$Q_\vartheta$ acting by $(\mathsf k,\diag(\mathsf k,1))$. It is a fixed multiple of a period~$\mathrm{Per}^{(0)}_\vartheta$ at $\mathfrak g_\infty=\mathfrak t$ with at most $\abs R^{4mn_*^2}$ terms and split injective inclusions on the twisted edges. The terminal index is $g_m=[\mathsf K^{\mathcal{Y}}_m:\mathsf J_m]=\prod_{w\in\Sigma_\vartheta}\abs{\GL_{\dim\mathcal{Y}_m}(k_w)}$: at each of these split places the level is the kernel of reduction, and any invertible residual matrix lifts since its determinant lifts to a unit. With $\mathsf K^{\mathcal{Y}}_m$ of mass one, a terminal class with stabilizer $\Gamma_c$ has mass $1/(g_m\abs{\Gamma_c})$. Retain this terminal factor on the left of~\eqref{eq:vol-common-scalar} for the subsequent conversion to class sums. At each first-array vertex of rank $l$ on the initial column, expanding the point data to the finer modulus introduces $\abs{\GL_l(R^{(\beta_1)}_\vartheta)}$ representatives, while the original level supplies $\abs{\GL_l(R^{(1)}_\vartheta)}$. By the Chinese remainder theorem both orders contain the same factor $\prod_{w\in Q_\vartheta}\abs{\GL_l(k_w)}$; their quotient depends only on the two fixed depths at $\Sigma_{01}$. On the second array both the node index and the vertical weight are those of the fixed principal congruence level at~$\Sigma_{01}$. Thus these internal comparisons contribute fixed factors.

First move the transpose of the vertical lift past the $j$ horizontal lifts in each array. For one square the kernel $\mathcal M(\mathsf X_{\mathsf k},\mathsf Y_{\mathsf k})=\chi_{\mathrm{sq}}(\det\mathsf k)/\abs{\GL_{n''}(R)}$, zero elsewhere, is $\E[\chi_{\mathrm{sq}}(\det\mathbf k)\ind\{\mathsf Y_{\mathbf k}=\mathsf Y\}\mid\mathsf X_{\mathbf k}=\mathsf X]$ for~$\mathbf k$ uniformly distributed on $\GL_{n_{\mathrm{sq}}}(R)$, since given~$\mathsf X_{\mathbf k}$ the point~$\mathsf Y_{\mathbf k}$ is uniformly distributed on a free orbit of $\GL_{n''}(R)$. The relation preceding Proposition~\ref{prop:vol-exchange} therefore gives $\sum_{\mathsf Y}\mathcal M(\mathsf X,\mathsf Y)\varphi^{\mathrm{fin}}_2(\mathsf Y)=\E[\varphi^{\mathrm{fin}}_1(\mathsf X_{\mathbf k})\mid\mathsf X_{\mathbf k}=\mathsf X]=\varphi^{\mathrm{fin}}_1(\mathsf X)$, and testing~\eqref{eq:vol-exchange} on the right orbit of~$\mathsf Y$ gives $\mathrm{dl}(\mathsf Y)=(\varkappa_{\mathrm{sq}}/\gamma_{\mathrm{sq}}(\vartheta))\sum_{\mathsf X}\mathcal M(\mathsf X,\mathsf Y)\,\mathrm{ld}(\mathsf X)$. In a sum already equivariant at the old vertex one representative per free orbit, of weight $\abs{\GL_{n''}(R)}$, leaves no denominator, a left inverse on the twisted edge persists, and each crossing adds at most two matrices. For such a representative~$\mathsf Y$ the matrices~$\mathsf X$ with $\mathcal M(\mathsf X,\mathsf Y)\ne0$ form one free orbit of $\GL_{n'}(R)$, so each crossing multiplies the number of terms by at most $\abs{\GL_{n'}(R)}\le\abs R^{n_*^2}$. The transformation law persists. Indeed, $(\mathsf u_1\mathsf X_{\mathsf k}\mathsf u_3^{-1},\mathsf u_3\mathsf Y_{\mathsf k}\mathsf u_2)=(\mathsf X_{\mathsf k'},\mathsf Y_{\mathsf k'})$ for $\mathsf k'=\mathsf u_3\mathsf k\diag(\mathsf u_2,\mathsf u_1^{-1})$. So changes of basis $\mathsf u_2$ at the old vertex, $\mathsf u_1^{-1}$ at the new one and $\mathsf u_3^{-1}$ at the other two multiply~$\mathcal M$ by $\chi_{\mathrm{sq}}(\det\mathsf u_3\det\mathsf u_2/\det\mathsf u_1)$. The two removed edges, the two added ones, and at each other vertex the removed edge ending and the added edge starting there have characters with product~$\nu_{\mathrm{sq}}^{-1}$ (opposite edges carrying equal characters). So this factor cancels the factor of the law at the old vertex (the equivariance used above) and turns the old factors into the new ones at the other three. Every square crossed has rank difference $2t_r$, a twisted and an untwisted edge on each path, and, at $(i,j)$, the character $\nu_{\mathrm{sq}}=(\mu^0_{i+1}\mu^0_{j+1}\vartheta^{l})^{-1}$ with $l=j+1$ in the first array and $l=i+1\le j$ in the second. As $(\nu_{\mathrm{sq}}^{-1}\vartheta^{-l},t_r)\in\mathcal P_{\mathrm c}$, $1\le l\le m$, $\vartheta\in\mathfrak X_m$ and the finite unit character of~$\nu_{\mathrm{sq}}$ is trivial on the units congruent to one (beginning of Section~\ref{sec:volume}), Proposition~\ref{prop:vol-exchange} applies in both arrays, with a factor $\gamma_{\mathrm{sq}}(\vartheta)$ depending on the twist. Indeed, its real types are in range by the paragraph before Lemma~\ref{lem:vol-seesaw}. By Definition~\ref{def:vol-arrays}(b) the end points have together at most $m+1$ negative lines, and $n_{\mathrm{sq}}/2\ge r+t_r$, so that $1\le n_{\mathrm{sq}}/2-q_{\mathrm{sq}}\le n_*$, which is less than the weight $w_{i+1}(\tau)+w_{j+1}(\tau)$ of~$\nu_{\mathrm{sq}}$.
At the diagonal, the spaces $\mathbb W^1_{j,j+1}$ and $\mathbb W^0_{j+1,j}$ have the even rank $n_j=r+(2j+1)t_r$ and $\lfloor(m-j)/2\rfloor$ negative lines, and $\mathbb W^1_{l,l}\simeq\mathbb W^0_{l,l}\perp L_l$ with $L_l=\langle(-1)^l\rangle$ (Section~\ref{subsec:vol-arrays}). We fix these isometries, $\iota\colon\mathbb W^1_{j,j+1}\to\mathbb W^0_{j+1,j}$ and the splittings for $l=j,j+1$, as permutations of coordinates matching the signs. They preserve the lattices (at $l=0$ by Definition~\ref{def:vol-arrays}(b)). We write $\mathfrak h^\iota=\iota\mathfrak h\iota^{-1}$, and $\xi^\iota$ for the transport of a matrix or a polynomial by~$\iota$. After the transposes have crossed, the path of the array~$\kappa$ ends with the transpose~$\mathsf D^\kappa$ from $(j,j+1)$ to $(j,j)$, for $\kappa=0,1$. For a tuple~$\mathsf V$ and a real argument~$\mathfrak g_\infty$ of $\U(\mathbb W^1_{j,j})$ the pairing to be transported is
\begin{equation*}\label{eq:vol-old-pairing}
 \mathrm P_{\mathsf V}(\Xi,\mathfrak g_\infty)=\int_{[\U(\mathbb W^0_{j,j})]}(\mathsf D^0y^0)(\mathfrak x)\,(\mathsf D^1y^1)\bigl(\diag(\mathfrak x,f_\vartheta^{\,j})\,\mathfrak g_\infty\bigr)\,\dd\mathfrak x\,,
\end{equation*}
where $\Xi=(\vartheta,\phi',\phi)$, and $y^0$ and~$y^1$ are the images of~$\phi'$ and~$\phi$ at $(j,j+1)$, all with the matrices of~$\mathsf V$. The period~$\mathrm{Per}^{(j)}_\vartheta$ is $\mathsf L_1(\mathsf V\mapsto\mathrm P_{\mathsf V})$, for the transported data~$\mathsf L_1$ satisfying the same conditions on coefficients and matrices, times the product of the factors $\varkappa_{\mathrm{sq}}/\gamma_{\mathrm{sq}}(\vartheta)$ of the $2j$ squares crossed.

The characters match across the diagonal. Let $d_l=\dim\mathbb W^0_{l,l}$, which is odd. The vertical edge $(j,j)\to(j,j+1)$ of the second array attaches the character $\mu^0_{j+1}\upsilon_{\U(1)}^{(d_j+1)/2}$ to $\mathbb W^1_{j,j}$. This is the product of the character attached to $\mathbb W^0_{j,j}$ by the horizontal edge $(j,j)\to(j+1,j)$ of the first array and of the trivial character on~$L_j$, and these two edges attach $\mu^0_{j+1}\upsilon_{\U(1)}^{n_j/2}$ to the spaces identified by~$\iota$. The horizontal edge $(j,j+1)\to(j+1,j+1)$ of the second array attaches the character $\mu^0_{j+1}\vartheta^{j+1}\upsilon_{\U(1)}^{(d_{j+1}+1)/2}$ to $\mathbb W^1_{j+1,j+1}$. This is the product of the character attached to $\mathbb W^0_{j+1,j+1}$ by the vertical edge $(j+1,j)\to(j+1,j+1)$ of the first array and of~$\upsilon_{\U(1)}$ on~$L_{j+1}$, and these two edges attach $\mu^0_{j+1}\vartheta^{j+1}\upsilon_{\U(1)}^{n_j/2}$ to the spaces identified by~$\iota$. Here the twist of the horizontal edges of the second array is used: by~\eqref{eq:nor-split}, at a place below $w\in Q_\vartheta$ the group $\U(\mathbb W^0_{j+1,j+1})$ acts on both kernels through $\vartheta_w^{j+1}$ of the determinant times unramified characters, the stabilizer of the coordinate inclusions included. Suppose that attached characters multiply in this way. Consider a pair whose first space is an orthogonal sum, with a datum that is, at the real places, a product of polynomials in the variables of the two column blocks and, at~$\Sigma_\vartheta$, a product of point indicators of the two column blocks. At $(\diag(\mathfrak x_1,\mathfrak x_2),\mathfrak h)$ its kernel is the product of the kernels of the two pairs at $(\mathfrak x_1,\mathfrak h)$ and $(\mathfrak x_2,\mathfrak h)$, and likewise in the second space. Indeed, the winding sum over a sum of maximal isotropic subspaces is the product of the two winding sums, the vacuum vectors factor, and the Weil representation restricts to the tensor product, as the splitting characters~\eqref{eq:row-splitting} multiply~\cite{Kudla1994}.

Let $\Phi$ be a function of $\Xi=(\vartheta,\phi',\phi)$, and suppose that for every real argument~$\mathfrak g'$ of $\U(\mathbb W^1_{j+1,j+1})$ the periods $\mathrm{Per}^{(j+1)}(\Xi,\mathfrak g')=\mathrm{Per}^{(j+1)}_\vartheta(\phi',\phi;\mathsf L',\mathfrak g')$ with the transported data~$\mathsf L'$ below are $\beta^{(j+1)}(\mathfrak g')\,\Phi(\Xi)$, with $\beta^{(j+1)}$ independent of~$\Xi$. We show that for every~$\mathfrak g_\infty$ the periods~$\mathrm{Per}^{(j)}_\vartheta$ are $\beta^{(j)}(\mathfrak g_\infty)\,\Phi(\Xi)/\gamma^{(j)}(\vartheta)$, with $\beta^{(j)}$ independent of~$\Xi$ and
\begin{equation}\label{eq:vol-gamma-j}
 \gamma^{(j)}(\vartheta)=c_j(\vartheta)^{-1}\prod_{\mathrm{sq}}\gamma_{\mathrm{sq}}(\vartheta)\ne0\,,\qquad\abs{c_j(\vartheta)}^2\abs{R^{(\beta_1)}_\vartheta}^{n_j}=\abs{c_j(1)}^2\abs{R^{(\beta_1)}_1}^{n_j}\,,
\end{equation}
the product running over the $2j$ squares crossed and the square at $(j,j)$ of the first array. Here $c_j(\vartheta)$ and~$\psi$ are those of Lemma~\ref{lem:vol-flip} for $\mathcal S=\mathbb W^1_{j,j+1}$, $s=(-1)^{j+1}$, $\zeta=f_\vartheta^{\,j}$, $\nu=\mu^0_{j+1}\upsilon_{\U(1)}^{n_j/2}$ and $\nu'=\mu^0_{j+1}\vartheta^{j+1}\upsilon_{\U(1)}^{n_j/2}$. For a polynomial~$\mathsf P_2$ in the variables of $\Hom(L_j,\mathbb W^1_{j,j+1})$ and a row $\eta\in\mathrm{Mat}_{1\times n_j}(R)$, let
\begin{equation*}
 K_{\mathsf P_2,\eta}(\mathfrak h)=\theta_{\mathbb W^1_{j,j+1},L_{j+1}}\bigl[\nu',\upsilon_{\U(1)};\delta_{\eta},\mathsf P_2^\flat\bigr]\bigl(\mathfrak h,f_\vartheta^{\,j+1}\bigr)\,,
\end{equation*}
where $\delta$ denotes point indicators. This function is a weight on $\U(\mathbb W^1_{j,j+1})(\A_F)$ by Lemma~\ref{lem:fc-convergence}(1) and the invariance of the kernel under rational points.

Write $\theta^\kappa_{\mathrm v}$ and~$\theta^\kappa_{\mathrm h}$ for the kernels of the vertical and the horizontal edges of the array~$\kappa$ named below. Let the vertical edge $(j,j)\to(j,j+1)$ of the second array carry the matrix $(\xi_1\mid\xi_2)$, where $\xi_2$ is the column of~$L_j$, and let $\mathsf P_1$ be a polynomial in the variables of $\Hom(\mathbb W^0_{j,j},\mathbb W^1_{j,j+1})$. The factorization over $\mathbb W^0_{j,j}\perp L_j$ and~\eqref{eq:vol-flip}, with $\hat\delta_{\xi_2}=\sum_{\eta}\psi(\eta\xi_2)\delta_{\eta}$, give
\begin{equation}\label{eq:vol-first-kernel}
 \theta^1_{\mathrm v}[\mathsf P_1\otimes\mathsf P_2,\delta_{(\xi_1\mid\xi_2)}]\bigl(\diag(\mathfrak x,f_\vartheta^{\,j}),\mathfrak h\bigr)=c_j(\vartheta)\sum_{\eta}\psi(\eta\xi_2)\,K_{\mathsf P_2,\eta}(\mathfrak h)\,\theta^0_{\mathrm h}[\mathsf P_1^\iota,\delta_{\xi_1^\iota}](\mathfrak x,\mathfrak h^\iota)\,,
\end{equation}
where $\theta^0_{\mathrm h}$ is the kernel of the edge $(j,j)\to(j+1,j)$. If $\mathsf P'$ is a polynomial in the variables of $\Hom(\mathbb W^0_{j+1,j},\mathbb W^0_{j+1,j+1})$ and $\xi'_1$ a matrix of this shape, the factorization over $\mathbb W^0_{j+1,j+1}\perp L_{j+1}$ in the second space gives
\begin{equation}\label{eq:vol-second-kernel}
 K_{\mathsf P_2,\eta}(\mathfrak h)\,\theta^0_{\mathrm v}[\mathsf P',\delta_{\xi'_1}](\mathfrak h^\iota,\mathfrak x')=\theta^1_{\mathrm h}\bigl[\mathsf P'^\iota\otimes\mathsf P_2^\flat,\delta_{(\xi'^\iota_1;\,\eta)}\bigr]\bigl(\mathfrak h,\diag(\mathfrak x',f_\vartheta^{\,j+1})\bigr)\,,
\end{equation}
where $\theta^0_{\mathrm v}$ is the kernel of the edge $(j+1,j)\to(j+1,j+1)$ and $\theta^1_{\mathrm h}$ that of the edge $(j,j+1)\to(j+1,j+1)$, whose matrix has the rows of~$\xi'^\iota_1$ and the row~$\eta$.

Apply Lemma~\ref{lem:vol-seesaw} to the edges $\mathbb W^0_{j,j}\to\mathbb W^0_{j+1,j}$ and $\mathbb W^1_{j,j}\to\mathbb W^1_{j,j+1}$, with $O$ the set of~$\Xi$, the terms of~$\mathsf L_1$, $y=\mathsf D^0y^0$, $y'=y^1$, $\mathfrak j(\mathfrak x)=\diag(\mathfrak x,f_\vartheta^{\,j})$, $\mathfrak j'(\mathfrak h)=\mathfrak h^\iota$ and $\mathsf W=1$. The forms $\mathsf D^0y^0$ and~$y^1$, and the form~$\tilde y^0$ below, arise from the forms $\phi'$ and~$\phi$ on definite groups by theta lifts and transposed theta lifts along edges of the arrays. With the real types in range (before Lemma~\ref{lem:vol-seesaw}), the proof of Lemma~\ref{lem:fc-convergence}(2) shows that these forms are bounded, rapidly decreasing and of the prescribed types, as Lemma~\ref{lem:vol-seesaw} requires. The products $\mathsf P_1\otimes\mathsf P_2$ span, and by~\eqref{eq:vol-first-kernel} each satisfies~(1) with $\mathsf P=\mathsf P_1^\iota$, the finite datum $\delta_{\xi_1^\iota}$ and $\mathsf W'=c_j(\vartheta)\sum_{\eta}\psi(\eta\xi_2)K_{\mathsf P_2,\eta}$. It remains to verify~(2) with $\Phi_1=c_j(\vartheta)\Phi/\gamma_{(j,j)}(\vartheta)$ in place of~$\Phi$, $\gamma_{(j,j)}$ being the factor of the square at $(j,j)$. Then $\mathsf L_1(\mathsf V\mapsto\mathrm P_{\mathsf V})=\beta''(\mathfrak g_\infty)\Phi_1(\Xi)$, and with the factors of the $2j$ squares crossed this is the assertion, $\beta^{(j)}$ being $\beta''$ times the constants~$\varkappa_{\mathrm{sq}}$ (possibly zero).

In~(2) the composite $\mathsf A\mathsf D^0$ of the transpose $(j,j+1)\to(j,j)$ and the lift $(j,j)\to(j+1,j)$ runs through the smaller space of the square at $(j,j)$ of the first array. The exchange identity~\eqref{eq:vol-exchange}, applied with the kernel~$\mathcal M$, expresses it as $\varkappa_{\mathrm{sq}}/\gamma_{(j,j)}(\vartheta)$ times the sum of the composites $\mathsf D'\mathsf A'$ of the lift $(j,j+1)\to(j+1,j+1)$ and the transpose $(j+1,j+1)\to(j+1,j)$. This defines the transported data~$\mathsf L'$. Take a tuple of~$\mathsf L_1$ with the matrix~$\mathsf V_e$ on the vertical edge $(j,j)\to(j,j+1)$ of the first array and $(\xi_1\mid\xi_2)$ on that of the second. It is replaced, for every row~$\eta$ and every pair of matrices~$\mathsf V'_e$ of~$\mathsf A'$ and~$\xi'_1$ of~$\mathsf D'$, by the tuple with~$\mathsf V'_e$ on the horizontal edge $(j,j+1)\to(j+1,j+1)$ of the first array and $(\xi'^\iota_1;\eta)$ on that of the second, with the weight $\psi(\eta\xi_2)\,\mathcal M\bigl((\mathsf V'_e\mid\xi'_1),\binom{\mathsf V_e}{\xi_1^\iota}\bigr)$. These weights are roots of unity times $\abs{\GL_{n''}(R)}^{-1}$. In the equivariant sum, summing over a free $\GL_{n''}(R)$-orbit cancels the denominator. For one representative $\binom{\mathsf V_e}{\xi_1^\iota}$ per orbit, at most $\abs{\GL_{d_{j+1}}(R)}$ matrices $(\mathsf V'_e\mid\xi'_1)$ have $\mathcal M\ne0$ and $\eta$ takes $\abs R^{n_j}$ values, so the number of terms grows by at most $\abs R^{n_*^2+n_*}\le\abs R^{2n_*^2}$. With the crossings, each of the $m^2=\sum_{j<m}(2j+1)$ squares met as $j$ runs from~$0$ to~$m$ multiplies the number of terms by at most $\abs R^{2n_*^2}$. The at most $\abs R^{4mn_*^2}$ terms in the data for $j=0$ thus become at most $\abs R^{n_*^2(4m+2m^2)}$ terms for every~$j$, as required for membership in~$\mathfrak L_j$. Modulo every maximal ideal of~$R$ the kernel of $(\mathsf V'_e\mid\xi'_1)$ is spanned by the columns of $\binom{\mathsf V_e}{\xi_1^\iota}$, and $\mathsf V_e$, on a twisted edge, is split injective. Hence $\xi'_1$ is split injective, and so is the matrix $(\xi'^\iota_1;\eta)$ on the new twisted edge of the second array. The transformation of the kernel~$\mathcal M$ under changes of basis preserves the transformation law: the removed vertical edges $(j,j)\to(j,j+1)$ carry $\mu^0_{j+1}\vartheta^{j+1}$ and~$\mu^0_{j+1}$ and the added horizontal edges $(j,j+1)\to(j+1,j+1)$ carry $\mu^0_{j+1}$ and $\mu^0_{j+1}\vartheta^{j+1}$, in the first and the second array, and $\nu_{\mathrm{sq}}^{-1}=(\mu^0_{j+1})^2\vartheta^{j+1}$. The coupled changes at the vertices $(j,j)$ and $(j+1,j+1)$ act on the square as $\mathsf u_2=\mathsf k$ and $\mathsf u_1=\mathsf k^{-1}$ and fix~$\xi_2$ and~$\eta$, and a change~$g$ at $(j,j+1)$ of the second array acts as~$g^\iota$ at $(j+1,j)$ and by $\xi_2\mapsto g^{-1}\xi_2$, $\eta\mapsto\eta g$, fixing $\psi(\eta\xi_2)$. So $\mathsf L'\in\mathfrak L_{j+1}$, and~(2) asks that for every real argument~$\mathfrak r'$ of $\U(\mathbb W^0_{j+1,j})$ the combinations by~$\mathsf L'$ of
\begin{equation*}
 \int_{[\U(\mathbb W^1_{j,j+1})]}K_{\mathsf P_2,\eta}(\mathfrak h)\,y^1(\mathfrak h)\,(\mathsf D'\tilde y^0)(\mathfrak h^\iota\,\mathfrak r')\,\dd\mathfrak h\,,\qquad\tilde y^0=\mathsf A'y^0\,,
\end{equation*}
be $\beta'(\mathfrak r')\Phi(\Xi)$ with $\beta'$ independent of~$\Xi$, where $\tilde y^0$ is the image of~$\phi'$ at $(j+1,j+1)$.

This is the conclusion of Lemma~\ref{lem:vol-seesaw} for the edges $\mathbb W^1_{j,j+1}\to\mathbb W^1_{j+1,j+1}$ and $\mathbb W^0_{j+1,j}\to\mathbb W^0_{j+1,j+1}$, the terms of~$\mathsf L'$, $y=y^1$, $y'=\tilde y^0$, $\mathfrak j(\mathfrak h)=\mathfrak h^\iota$, $\mathfrak j'(\mathfrak x')=\diag(\mathfrak x',f_\vartheta^{\,j+1})$ and $\mathsf W=K_{\mathsf P_2,\eta}$. By~\eqref{eq:vol-second-kernel} every polynomial~$\mathsf P'$ satisfies~(1) with $\mathsf P=\mathsf P'^\iota\otimes\mathsf P_2^\flat$ and $\mathsf W'=1$, and~(2) is the hypothesis on the periods~$\mathrm{Per}^{(j+1)}_\vartheta$ with $\mathsf L'\in\mathfrak L_{j+1}$.

On the definite paths each theta lift is a class sum with the normalized vacuum vector, $c_{\mathrm{vac}}$ times the vacuum vector (Lemma~\ref{lem:nor-vacuum}), and the Schur derivative, $\varsigma_{\mathrm F}$ to the power of its degree times the Gaussian moment $\E[H_v(Z)\mathsf S_{ab}(\overline Z)]$ (Lemma~\ref{lem:fc-schur-pairing}(2)). The definite horizontal paths have vertices $(i,m)$, $0\le i\le m$. By Definition~\ref{def:vol-arrays}(b) every such vertex has unrestricted conductor component, except $(0,m)$ on the first array. Consequently the only conductor factor in their Haar-to-class denominators is $\prod_{w\in Q_\vartheta}\abs{\GL_{\dim\mathcal{Y}_m}(k_w)}$ at that vertex. It cancels the conductor component of the terminal index~$g_m$ retained on the left of~\eqref{eq:vol-common-scalar}. All remaining factors are at the places in~$\Sigma_{01}$ or at infinity. Integration against the branching line therefore shows that $g_m$ times the period~$\mathrm{Per}^{(m)}_\vartheta$ is $\beta^{(m)}(\mathfrak g_\infty)\,\mathrm{Per}_\vartheta(\phi',\phi;\mathsf L)$, with $\beta^{(m)}$ independent of $(\vartheta,\phi',\phi)$.

We apply the recurrence for $j=m-1,\dots,0$ to the period~$\mathrm{Per}^{(m)}_\vartheta$, with $\Phi=\mathrm{Per}_\vartheta/g_m$, and multiply by the terminal index~$g_m$ retained on the left of~\eqref{eq:vol-common-scalar}. This gives~\eqref{eq:vol-common-scalar} with $\tilde c(\vartheta)=\prod_{j<m}\gamma^{(j)}(\vartheta)\ne0$ and with $\beta_0$ the value of~$\beta^{(0)}$ at~$\mathfrak t$ times the real normalizations and the fixed factors of the initial column. On the family of Proposition~\ref{prop:twists}, each $\abs{\gamma_{\mathrm{sq}}(1)/\gamma_{\mathrm{sq}}(\theta_{\ell,\iota})}^2$ has the height bound $2t_r\,x^{O(1)}$ by~\eqref{eq:vol-exchange}, Lemma~\ref{lem:prj-exchange} for the pair in~$\mathcal P_{\mathrm c}$ attached to the square, with twist power $n+1$ or $i+1$ in $[1,m]$, and Proposition~\ref{prop:twists}(2), and $\abs{c_j(1)/c_j(\theta_{\ell,\iota})}^2=q_{\theta_{\ell,\iota}}^{\,n_j}$ is a unit at~$\ell$ by~\eqref{eq:vol-gamma-j}, and the $m^2=\sum_{j<m}(2j+1)$ factors~$\gamma_{\mathrm{sq}}$ give $m^2t_r\,x^{O(1)}$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:factorization}}\label{subsec:vol-factorization}

\begin{proof}[Proof of Proposition~\ref{prop:factorization}]
If $D=0$, both sides of~\eqref{eq:cmp-factorization} are empty determinants (Proposition~\ref{prop:sep-dimension}) and $c=1$ works. Let $D>0$, and let $\mathcal G_{i,n}=\tilde\Theta_{i,n}^*\tilde\Theta_{i,n}$ be the covariance operator on~$\mathcal{W}$ of the Gaussian field $y\mapsto\inner{Z}{\tilde\Theta_{i,n}y}$ (Lemma~\ref{lem:gau-moments}(1)). Then $\mathcal G_{i,0}=1$, and~\eqref{eq:vol-chain-forms} gives for $i+n+1\le m$
\begin{equation*}\label{eq:vol-recursion}
 \mathcal G_{i,n+1}=\Bigl(\prod_{l<n}\frac{\overline{\gamma'_{i,l}(\vartheta)}\,\gamma_{i,l}(\vartheta)}{\alpha_{i,l}}\Bigr)\frac{g_1g_n}{g_{n+1}}\,\mathcal G_{i+1,n}\mathsf S_i\,,
\end{equation*}
and by iteration
\begin{equation*}\label{eq:vol-telescope}
 \mathcal G_{0,m}=s_\vartheta\,\frac{g_0g_1^{\,m}}{g_m}\,\mathsf S_{m-1}\cdots\mathsf S_0\,,\qquad s_\vartheta=\prod_{\substack{i,l\ge0\\ i+l+2\le m}}\frac{\overline{\gamma'_{i,l}(\vartheta)}\,\gamma_{i,l}(\vartheta)}{\alpha_{i,l}}\,.
\end{equation*}
The forms $\Theta_\vartheta y$ have the scalar functions $\tilde\Theta_{0,m}y$ (Definition~\ref{def:row-lift}). The class masses $1/([\mathsf K^{\mathcal{Y}}_m:\mathsf J_m]\abs{\Gamma_c})$, Schur orthogonality at a Haar-distributed point of the compact real group (Lemma~\ref{lem:gau-uniform}(3), $d_\infty=\dim V_{\kappa_m}$) and the division by $[\mathsf J_m^\flat:\mathsf J_m]$ in~\eqref{eq:row-metric} therefore give $\Theta_\vartheta^*\Theta_\vartheta=i_\vartheta d_\infty\mathcal G_{0,m}$ with $i_\vartheta=[\mathsf K^{\mathcal{Y}}_m:\mathsf J_m^\flat]$. Hence $z(\vartheta)=\det(i_\vartheta d_\infty\mathcal G_{0,m})>0$ (Lemma~\ref{lem:vol-squares}), and Lemma~\ref{lem:vol-first-arrows} gives~\eqref{eq:cmp-factorization} with
\begin{equation*}
 c(\vartheta)=d_\infty\Bigl(\prod_{i=0}^{m-1}\frac{C_i}{C'_{i+1}}\Bigr)\,J(\vartheta)\,s_\vartheta\ne0\,,\qquad J(\vartheta)=\frac{i_\vartheta\,g_0\,g_1^{\,m}}{a_\vartheta^{\,m}\,g_m}\,.
\end{equation*}
We bound the heights on the family of Proposition~\ref{prop:single-lift} (from Proposition~\ref{prop:twists}). The factors of $i_\vartheta$, $g_0$, $g_1$, $g_m$, $a_\vartheta$ at $w\in Q_\vartheta$ are $[\GL_{r+mt_r}(k_w):\mathsf B_m]$, $\abs{\GL_r(k_w)}$, $\abs{\GL_{r+t_r}(k_w)}$, $\abs{\GL_{r+mt_r}(k_w)}$ and~$d_{q_w}$, in the notation of Lemma~\ref{lem:prj-level-index}, whose second identity gives $J(\vartheta)/J(1)=q_\vartheta^{-u_m}$. By~\eqref{eq:vol-square-two}, $\abs{\gamma'_{i,l}(1)/\gamma'_{i,l}(\vartheta)}^2=q_\vartheta^{-t_r^2}$. Both ratios are units at~$\ell$ for $\vartheta=\theta_{\ell,\iota}$. By~\eqref{eq:vol-square-one}, Lemma~\ref{lem:prj-exchange} for the pairs $(v_0^{\,l+1},t_r)\in\mathcal P_{\mathrm c}$ and Proposition~\ref{prop:twists}(2), each $\abs{\gamma_{i,l}(1)/\gamma_{i,l}(\vartheta)}^2$ has the bound $2t_r\,x^{O(1)}$, and the $m(m-1)/2$ squares give the bound $m^2t_r\,x^{O(1)}$ for $\abs{c(1)/c(\theta_{\ell,\iota})}^2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:completion}}\label{subsec:vol-completion}

\begin{proof}[Proof of Proposition~\ref{prop:completion}]
Let $D'=D-D_1\le4D/b^2$. By Proposition~\ref{prop:vol-common-scalar}, $\Theta_1$ is injective on~$\mathcal A_0$ and $\mathrm{res}\colon\mathcal E'\to\mathcal A_0$ is surjective. Applying Lemma~\ref{lem:vol-spanning} with $A_1=x_1^2b^2$ (Lemma~\ref{lem:sizes}(1)) gives that $\mathcal A_0(\tilde c)$ spans~$\mathcal A_0$. Projecting by~$\rho(e)$, a mean of character values times~$\rho(g)$ at a uniformly distributed $g\in G$ (Lemma~\ref{lem:gau-uniform}(3)), so that $\abs G\rho(e)=\sum_g\alpha_g\rho(g)$ with algebraic integers~$\alpha_g$, integral translations~$\rho(g)$ (Lemma~\ref{lem:siz-equivariance}) and $\rho(e)$ an orthogonal projection, gives vectors~$v$ spanning~$\mathcal{W}$ with $(\tilde c(\vartheta)/\tilde c(1))\Theta_\vartheta v$ integral at every $(\ell,\iota)$ with $\ell\nmid q_\vartheta$ and $\log\norm{\Theta_1v}_\sigma^2\le A_2=A_1+x^{O(1)}+O(n_Fr^2\mathcal{L})$ (Lemma~\ref{lem:siz-classes}). Complete $y_1,\dots,y_{D_1}$ by $D'$ of them before $(\ell,\iota)$ is chosen, and apply Proposition~\ref{prop:prj-row-determinant}(2) with $\gamma_\iota=\tilde c(\theta_{\ell,\iota})/\tilde c(1)$, $\abs{\gamma_\iota}^{-2}$ having the height bound $C_\gamma=m^2t_r\,x^{O(1)}$. The test of that proposition at level~$\mathsf J_m$ applies to~\eqref{eq:row-metric}. Indeed, at~$Q_\vartheta$ the inclusion indicators are fixed, up to determinant characters, by the block upper triangular pairs, whose translations of the Haar-distributed source points preserve their laws. So, inductively, $\Theta_\vartheta\mathcal{W}$ transforms under~$\mathsf J_m^\flat$ by a character and~\eqref{eq:row-metric} is on it the integral class sum at level~$\mathsf J_m^\flat$ (Lemma~\ref{lem:prj-stabilizers}(1)). As each completing vector contributes a conditional variance (Lemma~\ref{lem:dict-schur}) of at most $e^{A_2}$, the ratio of the Gram determinants of the images of the completed basis, equal to $z(\theta_{\ell,\iota})/z(1)$ and nonzero by Proposition~\ref{prop:factorization}, has the height bound $V_0+2\Delta+D'(A_2+C_\gamma)\le V_0+2\Delta+Db$ (Lemma~\ref{lem:sizes}(1)--(3)).
\end{proof}

\section{Galois representations and monodromy}\label{sec:transports}
Sections~\ref{sec:transports} to~\ref{sec:twist} prove Proposition~\ref{prop:twists}. This section establishes the third twist-independent input of the lower bound. Galois representations give the monodromy of closed bridges on finite covers. These representations are attached to the forms on definite groups.

\subsection{Monodromy, cocycles and local conditions}\label{subsec:prj-galois}
Throughout, $\ell$ is a prime. Let $\mathcal{O}$ be the valuation ring of a finite extension of~$\Q_\ell$ in~$\Qbar_\ell$. Let $\varpi$ be a uniformizer of~$\mathcal{O}$. Let $u_i\colon\Gamma_0\to\GL_{n_i}(\calO)$, $i\in I$, be finitely many continuous homomorphisms of a profinite group. Fix an integer $j\ge1$ and write $\bar u_i$ for the reduction of~$u_i$ modulo~$\varpi^j$.

\begin{proposition}\label{prop:dict-transport}
\begin{enumerate}
\item The~$\bar u_i$ factor through a finite quotient $\Gamma=\Gamma_0/\Gamma_1$. Here $\Gamma_1$ is open and normal. The group~$\Gamma$ is the deck group of a connected regular cover of a closed orientable surface~$X$.
\item For the deck transformation~$\mathbf g$ reached by the lift of a closed bridge on~$X$, the matrix $\bar u_i(\mathbf g)$ is its \textbf{monodromy}. The \textbf{trace} of a matrix~$\beta$ on the sheet~$\gamma$ is $\tr(\beta\,\bar u_i(\gamma))$. For $\gamma,\gamma_2\in\Gamma$ and $c_0,\dots,c_{l_0}\in\calO$,
\begin{equation}\label{eq:dict-trace}
 \tr\Bigl((\bar u_i(\gamma_2)-1)\sum_{l\le l_0}c_l\bar u_i(\gamma_2)^l\,\bar u_i(\gamma)\Bigr)=\sum_{l\le l_0}c_l\bigl(\tr\bar u_i(\gamma_2^{l+1}\gamma)-\tr\bar u_i(\gamma_2^l\gamma)\bigr)\,.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The~$\bar u_i$ take values in the finite groups $\GL_{n_i}(\calO/\varpi^j\calO)$, so $\Gamma_1=\bigcap_i\ker\bar u_i$ is open and normal and $\Gamma$ is finite. Let $s'=\abs\Gamma$ and let $X$ be the closed orientable surface of genus~$s'$. Its fundamental group has generators $a_1,b_1,\dots,a_{s'},b_{s'}$ and the single relation $[a_1,b_1]\cdots[a_{s'},b_{s'}]=1$~\cite[\S1.2]{Hatcher2002}. Sending $b_1,\dots,b_{s'}$ to~$1$ maps it onto the free group on $a_1,\dots,a_{s'}$, which maps onto~$\Gamma$. The cover of~$X$ attached to the kernel of the composite map is connected and regular, with deck group~$\Gamma$~\cite[\S1.3]{Hatcher2002}. (2) Multiplicativity of monodromy.
\end{proof}

\begin{proposition}\label{prop:dict-boundary}
\begin{enumerate}
\item For a compact connected oriented three-manifold~$X_3$ bounded by $n\ge1$ tori, the restriction of $H^1(X_3;\F_\ell)$ to~$\partial X_3$ is Lagrangian for the cup product pairing.
\item On a compact connected oriented surface, every homomorphism of the fundamental group to an abelian group sums to zero over the boundary circles, oriented as boundary.
\end{enumerate}
\end{proposition}

\begin{proof}
Both follow from Poincar\'e--Lefschetz duality~\cite[Theorem~3.43]{Hatcher2002}.
\end{proof}

Let a finite group~$\Gamma$ act on an abelian group~$V$. Its \textbf{steps} $\mathbf g_1,\mathbf g_2,\dots$ are independent uniformly distributed elements of~$\Gamma$. Their positions are $\mathbf s_l=\mathbf g_1\cdots\mathbf g_l$. Let $\mathbf g,\mathbf g'$ be two of these steps. For a function $c\colon\Gamma\to V$ put $c^{(l)}=\sum_{i\le l}\mathbf s_{i-1}c(\mathbf g_i)$. If $c$ is a cocycle, this is the cocycle evaluated along the word $\mathbf g_1\cdots\mathbf g_l$. The independent steps $(c(\mathbf g_i),\mathbf g_i)$ define a random walk on $V\rtimes\Gamma$. Its product law $(v,g)(w,h)=(v+gw,gh)$ gives position $(c^{(l)},\mathbf s_l)$ after $l$ steps. The increments of its $V$-coordinate can depend on the preceding group position. If $\Gamma$ acts on $V_B\oplus V_A$ by $\bigl(\begin{smallmatrix}u_B&\beta\\0&u_A\end{smallmatrix}\bigr)$, it acts on $\Hom(V_A,V_B)$ by $\gamma\cdot\varphi=u_B(\gamma)\varphi u_A(\gamma)^{-1}$.

\begin{proposition}\label{prop:dict-increment}
\begin{enumerate}
\item A function~$c\colon\Gamma\to V$ is a cocycle if and only if $c(\gamma\gamma')=c(\gamma)+\gamma c(\gamma')$ for all $\gamma,\gamma'\in\Gamma$. This condition holds if and only if $c(\mathbf g\mathbf g')=c(\mathbf g)+\mathbf g\,c(\mathbf g')$ almost surely. It also holds if and only if for every $l\ge1$ the transported sum satisfies $c^{(l)}=c(\mathbf s_l)$ almost surely.
\item A cocycle~$c$ has class zero in $H^1(\Gamma,V)$ if and only if $c(\mathbf g)=\mathbf gy-y$ almost surely for some $y\in V$.
\item Let $c$ be a cocycle. Let $\Gamma'\subseteq\Gamma$ be a subgroup. Let $\mathbf h$ be uniform on~$\Gamma'$. The class of~$c$ restricts to zero on~$\Gamma'$ if and only if $c(\mathbf h)=\mathbf hy-y$ almost surely for some~$y$. If $\Gamma'$ acts trivially, this holds if and only if $c(\mathbf h)=0$ almost surely.
\item For an action by block matrices, $c=\beta\,u_A^{-1}$ is a cocycle. The complement $\{(yv,v)\}$, $y\in\Hom(V_A,V_B)$, changes it into $c+\gamma\cdot y-y$, and $c$ has class zero if and only if some such complement is $\Gamma$-stable.
\item A continuous cocycle of a profinite group acting continuously on a finite discrete~$V$ factors, with the action, through a finite quotient.
\end{enumerate}
\end{proposition}

\begin{proof}
Every pair $(\gamma,\gamma')$ has positive probability. Thus almost sure identities between functions of uniform elements hold everywhere. This gives (1) to~(3). (4) is the upper right entry of the homomorphism identity, with conjugation by $\bigl(\begin{smallmatrix}1&y\\0&1\end{smallmatrix}\bigr)$, and (5) is standard.
\end{proof}

Let $G_E=\Gal(\Qbar/E)$, with $\Qbar\subset\C$. The groups $G_{E_w}\supseteq I_w$ are decomposition and inertia groups. For $w\nmid\ell$, let $\Frob_w$ be a geometric Frobenius element. Then the $\ell$-adic cyclotomic character~$\chi_\ell$ satisfies $\chi_\ell(\Frob_w)=\abs{k_w}^{-1}$. Write $\calO(i)$ for~$\calO$ twisted by~$\chi_\ell^i$. Here $G_{E_w}$ is the decomposition group of a place~$\tilde w$ of~$\Qbar$ above~$w$, the group of the automorphisms of~$\Qbar$ over~$E$ that preserve the absolute value of~$\tilde w$. With~$\Qbar$ embedded through~$\tilde w$ in an algebraic closure of the completion~$E_w$, restriction to~$\Qbar$ identifies the absolute Galois group of~$E_w$ with this group. Indeed, the absolute value extends uniquely from the complete field~$E_w$, so the automorphisms over~$E_w$ preserve it, the field~$\Qbar$ is dense because the roots of a polynomial depend continuously on its coefficients, and an element of the decomposition group extends by continuity. The steps of a profinite group are independent Haar-distributed elements~$\mathbf g,\mathbf g'$. Their images in a finite quotient are uniform steps of that quotient. If two continuous functions of steps with values in a Hausdorff space agree almost surely, they agree everywhere, since the set where they differ is open and every nonempty open set has positive Haar measure. A subgroup that contains a step almost surely is the whole group: by invariance of the Haar measure, each of its cosets also contains the step with probability one, and distinct cosets are disjoint.

\begin{definition}\label{def:prj-galois}
\begin{enumerate}
\item A \textbf{Galois representation} of a closed subgroup~$\Gamma$ of $G_E$ or~$G_{E_w}$ is a finite-dimensional space~$V$ over $\calO[1/\ell]$ or~$\Qbar_\ell$ with a continuous linear action of~$\Gamma$. A \textbf{stable lattice} is a $\Gamma$-stable $\calO$-submodule~$\Lambda$ of~$V$ generated by a basis of~$V$. Modulo each~$\varpi^j$, the group~$\Gamma$ acts on~$\Lambda$ by monodromy (Proposition~\ref{prop:dict-transport}). Put $\Lambda^\vee(1)=\Hom_{\calO}(\Lambda,\calO(1))$. The representation~$V$ is \textbf{unramified} at $w\nmid\ell$ if at every precision the sheets of~$I_w$ carry the identity monodromy, that is, if $I_w$ acts trivially.
\item For a profinite group~$\Gamma$ acting continuously on a topological $\calO$-module~$\mathcal M$, a \textbf{cocycle} is a continuous $c\colon\Gamma\to\mathcal M$ with $c(\mathbf g\mathbf g')=c(\mathbf g)+\mathbf g\,c(\mathbf g')$ almost surely. For finite~$\mathcal M$ the steps may be taken in a finite quotient through which $c$ and the action factor (Proposition~\ref{prop:dict-increment}(1),(5)). The coboundaries are the maps $\gamma\mapsto\gamma\xi-\xi$. The \textbf{classes} of cocycles modulo coboundaries form $H^1(\Gamma,\mathcal M)$. For $\Gamma=G_E$ we write this group as $H^1(E,\mathcal M)$. We use similar notation for $G_{E_w}$ and~$I_w$.
\end{enumerate}
\end{definition}

Let $E'$ be a finite extension of~$\Q_\ell$. The $G_{E'}$-invariants of Fontaine's rings $B_{\mathrm{cris}}\subset B_{\mathrm{dR}}$ are the maximal unramified subfield~$E'_0$ and~$E'$, respectively~\cite[Exp.~III, Proposition~5.1.2(i)]{Fontaine1994b}, \cite[Exp.~II, \S1.5.7]{Fontaine1994a}. The ring $B_{\mathrm{dR}}$ is filtered. A step fixes a period almost surely exactly when $G_{E'}$ does. For $w\mid\ell$ and $\iota\colon\C\to\Qbar_\ell$ the embeddings of~$E_w$ are labeled by the $\sigma\colon E\to\C$ with $\iota\circ\sigma$ inducing~$w$. This labeling is restriction to the dense subfield~$E$: an embedding~$\tau$ of~$E_w$ in~$\Qbar_\ell$ over~$\Q_\ell$ preserves absolute values, so $\tau|_E=\iota\circ\sigma$ induces~$w$ for $\sigma=\iota^{-1}\circ\tau|_E$, and conversely such an $\iota\circ\sigma$ extends uniquely by continuity to~$E_w$, with image in a finite extension of~$\Q_\ell$.

\begin{definition}\label{def:prj-classes}
A representation~$V$ of~$G_{E'}$ over a finite extension~$L$ of~$\Q_\ell$ is \textbf{crystalline}, respectively \textbf{de Rham}, if the periods of $B_{\mathrm{cris}}\otimes_{\Q_\ell}V$, respectively $B_{\mathrm{dR}}\otimes_{\Q_\ell}V$, fixed almost surely by a step form a space of dimension $\dim_{\Q_\ell}V$ over~$E'_0$, respectively over~$E'$. The latter space is $D_{\mathrm{dR}}(V)$. The representation is \textbf{potentially crystalline} if it is crystalline on an open subgroup. For a representation over~$\Qbar_\ell$, these terms apply if a model over some~$L$ has the corresponding property. A stable lattice~$\Lambda$ has the property if $\Lambda[1/\ell]$ does. For de Rham~$V$ the weights at $\sigma\colon E'\to L$ are the~$i$ with $\mathrm{gr}^i$ of the $\sigma$-part of $D_{\mathrm{dR}}(V)$ nonzero, counted with its dimension. The character $\chi_\ell^{-i}$ has weight~$i$.
\end{definition}

For potentially crystalline~$V$, the inertia group~$I_{E'}$ of~$E'$ acts on the periods $D_{\mathrm{pcris}}(V)=\bigcup_{E''}(B_{\mathrm{cris}}\otimes_{\Q_\ell}V)^{G_{E''}}$, the union over the finite extensions~$E''$ of~$E'$.

\begin{definition}\label{def:prj-conditions}
Let $V$ be a Galois representation of~$G_E$ with a stable lattice~$\Lambda$. At $w\nmid\ell$, the \textbf{unramified condition} consists of the classes whose cocycles~$c$ admit an element~$y$ with $c(\mathbf h)=\mathbf hy-y$ almost surely at a step~$\mathbf h$ of~$I_w$ (Proposition~\ref{prop:dict-increment}(3)). At $w\mid\ell$, the \textbf{local condition} $H^1_f(E_w,V)$ consists of the classes whose cocycles are coboundaries of periods of $B_{\mathrm{cris}}\otimes_{\Q_\ell}V$. On~$\Lambda$ it is the preimage of this condition. On $\Lambda/\ell^n\Lambda$ it is the image of that preimage~\cite[\S3]{BlochKato1990}. The module $Z^1_f(E_w,\Lambda)$ consists of the cocycles $G_{E_w}\to\Lambda$ that are coboundaries of periods of $B_{\mathrm{cris}}\otimes_{\Z_\ell}\Lambda$. Let $\mathcal M=V,\Lambda$ or $\Lambda/\ell^n\Lambda$. Let $S$ be a finite set of places containing those above~$\ell$ and those where~$\mathcal M$ ramifies. Let $\mathcal F_w$ be conditions at the places in~$S$. The group $H^1_{\mathcal F}(E,\mathcal M)$ consists of the classes whose restrictions lie in~$\mathcal F_w$ for $w\in S$ and are unramified elsewhere.
\end{definition}

\begin{definition}\label{def:prj-dual}
Let $\mathcal M$ be a finite $\calO$-module with a continuous action of~$G_{E_w}$. Cup product and the invariant map give a perfect pairing $\mathrm{inv}_w(c\cup c')$ of $H^1(E_w,\mathcal M)$ with $H^1(E_w,\Hom(\mathcal M,\mu_\infty))$ into~$\Q/\Z$~\cite[I, Corollary~2.3]{Milne2006}. The \textbf{dual condition} of $\mathcal F_w\subseteq H^1(E_w,\mathcal M)$ consists of the~$c'$ for which $c\mapsto e^{2\pi i\,\mathrm{inv}_w(c\cup c')}$ has mean one at a uniform element of~$\mathcal F_w$. By Lemma~\ref{lem:dict-phase}(1), this is the annihilator of~$\mathcal F_w$.
\end{definition}

\subsection{Galois representations attached to definite eigensystems}\label{subsec:prj-attachment}

Let $E'$ be a finite extension of~$\Q_p$ with ring~$\calO_{E'}$, uniformizer~$\varpi$ and residue field~$\F_q\subset\overline\F_p$. Let $\Bbbk$ be a finite extension of~$\F_q$ with $q_\Bbbk$ elements, and let $\alpha\in\Bbbk^\times$. For $\gamma$ in the inertia group~$I_{E'}$, let $t_\Bbbk(\gamma)$ be the reduction of $\gamma(\varpi^{1/(q_\Bbbk-1)})/\varpi^{1/(q_\Bbbk-1)}$, and let $\psi_\alpha$ be the character of~$\Bbbk^\times$ with name~$\alpha$. The character $\chi_\alpha=\psi_\alpha\circ t_\Bbbk$ of~$I_{E'}$ does not depend on~$\Bbbk$.

\begin{lemma}\label{lem:prj-local-type}
Let $P\in\F_q[X]$ be monic and squarefree of degree~$n$ with $P(0)\ne0$, and let $\pi$ be an irreducible smooth representation of $\GL_n(E')$ whose restriction to $\GL_n(\calO_{E'})$ contains the inflation of the representation of $\GL_n(\F_q)$ with associated polynomial~$P$ (Definition~\ref{def:tr-good-types}, extended to every power~$q$ of~$p$ and every~$n$ in Section~\ref{subsec:prj-pairs}). Then $\pi$ is irreducibly induced from level-zero supercuspidal representations corresponding to the irreducible factors of~$P$, and its Weil--Deligne representation has zero monodromy and restriction $\bigoplus_{P(\alpha)=0}\chi_\alpha$ to~$I_{E'}$, a sum of $n$ distinct characters.
\end{lemma}

\begin{proof}
We use four facts. (a) Every irreducible smooth representation of $\GL_n(E')$ is a subquotient of the parabolic induction of its supercuspidal support~$(\sigma_i)$~\cite[\S1]{Zelevinsky1980}, and level-zero supercuspidal representations are compactly induced from extensions to $E'^\times\GL_{n'}(\calO_{E'})$ of inflated cuspidal representations~\cite[Theorem~8.4.1]{BushnellKutzko1993}, \cite[Proposition~6.8, p.~117]{MoyPrasad1996}. (b) The representation of $\GL_n(\F_q)$ with squarefree associated polynomial is induced from the cuspidal representations corresponding to its irreducible factors~\cite{Green1955}. Every irreducible constituent of an induction of cuspidal representations has as its associated polynomial the product of their polynomials~\cite{Green1955}. (c) The level-zero supercuspidal representation corresponding to an irreducible~$P_i$ has a parameter restricting to $\bigoplus_{P_i(\alpha)=0}\chi_\alpha$ on~$I_{E'}$~\cite[Theorem~2]{BushnellHenniart2011}. (d) An induction of supercuspidal representations no two of which differ by $\abs{\det}^{\pm1}$ is irreducible~\cite[\S\S8.5--8.6]{Zelevinsky1980}.

We reduce to level zero. The mean of~$\pi$ at a Haar-distributed point of the kernel of reduction projects onto the fixed vectors and commutes with intertwining maps (Lemma~\ref{lem:gau-uniform}(2)), so these form an exact functor, and by the Iwasawa decomposition (proof of Lemma~\ref{lem:tr-good}(2)) those of the induction of~(a) embed in the residue-field induction of those of the~$\sigma_i$. This induction is nonzero, so each $\sigma_i$ has a nonzero vector fixed by its principal congruence subgroup, hence has level zero (for the theory of types see~\cite{SchneiderZink1999}). By the Mackey formula their fixed vectors are their cuspidal representations, a non-central diagonal double coset contributing, as the relevant group reduces onto a unipotent radical, the mean of a cuspidal representation at a uniform point of it, zero. So the representation with associated polynomial~$P$ occurs in the induction of these cuspidal representations, and by~(b) $P$ is the product of their polynomials. These polynomials are irreducible (Section~\ref{subsec:prj-pairs}), so they are the distinct irreducible factors of~$P$. Two of the~$\sigma_i$ that differ by $\abs{\det}^{\pm1}$ would have the same cuspidal representation, as $\abs{\det}$ is trivial on each $\GL_{n'}(\calO_{E'})$, and hence the same associated polynomial. So no two of them differ by $\abs{\det}^{\pm1}$, and by~(d) $\pi$ is this irreducible induction. Its parameter is the sum of those of the~$\sigma_i$~\cite[\S2, (11)--(13), with $D=F$]{ABPS2016}, so~(c) gives the restriction to inertia. The monodromy commutes with inertia, hence with the projections $\E[\overline{\chi_\alpha(\boldsymbol\varsigma)}r(\boldsymbol\varsigma)]$ onto the distinct lines~$\chi_\alpha$, $\boldsymbol\varsigma$ uniform in a finite quotient of inertia (Lemma~\ref{lem:dict-phase}(1)), and, being nilpotent, vanishes.
\end{proof}

Let $v$ be an inert place. An irreducible representation~$\pi_v$ of $\U(\mathcal{X})(F_v)$ with vectors fixed by the hyperspecial stabilizer of~$\calO_{E_w}^n$ (the form is quasi-split) has a parameter trivial on inertia. Its value at a geometric Frobenius element of~$F_v$ is an element $(s,\mathrm c)$ of $\GL_n(\C)\rtimes\Gal(E_w/F_v)$~\cite[Theorem~1.1(A),(B) and \S6]{Haines2015Satake}. As a geometric Frobenius element of~$E_w$ is the square of one of~$F_v$ and $(s,\mathrm c)^2=(s\,\mathrm c(s),1)$, the base change of~$\pi_v$ is the unramified representation of $\GL_n(E_w)$ with Satake parameter $s\,\mathrm c(s)$. At a split $v=w\bar w$ the base change of~$\pi_v$ is~$\pi_v$ itself, through the $w$-coordinate.

Let $\pi$ be an irreducible automorphic representation of~$\U(\mathcal{X})$ in a space of algebraic modular forms, unramified outside a finite set~$S_\pi$ of places, and fix $(\ell,\iota)$. A base change of~$\pi$ is an isobaric sum of rank~$n$
\begin{equation*}
 \Pi=\boxplus_i\boxplus_{0\le j<l_i}\Pi_i\abs{\det}^{(l_i-1)/2-j}
\end{equation*}
of conjugate self-dual cuspidal automorphic representations~$\Pi_i$ over~$\A_E$ such that $\Pi_w\simeq\pi_v$ at split $v=w\bar w$, $\Pi_w$ is the base change of~$\pi_v$ at inert $v\notin S_\pi$, and $\Pi_\infty$ has the infinitesimal character of~$\pi_\infty$. Put $\Pi'_i=\Pi_i\abs{\det}^{(l_i-1+\rank\Pi_i-n)/2}$. Weil--Deligne representations at $w\nmid\ell$ send uniformizers to geometric Frobenius elements. For a representation~$r$ of~$G_E$ we put $r^c(\gamma)=r(\mathrm{conj}\circ\gamma\circ\mathrm{conj})$.

\begin{proposition}[Galois representations of eigensystems]\label{prop:prj-attachment}
(1) The representation~$\pi$ has a base change~$\Pi$, and the~$\Pi'_i$ are regular algebraic and polarizable.
(2) The representation $r_\pi=\bigoplus_i\bigoplus_{0\le j<l_i}r_\iota(\Pi'_i)\otimes\chi_\ell^{-j}$, where $r_\iota(\Pi'_i)$ is the Galois representation attached to~$\Pi'_i$~\cite[Theorem~2.1.1]{BarnetLambEtAl2014a}, \cite[Theorem~A]{HarrisEtAl2016}, is a continuous semisimple representation of~$G_E$ on~$\Qbar_\ell^{\,n}$. Up to isomorphism it does not depend on the choice of~$\Pi$, and $r_\pi^c\simeq r_\pi^\vee\chi_\ell^{1-n}$. At $w\nmid\ell$ its Weil--Deligne representation is that of $\Pi_w\abs{\det}^{(1-n)/2}$ up to Frobenius semisimplification, and of $\pi_v\abs{\det}^{(1-n)/2}$ if $v=w\bar w$ splits. In particular, $r_\pi$ is unramified at the $w\nmid\ell$ above $v\notin S_\pi$. Reduced on a stable lattice, $r_\pi$ gives the monodromy of closed bridges on finite covers. At such a split~$w$ the monodromy on the sheet of~$\Frob_w$ has characteristic polynomial the reduction of $X^n\iota\Phi_w(1/X)$, where $\Phi_w$ is the polynomial of the means over uniform cosets at the spherical vector of~$\pi_v$ (Section~\ref{subsec:prj-split}). Equivalently, $\det(1-X\,r_\pi(\Frob_w))=\iota\Phi_w(X)$. Above~$\ell$, $r_\pi$ is de Rham and is crystalline above $v\notin S_\pi$, with weights at~$\sigma$ equal to $(n-1)/2$ minus $\epsilon_{\mathrm{CM}}(\sigma)$ times the entries of the infinitesimal character of~$\pi_\infty$ at the pair of~$\sigma$. At $w\mid\ell$ above a split~$v$, $I_w$ acts on the Weil--Deligne representation of the periods $D_{\mathrm{pst}}$ of~$r_\pi$ as on that of $\Pi_w\abs{\det}^{(1-n)/2}$, and $r_\pi$ is potentially crystalline at~$w$ if the latter has zero monodromy.
\end{proposition}

\begin{proof}
We use the following results. The representation~$\pi$ has a weak base change, an isobaric sum of conjugate self-dual discrete automorphic representations with the local properties above~\cite[Theorem~1.2]{NewtonThorne2021} ($E/F$ is unramified at the finite places, Lemma~\ref{lem:tr-unramified}). A discrete automorphic representation is the Langlands quotient of the induction of the $\Pi_0\abs{\det}^{(l-1)/2-j}$, $0\le j<l$, for a cuspidal~$\Pi_0$~\cite[Introduction, pp.~605--606]{MoeglinWaldspurger1989}. A regular algebraic polarizable cuspidal~$\Pi'$ of $\GL_{n'}(\A_E)$ has a continuous semisimple representation $r_\iota(\Pi')\colon G_E\to\GL_{n'}(\Qbar_\ell)$ whose Weil--Deligne representation at $w\nmid\ell$ is that of $\Pi'_w\abs{\det}^{(1-n')/2}$ up to Frobenius semisimplification. This representation is de Rham above~$\ell$ and crystalline where $\Pi'$ is unramified, with weights $i-\lambda_i$ at~$\sigma$ for the infinitesimal character of highest weight $(\lambda_i)_{i<n'}$ there~\cite[Theorem~2.1.1]{BarnetLambEtAl2014a}, \cite[Theorem~A]{HarrisEtAl2016}, \cite[after~(2.18.1)]{NewtonThorne2021}. At $w\mid\ell$ the Weil--Deligne representation of~$D_{\mathrm{pst}}$ has the semisimplification of that of $\Pi'_w\abs{\det}^{(1-n')/2}$ and smaller monodromy~\cite[Theorem~1.1]{BarnetLambEtAl2014b}. At a split~$w$, $T^{(i)}_w$ acts on the spherical vector of the unramified principal series with Satake parameters $s_1,\dots,s_n$ by $q^{i(n-i)/2}e_i(s_1,\dots,s_n)$~\cite[Lemma~3.1.1, p.~83]{ClozelHarrisTaylor2008}, where $q=\abs{k_w}$. By the Chebotarev density theorem, every element of a finite quotient of~$G_E$ is the image of a geometric Frobenius element at a place of any set of Dirichlet density one~\cite[Ch.~VII, Theorem~(13.4)]{Neukirch1999}. Such a quotient is a deck group in which the deck transformations reached by the lifts of long closed bridges are uniformly distributed (Proposition~\ref{prop:dict-cover}).

(1) The weak base change, through the cuspidal supports of its discrete summands, gives~$\Pi$. Each discrete summand is conjugate self-dual, so its conjugate and its contragredient have the same cuspidal support~\cite[Theorem~4.4]{JacquetShalika1981II}. For the summand attached to~$\Pi_i$ the two supports consist of the $\Pi_i^c\abs{\det}^{(l_i-1)/2-j}$ and of the $\Pi_i^\vee\abs{\det}^{(l_i-1)/2-j}$, $0\le j<l_i$, respectively. The central characters of $\Pi_i^c$ and~$\Pi_i^\vee$ are unitary, so matching the exponents gives $\Pi_i^c\simeq\Pi_i^\vee$. The infinitesimal character of~$\pi_\infty$ is regular, so the~$\Pi'_i$ are regular algebraic, and $\Pi_i^c\simeq\Pi_i^\vee$ polarizes them. (2) The local properties of the $r_\iota(\Pi'_i)$ give the Weil--Deligne representations, as $\chi_\ell^{-j}$ matches $\abs{\det}^{-j}$ and local components of isobaric sums have the sum of the parameters of the summands~\cite[\S2, (11)--(13)]{ABPS2016}. At an unramified split~$w$, the action of the~$T^{(i)}_w$ on the spherical vector and $\binom i2+i(n-i)/2=i(n-1)/2$ match the eigenvalues $\iota(q^{(n-1)/2}s_k)$ of $r_\pi(\Frob_w)$ with $H_w(X)=\prod_k(1-q^{(n-1)/2}s_kX)$ on the spherical vector. The monodromy matrices come from a stable lattice (Proposition~\ref{prop:dict-transport}). The Satake parameters at~$\bar w$ being the~$s_k^{-1}$, $r_\pi^c$ and $r_\pi^\vee\chi_\ell^{1-n}$ have equal traces on the Frobenius sheets of split places of degree one, hence on all sheets by the Chebotarev density theorem, and so they are isomorphic~\cite[Proposition~4.1]{Trotabas2009}. By the same argument, $r_\pi$ does not depend on the choice of~$\Pi$ up to isomorphism, as its traces on these sheets are given by~$\pi$. By the weights of $r_\iota(\Pi'_i)$ recalled above, the weights of $r_\iota(\Pi'_i)\otimes\chi_\ell^{-j}$ at the chosen embedding of~$\tau$ are $(n-1)/2$ minus the entries of the infinitesimal character of $\Pi_i\abs{\det}^{(l_i-1)/2-j}$, the shift of~$\Pi'_i$ canceling the weight~$j$ of~$\chi_\ell^{-j}$. These entries make up the infinitesimal character of $\Pi_\infty$, that of~$\pi_\infty$, and duality gives the conjugate embedding. The classes and the action of inertia above~$\ell$ come from the properties of the~$r_\iota(\Pi'_i)$ recalled above. Indeed, the twists~$\chi_\ell^{-j}$ are crystalline, and inertia acts trivially on their periods, so tensoring with them preserves the classes and the action of inertia on~$D_{\mathrm{pst}}$.
\end{proof}

\begin{proposition}\label{prop:prj-good-attachment}
In Proposition~\ref{prop:prj-attachment} let $n=r$, let $\pi$ occur in~$S_m$, and let $\pi_w$, $w\in\Sigma_{01}$, contain the inflation of the representation with polynomial~$P_w$, where the tuple $(P_w)$ corresponds to a representation in~$\Pi_{\mathrm{typ}}$. Then $\Pi$ is cuspidal, and the weights at~$\sigma$ are $(r-1)/2-\epsilon_{\mathrm{CM}}(\sigma)\mathrm{hc}_i(\tau)$, $0\le i<r$, where $\tau$ is the pair of~$\sigma$. At $w\in\Sigma_{01}$, inertia acts through $\bigoplus_{P_w(\alpha)=0}\chi_\alpha$, one Frobenius orbit when $P_w$ is primitive, with zero monodromy: on~$r_\pi$ if $w\nmid\ell$, and on the Weil--Deligne representation of the periods $D_{\mathrm{pcris}}$ if $w\mid\ell$, where $r_\pi$ is potentially crystalline.
\end{proposition}

\begin{proof}
At a place of~$\Sigma_0$ with a primitive, hence irreducible, polynomial~$P_w$, $\pi_w$ is supercuspidal (Lemma~\ref{lem:prj-local-type}), so $\Pi$ has one summand. The rest follows from Proposition~\ref{prop:prj-attachment}(2), Definition~\ref{def:sep-source} and Lemma~\ref{lem:prj-local-type}, Frobenius permuting the~$\chi_\alpha$ through $\alpha\mapsto\alpha^{\abs{k_w}}$.
\end{proof}

\section{Cyclotomic cocycles}\label{sec:cyclotomic}

This section shows that two independent uniformly distributed cocycles in~$\mathrm{Sel}^-_i(\calO,n)$ for an abelian CM field~$E_c$ coincide with probability at least $1/\#(\calO/X_0\calO)$ (Proposition~\ref{prop:cyc-odd-selmer}). The same~$X_0$ works for all coefficient primes, depths, weights and rings covered by that proposition. It follows from sequential tests and means at uniform points. The integer~$X_0$ is made of a class number and values at negative integers of winding transforms of the circle bridge and of moments of the normalized range of the Brownian bridge. The section then constructs representations of~$G_E$ satisfying the conditions of Definition~\ref{def:cyc-row} (Proposition~\ref{prop:cyc-good-rows}). After multiplication by a character and addition of powers of the cyclotomic character, the traces of these representations are those of the Galois representations of the theta lifts at all twists. These identities spread from Frobenius elements by the uniform limiting law of Frobenius classes.

\subsection{Lengths and detection}\label{subsec:cyc-detection}

\begin{samepage}
\begin{proposition}\label{prop:dict-collision}
Let $\calO$ be a discrete valuation ring with uniformizer~$\varpi$ and residue field of $q$ elements. Fix
\begin{gather*}
 A\subseteq B\text{ finitely generated }\calO\text{-modules},\qquad j\ge1,\\
 \mathbf x,\mathbf x'\text{ independent and uniformly distributed on }B/\varpi^jB\,.
\end{gather*}
For example, the points $\mathbf x,\mathbf x'$ may be obtained from labeled exit arcs as in Section~\ref{subsec:dict-exits}. They \textbf{collide} modulo the image of~$A$ if $\mathbf x-\mathbf x'\in(A+\varpi^jB)/\varpi^jB$. The probability of a collision is $q^{-\len_\calO(B/(A+\varpi^jB))}$. This length is nondecreasing in~$j$. Its limit is $\len_\calO(B/A)$, which is infinite unless $B/A$ is torsion.
\end{proposition}
\end{samepage}

\begin{proof}
Given~$\mathbf x'$, the difference $\mathbf x-\mathbf x'$ is uniformly distributed. This follows from invariance of the uniform law. If $B/A\simeq\calO^{s}\oplus\Delta$ with $\Delta$ of finite length, the length is $sj+\len_\calO(\Delta/\varpi^j\Delta)$.
\end{proof}

\begin{lemma}\label{lem:dict-sequential}
Let $\phi_1,\dots,\phi_l$ be homomorphisms from a finite abelian group~$A$ to finite abelian groups. Put $A_0=A$ and $A_i=A_{i-1}\cap\ker\phi_i$. For independent uniformly distributed $\mathbf z,\mathbf z'\in A$, the $i$-th test passes if $\phi_i(\mathbf z)=\phi_i(\mathbf z')$. Given that the first $i-1$ tests pass, the $i$-th passes with probability $1/\#\phi_i(A_{i-1})$. The probability that all tests pass is $\#A_l/\#A$. If $A$ is a module of finite length and the $\phi_i$ are linear, then $\len A=\len A_l+\sum_i\len\phi_i(A_{i-1})$.
\end{lemma}

\begin{proof}
The first $i$ tests pass exactly when the uniformly distributed difference $\mathbf z-\mathbf z'$ lies in~$A_i$. Given that the first $i-1$ tests pass, this difference is uniformly distributed on~$A_{i-1}$. The subgroup~$A_i$ is the kernel of~$\phi_i$ on~$A_{i-1}$.
\end{proof}

Throughout, $\ell$, $\calO$, $\chi_\ell$, $(\calO/\ell^n)(-i)=(\calO/\ell^n\calO)\otimes\calO(-i)$ and cocycles are as in Section~\ref{subsec:prj-galois} and Definition~\ref{def:prj-galois}(2), for the Galois group of any number field, with $v_\calO(\varpi)=1$ and $q_\calO$ the order of the residue field. A cocycle with values in $(\calO/\ell^n)(-i)$ is a cocycle modulo~$\ell^n$. It is \textbf{unramified outside~$\ell$} if it vanishes on the inertia groups at the places not above~$\ell$. Two independent uniformly distributed elements of a finite $\calO$-module~$A$ coincide with probability $q_\calO^{-\len_\calO A}$ (Proposition~\ref{prop:dict-collision}). Thus each length bound below is a lower bound for a coincidence probability.

We recall the statements of class field theory that we use. For a totally imaginary number field~$K$, the Artin map~$\mathrm{Art}_K$, sending uniformizers to geometric Frobenius elements, induces an isomorphism of topological groups from the finite ideles $\A_{K,f}^\times$ modulo the closure of~$K^\times$ onto~$G_K^{\mathrm{ab}}$. This isomorphism maps $\calO_{K_v}^\times$ onto the image of the inertia group at every finite place~$v$, and it restricts on~$K_v^\times$ to the local Artin map~\cite[Ch.~VI, \S\S5--6]{Neukirch1999}. For a finite extension~$\mathbb K$ of~$\Q_p$, the local Artin map $\mathrm{Art}_{\mathbb K}\colon\mathbb K^\times\to G_{\mathbb K}^{\mathrm{ab}}$ maps $\calO_{\mathbb K}^\times$ onto the image of inertia, and every continuous character of~$\mathbb K^\times$ of finite order is the composite with~$\mathrm{Art}_{\mathbb K}$ of a unique continuous character of~$G_{\mathbb K}$~\cite[Ch.~V, \S1]{Neukirch1999}. For $u\in\Z_p^\times$, the element $\mathrm{Art}_{\Q_p}(u)$ acts by $\zeta\mapsto\zeta^u$ on the roots of unity of $p$-power order~\cite[Proposition~4.7(ii) and Definition~4.10]{Yoshida2008}, applied to the multiplicative formal group. Here we take the local and global reciprocity maps in~\cite{Neukirch1999} with the geometric normalization. We also use two consequences. Let $p$ be the residue characteristic at a finite place~$w$ of~$E$. The map $\mathrm{Art}_E$ carries the units of~$E_w$ congruent to~$1$ onto the image of wild inertia at~$w$. Indeed, the image of inertia at~$w$ is that of $\calO_{E_w}^\times$, in which the units congruent to~$1$ form a pro-$p$ subgroup of index prime to~$p$. Wild inertia is a pro-$p$ subgroup of inertia with pro-prime-to-$p$ quotient. So both images are the pro-$p$ Sylow subgroup of the abelian image of inertia. Also $\mathrm{Art}_E(\bar x)=\mathrm c\,\mathrm{Art}_E(x)\,\mathrm c^{-1}$ for a complex conjugation~$\mathrm c$, by transport of structure along the automorphism $x\mapsto\bar x$ of~$E$.

So, for a totally imaginary number field~$K$, a finite abelian quotient of~$G_K$, the deck group of a connected finite cover, is a quotient of a ray class group for a modulus whose principal ray subgroup lies in the kernel of the Artin map to that quotient. Its sheets are labeled by ideles: the sheet of $\mathrm{Art}_K(\alpha)$ by the class of~$\alpha$, and the sheets of inertia at~$v$ by~$\calO_{K_v}^\times$. A homomorphism of~$G_K$ to a finite abelian group is therefore a function of these labels. It is unramified at~$v$ when it is trivial on the inertia sheets at~$v$.

\begin{lemma}[Detection]\label{lem:cyc-detection}
\begin{enumerate}
\item Let $\mathcal E$ be an $\calO$-module of functions from a set~$\Xi$ to a cyclic $\calO$-module~$\mathcal N$. Suppose that, for finitely many $\gamma_j\in\Xi$, the joint evaluation map $z\mapsto(z(\gamma_j))_j$ is injective on~$\mathcal E$. If $n_j$ are nonzero integers with $n_jz(\gamma_j)=0$ for all $z\in\mathcal E$ and all~$j$, then $\mathcal E$ is finite and two independent uniformly distributed elements of~$\mathcal E$ coincide with probability at least $q_\calO^{-v_\calO(\prod_jn_j)}$, that is, $\len_\calO\mathcal E\le v_\calO(\prod_jn_j)$.
\item Let $N_c\ge1$ and let $E'\subseteq\Q(\mu_{N_c})$ be totally imaginary. There is a finite set $S_0=S_0(\ell)\subset G_{E'}$ with the following properties. For every~$\calO$ and all $n,i\ge0$, a cocycle $G_{E'}\to(\calO/\ell^n)(-i)$ that is unramified outside~$\ell$ and vanishes on~$S_0$ is zero. For every integer $U\ge\max(N_c,2)$ with $\ell\le U^2$, this set satisfies $\#S_0\le U^{C_S}$. One may take the absolute integer $C_S=12$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The tests comparing the values at $\gamma_1,\gamma_2,\dots$ (Lemma~\ref{lem:dict-sequential}) detect every nonzero element. The image of the $j$-th test lies in $\mathcal N[n_j]$, whose length is at most $v_\calO(n_j)$.

(2) Let $q_\ell=\ell$ for odd~$\ell$ and $q_2=4$, and put $F=E'_q=E'(\mu_{q_\ell})$, $n_q=[F:\Q]$ and $L_q=\lcm(N_c,q_\ell)$.
Fix a primitive $\ell$-th root $\zeta\in F$.
A continuous character $\eta\colon G_F\to\F_\ell$ unramified away from~$\ell$ cuts out a cyclic extension $L/F$ unramified there.
Hilbert's Theorem~90~\cite{Neukirch1999} gives $\beta\in L^\times$ with $g(\beta)/\beta=\zeta^{\eta(g)}$.
Then $a=\beta^\ell\in F^\times$ satisfies $\ell\mid\operatorname{ord}_v(a)$ at every $v\nmid\ell$, since the ramification index above~$v$ is one.
If two representatives differ by a factor $d^\ell$ for $d\in F^\times$, their roots differ by $d$ times an element of $\mu_\ell\subset F$.
Their conjugate ratios agree, so the class of $a$ modulo $F^{\times\ell}$ determines $\eta$.

For a prime $v\mid\ell$ of~$F$, put $r_v=\operatorname{ord}_v(a)\bmod\ell$ in $\{0,\ldots,\ell-1\}$ and write $(a)=J^\ell\prod_{v\mid\ell}\mathfrak p_v^{r_v}$.
There are at most $\ell^{n_q}$ residue tuples and $h_F$ possibilities for the ideal class of~$J$, where $h_F$ is the class number of~$F$.
With both fixed, two choices of $a$ differ modulo $F^{\times\ell}$ by a global unit.
Dirichlet's unit theorem bounds $\#(\calO_F^\times/(\calO_F^\times)^\ell)$ by $\ell^{r_1+r_2}\le\ell^{n_q}$, where $r_1,r_2$ count the real places and pairs of complex embeddings.
The space of such $\eta$ therefore has dimension at most $2n_q+\log_\ell h_F$.

Point evaluations span its dual, since a character vanishing at every element is zero.
Choose elements of $G_F$ whose evaluations form a basis.
For any cocycle $z$ under consideration, the affine action on $\calO/\ell^n$ has translation $z(g)$ and scalar part $\chi_\ell(g)^{-i}$.
Its image on $G_F$ is a finite $\ell$-group: the translations have $\ell$-power order and the scalars are reductions of units congruent to one modulo~$q_\ell$.
Every $\F_\ell$-character of this image pulls back to one of the characters just tested.
The chosen images generate the affine group in question because every proper subgroup of a finite $\ell$-group lies in a normal subgroup of index~$\ell$.
If $z$ vanishes at the chosen elements, their images fix zero, so $z|_{G_F}=0$.
Adjoin one lift of a generator of the cyclic group $\Gal(F/E')$ to obtain the same test on~$G_{E'}$ for every coefficient ring and all $i,n$.

The class number of a number field~$K_0$ of degree~$n_0$ is at most $(2^{n_0}\abs{\disc K_0})^{n_0+1}$. Indeed, every ideal class contains an integral ideal of norm at most $2^{n_0}\abs{\disc K_0}^{1/2}$. This follows from Minkowski's convex body theorem~\cite[Ch.~III]{Cassels1959}, a first moment at a Haar-distributed point of the torus of a lattice (Lemma~\ref{lem:gau-quotient}(2)), applied to an integral ideal~$\mathfrak b$ in the inverse class and the body $\abs{x_v}\le\rho$, $\rho^{n_0}=2^{n_0}\abs{\disc K_0}^{1/2}\Nm\mathfrak b$. An integral ideal~$I$ of norm~$m$ contains $m\calO_{K_0}$, since $m$ kills the additive quotient $\calO_{K_0}/I$. For each prime ideal $\mathfrak p\mid m$, choose a nonzero class in $I/\mathfrak p I$. The Chinese remainder theorem on~$I$ gives $a\in I$ representing all these classes. At each $\mathfrak p\mid m$ the element~$a$ generates $I_{\mathfrak p}$, and at the other primes $m$ is a unit, so $I=(m,a)$. For fixed $m$, the residue of $a$ modulo $m\calO_{K_0}$ determines this ideal, giving at most $m^{n_0}$ possibilities. With $B=2^{n_0}\abs{\disc K_0}$ the number of classes is therefore at most $\sum_{m=1}^B m^{n_0}\le B^{n_0+1}$. For $U\ge\max(N_c,2)$ and $\ell\le U^2$, $n_q\le L_q\le U^3$ and $\abs{\disc E'_q}\le L_q^{\,n_q}$~\cite[Ch.~2]{Washington1997}, so $\#S_0\le1+2n_q+(n_q+1)n_q(1+\log_2L_q)\le U^{12}$.
\end{proof}

\subsection{Cyclotomic cocycles and the action of complex conjugation}\label{subsec:cyc-odd}

Fix $\Qbar\subset\C$ and let $c\in G_\Q$ be complex conjugation, $N_c\ge1$, $E_c\subseteq\Q(\mu_{N_c})$ a CM field with class number~$h_{E_c}$, and $H=G_{E_c(\mu_{\ell^\infty})}$. For $i\ge1$ and $n\ge0$ let $\mathrm{Sel}^-_i(\calO,n)$ be the $\calO$-module of cocycles $z\colon G_{E_c}\to(\calO/\ell^n)(-i)$ satisfying $z(c\gamma c^{-1})=-z(\gamma)$ for every $\gamma\in G_{E_c}$, unramified outside~$\ell$ and vanishing on $H\cap G_{E_{c,v}}$ for every decomposition group at a place $v\mid\ell$. The sign refers to conjugation of the argument alone. Let $\mathrm{Sel}^-_0(\calO,n)$ be the module of homomorphisms $G_{E_c}\to\calO/\ell^n$ vanishing on all inertia groups. These modules are finite by Lemma~\ref{lem:cyc-detection}(2). For $t_0\ge0$ put $U_0=N_c+t_0+3$ and $C_j=N_cj(j+1)!$. For a Dirichlet character~$\chi$ with primitive character~$\chi^*$, $L(-i,\chi^*)$ is the value at~$-i$ of the entire function of Proposition~\ref{prop:winding-transform} if $\chi^*\ne1$, and $\zeta(-i)$, with~$\zeta$ continued by Theorem~\ref{thm:range}, if $\chi^*=1$.

\begin{lemma}\label{lem:cyc-bernoulli}
Put
\begin{equation}\label{eq:cyc-upsilon}
 \Upsilon=\Bigl\lvert\prod_{1\le i<t_0}\ \prod_{\chi\bmod N_c,\ \chi(-1)=(-1)^{i+1}}C_{i+1}\,L(-i,\chi^*)\Bigr\rvert\,.
\end{equation}
Each factor is a nonzero multiple of the value $\mathcal M_{\chi^*}(-i)$ of a winding transform of the circle bridge or, if $\chi^*=1$, of the moment $\E[Y^{1+i}]$ of the normalized range~$Y$ of the Brownian bridge. The number~$\Upsilon$ is a positive integer. It satisfies $\log\Upsilon\le CU_0^4$.
\end{lemma}

\begin{proof}
If $\chi^*\ne1$, of conductor~$q$ and parity~$\kappa$ with $\kappa-i$ odd, \eqref{eq:completed-L} on~$\C$ gives $L(-i,\chi^*)=(\pi/q)^{(\kappa-i)/2}\mathcal M_{\chi^*}(-i)/\Gamma((\kappa-i)/2)$, and $\mathcal M_{\chi^*}(-i)\ne0$ as its zeros lie in $0<\re s<1$ (Proposition~\ref{prop:winding-transform}). If $\chi^*=1$, then $i$ is odd, and~\eqref{eq:range-xi} at $s=-i$ with the symmetry of Theorem~\ref{thm:range} gives $\zeta(-i)=\E[Y^{1+i}]/(i(i+1)\pi^{i/2}\Gamma(-i/2))$, with $\E[Y^{1+i}]>0$ as $Y>0$. The expression of $L(1-j,\chi^*)$, $j=i+1$, by Bernoulli polynomials~\cite[Ch.~4]{Washington1997}, with $(l+1)!\mathrm B_l\in\Z$ and $\abs{\mathrm B_l}\le2^ll!$, makes $C_jL(1-j,\chi^*)$ an algebraic integer of absolute value at most $N_c^{j+1}(j+1)!\,2^{j+1}j!$, and automorphisms of~$\C$ permute the at most $U_0^2$ factors.
\end{proof}

For the proof of Proposition~\ref{prop:cyc-odd-selmer} below, fix $0<i<t_0$. Let $N'_c$ be the prime-to-$\ell$ part of~$N_c$ and $K'=\Q(\mu_{N'_c})$. Put $b_\ell=1$ for odd~$\ell$ and $b_\ell=2$ for $\ell=2$, $K'_n=K'(\mu_{\ell^{b_\ell+n}})$, $K'_\infty=\bigcup_nK'_n$ and $X_\infty=\varprojlim_n\mathrm{Cl}(K'_n)[\ell^\infty]$, the limit along the norms. Write $\Gal(K'_\infty/\Q)=\mathcal G_0\times\Gamma_\ell$, $\mathcal G_0\simeq\Gal(K'/\Q)\times\mu(\Z_\ell)$, with $\chi_\ell$ identifying $\Gamma_\ell$ with $1+\ell^{b_\ell}\Z_\ell$. Let $\gamma_\ell$ correspond to $u_\ell=1+\ell^{b_\ell}$, and the Teichm\"uller character~$\tilde\omega$ be the projection of~$\chi_\ell$ to~$\mu(\Z_\ell)$. The subgroup fixing $\Q(\mu_{N_c})$ is $\mathcal G_1\times\Gamma_\ell^{\ell^{n_\ell}}$, with $n_\ell=\max(v_\ell(N_c)-b_\ell,0)$ and $\mathcal G_1$ equal to $\mu(\Z_\ell)$ if $v_\ell(N_c)<b_\ell$ and trivial otherwise. Complex conjugation $c$ lies in $\mathcal G_0\smallsetminus\mathcal G_1$. Let $\calO$ contain the roots of unity of order the exponent of $(\Z/N_c\Z)^\times$, hence $\mu_{\ell^{n_\ell}}$ and the values of the characters of~$\mathcal G_0$. Here the two cyclotomic coordinates of an element of $\Gal(K'_\infty/\Q)$ are its action on $\mu_{N'_c}$ and the unit $\chi_\ell\in\Z_\ell^\times$.
For $\ell=2$ the torsion coordinate of this unit is its sign modulo four, and $u_2=5$.
We identify character values through a fixed isomorphism $\C\simeq\Qbar_\ell$. Let $\xi_0$ be the character of $\mathcal G'=\langle c\rangle\times\mathcal G_1$ with $\xi_0(c)=-1$ and $\xi_0=\tilde\omega^{-i}$ on~$\mathcal G_1$. For a character~$\xi$ of~$\mathcal G_0$ let $V_\xi$ be the $\xi$-eigenspace of $\mathrm{Frac}(\calO)\otimes_{\Z_\ell}X_\infty$ and, if $\xi$ extends~$\xi_0$, $D_\xi=\det(u_\ell^{-i\ell^{n_\ell}}-\gamma_\ell^{\ell^{n_\ell}}\mid V_\xi)$. For $\zeta^{\ell^{n_\ell}}=1$ let $\chi_\zeta$ be the character of~$\Gamma_\ell$ with $\chi_\zeta(\gamma_\ell)=\zeta^{-1}$.

We recall three results of Iwasawa theory. The module~$X_\infty$ is finitely generated over~$\Z_\ell$~\cite{FerreroWashington1979}, \cite[\S13.3 and Theorem~13.12]{Washington1997}, so $\Phi_\xi(X)=\det(X-\gamma_\ell\mid V_\xi)$ is defined. For an even character $\chi'\ne1$ of~$\mathcal G_0$, the power series~$\Psi_{\chi'}$ in $X-1$ of~\cite[\S4]{Greenberg1974}, with $\Psi_{\chi'}(u_\ell^s)=L_\ell(s,\chi')$, satisfies $\Psi_{\chi'}(\zeta u_\ell^{-i})=(1-\chi^*(\ell)\ell^{i})L(-i,\chi^*)$ for $i\ge1$, $\zeta^{\ell^{n_\ell}}=1$ and the Dirichlet character $\chi=\chi'\tilde\omega^{-1-i}\chi_\zeta$~\cite[\S4, (5)--(7), (11)]{Greenberg1974}. Finally, by the main conjecture of Iwasawa theory over~$\Q$, for a character~$\xi$ of~$\mathcal G_0$ extending~$\xi_0$, $\Phi_\xi=1$ if $\xi=\tilde\omega$, and otherwise $\Phi_\xi$ and $\Psi_{\tilde\omega\xi^{-1}}/2$ differ by a unit of $\calO[[X-1]]$~\cite[Theorem~3.2]{Greither1992}, in the normalization of~\cite[p.~452]{Greither1992} (for odd~$\ell$ this is~\cite[Ch.~I, \S9, p.~214]{MazurWiles1984}).

\begin{proposition}\label{prop:cyc-odd-selmer}
Let $t_0\ge0$, let $U_0$ and~$\Upsilon$ be as in Lemma~\ref{lem:cyc-bernoulli} and $C_S$ as in Lemma~\ref{lem:cyc-detection}, and put $d_c=\varphi(N_c)$, $n_*=U_0^{C_S}$ and
\begin{equation*}\label{eq:cyc-X0}
 X_0=h_{E_c}\,\bigl(8d_c^2\Upsilon\bigr)^{n_*}\,.
\end{equation*}
\begin{enumerate}
\item The positive integer~$X_0$ depends only on $N_c$, $t_0$ and~$E_c$. It satisfies $\log(X_0/h_{E_c})\le U_0^{C}$.
\item For every prime~$\ell$, every~$\calO$ containing the roots of unity of order the exponent of $(\Z/N_c\Z)^\times$, every $0\le i<t_0$ and every $n\ge0$, two independent uniformly distributed elements of $\mathrm{Sel}^-_i(\calO,n)$ coincide with probability at least $1/\#(\calO/X_0\calO)$. Equivalently, $\len_\calO\mathrm{Sel}^-_i(\calO,n)\le v_\calO(X_0)$.
\item The field~$E$ of Section~\ref{sec:data} lies in $\Q(\mu_{N_1d})$. For $(N_c,t_0,E_c)=(N_1d,t_r,E)$, the bound is $\log X_0\le x^{O(1)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) follows from Lemma~\ref{lem:cyc-bernoulli}. In~(2), for $i=0$, the elements of $\mathrm{Sel}^-_0(\calO,n)$ factor through the class group of~$E_c$ by class field theory. Lemma~\ref{lem:cyc-detection}(1) at generators of the cyclic factors of its $\ell$-part, with their orders as the~$n_j$, gives the bound, as $\prod_jn_j\mid h_{E_c}$. For $i\ge1$, an integer made of values of winding transforms kills $\mathrm{Sel}^-_i(\calO,n)$, after which detection bounds the length for small~$\ell$, and eigenspaces for large~$\ell$.

First put $M=\calO\otimes_{\Z_\ell}(X_\infty/X_\infty^{\mathrm{tors}})$ and $M_\xi=M\cap V_\xi$.
By the theorem of Ferrero and Washington~\cite{FerreroWashington1979}, $M$ is a finite free lattice in $\mathrm{Frac}(\calO)\otimes_{\Z_\ell}X_\infty$.
Clearing the denominator of a vector in $V_\xi$ puts it in $M_\xi$.
The commuting generator $\gamma_\ell$ preserves $M_\xi$, so its characteristic polynomial there is the monic integral polynomial~$\Phi_\xi$ defined above.

Write $s=\ell^{n_\ell}$.
For $\xi$ extending $\xi_0$ and $\zeta^s=1$, the character $\chi=\xi^{-1}\tilde\omega^{-i}\chi_\zeta$ kills $\mathcal G_1$ and $\Gamma_\ell^s$.
It therefore descends to $(\Z/N_c\Z)^\times$, with $\chi(-1)=(-1)^{i+1}$.
Its restriction to $\mathcal G_0$ recovers $\xi$ since $\tilde\omega$ is fixed, and its value at $\gamma_\ell$ is $\zeta^{-1}$.
Distinct pairs thus index distinct character factors in~\eqref{eq:cyc-upsilon}, counted with their multiplicities even when their values agree.
If $\xi=\tilde\omega$, then $\Phi_\xi=1$, as recalled above, and so $D_\xi=1$.
Otherwise, $\chi'=\tilde\omega\xi^{-1}$ is even and nonprincipal.
In the variable $T=X-1$, the main conjecture~\cite[Theorem~3.2]{Greither1992} gives $\Psi_{\chi'}(1+T)=2U(T)\Phi_\xi(1+T)$ with $U\in\calO[[T]]^\times$.
At $T=\zeta u_\ell^{-i}-1\in\mathfrak m_\calO$, the value of $U$ is a unit.
The Euler factor $1-\chi^*(\ell)\ell^i$ is also a unit, since $i>0$.
The interpolation property~\cite[\S4, (5)--(7), (11)]{Greenberg1974} and Lemma~\ref{lem:cyc-bernoulli} give
\[
 v_\calO\bigl(\Phi_\xi(\zeta u_\ell^{-i})\bigr)
 \le v_\calO\bigl(C_{i+1} L(-i,\chi^*)\bigr)<\infty.
\]
The factor two only lowers the valuation of $\Phi_\xi(\zeta u_\ell^{-i})$, also when $\ell=2$.
Factoring $X^s-u_\ell^{-is}$ gives $D_\xi=\pm\prod_{\zeta^s=1}\Phi_\xi(\zeta u_\ell^{-i})$, so $D_\xi\ne0$.
All the other factors in~\eqref{eq:cyc-upsilon} are integral, hence $\sum_\xi v_\calO(D_\xi)\le v_\calO(\Upsilon)$.

Second, $(1-c)T=0$ for every finite subgroup $T\subseteq X_\infty$ stable under $\Gal(K'_\infty/\Q)$. Let $1\le s<s'$, $I$ a fractional ideal of~$K'_s$ with $I\calO_{K'_{s'}}=(\alpha_0)$, and $\alpha_1=\alpha_0/c(\alpha_0)$. For $\gamma\in G_{s',s}=\Gal(K'_{s'}/K'_s)$, $k(\gamma)=\gamma(\alpha_1)/\alpha_1$ is a root of unity by Kronecker's theorem~\cite[Ch.~I, \S7]{Neukirch1999} ($c$ commutes with the embeddings of the abelian field~$K'_{s'}$), and the cocycle~$k$ is a coboundary. On the roots of unity of order prime to~$\ell$, written additively, the mean $y=\E[k(\mathbf g)]$ at a uniformly distributed $\mathbf g\in G_{s',s}$ satisfies $\gamma y=y-k(\gamma)$, as $\gamma\mathbf g$ is again uniform. On $\mu_{\ell^{b_\ell+s'}}$ a generator acts by some~$u_0$ with $v_\ell(u_0-1)=b_\ell+s\ge2$, and a cocycle is given by its value~$\beta$ at the generator. This value is killed by $\sum_{e<\ell^{s'-s}}u_0^e=\ell^{s'-s}\E[u_0^{\mathbf U}]=\ell^{s'-s}\prod_{e'}\E[u_0^{\ell^{e'}\mathbf D_{e'}}]$, for~$\mathbf U$ uniformly distributed below~$\ell^{s'-s}$ with independent uniform base-$\ell$ digits~$\mathbf D_{e'}$. These means are $\equiv1\pmod\ell$, so~$\beta$ lies in the subgroup of order~$\ell^{s'-s}$, the image of $u_0-1$. So $\alpha_1$ is a root of unity times an element of~$K'_s$, and $I/c(I)$ is principal. If $\Gal(K'_\infty/K'_s)$ fixes~$T$ and $\ell^{s'-s}T=0$, then for $g\in T$ the extension of $g_s=\Nm_{s',s}g_{s'}$ to~$K'_{s'}$ is $\ell^{s'-s}g_{s'}=0$, so $(1-c)g_s=0$ for large~$s$, hence for all~$s$.

Let $z\in\mathrm{Sel}^-_i(\calO,n)$. As $\chi_\ell$ is trivial on~$H$, $\phi=z|_H$ is a homomorphism, equivariant through~$\chi_\ell^{-i}$ and satisfying $\phi(chc^{-1})=-\phi(h)$ for $h\in H$, with $[\gamma,c]\in H$ and $\phi([\gamma,c])=2z(\gamma)$. Put $H'=G_{K'_\infty}$ and $B=\calO/\ell^n$.
The groups $G_{K'_j}$ for sufficiently large $j$ lie in $G_{E_c}$ and decrease to $H'$.
By compactness some $G_{K'_j}$ lies in the open kernel of the scalar action on~$B$.
For one absolute inertia group $I$ at each place of $E_c$ over~$\ell$, the closed set $I\smallsetminus\ker\pi$ misses $H'$, where $\pi$ is the finite affine action defined by~$z$.
Indeed, $I\cap H'$ lies in the local decomposition group on which the defining condition gives $z=0$.
Enlarging $j$ ensures that $G_{K'_j}$ misses all these closed sets.
Both $G_{K'_j}$ and $\ker\pi$ are normal in $G_{E_c}$, so the same holds for all the conjugate inertia groups.
Away from~$\ell$, unramifiedness is already part of the definition.
Thus $z|_{G_{K'_j}}$ is an everywhere unramified homomorphism to~$B$.

By class field theory, this homomorphism factors through $\mathrm{Cl}(K'_j)[\ell^\infty]$, since $\ell^n B=0$.
For primes $w\mid v$ in two layers, put $f=[k_w:k_v]$.
A geometric Frobenius at~$w$ and the $f$-th power of one at~$v$, taken at the same absolute prime, agree modulo inertia at~$v$ since $\#k_w=(\#k_v)^f$.
Their ordinary Artin classes agree, and $\Nm(w)=v^f$.
Conjugation transports a prime and its geometric Frobenius together.
Both comparisons take place in unramified class fields, so they hold at every prime of the upper layer. Since prime ideal classes generate its class group, the ordinary Artin maps commute with norms and conjugation~\cite[Ch.~VI, \S\S5--6]{Neukirch1999}, \cite[\S13.3]{Washington1997}.
They give a surjection $H'\to X_\infty$ by compactness. A compatible sequence of classes prescribes closed conditions on $G_\Q$, and any finite set of these is realized at its highest layer by surjectivity there.
Composing the class-group character at level~$j$ with the projection from~$X_\infty$ therefore gives the unique map $\phi_\infty\colon X_\infty\to B$ through which $z|_{H'}$ factors.
Equivariance and oddness give $\phi_\infty(\gamma g)=\xi_0(\gamma)\phi_\infty(g)$ on~$\mathcal G'$ and $\phi_\infty(\gamma_\ell^{\ell^{n_\ell}}g)=u_\ell^{-i\ell^{n_\ell}}\phi_\infty(g)$. By the second claim, $2\phi_\infty=\phi_\infty\circ(1-c)$ factors through a map~$\phi_{M}$ on $M$, which kills $(u_\ell^{-i\ell^{n_\ell}}-\gamma_\ell^{\ell^{n_\ell}})M_\xi$ on $M_\xi=M\cap V_\xi\supseteq e_\xi M$, $e_\xi=\sum_{\gamma\in\mathcal G_0}\xi(\gamma)^{-1}\gamma$. By the adjugate, $D_\xi\phi_{M}\circ e_\xi=0$, hence $\Upsilon\phi_{M}\circ e_\xi=0$, for every~$\xi$ extending~$\xi_0$. A uniformly distributed such~$\boldsymbol\xi$, on a coset of the characters trivial on~$\mathcal G'$, has $\E[\boldsymbol\xi(\gamma)^{-1}]=\xi_0(\gamma)^{-1}\ind_{\mathcal G'}(\gamma)$ (Lemma~\ref{lem:dict-phase}(1)), so $\sum_\xi\phi_{M}\circ e_\xi=\abs{\mathcal G_0}\phi_{M}$ and $2\abs{\mathcal G_0}\Upsilon\phi_\infty=0$. The $\ell$-part of $\abs{\mathcal G_0}=\varphi(N'_c)\abs{\mu(\Z_\ell)}$ divides $2d_c$, so $4d_c\Upsilon$ kills $\phi$ on $H'$.
For $h\in H$, its restriction to $\Q(\mu_{N_c})$ has order dividing $d_c$, hence $h^{d_c}\in H'$.
Since $\phi(h^{d_c})=d_c\phi(h)$, the commutator formula $\phi([\gamma,c])=2z(\gamma)$ now gives $8d_c^2\Upsilon z=0$.

If $\ell\le U_0$, Lemma~\ref{lem:cyc-detection}(1) at the set~$S_0$ of Lemma~\ref{lem:cyc-detection}(2) ($E'=E_c$, $U=U_0$, all $n_j=8d_c^2\Upsilon$) gives the bound $n_*v_\calO(8d_c^2\Upsilon)\le v_\calO(X_0)$. If $\ell>U_0$, then $\ell\nmid2d_c\abs{\mathcal G_0}$, $z\mapsto\phi_{M}$ is injective, and the means $\pi_\xi g=\E[\xi(\mathbf g)^{-1}\mathbf gg]$ at a uniformly distributed $\mathbf g\in\mathcal G_0$ split $M=\bigoplus_\xi(M\cap V_\xi)$, as $\gamma\pi_\xi=\xi(\gamma)\pi_\xi$ ($\gamma\mathbf g$ is again uniform) and $\sum_\xi\pi_\xi=1$ (Lemma~\ref{lem:dict-phase}(1)). The map~$\phi_{M}$ vanishes on the summands with $\xi$ not extending~$\xi_0$, where $\xi_0^{-1}\xi$ has mean zero on~$\mathcal G'$. So $\mathrm{Sel}^-_i(\calO,n)$ embeds in $\bigoplus_\xi\Hom_\calO\bigl(M_\xi/(u_\ell^{-i\ell^{n_\ell}}-\gamma_\ell^{\ell^{n_\ell}})M_\xi,\calO/\ell^n\bigr)$, the sum over the~$\xi$ extending~$\xi_0$. This module has length at most $\sum_\xi v_\calO(D_\xi)\le v_\calO(\Upsilon)$. Indeed, by Proposition~\ref{prop:dict-collision}, two independent uniformly distributed elements of $M_\xi/\varpi^jM_\xi$ collide modulo the image of $(u_\ell^{-i\ell^{n_\ell}}-\gamma_\ell^{\ell^{n_\ell}})M_\xi$ with probability $q_\calO^{-v_\calO(D_\xi)}$ for large~$j$, the length being $\sum\min(j,a)$ over the elementary divisors~$\varpi^a$.

(3) As $d\equiv3\pmod4$ is prime, $\sqrt{-d}\in\Q(\mu_d)$, so $E=K(\zeta_{N_1})\subseteq\Q(\mu_{N_1d})$. Then (1), Lemma~\ref{lem:sizes}(2),(3) and the class number bound in the proof of Lemma~\ref{lem:cyc-detection} ($[E:\Q]=2n_F$, $\abs{\disc E}=\mathrm{rd}_E^{\,2n_F}$) give $\log X_0\le x^{O(1)}$.
\end{proof}

\subsection{Twists of semisimple Galois representations}\label{subsec:cyc-rows}

By Proposition~\ref{prop:dict-transport}, modulo every~$\ell^n$ the reductions of integral models of finitely many continuous representations of~$G_E$ give monodromy matrices on one connected finite cover, evaluated at the terminal sheet of a closed bridge. So each trace identity below is, modulo every~$\ell^n$, an identity between traces of monodromy matrices on the sheet of~$\gamma$. Such an identity between characters or traces holds on~$G_E$ if it holds at the Frobenius elements of almost all places of prime norm. Indeed, these places have Dirichlet density one: the other places are finitely many or of degree at least two, and they contribute a bounded sum $\sum_v\Nm v^{-s}$ as $s\downarrow1$. Hence, by the Chebotarev density theorem~\cite[Ch.~VII, Theorem~(13.4)]{Neukirch1999}, modulo every~$\ell^n$ every deck transformation of the cover is the image of a Frobenius element at one of these places. Fix $(\ell,\iota)$, $\iota\colon\C\simeq\Qbar_\ell$, and let $v_\ell(\ell)=1$. The notation of Section~\ref{subsec:prj-pairs} is in force. Here $\tau_\sigma\in\mathcal{P}$ is the pair of an embedding~$\sigma$ of~$E$, and $\mathrm{wt}_\tau(\mu)$ the weight at~$\tau$ of a character~$\mu$ of $[\U(1)]$. For a lattice~$\Lambda$ in~$\mathcal Q_{\rm pcris}$ for~$G_{E_v}$, $v\mid\ell$, inertia acts on $D_{\rm pcris}(\Lambda)=\bigcup_{\mathbb K'}(B_{\rm cris}\otimes_{\Z_\ell}\Lambda)^{G_{\mathbb K'}}$, over the finite extensions~$\mathbb K'$ of~$E_v$.

\begin{definition}\label{def:cyc-avatar}
An \textbf{algebraic Hecke character} of infinity type $(m_\sigma)_\sigma\in\Z^{\Hom(E,\C)}$ is a character~$\lambda_0$ of~$\A_{E,f}^\times$ with open kernel and $\lambda_0(\alpha)=\prod_\sigma\sigma(\alpha)^{-m_\sigma}$ for $\alpha\in E^\times$. Its \textbf{$\ell$-adic avatar} is the continuous character $\lambda\colon G_E\to\Qbar_\ell^\times$ whose value on the sheet labeled by an idele~$\alpha$ is given by
\begin{equation}\label{eq:cyc-avatar}
 \lambda(\mathrm{Art}_E(\alpha))=\iota(\lambda_0(\alpha))\prod_\sigma(\iota\circ\sigma)(\alpha_\sigma)^{m_\sigma}\qquad(\alpha\in\A_{E,f}^\times)\,.
\end{equation}
The component~$\alpha_\sigma$ is taken at the place above~$\ell$ induced by~$\iota\circ\sigma$. For a twist~$\vartheta$ write $\psi_\vartheta$ for the $\ell$-adic avatar of the inverse character $\alpha\mapsto\vartheta(\alpha/\bar\alpha)^{-1}$.
\end{definition}

The open kernel of $\lambda_0$ makes $\iota\circ\lambda_0$ locally constant.
For each $\sigma$, the image of $E$ under $\iota\circ\sigma$ lies in the finite extension $\Q_\ell((\iota\circ\sigma)(E))$ of~$\Q_\ell$.
Completeness of this extension gives a continuous embedding of $E_{v_\sigma}$ extending $\iota\circ\sigma$, where $v_\sigma$ is the induced place.
Thus every factor in~\eqref{eq:cyc-avatar} is continuous.
On $E^\times$ the local powers cancel the prescribed value of $\lambda_0$, so the character is trivial on the closure of $E^\times$ and descends uniquely by class field theory.
For a rational $x\in E^\times$, $x/\bar x$ is a rational norm-one point. Since $\vartheta$ is trivial at infinity, its finite value on this point is one.
Thus the Hecke character defining~$\psi_\vartheta$ has infinity type zero.
The $\ell$-adic avatar of~$\abs\cdot_E$, of infinity type $(1)_\sigma$, is~$\chi_\ell$, as both take the value $\abs{k_w}^{-1}$ at $\Frob_w=\mathrm{Art}_E(\varpi_w)$, $w\nmid\ell$. Above~$\ell$ we use the following criterion. Let $\mathbb K$ be a finite extension of~$\Q_\ell$, and let integers~$m_\sigma$ be indexed by the embeddings $\sigma\colon\mathbb K\to\Qbar_\ell$. A continuous character of~$G_{\mathbb K}$ with value $\prod_\sigma\sigma(u)^{m_\sigma}$ on the sheet of $\mathrm{Art}_{\mathbb K}(u)$ for every $u\in\calO_{\mathbb K}^\times$ lies in~$\mathcal Q_{\rm cris}$, with weight~$-m_\sigma$ at~$\sigma$ (sign of Definition~\ref{def:prj-classes}). Indeed, let $\chi_{\mathbb K}$ be the Lubin--Tate character of a uniformizer. Yoshida uses geometric Frobenius. For a unit~$u$, taking $x=u$ and $j=0$ in~\cite[Proposition~4.7(ii) and Definition~4.10]{Yoshida2008} gives $\chi_{\mathbb K}(\mathrm{Art}_{\mathbb K}(u))=u$. Thus the given character differs from $\prod_\sigma(\sigma\circ\chi_{\mathbb K})^{m_\sigma}$ by an unramified character. The criterion follows from~\cite[Lemma~A.4(2), Definition~A.5 and Proposition~A.14, pp.~653--654, 659]{AnconaMarmora} and~\cite[Exp.~III, \S5.1.5 and Theorem~5.1.7(i),(ii), pp.~156--158]{Fontaine1994b}.

\begin{lemma}\label{lem:cyc-avatars}
Let $v\mid\ell$ be a place of~$E$, $\mathbb K=E_v$, and $\lambda$ the restriction to~$G_{\mathbb K}$ of the $\ell$-adic avatar of an algebraic Hecke character~$\lambda_0$ of infinity type $(m_\sigma)_\sigma$. The character~$\lambda$ lies in~$\mathcal Q_{\rm pcris}$. If $\lambda_0$ is trivial on~$\calO_{\mathbb K}^\times$, then $\lambda$ lies in~$\mathcal Q_{\rm cris}$. Its weight at each~$\iota\circ\sigma$ inducing~$v$ is $-m_\sigma$. For a lattice~$\Lambda$ in~$\mathcal Q_{\rm pcris}$, the tensor product $\lambda\otimes\Lambda$ lies in~$\mathcal Q_{\rm pcris}$. It lies in~$\mathcal Q_{\rm cris}$ if $\Lambda$ and~$\lambda$ do. Its weights are those of~$\Lambda$ shifted by those of~$\lambda$. Multiplication of periods identifies $D_{\rm pcris}(\lambda\otimes\Lambda)$ with the tensor product of $D_{\rm pcris}(\lambda)$ and $D_{\rm pcris}(\Lambda)$, and an element of the inertia group with image $\mathrm{Art}_{\mathbb K}(\alpha)$ in~$G_{\mathbb K}^{\mathrm{ab}}$, $\alpha\in\calO_{\mathbb K}^\times$, acts on $D_{\rm pcris}(\lambda)$ as the scalar~$\iota\lambda_0(\alpha)$.
\end{lemma}

\begin{proof}
The value of~$\lambda$ on the sheet of $\mathrm{Art}_{\mathbb K}(u)$, $u\in\calO_{\mathbb K}^\times$, is $\iota\lambda_0(u)\prod_\sigma(\iota\circ\sigma)(u)^{m_\sigma}$. Hence $\lambda=\lambda_{\rm alg}\lambda_{\rm fin}$, where $\lambda_{\rm fin}$ has finite order, value $\iota\lambda_0(u)$ there and value~$1$ at $\mathrm{Art}_{\mathbb K}(\varpi_v)$, $\varpi_v$ a uniformizer (local class field theory), and $\lambda_{\rm alg}$ lies in~$\mathcal Q_{\rm cris}$ with weight~$-m_\sigma$ at~$\iota\circ\sigma$ by the criterion recalled before the lemma. Choose a finite Galois extension~$\mathbb K_1$ of~$\mathbb K$, with maximal unramified subfield~$\mathbb K_{1,0}$, such that $G_{\mathbb K_1}\subseteq\ker\lambda_{\rm fin}$ and $\Lambda$ lies in~$\mathcal Q_{\rm cris}$ over~$\mathbb K_1$ ($\mathbb K_1=\mathbb K$ if $\lambda,\Lambda$ lie in~$\mathcal Q_{\rm cris}$). On~$G_{\mathbb K_1}$ we have $\lambda=\lambda_{\rm alg}$. The assertions follow from the behavior of the periods fixed by~$G_{\mathbb K_1}$ under restriction (for a member of~$\mathcal Q_{\rm cris}$ they are spanned over~$\mathbb K_{1,0}$ by those fixed by~$G_{\mathbb K}$), tensor products over $\mathbb K_{1,0}\otimes_{\Z_\ell}\calO$ and filtrations~\cite{Fontaine1994a}, \cite[Exp.~III, \S\S5.1.2, 5.1.6--5.1.7, 5.6.7--5.6.8]{Fontaine1994b}, and from $\mathcal Q_{\rm pcris}\subseteq\mathcal Q_{\rm dR}$~\cite[Th.~5.6.7(ii), Rem.~5.6.8(iii)]{Fontaine1994b}, which gives~$\lambda$ weights over~$\mathbb K$. A step of inertia fixes~$\mathbb K_{1,0}$ and acts on the periods of~$\lambda$ through its value under~$\lambda_{\rm fin}$. The union over~$\mathbb K_1$ gives~$D_{\rm pcris}$, with tensor products over the union of the rings $\mathbb K_{1,0}\otimes_{\Z_\ell}\calO$.
\end{proof}

At $w\in\Sigma_{01}$ let $q_w=\abs{k_w}$, $p$ the residue characteristic and $\mathrm{red}_w$ the reduction of units of~$\overline E_w$ to~$\overline\F_p^\times$. For $n\ge1$ the \textbf{fundamental character of level $n!$} is $\omega_{w,n!}(\varsigma)=\mathrm{red}_w(\varsigma(\varpi')/\varpi')$ on the inertia group at~$w$, where $\varpi'^{\,q_w^{n!}-1}$ is a uniformizer of~$E_w$. Here $q_w=p$ as the primes $p_0,p_1$ split completely in~$E$. Define $\langle\varsigma\rangle_n\in\Z/(q_w^{n!}-1)\Z$ by $t_p(\omega_{w,n!}(\varsigma))=e^{2\pi i\langle\varsigma\rangle_n/(q_w^{n!}-1)}$. A \textbf{tame generator}~$\varsigma_w$ is an element of an inertia group at~$w$ generating the tame quotient topologically ($\langle\varsigma_w\rangle_n$ is a unit for every~$n$). An \textbf{integral model} over~$\calO$ of a continuous $R\colon G_E\to\GL_n(\Qbar_\ell)$ is a continuous homomorphism $G_E\to\GL_n(\calO)$ conjugate to~$R$. By the Baire category theorem, integral models exist over all sufficiently large~$\calO$.

\begin{definition}\label{def:cyc-row-type}
For $1\le n\le r$ and $0\le t\le t_r$ let $\mathfrak W_{n,t}$ consist of the families $\mathcal J=(\mathcal J(\sigma))_\sigma$ of finite multisets of integers indexed by the embeddings $\sigma\colon E\to\C$ for which there is an integer $0\le j\le m$ such that the following conditions hold for every~$\sigma$.
\begin{enumerate}[label=(\roman*)]
\item Every $u\in\mathcal J(\sigma)$ satisfies $r^8\le2\abs u\le2r^{16}$ or $\abs{\epsilon_{\mathrm{CM}}(\sigma)u+w_j(\tau_\sigma)}\le t_r$.
\item $k\cdot\#\{u\in\mathcal J(\sigma):\abs u\le2r^{16}\}\le nm$.
\item $\mathcal J(\sigma)$ and~$\mathcal J(\bar\sigma)$ together contain at most~$n$ negative elements, counted with multiplicity.
\end{enumerate}
The parameter~$t$ records the length of the accompanying scalar string $0,\ldots,t-1$ used in Section~\ref{sec:local}. Conditions (i) to (iii) concern only the multisets~$\mathcal J(\sigma)$.
\end{definition}

\begin{definition}\label{def:cyc-column}
Let $n\ge1$ and $\kappa\ge0$ be integers and $\mathcal J$ a family of multisets of integers indexed by the embeddings of~$E$ in~$\C$. We impose the following duality and local conditions with parameters $(n,\kappa,\mathcal J)$ on a continuous semisimple representation $R\colon G_E\to\GL_n(\Qbar_\ell)$.
\begin{enumerate}[label=(\arabic*)]
\item For $\gamma\in G_E$, $\tr R(c\gamma c^{-1})=\chi_\ell(\gamma)^{-(\kappa-1)_+}\tr R(\gamma^{-1})$, where $(\kappa-1)_+=\max(\kappa-1,0)$.
\item At every place~$v$ above~$\ell$, the restriction of~$R$ to~$G_{E_v}$ lies in~$\mathcal Q_{\rm pcris}$, and in~$\mathcal Q_{\rm cris}$ if $v\notin S_{01}$, with weights~$\mathcal J(\sigma)$ at the~$\iota\circ\sigma$ inducing~$v$, and at every place~$v$ not above~$\ell$ the image $R(I_v)$ of inertia is finite, and trivial if $v\notin S_{01}$.
\end{enumerate}
Given $P_w\in k_w[X]$ of degree~$n$ for $w\in\Sigma_{01}$, the inertia polynomial identities for~$(P_w)_w$ are, for every $w\in\Sigma_{01}$ and~$\varsigma$ in an inertia group at~$w$,
\begin{equation}\label{eq:cyc-label}
 \prod_\beta\bigl(R_w(\varsigma)-\iota(t_p(\beta)^{\langle\varsigma\rangle_n})\bigr)=0\,,
\end{equation}
the product over the roots~$\beta$ of~$P_w$ with multiplicity, where $R_w(\varsigma)$ is $R(\varsigma)$ if $w\nmid\ell$ and the action of~$\varsigma$ on $D_{\rm pcris}$ of~$R|_{G_{E_w}}$ if $w\mid\ell$.
\end{definition}

\begin{definition}\label{def:cyc-row}
Let $1\le n\le r$ and $0\le t\le t_r$. Write $\mathcal R_{n,t}$ for the class of continuous semisimple representations $R\colon G_E\to\GL_n(\Qbar_\ell)$ satisfying (1) and~(2) of Definition~\ref{def:cyc-column} for $(n,t,\mathcal J)$ with $\mathcal J\in\mathfrak W_{n,t}$, subject also to the four conditions below. Here $c_\ell$ is as in Definition~\ref{def:prj-pairs}.
\begin{enumerate}[label=(R\arabic*)]
\item At every place above $p_0p_1$ and not above~$\ell$, the image of inertia has order prime to the residue characteristic, and at every $w\in\Sigma_{01}$ not above~$\ell$, every tame generator satisfies $v_\ell\det(R(\varsigma_w)-1)\le nc_\ell$ and $v_\ell\det(R(c\varsigma_w^{-1}c^{-1})-1)\le nc_\ell$.
\item For every sufficiently large~$\calO$, the image of every integral model of~$R$ over~$\calO$ spans $\mathrm M_n(\calO)$ over~$\calO$.
\item For some $i\in\{0,1\}$ and $\gamma\in G_E$ with $\chi_\ell(\gamma)=p_i^n$, the matrix $R(\gamma)$ is scalar.
\item For some~$\varsigma$ in an inertia group at a place above $p_0p_1$ and not above~$\ell$, $R(\varsigma)=y\cdot1$ with $y^{j\ell^{i'}}-1$ a unit for all $1\le j\le4n+2$ and $i'\ge0$.
\end{enumerate}
\end{definition}

For the data~$\mathcal D$ of a theta lift (Definition~\ref{def:prj-apt}), the class we use is $\mathcal R_{n_{\mathcal D},t_{\mathcal D}}$.

\begin{lemma}\label{lem:cyc-matrix-span}
\begin{enumerate}
\item For a prime power $q_0\equiv1\pmod9$, a power $n>1$ of~$3$, a generator~$\xi'$ of~$\F_{q_0^n}^\times$, every prime~$\ell$ and $i'\ge0$, the $\xi'^{\,\ell^{i'}q_0^l}$, $0\le l<n$, are distinct.
\item If $B_{\mathrm t}^2\mid q'-1$ and $\alpha'\in\F_{q'}^\times$ has $\alpha'^{\,B_{\mathrm t}}=1$, multiplication by~$\alpha'$ maps generators of~$\F_{q'^n}^\times$ to generators.
\item If an $n$-dimensional representation~$R$ of a group over~$\Qbar_\ell$ has $R(\gamma')^{-1}R(\varsigma)R(\gamma')=R(\varsigma)^{q_0}$, $q_0\in\Z$, and $R(\varsigma)$ has an eigenvalue $\zeta\in\calO$ with $\zeta^{q_0^l}-\zeta^{q_0^{l'}}\in\calO^\times$ for $0\le l<l'<n$, then on every stable $\calO$-lattice the $\calO$-span of the image is the full endomorphism ring, and $R(\gamma')^n$ is scalar.
\item A root of a monic squarefree polynomial of degree~$n$ over~$\F_{q'}$ with nonzero constant term lies in~$\F_{q'^l}^\times$ for some $l\le n$, so its order divides $q'^l-1$ and $q'^{\,n!}-1$. If $\zeta_1\ne\zeta_2$ are $N'$-th roots of unity in~$\Qbar_\ell$, then $1-\zeta_1/\zeta_2$ divides~$N'$, so $1-\zeta'$ is a unit for every root of unity~$\zeta'$ whose order is not a power of~$\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For~$\mathbf U$ uniformly distributed below~$3^e$, with independent uniform base-$3$ digits~$\mathbf D_{e'}$, $(q_0^{3^e}-1)/(q_0-1)=3^e\E[q_0^{\mathbf U}]=\prod_{e'<e}3\E[q_0^{3^{e'}\mathbf D_{e'}}]$, a product of factors $1+x+x^2\equiv3\pmod9$, $x=q_0^{3^{e'}}$. Hence $v_3(q_0^{3^e}-1)=v_3(q_0-1)+e$, and $q_0$ has order~$n$ modulo the prime-to-$\ell$ part of $q_0^n-1$, through $3^{v_3(q_0^n-1)}$ if $\ell\ne3$ and a prime factor $p'\ne3$ of $1+q_0^{n/3}+q_0^{2n/3}>3$ if $\ell=3$. (2) For a generator~$\xi'$ of~$\F_{q'^n}^\times$ we have $\alpha'=\xi'^{\,s}$ with $(q'^n-1)/B_{\mathrm t}\mid s$, so $1+s$ is prime to $q'^n-1$, as $B_{\mathrm t}^2\mid q'^n-1$. (3) Put $A=R(\varsigma)$, $S=R(\gamma')$ and $\lambda_l=\zeta^{q_0^l}$. If $Av=\zeta v$ with $v\ne0$, then $S^lv$ has eigenvalue $\lambda_l$. For $0\le l<n$ these eigenvalues are distinct, so these vectors form a basis. The invertible operator $S$ therefore permutes the eigenlines in one cycle. Its $n$-th power is scalar since it preserves each line and commutes with $S$. On a stable $\calO$-lattice the Lagrange projectors $P_l=\prod_{j\ne l}(A-\lambda_j)/(\lambda_l-\lambda_j)$ belong to the $\calO$-span of the group image: the eigenvalues are integral units because $A$ and $A^{-1}$ preserve the lattice, and every denominator is a unit by hypothesis. Each projector splits off a free rank-one summand, since a finitely generated projective module over the local ring $\calO$ is free. Choose a generator $u$ of the first summand. In the lattice basis $u,Su,\dots,S^{n-1}u$, the operators $S^iP_0 S^{-j}$ are all the matrix units, hence span the endomorphism ring. (4) If $z$ is a root of the given polynomial, its minimal polynomial divides that polynomial and has degree $1\le l\le n$. Thus $\F_{q'}(z)$ has $q'^l$ elements, and $z\ne0$ by the nonzero constant term. Its order divides $q'^l-1$, which divides $q'^{\,n!}-1$ since $l\mid n!$. For $\zeta''=\zeta_1/\zeta_2\ne1$ the character $l\mapsto\zeta''^{\,l}$ of $\Z/N'\Z$ has mean zero at a uniformly distributed element (Lemma~\ref{lem:dict-phase}(1)), so $N'=\sum_{l<N'}(1-\zeta''^{\,l})\in(1-\zeta'')\calO$. Finally, write the order of $\zeta'$ as $\ell^a m$ with $m>1$ and $\ell\nmid m$. Then $1-\zeta'$ divides $1-\zeta'^{\,\ell^a}$, which divides the unit $m$ by the same calculation.
\end{proof}

For the data~$\mathcal D$ of a theta lift (Definition~\ref{def:prj-apt}) with polynomials~$P_w$, let $\mu_{\mathcal D,w}$ be the character of~$k_w^\times$ induced by~$\mu_{\mathcal D}$ for $w\in\Sigma_{01}$, and $P'_w$ the polynomial whose roots are those of~$P_w$ multiplied by $\mathrm{nm}(\mu_{\mathcal D,w}^{-1})$.

\begin{proposition}\label{prop:cyc-rows}
Let the data~$\mathcal D$ of a theta lift have source rank~$n$, increment~$t$, character~$\mu_{\mathcal D}$ and polynomials~$P_w$, and satisfy (1) to~(4) of Definition~\ref{def:prj-apt} for the trivial twist. Let $R$ be a continuous semisimple representation as in Definition~\ref{def:cyc-column} satisfying (1) and~(2) for $(n,n,\mathcal J)$ and the inertia identities~\eqref{eq:cyc-label} for $(P_w)_w$. Put $h_\lambda=(n-t)/2$, let $\lambda$ be the $\ell$-adic avatar of $(\mu_{\mathcal D}^{\mathrm{BC}})^{-1}\abs\cdot_E^{\,h_\lambda}$, and assume that the family with entries $\mathcal J_\lambda(\sigma)=\mathcal J(\sigma)-h_\lambda+\epsilon_{\mathrm{CM}}(\sigma)\mathrm{wt}_{\tau_\sigma}(\mu_{\mathcal D})$ belongs to~$\mathfrak W_{n,t}$.
\begin{enumerate}
\item The representation $R_\lambda=\lambda\otimes R$ belongs to~$\mathcal R_{n,t}$, has weights~$\mathcal J_\lambda$ and satisfies the same inertia identities with $(P'_w)_w$ in place of $(P_w)_w$.
\item Suppose that $\tr R(\Frob_w)=\iota b(w,1)$, with $b(w,1)\in\C$, at almost all places~$w$ of~$E$ of prime norm~$q_w$. Let $\vartheta$ be a twist and take data~$\mathcal D'$ for a theta lift with the ranks of~$\mathcal D$ and $\mu_{\mathcal D'}=\mu_{\mathcal D}\vartheta$, with the scalars $c_w,d_w$ of Proposition~\ref{prop:prj-split-polynomial}. Let $\mathcal F\ne0$ be a form on the target of~$\mathcal D'$ that at almost all such~$w$ is spherical with Hecke polynomial $\prod_{l<t}(1-c_wq_w^lX)\,\Pi_w(q_w^tc_wX/d_w)$, where $\Pi_w(X)=1-b(w,1)X+O(X^2)$. If $\varrho\colon G_E\to\GL_{n+t}(\Qbar_\ell)$ is continuous and $\det(1-\iota(c_w)X\varrho(\Frob_w))$ is $\iota$ of this polynomial at almost all such~$w$, then
\begin{equation}\label{eq:cyc-trace}
 \tr\varrho(\gamma)=\psi_\vartheta(\gamma)\tr R_\lambda(\gamma)+\sum_{i=0}^{t-1}\chi_\ell(\gamma)^{-i}\qquad(\gamma\in G_E)\,.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By conditions (1) to~(3) of Definition~\ref{def:prj-apt}, $n$ and~$t$ are odd, $\mu_{\mathcal D,w}=\omega_w^{j_0}$ with $1\le j_0\le m$, and each~$P'_w$ is monic, squarefree, of degree~$n$, with $P'_w(0)\ne0\ne P'_w(1)$. As $\mu_{\mathcal D}^{\mathrm{BC}}(\bar\alpha)=\mu_{\mathcal D}^{\mathrm{BC}}(\alpha)^{-1}$, the characters $\lambda(\gamma)\lambda(c\gamma c^{-1})$ and~$\chi_\ell(\gamma)^{2h_\lambda}$ both take the value $q_w^{-2h_\lambda}$ at~$\Frob_w$ for almost all~$w$ of prime norm. Hence they are equal, which gives condition~(1) with parameter~$t$. For the trivial twist we have $Q_{\mathcal D}=\varnothing$ and the tuple of characters on the residue-field units is $\omega^{j_0}$, supported on $S_{01}$ (Definition~\ref{def:prj-apt}). Away from $S_{01}$, each local unit has norm-one quotient $x/\bar x$ in the maximal compact on which $\mu_{\mathcal D}$ is trivial. Thus $\mu_{\mathcal D}^{\mathrm{BC}}$ is unramified there. The norm factor is trivial on finite units. Away from $\ell$ the avatar therefore preserves unramifiedness outside $S_{01}$ and has finite inertia image at $S_{01}$. Above~$\ell$, Lemma~\ref{lem:cyc-avatars} shows that the avatar is crystalline off~$S_{01}$ and potentially crystalline at the places of~$S_{01}$, with the stated shift of weights. Tensoring with~$R$ gives condition~(2). Let $w\in\Sigma_{01}$ and let~$\varsigma$ lie on the inertia sheet of $\mathrm{Art}_{E_w}(\alpha)$, $\alpha\in\calO_{E_w}^\times$. Then $(R_\lambda)_w(\varsigma)=\iota\mu_{\mathcal D,w}^{-1}(\mathrm{red}_w\alpha)R_w(\varsigma)$ by~\eqref{eq:cyc-avatar}, or by Lemma~\ref{lem:cyc-avatars} if $w\mid\ell$. This scalar is $\iota t_p(\mathrm{nm}(\mu_{\mathcal D,w}^{-1}))^{\langle\varsigma\rangle_n}$ since $t_p(\mathrm{red}_w\alpha)=e^{2\pi i\langle\varsigma\rangle_n/(q_w-1)}$. Indeed, by the action of the local Artin map on roots of unity~\cite[Proposition~4.7(ii) and Definition~4.10]{Yoshida2008}, $\varsigma(\varpi_1)/\varpi_1$ reduces to $\mathrm{red}_w\alpha$ for $\varpi_1=\zeta_{q_w}-1$, $\zeta_{q_w}$ of order~$q_w$, and $\varpi_1/\varpi'^{\,(q_w^{n!}-1)/(q_w-1)}$ is a unit, whose residue~$\varsigma$ fixes. So~\eqref{eq:cyc-label} holds for the polynomials~$P'_w$.

(R1) At $w\in\Sigma_{01}$, $w\nmid\ell$, the eigenvalues of the finite group $R_\lambda(I_w)$ have orders dividing $q_w^{n!}-1$ (\eqref{eq:cyc-label}, Lemma~\ref{lem:cyc-matrix-span}(4)). At a tame generator they are roots of unity other than~$1$ of orders dividing some $q_w^l-1$, $l\le r$, hence~$G_*$, so Lemma~\ref{lem:cyc-matrix-span}(4) gives $v_\ell\det(R_\lambda(\varsigma_w)-1)\le nc_\ell$, and condition~(1) transfers both facts to the conjugate places.

(R2) to (R4) Take $i$ with $p_i\ne\ell$ and, by Definition~\ref{def:prj-apt}(4), $w\in\Sigma_{01}$ above~$p_i$ with either $n=1$ and $P_w=X-1$, or $n=r$ and $P_w$ irreducible with a root generating~$\F_{q_w^r}^\times$. In the first case (R2) is trivial, $R_\lambda(\Frob_w^{-1})$ is scalar with $\chi_\ell(\Frob_w^{-1})=p_i$, and $y=R_\lambda(\varsigma_w)$ has the order of~$\omega_w^{j_0}$. In the second, $r$ is a power of three exceeding one by~\eqref{eq:dat-ranks}. Lemma~\ref{lem:auxiliary-primes} gives $B_{\mathrm t}^2=Q_x\mid q_w-1$, and $3\mid M$ gives $9\mid B_{\mathrm t}^2$. Thus $q_w\equiv1\pmod9$, as required in Lemma~\ref{lem:cyc-matrix-span}(1), and Lemma~\ref{lem:cyc-matrix-span}(2) gives a root~$\xi'$ of~$P'_w$ generating~$\F_{q_w^r}^\times$. The eigenvalues of~$R_\lambda(\varsigma_w)$ are among the $\zeta_0^{q_w^l}$, $\zeta_0=\iota t_p(\xi')^{\langle\varsigma_w\rangle_r}$, with unit differences (Lemma~\ref{lem:cyc-matrix-span}(1),(4)). On the tame quotient $\Frob_w^{-1}\varsigma_w\Frob_w=\varsigma_w^{q_w}$~\cite[Ch.~IV, \S2]{Serre1979}, so Lemma~\ref{lem:cyc-matrix-span}(3) gives~(R2) and the scalar $R_\lambda(\Frob_w^{-r})$, with $\chi_\ell(\Frob_w^{-r})=p_i^r$. The element $y=R_\lambda(\varsigma_w^{(q_w^r-1)/(q_w-1)})$ is a scalar of order $q_w-1$, a multiple of the order of~$\omega_w$. In both cases the prime-to-$\ell$ part of the order of~$y$ is at least $64m^{21}>4r+2$ (Lemma~\ref{lem:prj-type-characters}(1) and $r<3m^{10}$), and Lemma~\ref{lem:cyc-matrix-span}(4) gives~(R4).

(2) At almost all places~$w$ of prime norm, comparing coefficients of~$X$ gives $\tr\varrho(\Frob_w)=\sum_{l<t}q_w^l+\iota(q_w^t/d_w)\,\iota b(w,1)$. By $d_w=q_w^{(n+t)/2}(\mu_{\mathcal D}\vartheta)^{\mathrm{BC}}(\varpi_w)$, $\chi_\ell(\Frob_w)=q_w^{-1}$ and~\eqref{eq:cyc-avatar}, this is the right-hand side of~\eqref{eq:cyc-trace} at~$\Frob_w$. Hence~\eqref{eq:cyc-trace} holds on~$G_E$ by the limiting law of Frobenius classes.
\end{proof}

For $1\le j\le m$ let $\mathcal J_j(\sigma)=\{(t_r-1)/2-\epsilon_{\mathrm{CM}}(\sigma)(\mathrm{hc}_i(\tau_\sigma)+w_j(\tau_\sigma)):0\le i<r\}$, with the Harish-Chandra parameters~$\mathrm{hc}_i$ of Definition~\ref{def:sep-source}.

\begin{proposition}\label{prop:cyc-good-rows}
Let $\pi$ be an irreducible automorphic representation of $\U(\mathcal Z_m)$ generated by a form in~$S_m$ (Definition~\ref{def:sep-source}), with Hecke eigenvalues $b(w,i)$ at the split places~$w$ off its level. Let $(P_w)_{w\in\Sigma_{01}}$ be the polynomials of a representation in~$\Pi_{\mathrm{typ}}$ occurring in~$\pi$ (Definition~\ref{def:tr-good-types}), and for $1\le j\le m$ let $\mathcal D_j$ denote the data for the $j$-th lift at the trivial twist with these polynomials (Definition~\ref{def:prj-apt}). Then the representation~$r_\pi$ of Proposition~\ref{prop:prj-attachment} satisfies the hypotheses of Proposition~\ref{prop:cyc-rows} for~$\mathcal D_j$, with weights $(r-1)/2-\epsilon_{\mathrm{CM}}(\sigma)\mathrm{hc}_i(\tau_\sigma)$. So $\lambda\otimes r_\pi$ belongs to~$\mathcal R_{r,t_r}$ with weights~$\mathcal J_j$, and~\eqref{eq:cyc-trace} holds with $R=r_\pi$ in the situation of Proposition~\ref{prop:cyc-rows}(2).
\end{proposition}

\begin{proof}
By Propositions~\ref{prop:prj-attachment}(2) and~\ref{prop:prj-good-attachment}, $r_\pi$ satisfies (1) and~(2) of Definition~\ref{def:cyc-column} with $n=\kappa=r$ and the stated weights, has Frobenius traces~$\iota b(w,1)$ and satisfies~\eqref{eq:cyc-label} for $(P_w)_w$. Indeed, $r_\pi^c\simeq r_\pi^\vee\chi_\ell^{1-r}$ gives~(1), $\pi$ is spherical outside~$S_{01}$, and at $w\in\Sigma_{01}$ inertia acts with zero monodromy through the~$\chi_\beta$, $P_w(\beta)=0$, of Section~\ref{subsec:prj-attachment}, that is, $\varsigma\mapsto\iota t_p(\beta)^{\langle\varsigma\rangle_r}$. As $\mathcal D_j$ satisfies (1) to~(4) of Definition~\ref{def:prj-apt} (Lemma~\ref{lem:prj-apt}), $\mu_{\mathcal D_j}$ has weight $(-w_j(\tau))_\tau$, $h_\lambda=(r-t_r)/2$ and $\mathcal J_\lambda=\mathcal J_j$. This family belongs to~$\mathfrak W_{r,t_r}$ with the given~$j$ by~\eqref{eq:dat-order}, \eqref{eq:row-weights} and Lemma~\ref{lem:sizes}(1),(3),(4): the entries with $i<k-1$ have $\abs{\epsilon_{\mathrm{CM}}(\sigma)u+w_j(\tau_\sigma)}\le(t_r+k)/2\le t_r$ and $\abs u>2r^{16}$; the $m$ entries with $i=k-2+l$, $1\le l\le m$, are $(t_r-1)/2-\epsilon_{\mathrm{CM}}(\sigma)(2(j-l)+1)r^8$, of absolute value between $r^8/2$ and~$r^{16}$; and entries at~$\sigma$ and~$\bar\sigma$ with the same~$i$ sum to $t_r-1\ge0$.
\end{proof}

\section{Character sums and auxiliary places}\label{sec:characters}

Proposition~\ref{prop:chs-one-character} chooses one twist~$\vartheta$ for each pair $(\ell,\iota)$. At each of its powers $\vartheta,\dots,\vartheta^m$, the $\ell$-adic valuations of the ratios~$R_{\nu,z}$ are bounded (Definition~\ref{def:prj-pairs}). At each power we also bound the lengths of the modules of cocycles with values in the twisted representations and satisfying the local conditions. The ratios are expressed through the mean square of a rank-one lift at a Haar-distributed point. The Fourier coefficients of this mean square in the twist are joint moments of Brownian bridges on tori (Proposition~\ref{prop:chs-measure}). The lengths are the exponents of collision probabilities. Auxiliary places from the limiting law of Frobenius classes, uniform coefficients and a uniform root of unity give the twist.

Throughout, $\overline\Z$ denotes the algebraic integers. Let $v_\ell$ be the valuation of~$\overline\Q_\ell$, normalized by $v_\ell(\ell)=1$. Put $v^+=\max(0,v_\ell)$ and $v^+(0)=+\infty$. For a finite place~$w$ of~$E$ with residue field~$k_w$, put $q_w=\abs{k_w}$. The set~$S_{01}$ of places above $p_0p_1$ and the base change~$\mu^{\mathrm{BC}}$ of a character~$\mu$ of $[\U(1)]$ are as in Sections~\ref{subsec:prj-pairs} and~\ref{subsec:row-characters}.

\subsection{Interpolation by Galois characters}\label{subsec:chs-interpolation}

Fix $(\ell,\iota)$. By Hilbert's Theorem~90~\cite[Ch.~X, Prop.~2]{Serre1979}, $E/F$ being unramified at the finite places, each $\mathfrak c\in\mathrm{Cl}_Q$ is the class of $\beta_{\mathfrak c}/\bar{\beta}_{\mathfrak c}$ for a finite idele~$\beta_{\mathfrak c}$. Let $\gamma_{\mathfrak c}\in G_E$ map to $\mathrm{Art}_E(\beta_{\mathfrak c})$ in the abelianization. For $s\in\{\pm1\}$ and a continuous character $\psi\colon G_E\to\overline\Q_\ell^\times$ such that $\psi(\mathrm{Art}_E(\beta))$ depends only on the class of $\beta/\bar\beta$ in~$\mathrm{Cl}_Q$, put
\begin{equation*}
 \mathsf F^{s}_Q(\psi)=\sum_{\mathfrak c\in\mathrm{Cl}_Q}\iota\bigl(\widehat{\mathcal B}_Q(\mathfrak c)\bigr)\,\psi(\gamma_{\mathfrak c})^{-s}\,,
\end{equation*}
which does not depend on the choice of the~$\beta_{\mathfrak c}$. Here the $\widehat{\mathcal B}_Q(\mathfrak c)$ are the means of Proposition~\ref{prop:chs-measure}(1), the Fourier coefficients of~$\mathcal B_Q$ (Lemma~\ref{lem:dict-phase}(1)). The characters~$\psi_\vartheta$ of Definition~\ref{def:cyc-avatar}, $\vartheta\in\widehat{\mathrm{Cl}}_Q$, satisfy this condition. Let $\chi_\nu\colon G_E\to\overline\Q_\ell^\times$ be the $\ell$-adic avatar of the restriction of $(\nu^{\mathrm{BC}})^{-1}$ to the finite ideles. The values of~$\chi_\nu$ are units. At arithmetic Frobenius elements~$\phi_w$ for $w\notin S_{01}$ and $w\nmid\ell$, they satisfy $\chi_\nu(\phi_w)=\iota(\nu^{\mathrm{BC}}(\varpi_w))$.

\begin{lemma}[Interpolation]\label{lem:chs-interpolation}
Let $(\nu,z)\in\mathcal P_{\mathrm c}$, $s\in\{\pm1\}$, $Q$ as in Section~\ref{subsec:chs-measure} with no place above~$\ell$, $\vartheta\in\widehat{\mathrm{Cl}}_Q$ and $\delta\ge0$.
\begin{enumerate}
\item The value $\mathsf F^{s}_Q(\psi_\vartheta)=\iota\mathcal B_Q(\vartheta^{s})$ is integral. The value $\mathsf F^{s}_\varnothing(1)$ is nonzero.
\item Suppose that $w\nmid\ell$ and that $Q\cup\{w\}$ satisfies the conditions on~$Q$. Let $\phi_w$ be an arithmetic Frobenius element at~$w$, and suppose that $v_\ell\bigl(1-\mu(\phi_w)\psi_\vartheta(\phi_w)^{\pm s}\bigr)\le\delta$ for both signs, with the character $\mu=\chi_\nu^{\pm1}\chi_\ell^{-z}$ of the same sign. Then $v^+\bigl(\mathsf F^{s}_{Q\cup\{w\}}(\psi_\vartheta)\bigr)\le v^+\bigl(\mathsf F^{s}_Q(\psi_\vartheta)\bigr)+2\delta$.
\item If $Q_\vartheta=Q$ and $v^+(\mathsf F^{s}_Q(\psi_\vartheta))\le v^+(\mathsf F^{s}_\varnothing(1))+\delta$, then $v_\ell(\iota R_{\nu,z}(\vartheta^{s}))\le\delta$.
\item If $w\in\Sigma_{01}$, $w\nmid\ell$, and $\varsigma$ is a tame generator of inertia above~$w$, the characters~$\mu$ of~(2) satisfy $\mu(\varsigma)\ne1$ and $v_\ell(1-\mu(\varsigma))\le v_\ell(q_w-1)\le c_\ell$.
\item The set~$\mathcal P_{\mathrm c}$ is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
As $\psi_\vartheta(\gamma_{\mathfrak c})^{-s}=\iota(\vartheta^{s}(\mathfrak c))$, (1) is Fourier inversion with Proposition~\ref{prop:chs-measure}, as $\ell\nmid q_Q$. Part~(3) restates Proposition~\ref{prop:chs-measure}(2), the product being empty and both values nonzero (Lemma~\ref{lem:prj-edge}). In~(2) the value gains the factors $\iota(1-\alpha_w(\vartheta^{s})^{\pm1}q_w^{-z})=1-\mu(\phi_w)\psi_\vartheta(\phi_w)^{\pm s}$, with $\mu=\chi_\nu^{\pm1}\chi_\ell^{-z}$, as $\iota\alpha_w(\vartheta^{s})=\chi_\nu(\phi_w)\psi_\vartheta(\phi_w)^{s}$ and $q_w=\chi_\ell(\phi_w)$. (4) On inertia at~$w$, $\chi_\ell$ is trivial, and $\chi_\nu$ is the inverse of the finite unit character of~$\nu$ below~$w$ (class field theory, Section~\ref{subsec:cyc-detection}), which is tame and nontrivial. So $\mu(\varsigma)\ne1$, and its order divides $q_w-1=p_i-1$, where $p_i\in\{p_0,p_1\}$ is the prime below~$w$. Then $1-\mu(\varsigma)$ divides $q_w-1=\sum_{j'<q_w-1}(1-\mu(\varsigma)^{j'})$, as the mean of $\mu(\varsigma)^{\mathbf j}$ at a uniform $\mathbf j\in\Z/(q_w-1)\Z$ vanishes (Lemma~\ref{lem:dict-phase}(1)). Moreover, $p_i-1$ divides $\abs{\GL_{rt_r}(k_w)}$, hence~$G_*$. (5) Weights, $z$ and finite unit characters range over finite sets, and characters sharing them differ by a character of the finite group~$\mathrm{Cl}_\varnothing$.
\end{proof}

\subsection{Bounds on local restrictions and auxiliary places}\label{subsec:chs-auxiliary}

Let $\calO$ be the valuation ring of a finite extension of~$\Q_\ell$. Let $\varpi_\calO$ be a uniformizer. The normalized length is $\len_\ell X=v_\ell(\varpi_\calO)\len_\calO X$. It does not change under extension of~$\calO$. Lengths are the exponents of collision probabilities (Proposition~\ref{prop:dict-collision}), computed by the chain rule of Lemma~\ref{lem:dict-sequential}. Let $S_\ell$ be the set of places above $\ell p_0p_1$. Let $\mathrm c\in G_F\setminus G_E$ be a complex conjugation. Put $\gamma^{\mathrm c}=\mathrm c\gamma\mathrm c^{-1}$. For a continuous $u\colon G_E\to\GL_n(\calO)$, put $V_i=(\calO/\varpi_\calO^i)^n$. The group~$G_E$ acts on~$V_i$ through~$u$. The cocycles and coboundaries are as in Definition~\ref{def:prj-galois}(2). A cocycle is unramified at a place if it vanishes on the inertia groups there (Proposition~\ref{prop:dict-increment}(3)). At a place~$\tilde w$ of~$\overline\Q$ above~$\ell$, a linear relation among evaluations of local cocycles is a finitely supported $\rho\colon D_{\tilde w}\to\calO^{1\times n}$ with $\sum_\gamma\rho(\gamma)c(\gamma)=0$ for all $c\in Z^1_f(D_{\tilde w},\calO^n)$ (Definition~\ref{def:prj-conditions}), and $\mathrm{res}_{\tilde w}$ is restriction to~$D_{\tilde w}$. The cocycles into~$V_i$ that satisfy all these relations modulo~$\varpi_\calO^i$ at all places above~$\ell$, form a module $Z^1_{\rm cr}(V_i)$. This module contains the coboundaries.

\begin{definition}\label{def:chs-balanced}
Let $\mathsf M\ge1$ and $b\ge0$. Consider the following conditions on a continuous representation $u\colon G_E\to\GL_n(\calO)$.
\begin{enumerate}[label=(B\arabic*)]
\item The representation~$u$ is unramified outside~$S_\ell$. The $\calO$-span of $u(G_E)$ is $M_n(\calO)$. The residue field satisfies $\abs{\calO/\varpi_\calO}>4n+2$.
\item Some~$\gamma_u$ in an inertia group at a place of~$S_\ell$ not above~$\ell$ has $u(\gamma_u)=u((\gamma_u^{\mathrm c})^{-1})=\zeta_u\cdot1$ with $\zeta_u\pm1\in\calO^\times$.
\item Some $\gamma'_u\in G_E$ has $u(\gamma'_u)$ and $u((\gamma'^{\mathrm c}_u)^{-1})$ scalar, and, with $d_u$ the scalar $u(\gamma'_u)-\chi_\ell(\gamma'_u)u((\gamma'^{\mathrm c}_u)^{-1})$, for $1\le i\le v_\calO(\ell^{\mathsf M})$
\begin{equation}\label{eq:chs-balanced}
 \sum_{w\in S_\ell}\ \min_{\tilde w\mid w}\ \len_\calO\bigl(\mathrm{res}_{\tilde w}Z^1_{\rm cr}(V_i)\bigr)+n\,v_\calO(d_u)\le\bigl(\abs{S_\ell}+n_F\bigr)\len_\calO V_i+b\,,
\end{equation}
where $\tilde w$ runs over the places of~$\overline\Q$ above~$w$.
\end{enumerate}
\end{definition}

\begin{lemma}[Integral models and local bounds]\label{lem:chs-local-length}
Let $R\in\mathcal R_{n,\kappa}$ (Definition~\ref{def:cyc-row}), $w_\Sigma\in\Sigma_{01}$ a place not above~$\ell$ with a tame generator~$\varsigma_\Sigma$ of inertia above it, and $\mathsf M\ge1$. For every sufficiently large~$\calO$, $R$ has a model $u\colon G_E\to\GL_n(\calO)$ on a stable lattice, satisfying (B1) to~(B3) of Definition~\ref{def:chs-balanced} for~$\mathsf M$ and some~$b$, with $\gamma_u$ as in clause~(R4) for~$R$ and
\begin{equation}\label{eq:chs-allowance}
 v_\ell(\varpi_\calO)\Bigl(b+v_\calO\det\bigl(u(\varsigma_\Sigma)-1\bigr)+v_\calO\det\bigl(u((\varsigma_\Sigma^{\mathrm c})^{-1})-1\bigr)\Bigr)\le10n_Fn\,c_\ell\,.
\end{equation}
\end{lemma}

\begin{proof}
For an integral model with $\abs{\calO/\varpi_\calO}>4n+2$ (Section~\ref{subsec:cyc-rows}), (B1), (B2) and $v_\calO(d_u)\le v_\calO(\ell)c_\ell$ follow from (R2) to~(R4), the unramifiedness of~$R$ off $\ell p_0p_1$ and $R^{\mathrm c}\simeq\chi_\ell^{-(\kappa-1)_+}R^\vee$ (Definitions~\ref{def:cyc-column}(1) and~\ref{def:cyc-row}). Here $\gamma_u$ and~$\gamma'_u$ are the elements of (R4) and~(R3), and $d_u$ is a unit times $1-p_{i_0}^{a}$ with $1\le a\le rt_r$, where $p_{i_0}$ is the prime~$p_i$ of~(R3). This number divides $\abs{\GL_{rt_r}(\F_{p_{i_0}})}$ and so~$G_*$.

For~(B3), first let $w\mid\ell$. A restriction of an element of $Z^1_{\rm cr}(V_i)$ is a functional on the span of the coordinate evaluations of $Z^1_f(D_{\tilde w},\calO^n)$. This span is free of rank at most $n+n^-_w$ by the dimension formula of Bloch and Kato~\cite[Cor.~3.8.4]{BlochKato1990}, as $V=\calO^n[1/\ell]$ is potentially crystalline, hence de Rham (Definition~\ref{def:cyc-column}(2)). Here $n^-_w$ is the number of negative weights at the embeddings of~$E_w$ (Definition~\ref{def:prj-classes}). Evaluated at a basis, the restrictions have length at most $(n+n^-_w)i$, and $\sum_{w\mid\ell}n^-_w\le n_Fn$ (Definition~\ref{def:cyc-row-type}(iii)). Now let $w\in S_\ell$ with $w\nmid\ell$. A restriction factors through the tame quotient by~(R1), which is generated by a tame generator~$\varsigma_w$ and a Frobenius element~$\phi$~\cite[Ch.~IV, \S2]{Serre1979}. Its value at~$\varsigma_w$ lies in a module of length at most~$ni$, and, where that value vanishes, its value at~$\phi$ is fixed by inertia. By the chain rule, these values bound the length of the restrictions by $ni+v_\calO\det(u(\varsigma_w)-1)\le ni+v_\calO(\ell)nc_\ell$ (here $\varsigma_w$ is from~(R1) on~$\Sigma_{01}$ and $(\varsigma_{\bar w}^{\mathrm c})^{-1}$ on~$\bar\Sigma_{01}$). Summing over the at most $4n_F$ such places gives~\eqref{eq:chs-balanced} with $b=\sum_wv_\calO\det(u(\varsigma_w)-1)+n\,v_\calO(d_u)$, and the determinants at~$w_\Sigma$ give~\eqref{eq:chs-allowance}.
\end{proof}

\begin{lemma}\label{lem:chs-finite-cocycles}
Let $V$ be a finite abelian group with a continuous action of~$G_E$ and $S$ a finite set of places of~$E$. The cocycles $G_E\to V$ vanishing on the inertia groups outside~$S$ form a finite set. In particular, the elements of $Z^1_{\rm cr}(V_i)$ unramified outside~$S$ form a finite set.
\end{lemma}

\begin{proof}
By the cocycle identity, $\gamma\mapsto(c(\gamma),\gamma|_V)$ is a homomorphism to $V\rtimes\Aut(V)$ that determines~$c$. It is unramified outside a finite set independent of~$c$. So $c$ factors through the Galois group of one of the extensions of~$E$ of degree at most $\abs V\abs{\Aut V}$ unramified outside that set. There are finitely many such extensions by Hermite's theorem~\cite[Ch.~III, \S2]{Neukirch1999}, as the bound for the different~\cite[Ch.~III, \S6]{Serre1979} bounds their discriminants.
\end{proof}

For a place $w\ne\bar w$, elements $\phi_w,\varsigma_w$ of a decomposition group above~$w$ and a cocycle~$c$, put
\begin{equation*}
 \phi'_w=(\phi_w^{\mathrm c})^{-1},\qquad\varsigma'_w=(\varsigma_w^{\mathrm c})^{-1},\qquad c[\phi_w]=\bigl(c(\phi_w),c(\phi'_w)\bigr),\qquad c[\varsigma_w]=\bigl(c(\varsigma_w),c(\varsigma'_w)\bigr)\,.
\end{equation*}

For a finite $\calO$-module~$\mathcal M$ killed by~$\varpi_\calO^i$, put $\mathcal M^\vee(1)=\Hom_\calO(\mathcal M,(\calO/\varpi_\calO^i)(1))$, with the evaluation pairing $\langle\cdot,\cdot\rangle$ valued in $\calO/\varpi_\calO^i$ through fixed roots of unity. We fix a generator of the characters of $\calO/\varpi_\calO^i$. The modules $H^1(E,\mathcal M)$, $H^1(E_w,\mathcal M)$ and $H^1_{\mathcal F}(E,\mathcal M)$, for local conditions $\mathcal F_w\subseteq H^1(E_w,\mathcal M)$ unramified at almost all~$w$, are as in Definitions~\ref{def:prj-galois}(2) and~\ref{def:prj-conditions}.

We recall the duality theorems that we use. Let $K$ be $E$ or~$F$, $\mathcal M$ a finite module of $\ell$-power order with a continuous action of~$G_K$, $S$ a finite set of places of~$K$ containing the infinite places, those above~$\ell$ and those where $\mathcal M$ ramifies, and $G_S$ the Galois group of the maximal extension of~$K$ unramified outside~$S$. Write $\mathcal M'$ for the Tate dual $\Hom(\mathcal M,\mu_\infty)$, which is $\mathcal M^\vee(1)$ for the modules above through the fixed generator. Lengths are over~$\calO$ for $\calO$-modules and over~$\Z_\ell$ otherwise. At $v\in S$ the pairing of $H^1(K_v,\mathcal M)$ and $H^1(K_v,\mathcal M')$ of Definition~\ref{def:prj-dual} is perfect. At a finite $v\nmid\ell$ at which inertia acts trivially on~$\mathcal M$, the unramified classes of~$\mathcal M$ and of~$\mathcal M'$ are each other's annihilators. At a finite~$v$, $\sum_{k\le2}(-1)^k\len H^k(K_v,\mathcal M)$ is $-[K_v:\Q_\ell]\len\mathcal M$ if $v\mid\ell$ and~$0$ otherwise~\cite[Ch.~I, Cor.~2.3, Thms.~2.6, 2.8 and~2.13]{Milne2006}. The Poitou--Tate sequence
\begin{multline*}
 H^1(G_S,\mathcal M)\to{\textstyle\bigoplus_{v\in S}}H^1(K_v,\mathcal M)\to H^1(G_S,\mathcal M')^*\\
 \to H^2(G_S,\mathcal M)\to{\textstyle\bigoplus_{v\in S}}H^2(K_v,\mathcal M)\to H^0(G_S,\mathcal M')^*\to0\,,
\end{multline*}
with~${}^*$ the character group, restrictions and their duals under the local pairings, is exact, and $\sum_{k\le2}(-1)^k\len H^k(G_S,\mathcal M)=\sum_{v\text{ real}}\len\mathcal M^{G_{K_v}}-n_F\len\mathcal M$, the sum being empty for $K=E$~\cite[Ch.~I, Thms.~4.10 and~5.1]{Milne2006}. These statements hold also for $\ell=2$.

We also use the following formula for a local invariant. Let $w\nmid\ell$ be a finite place at which $G_{E_w}$ acts trivially on a finite $\calO$-module~$\mathcal M$ killed by~$\varpi_\calO^i$ and on~$(\calO/\varpi_\calO^i)(1)$. Let $c$ be a tame cocycle with values in~$\mathcal M$ and $c^\vee$ an unramified cocycle with values in $\mathcal M^\vee(1)$. The local invariant of $c\cup c^\vee$ is the value of the fixed generator at $\langle c(\varsigma_w),c^\vee(\phi_w)\rangle$ times a unit that depends only on the root of unity by which~$\varsigma_w$ multiplies the roots of a uniformizer~\cite[Ch.~I, \S2]{Milne2006}, \cite[Ch.~XIV, \S3]{Serre1979}.

\begin{proposition}[Auxiliary places]\label{prop:chs-auxiliary-places}
Let $\mathsf M\ge1$, $\mathcal R$ a finite set, and for $R\in\mathcal R$ let $u_R\colon G_E\to\GL_{n_R}(\calO)$ satisfy (B1) to~(B3) of Definition~\ref{def:chs-balanced} for~$\mathsf M$ and some finite~$b_R$, over a common~$\calO$. Let $w_\Sigma\in\Sigma_{01}$, $w_\Sigma\nmid\ell$, with a tame generator~$\varsigma_\Sigma$ of inertia above it, and $\mathcal N$ an open neighborhood of~$\varsigma_\Sigma$ in~$G_E$. There is an integer~$n_{\rm aux}$, depending on $\mathsf M$ and the~$u_R$, such that for every $\mathsf N\ge1$ there are: a set~$Q$ of at most $n_{\rm aux}$ places of absolute degree one, pairwise non-conjugate and not above $\ell p_0p_1NN_1$, and a place $w_0\in Q$; for $w\in Q$ an arithmetic Frobenius element~$\phi_w$ and a tame generator~$\varsigma_w$ above~$w$, and a character $\eta_w\colon G_E\to\Z/\ell^{\mathsf N}\Z$ of the form $\eta_w(\mathrm{Art}_E(\beta))=\eta^\circ_w(\beta/\bar{\beta})$, for a character~$\eta^\circ_w$ of the idele class group, trivial on the decomposition groups above~$\ell$, unramified outside $\{w,\bar w\}$, with $\eta_w(\varsigma_w)=1$; and coefficients $\lambda_{w,R}\in\calO$, such that:
\begin{enumerate}
\item For $w\in Q$, the residue-field size satisfies $q_w\equiv1\pmod{\ell^{\mathsf N}}$. The Frobenius element~$\phi_{w_0}$ lies in~$\mathcal N$.
\item For every $w\in Q\setminus\{w_0\}$, the value $\eta_{w_0}(\phi_w)$ is~$1$. For all $w,w'\in Q\setminus\{w_0\}$, the value $\eta_{w'}(\phi_w)$ is~$0$.
\item The coefficient~$\lambda_{w_0,R}$ is zero. If $\lambda_{w,R}\ne0$, then $u_R(\phi_w)\equiv u_R(\phi'_w)\equiv1\pmod{\ell^{\mathsf M}}$.
\item For each~$R$, the module of cocycles $c\in Z^1_{\rm cr}((\calO/\ell^{\mathsf M})^{n_R})$ for~$u_R$ that are unramified outside $S_\ell\cup Q\cup\bar Q$, vanish at~$\gamma_{u_R}$ and satisfy $c[\varsigma_w]=\lambda_{w,R}\,c[\phi_w]$ for $w\in Q$ has $\calO$-length at most~$b_R$.
\end{enumerate}
\end{proposition}

\begin{proof}
Places are added one at a time, with uniformly drawn coefficients. For $1\le i\le v_\calO(\ell^{\mathsf M})$ let $H_{R,i}$ be the module of~(4) with~$V_i$ in place of $(\calO/\ell^{\mathsf M})^{n_R}$ for the current~$Q$, and $H_{R,0}=0$. Multiplication by~$\varpi_\calO$ embeds $H_{R,i-1}$ in $H_{R,i}$ as the elements with values in~$\varpi_\calO V_i$, and the module~$H^\varnothing_{R,i}$ for $Q=\varnothing$ is finite (Lemma~\ref{lem:chs-finite-cocycles}). By the limiting law of Frobenius classes (Lemma~\ref{lem:hk-frobenius}, for inverses), each element of a finite quotient of~$G_E$ is the image of an arithmetic Frobenius element at a place of absolute degree one outside any finite set containing the places above~$N_1$.

Put $h=\ell^{\max(\mathsf M,\mathsf N)}$. Let $S'$ be a finite conjugation-stable set of places containing those above~$\ell$. Choose ideals of the $S'$-integers representing the classes of the $h$-torsion of the $S'$-class group, and generators of the $h$-th powers of these ideals. Kummer theory and class field theory (Section~\ref{subsec:cyc-detection}) give a finite extension~$E_{S'}$ of~$E$, Galois over~$F$ and unramified outside~$S'$, generated by the $h$-th roots of~$1$, of the $S'$-units, and of the chosen generators and their conjugates. Let $w\notin S'$ be a place of absolute degree one, not above $p_0p_1N$, prime to the chosen ideals and split completely in~$E_{S'}$. Then $w$ lies over a split place and $q_w\equiv1\pmod h$.

The character~$\eta_w$ comes from the ray class group of the $S'$-integers with modulus~$w$. This group maps onto the $S'$-class group, with kernel $k_w^\times$ modulo the image of the $S'$-units. Every $S'$-unit reduces to an $h$-th power, because $w$ splits completely in~$E_{S'}$. If the $h$-th power of an element of the ray group lies in the kernel, the image of that element in the $S'$-class group is $h$-torsion. The element is then the lift of a chosen ideal times an element of the kernel. The $h$-th power of that lift is the image of the residue at~$w$ of the chosen generator, up to inversion, and this residue is an $h$-th power. Thus $k_w^\times/(k_w^\times)^h$ injects into the ray group modulo $h$-th powers. It is cyclic of order~$h$ since $q_w\equiv1\pmod h$. In a decomposition of the latter finite abelian group into cyclic factors of order dividing~$h$, the image of~$\varsigma_w$ has order~$h$ in some factor, since $h$ is a prime power. Projection to that factor and multiplication by a unit give a character with value one at~$\varsigma_w$. This ray character is unramified at~$\bar w$ and trivial on the local groups at the conjugation-stable set~$S'$. Its composite with $\beta\mapsto\beta/\bar\beta$, reduced modulo~$\ell^{\mathsf N}$, is~$\eta_w$.

Let $S'$ be the set of places above~$\ell$. The class of~$\varsigma_\Sigma$, trivial on~$E_{S'}$, modulo a small open normal subgroup of~$G_{E_{S'}}$ gives~$w_0$ with $\phi_{w_0}\in\mathcal N$. Its coefficients are zero. This leaves the modules unchanged because cocycles into an $\ell$-group are tame there.

Treat the layers~$i$ in turn, keeping $\len H_{R,i-1}\le b_R$ for all~$R$. If $\len H_{R,i}>b_R$, some $c_0\in H=H_{R,i}$ has a value outside $\varpi_\calO V_i$ (we write $u=u_R$, $n=n_R$, $\lambda_w=\lambda_{w,R}$). Let $S'$ be the set of places above~$\ell$ or in $(Q\cup\bar Q)\setminus\{w_0,\bar w_0\}$. Form $E'$ from $E_{S'}$, the fields of the old characters $\eta_w$ and their conjugates, and the two fields cut out by $u$ and $\gamma\mapsto u(\gamma^{\mathrm c})$ modulo~$\ell^{\mathsf M}$.
This compositum is Galois over~$F$. The subgroup $G_{E'}$ acts trivially on $V_i$ and $V_i^\vee(1)$, since $E_{S'}$ contains~$\mu_h$.
The inertia element $\gamma_u$ fixes $E_{S'}$ and the old character fields, which are unramified at its place. By~(B2), it acts by scalars through~$u$ and through $\gamma\mapsto u(\gamma^{\mathrm c})$. Its image is therefore central in $\Gal(E'/E)$.
Every $\gamma\in\varsigma_{w_0}G_{E'}$ fixes $E_{S'}$, has $u(\gamma)\equiv u((\gamma^{\mathrm c})^{-1})\equiv1\pmod{\ell^{\mathsf M}}$, and has $\eta_{w_0}(\gamma)=1$, $\eta_w(\gamma)=0$ for $w\ne w_0$.

At this adjunction the other rows receive coefficient zero, as in (d), so clause~(3) requires these Frobenius congruences only for $u$. For an auxiliary place~$w$, that is $w\notin S_\ell\cup Q\cup\bar Q$, $w\ne\bar w$, with $q_w\equiv1$ and $u(\phi_w)\equiv u(\phi'_w)\equiv1$ modulo~$\varpi_\calO^i$, let $H'_w$ consist of the cocycles satisfying the conditions of~$H$ except at $w,\bar w$, and $\Delta_w=\{c[\varsigma_w]:c\in H'_w\}$.

(a) Let $\mathcal F_w\subseteq H^1(E_w,V_i)$ be the image of $\mathrm{res}_{\tilde w}Z^1_{\rm cr}(V_i)$ for $w\in S_\ell$, with $\tilde w$ attaining the minimum in~\eqref{eq:chs-balanced}. For $w\in Q\cup\bar Q$ with $\lambda_w\ne0$, let $\mathcal F_w$ consist of the classes with $c[\varsigma_w]=\lambda_wc[\phi_w]$, of length $\len V_i=\len H^0(E_w,V_i)$, and at all other places let it consist of the unramified classes. Let $\mathrm{Sel}^\vee=H^1_{\mathcal F^\perp}(E,V_i^\vee(1))$. Let $W$ be the finite group of local classes of~$V_i$ at $S_\ell\cup Q\cup\bar Q$, whose characters are those of~$V_i^\vee(1)$. The global classes unramified elsewhere have an image~$Y$ in~$W$, whose annihilator is the image of those of~$V_i^\vee(1)$ (Poitou--Tate duality). For~$\mathbf a$ uniform on~$W$ and independent uniform characters $\boldsymbol\chi$, $\boldsymbol\chi'$ trivial on~$Y$ and on $\mathcal F=\bigoplus_w\mathcal F_w$, $\Prob(\mathbf a\in Y\cap\mathcal F)=\E[\boldsymbol\chi(\mathbf a)\boldsymbol\chi'(\mathbf a)]=\Prob(\boldsymbol\chi\boldsymbol\chi'=1)$ (Lemma~\ref{lem:dict-phase}(1)), a collision probability: $\abs{Y\cap\mathcal F}\,\abs{W}=\abs{Y}\abs{\mathcal F}\abs{Y^\perp\cap\mathcal F^\perp}$. With the kernels of the global-to-local maps (Poitou--Tate) and the local and global Euler characteristic formulas, and as $\gamma_u$ kills the global invariants and a coboundary vanishing at~$\gamma_u$ is zero, this gives
\begin{equation*}
 \len H\le\len H^1_{\mathcal F}(E,V_i)=\len\mathrm{Sel}^\vee+\sum_{w\in S_\ell}\bigl(\len\mathrm{res}_{\tilde w}Z^1_{\rm cr}(V_i)-\len V_i\bigr)-n_F\len V_i\,,
\end{equation*}
where the places of $Q\cup\bar Q$ contribute nothing. By~\eqref{eq:chs-balanced}, it follows that $\len\mathrm{Sel}^\vee\ge\len H-b_R+n\,v_\calO(d_u)>n\,v_\calO(d_u)$.

(b) For an auxiliary~$w$ and $c^\vee\in\mathrm{Sel}^\vee$, apply global reciprocity (the Poitou--Tate sequence) to~$H'_w$ and~$\calO c^\vee$. The local invariants vanish away from $w$ and~$\bar w$. At $w$ and~$\bar w$ they are given by the formula for the local invariant recalled above, with the same unit, as $\varsigma'_w$ acts on roots of the conjugate uniformizer through the same root of unity as~$\varsigma_w$. Hence $(y,y')\mapsto\langle y,c^\vee(\phi_w)\rangle+\langle y',c^\vee(\phi_w^{\mathrm c})\rangle$ vanishes on~$\Delta_w$. Its value at $c_0[\phi_w]$ is $\delta(\gamma)=\langle c_0(\gamma),c^\vee(\gamma)\rangle-\langle c_0(\gamma^{\mathrm c}),c^\vee(\gamma^{\mathrm c})\rangle$ if $c_0,c^\vee$ take at $\phi_w,\phi_w^{\mathrm c}$ their values at $\gamma,\gamma^{\mathrm c}$. It suffices to find~$c^\vee$ and $\gamma\in\varsigma_{w_0}G_{E'}$ with $\delta(\gamma)\ne0$.

(c) Restriction to~$G_{E'}$ is injective on $H^1(E,V_i)$, $H^1(E,V_i^\vee(1))$ and their reductions modulo~$\varpi_\calO$, because a cocycle~$c$ of $\Gal(E'/E)$ into one of these modules has $c(\gamma)=(\gamma_u-1)^{-1}(\gamma-1)c(\gamma_u)$. Here the central~$\gamma_u$ acts by the scalar $\zeta_u$ or~$\zeta_u^{-1}$, and $\zeta_u^{\pm1}-1$ are units. Hence, as $c_0(\gamma_u)=0$ and $c_0\not\equiv0\pmod{\varpi_\calO}$, $c_0(G_{E'})$ contains a vector with a unit coordinate and spans~$V_i$ by~(B1).

Suppose that $\delta=0$ on $\varsigma_{w_0}G_{E'}$ for every~$c^\vee$, and fix~$c^\vee$. Put $\xi(g)=(c_0(g),c_0(g^{\mathrm c}),c^\vee(g),c^\vee(g^{\mathrm c}))$, which is additive in $g\in G_{E'}$. The function $\langle y,s\rangle-\langle y',s'\rangle$ of $(y,y',s,s')$ vanishes on $\xi(\varsigma_{w_0})+\xi(G_{E'})$. By second differences, its polar form vanishes on the span~$X$ of $\xi(G_{E'})$. Conjugation by~$\gamma_u$ multiplies the coordinates of~$\xi(g)$ by $\zeta_u,\zeta_u^{-1},\zeta_u^{-1},\zeta_u$, and $\zeta_u-\zeta_u^{-1}$ is a unit, so $X$ is the sum of its eigenspaces. Pairing the $\zeta_u^{-1}$-eigenspace, whose second coordinates span~$V_i$, with the $\zeta_u$-eigenspace, whose first coordinates span~$V_i$, shows that on the former the third coordinate is a function of the second. This gives a $G_E$-equivariant $\Psi_{c^\vee}\colon V_i^{\mathrm c}\to V_i^\vee(1)$, $\gamma$ acting on~$V_i^{\mathrm c}$ by $u(\gamma^{\mathrm c})$, with $c^\vee(g)=\Psi_{c^\vee}(c_0(g^{\mathrm c}))$ on~$G_{E'}$. As $c^\vee\mapsto\Psi_{c^\vee}$ is injective, $d_u\Psi_{c^\vee}=0$ by equivariance at~$\gamma'_u$, and $V_i^{\mathrm c}$ is cyclic, $\mathrm{Sel}^\vee$ embeds in $V_i^\vee(1)[d_u]$, of length at most $n\,v_\calO(d_u)$, contradicting~(a).

(d) Take a finite quotient of~$G_E$ through which $E'$ and the values of $c_0,c^\vee$ at $\gamma,\gamma^{\mathrm c}$ factor. A place of absolute degree one, outside $S_\ell\cup Q\cup\bar Q$, not above~$NN_1$ and prime to the ideals chosen for~$E_{S'}$, whose Frobenius element has the image of~$\gamma$ in this quotient, is an auxiliary place~$w$ as above, with $c_0[\phi_w]\notin\Delta_w$. This remains true after $\phi_w$ is replaced by $\phi_w\varsigma_w^{-\eta_w(\phi_w)}$ to make $\eta_w(\phi_w)=0$.

By the chain rule, the condition $c[\varsigma_w]=\lambda\,c[\phi_w]$, which gives~$H$ for $\lambda=0$, shortens~$H'_w$ by the length of the image of $c\mapsto c[\varsigma_w]-\lambda\,c[\phi_w]$. This length is computed from the full minors of a matrix linear in~$\lambda$~\cite[Ch.~III, \S7]{Lang2002}. So the condition raises $\len H$ for at most $2n$ residues of~$\lambda$ modulo~$\varpi_\calO$, the roots of the reduced primitive part of a minor of least valuation at~$0$. Moreover, as $c_0[\varsigma_w]=0$ and $c_0[\phi_w]\notin\Delta_w$, some minor through a lift of $c_0[\phi_w]$ has valuation below the colength of~$\Delta_w$ and is the coefficient of~$\lambda$ in another minor, so it fails to lower $\len H$ for at most $2n$ other residues. With the same at the layer $i-1$, a uniformly distributed~$\boldsymbol\lambda$ in representatives of $\calO/\varpi_\calO$ lowers $\len H_{R,i}$ without raising $\len H_{R,i-1}$ with probability at least $1-4n/\abs{\calO/\varpi_\calO}>0$ (union bound,~(B1)). Let $\lambda_{w,R}$ be such a value and $\lambda_{w,R'}=0$ for $R'\ne R$. Conditions (1) to~(3) hold, as~$\eta_w$ vanishes at the earlier~$\phi_{w'}$, $w'\ne w_0$.

By the chain rule for the evaluations at the tame generators, whose common kernel lies in~$H^\varnothing_{R,i}$, $\len H_{R,i}\le\len H^\varnothing_{R,i}+2n_Ri\abs Q$. Put $n^{\rm aux}_0=1$ and
\begin{equation*}
 n^{\rm aux}_i=n^{\rm aux}_{i-1}+\sum_R\bigl\lceil\max\bigl(0,\len H^\varnothing_{R,i}+2n_Rin^{\rm aux}_{i-1}-b_R\bigr)\bigr\rceil\,.
\end{equation*}
As lengths are integers, each adjunction at layer~$i$ lowers $\sum_R\lceil\max(0,\len H_{R,i}-b_R)\rceil$ by at least one. So after layer~$i$ there are at most $n^{\rm aux}_i$ places, and $n_{\rm aux}=n^{\rm aux}_{v_\calO(\ell^{\mathsf M})}$ does not depend on~$\mathsf N$.
\end{proof}

\subsection{One character for all powers}\label{subsec:chs-one-character}

\begin{proposition}[One character for all powers]\label{prop:chs-one-character}
Fix $(\ell,\iota)$, an integer $\mathsf M\ge1$ and a finite set~$\mathcal R$ of representations $R\in\mathcal R_{n_R,t_R}$ (Definition~\ref{def:cyc-row}). There is a twist $\vartheta\in\mathfrak X_m$ of conductor prime to~$\ell$ such that the character $\psi=\psi_\vartheta$ of Definition~\ref{def:cyc-avatar} has $\ell$-power order, satisfies $\psi(\gamma^{\mathrm c})=\psi(\gamma)^{-1}$ and is trivial on the decomposition groups above~$\ell$, and such that the following hold for every $1\le j\le m$.
\begin{enumerate}
\item For every $(\nu,z)\in\mathcal P_{\mathrm c}$ and both signs, the valuation satisfies $v_\ell\bigl(\iota R_{\nu,z}(\vartheta^{\pm j})\bigr)\le C_R\,c_\ell$. The absolute constant is $C_R=3$.
\item For every $R\in\mathcal R$ there is an element~$\gamma_R$ as in clause~(R4) of Definition~\ref{def:cyc-row} for~$R$, in an inertia group at a place above $p_0p_1$ and not above~$\ell$, so that $\chi_\ell(\gamma_R)=1$, with the following property. For every sufficiently large~$\calO'$, some stable $\calO'$-lattice of $\psi^jR$ has $\gamma_R$ acting by a scalar~$\zeta_R$ with $\zeta_R-1\in\calO'^\times$, and the $\calO'$-module of cocycles $G_E\to(\calO'/\ell^{\mathsf M})^{n_R}$ of this lattice that satisfy the linear relations of Section~\ref{subsec:chs-auxiliary} above~$\ell$ modulo~$\ell^{\mathsf M}$, vanish at~$\gamma_R$ and are unramified outside $S_\ell\cup Q_\vartheta\cup\bar Q_\vartheta$, $S_\ell$ being the set of places above $\ell p_0p_1$, has length at most $e_{\calO'}(10n_Fn_R+1)\,c_\ell$. Here $e_{\calO'}$ is the absolute ramification index of~$\calO'$.
\item For tame generators~$\varsigma_w$ of inertia above the places $w\in Q_\vartheta$, $\sum_{w\in Q_\vartheta}v_\ell\bigl(\psi^j(\varsigma_w)-1\bigr)\le c_\ell$.
\end{enumerate}
\end{proposition}

\begin{proof}
The twist comes from integral polynomials, specialized at a uniformly distributed root of unity and then one variable at a time, the depth~$\ell^{\mathsf N}$ being fixed after the bounds of Lemma~\ref{lem:tw-roots}.

Choose $w_\Sigma\in\Sigma_{01}$ not above~$\ell$ (as $p_0\ne p_1$) with a tame generator~$\varsigma_\Sigma$, models~$u_R$ over one~$\calO$ as in Lemma~\ref{lem:chs-local-length}, with left-hand sides $b'_R\le10n_Fn_Rc_\ell$ in~\eqref{eq:chs-allowance}, the finite set~$\mathcal X$ of the characters $\chi_\nu^{\pm1}\chi_\ell^{-z}$ for $(\nu,z)\in\mathcal P_{\mathrm c}$ (Lemma~\ref{lem:chs-interpolation}(5)), and a neighborhood~$\mathcal N$ of~$\varsigma_\Sigma$ on which $v_\ell(1-\mu)\le c_\ell$ for $\mu\in\mathcal X$ (Lemma~\ref{lem:chs-interpolation}(4)) and $u_R$ and $u_R((\cdot^{\mathrm c})^{-1})$ are constant modulo~$\ell^{\mathsf M}$. Put $\epsilon=c_\ell/(10n_{\rm aux}+10)$, with $n_{\rm aux}$ as in Proposition~\ref{prop:chs-auxiliary-places}, and put $b'_{\nu,z,s}=v_\ell(\mathsf F^{s}_\varnothing(1))+2c_\ell$.

Let $\ell^{n_1}$ and~$\ell^{n_2}$ be the bounds of Lemma~\ref{lem:tw-roots}(1) and~(2), the latter maximized over at most~$n_{\rm aux}$ variables, for the tolerance~$\epsilon$ and, respectively, $r_0=1$ and~$\ell^{-n_1}$, $L_0=1+2n_{\rm aux}(\sum_Rn_R+\abs{\mathcal X})$ and $m(m+1)/2$, and $\kappa$ the sum of the bounds $b'_R$ and~$b'_{\nu,z,s}$ and the sum over $j\le m$ of these bounds plus $(1+2n_{\rm aux})\epsilon$. Take $\mathsf N\ge\max(n_1+2\mathsf M,n_2)$, the data of Proposition~\ref{prop:chs-auxiliary-places} at depth~$\ell^{\mathsf N}$, and $\calO$ containing the coefficients below.

Put $\chi_{y}=\prod_{w\in Q}y_w^{\eta_w}$ for a point~$y$ of a ring, exponents in $[0,\ell^{\mathsf N})$. For $Q'\subseteq Q$ let $\Phi^{Q'}_{\nu,z,s}$ be the integral polynomial obtained from $\mathsf F^{s}_{Q'}(\psi)$ by replacing each $\psi(\gamma_{\mathfrak c})^{-s}$ with $\prod_{w\in Q'}X_w^{-s\eta_w(\gamma_{\mathfrak c})}$, exponents in $[0,\ell^{\mathsf N})$, so that $\Phi^{Q'}_{\nu,z,s}(\zeta)=\mathsf F^{s}_{Q'}(\prod_{w\in Q'}\zeta_w^{\eta_w})$ for $\ell^{\mathsf N}$-th roots of unity~$\zeta_w$.

For a discrete valuation ring $\calO'\supseteq\calO$ and $y\in\calO'^Q$, let $H(y)$ be a module of continuous $c\colon G_E\to(\calO'/\ell^{\mathsf M})^{n_R}$ with $c(\gamma\gamma')=c(\gamma)+\chi_{y}(\gamma)u_R(\gamma)c(\gamma')$, cut out by vanishing on inertia outside a finite set and finitely many finitely supported linear conditions over~$\calO$. As these~$c$ factor through one finite quotient of~$G_E$ (Lemma~\ref{lem:chs-finite-cocycles} and its proof), elementary divisors~\cite[Ch.~III, \S7]{Lang2002} give, for $y_0\in\calO^Q$, a full minor $\Phi\in\calO[X_w:w\in Q]$ of a matrix polynomial in~$y$ with $\len_{\calO'}H(y)\le v_{\calO'}(\Phi(y))$ for all $\calO'$, $y$, with equality at~$y_0$ for $\calO'=\calO$.

Now let $\zeta^{\ell^{n}}=1$, $n+2\mathsf M\le\mathsf N$, $y_{w_0}=\zeta$ and $y_w=1+\lambda_{w,R}(\zeta-1)$ for $w\ne w_0$. As $(y_w-1)^{\ell^{n}}\equiv0\pmod\ell$, $y_w^{\ell^{n+\mathsf M}}\equiv1\pmod{\ell^{\mathsf M}}$ and $\chi_{y}$ is a character modulo~$\ell^{\mathsf M}$, with $\chi_{y}(\varsigma_w)=\chi_{y}(\varsigma'_w)=y_w$, and $\chi_{y}(\phi_w)=\chi_{y}(\phi'_w)=\zeta$ for $w\ne w_0$ (Proposition~\ref{prop:chs-auxiliary-places}(2)).

For a cocycle~$c$ for $\chi_{y}u_R$ and $w\in Q$, the affine maps of $\phi_w$ and~$\varsigma_w$ commute, as $\phi_w\varsigma_w\phi_w^{-1}=\varsigma_w^{q_w}$ in the tame quotient~\cite[Ch.~IV, \S2]{Serre1979} and the translation part of $\varsigma_w^{q_w-1}$, $(q_w-1)\E[y_w^{\mathbf j}]c(\varsigma_w)$ with~$\mathbf j$ uniform below $q_w-1$, so uniform modulo the period~$\ell^{n+\mathsf M}$, is divisible by $(q_w-1)\ell^{-n-\mathsf M}$, hence by $\ell^{\mathsf N-n-\mathsf M}$. Thus $(\zeta A_w-1)c(\varsigma_w)=(y_w-1)c(\phi_w)$ for $A_w\equiv u_R(\phi_w)\pmod{\ell^{\mathsf M}}$, and $(\zeta A_w-1)(c(\varsigma_w)-\lambda_{w,R}c(\phi_w))=0$ by Proposition~\ref{prop:chs-auxiliary-places}(3) if $w\ne w_0$ or $\zeta=1$ (likewise at~$\bar w$ with $A'_w\equiv u_R(\phi'_w)$). Hence, by the chain rule, for $Q'\subseteq Q$ with $\zeta=1$ if $w_0\in Q'$, the conditions $c[\varsigma_w]=\lambda_{w,R}\,c[\phi_w]$, $w\in Q'$, whose tests have images in the kernels of $\zeta A_w-1$ and $\zeta A'_w-1$, lower the length of a module of such cocycles by at most
\begin{equation}\label{lem:chs-ties}
 \sum_{w\in Q'}\bigl(v_{\calO'}\det(\zeta A_w-1)+v_{\calO'}\det(\zeta A'_w-1)\bigr)\,.
\end{equation}

By Proposition~\ref{prop:chs-auxiliary-places}(4) and~\eqref{lem:chs-ties} for $\zeta=1$, $Q'=\{w_0\}$, $A_{w_0}=u_R(\varsigma_\Sigma)$ and $A'_{w_0}=u_R((\varsigma^{\mathrm c}_\Sigma)^{-1})$, allowed as $\phi_{w_0}\in\mathcal N$, the module~$H_R$ without the condition at~$w_0$ has normalized length at most~$b'_R$ at $y=1$. With its polynomial~$\Phi^\circ_R$ from the full-minor construction above, equal at~$1$, $\Phi^1_R(X)=\Phi^\circ_R(X,(1+\lambda_{w,R}(X-1))_{w\ne w_0})$ and $\Phi^1_{\nu,z,s}=\Phi^{\{w_0\}}_{\nu,z,s}$ have valuations at~$1$ at most $b'_R$ and~$b'_{\nu,z,s}$, respectively, the latter by Lemma~\ref{lem:chs-interpolation}(2) with $\delta=c_\ell$.

Let $\Phi_0$ be the product of $X-1$, of the monic associates of $\det(Xu_R(\phi)-1)$, $\phi\in\{\phi_w,\phi'_w\}$, $w\ne w_0$, and of the $X-\mu(\phi_w)^{\pm1}$, $\mu\in\mathcal X$. By Lemma~\ref{lem:tw-roots}(1), a uniformly distributed primitive root of unity of some order $\ell^{n}\le\ell^{n_1}$ satisfies, with positive probability, $v_\ell\Phi_0\le\epsilon$ and $v_\ell\Phi^1\le b'+\epsilon$ for each~$\Phi^1$ and its bound~$b'$. Fix such an outcome~$\zeta_0$, at which each factor of~$\Phi_0$ has valuation at most~$\epsilon$.

At $y_R=(\zeta_0,(1+\lambda_{w,R}(\zeta_0-1))_{w\ne w_0})$, \eqref{lem:chs-ties} for $Q'=Q\setminus\{w_0\}$, $A_w=u_R(\phi_w)$ and $A'_w=u_R(\phi'_w)$ bounds the normalized length of the module without conditions at~$Q$ by $b'_R+(1+2n_{\rm aux})\epsilon$. Let $\Phi^Q_R$ be its polynomial from the full-minor construction, equal at~$y_R$. As $\psi_0=\zeta_0^{\eta_{w_0}}$, the character $\psi_\vartheta$ of a twist~$\vartheta$ in $\widehat{\mathrm{Cl}}_{\{w_0\}}$, has $\psi_0(\phi_w)=\zeta_0$ for $w\ne w_0$, the factors of~$\Phi_0$ and Lemma~\ref{lem:chs-interpolation}(2) give $v_\ell\Phi^Q_{\nu,z,s}(y_*)=v_\ell\mathsf F^{s}_Q(\psi_0)\le b'_{\nu,z,s}+(1+2n_{\rm aux})\epsilon$ at $y_*=(\zeta_0,1,\dots,1)$.

As the coordinates~$y$ of $y_R$ and~$y_*$ have $v_\ell(y-1)\ge v_\ell(\zeta_0-1)\ge\ell^{-n_1}$, Lemma~\ref{lem:tw-roots}(2), for the~$\Phi^Q_R$ and~$\Phi^Q_{\nu,z,s}$ at each power $j\le m$ and for $\prod_{j\le m}(X^j-1)$ in each variable, gives roots of unity~$\zeta_w$, $w\in Q$, of order at most $\ell^{n_2}\le\ell^{\mathsf N}$, with $v_\ell(\zeta_w^j-1)\le\epsilon$ and $v_\ell\Phi^Q(\zeta^j)\le b'+(2+2n_{\rm aux})\epsilon\le b'+c_\ell$ for each of these polynomials and its bound~$b'$, where $1\le j\le m$ and $\zeta^j=(\zeta_w^j)_w$.

Put $\psi=\prod_w\zeta_w^{\eta_w}$, of $\ell$-power order, trivial on the decomposition groups above~$\ell$, unramified outside $Q\cup\bar Q$, with $\psi(\varsigma_w)=\zeta_w$. Since the~$\eta_w$ are evaluated on $\beta/\bar{\beta}$, $\psi=\psi_\vartheta$ for some $\vartheta\in\widehat{\mathrm{Cl}}_Q$, and $\psi(\gamma^{\mathrm c})=\psi(\gamma)^{-1}$ by the compatibility of the Artin map with complex conjugation (Section~\ref{subsec:cyc-detection}). As $\zeta_w^j\ne1$ for $j\le m$, $Q_{\vartheta^j}=Q$, so $\vartheta\in\mathfrak X_m$ and has conductor prime to~$\ell$, and~(3) follows from $n_{\rm aux}\epsilon\le c_\ell$.

For~(1), $\Phi^Q_{\nu,z,s}(\zeta^j)=\mathsf F^{s}_Q(\psi_{\vartheta^j})$ has $v^+\le v^+(\mathsf F^{s}_\varnothing(1))+3c_\ell$, and Lemma~\ref{lem:chs-interpolation}(3) applies. For~(2) take $\gamma_R=\gamma_{u_R}$, chosen in Lemma~\ref{lem:chs-local-length} in inertia above $p_0p_1$ but not above~$\ell$, where $\chi_\ell$ and~$\psi$ are trivial, so that $\gamma_R$ acts on $\psi^ju_R\otimes\calO'$ by~$\zeta_{u_R}$. For $\calO'$ containing the~$\zeta_w$, the module of~(2) lies in the module $H(\zeta^j)$ of~$\Phi^Q_R$, as $\psi^ju_R$ and~$u_R$ agree on the decomposition groups above~$\ell$ and the relations among evaluations of local cocycles over~$\calO$ are relations over~$\calO'$, so its $\calO'$-length is at most $e_{\calO'}v_\ell\Phi^Q_R(\zeta^j)\le e_{\calO'}(b'_R+c_\ell)\le e_{\calO'}(10n_Fn_R+1)c_\ell$.
\end{proof}

\section{Hecke operators and reciprocity}\label{sec:hecke}

Section~\ref{sec:twist} uses the integral operators built here to bound determinants of projected pairings $\ell$-adically (Definition~\ref{def:prj-tested}). We construct these operators from means over exits of stars and over uniform and Haar-distributed points. We choose auxiliary places by the uniform limiting law of Frobenius classes to control the values on tame inertia of the cocycles in Definition~\ref{def:hk-even}. The law of a product of Haar-distributed points of two stabilizers gives a bound for the roots of Hecke operators. We also construct an operator whose scalar is the top coefficient of a congruence multiplier. We use the duality theorems recalled in Section~\ref{subsec:chs-auxiliary}, Chebotarev's density theorem, the structure of the spherical Hecke algebra and the local Langlands correspondence for~$\GL_n$.

\subsection{Conjugation of cocycles and ordered auxiliary places}\label{subsec:hk-primes}

For cocycles satisfying $\xi(\bar\gamma)=\xi(\gamma)$ we prove a reciprocity lemma (Lemma~\ref{lem:hk-reciprocity}). Together with Chebotarev's density theorem (Lemma~\ref{lem:hk-frobenius}) it gives a choice of ordered auxiliary places that control the values of these cocycles on tame inertia (Proposition~\ref{prop:hk-ordered-primes}). Throughout, $v_\ell$ is the valuation of~$\Qbar_\ell$ with $v_\ell(\ell)=1$, $\overline{\Z}_\ell$ its valuation ring, and a \textbf{coefficient ring} is the valuation ring $\calO\subset\Qbar_\ell$ of a finite extension of~$\Q_\ell$. Cocycles and the Galois vocabulary are as in Definition~\ref{def:prj-galois}, $D_{\tilde w}\supseteq I_{\tilde w}$ are the decomposition and inertia groups at a place~$\tilde w$ of~$\Qbar$, and a geometric Frobenius element~$\phi_w$ at $w\nmid\ell$ has $\chi_\ell(\phi_w)=\Nm w^{-1}$, the inverse of the order of the residue field. The field~$E$ is a CM field with maximal totally real subfield~$F$, $n_F=[F:\Q]$, $\chi_{E/F}$ is the character of~$E/F$, $\mathsf c\in G_F\setminus G_E$ a complex conjugation, $\bar\gamma=\mathsf c\gamma\mathsf c$, and $H_\nu=G_{E(\mu_{\ell^\nu})}$. At each place~$\tilde w$ of~$\Qbar$ above a finite $w\nmid\ell$ we fix $\varsigma_{\tilde w}\in I_{\tilde w}$ generating the tame quotient topologically, wild inertia being pro-$p$ for the residue characteristic~$p$~\cite[Ch.~IV, \S2]{Serre1979}. For each choice of a place~$\tilde w$ above~$w$ and a lift $\phi_w\in D_{\tilde w}\subseteq G_E$ of geometric Frobenius, put $\varsigma_w=\varsigma_{\tilde w}$. We will evaluate cocycles~$\xi$ of~$G_E$ at both $\varsigma_w$ and~$\phi_w$. A place of \textbf{degree one} has a residue field of prime order. Where $E/F$ is unramified, as at all finite places if $\mu_{12}\subset E$, such a place of~$E$ lies over a place of~$F$ split in~$E$.

\begin{definition}\label{def:hk-even}
Let $\calO$ be a coefficient ring, $\nu,i\ge0$ and $S$ a finite set of finite places of~$E$. Let $Z^+_{i,\nu}(S)$ consist of the cocycles $\xi\colon G_E\to(\calO/\ell^\nu)(-i)$ with the following properties. For a step~$\mathbf g$ of~$G_E$, the cocycle satisfies $\xi(\mathsf c\mathbf g\mathsf c)=\xi(\mathbf g)$ almost surely. Its value at a step of each inertia group above a finite place of~$E$ neither above~$\ell$ nor in $S\cup\bar S$ vanishes almost surely. Its value at a step of each $D_{\tilde v}\cap\ker\chi_\ell$ with $\tilde v\mid\ell$ also vanishes almost surely. Equivalently (continuity and Proposition~\ref{prop:dict-increment}(3)), $\xi(\bar\gamma)=\xi(\gamma)$ for all~$\gamma$ and~$\xi$ vanishes on these groups.
\end{definition}

In Lemma~\ref{lem:hk-reciprocity}, $\mu_{12}\subset E$, $n_F\ge4$, $\nu\ge1$ and $i\ge0$. The set~$\Sigma_{\mathrm{old}}$ consists of finitely many degree-one places of~$E$, not above~$\ell$ and over distinct places of~$F$, with choices of places~$\tilde w$ above~$w$ and lifts~$\phi_w\in H_\nu$ of geometric Frobenius, and $\Gamma_{\mathrm{pr}}\subseteq H_\nu$ is a finite set with $\#\Gamma_{\mathrm{pr}}\le\#\Sigma_{\mathrm{old}}$.

\begin{lemma}\label{lem:hk-reciprocity}
There are a finite set~$\Sigma_{\mathrm{ram}}$ of places of~$F$ and a locally constant $z\colon G_E\to\Z/\ell^\nu$ such that:
\begin{enumerate}
\item The function~$z$ vanishes off~$H_\nu$ and on~$\Gamma_{\mathrm{pr}}$. It takes a unit value on~$H_\nu$. For $\gamma\in G_E$ and $\gamma',\gamma''\in H_\nu$, it satisfies $z(\gamma\gamma'\gamma^{-1}\gamma'')=\chi_\ell(\gamma)^{i+1}z(\gamma')+z(\gamma'')$ and $z(\bar\gamma')=-z(\gamma')$.
\item Let $\Sigma_{\mathrm{new}}$ be a finite set of degree-one places of~$E$ over distinct places of~$F$ outside~$\Sigma_{\mathrm{ram}}$, with choices of places~$\tilde w$ above~$w$ and lifts~$\phi_w\in H_\nu$ of geometric Frobenius, and let $w_0\in\Sigma_{\mathrm{new}}$ satisfy $z(\phi_w)=0$ for $w\in\Sigma_{\mathrm{new}}\setminus\{w_0\}$. Then $2z(\phi_{w_0})\,\xi(\varsigma_{w_0})=0$ for every $\xi\in Z^+_{i,\nu}(\Sigma_{\mathrm{new}})$ satisfying $\xi(\phi_w)=0$ for all $w\in\Sigma_{\mathrm{old}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $E=F(\sqrt{-1})=F(\sqrt{-3})$, $E/F$ is unramified at the finite places, and $\chi'=\chi_\ell\chi_{E/F}$ is~$\chi_\ell$ on~$G_E$ and trivial on complex conjugations. For $\nu'\le\nu$ put $\mathbb M_{\nu'}=(\Z/\ell^{\nu'})(\chi'^{-i})$. Let $P_{\nu'}$ be the module of cocycles of~$G_F$ in~$\mathbb M_{\nu'}$ that are coboundaries on the decomposition groups at the real places and below~$\Sigma_{\mathrm{old}}$, inflated from $G_{F_v}/(G_{F_v}\cap\ker\chi')$ at $v\mid\ell$ and unramified elsewhere. The module~$Q_{\nu'}$ consists of the cocycles in the Tate dual~$\mathbb M^\vee_{\nu'}$ that satisfy the dual conditions (Definition~\ref{def:prj-dual}). Lengths add along exact sequences (the chain rule for collision probabilities, Lemma~\ref{lem:dict-sequential}). A uniform character~$\mathbf y$ of a finite abelian group is trivial on a subgroup~$A$ with probability $\E[\mathbf y(\mathbf x)]=\Prob(\mathbf x=0)=1/\#A$, for~$\mathbf x$ uniform on~$A$ and independent of~$\mathbf y$ (Lemma~\ref{lem:dict-phase}(1), given~$\mathbf y$ and given~$\mathbf x$). By these two facts, the duality theorems recalled in Section~\ref{subsec:chs-auxiliary}, for $K=F$, and the lengths of the coboundaries give the formula of Greenberg and Wiles: $\len Q_{\nu'}-\len P_{\nu'}$ is the sum of the $\len H^0(F_v,\mathbb M_{\nu'})-\len\mathcal F_v$ over the real places and the places below~$\Sigma_{\mathrm{old}}$ or above~$\ell$, where $\mathcal F_v$ denotes the local conditions of~$P_{\nu'}$. The terms above~$\ell$ vanish. Indeed, $\chi'(G_{F_v})$ is procyclic with infinite pro-$\ell$ part (in $1+4\Z_2$ if $\ell=2$), so that, for a topological generator~$g_v$ of $G_{F_v}/(G_{F_v}\cap\ker\chi')$, the inflated classes $\mathbb M_{\nu'}/(g_v-1)\mathbb M_{\nu'}$ have the length of $H^0=\ker(g_v-1)$. The other $n_{\mathrm{old}}+n_F$ terms, where $n_{\mathrm{old}}=\#\Sigma_{\mathrm{old}}$, are~$\nu'$, as there $\mathcal F_v=0$ and~$G_{F_v}$ acts trivially. Multiplication by~$\ell$ embeds~$P_{\nu-1}$ in~$P_\nu$ and maps~$Q_{\nu-1}$ onto the elements of~$Q_\nu$ with zero reduction, as the local conditions reduce onto each other. So the reductions of~$Q_\nu$ span at least $n_{\mathrm{old}}+n_F$ dimensions. Those of them that vanish on~$H_\nu$ are cocycles of $\Gal(E(\mu_{\ell^\nu})/F)\subseteq\{\pm1\}\times(\Z/\ell^\nu)^\times$, a group generated by three elements, and span at most three dimensions (Lemma~\ref{lem:cyc-detection}(1)). Given that a uniform $\mathbf b\in Q_\nu$ vanishes on~$\Gamma_{\mathrm{pr}}$, its reduction on~$H_\nu$ is thus uniform on a space of dimension at least $n_{\mathrm{old}}+n_F-3-\#\Gamma_{\mathrm{pr}}\ge1$ (Lemma~\ref{lem:dict-sequential}, the values on~$\Gamma_{\mathrm{pr}}$ forming a module~$B$ with $\#B/\ell B=\#B[\ell]\le\ell^{\#\Gamma_{\mathrm{pr}}}$). Hence some $b\in Q_\nu$ vanishes on~$\Gamma_{\mathrm{pr}}$ and, being a homomorphism on~$H_\nu$ with nonzero reduction there, takes a unit value on~$H_\nu$. Then (1)~holds for $z=b\,\ind_{H_\nu}$, as $H_\nu$, $\gamma\in G_E$ and~$\mathsf c$ act on~$\mathbb M^\vee_\nu$ by~$1$, $\chi_\ell(\gamma)^{i+1}$ and~$-1$.

For~(2) let $\Sigma_{\mathrm{ram}}$ be the set of places below~$\Sigma_{\mathrm{old}}$ or above~$\ell$, and take $\calO=\Z_\ell$ by passing to coordinates. Extended by $\xi(\mathsf c)=0$, $\xi$ is a cocycle of~$G_F$. Away from the places below~$\Sigma_{\mathrm{new}}$, the cocycle~$2\xi$ satisfies the conditions of~$P_\nu$. At the real place of a complex conjugation~$\mathsf c'$ this holds as $\mathsf c'$ acts trivially on~$\mathbb M_\nu$ and translation by~$\gamma\in\{1,\mathsf c'\}$ preserves the uniform law there, so that $2\xi(\gamma)+\gamma\xi(\mathsf c')=\sum_\sigma\xi(\gamma\sigma)=\sum_\sigma\xi(\sigma)=\xi(\mathsf c')$ over $\sigma\in\{1,\mathsf c'\}$. Below~$\Sigma_{\mathrm{old}}$ and above~$\ell$ it holds as $\xi$ vanishes at the Frobenius elements and on inertia, and as $\gamma\in G_{F_v}\cap\ker\chi'$ has $\gamma^2\in G_E\cap\ker\chi_\ell$. At $w\in\Sigma_{\mathrm{new}}$ the decomposition group acts trivially on~$\mathbb M_\nu$ and~$\mathbb M^\vee_\nu$, $\xi$ is tame and~$b$ is unramified. By the formula for the local invariant recalled in Section~\ref{subsec:chs-auxiliary}, the local pairing of~$2\xi$ and~$b$ there is $u_w\,2\xi(\varsigma_w)\,z(\phi_w)/\ell^\nu$, where $u_w$ is a unit depending only on~$w$. Elsewhere~$b$ satisfies the dual condition: $x\mapsto e^{2\pi i\,\mathrm{inv}_v(x\cup b)}$ has mean one at a uniform element of~$\mathcal F_v$, so it is trivial there (Lemma~\ref{lem:dict-phase}(1)), at~$2\xi$ in particular. By global reciprocity (the Poitou--Tate sequence), the local pairings of the global cocycles~$2\xi$ and~$b$ add up to zero.
\end{proof}

\begin{lemma}\label{lem:hk-frobenius}\label{inp:hk-chebotarev}
Let $G_E\to\mathcal G_0$ be a continuous surjection onto a finite group, the deck group of a connected finite regular cover (Proposition~\ref{prop:dict-cover}), $\mathcal E$ the fixed field of its kernel, and~$S$ a finite set of places of~$E$. For real $s>1$ let~$\mathbf w_s$ be a random degree-one place of~$E$ outside~$S$, unramified in~$\mathcal E$, with $\Prob(\mathbf w_s=w)$ proportional to~$\Nm w^{-s}$. Let~$\boldsymbol\phi_s$ be the image in~$\mathcal G_0$ of a geometric Frobenius element at~$\mathbf w_s$, well defined up to conjugacy. As $s\downarrow1$, $\Prob(\boldsymbol\phi_s\in\mathcal K)\to\#\mathcal K/\#\mathcal G_0$ for every conjugacy class~$\mathcal K$, the limit law of the deck transformation reached by the lift of a long closed bridge. In particular, for $g\in\mathcal G_0$ there are a degree-one place $w\notin S$ of~$E$, a place~$\tilde w$ above it and a lift~$\phi_w$ of geometric Frobenius at~$\tilde w$ mapping to~$g$.
\end{lemma}

\begin{proof}
This is Chebotarev's density theorem~\cite[Ch.~VII, Theorem~(13.4)]{Neukirch1999}. The places of~$E$ of degree at least two, in~$S$ or ramified in~$\mathcal E$ have bounded total mass $\sum\Nm v^{-s}$, while the total mass of all places is $\log(1/(s-1))+O(1)$, as $\zeta_E$ has a simple pole at~$1$~\cite[Main Theorem~4.4.1]{Tate1967}. So $\Prob(\boldsymbol\phi_s\in\mathcal K)$ tends to the Dirichlet density $\#\mathcal K/\#\mathcal G_0$ of the places with Frobenius class~$\mathcal K$. For $\mathcal K\ni g$ a suitable~$\tilde w$ above such a~$w$ gives the last assertion.
\end{proof}

In Proposition~\ref{prop:hk-ordered-primes}, $E\subseteq\Q(\mu_{N_c})$ with $\mu_{12}\subset E$ and $n_F\ge4$. Further, $t_0\ge1$ and $y>N_c+t_0$ are integers, $\gamma_0\in G_E$, and $h_\gamma\ge0$ is an integer with $\chi_\ell(\gamma_0)^i-1\mid\ell^{h_\gamma}$ in~$\Z_\ell$ for $0<i<t_0$. We assume $\ell\le y^2$ or $h_\gamma=0$, and put $\delta_i(\gamma)=\chi_\ell(\gamma)^{-i}-1$. The set~$\mathcal N$ of pairs $(\tilde w,\phi_w)$ as above is such that for all $\nu\ge1$ and $\gamma\in G_E$ there are $\gamma'\in\ker\chi_\ell$ and a neighborhood~$U$ of $\gamma'^{\,\ell^\nu}\gamma$ for which~$\mathcal N$ contains every such pair with $\phi_w\in U$ at every degree-one place~$w$ outside a finite set. The set~$S_0$ is the set of Lemma~\ref{lem:cyc-detection}(2) for~$\ell$, and $\Xi=\{(i,\gamma):0<i<t_0,\ \gamma\in S_0\}$ is totally ordered with~$i$ nondecreasing. For $j=(i,\gamma)$, $i(j)=i$ is the \textbf{type} of~$j$, and $\gamma_j=\gamma$.

\begin{proposition}\label{prop:hk-ordered-primes}
We have $(\#\Xi+\#S_0)\,h_\gamma\le y^{C_S+1}h_\gamma$, with~$C_S$ the absolute constant of Lemma~\ref{lem:cyc-detection}. Moreover, for every $\nu\ge1$ there are degree-one places~$w_j$, $j\in\Xi$, over distinct places of~$F$, with $(\tilde w_j,\phi_{w_j})\in\mathcal N$ and $\Nm w_j\equiv1\pmod{\ell^\nu}$, that have the following properties for every coefficient ring~$\calO$. Here $\phi_j=\phi_{w_j}$ and $\varsigma_j=\varsigma_{w_j}$.
\begin{enumerate}
\item (\textbf{step}) Let $j\in\Xi$, and let $\xi\in Z^+_{i(j),\nu}(\{w_{j'}:j'\in\Xi\})$. If $\xi(\varsigma_{j'})=0$ for every $j'<j$ and $\xi(\phi_{j'})=0$ for every $j'<j$ with $i(j')=i(j)$, then $\ell^{yh_\gamma}\xi(\varsigma_j)=0$.
\item (\textbf{end}) Let $0<i<t_0$, and let $\xi\in Z^+_{i,\nu}(\varnothing)$ satisfy $\xi(\phi_j)=0$ for every $j$ with $i(j)=i$. Then $\delta_i(\gamma_0^{-1})\,2\xi(\gamma)=\delta_i(\gamma)\,2\xi(\gamma_0^{-1})$ for all $\gamma\in G_E$, and $4\delta_i(\gamma_0^{-1})^2\mid\ell^{yh_\gamma}$.
\item (\textbf{Vandermonde}) For $0\le i<t_0$, the product $\prod_{0\le i'<t_0,\,i'\ne i}\bigl(\chi_\ell(\gamma_0)^i-\chi_\ell(\gamma_0)^{i'}\bigr)$ divides~$\ell^{(t_0-1)h_\gamma}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The size bound is Lemma~\ref{lem:cyc-detection}(2) when $h_\gamma>0$, as then $\ell\le y^2$ and $t_0<y$. In~(2) and~(3) every $\chi_\ell(\gamma_0)^i-\chi_\ell(\gamma_0)^{i'}$, $i\ne i'$, is a unit times a divisor of~$\ell^{h_\gamma}$, and $h_\gamma\ge2$ if $\ell=2\le t_0$, as then $4\mid\chi_2(\gamma_0)-1$. With $y>N_c\ge12$ this gives $4\delta_i(\gamma_0^{-1})^2\mid\ell^{yh_\gamma}$.

Fix~$\nu$ and choose the~$w_j$ in increasing order. Let $j$ be of type~$i$. Lemma~\ref{lem:hk-reciprocity}, applied in weight~$i$ with the earlier~$w_{j'}$ of type~$i$ as~$\Sigma_{\mathrm{old}}$ and the elements $\gamma^{(1)}_{j'}\in H_\nu$ chosen with them as~$\Gamma_{\mathrm{pr}}$, gives~$z_j$ and~$\Sigma_{\mathrm{ram},j}$. On these~$\gamma^{(1)}_{j'}$ the earlier~$z_{j'}$ of type~$i$ form a diagonal matrix with unit diagonal, so a correction by their powers gives $\gamma^{(1)}_j\in H_\nu$ at which~$z_j$ is a unit and they vanish. For each earlier type $i'\ne i$, the substitution $\gamma'\mapsto\gamma_0\gamma'\gamma_0^{-1}\gamma'^{-e'}$, with $e'\equiv\chi_\ell(\gamma_0)^{i'+1}\bmod\ell^\nu$, multiplies~$z_{j'}$ by $\chi_\ell(\gamma_0)^{i(j')+1}-e'$ (Lemma~\ref{lem:hk-reciprocity}(1)). These substitutions turn~$\gamma^{(1)}_j$ into an element~$\gamma^{(2)}_j$ killed by every earlier~$z_{j'}$, with $z_j(\gamma^{(2)}_j)$ a unit times at most $t_0-2$ divisors of~$\ell^{h_\gamma}$. Let $\gamma^{(0)}_j=\gamma_0^{-1}\gamma_j\gamma_0\gamma_j^{-1}$ and $\gamma^{(3)}_j=\gamma^{(0)}_j\overline{\gamma^{(0)}_j}\,\gamma^{(2)}_j(\overline{\gamma^{(2)}_j})^{-1}$. As the~$z_{j'}$ are additive on~$H_\nu$ and $z_{j'}(\bar\gamma)=-z_{j'}(\gamma)$ there, $z_{j'}(\gamma^{(3)}_j)=0$ for $j'<j$ and $z_j(\gamma^{(3)}_j)=2z_j(\gamma^{(2)}_j)$. Since each $\xi\in Z^+_{i',\nu}(\varnothing)$ with $0<i'<t_0$ restricts to a homomorphism on~$H_\nu$ unchanged by conjugation of its argument, $\xi(\gamma^{(3)}_j)=2\xi(\gamma^{(0)}_j)$. These~$\xi$, finitely many for each weight and modulus~$\ell^\nu$ (Lemma~\ref{lem:chs-finite-cocycles}), and the~$z_{j'}$ are locally constant. Left multiplication by $\gamma'^{\,\ell^\nu}$ with $\gamma'\in\ker\chi_\ell$ changes none of their values. Therefore, by the property of~$\mathcal N$ and Lemma~\ref{lem:hk-frobenius}, the Frobenius class of a random degree-one place outside a finite set meets with positive limiting probability the open set of $\phi\in U\cap H_\nu$ at which these functions take their values at~$\gamma^{(3)}_j$. This gives a pair $(\tilde w_j,\phi_j)\in\mathcal N$ at a degree-one place $w_j\nmid\ell$, over no place of~$F$ below an earlier~$w_{j'}$ or in a~$\Sigma_{\mathrm{ram},j'}$, with~$\phi_j$ in that set, and $\Nm w_j\equiv1\bmod\ell^\nu$.

In~(1), $\xi$ is unramified at the earlier~$w_{j'}$ and~$\bar w_{j'}$, since it is tame there and satisfies $\xi(\varsigma_{j'})=0$ and $\xi(\bar\gamma)=\xi(\gamma)$. Moreover, $z_j(\phi_{j'})=0$ for $j'>j$. So Lemma~\ref{lem:hk-reciprocity}(2) with $\Sigma_{\mathrm{new}}=\{w_{j'}:j'\ge j\}$ kills~$\xi(\varsigma_j)$ by $2z_j(\phi_j)=4z_j(\gamma^{(2)}_j)$, a divisor of~$\ell^{yh_\gamma}$. In~(2), for $\gamma\in S_0$ and $j=(i,\gamma)$, we have $0=\xi(\phi_j)=2\xi(\gamma^{(0)}_j)=2\delta_i(\gamma_0^{-1})\xi(\gamma)-2\delta_i(\gamma)\xi(\gamma_0^{-1})$. As a function of~$\gamma$ the right-hand side is a cocycle unramified outside~$\ell$ that vanishes on~$S_0$, hence zero by Lemma~\ref{lem:cyc-detection}(2).
\end{proof}

\subsection{Characteristic coefficients and root strings}\label{subsec:hk-coefficients}

We show that the characteristic coefficients of the Galois representations attached to Hecke eigenspaces of algebraic modular forms, twisted by a fixed character, act integrally on these forms (Lemma~\ref{lem:hk-characteristic}). We then locate roots of their Hecke polynomials through the Iwahori Hecke operator (Lemmas~\ref{lem:hk-iwahori} and~\ref{lem:hk-root-string}).

Let $\mathcal{X}$ be a definite Hermitian space over~$E$ of dimension~$n$ with a fixed basis, identified with~$\GL_n$ at split places (Section~\ref{subsec:row-columns}), and $\kappa$ a weight (Section~\ref{subsec:row-tower}) to whose automorphic representations Proposition~\ref{prop:prj-attachment} applies. We fix a conjugation-stable finite set~$\Sigma_{\mathrm b}$ of places of~$E$ containing those above~$\ell$, and an open compact subgroup $\mathsf K^\circ=\prod_v\mathsf K^\circ_v$ of $\U(\mathcal{X})(\A_{F,f})$, integral with its inverse above~$\ell$ and equal to $\GL_n(\calO_{E_w})$ at the split $w\notin\Sigma_{\mathrm b}$. The original level~$\mathsf K_{\mathrm b}$ is a product of open normal subgroups of the~$\mathsf K^\circ_v$, equal to them outside~$\Sigma_{\mathrm b}$. For degree-one places~$w_j$, $j\in\Xi$, outside~$\Sigma_{\mathrm b}$ over distinct places of~$F$ split in~$E$, the principal congruence conditions at these auxiliary places define levels $\mathsf K_{\mathrm{mk}}\subseteq\mathsf K_{\mathrm b}$ and $\mathsf K^\circ_{\mathrm{mk}}\subseteq\mathsf K^\circ$. In both cases we require congruence to~$1$ modulo every~$w_j$. The quotients $\mathsf K_{\mathrm b}/\mathsf K_{\mathrm{mk}}$ and $\mathsf K^\circ/\mathsf K^\circ_{\mathrm{mk}}$ are both $\Gamma_{\mathrm{mk}}=\prod_j\Gamma_j$, where $\Gamma_j=\GL_n(k_{w_j})$. Let $\mathcal A_{\mathrm{mk}}$ be the image of an idempotent~$\mathrm{pr}^\circ$ of the algebraic modular forms of weight~$\kappa$ and level~$\mathsf K_{\mathrm{mk}}$ that is a finite combination of right translations~$\varrho$ by elements of~$\mathsf K^\circ$ with components only below~$\Sigma_{\mathrm b}$. Its subspace~$\mathcal A_{\mathrm b}$ of level~$\mathsf K_{\mathrm b}$ is the image of the forms of that level. Both carry the invariant inner product, a multiple of~\eqref{eq:row-class-sum} on each level. Operators commuting with the translations by~$\mathsf K^\circ_{\mathrm{mk}}$, such as the level-preserving combinations of translations with trivial components below~$\Sigma_{\mathrm b}$, commute with~$\mathrm{pr}^\circ$ and preserve~$\mathcal A_{\mathrm{mk}}$, and~$\mathcal A_{\mathrm b}$ if they preserve level~$\mathsf K_{\mathrm b}$. The ring $\End(\mathcal M)$ of endomorphisms of~$\mathcal A_{\mathrm{mk}}$ preserving the forms~$\mathcal M$ integral at $(\ell,\iota)$ (Definition~\ref{def:row-integral}) contains these combinations when their coefficients lie in~$\iota^{-1}(\overline{\Z}_\ell)$.

At a split $w\notin\Sigma_{\mathrm b}\cup\{w_j,\bar w_j\}$ the Hecke operators~$T^{(i)}_w$ of Section~\ref{subsec:prj-split} are such combinations: they are sums over cosets, and so degrees times means over the exits of stars. They lie in~$\End(\mathcal M)$, preserve~$\mathcal A_{\mathrm b}$ and commute, and $(T^{(i)}_w)^*=(T^{(n)}_w)^{-1}T^{(n-i)}_w$ (Lemma~\ref{lem:prj-commute}). So $\mathcal A_{\mathrm{mk}}$ is the orthogonal sum, over a finite set~$\Pi$ of \textbf{Hecke eigensystems}, of the spaces~$\mathcal A_{\pi'}$ of common eigenvectors with eigenvalues~$T^{(i)}_w(\pi')$ at almost all~$w$. With $q_w=\Nm w$ let $\mathsf H_{\pi',w}(X)=\sum_{i\le n}(-1)^iq_w^{\binom i2}T^{(i)}_w(\pi')X^{n-i}$, so that $H_w(X)$ of Proposition~\ref{prop:prj-split-polynomial} acts on~$\mathcal A_{\pi'}$ by $X^n\mathsf H_{\pi',w}(1/X)$. Let $\Pi_{\mathrm b}$ be the set of~$\pi'$ with $\mathcal A_{\pi'}\cap\mathcal A_{\mathrm b}\ne0$. For $\pi'\in\Pi_{\mathrm b}$ let $\Sigma_{\mathrm{sc}}(\pi')$ be the set of split places $w\notin\Sigma_{\mathrm b}$ at which the operators~$T^{(i)}_w$ act on $\mathcal A_{\pi'}\cap\mathcal A_{\mathrm b}$ by scalars~$T^{(i)}_w(\pi')$, which define~$\mathsf H_{\pi',w}$ in the same way. We assume that $w_j\in\Sigma_{\mathrm{sc}}(\pi')$ for every~$j$ and every $\pi'\in\Pi_{\mathrm b}$. For $\mathsf t\colon\Pi\to\Qbar_\ell$ let $\mathsf T_{\mathrm{diag}}(\mathsf t)$ act on~$\mathcal A_{\pi'}$ by~$\iota^{-1}\mathsf t(\pi')$. The~$\mathsf t$ with $\mathsf T_{\mathrm{diag}}(\mathsf t)\in\End(\mathcal M)$ form the \textbf{Hecke algebra}~$\mathbb T$, the full algebra of diagonal operators in this eigenspace decomposition that preserve~$\mathcal M$. The values $\mathsf t(\pi')$ are integral, since their diagonal operator preserves a lattice. Let $\mathfrak m_\ell=\{a\in\overline{\mathbb Z}_\ell:\abs a_\ell<1\}$. For $\pi,\pi'\in\Pi$, say they are congruent modulo~$\mathfrak m_\ell$ if $\mathsf t(\pi')-\mathsf t(\pi)\in\mathfrak m_\ell$ for every $\mathsf t\in\mathbb T$. Equivalently, every $\mathsf t\in\mathbb T$ with $\mathsf t(\pi')=0$ has $\abs{\mathsf t(\pi)}_\ell<1$: subtract the constant function~$\mathsf t(\pi')$, which belongs to~$\mathbb T$. In proofs~$\mathsf t$ also denotes $\mathsf T_{\mathrm{diag}}(\mathsf t)$, which commutes with the operators built from translations at the~$w_j$.

The representations attached by Proposition~\ref{prop:prj-attachment} to the automorphic representations generated by~$\mathcal A_{\pi'}$ have at~$\phi_w$, for almost all~$w$, the characteristic polynomial~$\iota\mathsf H_{\pi',w}$. By Lemma~\ref{lem:hk-frobenius} and continuity they have equal traces, so they are isomorphic~\cite[Proposition~4.1]{Trotabas2009} to one semisimple $r_{\pi'}\colon G_E\to\GL_n(\Qbar_\ell)$. It satisfies $\det(X-r_{\pi'}(\phi_w))=\iota\mathsf H_{\pi',w}(X)$ at almost all~$w$ and, for $\pi'\in\Pi_{\mathrm b}$, at every $w\in\Sigma_{\mathrm{sc}}(\pi')$. We fix a continuous character $\mathsf a\colon G_E\to\overline{\Z}_\ell^{\,\times}$ and put $\mathsf N_{\pi'}=\mathsf a\,r_{\pi'}$. This representation takes values in~$\GL_n$ of a finite extension of~$\Q_\ell$ (Baire) and preserves a lattice there, on which its reductions give monodromy matrices (Proposition~\ref{prop:dict-transport}).

\begin{lemma}\label{lem:hk-characteristic}
For $\gamma\in G_E$ and $i\ge0$, the characteristic coefficient $\pi'\mapsto[X^i]\det(X-\mathsf N_{\pi'}(\gamma))$ lies in~$\mathbb T$. If $i>n$, this coefficient is zero.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:hk-frobenius}, with~$S$ containing the places ramified in~$E/F$, every coset of an open normal subgroup of~$G_E$ contains with positive limiting probability a Frobenius element at a random degree-one place~$w$. Such a~$w$ is split, and there the coefficients of $\det(X-r_{\pi'}(\phi_w))=\iota\mathsf H_{\pi',w}$ are the eigenvalue functions of the Hecke operators $(-1)^iq_w^{\binom i2}T^{(i)}_w\in\End(\mathcal M)$. As~$\mathbb T$ is closed in~$\Qbar_\ell^{\,\Pi}$ and $\mathsf a(\gamma)\in\overline{\Z}_\ell$, continuity gives the claim.
\end{proof}

\begin{definition}\label{def:hk-weak}
Write $\Pi_{\mathrm{uni}}$ for the set of $\pi'\in\Pi$ for which the image of the twist $\mathsf N_{\pi'}=\mathsf a\,r_{\pi'}$ is \textbf{unisingular}, that is, every element of the image has eigenvalue~$1$. Thus $\pi'\in\Pi_{\mathrm{uni}}$ if and only if $\det(1-\mathsf N_{\pi'}(\gamma))=0$ for every $\gamma\in G_E$. This is also equivalent to the following condition on a stable lattice of~$\mathsf N_{\pi'}$. At every precision the monodromy matrix~$A$ on the sheet of a step of~$G_E$ satisfies $\det(1-A)=0$ almost surely (Proposition~\ref{prop:dict-transport}).
\end{definition}

For $t_1\ge0$, $\mathsf e\in\overline{\Z}_\ell[X]$, $\pi'\in\Pi_{\mathrm b}$, a place $w\in\Sigma_{\mathrm{sc}}(\pi')$ and a geometric Frobenius element~$\phi_w$ at~$w$ we consider the condition
\begin{equation}\label{eq:hk-string}
 \iota\mathsf H_{\pi',w}\bigl(\mathsf a(\phi_w)^{-1}X\bigr)=Q(X)\prod_{0\le i<t_1}(X-q_w^i)\quad\text{for some }Q\in\Qbar_\ell[X]\text{ dividing }\mathsf e\,.
\end{equation}

In Lemma~\ref{lem:hk-iwahori}, $w$ is a finite place of~$E$, $\varpi_w$ a uniformizer, $q=\Nm w$, $\mathsf K_w=\GL_n(\calO_{E_w})$, $\mathsf I_w\subseteq\mathsf K_w$ the subgroup of elements with upper unitriangular reduction, $s_w=\diag(\varpi_w,1,\dots,1)$, and $\mathsf n(v')$ the unipotent matrix with first row $(1,v')$. The pair~$(\varrho,\mathcal H)$ is a smooth representation of $\GL_n(E_w)$ with an invariant inner product, $\varphi_0\in\mathcal H^{\mathsf K_w}$ is nonzero with $T^{(i)}_w\varphi_0=c_i\varphi_0$ for the Hecke operators of Section~\ref{subsec:prj-split}, and $h(X)=\sum_i(-1)^iq^{\binom i2}c_iX^{n-i}$. The Iwahori Hecke operator~$U_w$ on~$\mathcal H^{\mathsf I_w}$ is that of $\mathsf I_w s_w\mathsf I_w$, the sum over the cosets $\mathsf n(v')s_w\mathsf I_w$, $v'$ over lifts of~$k_w^{n-1}$: $U_w=q^{n-1}\E[\varrho(\mathsf n(\mathbf v)s_w)]$ for the exit~$\mathbf v$ of a star with one edge for each lift (Proposition~\ref{prop:dict-star}(2)).

\begin{lemma}\label{lem:hk-iwahori}
\begin{enumerate}
\item If $h(\alpha)=0\ne h(q\alpha)$, then $\abs\alpha^2\ge q^{n-2}$.
\item If $z_0\in\C^\times$, $j_0\ge0$ and $h(z_0^{-1}X)=Q(X)\prod_{0\le i\le j_0}(X-q^i)$ with $Q$ dividing $Q'\in\C[X]$, then $\inner{\varphi_0}{(z_0U_w-q^{j_0})Q'(z_0U_w)\varphi}=0$ for all $\varphi\in\mathcal H^{\mathsf I_w}$.
\item The multiset of roots of~$h$ is invariant under $\alpha\mapsto q^{n-1}/\bar\alpha$.
\end{enumerate}
\end{lemma}

The proof expresses the roots of~$h$ through the poles of the generating function of the moments of~$U_w$, which are means over successive exits. It bounds these roots through the law of a product of Haar-distributed points of the stabilizers of a line and a hyperplane. It uses the Cartan decomposition and the structure of the spherical Hecke algebra. The double cosets of~$\mathsf K_w$ in $\GL_n(E_w)$ are the $\mathsf K_w\varpi_w^\varkappa\mathsf K_w$, $\varpi_w^\varkappa=\diag(\varpi_w^{\varkappa_1},\dots,\varpi_w^{\varkappa_n})$, for the $\varkappa\in\Z^n$ with $\varkappa_1\ge\dots\ge\varkappa_n$, each once~\cite[Ch.~III, \S7]{Lang2002}, and their Hecke operators are polynomials in the~$T^{(i)}_w$ and~$(T^{(n)}_w)^{-1}$~\cite[p.~83]{ClozelHarrisTaylor2008} (see also~\cite{Cartier1979}).

\begin{proof}
Write $\mathsf K$, $s$, $U$ for $\mathsf K_w$, $s_w$, $U_w$, normalize $\norm{\varphi_0}=1$, and let~$\mathcal H_0$ be the span of the translates of~$\varphi_0$. For a compact open subgroup~$\mathcal U$, the mean $\mathrm{pr}_{\mathcal U}=\E[\varrho(\boldsymbol\kappa)]$, with $\boldsymbol\kappa$ Haar-distributed on~$\mathcal U$, is the orthogonal projection onto~$\mathcal H^{\mathcal U}$ (Lemma~\ref{lem:gau-uniform}(2)). Part~(3) is $\bar c_i=c_{n-i}/c_n$, Lemma~\ref{lem:prj-commute}(2) applied to~$\varphi_0$.

Let~$\mathsf K'$ and~$\mathsf K''$ be the inverse images in~$\mathsf K$ of the stabilizers of the line~$k_we_1$ and of the hyperplane $\Span(e_2,\dots,e_n)$, $\mathrm{pr}'$ and~$\mathrm{pr}''$ their projections, and $\mathrm{pr}_0=\mathrm{pr}_{\mathsf K}$. As $s\mathsf K's^{-1}=\mathsf K''$ and the $\mathsf n(v')s\mathsf K'$ partition $\mathsf K's\mathsf K'$, $U=q^{n-1}\mathrm{pr}'\varrho(s)$ on~$\mathcal H^{\mathsf K'}$. As $s\mathsf n(v')s^{-1}=\mathsf n(\varpi_wv')$, a product $\mathsf n(\mathbf v_1)s\cdots\mathsf n(\mathbf v_{m'})s$ of independent exits lies in~$\mathsf K s^{m'}$, so
\begin{equation}\label{eq:hk-moments}
 \inner{\varphi_0}{U^{m'}\varphi}=q^{m'(n-1)}\inner{\varphi_0}{\varrho(s^{m'})\varphi}\qquad(\varphi\in\mathcal H^{\mathsf I_w},\ m'\ge0)\,.
\end{equation}
Let $\boldsymbol\kappa''_1$, $\boldsymbol\kappa'$, $\boldsymbol\kappa''_2$ be independent Haar-distributed points of $\mathsf K''$, $\mathsf K'$, $\mathsf K''$. Given~$\boldsymbol\kappa''_1$, the image of the base hyperplane under $\boldsymbol\kappa''_1\boldsymbol\kappa'$ is uniformly distributed among the $q^{n-1}$ hyperplanes missing the line $\boldsymbol\kappa''_1k_we_1$, which is uniformly distributed among the $q^{n-1}$ lines outside the base hyperplane (Lemma~\ref{lem:gau-uniform}(4)). Two hyperplanes miss $q^{n-1}$ common lines if they are equal and $q^{n-1}-q^{n-2}$ if not. Hence the image is the base hyperplane with probability $q^{1-n}$ and each other one with probability $q^{-n}(q-1)$, as under the mixture of the Haar laws of~$\mathsf K''$ and~$\mathsf K$ with weights $q^{-n}$ and $1-q^{-n}$. Both laws being right $\mathsf K''$-invariant, $\boldsymbol\kappa''_1\boldsymbol\kappa'\boldsymbol\kappa''_2$ has the mixed law: $\mathrm{pr}''\mathrm{pr}'\mathrm{pr}''=q^{-n}\mathrm{pr}''+(1-q^{-n})\mathrm{pr}_0$, and dually $\mathrm{pr}'\mathrm{pr}''\mathrm{pr}'=q^{-n}\mathrm{pr}'+(1-q^{-n})\mathrm{pr}_0$. With $U^*=q^{n-1}\mathrm{pr}'\varrho(s)^{-1}$ and $\varrho(s)\mathrm{pr}'\varrho(s)^{-1}=\mathrm{pr}''$ this gives, on~$\mathcal H^{\mathsf K'}$,
\begin{equation}\label{eq:hk-norm}
 \norm{U\varphi}^2=q^{n-2}\norm{\varphi}^2+(q^{2n-2}-q^{n-2})\norm{\mathrm{pr}_0\varrho(s)\varphi}^2\ge q^{n-2}\norm{\varphi}^2\,,\qquad U U^*=q^{n-2}+(q^{2n-2}-q^{n-2})\,\mathrm{pr}_0\,.
\end{equation}

By the structure of the spherical Hecke algebra recalled before the proof and Lemma~\ref{lem:gau-uniform}(4), $\mathcal H_0^{\mathsf K}=\C\varphi_0$. Let $\alpha_1,\dots,\alpha_n$ be the roots of~$h$, nonzero as $T^{(n)}_w=\varrho(\varpi_wI_n)$, and~$\varphi^\circ$ the normalized spherical vector of the unramified principal series~$\Ind(\chi)$ with Satake parameters $q^{-(n-1)/2}\alpha_j$. The Hecke operators act on~$\varphi^\circ$ and~$\varphi_0$ by the same scalars. Indeed, $T^{(i)}_w$ acts on the spherical vector of the unramified principal series with Satake parameters $s_1,\dots,s_n$ by $q^{i(n-i)/2}e_i(s_1,\dots,s_n)$~\cite[Lemma~3.1.1 and preceding discussion, p.~83]{ClozelHarrisTaylor2008}, and every Hecke operator is a polynomial in the~$T^{(i)}_w$ and~$(T^{(n)}_w)^{-1}$. As $\norm{S\varphi_0}^2=\inner{\varphi_0}{\mathrm{pr}_0S^*S\,\mathrm{pr}_0\varphi_0}$ for a finite combination~$S$ of translations, $\mathrm{pr}_0S^*S\,\mathrm{pr}_0$ acting on fixed vectors as a combination of Hecke operators, $S\varphi^\circ\mapsto S\varphi_0$ is well defined and~$\mathcal H_0$ is a quotient of~$\Ind(\chi)$. Hence $\dim\mathcal H_0^{\mathsf K'}\le n$, the number of orbits of the upper triangular group of $\GL_n(k_w)$ on lines. Given its diagonal $\varpi_w^{\varkappa'}$, $\sum_j\varkappa'_j=m'$, the uniform coset of $\mathsf K s^{m'}\mathsf K$ in upper triangular form has independent uniform entries in row~$j$, modulo~$\varpi_w^{\varkappa'_j}$, conditioned on units just above the diagonal of its block on $\supp\varkappa'$, each a unit with probability $1-q^{-1}$. As $\varphi^\circ=\prod_j(q^{j-n}\alpha_j)^{\varkappa'_j}$ there, this law gives the eigenvalues~$c_{(m')}$ on~$\varphi^\circ$ of these Hecke operators, which have $q^{(m'-1)(n-1)}(q^n-1)/(q-1)$ cosets, factor by factor in~$j$:
\begin{equation}\label{eq:hk-roots}
 1+(1-q^{-1})\sum_{m'\ge1}c_{(m')}X^{m'}=\prod_{j=1}^n\frac{1-\alpha_jX/q}{1-\alpha_jX}\,.
\end{equation}
With~\eqref{eq:hk-moments}, $\Phi(X)=\inner{\varphi_0}{(1-X U)^{-1}\varphi_0}$ equals $(1-q^{-n})^{-1}(R(X)-q^{-n})$, where $R$ is the right-hand side of~\eqref{eq:hk-roots}. So $\Phi$ has a pole at~$1/\alpha$ of order $\max(0,\ord_\alpha h-\ord_{q\alpha}h)$.

If $h(\alpha)=0\ne h(q\alpha)$, then~$\alpha$ is an eigenvalue of~$U$ on~$\mathcal H_0^{\mathsf K'}$, and~\eqref{eq:hk-norm} gives~(1), its second term being a positive multiple of the squared norm of a mean at a Haar-distributed point of~$\mathsf K$. For~(2) let~$W$ be the span of the $U^{m'}\varphi_0$, $W^\perp$ its orthogonal complement in~$\mathcal H_0^{\mathsf K'}$, which is $U^*$-invariant, and $N\subseteq W$ the subspace orthogonal to all $(U^*)^{m'}\varphi_0$. As $\mathrm{pr}_0=\inner{\varphi_0}{\cdot}\,\varphi_0$ on~$\mathcal H_0$, \eqref{eq:hk-norm} gives $U U^*=q^{n-2}$ on~$W^\perp$ and on~$N$. Since $U$ is injective, $W^\perp$ is $U$-invariant and $UN=N=U^*N$, so $N\perp W$ and $N=0$. Hence, if $Q''(0)\ne0$ and the coefficients $\inner{\varphi_0}{U^{m'}Q''(U)\varphi_0}$ of $X^{\deg Q''}Q''(1/X)\Phi(X)$ vanish for all large~$m'$, then $U^{m'}Q''(U)\varphi_0\in N=0$ for such~$m'$, and $Q''(U)$ kills~$W$. So the minimal polynomial of~$U$ on~$W$ has each root~$\alpha$ with the order of the pole of~$\Phi$ at~$1/\alpha$. In~(2), where $z_0^{-1}q^i$ and $z_0^{-1}q^{i+1}$ are roots of~$h$ for $i<j_0$, it divides $(z_0X-q^{j_0})Q'(z_0X)$. Finally, for $\varphi\in\mathcal H^{\mathsf I_w}$ the $\inner{\varphi_0}{\varrho(s^{m'})\varphi}$ do not change if~$\varphi$ is replaced by its Haar mean~$\mathrm{pr}'\varphi$ over~$\mathsf K'$ (an element of~$\mathsf K'$ is one with first column in~$\calO_{E_w}e_1$, which~$s^{m'}$ conjugates into~$\mathsf K$, times one congruent to~$1$), then by its projection to~$\mathcal H_0^{\mathsf K'}$, which contains the $\mathrm{pr}'\varrho(s^{-m'})\varphi_0$, and then by its component in~$W$. With~\eqref{eq:hk-moments} this gives~(2).
\end{proof}

In Lemma~\ref{lem:hk-root-string}, $\pi'\in\Pi_{\mathrm b}\cap\Pi_{\mathrm{uni}}$, $r'\ge0$ is an integer, $t'=\max(n-r',0)$, $w\in\Sigma_{\mathrm{sc}}(\pi')$ and $q=q_w$. The character~$\mathsf a$ is unramified at~$w$ with $\mathsf a(\phi_w)=\iota(c_w)^{-1}$ for some $c_w\in\C$ with $\abs{c_w}^2=q^{r'}$. We put $C_w(X)=\det(X-\mathsf N_{\pi'}(\phi_w))$ and $B_w(X)=\prod_{0\le i<t'}(X-q^i)$, and~$\norm\cdot$ is the largest absolute value of a coefficient of a polynomial over~$\Qbar_\ell$.

\begin{lemma}\label{lem:hk-root-string}
\begin{enumerate}
\item For every integer $0\le i<t'$, the polynomial~$\mathsf H_{\pi',w}$ vanishes at $c_wq^i$. Hence $C_w=A_wB_w$ with $A_w\in\Qbar_\ell[X]$.
\item Suppose that $C_w\in\overline{\Z}_\ell[X]$ and $\norm{\mathsf G B_w-C_w}<1$ for some $\mathsf G\in\Qbar_\ell[X]$ with $\abs{\mathsf G(1)}_\ell\ge1$. Then $\mathsf e_{\pi',w}=A_w/A_w(1)$ lies in~$\overline{\Z}_\ell[X]$ and satisfies $\mathsf e_{\pi',w}(1)=1$, and~\eqref{eq:hk-string} holds at~$w$ for $(t',\mathsf e)$ whenever $\mathsf e_{\pi',w}$ divides~$\mathsf e$.
\item Let $n'\ge1$, $\mathsf N\colon G_E\to M_{n'}(\Qbar_\ell)$ continuous, $u\in\Qbar_\ell$ with $\abs{u^{j'}-1}_\ell=1$ for $1\le j'\le n'$, $A_0\in M_{n'}(\Qbar_\ell)$, and $\gamma'_0,\gamma'_1,\ldots\in G_E$ with $\mathsf N(\gamma'_i)=u^iA_0$. Then some~$\gamma'_i$ has a neighborhood on which $\abs{\det(1-\mathsf N(\gamma))}_\ell\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $\pi'\in\Pi_{\mathrm{uni}}$, $\iota(c_w)=\mathsf a(\phi_w)^{-1}$ is a root of~$\iota\mathsf H_{\pi',w}$. Lemma~\ref{lem:hk-iwahori}(1), applied to a form in~$\mathcal A_{\pi'}\cap\mathcal A_{\mathrm b}$ among all algebraic modular forms of weight~$\kappa$, makes $c_wq^{i+1}$ a root whenever $c_wq^i$ is one and $q^{r'+2i}<q^{n-2}$. This gives the roots with $i<\lceil t'/2\rceil$, and the reflection $c_wq^i\mapsto c_wq^{t'-1-i}$ of Lemma~\ref{lem:hk-iwahori}(3) gives the others. (2) By Gauss's lemma~\cite[Ch.~IV, \S2]{Lang2002} $\norm{A_w}\le1$ and $\norm{A_w-\mathsf G}<1$, so $A_w(1)$ is a unit. (3) If $\abs u_\ell<1$, then $\det(1-u^iA_0)\to1$. Otherwise, the residues of $1,u,\dots,u^{n'}$ are distinct, so for~$\mathbf i$ uniformly distributed on $\{0,\dots,n'\}$ each eigenvalue~$\alpha'$ of~$A_0$, with multiplicity, has $\abs{1-u^{\mathbf i}\alpha'}_\ell<1$ with probability at most $1/(n'+1)$. The mean number of such eigenvalues is less than~$1$, so with positive probability there is none, and then $\abs{\det(1-u^{\mathbf i}A_0)}_\ell\ge1$. The bound persists near~$\gamma'_i$ by continuity.
\end{proof}

On the target of a theta lift with source rank $r'<n$ we take for~$c_w$ the scalar of Proposition~\ref{prop:prj-split-polynomial}, of absolute value~$q^{r'/2}$. Then $\mathsf a(\phi_w)=\iota(c_w)^{-1}$ is the normalization of Proposition~\ref{prop:cyc-rows}(2), and the root $c_wq^{t'-1}$ in~(1) says that $H_w(X_w)$ of Proposition~\ref{prop:prj-split-polynomial} kills $\mathcal A_{\pi'}\cap\mathcal A_{\mathrm b}$.

\subsection{The local operator and the top coefficient}\label{subsec:hk-operator}

We construct the local operators at the auxiliary places (Lemma~\ref{lem:hk-local-operator}) and combine them into an operator whose scalar is the top coefficient of a congruence multiplier (Proposition~\ref{prop:hk-top-coefficient}).

Assume now that $q_{w_j}\equiv1\pmod{\ell^\nu}$ and $\mathsf a(\varsigma_{w_j})=1$ for all~$j$, for fixed choices of places~$\tilde w_j$ above~$w_j$ and lifts~$\phi_{w_j}$ of geometric Frobenius. Let $c_{\mathrm{st}}\ge1$ be an integer divisible by the orders of the finite groups $\U(\mathcal{X})(F)\cap h\mathsf K^\circ h^{-1}$, $h\in\U(\mathcal{X})(\A_{F,f})$, and put $k_\star=2\cdot n!$. The operators $\mathsf u_j=\sum_{g\in\Gamma_j}\varrho(g)$ and $\mathsf u_{\mathrm{mk}}=\prod_j\mathsf u_j$ are self-adjoint, and $\mathsf u_{\mathrm{mk}}\mathcal A_{\mathrm{mk}}\subseteq\mathcal A_{\mathrm b}$. A subgroup~$\Delta'$ of $\Gamma_{\mathrm{mk}}=\mathsf K^\circ/\mathsf K^\circ_{\mathrm{mk}}$ acts by right translation on $\U(\mathcal{X})(F)\backslash\U(\mathcal{X})(\A_{F,f})/\mathsf K^\circ_{\mathrm{mk}}$, the stabilizer of a class~$[h]$ being a subgroup of a quotient of $\U(\mathcal{X})(F)\cap h\mathsf K^\circ h^{-1}$. So multiplication by the function~$\Psi_{\Delta'}$ equal to $c_{\mathrm{st}}/\#\Stab$ at one class of each orbit and to zero elsewhere preserves the integral forms and commutes with the translations by~$\mathsf K^\circ_{\mathrm{mk}}$: it is an element $\Psi_{\Delta'}\in\End(\mathcal M)$. As $[h]\mathbf g$, for~$\mathbf g$ uniform on~$\Delta'$, is the chosen class of its orbit with probability $\#\Stab/\#\Delta'$, we have $\#\Delta'\,\E[\Psi_{\Delta'}([h]\mathbf g)]=c_{\mathrm{st}}$ at every class, that is,
\begin{equation}\label{eq:hk-psi}
 \sum_{g\in\Delta'}\varrho(g)^{-1}\,\Psi_{\Delta'}\,\varrho(g)=c_{\mathrm{st}}\,.
\end{equation}

Fix~$j$ and write $w=w_j$, $q=q_w$, $\mathsf m=\ell^\nu$, $\Gamma=\Gamma_j$, $\Gamma'\le\Gamma$ for the stabilizer of the line~$k_we_1$, and~$\mathsf K'_w$ for its inverse image in $\mathsf K_w=\GL_n(\calO_{E_w})$. Let $\varpi_w$ and~$\zeta$ be a uniformizer and a generator of~$k_w^\times$ chosen as in~(a) below, and $\log_\zeta\colon k_w^\times\to\Z/\mathsf m$ the homomorphism with $\log_\zeta\zeta=1$. Put $\psi(g)=\log_\zeta g_{11}$ on~$\Gamma'$ and $\mathsf a_w=\iota^{-1}\mathsf a(\phi_w)$, and let $U_w$ be the Iwahori Hecke operator. Characters of~$\Z/\mathsf m$ and of~$E_w^\times$ are complex valued, and their values stand for their images under~$\iota$ where they are eigenvalues of~$r_{\pi'}$ or~$\mathsf N_{\pi'}$. For a set~$\Omega$ of representatives of $\Gamma'\backslash\Gamma$ write $\omega g=g'_{\omega}\omega^{g}$ with $g'_{\omega}\in\Gamma'$ and $\omega^{g}\in\Omega$. The transfer of~$\psi$ is $\mathrm{Ver}(g)=\sum_{\omega}\psi(g'_{\omega})$.

We use three facts about $\GL_n(E_w)$. (a) By local class field theory (Section~\ref{subsec:cyc-detection}), $\varpi_w$ and~$\zeta$ can be chosen so that the reciprocity map~$\mathrm{Art}$ from~$E_w^\times$ to the maximal abelian quotient of~$D_{\tilde w}$, normalized as in Proposition~\ref{prop:prj-attachment} (uniformizers to geometric Frobenius elements), sends~$\varpi_w$ and a unit lifting~$\zeta$ to the images of~$\phi_w$ and~$\varsigma_w$. (b) Let $\chi\ne1$ be a character of~$\Z/\mathsf m$ and~$V$ an irreducible smooth representation of $\GL_n(E_w)$ with a nonzero vector on which~$\mathsf K'_w$ acts by $\chi\circ\psi$. These vectors form a line, and~$V$ is the normalized induction of $\tilde\chi\otimes V'$ from the upper block triangular subgroup~$\mathcal Q$ with blocks of sizes $1,n-1$, where~$\tilde\chi$ is a character of~$E_w^\times$ equal to $\chi\circ\log_\zeta$ on the units through their reduction and~$V'$ is an irreducible representation of $\GL_{n-1}(E_w)$ with a nonzero $\GL_{n-1}(\calO_{E_w})$-fixed vector~\cite[Lemma~3.1.5 and its proof, pp.~89--90]{ClozelHarrisTaylor2008}, \cite[Thm.~7.3]{BernsteinZelevinskii1976}, \cite[\S8]{Zelevinsky1980}. The inverse transpose conjugated by the antidiagonal permutation turns our congruence into the last-row congruence of that lemma, and the central units, acting by a nontrivial character, exclude the spherical and Steinberg cases of its proof. (c) The local Langlands correspondence takes an irreducible product to the direct sum of the parameters of its factors, so such a~$V$ to the sum of $\tilde\chi\circ\mathrm{Art}^{-1}$ and the parameter of~$V'$. It takes an irreducible representation of $\GL_{n'}(E_w)$ with a nonzero $\GL_{n'}(\calO_{E_w})$-fixed vector, for any $n'\ge1$, to an unramified Weil--Deligne representation with zero monodromy, and the twist by $\tilde\chi'\circ\det$, for a character~$\tilde\chi'$ of~$E_w^\times$, to the parameter times $\tilde\chi'\circ\mathrm{Art}^{-1}$, by the Langlands quotient formula~\cite[\S2, (11)--(13)]{ABPS2016} and twist compatibility on supercuspidals~\cite[Theorem~14.1(ii)]{ScholzeLocalLL}.

In Lemma~\ref{lem:hk-local-operator}, $t_\star\ge1$, $\mathsf e\in\overline{\Z}_\ell[X]$, $\mathsf T\in\mathbb T$, and, for $\gamma\in G_E$, $\mathsf R_\gamma,\mathsf S_\gamma\in\mathbb T$ (Lemma~\ref{lem:hk-characteristic}) are the functions $\pi'\mapsto\tr\bigl((\mathsf N_{\pi'}(\varsigma_w)-1)\mathsf N_{\pi'}(\gamma)\bigr)$ and $\pi'\mapsto\tr\bigl((\mathsf N_{\pi'}(\phi_w)-1)\mathsf e(\mathsf N_{\pi'}(\phi_w))\mathsf N_{\pi'}(\gamma)\bigr)$.

\begin{lemma}\label{lem:hk-local-operator}
Assume~\eqref{eq:hk-string} at~$w$ for $(t_\star,\mathsf e)$ for every $\pi'\in\Pi_{\mathrm b}$ with $\mathsf T(\pi')\ne0$. There are $\mathsf F_j\in\End(\mathcal M)$, a combination with coefficients in $\iota^{-1}(\overline{\Z}_\ell)$ of translations by elements of $\GL_n(E_w)$, and $\mathsf Z_{j,g}\in\End(\mathcal M)$ for $g\in\Gamma_j$, such that for all~$\gamma$ and~$g$, with congruences modulo $\ell^\nu\End(\mathcal M)$,
\begin{equation}\label{eq:hk-tie}
 \mathsf u_j\mathsf R_\gamma=0\,,\qquad k_\star\mathsf F_j\mathsf R_\gamma\equiv k_\star\mathsf u_j\mathsf S_\gamma\,,\qquad c_{\mathrm{st}}\mathsf F_j(\varrho(g)-1)\equiv\mathsf u_j\mathsf Z_{j,g}\,,\qquad\mathsf T\mathsf u_{\mathrm{mk}}\mathsf Z_{j,g}=0\,.
\end{equation}
\end{lemma}

\begin{proof}
Congruences are modulo $\mathsf m\End(\mathcal M)$. The operator~$\mathsf u_j$ is $\#\Gamma_j$ times a mean at a uniform point of~$\Gamma_j$, so its image is $\mathsf K_w$-fixed. Hence $r_{\pi'}$ is unramified at~$w$ (Proposition~\ref{prop:prj-attachment}(2)) when $\mathsf u_j\mathcal A_{\pi'}\ne0$, and the first relation follows as $\mathsf a(\varsigma_w)=1$.

The transfer is a homomorphism, as the permutation $\omega\mapsto\omega^{g}$ of~$\Omega$ preserves its uniform law. It equals $\log_\zeta\circ\det$: both kill the transvections, and on diagonal matrices a count of lines gives the same values, as $q\equiv1\bmod\mathsf m$. For $\beta\colon\Z/\mathsf m\to\Z$ and~$\mathbf g'$ uniformly distributed on~$\Gamma'$ put
\begin{equation*}
 \mathsf W'(\beta)=\sum_{g\in\Gamma'}\beta(\psi(g))\varrho(g)=\#\Gamma'\,\E\bigl[\beta(\psi(\mathbf g'))\varrho(\mathbf g')\bigr]\,,\qquad\mathsf W(\beta)=\sum_{g\in\Gamma}\beta(\mathrm{Ver}(g))\varrho(g)\,.
\end{equation*}
These are Hecke operators weighted inside the mean (Proposition~\ref{prop:dict-star}(2)). With $\mathsf e^+(X)=(X-q^{t_\star-1})\mathsf e(X)$, let $\mathsf B(\beta)=(\iota^{-1}\mathsf e^+)(\mathsf a_w U_w)\,\mathsf W'(\beta)\in\End(\mathcal M)$. Here the Iwahori Hecke operator applies, as the forms $\mathsf W'(\beta)\phi$ are $\mathsf I_w$-fixed. The map~$\mathsf B$ is additive, $\mathsf B(\beta)\equiv\mathsf B(\beta')$ if $\beta\equiv\beta'\bmod\mathsf m$, and $\mathsf B(\beta)\varrho(g)=\mathsf B(\beta(\cdot-\psi(g)))$ for $g\in\Gamma'$. With $\lfloor\cdot\rfloor$ the least nonnegative representative and $\mathsf E_\pm=\sum_{\omega\in\Omega}\varrho(\omega)^{\pm1}$, let $\mathsf F_j=-\mathsf E_-\mathsf B(\lfloor\cdot\rfloor)\mathsf E_+$. Writing $\omega g=g'_{\omega}\omega^{g}$ in $\mathsf E_+\varrho(g)$ gives
\begin{equation}\label{eq:hk-cov}
 \mathsf F_j(\varrho(g)-1)\equiv\mathsf E_-\mathsf B(1)\mathsf Y_{g}\,,\qquad\mathsf Y_{g}=\sum_{\omega\in\Omega}\lfloor\psi(g'_{\omega})\rfloor\,\varrho(\omega^{g})\,.
\end{equation}

The adjoint of $\mathsf T\mathsf u_{\mathrm{mk}}$ maps~$\mathcal A_{\mathrm{mk}}$ to forms of level~$\mathsf K_{\mathrm b}$ with components in the~$\mathcal A_{\pi'}$ with $\mathsf T(\pi')\ne0$. For these forms~\eqref{eq:hk-string} is the hypothesis of Lemma~\ref{lem:hk-iwahori}(2) with $z_0=\mathsf a_w$, $j_0=t_\star-1$ and $Q'=\iota^{-1}\mathsf e$, so $\mathsf T\mathsf u_{\mathrm{mk}}\mathsf B(1)=0$. With $\Psi=\Psi_{\Gamma'}$,~\eqref{eq:hk-psi} and $\varrho(\Gamma')\mathsf B(1)=\mathsf B(1)$ give $c_{\mathrm{st}}\mathsf E_-\mathsf B(1)=\mathsf u_j\Psi\mathsf B(1)$, and applying~$\mathsf u_j$ gives $\#\Gamma'\,\mathsf u_j\Psi\mathsf B(1)=c_{\mathrm{st}}\mathsf u_j\mathsf B(1)$. Hence $\mathsf T\mathsf u_{\mathrm{mk}}\Psi\mathsf B(1)=0$, and by~\eqref{eq:hk-cov} $\mathsf Z_{j,g}=\Psi\mathsf B(1)\mathsf Y_{g}$ satisfies the last two relations.

Let $\varphi\in\mathcal A_{\pi'}$ be nonzero and~$V_w$ the component at~$w$ of an automorphic representation onto which~$\varphi$ projects nontrivially. By Proposition~\ref{prop:prj-attachment}(2), $r_{\pi'}$ on~$D_{\tilde w}$ has, up to Frobenius semisimplification, which changes neither inertia nor the characters of stable lines, the Weil--Deligne representation of $V_w\otimes\abs{\det}^{(1-n)/2}$. (i) Suppose that~$\mathsf K'_w$ acts on~$\varphi$ by $\chi\circ\psi$ with $\chi\ne1$. By fact~(b) the corresponding vectors of~$V_w$ are the multiples of a function supported on $\mathcal Q\mathsf K'_w$. The $q^{n-1}$ cosets $\mathsf n(v')s_w$ of~$U_w$ lie in~$\mathcal Q$, where the modulus factor is $q^{-(n-1)/2}$, so $U_w$ acts on this function by $\lambda_w=q^{(n-1)/2}\tilde\chi(\varpi_w)$. By fact~(c) inertia acts on the parameter through $\tilde\chi\circ\mathrm{Art}^{-1}$ on a stable line, with value $\chi(1)\ne1$ at~$\varsigma_w$, and trivially on a complement, and~$\phi_w$ acts on that line by $\iota(\lambda_w)$. So the image of $\mathsf N_{\pi'}(\varsigma_w)-1$ is a line on which $\mathsf N_{\pi'}(\phi_w)$ acts by $\iota(\mathsf a_w\lambda_w)$. As $\lambda_w$ depends only on~$r_{\pi'}$, also $U_w\varphi=\lambda_w\varphi$. (ii) If~$\mathsf K_w$ acts on~$\varphi$ by $\chi\circ\log_\zeta\circ\det$, then $V_w\otimes(\tilde\chi^{-1}\circ\det)$ is unramified, so by fact~(c) $\mathsf N_{\pi'}(\varsigma_w)$ is the scalar~$\chi(1)$.

Let $\Phi=\mathsf N_{\pi'}(\phi_w)$ and $g_0=\diag(\zeta,1,\dots,1)$. Let $\mathsf C_\gamma,\mathsf S'_\gamma\in\mathbb T$ be the functions $\pi'\mapsto\tr\bigl(\mathsf e^+(\Phi)(\mathsf N_{\pi'}(\varsigma_w)-1)\mathsf N_{\pi'}(\gamma)\bigr)$ and $\pi'\mapsto\tr\bigl(\mathsf e^+(\Phi)\mathsf N_{\pi'}(\gamma)\bigr)$. The label $\mathbf s=\psi(\mathbf g')$ is uniformly distributed on~$\Z/\mathsf m$, as $\mathsf m\mid q-1$, and given~$\mathbf s$ the element~$\mathbf g'$ is uniformly distributed on a coset of~$\ker\psi$. So $\mathsf W'(\beta)$ factors through the projection onto the $\ker\psi$-invariant forms (Lemma~\ref{lem:gau-uniform}(2)). It acts by $\#\Gamma'\,\E[\beta(\mathbf s)\chi(\mathbf s)]$ on the forms on which the inverse image of~$\Gamma'$ acts by $\chi\circ\psi$. For $\delta\ge1$ and $\beta_{\delta}=\beta(\cdot-\delta)-\beta$, as $\mathbf s-\delta$ is again uniformly distributed, $\E[\beta_{\delta}(\mathbf s)\chi(\mathbf s)]=(\chi(\delta)-1)\E[\beta(\mathbf s)\chi(\mathbf s)]$. Thus~$\mathsf W'(\beta_{\delta})$ vanishes except on forms with $\chi(\delta)\ne1$. On these forms $U_w=\lambda_w$ by~(i), and taking traces gives $\mathsf C_\gamma=\mathsf e^+(\iota(\mathsf a_w\lambda_w))\mathsf R_\gamma$. Hence $\mathsf B(\beta_{\delta})\mathsf R_\gamma=\mathsf W'(\beta_{\delta})\mathsf C_\gamma$. In the same way, with~$\mathrm{Ver}$ on~$\Gamma$ and~(ii), $\mathsf W(\beta)\mathsf C_\gamma=(\varrho(g_0)-1)\mathsf W(\beta)\mathsf S'_\gamma$, as $\varrho(g_0)$ acts by $\chi(\mathrm{Ver}(g_0))=\chi(1)$. For $\delta=n!$ and $\beta=\lfloor\cdot\rfloor^2+\delta\lfloor\cdot\rfloor$ we have $\beta_{\delta}\equiv-2\delta\lfloor\cdot\rfloor\bmod\mathsf m$, and $k_\star=2\delta$. In the group ring, $\mathsf E_-\mathsf W'(\lfloor\cdot\rfloor)\mathsf E_+\equiv\mathsf W(\lfloor\cdot\rfloor)$, the coefficient of~$g$ on the left being $\sum_{\omega}\lfloor\psi(g'_{\omega})\rfloor\equiv\mathrm{Ver}(g)$, and $(\varrho(g_0)-1)\mathsf W(\lfloor\cdot\rfloor)\equiv-\mathsf u_j$. With these congruences the two identities give $k_\star\mathsf F_j\mathsf R_\gamma\equiv k_\star\mathsf u_j\mathsf S'_\gamma$. Finally, $\mathsf S'_\gamma-\mathsf S_\gamma$ is $1-q^{t_\star-1}\in\ell^\nu\Z$ times an element of~$\mathbb T$.
\end{proof}

In Definition~\ref{def:hk-trace-module}, $\Pi$ and~$\Xi$ are finite sets, $\mathcal F_\Pi$ is the ring of functions from~$\Pi$ to $\Qbar_\ell[X_j:j\in\Xi]$, and $\mathsf f_{\Xi'}\colon\Pi\to\Qbar_\ell$, for $\mathsf f\in\mathcal F_\Pi$ and $\Xi'\subseteq\Xi$, is the coefficient of $X^{\Xi'}=\prod_{j\in\Xi'}X_j$. We fix a subring $\calO\subseteq\overline{\Z}_\ell$, homomorphisms $u_{\pi'}\colon G_E\to\GL_{n'}(\Qbar_\ell)$ for $\pi'\in\Pi$, a finite set~$\mathcal D$ of triples $(j,\varsigma,\phi)\in\Xi\times G_E\times G_E$, $\mathsf e_j\in\calO[X]$ for $j\in\Xi$, and a \textbf{modulus} $\mathsf q\in\calO$.

\begin{definition}\label{def:hk-trace-module}
Consider an $\calO$-subalgebra $\mathsf S\subseteq\mathcal F_\Pi$ containing the constants~$X_j$ and the functions $\pi'\mapsto[X^i]\det(X-u_{\pi'}(\gamma))$, $\gamma\in G_E$, $i\ge0$. Consider also an ideal $\mathfrak J\subseteq\mathsf S$ containing $\pi'\mapsto\mathsf q\tr u_{\pi'}(\gamma)$ for every $\gamma\in G_E$ and, for every $\gamma\in G_E$ and $(j,\varsigma,\phi)\in\mathcal D$, the function
\begin{equation*}
 \pi'\mapsto\tr\bigl((u_{\pi'}(\varsigma)-1)u_{\pi'}(\gamma)\bigr)-X_j\tr\bigl((u_{\pi'}(\phi)-1)\,\mathsf e_j(u_{\pi'}(\phi))\,u_{\pi'}(\gamma)\bigr)
\end{equation*}
of~$\mathsf S$. Let also $\pi\in\Pi_{\mathrm{mk}}\subseteq\Pi$, $\mathsf b\colon\Pi\to\Qbar_\ell$, $\mu_\star\in\Qbar_\ell$ and $l_\star\in\R$ be given. We say that \textbf{hypothesis~(H)} holds with the bound~$l_\star$ for $v_\ell(\mu_\star\,\cdot)$ if the following is true for every such algebra~$\mathsf S$ over~$\overline{\Z}_\ell$ and every such ideal~$\mathfrak J$ of~$\mathsf S$. The function~$\mathsf b$ lies in~$\mathsf S$ and vanishes on~$\Pi_{\mathrm{mk}}$, and some $\mathsf f\in\mathsf S$ satisfies $\mathsf f\mathsf b\in\mathfrak J$, $\mathsf f_{\Xi'}=0$ on~$\Pi_{\mathrm{mk}}$ for $\Xi'\subsetneq\Xi$, and $v_\ell(\mu_\star\mathsf f_\Xi(\pi))\le l_\star$.
\end{definition}

\begin{proposition}\label{prop:hk-top-coefficient}
Let $t_\star\ge1$, $\mathsf e_j\in\overline{\Z}_\ell[X]$ for $j\in\Xi$, $\pi\in\Pi_{\mathrm{mk}}\subseteq\Pi$, $\mathsf b\colon\Pi\to\Qbar_\ell$, $\mathsf p\in\overline{\Z}_\ell[X]$, $\mu_\star\in\Qbar_\ell$ and $l_\star\in\R$. Assume:
\begin{enumerate}
\item The element $k_\star(\mathsf p(0)\,c_{\mathrm{st}}^2)^{\#\Xi+1}$ divides~$\ell^\nu$ in~$\overline{\Z}_\ell$;
\item Condition~\eqref{eq:hk-string} holds at every~$w_j$ for $(t_\star,\mathsf e_j)$, for every $\pi'\in\Pi_{\mathrm b}$ with $\mathsf p(\mathsf b(\pi'))\ne0$ that is congruent to~$\pi$ modulo~$\mathfrak m_\ell$;
\item Hypothesis~(H) holds with the bound~$l_\star$ for $v_\ell(\mu_\star\,\cdot)$, for the homomorphisms~$\mathsf N_{\pi'}$, the triples $(j,\varsigma_{w_j},\phi_{w_j})$, $j\in\Xi$, the~$\mathsf e_j$ and the modulus $\mathsf q=\ell^\nu$.
\end{enumerate}
Then some $\mathsf s\in\mathbb T$ has $v_\ell(\mu_\star\mathsf s(\pi))\le l_\star$ and $m_\star c_{\mathrm{st}}\,\mathsf T_{\mathrm{diag}}(\mathsf s)\,\mathsf y\in\mathcal M$ whenever $m_\star\ge1$ is an integer and $\mathsf l,\mathsf y\in\mathcal A_{\mathrm b}$ satisfy $m_\star\mathsf l\in\mathcal M$, $\mathsf y\in\bigoplus_{\pi'\in\Pi_{\mathrm{mk}}}\mathcal A_{\pi'}$ and $\mathsf l-\mathsf y\in\bigoplus_{\mathsf p(\mathsf b(\pi'))=0}\mathcal A_{\pi'}$.
\end{proposition}

\begin{proof}
Put $n_\Xi=\#\Xi$. The image~$\mathsf S_0$ of $\mathbb T[X_j:j\in\Xi]$ in~$\mathcal F_\Pi$ is an $\overline{\Z}_\ell$-algebra containing the required characteristic coefficients (Lemma~\ref{lem:hk-characteristic}). Let $\mathfrak J_0$ be the ideal in~$\mathsf S_0$ generated by the prescribed multiples of traces and trace differences of Definition~\ref{def:hk-trace-module}, and~$\mathsf f$ as in~(H). For each~$\pi'$ not congruent to~$\pi$ modulo~$\mathfrak m_\ell$ choose $\mathsf t_{\pi'}\in\mathbb T$ with $\mathsf t_{\pi'}(\pi')=0$ and $\abs{\mathsf t_{\pi'}(\pi)}_\ell\ge1$, and put $\mathsf T_0=\prod_{\pi'}\mathsf t_{\pi'}(\pi)^{-1}\mathsf t_{\pi'}$ and $\mathsf T=\mathsf T_0\,\mathsf p(\mathsf b)$. As $\mathsf T(\pi')\ne0$ only for~$\pi'$ congruent to~$\pi$ modulo~$\mathfrak m_\ell$ with $\mathsf p(\mathsf b(\pi'))\ne0$, (2)~lets Lemma~\ref{lem:hk-local-operator} apply at every~$j$ to~$\mathsf T$, $t_\star$, $\mathsf e_j$. Let $\mathsf Q_{\Xi'}=\prod_{j\in\Xi'}\mathsf F_j\prod_{j\notin\Xi'}\mathsf u_j$ for $\Xi'\subseteq\Xi$.

Replacing the coefficients~$\mathsf t$ by $\mathsf T_{\mathrm{diag}}(\mathsf t)$ maps~$\mathsf S_0$ to $\End(\mathcal M)[X_j]/(X_j^2:j\in\Xi)$. There $k_\star\prod_j(\mathsf u_j+X_j\mathsf F_j)$ kills the image of~$\mathfrak J_0$ modulo~$\ell^\nu$. Indeed, let $\mathsf R_{j,\gamma}$ and~$\mathsf S_{j,\gamma}$ be the functions~$\mathsf R_\gamma$ and~$\mathsf S_\gamma$ of Lemma~\ref{lem:hk-local-operator} at~$w_j$ for~$\mathsf e_j$. By~\eqref{eq:hk-tie}, $k_\star(\mathsf u_j+X_j\mathsf F_j)(\mathsf R_{j,\gamma}-X_j\mathsf S_{j,\gamma})\equiv k_\star X_j(\mathsf F_j\mathsf R_{j,\gamma}-\mathsf u_j\mathsf S_{j,\gamma})\equiv0$, and the $\ell^\nu\tr\mathsf N_{\pi'}(\gamma)$ map into $\ell^\nu\End(\mathcal M)$ (Lemma~\ref{lem:hk-characteristic}). The coefficient of~$X^\Xi$ in the product of $k_\star\prod_j(\mathsf u_j+X_j\mathsf F_j)$ with the image of~$\mathsf f\mathsf b\in\mathfrak J_0$ gives
\begin{equation}\label{eq:hk-top}
 k_\star\,\mathsf V\,\mathsf b\in\ell^\nu\End(\mathcal M)\,,\qquad\mathsf V=\sum_{\Xi'\subseteq\Xi}\mathsf Q_{\Xi'}\,\mathsf f_{\Xi\setminus\Xi'}\,,
\end{equation}
and it follows that $\mathsf p(0)^{-n_\Xi-1}\mathsf T^{n_\Xi+1}\mathsf V\in\End(\mathcal M)$, as $k_\star\mathsf p(0)^{n_\Xi+1}\mid\ell^\nu$ and $\mathsf p(\mathsf b)^{n_\Xi+1}-\mathsf p(0)^{n_\Xi+1}$ is~$\mathsf b$ times an integral polynomial in~$\mathsf b$. Next, if $\phi\in\mathcal M$ and $\mathsf T\mathsf u_{\mathrm{mk}}\phi=0$, then for every $\Xi'\subseteq\Xi$
\begin{equation}\label{eq:hk-induction}
 c_{\mathrm{st}}^{2\#\Xi'}\,\mathsf T^{\#\Xi'+1}\mathsf Q_{\Xi'}\phi\in\ell^\nu\mathcal M\,.
\end{equation}
We prove~\eqref{eq:hk-induction} by induction on~$\#\Xi'$. By~\eqref{eq:hk-psi} for $\Delta'=\Gamma_{\mathrm{mk}}$, $c_{\mathrm{st}}\mathsf T\phi=\sum_{g}(\varrho(g)^{-1}-1)\Psi_{\Gamma_{\mathrm{mk}}}\varrho(g)\mathsf T\phi$, a sum of terms $(\varrho(g_j)-1)\phi'$ with $g_j\in\Gamma_j$ and $\phi'\in\mathcal M$. The operator~$\mathsf Q_{\Xi'}$ kills such a term if $j\notin\Xi'$, as a mean at a uniform point of~$\Gamma_j$ is $\varrho(g_j)$-invariant. If $j\in\Xi'$, then $c_{\mathrm{st}}\mathsf Q_{\Xi'}(\varrho(g_j)-1)\phi'\equiv\mathsf Q_{\Xi'\setminus\{j\}}\mathsf Z_{j,g_j}\phi'$ by~\eqref{eq:hk-tie}, with $\mathsf T\mathsf u_{\mathrm{mk}}\mathsf Z_{j,g_j}\phi'=0$.

Finally, let $\mathsf s=\mathsf T_0^{n_\Xi+1}\mathsf f_\Xi$, so that $v_\ell(\mu_\star\mathsf s(\pi))\le l_\star$ as $\mathsf T_0(\pi)=1$. Put $\mathsf v=\Psi_{\Gamma_{\mathrm{mk}}}(m_\star\mathsf l)\in\mathcal M$, which satisfies $\mathsf u_{\mathrm{mk}}\mathsf v=c_{\mathrm{st}}m_\star\mathsf l$ by~\eqref{eq:hk-psi}. As $\mathsf b=0$ on~$\Pi_{\mathrm{mk}}$, $\mathsf p(\mathsf b)\mathsf l=\mathsf p(0)\mathsf y$, so $\mathsf T\mathsf u_{\mathrm{mk}}\mathsf f_{\Xi\setminus\Xi'}\mathsf v=0$ for $\Xi'\ne\varnothing$. For these~$\Xi'$,~\eqref{eq:hk-induction} with~(1) puts $\mathsf p(0)^{-n_\Xi-1}\mathsf T^{n_\Xi+1}\mathsf Q_{\Xi'}\mathsf f_{\Xi\setminus\Xi'}\mathsf v$ in~$\mathcal M$. Subtracting these terms from $\mathsf p(0)^{-n_\Xi-1}\mathsf T^{n_\Xi+1}\mathsf V\mathsf v\in\mathcal M$ leaves $\mathsf p(0)^{-n_\Xi-1}\mathsf T^{n_\Xi+1}\mathsf f_\Xi\,\mathsf u_{\mathrm{mk}}\mathsf v=m_\star c_{\mathrm{st}}\,\mathsf T_{\mathrm{diag}}(\mathsf s)\,\mathsf y$.
\end{proof}

\section{Local conditions at the coefficient prime}\label{sec:local}
At a place~$w$ of~$E$ above~$\ell$ this section bounds the length of the module of cocycles satisfying the Bloch--Kato local condition modulo those whose cup products with the cocycles of all lattices in the specified class vanish (Proposition~\ref{prop:loc-defect}). This is the local error term that Section~\ref{sec:twist} sums over the primes. The length is bounded by testing two independent uniformly distributed cocycles against one condition at a time. The conditional probabilities of passing are multiplied (Lemma~\ref{lem:dict-sequential}). The bound rests on two statements of integral $p$-adic Hodge theory, Propositions~\ref{prop:loc-tame} and~\ref{prop:loc-crystalline}. They are proved in Appendix~\ref{app:local} by harmonic analysis on~$\Z_p$.

\subsection{Local conditions and classes of lattices}\label{subsec:loc-tests}
Throughout, $p$ is a prime and $\mathbb K\subset\Qbar_p$ a finite extension of~$\Q_p$ with Galois group~$G_{\mathbb K}$, inertia group~$I_{\mathbb K}$, residue field~$k_{\mathbb K}$, $\mathbb K_0=\mathrm W(k_{\mathbb K})[1/p]$, ramification index~$e_{\mathbb K}$ and residue degree~$f_{\mathbb K}$. Elements of~$G_{\mathbb K}$ are written $\gamma,\gamma'$, those of~$I_{\mathbb K}$~$\varsigma$. The coefficient ring~$\calO$ has absolute ramification index~$e_{\calO}$, residue field of $q_\calO$ elements and uniformizer~$\varpi_\calO$, and its fraction field is Galois over~$\Q_p$. Lattices, their duals $L^\vee(1)$, cocycles, coboundaries, $\chi_p$, periods, invariant periods, the classes $\mathcal Q_{\rm cris}$, $\mathcal Q_{\rm pcris}$, $\mathcal Q_{\rm dR}$ and weights are as in Definitions~\ref{def:prj-galois} and~\ref{def:prj-classes}, with $p$, $\mathbb K$ for~$\ell$, $E'$ and~$\calO$ enlarged if necessary. Thus $\Z_p(1)$ has weight~$-1$. The weights of~$L^\vee(1)$ are the $-u-1$ for the weights~$u$ of~$L$. The cocycles satisfying the local condition are the coboundaries of periods in $B_{\rm cris}\otimes_{\Z_p}L$. They form the $\calO$-module $Z^1_f(L)$. Their classes form $H^1_f(\mathbb K,L)$ (Definition~\ref{def:prj-conditions}). For~$L$ in~$\mathcal Q_{\rm pcris}$, $I_{\mathbb K}$ acts on $D_{\rm pcris}(L)=\bigcup_{\mathbb K'}(B_{\rm cris}\otimes_{\Z_p}L)^{G_{\mathbb K'}}$ over finite extensions~$\mathbb K'$, and $Q\in\calO[X]$ annihilates~$\varsigma$ on~$L$ if $Q(\varsigma)=0$ there.

We recall two duality statements. For a lattice~$\Lambda$ and $L=\Lambda^\vee(1)$, cup product and the invariant give a perfect pairing $H^1(\mathbb K,\Lambda[1/p]/\Lambda)\times H^1(\mathbb K,L)\to\Q_p/\Z_p$, the limit over $p^{-n}\Lambda/\Lambda$ and $L/p^nL$ of the pairing of Definition~\ref{def:prj-dual}~\cite[Ch.~I, Cor.~2.3]{Milne2006}. Here the invariant identifies $H^2(\mathbb K,(\Z/p^n\Z)(1))$ with $\Z/p^n\Z$. If $\Lambda\in\mathcal Q_{\rm dR}$, the local conditions of $\Lambda[1/p]$ and of $L[1/p]$ are each other's annihilators for the rational pairing~\cite[Prop.~3.8]{BlochKato1990}.

\begin{definition}\label{def:loc-tests}
Let $U=(U(\sigma))_\sigma$ be finite sets of integers indexed by the embeddings $\sigma\colon\mathbb K\to\Qbar_p$, and $L,L'$ lattices.
\begin{enumerate}
\item The class~$\mathcal Q_{\rm cris}(U)$ consists of the lattices in~$\mathcal Q_{\rm cris}$ with weights at each~$\sigma$ in~$U(\sigma)$. For sets $\Pi(\varsigma)\subseteq\calO[X]$, $\varsigma\in I_{\mathbb K}$, $\mathcal Q_{\rm pcris}(U,\Pi)$ is the class of lattices in~$\mathcal Q_{\rm pcris}$ with weights in~$U$ on which every $Q\in\Pi(\varsigma)$ annihilates~$\varsigma$.
\item The \textbf{pairing data} for~$L'$ and~$L$ at depth $n\ge0$ consist of $\psi\in(L'\otimes_{\calO}L)^\vee(1)$ and a $\Z_p$-linear map $\phi\colon\calO\to\Z_p$. The element~$\psi$ must satisfy $(\gamma\psi-\psi)/p^n\in Z^1_f((L'\otimes_{\calO}L)^\vee(1))$. For such data, $\psi_\phi(y,y')=\phi(\psi(y\otimes y'))\bmod p^n$ is equivariant. The cup product of $c\in Z^1_f(L')$ and $c'\in Z^1_f(L)$ along $(\psi,\phi)$ is the class $\langle c,c'\rangle_{\psi,\phi}\in H^2(\mathbb K,(\Z/p^n\Z)(1))\cong\Z/p^n\Z$ of the $2$-cocycle $(\gamma,\gamma')\mapsto\psi_\phi(c(\gamma),\gamma c'(\gamma'))$.
\item For either class~$\mathcal Q$ in~(1), $\Ann_\smile(\mathcal Q,L)$ is the set of $c'\in Z^1_f(L)$ such that, for all $L'\in\mathcal Q$, $n\ge0$, pairing data $(\psi,\phi)$ at depth~$n$ and $c\in Z^1_f(L')$, the cup product $\langle c,c'\rangle_{\psi,\phi}$ vanishes.
\item For a submodule $S\subseteq Z^1_f(L)$, put $\mathrm{len}(L;S)=\len_{\calO}(Z^1_f(L)/S)/e_{\calO}$.
\end{enumerate}
\end{definition}

The classes in Definition~\ref{def:loc-tests}(1) are stable under finite sums and sublattices of finite index. The annihilator $\Ann_\smile(\mathcal Q,L)$ is a submodule. If $L=\Lambda^\vee(1)$, the pairing data at depth $n\ge1$ consist of a functional~$\phi$ and a map $L'\to\Lambda$ equivariant modulo~$p^n$ and satisfying the cocycle condition of Definition~\ref{def:loc-tests}(2).

We also use the dimension formula of Bloch and Kato. For a de Rham representation~$V$ over $\operatorname{Frac}\calO$, the classes of cocycles of~$V$ satisfying the local condition form a space of dimension $\dim V^{G_{\mathbb K}}+\dim(D_{\rm dR}(V)/\mathrm{Fil}^0D_{\rm dR}(V))$, where $V^{G_{\mathbb K}}$ is the space of invariants~\cite[Cor.~3.8.4]{BlochKato1990}. Moreover, $\mathcal Q_{\rm cris}\subseteq\mathcal Q_{\rm pcris}\subseteq\mathcal Q_{\rm dR}$~\cite[Th.~5.6.7(ii), Rem.~5.6.8(iii)]{Fontaine1994b}, the descent from a finite Galois extension over which a lattice lies in~$\mathcal Q_{\rm cris}$ being a mean over its Galois group.

\begin{lemma}\label{lem:loc-length}
For a lattice~$L$ in~$\mathcal Q_{\rm dR}$, the module~$Z^1_f(L)$ is free of rank at most $([\mathbb K:\Q_p]+1)\rank_{\calO}L$. If a submodule $S\subseteq Z^1_f(L)$ contains $p^\kappa Z^1_f(L)$, $\kappa\ge0$, then $\mathrm{len}(L;S)\le2[\mathbb K:\Q_p]\,\kappa\,\rank_\calO L$.
\end{lemma}

\begin{proof}
By the dimension formula, $Z^1_f(L)[1/p]$ has dimension $\rank_\calO L+\dim(D_{\rm dR}/\mathrm{Fil}^0)$. This is at most $([\mathbb K:\Q_p]+1)\rank_\calO L$. The latter is at most $2[\mathbb K:\Q_p]\rank_\calO L$. A free $\calO$-module of rank~$n$ modulo~$p^\kappa$ has length $e_\calO\kappa n$ because $p^\kappa\calO=\varpi_\calO^{e_\calO\kappa}\calO$. The quotient $Z^1_f(L)/S$ is a quotient of $Z^1_f(L)/p^\kappa Z^1_f(L)$.
\end{proof}

For Lemma~\ref{lem:loc-graph}, let $\varrho_i\colon\Gamma\to\GL_n(\calO)$, $i\in I$, be finitely many continuous homomorphisms of a profinite group. Put $\mathcal U=\mathrm{Mat}_n(\calO)^{I}$, with $\gamma(y_i)_i=(\varrho_i(\gamma)y_i)_i$, and $z_\gamma=(\varrho_i(\gamma)-1)_i\in\mathcal U$, and let $\mathcal U_0$ be the span of the~$z_\gamma$. Fix a finite free $\calO$-module~$\Lambda$ with a continuous action of~$\Gamma$, and $0\ne\eta\in\calO$. A cocycle $c\colon\Gamma\to\Lambda/\eta\Lambda$ satisfies the linear relations among the~$z_\gamma$ if $\sum_t\alpha_tc(\gamma_t)=0$ whenever $\alpha_t\in\calO$ and $\sum_t\alpha_tz_{\gamma_t}=0$.

\begin{lemma}\label{lem:loc-graph}
\begin{enumerate}
\item If $c\colon\Gamma\to\Lambda/\eta\Lambda$ satisfies the linear relations among the~$z_\gamma$, there are $i_0\ge1$ and a $\Gamma$-equivariant $\calO$-linear map $\Psi\colon\mathcal U'\to\Lambda/\eta\Lambda$, where $\mathcal U'=\mathcal U_0+\eta^{i_0}\mathcal U$. The map satisfies $\Psi(z_\gamma)=c(\gamma)$ for all~$\gamma$. It also satisfies $\Psi(\eta^{i_0}\mathcal U)=0$. In particular, $c$ is continuous. It vanishes on every subgroup on which all~$\varrho_i$ are trivial.
\item Let $\jmath\colon G_{\mathbb K}\to\Gamma$ be a continuous homomorphism and~$\mathcal Q$ a class of Definition~\ref{def:loc-tests}(1) containing $\calO^n$ with the actions $\varrho_i\circ\jmath$ and~$\Lambda$ with the action through~$\jmath$. For $n'\ge0$ let $C_{n'}$ be the module of cocycles $\Gamma\to\Lambda/p^{n'}\Lambda$ that satisfy the linear relations among the~$z_\gamma$, and $C^{\rm cris}_{n'}$ its submodule of those~$c$ for which $c\circ\jmath$ satisfies every relation $\sum_t\alpha_t\zeta(\gamma_t)=0$, $\gamma_t\in G_{\mathbb K}$, that holds for all $\zeta\in Z^1_f(\Lambda)$. Then
\begin{equation*}
 \len_{\calO}\bigl(C_{n'}/C^{\rm cris}_{n'}\bigr)\le\len_{\calO}\bigl(Z^1_f(\Lambda^\vee(1))/\Ann_\smile(\mathcal Q,\Lambda^\vee(1))\bigr)\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof} (1) By hypothesis, $\Psi(\sum_t\alpha_tz_{\gamma_t})=\sum_t\alpha_tc(\gamma_t)$ is well defined and equivariant on~$\mathcal U_0$. The Artin--Rees lemma gives some~$i_0$ for which $\eta^{i_0}\mathcal U\cap\mathcal U_0\subseteq\eta\mathcal U_0$~\cite[Tag~00IN]{StacksNormal} (see also~\cite{Matsumura1986}).

(2) Let $n'\ge1$, $c\in C_{n'}$ and $L=\Lambda^\vee(1)$. The cocycle $\gamma\mapsto z_{\jmath(\gamma)}$ is the coboundary of $(1)_i\in\mathcal U'[1/p]$, and a lift $\psi\colon\mathcal U'\to\Lambda$ of~$\Psi$ gives the first component of the pairing data for~$\mathcal U'$ and~$L$ at depth~$n'$. Let $t_c(c')$ be the pairing of $c\circ\jmath$ with $c'\in Z^1_f(L)$ under the local duality recalled above. Its images under the maps~$\phi$ are the cup products $\langle z\circ\jmath,c'\rangle_{\psi,\phi}$. As $\mathcal U'\in\mathcal Q$, these vanish for $c'\in\Ann_\smile(\mathcal Q,L)$, so $t_c$ vanishes on $\Ann_\smile(\mathcal Q,L)$. Put $V=\Lambda[1/p]$, $A=V/\Lambda$ and $h=p^{n'}$. When $t_c=0$, finite Tate duality and the theorem of Bloch and Kato~\cite[Prop.~3.8]{BlochKato1990} place the image of $[c\circ\jmath]$ in $H^1(\mathbb K,A)$ under division by $h$ in the image of some $v\in H^1_f(\mathbb K,V)$. That theorem applies because $\Lambda\in\mathcal Q$ lies in~$\mathcal Q_{\rm dR}$, as $\mathcal Q_{\rm pcris}\subseteq\mathcal Q_{\rm dR}$.
Multiplication by $h$ kills this image in $H^1(\mathbb K,A)$, so $hv$ lifts to an integral class in $H^1_f(\mathbb K,\Lambda)$ by the exact sequence for $0\to\Lambda\to V\to A\to0$. Subtract its reduction from $[c\circ\jmath]$.
The remaining class in $H^1(\mathbb K,\Lambda/h\Lambda)$ maps to zero in $H^1(\mathbb K,A)$. By the connecting map for multiplication by $h$ on $A$, it comes from $H^0(\mathbb K,A)/hH^0(\mathbb K,A)$. Its representative is the reduction of the integral connecting cocycle obtained by lifting that invariant to $V$. This cocycle is a coboundary over $V$ and satisfies the finite local condition.
Finally, a coboundary in $\Lambda/h\Lambda$ lifts by choosing any preimage of its defining vector in $\Lambda$. Thus $c\circ\jmath$ itself is the reduction of an integral finite cocycle, and every relation defining $C^{\rm cris}_{n'}$ holds. Write $Z^1_f(L)/\Ann_\smile(\mathcal Q,L)$, which we may assume of finite length, as $\bigoplus_{s\le s_0}\calO x_s$ with $x_s$ of annihilator~$\varpi_\calO^{a_s}$. We test two independent uniformly distributed elements $\mathbf c,\mathbf c'$ of the finite module~$C_{n'}$ at $s=1,\dots,s_0$ in turn by $c\mapsto t_c(x_s)$. These tests take values in $(\calO/p^{n'}\calO)[\varpi_\calO^{a_s}]$, which has at most $q_\calO^{a_s}$ elements. By Lemma~\ref{lem:dict-sequential} each test passes, given the earlier ones, with probability at least $q_\calO^{-a_s}$, and if all pass, $t_{\mathbf c}=t_{\mathbf c'}$ and the two elements collide modulo~$C^{\rm cris}_{n'}$. So this collision has probability at least $q_\calO^{-\sum_sa_s}$. Its probability is $q_\calO^{-\len_\calO(C_{n'}/C^{\rm cris}_{n'})}$ (Proposition~\ref{prop:dict-collision} with $j=e_\calO n'$), and $\sum_sa_s$ is the right-hand side of the inequality.
\end{proof}

\subsection{The one-place bound}\label{subsec:loc-bound}

Now $p=\ell$, $\mathbb K=E_w$ for a place $w\mid\ell$ of~$E$, $d_w=[E_w:\Q_\ell]$, $H=r^8$, and $\calO_0$ is the valuation ring of the maximal unramified subfield of~$E_w$. The embeddings~$\sigma$ of~$E_w$ are the complex embeddings of~$E$ inducing~$w$ (through~$\iota$), with classes $\tau_\sigma\in\mathcal{P}$ and signs $\epsilon_\sigma=\epsilon_{\rm CM}(\sigma)$ (Section~\ref{subsec:dat-field}). Put $\beta_\sigma=\beta_1$ if $\tau_\sigma\in\mathcal{S}$ and $\beta_\sigma=\beta_2$ otherwise (Section~\ref{subsec:dat-separated}). Then $w_j(\tau_\sigma)=\beta_\sigma+(2j+1)H$ for $0\le j\le m$ by~\eqref{eq:dat-order} and~\eqref{eq:row-weights}.

Let $1\le r'\le r$, $0\le t'\le t_r$, $\mathbf u$ the restriction to the embeddings over~$w$ of a family in $\mathfrak W_{r',t'}$ (choose $j_{\mathbf u}$ satisfying (i) to~(iii) of Definition~\ref{def:cyc-row-type}), and $U(\sigma)=\mathbf u(\sigma)\cup\{0,\dots,t'-1\}$. We consider two cases for a lattice~$\Lambda$ and specify $x_\Lambda$ in each. In the first, $\Lambda$ comes from $R\in\mathcal R_{r',t'}$ (Definition~\ref{def:cyc-row}) and has rank~$r'$, weights $\mathbf u(\sigma)$ at~$\sigma$ and $x_\Lambda=1$. In the second, $\Lambda$ has rank one, one weight $c_0\in\{0,\dots,t'-1\}$ at all~$\sigma$, and $x_\Lambda=t_r$. We use the classes $\mathcal Q_{\rm cris}(U)$ and, for $\ell\in\{p_0,p_1\}$ only, the $\mathcal Q_{\rm pcris}(U,\Pi)$ in which every $\Pi(\varsigma)$ contains $X^{e_\ell}-1$, $e_\ell=\lcm_{1\le i\le r}(\ell^i-1)$, and a monic polynomial in $\Z_\ell[X]$ of degree at most $(r+t_r)r$. The local error term $\mathrm{loss}(\ell)$ is given by
\begin{equation}\label{eq:loc-F}
 \mathsf F=(2\beta_1)!\,\Bigl(\prod_{\max(0,\beta_1-30H^3)<n\le\beta_1+30H^3}n\Bigr)^{H^3}\,,\qquad
 \mathrm{loss}(\ell)=C_{\rm loc}\,\frac mk\,v_\ell\bigl((p_0p_1)^{\beta_1}\mathsf F\bigr)\,,
\end{equation}
with $C_{\rm loc}=3C_{\rm cr}$, $C_{\rm cr}$ the absolute constant of Proposition~\ref{prop:loc-crystalline} in the appendix.

\begin{proposition}[One-place bound]\label{prop:loc-defect}
Let $x$ be sufficiently large, let $\calO\supseteq\calO_0$ be a coefficient ring whose fraction field is Galois over~$\Q_\ell$, $\mathcal Q$ one of the classes above, and $\Lambda\in\mathcal Q$ a lattice over~$\calO$ as in either case above. Then
\begin{equation}\label{eq:loc-defect}
 \mathrm{len}\bigl(\Lambda^\vee(1);\Ann_\smile(\mathcal Q,\Lambda^\vee(1))\bigr)\le d_w\,\rank_{\calO}(\Lambda)\,\frac{\mathrm{loss}(\ell)}{x_\Lambda}\,.
\end{equation}
The term $\mathrm{loss}(\ell)$ vanishes unless $\ell\mid p_0p_1$ or $\ell\le2\beta_1$, and $\sum_\ell\mathrm{loss}(\ell)\log\ell\le C\,\frac mk\,\beta_1\mathcal{L}$.
\end{proposition}

Put $\nu_0=H^2+1$ and $\beta^\pm_\sigma=w_{j_{\mathbf u}}(\tau_\sigma)\pm2t_r$.

\begin{lemma}\label{lem:loc-windows}
In the situation of Proposition~\ref{prop:loc-defect}, let $L=\Lambda^\vee(1)$.
\begin{enumerate}
\item For every $u\in U(\sigma)$, the integer~$u$ lies in $[-\nu_0,\nu_0]\cup(-\epsilon_\sigma)[\beta^-_\sigma,\beta^+_\sigma]$. For every $u\in U(\sigma)$, the transformed integer $-u-1$ lies in $[-\nu_0,\nu_0]\cup\epsilon_\sigma[\beta^-_\sigma,\beta^+_\sigma]$. Moreover, $\beta_\sigma\le\beta^-_\sigma<\beta^+_\sigma\le\beta_\sigma+\nu_0$.
\item If $x_\Lambda=1$, at most $\lfloor r'm/k\rfloor$ weights of~$L$ at~$\sigma$, with multiplicity, lie in $[-\nu_0,\nu_0]$. If $x_\Lambda=1$, every negative weight~$u$ of~$\Lambda$ or of~$L$ has $2u\le-H$. If $x_\Lambda=t_r$, the weights of~$L$ lie in $[-\nu_0,0]$.
\item The lattice~$L$ lies in~$\mathcal Q_{\rm pcris}$ with weights in $U^\vee=(\{-u-1:u\in U(\sigma)\})_\sigma$. If $\Lambda$ lies in~$\mathcal Q_{\rm cris}$, then so does~$L$. If $\mathcal Q=\mathcal Q_{\rm pcris}(U,\Pi)$, every $Q\in\Pi(\varsigma^{-1})$ annihilates~$\varsigma$ on~$L$.
\end{enumerate}
\end{lemma}

\begin{proof} Parts (1) and~(2) follow from Definition~\ref{def:cyc-row-type} and the two cases for~$\Lambda$, as $0\le j_{\mathbf u}\le m$, $2t_r<H$ and $(2m+2)H\le H^2$. Part~(3) holds because duality and the twist by~$\chi_p$ preserve the classes, transform the weights as stated, and act on $D_{\rm pcris}$ by the inverse transpose.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:loc-defect}]
By Lemma~\ref{lem:loc-windows}(3) and $\mathcal Q_{\rm pcris}\subseteq\mathcal Q_{\rm dR}$, $L=\Lambda^\vee(1)$ lies in~$\mathcal Q_{\rm dR}$, so Lemma~\ref{lem:loc-length} applies. The class $\mathcal Q_{\rm pcris}(U,\Pi)$ occurs only when $\ell$ is $p_0$ or~$p_1$, which split in~$E$ (Lemma~\ref{lem:auxiliary-primes}(1),(2)). There Proposition~\ref{prop:loc-tame} applies with $r_0=r$, $r_1=(r+t_r)r$, $\nu=\nu_0$, $\beta_*=\beta^-_\sigma$, $\nu'=4t_r$ and $\epsilon_0=\epsilon_\sigma$. It gives $\kappa\le Cr^{16}$ and $2\kappa x_\Lambda\le10Cr^{17}\le\mathrm{loss}(\ell)$ (Lemmas~\ref{lem:loc-windows} and~\ref{lem:sizes}(1),(4), and $\ell\ge b^{10}$). For $\mathcal Q_{\rm cris}(U)$, Proposition~\ref{prop:loc-crystalline} applies: with $c_*=\lfloor2v_\ell(\mathsf F)/(kt_r)\rfloor$ and $m_\Lambda=\lfloor\rank_{\calO}(\Lambda)m/(kx_\Lambda)\rfloor$ as there, $\rank_{\calO}(\Lambda)c_*m+m_\Lambda v_\ell(\mathsf F)\le3\rank_{\calO}(\Lambda)(m/k)v_\ell(\mathsf F)/x_\Lambda$, as $x_\Lambda\le t_r$. The last two assertions hold because $\mathsf F$ is a product of at most $2\beta_1+60H^6$ integers, each at most $2\beta_1$, as $30H^3\le\beta_1$ (Lemma~\ref{lem:sizes}).
\end{proof}

\section{One twist for all tests}\label{sec:twist}

At each coefficient place $(\ell,\iota)\in\mathcal I$, this section chooses one twist. Its first~$m$ powers give $\ell$-adic bounds for the determinants of the projected pairings of Definition~\ref{def:prj-tested} on the images of the lifts and for the ratios~$R_{\nu,z}$ of Haar means of products of two winding sums. These determinants have the Gaussian expression of Lemma~\ref{lem:prj-projection}. Following Ribet~\cite{Ribet1976}, operators acting on a lift image by scalars give the bound. Through Haar probabilities of lattices (absolute values of determinants), the scalars are bounded by lengths of modules of cocycles along independent uniform steps (Sections~\ref{sec:cyclotomic} to~\ref{sec:local}). The estimates of Lemma~\ref{lem:tw-roots}, applied to uniformly distributed roots of unity of $\ell$-power order, give a choice that keeps these lengths small at all~$m$ powers of one twist. For example, let a planar Brownian motion start at the center of a disk whose boundary is divided into $\ell^n$ equal arcs labeled by the $\ell^n$-th roots of unity. The label of the arc through which it exits is uniformly distributed (Section~\ref{subsec:gau-stopped}). Conditioning on a primitive label gives a uniformly distributed primitive root.

Throughout, $H=r^8$, $v_\ell$ is the valuation of~$\Qbar_\ell$ with $v_\ell(\ell)=1$, $\overline{\Z}_\ell$ its valuation ring, and $v_\ell(\alpha)=v_\ell(\iota(\alpha))$ for $\alpha\in\C$. The Galois vocabulary, cocycles and coboundaries are those of Definition~\ref{def:prj-galois} and Section~\ref{sec:hecke} (without continuity for an abstract group). Fix a complex conjugation $\mathsf c\in G_F\setminus G_E$, as in Section~\ref{sec:hecke}. Since $E/F$ is quadratic, $G_E=\Gal(\Qbar/E)$ is normal in~$G_F$, and $\gamma^\dagger=\mathsf c\gamma^{-1}\mathsf c$ defines an anti-involution of~$G_E$.

\begin{definition}\label{def:tw-allowance}
Let $X_0$ be the integer of Proposition~\ref{prop:cyc-odd-selmer} for $(N_c,t_0,E_c)=(N_1d,t_r,E)$, $\mathrm{loss}(\ell)$ the local error term of Proposition~\ref{prop:loc-defect}, $c_\ell$ as in Definition~\ref{def:prj-pairs}, and $C_{\mathrm{row}}=C_S+4$ with $C_S$ the absolute constant of Lemma~\ref{lem:cyc-detection}. At~$\ell$ we use the bound $L_{\mathrm{row}}(\ell)$ and precision $n_\ell$ given by
\begin{equation}\label{eq:tw-allowance}
 L_{\mathrm{row}}(\ell)=H^{C_{\mathrm{row}}}\bigl(c_\ell+v_\ell(X_0)\bigr)+4n_F\,\mathrm{loss}(\ell)\,,\qquad n_\ell=\bigl\lfloor r\,L_{\mathrm{row}}(\ell)\bigr\rfloor+1\,,
\end{equation}
and $\gamma_j(\ell)=L_{\mathrm{row}}(\ell)\log\ell$ for $1\le j\le m$.
\end{definition}

This section proves Proposition~\ref{prop:twists} with these $\gamma_j(\ell)$. The images $u_j(\vartheta)(S_j)$, the lines spanned by the rank-one lifts of~$1$ and the corresponding idempotents are those of Section~\ref{subsec:gen-twists}.

\subsection{A congruence multiplier}\label{subsec:tw-multiplier}

Let $\calO$ be a discrete valuation ring with normalized valuation~$v_\calO$, $A$ a commutative $\calO$-algebra, $\Gamma$ a group, $\Pi$ a finite set and $u_{\pi'}\colon\Gamma\to\GL_n(\calO)$, $\pi'\in\Pi$, homomorphisms, extended linearly to group algebras, and put $z_\gamma=(u_{\pi'}(\gamma)-1)_{\pi'\in\Pi}$. A cocycle~$\xi$ with values in $(\calO/\mathsf q_1)^{n'}$, for an action through $\GL_{n'}(\calO)$, satisfies the linear relations among the~$z_\gamma$ if $\sum_\gamma h(\gamma)\xi(\gamma)=0$ for every finitely supported $h\colon\Gamma\to\calO$ with $\sum_\gamma h(\gamma)z_\gamma=0$ (as in Lemma~\ref{lem:loc-graph}). Fix a finite totally ordered set~$\Xi$, elements $\varsigma_{i,\pm},\phi_{i,\pm}\in\Gamma$ and polynomials $\mathsf e_i\in\calO[X]$ for $i\in\Xi$, and put $R=\calO[X_i:i\in\Xi]$ and $X^{\Xi'}=\prod_{i\in\Xi'}X_i$.

\begin{definition}\label{def:tw-ordered}
Let $\Xi'\subseteq\Xi$, $\omega\in\calO$ and $l\ge0$, let $\mathcal Z$ be an $\calO$-module of functions on~$\Gamma$, and for $L\subseteq\Gamma$ let $\mathcal Z_L$ consist of the elements vanishing on~$L$. For $(\Xi',\omega,l)$ we impose the following condition on~$\mathcal Z$. There must exist $L\subseteq\Gamma$ with both of the following properties.
\begin{enumerate}
\item If $j\in\Xi'$ and $\xi\in\mathcal Z_L$ satisfies $\xi(\varsigma_{i,+})=\xi(\varsigma_{i,-})$ for $i<j$ and $\xi(\phi_{i,+})=\xi(\phi_{i,-})$ for $i<j$ in~$\Xi'$, then $\omega\,\xi(\varsigma_{j,+})=\omega\,\xi(\varsigma_{j,-})$.
\item Every submodule $\mathcal S\subseteq\mathcal Z_L$ whose elements vanish at all~$\varsigma_{i,\pm}$ and satisfy $\xi(\phi_{i,+})=\xi(\phi_{i,-})$ for $i\in\Xi'$ has $\len(\mathcal Z/\mathcal Z_L)+\len(\mathcal S/\mathcal S[\omega])\le l$, where $\mathcal S[\omega]$ is the kernel of~$\omega$.
\end{enumerate}
\end{definition}

\begin{proposition}[Congruence multiplier]\label{prop:tw-multiplier}
Assume:
\begin{enumerate}
\item The Hecke eigensystem~$\pi$ lies in $\Pi_{\mathrm{mk}}\subseteq\Pi$. The integers $r',t'\ge1$ satisfy $r'+t'=n$. For $\pi'\in\Pi_{\mathrm{mk}}$, in one basis, $u_{\pi'}=\varrho_{\pi'}\oplus\varkappa_0\oplus\dots\oplus\varkappa_{t'-1}$ with homomorphisms $\varrho_{\pi'}\colon\Gamma\to\GL_{r'}(\calO)$ and characters $\varkappa_c\colon\Gamma\to\calO^\times$, where $\varkappa_0=1$. The image $\varrho_\pi(\Gamma)$ spans $\mathrm{Mat}_{r'}(\calO)$. For each~$\pi'\in\Pi_{\mathrm{mk}}$, there are $\gamma_{\pi'}\in\Gamma$ and $y_{\pi'}\in\calO$ with $\varrho_{\pi'}(\gamma_{\pi'})=y_{\pi'}I$, $y_{\pi'}-1\in\calO^\times$ and all $\varkappa_c(\gamma_{\pi'})=1$;
\item The algebra $\mathsf S$ and its ideal~$\mathfrak J$ satisfy the containment conditions of Definition~\ref{def:hk-trace-module} (with $\Gamma$, $A$ and $\prod_{\pi'\in\Pi}A[X_i:i\in\Xi]$ in place of $G_E$, $\Qbar_\ell$ and~$\mathcal F_\Pi$) for the~$u_{\pi'}$, the triples $(i,\varsigma_{i,\pm},\phi_{i,\pm})$, the~$\mathsf e_i$ and a modulus $\mathsf q\ne0$. For all $c$, $i$ and signs, the modulus satisfies $\mathsf q\mid\mathsf e_i(\varkappa_c(\phi_{i,\pm}))-1$;
\item The elements $\gamma_{\mathrm{sep}}\in\Gamma$ and $0\ne\omega\in\calO$ satisfy $\prod_{c'\ne c}(\varkappa_c(\gamma_{\mathrm{sep}})-\varkappa_{c'}(\gamma_{\mathrm{sep}}))\mid\omega$ for every~$c$. The map $\mathrm{ty}\colon\Xi\to\{0,\dots,t'-1\}$ is nondecreasing;
\item The modulus $\mathsf q_0\in\calO$ is nonzero. The cocycles $\Gamma\to(\calO/\mathsf q_0)^{r'}$ for~$\varrho_\pi$ that satisfy the linear relations among the~$z_\gamma$ and vanish at all $\varsigma_{i,\pm}$ and at~$\gamma_\pi$ form a module of length at most $l_0<v_\calO(\mathsf q_0)$;
\item The family $(\varsigma_w,\mathsf{ann}_w)_{w\in\Sigma_{\mathrm{aux}}}$ is finite in $\Gamma\times\calO[X]$. For all $c$, $w$ and $\pi'\in\Pi$, it satisfies $\varkappa_c(\varsigma_w)=1$ and $(u_{\pi'}(\varsigma_w)-1)\,\mathsf{ann}_w(u_{\pi'}(\varsigma_w))=0$;
\item The set $K\subseteq\Gamma$ is finite. For each~$c$, every module~$\mathcal Z$ of cocycles $\Gamma\to\calO/\mathsf q$ for~$\varkappa_c$ that satisfy the linear relations among the~$z_\gamma$ and vanish at the~$\varsigma_w$, such that $(\varkappa_c(\gamma_{\mathrm{sep}})-1)\xi=0$ for every coboundary $\xi\in\mathcal Z$, satisfies the two conditions of Definition~\ref{def:tw-ordered} for $(\mathrm{ty}^{-1}(c),\omega,l_c)$ with one choice of~$L$. No such module has a nonzero element vanishing on~$K$.
\end{enumerate}
For finitely supported $g\colon\Gamma\to\Z_{\ge0}$ put $\mu=(\gamma_\pi\gamma_{\mathrm{sep}}-1)-y_\pi(\gamma_{\mathrm{sep}}-1)+\mathsf q_0\omega\sum_\gamma g(\gamma)(\gamma-1)$ and $\mathsf b(\pi')=\det u_{\pi'}(\mu)$. Then $\mathsf b\in\mathsf S$ and $\mathsf b=0$ on~$\Pi_{\mathrm{mk}}$. There are $\mathsf f\in\mathsf S$ with $\mathsf f\mathsf b\in\mathfrak J$ and $c_0\in\calO$ such that on~$\Pi_{\mathrm{mk}}$ the coefficients of~$\mathsf f$ at the $X^{\Xi'}$ with $\Xi'\subsetneq\Xi$ vanish, the coefficient of $\mathsf f(\pi)$ at~$X^\Xi$ is the image of~$c_0$, and
\begin{equation}\label{eq:tw-multiplier}
 v_\calO(c_0)\le l_0+\sum_{c<t'}l_c+t'\Bigl(\sum_{w\in\Sigma_{\mathrm{aux}}}v_\calO(\mathsf{ann}_w(1))+2\abs{K}\,v_\calO(\omega)\Bigr)+(\abs\Xi+1)\,v_\calO(\omega)\,.
\end{equation}
\end{proposition}

\begin{proof}
By Amitsur's identity $\det(1-T\sum_kA_k)=\prod_{[w]}\det(1-T^{\abs w}A_w)$ over the cyclic classes of primitive words~\cite{Amitsur1980} (see~\cite[(1.12) and \S5]{FoataZeilberger1999}), applied to $A_k=p_kE_k\otimes u_{\pi'}(\gamma_k)$, the characteristic coefficients of $u_{\pi'}(\sum_kp_kE_k\gamma_k)$ lie in~$\mathsf S$ for $p_k\in R$ and matrix units~$E_k$. So $\mathsf b\in\mathsf S$, and $\mathsf b=0$ on~$\Pi_{\mathrm{mk}}$ as $\varkappa_0(\mu)=0$.

On~$\Pi_{\mathrm{mk}}$, $\tau_0=\prod_{\pi'\in\Pi_{\mathrm{mk}}}(\gamma_{\pi'}-y_{\pi'})/(1-y_{\pi'})$ acts by~$0$ on the summand of rank~$r'$ and by~$1$ on the characters, and $\tau=\tau_0\prod_{c\ne0}(\gamma_{\mathrm{sep}}-\varkappa_c(\gamma_{\mathrm{sep}}))$ by $D=\prod_{c\ne0}(1-\varkappa_c(\gamma_{\mathrm{sep}}))\mid\omega$ on the trivial block and by~$0$ elsewhere, so $u_{\pi'}(\alpha\tau)=0$ for~$\alpha$ in the augmentation ideal~$\mathfrak A$ of $R[\Gamma]$. Let $v_1,\dots,v_{d_0}\in\mathfrak A$ map to a basis of the span of the~$z_\gamma$, in which~$z_\gamma$ and~$u(\mu)$ have coordinate rows~$z_\gamma$ and~$\nu$, and put $v^+=((\gamma-1)_{\gamma\in K},(\varsigma_w-1)_w,(v_k)_k)$ and $\nu^+=(0,0,\nu)$, so that $u(\nu^+v^+)=u(\mu)$. Let~$\mathcal N^+$ be the left $R[\Gamma]$-module generated by the rows
\begin{equation}\label{eq:tw-rows}
 z_{\gamma\gamma'}-z_\gamma-\gamma z_{\gamma'}\,,\quad\mathsf qz_\gamma\,,\quad z_{\varsigma_{i,\pm}}-X_i\mathsf e_i(\phi_{i,\pm})z_{\phi_{i,\pm}}\,,\quad(\gamma-1)\nu^+\,,\quad e_{\gamma''}-z_{\gamma''}\,,\quad e_w-z_{\varsigma_w}\,,\quad \mathsf{ann}_w(\varsigma_w)e_w\,,
\end{equation}
with~$z_\gamma$ in the last coordinates, $\gamma''\in K$, and $e_{\gamma''}$, $e_w$ unit rows. By the cocycle identity, (2) and~(5), a square matrix~$Y$ over~$\mathcal N^+$ has $u(Yv^+)=u(\beta)+u(\alpha)u(\mu)$ with~$\alpha$ over~$\mathfrak A$ and $\tr u(\beta_k\gamma)\in\mathfrak J$ for all $k,\gamma$. Multiplying Cramer's identity~\cite[Ch.~XIII, \S4]{Lang2002} $u(\nu^+)\mathrm{adj}(u(Y))u(Yv^+)=\det u(Y)\,u(\mu)$ on the right by $\mathrm{adj}(u(\mu))u(\tau)$ and taking traces gives $\mathsf f_{Y}\mathsf b=\tr(u(\nu^+)\mathrm{adj}(u(Y))u(\beta)\mathrm{adj}(u(\mu))u(\tau))\in\mathfrak J$ for $\mathsf f_{Y}=\det u(Y)\tr u(\tau)-\tr(u(\nu^+)\mathrm{adj}(u(Y))u(\alpha)u(\tau))$, which lies in~$\mathsf S$ (Cayley--Hamilton and the characteristic-coefficient calculation above) and equals $D\det u_{\pi'}(Y)$ on~$\Pi_{\mathrm{mk}}$.

Let~$\calO$ be complete with uniformizer~$\varpi$ and residue field of $q_\calO$ elements, as in Section~\ref{subsec:tw-columns} (for general~$\calO$, by the elementary divisor theorem~\cite[Ch.~III, \S7]{Lang2002}). As $\varrho_\pi(\calO[\Gamma])=\mathrm{Mat}_{r'}(\calO)$, the images under~$\varrho_\pi$ at $X=0$ of the rows of the first four kinds are the $r'\times d_0r'$ matrices with rows in a submodule~$U$ of~$\calO^{d_0r'}$, whose annihilator in $(\calO/\mathsf q_0)^{d_0r'}$ consists, through the coordinates of the~$z_\gamma$, of cocycles as in~(4) (by the fourth kind the value at~$\mu$, which is that at~$\gamma_\pi$, is fixed by $y_\pi I$). For~$\mathbf x$ Haar-distributed on~$\calO^{d_0r'}$, $U_j=U+\varpi^j\calO^{d_0r'}$ and $e=v_\calO(\mathsf q_0)$, $\Prob(\mathbf x\in U_e)$ is $q_\calO$ to minus the length of the annihilator (cosets are equally likely, and $\calO/\mathsf q_0$ is self-injective), at least $q_\calO^{-l_0}$ by~(4). Given $\mathbf x\in U_j$, it is Haar-distributed on~$U_j$ and lies in~$U_{j+1}$ with probability $q_\calO^{-d_j}$, $d_j$ nonincreasing as~$\varpi$ maps $U_j/U_{j+1}$ onto $U_{j+1}/U_{j+2}$. Hence $\sum_{j<e}d_j\le l_0<e$ forces $d_j=0$ from some $j<e$ on, and by continuity along decreasing events $\Prob(\mathbf x\in U)=\Prob(\mathbf x\in U_e)$. A matrix~$B$ whose rows form a basis of~$U$ has $\abs{\det B}=\Prob(\mathbf x\in U)$ (by Gaussian elimination: shears preserve the Haar law and $\diag(a_k)$ multiplies it by $\prod_k\abs{a_k}$). Its rows, in $d_0$ blocks of~$r'$, lift to~$\mathcal N^+$ and with the rows $e_{\gamma''}-z_{\gamma''}$ and $e_w-z_{\varsigma_w}$ form~$Y_{\mathrm{row}}$ with $v_\calO\det\varrho_\pi(Y_{\mathrm{row}})|_{X=0}\le l_0$.

At each~$\varkappa_c$, a functional to $\calO/\mathsf q$ on the last coordinates killing the rows of the first, second and fourth to sixth kinds is a cocycle as in~(6) vanishing on~$K$ ($\varkappa_c(\mu)$ being a unit times $\varkappa_c(\gamma_{\mathrm{sep}})-1$), hence zero. By Nakayama's lemma~\cite[Tag~00DV]{StacksNormal} some $d_0$ of these rows map at every~$\varkappa_c$ to the identity in the last coordinates. Fix~$c$, let $\Xi_c=\mathrm{ty}^{-1}(c)$ and~$\mathfrak k_c$ the ideal of the~$X_i$ with $\mathrm{ty}(i)<c$, and reduce $\varkappa_c(\mathcal N^+)$ modulo the~$e_w$ and the selected rows to $\mathcal N_c\subseteq R^{K}$. The module $\mathcal M=R^{K}/(\mathcal N_c+\mathfrak k_cR^{K})$ is generated by the images~$\hat z_\gamma$, $\gamma\in K$, with $\hat z_{\varsigma_{i,\pm}}=X_i\hat z_{\phi_{i,\pm}}$, and the dual of $\sum_\gamma\calO\hat z_\gamma$, which~$\mathsf q$ kills, is a module~$\mathcal Z$ as in~(6), with a set~$L$ as in Definition~\ref{def:tw-ordered}. As $d\Fitt_0(\mathcal M'/Rv)\subseteq\Fitt_0(\mathcal M')$ when~$d$ kills the class of~$v$, imposing $\sum_{\gamma\in L}\calO\hat z_\gamma$ along a composition series and then the $\hat z_{\phi_{j,+}}-\hat z_{\phi_{j,-}}$, $j\in\Xi_c$, in increasing order multiplies~$\Fitt_0$ by an element of valuation $\len(\mathcal Z/\mathcal Z_L)$ and by the~$\omega X_j$, because by clause~(1) and duality $\omega(\hat z_{\varsigma_{j,+}}-\hat z_{\varsigma_{j,-}})$ vanishes once the earlier ones are imposed ($X_i\in\mathfrak k_c$ for $i<j$ outside~$\Xi_c$). The final quotient~$\mathcal M'$ modulo the~$X_i$ is $\calO^{K}/N_0$, with dual a module~$\mathcal S$ as in clause~(2), injective on~$K$. For independent uniform $\boldsymbol\eta,\boldsymbol\eta'\in\mathcal S$, the chain rule (Lemma~\ref{lem:dict-sequential}) for the tests $\omega\boldsymbol\eta=\omega\boldsymbol\eta'$ and $\boldsymbol\eta|_{K}=\boldsymbol\eta'|_{K}$ ($\mathcal S[\omega]$ embeds in $((\calO/\mathsf q)[\omega])^{K}$) and clause~(2) give $1/\#\mathcal S\ge q_\calO^{\len(\mathcal Z/\mathcal Z_L)-l_c-\abs{K}v_\calO(\omega)}$. The determinant formula for a lattice basis identifies $1/\#\mathcal S$ with the absolute value of the determinant of a basis of~$N_0$, whose rows lift to relations of~$\mathcal M'$, so some $\Phi_cX^{\Xi_c}\in\Fitt_0(\mathcal M)$ has $v_\calO(\Phi_c(0))\le l_c+(\abs{\Xi_c}+\abs{K})v_\calO(\omega)$, and an $R$-combination~$\Delta_c$ of determinants of square matrices over~$\mathcal N_c$, lifted to~$\mathcal N^+$, has $\Delta_c\equiv\Phi_cX^{\Xi_c}$ modulo~$\mathfrak k_c$. Lagrange interpolation in~$\gamma_{\mathrm{sep}}$, integral after multiplication by~$\omega$ by~(3), combines one matrix chosen at each~$c$, the $\mathsf{ann}_w(\varsigma_w)e_w$ and the selected rows into a matrix~$Y_{\mathrm{ch}}$ over~$\mathcal N^+$ with $\det\varkappa_c(Y_{\mathrm{ch}})$ equal to $\omega^{\abs{K}}\prod_w\mathsf{ann}_w(1)$ times the determinant chosen at~$c$.

Let~$\mathsf f$ be the combination, with the products of the chosen coefficients, of the~$\mathsf f_{Y}$ for $Y=\tau_0Y_{\mathrm{ch}}+(1-\tau_0)Y_{\mathrm{row}}$. On~$\Pi_{\mathrm{mk}}$, $\mathsf f=D\det\varrho_{\pi'}(Y_{\mathrm{row}})(\omega^{\abs{K}}\prod_w\mathsf{ann}_w(1))^{t'}\prod_c\Delta_c$. Modulo $(X_i^2)_i$ the product of the~$\Delta_{c'}$ with $c'<c$ is divisible by the~$X_i$ of type below~$c$, which kill the error of~$\Delta_c$ in~$\mathfrak k_c$. Hence, modulo $(X_i^2)_i$, $\mathsf f(\pi')$ is $X^\Xi$ times a constant, at~$\pi$ equal to $c_0=D\det\varrho_\pi(Y_{\mathrm{row}})|_{X=0}(\omega^{\abs{K}}\prod_w\mathsf{ann}_w(1))^{t'}\prod_c\Phi_c(0)$, and the bounds for $v_\calO\det\varrho_\pi(Y_{\mathrm{row}})|_{X=0}$ and the $v_\calO(\Phi_c(0))$ give~\eqref{eq:tw-multiplier}.
\end{proof}

\subsection{Columns at the original level}\label{subsec:tw-columns}

\paragraph{The two levels.} For a twist~$\vartheta$, let $\psi_\vartheta$ be the character of Definition~\ref{def:cyc-avatar}. Fix $1\le j\le m$. Take for~$\mathcal D$ either the data for the $j$-th lift at~$\vartheta$ with the polynomials of a representation in~$\Pi_{\mathrm{typ}}$, or the rank-one data at~$\vartheta$ attached to $(\nu,z)\in\mathcal P_{1,j}$ (Definition~\ref{def:prj-apt}). By Lemma~\ref{lem:prj-apt} these data satisfy (1) to~(4) of that definition for~$\vartheta$. Write $r'=n_{\mathcal D}$ for the source rank, $t'=t_{\mathcal D}$ for the increment and $n=r'+t'$. The target group is $\U(\mathcal{X}_{\mathcal D})$. Write $\mu_{\mathcal D}$ for the character, $\psi_{\mathcal D}$ for its tuple of characters on the residue-field units and $\underline P=(P_w)_{w\in\Sigma_{01}}$ for the tuple of polynomials. By condition~(1), $\psi_{\mathcal D,w}=\vartheta_w$ at $w\in Q_\vartheta$, the character of~$k_w^\times$ induced by~$\vartheta$ (Definition~\ref{def:row-twist}). Let $\mathsf J_w\subseteq\GL_n(\calO_{E_w})$ consist of the elements whose reduction has the first~$r'$ columns of the identity at $w\in\Sigma_{01}$ (the target level of Proposition~\ref{prop:prj-split-polynomial}(3)) and at $w\in Q_\vartheta$ if $r'=1$, and the first~$r'$ rows of the identity at $w\in Q_\vartheta$ if $r'=r$. In the last case a target form of the prescribed level fixed by the subgroup fixing the first~$r'$ columns would vanish. Indeed, such a form is fixed by the elementary matrices at $(1,n)$ of this group and by those at $(n,1)$ of the level~$\mathsf K^{\rm aux}_\vartheta$ of Definition~\ref{def:gen-single-lift}, hence by the matrices $\diag(y,1,\dots,1,y^{-1})$ that they generate. These act by $\psi_{\mathcal D,w}(y)^{-1}$, so the form is $\E[\psi_{\mathcal D,w}(\mathbf y)^{-1}]=0$ times itself, for $\mathbf y$ uniform on~$k_w^\times$. Each~$\mathsf J_w$ contains the principal congruence subgroup and is normalized by the elements~$\tilde{\mathsf k}$ reducing to $\diag(\bar{\mathsf k},1)$ with $\bar{\mathsf k}\in\GL_{r'}(k_w)$. These act on the $\mathsf J_w$-fixed forms by right translation twisted by a character of the determinant, $\bar{\mathsf k}\mapsto\psi_{\mathcal D,w}(\det\bar{\mathsf k})\rho(\tilde{\mathsf k})$, where $\rho$ denotes right translation.

For $w\in\Sigma_{01}$ let $\sigma_w$ be the representation corresponding to~$P_w$, and let $e_{P_w}$, the central idempotent of Definition~\ref{def:tr-good-types} for the twisted action, be the mean~$P_{\sigma_w}$ of Lemma~\ref{lem:tw-types} for~$\rho$. Put $\mathrm{pr}_{\underline P}=\prod_we_{P_w}$, the product of the local isotypic projectors. In its range, the space~$\mathcal F_{\underline P}$ at the original level consists of the algebraic modular forms of the target weight fixed by~$\mathsf J_w$ at $w\in\Sigma_{01}\cup Q_\vartheta$, by the twisted action at $w\in Q_\vartheta$ and by the stabilizer of $\widehat\calO_E^{\,n}$ elsewhere. To obtain $\mathcal F^{\mathrm{mk}}_{\underline P}$ we replace the stabilizer by the principal congruence subgroup at finitely many places~$w_i$ of~$E$ split over~$F$, outside $S_{01}\cup Q_\vartheta\cup\bar Q_\vartheta$ and not above~$\ell$. When $r'=r$, the idempotent~$e_{\mathcal Z}$ described after Definition~\ref{def:prj-tested} is the sum of the projectors~$\mathrm{pr}_{\underline P}$ over the tuples corresponding to representations in~$\Pi_{\mathrm{typ}}$. For $w\in\Sigma_{01}$ the roots of~$P'_w$ are those of~$P_w$ times $\mathrm{nm}(\mu_{\mathcal D,w}^{-1})$, and $P'_w(1)\ne0$ by condition~(3) of Definition~\ref{def:prj-apt}.

\begin{lemma}[Local types]\label{lem:tw-types}
Let $w\in\Sigma_{01}\cup Q_\vartheta$, let $\sigma_w$ be as above if $w\in\Sigma_{01}$ and trivial if $w\in Q_\vartheta$, and let $\pi_w$ be a smooth representation of $\GL_n(E_w)$. On the $\mathsf J_w$-fixed vectors of~$\pi_w$ put $P_{\sigma_w}=(\dim\sigma_w)\E[\overline{\tr\sigma_w(\mathbf k)}\,\psi_{\mathcal D,w}(\det\mathbf k)\,\pi_w(\tilde{\mathbf k})]$, $\mathbf k$ uniformly distributed on $\GL_{r'}(k_w)$. (1) The operator~$P_{\sigma_w}$ is the projection onto the $\sigma_w$-isotypic part of the twisted action along the others. (2) If $\pi_w$ is irreducible and $P_{\sigma_w}v=v$ for a nonzero $\mathsf J_w$-fixed vector~$v$, then the Weil--Deligne representation of $\pi_w\abs{\det}^{(1-n)/2}$, normalized as in Proposition~\ref{prop:prj-attachment}(2), has zero monodromy, and its restriction to inertia is $1^{\oplus t'}\oplus\bigoplus_\alpha\chi_\alpha$ if $w\in\Sigma_{01}$, over the roots~$\alpha$ of~$P'_w$, with the $r'$ distinct characters~$\chi_\alpha$ of Lemma~\ref{lem:prj-local-type}, and $1^{\oplus t'}\oplus\psi_\vartheta^{\oplus r'}$ (through~$\iota$) if $w\in Q_\vartheta$.
\end{lemma}

\begin{proof}
(1) The~$\tilde{\mathsf k}$ normalize~$\mathsf J_w$, and on each finite-dimensional stable subspace $P_{\sigma_w}$ is the isotypic projection by Lemma~\ref{lem:gau-uniform}(3).

(2) By~(1) the~$\tilde{\mathsf k}$ act on the translates of~$v$ through a multiple of $\sigma'_w=\sigma_w\otimes(\psi_{\mathcal D,w}^{-1}\circ\det)$. At~$\Sigma_{01}$ the associated polynomial is~$P'_w$, as twisting by $\chi\circ\det$ multiplies the roots of the associated polynomial by $\mathrm{nm}(\chi)$. At~$Q_\vartheta$ it equals $\lambda\circ\det$ with $\lambda=\vartheta_w^{-1}\ne1$. Hence, after conjugation by a block permutation when $r'=r$ and $w\in Q_\vartheta$, the vector~$v$ is fixed by the pro-unipotent radical of the parahoric subgroup of a block upper triangular parabolic subgroup with blocks of sizes $r'$ and~$t'$. On the reductive quotient of this parahoric subgroup, $v$ transforms by a multiple of $\sigma'_w\otimes1$. For the parameters we use the properties of the local Langlands correspondence recalled in Section~\ref{subsec:hk-operator}. We also use two facts. First, for an admissible representation, the vectors fixed by the pro-unipotent radical of the parahoric subgroup of a block upper triangular parabolic subgroup map isomorphically, as representations of the residue Levi quotient, onto the vectors of the Jacquet module fixed by the principal congruence subgroup of the Levi factor~\cite[Proposition~6.7, pp.~116--117]{MoyPrasad1996}. Second, the irreducible subquotients of the Jacquet modules of an irreducible representation have its supercuspidal support, and those of the Jacquet module of a product are given by the filtration of~\cite[\S2.12]{BZ1977Geometric}.
By these two facts, $\pi_w$ has the supercuspidal support of an irreducible subquotient $\tau_1\otimes\tau_2$ of its Jacquet module with~$\tau_2$ spherical and~$\tau_1$ containing the inflation of~$\sigma'_w$. At~$\Sigma_{01}$, $\tau_1$ is the irreducible induction of the level-zero supercuspidal representations corresponding to the irreducible factors of~$P'_w$, with zero monodromy and inertia $\bigoplus_\alpha\chi_\alpha$ (Lemma~\ref{lem:prj-local-type}). At~$Q_\vartheta$, $\tau_1$ is the product of $\tilde\lambda\circ\det$, where $\tilde\lambda=\lambda\circ\mathrm{red}$ on units, with a spherical representation. By the properties of the local Langlands correspondence, it has zero monodromy and inertia $r'$ copies of $\tilde\lambda\circ\mathrm{Art}_{E_w}^{-1}$, which is~$\psi_\vartheta$ through~$\iota$, as $\psi_\vartheta(\mathrm{Art}_E(\alpha))=\iota\vartheta_w(\mathrm{red}\,\alpha)^{-1}$ for units~$\alpha$ at~$w$ (Definition~\ref{def:cyc-avatar}). As $P'_w(1)\ne0$, respectively $\lambda\ne1$, no segment of the support of~$\tau_1$ is linked to the unramified support of~$\tau_2$. Let $\pi_w=Z(\mu)$ in Zelevinsky's classification, and let~$\mu_i$ consist of the segments of the multisegment~$\mu$ in the support of~$\tau_i$. Then $\pi_w=Z(\mu_1)\times Z(\mu_2)$ is irreducible~\cite[\S\S8.5, 8.6]{Zelevinsky1980}, $\tau_i\simeq Z(\mu_i)$ by the second fact, and the compatibility of the local Langlands correspondence with irreducible products gives the parameter of $\pi_w\abs{\det}^{(1-n)/2}$.
\end{proof}

\begin{lemma}\label{lem:tw-base}
Let $\vartheta$ be of conductor prime to~$\ell$, $\psi=\psi_\vartheta$, and $\mathcal D$, $\underline P$ and the~$w_i$ as above.
(1) The projection $\mathrm{pr}_{\underline P}$ maps the forms of the auxiliary level (Definition~\ref{def:prj-tested}) into~$\mathcal F_{\underline P}$. The groups $\U(\mathcal{X}_{\mathcal D})(F)\cap h\mathsf Kh^{-1}$, for $\mathsf K$ the stabilizer of~$\widehat\calO_E^{\,n}$ and $h\in\U(\mathcal{X}_{\mathcal D})(\A_{F,f})$, have orders dividing~$G_*$, and $G_*\mathrm{pr}_{\underline P}$ preserves integrality at $(\ell,\iota)$.
(2) Let $\pi'$ be a Hecke eigensystem of~$\mathcal F^{\mathrm{mk}}_{\underline P}$, let $r_{\pi'}$ be attached to its Hecke polynomials (Proposition~\ref{prop:prj-attachment}), and put $u_{\pi'}=\mathsf a\,r_{\pi'}\colon G_E\to\GL_n(\Qbar_\ell)$, with $\mathsf a$ the character of Proposition~\ref{prop:cyc-rows}(2). Then $\tr u_{\pi'}(\gamma^\dagger)=\chi_\ell(\gamma)^{t'-1}\tr u_{\pi'}(\gamma)$. At the places above~$\ell$ outside~$S_{01}$, $u_{\pi'}$ is crystalline (Section~\ref{subsec:loc-tests}). It is unramified at the other places outside $S_{01}\cup Q_\vartheta\cup\bar Q_\vartheta\cup\{w_i,\bar w_i\}_i$, and $(u_{\pi'}(\varsigma)-\psi(\varsigma))(u_{\pi'}(\varsigma)-1)=0$ for~$\varsigma$ in the inertia groups at $Q_\vartheta\cup\bar Q_\vartheta$.
(3) Let $v\in S_{01}$ lie above~$p_{i_0}$. There are a tame generator~$\gamma_v$ of~$I_v$ and, for $\varsigma\in I_v$, multisets~$\mu_\varsigma$ of $t'$ copies of~$1$ and $r'$ roots of unity of orders dividing some $p_{i_0}^l-1$ with $l\le r'$, the latter different from~$1$ if $\varsigma=\gamma_v$, such that $\prod_{y\in\mu_\varsigma}(u_{\pi'}(\varsigma)-y)=0$ for all~$\pi'$ as in~(2). If $p_{i_0}=\ell$, then $u_{\pi'}$ is potentially crystalline at~$v$ and this relation holds on the periods~$D_{\mathrm{pcris}}$.
\end{lemma}

\begin{proof}
(1) At $w\in\Sigma_{01}\cup Q_\vartheta$ the auxiliary level contains~$\mathsf J_w$, and at~$Q_\vartheta$ also the~$\tilde{\mathsf k}$. It acts through a character of the reduction~$a$ of the distinguished $r'\times r'$ block. At~$\Sigma_{01}$ this character is trivial (Proposition~\ref{prop:prj-split-polynomial}(3)). At~$Q_\vartheta$ it is $\psi_{\mathcal D,w}(a)^{-1}$ on the stabilizer of $\langle\epsilon_1\rangle$ modulo~$w$ when $r'=1$ (Section~\ref{sec:genus}, and Proposition~\ref{prop:prj-split-polynomial}(3) for the indicator~$\varphi^\star$ of the vectors congruent to~$\epsilon_1$), and $\vartheta_w(\det a)^{-1}=\psi_{\mathcal D,w}(\det a)^{-1}$ on~$\mathsf K^{\rm aux}_\vartheta$ when $r'=r$. As $a\equiv1$ on~$\mathsf J_w$ and $a=\bar{\mathsf k}$ for~$\tilde{\mathsf k}$, a form~$\phi$ of this level has $\E\norm{\rho(\mathbf u)\phi-\phi}^2=0$ for~$\mathbf u$ uniform on the image of~$\mathsf J_w$, and it is fixed at~$Q_\vartheta$ by the twisted action. The projection $\mathrm{pr}_{\underline P}$, a mean of translations by the~$\tilde{\mathsf k}$, preserves both properties. With $h=\gamma y_ck$ as in~\eqref{eq:row-class-sum}, the group $\U(\mathcal{X}_{\mathcal D})(F)\cap h\mathsf Kh^{-1}$ is $\gamma\Gamma_c\gamma^{-1}$, of order dividing~$G_*$ (Lemma~\ref{lem:prj-stabilizers}(2), $n\le6r$). Finally, $\abs{\GL_{r'}(k_w)}\,e_{P_w}$ is $\dim\sigma_w$ times an integral combination of integrality-preserving translations, with $\prod_w\abs{\GL_{r'}(k_w)}\mid G_*$.

(2), (3) The forms of~$\mathcal F^{\mathrm{mk}}_{\underline P}$ being fixed by the~$\mathsf J_w$ and the~$P_{\sigma_w}$, Lemma~\ref{lem:tw-types}(2) and Proposition~\ref{prop:prj-attachment}(2) give the local properties of~$r_{\pi'}$ (spherical outside $\Sigma_{01}\cup Q_\vartheta$, the~$w_i$ and their conjugates) and $r_{\pi'}^{\mathsf c}\simeq r_{\pi'}^\vee\chi_\ell^{1-n}$. The twist by~$\mathsf a$ (Lemmas~\ref{lem:row-splitting} and~\ref{lem:cyc-avatars}) changes the multiplier to~$\chi_\ell^{1-t'}$ (Proposition~\ref{prop:cyc-rows}). The roots of~$P'_w$ lie in $\F_{p_{i_0}^l}^\times$, $l\le r'$ (Lemma~\ref{lem:cyc-matrix-span}(4)), and differ from~$1$. Finally, at~$\bar\Sigma_{01}$, with $\gamma_v=\gamma_{\bar v}^\dagger$, and at~$\bar Q_\vartheta$, conjugate self-duality and $\psi(\varsigma^\dagger)=\psi(\varsigma)$ give the relations from those at~$\bar v$, $\chi_\ell$ being trivial on~$I_v$ for $v\nmid\ell$ and on~$D_{\mathrm{pcris}}$ above~$\ell$.
\end{proof}

\paragraph{Setting.} Fix a twist~$\vartheta$ of conductor prime to~$\ell$ with $\psi=\psi_\vartheta$ trivial on the decomposition groups above~$\ell$ and $\sum_{w\in Q_\vartheta}v_\ell(\psi(\varsigma_w)-1)\le c_\ell$ for tame generators~$\varsigma_w$, and~$\mathcal D$ as above ($r'\le r$, $1\le t'\le t_r$). Let $\Pi_{\mathrm b}$ be the set of Hecke eigensystems of~$\mathcal F_{\underline P}$, and let $\pi\in\Pi_{\mathrm{mk}}\subseteq\Pi_{\mathrm b}$. Suppose that each $\pi'\in\Pi_{\mathrm{mk}}$ admits a representation $R_{\pi'}\in\mathcal R_{r',t'}$ for the untwisted data (Definition~\ref{def:cyc-row}) with $\tr u_{\pi'}=\psi\tr R_{\pi'}+\sum_{c<t'}\chi_\ell^{-c}$, for~$u_{\pi'}$ as in Lemma~\ref{lem:tw-base}(2). Suppose also that each $\psi R_{\pi'}$ has a stable lattice on which an inertia element $\gamma_{\pi'}\in\ker\chi_\ell$ at a place of~$S_{01}$ not above~$\ell$ acts by a scalar~$y_{\pi'}$ with $y_{\pi'}-1\in\calO^\times$. For this lattice, $\gamma_{\pi'}$ and depth~$\ell^{n_\ell}$, we assume that the module of Proposition~\ref{prop:chs-one-character}(2) has length at most $e_\calO(10n_Fr'+1)c_\ell$. Fix $\gamma_0\in G_E$ and an integer $0\le\kappa_\ell\le v_\ell(G_*)$, zero if $\ell>H^2$, with $\chi_\ell(\gamma_0)^i-1\mid\ell^{\kappa_\ell}$ for $0<i<t_r$. If $\ell\le H^2$ we take for~$\gamma_0$ a Frobenius element above some $p_{i_0}\in\{p_0,p_1\}\setminus\{\ell\}$, as $p_{i_0}^i-1$ divides $\abs{\GL_{rt_r}(\F_{p_{i_0}})}$. If $\ell>H^2$ we take an element with $\chi_\ell(\gamma_0)$ reducing to a generator of~$\F_\ell^\times$, as $\ell\nmid N_1d$, $t_r<\ell-1$ (Lemma~\ref{lem:sizes}) and $E\subseteq\Q(\zeta_{N_1d})$. Proposition~\ref{prop:hk-ordered-primes} applies with $y=H$, $t_0=t'$, $N_c=N_1d$, $\gamma_0$ and $h_\gamma=\kappa_\ell$ (Proposition~\ref{prop:cyc-odd-selmer}(3), Section~\ref{subsec:dat-field}, Lemma~\ref{lem:sizes}(2),(3)). For a set~$\mathcal N_\phi$ of pairs $(\tilde w,\phi_w)$ as required there, it gives~$\Xi$ with its types, $S_0$ and, at a depth~$\ell^{n'_\ell}$, places~$w_i$ with tame generators~$\varsigma_i$ and Frobenius elements~$\phi_i$. Put $\varsigma_{i,+}=\varsigma_i$, $\varsigma_{i,-}=\varsigma_i^\dagger$, $\phi_{i,+}=\phi_i$, $\phi_{i,-}=\phi_i^\dagger$. Let $\Pi\supseteq\Pi_{\mathrm b}$ be the set of Hecke eigensystems of~$\mathcal F^{\mathrm{mk}}_{\underline P}$ for these places. Let $\calO\subset\Qbar_\ell$ be the valuation ring of a large finite Galois extension of~$\Q_\ell$ containing the roots of unity of order the exponent of $(\Z/N_1d\Z)^\times$ and the rings~$\calO_0$ of Proposition~\ref{prop:loc-defect}, and let $e_\calO$ be its absolute ramification index. For $\pi'\in\Pi$ let $u_{\pi'}\colon G_E\to\GL_n(\calO)$ be a stable lattice in the representation of Lemma~\ref{lem:tw-base}(2).

These are the data of Section~\ref{subsec:hk-coefficients} for $\mathcal{X}=\mathcal{X}_{\mathcal D}$ with the target weight, the places~$w_i$ and the character~$\mathsf a$, so that $\mathsf N_{\pi'}\simeq u_{\pi'}$. In these data, $\Sigma_{\mathrm b}$ consists of the places above~$\ell$ and those of $S_{01}\cup Q_\vartheta\cup\bar Q_\vartheta$, $\mathsf K^\circ$ is the stabilizer of~$\widehat\calO_E^{\,n}$, and $\mathsf K_{\mathrm b}$ consists of its elements congruent to~$1$ at $\Sigma_{01}\cup Q_\vartheta$. The idempotent~$\mathrm{pr}^\circ$ is the product of the~$e_{P_w}$, of the means of the twisted action at a uniform $\bar{\mathbf k}\in\GL_{r'}(k_w)$ for $w\in Q_\vartheta$, and of the means $P^{\mathsf J}_w=\E[\rho(\mathbf u)]$ for~$\mathbf u$ uniform on the image of~$\mathsf J_w$. The latter are the orthogonal projections onto the $\mathsf J_w$-fixed forms (Lemma~\ref{lem:gau-uniform}(2)), and they commute with the twisted action. As $\mathrm{pr}^\circ$ is a combination of translations by elements of~$\mathsf K^\circ$ with components at $\Sigma_{01}\cup Q_\vartheta$ only, mapping the forms of levels~$\mathsf K_{\mathrm b}$ and~$\mathsf K_{\mathrm{mk}}$ onto~$\mathcal F_{\underline P}$ and~$\mathcal F^{\mathrm{mk}}_{\underline P}$, these are the~$\mathcal A_{\mathrm b}$ and~$\mathcal A_{\mathrm{mk}}$ of that section, with Hecke eigensystems~$\Pi_{\mathrm b}$ and~$\Pi$. By Lemma~\ref{lem:tw-base}(1) we may take $c_{\mathrm{st}}=G_*$ in Section~\ref{subsec:hk-operator}, and the operators~$\Psi_{\Delta'}$ there commute with~$\mathrm{pr}^\circ$, whose translations lie in~$\mathsf K^\circ_{\mathrm{mk}}$.

\subsection{The determinant test}\label{subsec:tw-test}

\begin{proposition}[Determinant test]\label{prop:tw-diagonal}
Let $\vartheta$ be as in the Setting, and let~$\mathcal Z$, of dimension~$s$, be a space of target forms for data~$\mathcal D$ as in Section~\ref{subsec:tw-columns}, of source rank~$r'$, with an idempotent~$e_{\mathcal Z}$ as in Definition~\ref{def:prj-tested}. Suppose $\mathcal Z$ is spanned by common eigenvectors~$v$ of the Hecke operators away from the level, each in the range of a product~$\mathrm{pr}_{\underline P_v}$ of local isotypic projectors with $\image\mathrm{pr}_{\underline P_v}\subseteq\image e_{\mathcal Z}$. Suppose also that, for each tuple of polynomials~$\underline P$, the Hecke eigensystems of the~$v$ with $\underline P_v=\underline P$ satisfy the condition on~$\Pi_{\mathrm{mk}}$ of the Setting. Then every determinant of the projected pairing of Definition~\ref{def:prj-tested} for $(\mathcal Z,e_{\mathcal Z})$ at $(\ell,\iota)$ satisfies $\log\abs{\iota\det(\inner{y_a}{\mathrm{pr}_{\mathcal Z}y'_b})}_\ell\le s\,r'L_{\mathrm{row}}(\ell)\log\ell$.
\end{proposition}

\begin{proof}
The projectors~$\mathrm{pr}_{\pi'}$ onto Hecke eigensystems and the projectors~$\mathrm{pr}_{\underline P}$ preserve~$\mathcal Z$ and~$\mathcal Z^\perp$, as the Hecke operators away from the level commute and are closed under adjoints (Section~\ref{subsec:hk-coefficients}). Let $v_1,\dots,v_s$ be a basis of~$\mathcal Z$ among the spanning vectors.

With $A=(\inner{y_a}{v_{k'}})$ the matrix of the projected pairing is $AA'$, and it suffices to find for each~$k$ an operator~$U_k$ acting on every~$v_{k'}$ by a scalar~$\lambda_{kk'}$, with $v_\ell(G_*^3\lambda_{kk})\le r'L_{\mathrm{row}}(\ell)$ and $A\Delta_kA'=(G_*^3\inner{y_a}{U_k\mathrm{pr}_{\mathcal Z}y'_b})_{a,b}$ integral at~$\iota$, $\Delta_k=G_*^3\diag(\lambda_{kk'})_{k'}$: if the~$\alpha_k$ lift a uniformly distributed vector over a residue field with more than~$s$ elements, then with positive probability $\Delta=\sum_k\alpha_k\Delta_k$ has $\abs{\Delta_{k'k'}}_\ell=\max_k\abs{(\Delta_k)_{k'k'}}_\ell$ for all~$k'$ (each fails on a hyperplane), and $\abs{\det AA'}_\ell\prod_{k'}\abs{\Delta_{k'k'}}_\ell=\abs{\det A\Delta A'}_\ell\le1$.

Fix~$k$, $\underline P=\underline P_{v_k}$ and the Hecke eigensystem~$\pi$ of~$v_k$. Let~$\Pi_{\mathrm b}$ be the set of Hecke eigensystems of~$\mathcal F_{\underline P}$ and~$\Pi_{\mathrm{mk}}$ that of the spanning vectors with $\underline P_v=\underline P$. For $\pi'\in\Pi_{\mathrm b}$ we have $\pi'\in\Pi_{\mathrm{uni}}$ precisely when $u_{\pi'}=\mathsf a\,r_{\pi'}$ has unisingular image (Definition~\ref{def:hk-weak}). For $\pi'\in\Pi_{\mathrm b}\setminus\Pi_{\mathrm{uni}}$, $\mathsf b(\pi')$ is a nonzero polynomial of degree at most~$n$ in the values of~$g$ at elements~$\gamma'_{\pi'}$ with $u_{\pi'}(\gamma'_{\pi'})-1$ invertible, so by the Schwartz--Zippel bound a uniformly distributed~$\mathbf g$ with values in $\{0,\dots,n\#\Pi_{\mathrm b}\}$ makes none of them vanish with positive probability. For such~$g$, $\mathsf p(X)=\prod_{\pi'\in\Pi_{\mathrm b}\setminus\Pi_{\mathrm{uni}}}(X-\mathsf b(\pi'))$ is integral, $\mathsf p(0)\ne0$, and $\mathsf p(\mathsf b(\pi'))\ne0$ only for $\pi'\in\Pi_{\mathrm{uni}}$, including the members of~$\Pi_{\mathrm{mk}}$.

Let~$\mathcal N_\phi$ consist of the pairs $(\tilde w,\phi_w)$ at degree-one places~$w$ of~$E$ split over~$F$ and outside~$\Sigma_{\mathrm b}$, with~$\mathsf a$ unramified at~$w$, $w\in\Sigma_{\mathrm{sc}}(\pi')$ for every $\pi'\in\Pi_{\mathrm b}$, and $\abs{\det(1-\psi(\phi_w)R_\pi(\phi_w))}_\ell\ge1$. All conditions but the last exclude finitely many places, and for the last, Lemma~\ref{lem:hk-root-string}(3), for $\psi R_\pi$, $u=y_R^{\ell^\nu}$ and the elements $\varsigma_R^{i\ell^\nu}\gamma$, with~$\varsigma_R$ as in clause~(R4) of Definition~\ref{def:cyc-row} of scalar~$y_R$, gives the property required in Proposition~\ref{prop:hk-ordered-primes} with $\gamma'=\varsigma_R^i\in\ker\chi_\ell$. That proposition gives~$\Xi$ and~$S_0$. Choose~$n'_\ell$ with $2\,n!\,(\mathsf p(0)G_*^2)^{\abs\Xi+1}\mid\ell^{n'_\ell}$, its places~$w_i$ at depth~$\ell^{n'_\ell}$, and $\mathcal F^{\mathrm{mk}}_{\underline P}$, $\Pi$, $\calO$, $u_{\pi'}$ as in the Setting, so that $q_{w_i}\equiv1$ modulo~$\ell^{n'_\ell}$ and $\mathsf a(\varsigma_{w_i})=1$, as Section~\ref{subsec:hk-operator} assumes.

For $\pi'\in\Pi_{\mathrm b}\cap\Pi_{\mathrm{uni}}$ congruent to~$\pi$ modulo~$\mathfrak m_\ell$ as in Proposition~\ref{prop:hk-top-coefficient}(2), the characteristic polynomial of $\mathsf N_{\pi'}(\phi_i)$ is congruent to that of~$\pi$ (Lemma~\ref{lem:hk-characteristic}), $S_\pi\prod_{c<t'}(X-q_{w_i}^c)$ with $S_\pi=\det(X-\psi(\phi_i)R_\pi(\phi_i))$ and $\abs{S_\pi(1)}_\ell\ge1$, so the product~$\mathsf e_i$ of the polynomials of Lemma~\ref{lem:hk-root-string}(2) for $\mathsf G=S_\pi$ satisfies $\mathsf e_i(1)=1$ and hypothesis~(2) of Proposition~\ref{prop:hk-top-coefficient} with $t_\star=t'$.

For an algebra~$\mathsf S$ and an ideal~$\mathfrak J$ satisfying the containment conditions for $(u_{\pi'})$, the $(i,\varsigma_i,\phi_i)$, the~$\mathsf e_i$ and the modulus~$\ell^{n'_\ell}$ (Definition~\ref{def:hk-trace-module}), we check the hypotheses of Proposition~\ref{prop:tw-multiplier} for $\Gamma=G_E$, $\mathsf q=\ell^{n'_\ell}$, $\mathsf q_0=\ell^{n_\ell}$, $\varrho_{\pi'}=\psi R_{\pi'}$, $\varkappa_c=\chi_\ell^{-c}$, $\gamma_{\mathrm{sep}}=\gamma_0^{-1}$, $\omega=\ell^{H\kappa_\ell}$, $K=S_0\cup\{\varsigma_{i,\pm}\}$ and $\Sigma_{\mathrm{aux}}$ the places of $S_{01}\cup Q_\vartheta\cup\bar Q_\vartheta$ not above~$\ell$, and show $v_\ell(G_*^3c_0)\le r'L_{\mathrm{row}}(\ell)$, which is hypothesis~(H).

(1)--(3): on~$\Pi_{\mathrm{mk}}$ take~$u_{\pi'}$ to be the sum of the lattice of the Setting and the characters, both sides being semisimple with equal traces. Clause~(R2) of Definition~\ref{def:cyc-row} gives the span, and $\psi(\gamma_{\pi'})=\chi_\ell(\gamma_{\pi'})=1$. Hypothesis~(3), with $\mathrm{ty}$ the type, is the Vandermonde clause of Proposition~\ref{prop:hk-ordered-primes}, as $t'-1<H$. By Lemma~\ref{lem:tw-base}(2), as $\chi_\ell(\varsigma_i)=1$ and $\chi_\ell(\phi_i)\equiv1$ modulo~$\ell^{n'_\ell}$, the relations of Definition~\ref{def:hk-trace-module} at $(\varsigma_i^\dagger,\phi_i^\dagger)$ are, modulo~$\mathfrak J$, multiples of those at $(\varsigma_i,\phi_i)$, and $\mathsf e_i(\chi_\ell(\phi_{i,\pm})^{-c})\equiv1$.

(5): take $\mathsf{ann}_w=\prod(X-y)$ over the $r'$ members $y\ne1$ of~$\mu_{\gamma_w}$, $\varsigma_w=\gamma_w$, at $w\in S_{01}$ not above~$\ell$ (Lemma~\ref{lem:tw-base}(3), inertia acting semisimply, and $1-y$ divides~$G_*$), and $\mathsf{ann}_w=X-\psi(\varsigma_w)$ at $w\in Q_\vartheta\cup\bar Q_\vartheta$. As $\abs{S_{01}}=4n_F$ and $\psi(\varsigma_w^\dagger)=\psi(\varsigma_w)$, $\sum_wv_\ell(\mathsf{ann}_w(1))\le(4n_Fr'+2)c_\ell$. Moreover, $\chi_\ell(\varsigma_w)=1$ as $w\nmid\ell$.

Let $B_*$, $B_c$ be the lengths of the quotients of the modules of~(4) and~(6) by their submodules satisfying the local condition above~$\ell$. There the~$u_{\pi'}$ have the weights of~$u_\pi$, in $\mathcal J(\sigma)\cup\{0,\dots,t'-1\}$ with~$\mathcal J\in\mathfrak W_{r',t'}$. They are crystalline outside~$S_{01}$ and potentially crystalline at~$S_{01}$, and inertia acts on~$D_{\mathrm{pcris}}$ through operators killed by $X^{e_\ell}-1$, where $e_\ell=\lcm_{i\le r}(\ell^i-1)$, and by a monic polynomial of $\Z_\ell[X]$ of degree at most $(r'+t')r'$. Hence Lemma~\ref{lem:loc-graph}(2) and Proposition~\ref{prop:loc-defect}, summed over the places above~$\ell$ (total degree~$2n_F$) for~$\psi R_\pi$ with $x_\Lambda=1$ and the $t'$ rank-one summands of constant weight with $x_\Lambda=t_r$, give $(B_*+\sum_cB_c)/e_\calO\le2n_F(r'+t'/t_r)\,\mathrm{loss}(\ell)\le4n_Fr'\,\mathrm{loss}(\ell)$.

(4): the cocycles of~(4) are unramified wherever all~$u_{\pi'}$ are (Lemma~\ref{lem:loc-graph}(1)) and at the~$w_i$, where they are tame and vanish at the tame generator. Those satisfying the local condition lie in the module of Proposition~\ref{prop:chs-one-character}(2), so the length clause of Lemma~\ref{lem:dict-sequential} gives~(4) with $l_0=B_*+\lfloor e_\calO(10n_Fr'+1)c_\ell\rfloor\le e_\calO r'L_{\mathrm{row}}(\ell)<e_\calO n_\ell$, as $10n_Fr'+1\le r'H^{C_{\mathrm{row}}}$.

(6): let~$\mathcal Z$ be as in~(6) for~$\chi_\ell^{-c}$. On inertia away from~$\ell$ its elements are homomorphisms killed by wild inertia and by the~$\varsigma_w$, $\varsigma_{i,\pm}$, so one vanishing on~$K$ is unramified outside~$\ell$, hence zero (Lemma~\ref{lem:cyc-detection}(2)). Cocycles satisfying the local condition vanish on the union~$L$ of the inertia groups above~$\ell$ if $c=0$, of the kernels of~$\chi_\ell$ in the decomposition groups above~$\ell$ if $c>0$~\cite[Corollary~3.8.4]{BlochKato1990}, so $\len(\mathcal Z/\mathcal Z_L)\le B_c$. With $\xi^{\mathsf c}(\gamma)=\xi(\mathsf c\gamma\mathsf c)$, the identity $\xi(\gamma^\dagger)=-\xi^{\mathsf c}(\gamma)$ holds at the $\varsigma_{i,\pm},\phi_{i,\pm}$, where $\chi_\ell\equiv1$ modulo~$\ell^{n'_\ell}$. Hence, in clause~(1) of Definition~\ref{def:tw-ordered} the sum $\xi+\xi^{\mathsf c}$, which is invariant under conjugation of the argument and satisfies the local conditions of Definition~\ref{def:hk-even}, vanishes at the earlier~$\varsigma_i$ and the earlier~$\phi_i$ of type~$c$, and the step clause of Proposition~\ref{prop:hk-ordered-primes}, in a $\Z_\ell$-basis of~$\calO$, gives clause~(1). In clause~(2), for $c>0$, the images of independent uniform $\boldsymbol\xi,\boldsymbol\xi'\in\mathcal S$ under $\xi\mapsto\xi-\xi^{\mathsf c}$ are uniform on a submodule of~$\mathrm{Sel}^-_c(\calO,n'_\ell)$. Thus they coincide with probability at least $q_\calO^{-v_\calO(X_0)}$ (Proposition~\ref{prop:cyc-odd-selmer}(2)). In that case $\boldsymbol\eta=\boldsymbol\xi-\boldsymbol\xi'$ satisfies $2\boldsymbol\eta=\boldsymbol\eta+\boldsymbol\eta^{\mathsf c}\in Z^+_{c,n'_\ell}(\varnothing)$, and this sum vanishes at the~$\phi_i$ of type~$c$. With $\delta_c(\gamma)=\chi_\ell(\gamma)^{-c}-1$, the end clause makes $4\delta_c(\gamma_0^{-1})\boldsymbol\eta$ a coboundary, which~(6) kills by $\delta_c(\gamma_0^{-1})$. So $\omega\boldsymbol\xi=\omega\boldsymbol\xi'$, as $4\delta_c(\gamma_0^{-1})^2\mid\omega$. Hence $\len(\mathcal S/\mathcal S[\omega])\le v_\calO(X_0)$ (Proposition~\ref{prop:dict-collision}). For $c=0$, $\mathcal S$ consists of unramified homomorphisms, with the same bound. So $l_c=B_c+v_\calO(X_0)$.

The valuation: as $\ell\le H^2$ and $\abs\Xi+\abs{S_0}\le H^{C_S+1}$ if $\kappa_\ell>0$ (Proposition~\ref{prop:hk-ordered-primes}), we have $(2t'\abs{K}+\abs\Xi+1)H\kappa_\ell\le((4t'+1)H^{C_S+2}+H)c_\ell$. With $v_\ell(G_*)\le c_\ell$, \eqref{eq:tw-multiplier} then gives
\begin{align*}
 v_\ell(G_*^3c_0)&\le4n_Fr'\,\mathrm{loss}(\ell)+t'v_\ell(X_0)+\bigl(10n_Fr'+4n_Fr't'+2t'+4+(4t'+1)H^{C_S+2}+H\bigr)c_\ell\\
 &\le r'L_{\mathrm{row}}(\ell)\,,
\end{align*}
as $n_F,t'\le H$ (Lemma~\ref{lem:sizes}) and $H\ge25$.

Proposition~\ref{prop:hk-top-coefficient}, with $c_{\mathrm{st}}=G_*$ and its hypotheses by the choice of~$n'_\ell$, the properties of the polynomials~$\mathsf e_i$, and the verification above of the hypotheses and bound for~$c_0$ in Proposition~\ref{prop:tw-multiplier}, yields $\mathsf s\in\mathbb T$ with $v_\ell(G_*^3\mathsf s(\pi))\le r'L_{\mathrm{row}}(\ell)$. The operator $U_k=\mathsf T_{\mathrm{diag}}(\mathsf s)\mathrm{pr}_{\underline P}$ kills the~$v_{k'}$ corresponding to other tuples of polynomials and multiplies the others by $\iota^{-1}\mathsf s(\pi_{v_{k'}})$. For $y'_b$ satisfying the orthogonality conditions of Definition~\ref{def:prj-tested}, $\mathsf l=\mathrm{pr}_{\underline P}y'_b$ and $\mathsf y=\mathrm{pr}_{\underline P}\mathrm{pr}_{\mathcal Z}y'_b$ have the same components at every $\pi'\in\Pi_{\mathrm{uni}}$. Outside~$\Pi_{\mathrm b}$ both components vanish. For $\pi'\in\Pi_{\mathrm b}\cap\Pi_{\mathrm{uni}}$, $z=\mathrm{pr}_{\pi'}(\mathsf l-\mathsf y)$ lies in $\mathcal Z^\perp\cap\image(e_{\mathcal Z})$ and, at almost all split places $w\notin S_{\mathcal D}$ (Definition~\ref{def:prj-tested}), in the kernel of $H_w(X_w)$ (Lemma~\ref{lem:hk-root-string}(1) and the remark after it, Proposition~\ref{prop:prj-split-polynomial}(2)), so $\norm{z}^2=\inner{y'_b}{z}=0$ by the orthogonality conditions (for a standard Gaussian vector~$Z$, the variable $\inner Zz$ is the conditional mean of $\inner Z{y'_b}$, Lemma~\ref{lem:dict-schur}(1)). As $G_*\mathsf l$ is integral (Lemma~\ref{lem:tw-base}(1)), Proposition~\ref{prop:hk-top-coefficient} makes $G_*^2U_k\mathrm{pr}_{\mathcal Z}y'_b$ integral, and Lemma~\ref{lem:prj-stabilizers}(3), with class representatives from Lemma~\ref{lem:tw-cayley}, makes $G_*^3\inner{y_a}{U_k\mathrm{pr}_{\mathcal Z}y'_b}$ integral at~$\iota$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:twists}}\label{subsec:tw-proof}

\begin{lemma}\label{lem:tw-lifts}
Let $1\le j\le m$ and $\vartheta$ a twist. The image $u_j(\vartheta)(S_j)$ is spanned by the images of common eigenvectors $s\in S_j$ of the Hecke operators, each~$s$ lying in the isotypic component for a representation in~$\Pi_{\mathrm{typ}}$ with tuple of polynomials~$\underline P$. Such an image is a common eigenvector with the Hecke polynomials of Proposition~\ref{prop:prj-split-polynomial}(1), in the range of~$\mathrm{pr}_{\underline P}$, which lies in that of~$e_{\mathcal Z}$. For $(\nu,z)\in\mathcal P_{1,j}$ the line spanned by the lift of~$1$ is generated by such an eigenvector with $P_w=X-1$ for every $w\in\Sigma_{01}$.
\end{lemma}

\begin{proof}
The lift intertwines the residue action on the source with the twisted action (Proposition~\ref{prop:prj-split-polynomial}(3)), so it maps each isotypic component into the corresponding isotypic component. The projectors~$\mathrm{pr}_{\underline P}$ for the tuples coming from~$\Pi_{\mathrm{typ}}$ are orthogonal (Lemma~\ref{lem:tw-types}(1)), commute with the Hecke operators and add up to $e_{\mathcal Z}$. The polynomial corresponding to the constant function on~$\U(1)$ is $X-1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:twists}]
For $1\le j\le m$, Propositions~\ref{prop:cyc-rows} and~\ref{prop:cyc-good-rows} and Lemmas~\ref{lem:tr-good} and~\ref{lem:chs-interpolation}(5) give finitely many representations~$R$ with the trace identity of Proposition~\ref{prop:cyc-rows}(2) at every twist. The untwisted data for the $j$-th lift give representations in~$\mathcal R_{r,t_r}$. For $(\nu,z)\in\mathcal P_{1,j}$, the rank-one data at the trivial twist and the trivial representation give representations in~$\mathcal R_{1,2z-1}$. The latter data satisfy (1) to~(4) of Definition~\ref{def:prj-apt} with increment $2z-1\le t_r$ (Lemma~\ref{lem:prj-apt}), and the shifted weights belong to~$\mathfrak W_{1,2z-1}$ (Lemma~\ref{lem:sizes}).

Fix $(\ell,\iota)$. Proposition~\ref{prop:chs-one-character}, at depth~$\ell^{n_\ell}$, for these representations with integral models satisfying (B1) to~(B3) (Lemma~\ref{lem:chs-local-length}) and all $(\nu,z)\in\mathcal P_{\mathrm c}$, gives a twist $\theta=\theta_{\ell,\iota}\in\mathfrak X_m$ of conductor prime to~$\ell$, drawn with uniform roots of unity (Lemma~\ref{lem:tw-roots}). The character~$\psi_\theta$ is trivial on the decomposition groups above~$\ell$. For $\vartheta=\theta^j$ with $1\le j\le m$, the proposition also gives the bounds $v_\ell(\iota R_{\nu,z}(\theta^{\pm j}))\le C_Rc_\ell$ for all $(\nu,z)\in\mathcal P_{\mathrm c}$ and $\sum_{w\in Q_\vartheta}v_\ell(\psi_\vartheta(\varsigma_w)-1)\le c_\ell$, and the length bound of the Setting for the twists $\psi_\vartheta R$.

(1) By Lemmas~\ref{lem:tw-lifts} and~\ref{lem:prj-apt} and Proposition~\ref{prop:cyc-rows}(2), with clause~(R4) and the length bound, the images $u_j(\vartheta)(S_j)$ and the lines spanned by the rank-one lifts of~$1$ at~$\vartheta$ satisfy the hypotheses of Proposition~\ref{prop:tw-diagonal} with $r'=r_{\mathcal Z}$, which gives~\eqref{eq:tw-denominator}.

(3) As $\sum_\ell v_\ell(A)\log\ell=\log A$ and $\sum_\ell2^{-\ell}\log\ell<2$, $\sum_{\ell\in\mathcal Q}c_\ell\log\ell\le\log G_*+2\le x^{O(1)}$, $G_*$ being a product of $2n_F$ orders $\abs{\GL_{rt_r}(\F_{p_i})}$. With $\log X_0\le x^{O(1)}$ (Proposition~\ref{prop:cyc-odd-selmer}(3)), the first term of~\eqref{eq:tw-allowance} contributes $x^{O(1)}\le B_0/2$, and by the prime sum of Proposition~\ref{prop:loc-defect} the second contributes $Cn_F(m/k)\beta_1\mathcal{L}\le B_0/2$, both by Lemma~\ref{lem:sizes}.

(2) The numbers $R_{\nu,z}(\theta^{\pm j})$ are positive (Lemma~\ref{lem:prj-edge}), so with $\Omega=1$, $\mathfrak h_\infty=0$ and $\mathfrak h_\ell=C_Rc_\ell\log\ell$, \eqref{eq:cmp-witness} holds by the bound above, and $\sum_{\ell<X}\mathfrak h_\ell\le x^{O(1)}$ by~(3).
\end{proof}

\appendix
\section{Cup products of crystalline cocycles}\label{app:local}
We now prove Propositions~\ref{prop:loc-tame} and~\ref{prop:loc-crystalline} by harmonic analysis on~$\Z_p$. To a crystalline lattice we attach a module over the algebra of measures on~$\Z_p$. Frobenius acts on this module through multiplication by~$p$. The Galois group acts through dilations. In these terms, the orders of vanishing that govern cup products count the twisted moments that vanish. We use the notation of Section~\ref{subsec:loc-tests}. The lattices in $\mathcal Q_{\rm cris}$ are the lattices in crystalline representations. The weights are the Hodge--Tate weights, normalized so that the cyclotomic character has weight~$-1$.

\subsection{Period rings, de Rham functionals and prisms}\label{subsec:loc-kisin}
We attach to a crystalline lattice a module over a period ring, characterize it by orders of evaluations by de Rham functionals (Lemma~\ref{lem:loc-kisin}), and define the ideals of scalars that have lifts (Lemma~\ref{lem:loc-ideals}). Let $k$ be the residue field of~$\mathbb K$. Put $W=\mathrm W(k)$. Put $A=\mathrm W(\mathcal O_{\C_p}^\flat)$. Let $\varphi$ be the Frobenius on~$A$. Let $\theta\colon A\to\mathcal O_{\C_p}$ be Fontaine's map. Let $\underline\epsilon\in\mathcal O^\flat_{\C_p}$ be a compatible system of primitive $p$-power roots of unity~$\zeta_{p^n}$. Put
\begin{align*}
 \mu&=[\underline\epsilon]-1, & \tau&=\varphi^{-1}(\mu), & \xi&=\mu/\tau,\\
 t&=\log[\underline\epsilon], & J&=\ker(A\to\mathrm W(\overline\F_p))\,.
\end{align*}
The element~$\xi$ generates $\ker\theta$~\cite[Exp.~II, \S2.3.3]{Fontaine1994a}. The ideal~$J$ is stable under $\varphi$ and~$G_{\mathbb K}$. The quotient~$A/J$ is $p$-torsion-free. Moreover, the element~$\tau$ lies in~$J$. The element~$\xi$ is congruent to~$p$ modulo~$J$. We write $\ord$ for the $t$-adic valuation of~$B_{\rm dR}$. For $\alpha\ge0$ the kernel of $\theta\circ\varphi^{-\alpha}$ is generated by $\varphi^\alpha(\xi)$. Write $\widehat A_\alpha$ for the completion of $A[1/p]$ along this kernel, identified with~$B^+_{\rm dR}$ through~$\varphi^{-\alpha}$. The element~$\tau$ is a unit in every~$\widehat A_\alpha$. For $\alpha\ge1$ the element $\varphi^\alpha(\tau)$ has order one in~$\widehat A_0$.

For a crystalline lattice~$L$ put $V=L[1/p]$ and write $V^\vee$ for its $\Q_p$-linear dual. We use the contravariant de Rham module $D_{\rm dR}(V^\vee)=\Hom_{\Q_p[G_{\mathbb K}]}(V,B_{\rm dR})$, the $\mathbb K$-dual of~$D_{\rm dR}(V)$. Its elements restrict to equivariant $\Z_p$-linear functionals $\lambda\colon L\to B_{\rm dR}$, which we extend linearly. In a basis dual to a basis of $D_{\rm dR}(L)$ adapted to the filtration, a functional has weight~$u$ if $\lambda(L)\subseteq t^{-u}B^+_{\rm dR}$ with $-u$ largest. If $\calO\supseteq W$, then $W\otimes_{\Z_p}\calO=\prod_{i\in\Z/f_{\mathbb K}}\calO$. The factors are the \textbf{components}. We write $\mathrm{pr}_i$ for their idempotents. Basis functionals are supported on single components. The weights at~$i$ are those at the embeddings~$\sigma$ of~$\mathbb K$ that restrict to the $i$-th embedding of~$\mathbb K_0$. Frobenius~$\varphi$ carries component~$i$ to component~$i+1$. For other~$\calO$ there is one component.

We recall the description of crystalline lattices by prismatic crystals with a Frobenius structure, the prismatic $F$-crystals of~\cite{BhattScholze2023}. The absolute prismatic site of~$\mathcal O_{\mathbb K}$ consists of all bounded prisms $(B,I)$ with a map $\mathcal O_{\mathbb K}\to B/I$. A prismatic $F$-crystal~$\mathcal E$ assigns to each of them a finite projective $B$-module $\mathcal E(B)$ and to each morphism $(B,I)\to(B',I')$ an isomorphism $\mathcal E(B)\otimes_BB'\cong\mathcal E(B')$, compatibly with composition, together with $\varphi^*\mathcal E[1/I]\cong\mathcal E[1/I]$~\cite[Definition~2.3, Proposition~2.7, Definition~4.1]{BhattScholze2023}. We refer to these base change isomorphisms and their compatibility with composition as the crystal property. The \'etale realization is a tensor equivalence from prismatic $F$-crystals on~$\mathcal O_{\mathbb K}$ to $\Z_p$-lattices in crystalline representations of~$G_{\mathbb K}$~\cite[Construction~4.8, Theorem~5.6]{BhattScholze2023}. Let $\mathcal E_L$ be the crystal of~$L$. For the prism $(A,(\varphi(\xi)))$ with the map $\theta\circ\varphi^{-1}$, the module $M=\mathcal E_L(A)$ satisfies $M[1/\mu]=A[1/\mu]\otimes_{\Z_p}L$ in $\mathrm W(\C_p^\flat)\otimes L$, and $A\varphi(M)$ spans $D_{\rm dR}(L[1/p])\otimes_{\mathbb K}B^+_{\rm dR}$ in the completion along~$\varphi(\xi)$~\cite[Theorem~5.2 with its proof, Remark~5.4, Construction~5.5]{BhattScholze2023}, \cite[Lemma~4.26]{BhattMorrowScholze2018}.

We also use three facts. An element $v\in A$ with $\theta(\varphi^\alpha(v))=0$ for every $\alpha\ge0$ lies in~$\mu A$~\cite[Lemma~3.23]{BhattMorrowScholze2018}, \cite[Lemma~2.3.1]{CaisLiu2016}. The $G_{\mathbb K}$-invariants of $\C_p(j)$ are~$0$ for $j\ne0$ and~$\mathbb K$ for $j=0$~\cite[\S II.1.1]{BergerNDa}, and $D_{\rm dR}$ is exact on de Rham representations and strictly compatible with filtrations and tensor products~\cite[Th.~3.8]{Fontaine1994b}. A map $B\to B'$ of $p$-adically complete $p$-torsion-free rings with $B$ noetherian and $B/p\to B'/p$ flat is flat~\cite[Remark~4.31]{BhattMorrowScholze2018}. If it is faithfully flat, then $IB'\cap B=I$ for ideals~$I$, and a linear system over~$B$ with a solution over~$B'$ has one over~$B$~\cite[Tag~05CK]{StacksNormal}. For the latter assertion apply universal injectivity to the cokernel of the coefficient matrix.

Transporting the module~$M$ by the isomorphism $\varphi\colon(A,(\xi))\to(A,(\varphi(\xi)))$ of prisms, we put $\mathcal M(L)=\mathcal E_L(A,(\xi))=\varphi^{-1}(M)\subseteq A[1/\tau]\otimes_{\Z_p}L$ and $\mathcal M_*(L)=\mathcal M(L)[1/\varphi^\alpha(\xi):\alpha\ge0]$. The group $G_{\mathbb K}$ acts on the prism $(A,(\xi))$. It therefore acts on~$\mathcal M(L)$, compatibly with $\mathrm W(\C_p^\flat)\otimes L$. For $y\in\mathcal M_*(L)$ we compute the order of~$y$ on a functional~$\lambda$ at~$\alpha$ in the fraction field of~$\widehat A_\alpha$. Under the identification above this order is $\ord\lambda(\varphi^{-\alpha}y)$.

\begin{lemma}\label{lem:loc-kisin}
Let $L$ be a crystalline lattice. (1) An element $y\in A[1/\tau]\otimes L$ lies in $\mathcal M(L)$ if and only if $\ord\lambda(\varphi^\alpha y)\ge0$ for all functionals~$\lambda$ and $\alpha\ge1$. Every $y\in\mathcal M(L)$ has order at least~$-u$ for every $\alpha\ge0$ on functionals of weight~$u$. (2) The module~$\mathcal M(\calO(1))$ is $\tau^{-1}A\otimes\calO(1)$. An element of $\mathcal M_*(\calO(1))$ of order at least one for every $\alpha\ge0$ lies in~$\mathcal M(\calO(1))$. (3) Let $L_1,L_2,L_3$ be crystalline lattices. If $\Upsilon\colon L_3\otimes L_1\otimes L_2\to\calO(1)$ is equivariant, it maps $\mathcal M_*(L_3)\times\mathcal M_*(L_1)\times\mathcal M_*(L_2)$ to $\mathcal M_*(\calO(1))$. For each basis functional~$\lambda$ of~$\calO(1)$, the composite $\lambda\circ\Upsilon$ is a $\mathbb K$-combination of products of basis functionals $\lambda_3\lambda_1\lambda_2$. The weights in each such product satisfy $u_3+u_1+u_2\le-1$.
\end{lemma}
\begin{proof}
(1) Put $m=\varphi(y)$ and let $\Xi=D_{\rm dR}(L[1/p])\otimes_{\mathbb K}B^+_{\rm dR}$ at $\alpha=0$, in which functionals test membership. By the last property of~$M$ recalled above, transported by~$\varphi^{-1}$, the module~$M$ spans~$\Xi$. The Frobenius structure of the crystal gives $A\varphi^\beta(M)[1/g]=M[1/g]$ with $g=\varphi(\xi)\cdots\varphi^\beta(\xi)$, a unit at $\alpha=0$. So $\varphi^\beta$ of a basis of~$M$ is a basis of~$\Xi$ for every $\beta\ge0$, and $m\in M$ implies $\varphi^\beta(m)\in\Xi$. Conversely, let $m\in\mu^{-i}M$ with $i\ge1$ least and coordinates $v_k/\mu^i$. As $\varphi^\beta(\mu)$ has order one at $\alpha=0$, $\varphi^\beta(m)\in\Xi$ forces $\theta(\varphi^\beta v_k)=0$ for all $\beta\ge0$, so $v_k\in\mu A$~\cite[Lemma~3.23]{BhattMorrowScholze2018}, against the choice of~$i$. The second sentence holds as $\tau$ is a unit for every $\alpha\ge0$. (2) The first assertion is~(1) for the functional $e\mapsto t$, with the same lemma applied to~$\varphi(b)$ when $b/\tau^i\in\mathcal M$, $i\ge2$. For the second, integrality at~$\alpha$ removes the pole along $\varphi^\alpha(\xi)$, and then~(1) applies. (3) By the compatibility of~$D_{\rm dR}$ with tensor products~\cite[Th.~3.8]{Fontaine1994b}, $\lambda\circ\Upsilon$ is such a combination, and $D_{\rm dR}(\Upsilon)$ is a filtered map to a space of weight~$-1$. The first assertion follows from~(1) after clearing poles.
\end{proof}

Let $L\subseteq\widetilde L$ be crystalline lattices with $L_0=\widetilde L/L$ free with trivial action. As $D_{\rm dR}$ is exact and strictly compatible with filtrations~\cite[Th.~3.8]{Fontaine1994b}, every basis functional of~$L$ extends to a functional of the same weight on~$\widetilde L$. We fix such extensions. Orders on~$\widetilde L$ refer to these extensions. Then $\mathcal M_*(\widetilde L)\cap(\mathrm W(\C_p^\flat)\otimes L)=\mathcal M_*(L)$ by Lemma~\ref{lem:loc-kisin}(1). A lift of $x\,c_0$ at a component~$i$, for $x\in A$ and $c_0\in L_0$, is an element of $\mathrm{pr}_i\mathcal M_*(\widetilde L)$ with image $x\,\mathrm{pr}_i(1\otimes c_0)$, and $\mathfrak J_i\subseteq A$ is the ideal of the~$x$ for which every $x\,c_0$ has a lift in $\mathrm{pr}_i\mathcal M(\widetilde L)$. For the chosen quotient vector $c_0\in L_0$, we also call this a lift of~$x$ over~$c_0$. We consider prisms $(S,(E))$ over~$\mathcal O_{\mathbb K}$, with $S$ noetherian, local and $p$-torsion-free and $\varphi\colon S\to S$ flat, with a local map $S\to(A,(\xi))$ of prisms over~$\mathcal O_{\mathbb K}$ that is injective modulo~$p$. It is faithfully flat by the flatness criterion recalled above. We put $N_S(L)=\mathcal E_L(S)$, so that $A\otimes_SN_S(L)=\mathcal M(L)$, and $N_{S,*}(L)=N_S(L)[1/\varphi^\alpha(E)]$.

\begin{lemma}\label{lem:loc-ideals}
Let $(S,(E))$ be such a prism and $I_i=\mathfrak J_i\cap S$. (1) For $x\in I_i$ every $x\,c_0$ has a lift in $\mathrm{pr}_iN_S(\widetilde L)$. (2) If the weights of~$\widetilde L$ are at most $n_+\ge0$, then $\tau^{n_+}\in\mathfrak J_i$ for every~$i$. (3) Suppose the weights at~$i$ are at most $h\ge0$. Then $E^h\,\mathrm{pr}_iN_S(\widetilde L)\subseteq S\varphi(\mathrm{pr}_{i-1}N_S(\widetilde L))$. Under the same weight bound, the ideals satisfy $E^hI_i\subseteq S\varphi(I_{i-1})$.
\end{lemma}
\begin{proof}
(1) The ideal of the scalars with lifts in~$N_S$ is the annihilator of a finitely presented cokernel. It commutes with the flat base change to~$A$. The two consequences of faithful flatness recalled above apply. (2) For $v\in\widetilde L$ over~$c_0$, $\tau^{n_+}v$ passes the test of Lemma~\ref{lem:loc-kisin}(1), as $\varphi^\alpha(\tau)$ has order one in~$\widehat A_0$ for $\alpha\ge1$. (3) An element~$y'$ lies in $\varphi(\mathcal M)$ if and only if $\ord\lambda(\varphi^\beta y')\ge0$ for all $\beta\ge0$. For $y'=\xi^hy$ with $y\in\mathrm{pr}_i\mathcal M$ the case $\beta=0$ holds as $h-u\ge0$ for the weights~$u$ at~$i$, and the cases $\beta\ge1$ hold for~$y$. So $E^h$ annihilates $(N_S+S\varphi N_S)/S\varphi N_S$ after base change to~$A$, hence before it, and the second inclusion follows as $\varphi$ is flat.
\end{proof}

\subsection{A criterion for the vanishing of cup products}\label{subsec:loc-join}
We reduce the vanishing of a cup product to lower bounds for the orders of lifts and of their differences (Lemmas~\ref{lem:loc-cochain} and~\ref{lem:loc-join}). Let $L_1,L_2$ be crystalline lattices, $(\psi,\phi)$ pairing data for $L_1$ and~$L_2$ at depth $n\ge1$, $c\in Z^1_f(L_1)$ and $c'\in Z^1_f(L_2)$. Let $\widetilde L_1=L_1\oplus\calO$ with $\gamma(y,a)=(\gamma y+a\,c(\gamma),a)$, likewise $\widetilde L_2$ with~$c'$, and $\widetilde L_3=(L_1\otimes_{\calO}L_2)^\vee(1)\oplus\calO$ with the cocycle $(\gamma\psi-\psi)/p^n$. These lattices are crystalline. The formula $\Upsilon((\lambda',a),y_1,y_2)=p^n\lambda'(y_1\otimes y_2)+a\,\psi(y_1\otimes y_2)$ defines an equivariant trilinear map $\widetilde L_3\times L_1\times L_2\to\calO(1)$. Let $\langle\cdot,\cdot\rangle$ be the $\mathrm W(\C_p^\flat)$-bilinear extension of~$\psi_\phi$, with values in $\mathrm W_n(\C_p^\flat)(1)$, and $\mathfrak m^\flat$ the maximal ideal of~$\mathcal O^\flat_{\C_p}$.

\begin{lemma}\label{lem:loc-cochain}
Let $k_1,k_2,k_3\ge0$, let $Y_1,Y_1'\in\mathrm W(\C_p^\flat)\otimes\widetilde L_1$ be lifts of~$p^{k_1}$, and let $Y_2\in\mathrm W(\C_p^\flat)\otimes\widetilde L_2$ be a lift of~$p^{k_2}$. Suppose that for all $\gamma,\gamma'\in G_{\mathbb K}$ the pairing $p^{k_3}\langle\cdot,\cdot\rangle$ maps the four pairs $((\gamma-1)Y_1,\gamma(\gamma'-1)Y_2)$, $(Y_1'-Y_1,(\gamma-1)Y_2)$, $((\gamma-1)Y_1',\gamma(\varphi-1)Y_2)$ and $(\varphi Y_1-Y_1',(\gamma-1)\varphi Y_2)$ into $\mathrm W_n(\mathfrak m^\flat)(1)$. Then $p^{k_1+k_2+k_3}\langle c,c'\rangle_{\psi,\phi}=0$.
\end{lemma}
\begin{proof}
Write $Y_1=(u,p^{k_1})$, $Y_1'=(u',p^{k_1})$, $Y_2=(v,p^{k_2})$, $\hat c_\gamma=p^{k_1}c(\gamma)$, $\hat c'_\gamma=p^{k_2}c'(\gamma)$, $\hat u_\gamma=\gamma u-u+\hat c_\gamma$, $\hat v_\gamma=\gamma v-v+\hat c'_\gamma$ and $\partial v=\varphi v-v$. Let $[\cdot,\cdot]$ be $p^{k_3}\langle\cdot,\cdot\rangle$ followed by the projection to $\overline{\mathrm W}_n(1)$, where $\overline{\mathrm W}_n=\mathrm W_n(\C_p^\flat)/\mathrm W_n(\mathfrak m^\flat)$. This pairing is biadditive. It commutes with $G_{\mathbb K}$ and~$\varphi$. The hypotheses become $[\hat u_\gamma,\gamma\hat v_{\gamma'}]=0$, $[u'-u,\hat v_\gamma]=0$, $[\gamma u'-u'+\hat c_\gamma,\gamma\partial v]=0$ and $[\varphi u-u',\varphi\hat v_\gamma]=0$. Put $g_\gamma=[\hat c_\gamma,\gamma v]-[u,\hat v_\gamma]$. The cocycle relations $\hat c_{\gamma\gamma'}=\hat c_\gamma+\gamma\hat c_{\gamma'}$, $\hat v_{\gamma\gamma'}=\hat v_\gamma+\gamma\hat v_{\gamma'}$ and the first hypothesis give $\gamma g_{\gamma'}-g_{\gamma\gamma'}+g_\gamma=-[\gamma u-u,\gamma\hat v_{\gamma'}]-[\hat c_\gamma,\gamma\gamma'v-\gamma v]=[\hat c_\gamma,\gamma\hat c'_{\gamma'}]$, and $\varphi\hat v_\gamma=\hat v_\gamma+(\gamma-1)\partial v$ with the other three gives $(\varphi-1)g_\gamma=-(\gamma-1)[u',\partial v]$. Now $\varphi-1$ is onto on $\mathrm W_n(\C_p^\flat)$~\cite[Ch.~X, \S3]{Serre1979} and bijective on $\mathrm W_n(\mathfrak m^\flat)$, so it is onto on~$\overline{\mathrm W}_n$ with kernel $\Z/p^n\Z$. With $(\varphi-1)y_0=[u',\partial v]$, the map $\gamma\mapsto g_\gamma+\gamma y_0-y_0$ is a continuous cochain with values in $(\Z/p^n\Z)(1)$ whose coboundary is $p^{k_1+k_2+k_3}$ times the $2$-cocycle defining $\langle c,c'\rangle_{\psi,\phi}$.
\end{proof}

Let $\mathcal B$ be a nonempty set of components. For $i\in\mathcal B$ let $l_i\ge1$ be least with $i-l_i\in\mathcal B$, and let $y_{1,i},y_{2,i},y_{3,i}$ be lifts of $p^{k_1},p^{k_2},p^{k_3}$ at~$i$ in the three extensions. Suppose given integers $O_{s,i}(\alpha,u)$, $D_{s,i}(\alpha,u)$ for $s=1,2$ and $P_i(\alpha,z)$, the last nondecreasing in~$z$, with the following properties for every $\alpha\ge0$. On every functional of weight~$u$ at the component $i-\alpha$, the lift $y_{s,i}$ has order at least $O_{s,i}(\alpha,u)$, and its differences $(\gamma-1)y_{s,i}$, $\gamma\in G_{\mathbb K}$, have order at least $D_{s,i}(\alpha,u)$. The lift $y_{3,i}$ has order at least $P_i(\alpha,z)$ on functionals of weight~$-z$ there. For such a function~$O$ put $(\Phi^lO)(\alpha,\cdot)=0$ for $\alpha<l$ and $O(\alpha-l,\cdot)$ for $\alpha\ge l$, which bounds the orders of the translate by~$\varphi^l$. For weights $u_1,u_2$ of the two sides we put $z=u_1+u_2+1$.

\begin{lemma}\label{lem:loc-join}
Suppose that for all $i\in\mathcal B$ and $s=1,2$
\begin{equation}\label{eq:loc-G}
 (\gamma-1)y_{s,i}\in\tau J\mathcal M_*(\widetilde L_s)\qquad(\gamma\in G_{\mathbb K}),
\end{equation}
and that for every $i\in\mathcal B$ there are an index $X\in\{1,2\}$, with $Y$ the other one, and $r\in\{0,l_i\}$ such that, for all $\alpha\ge0$ and all weights $u_1,u_2$ at $i-\alpha$, with $l=l_i$,
\begin{align}
 D_{s,i}(\alpha,u_s)+P_i(\alpha,z)+\min\bigl(-u_{s'},O_{s',i}(\alpha,u_{s'})\bigr)&\ge1\qquad(\{s,s'\}=\{1,2\}),\label{eq:loc-J1}\\
 D_{X,i}(\alpha,u_X)+(\Phi^rP_{i-r})(\alpha,z)+\min\bigl(O_{Y,i}(\alpha,u_Y),(\Phi^lO_{Y,i-l})(\alpha,u_Y)\bigr)&\ge1,\label{eq:loc-J2}
\end{align}
and $O_{X,i}(\alpha,u)\ge0$ for $\alpha<l$, $O_{X,i}(\alpha,u)\ge-u$ for $\alpha\ge l$. Then $p^{k_1+k_2+k_3}\langle c,c'\rangle_{\psi,\phi}=0$.
\end{lemma}
\begin{proof}
We first show the following. Let $x_1\in\mathrm{pr}_i\mathcal M_*(L_1)$ and $x_2\in\mathrm{pr}_i\mathcal M_*(L_2)$, and let~$y$ be a lift of~$p^{k_3}$ in $\mathrm{pr}_i\mathcal M_*(\widetilde L_3)$. Suppose that the sum of their orders, on weights $u_1,u_2$ and $-z'$ with $z'\ge z$, is at least one for every $\alpha\ge0$, and that $x_1\in\tau J\mathcal M_*(\widetilde L_1)$ or $x_2\in\tau J\mathcal M_*(\widetilde L_2)$. Then $p^{k_3}\langle x_1,x_2\rangle\in\mathrm W_n(\mathfrak m^\flat)(1)$. Indeed, this element is $\phi\,\Upsilon(y,x_1,x_2)$ modulo~$p^n$. By Lemma~\ref{lem:loc-kisin}(3) and~(2), $\Upsilon(y,x_1/\tau,x_2)$ lies in $\tau^{-1}A\otimes\calO(1)$, so $\Omega=\Upsilon(y,x_1,x_2)$ is integral. The lifts $y_{1,i}$ and their translates show that $p^{k_1}$ has a lift in $\mathcal M_*(\widetilde L_1)$ at every component. So after inverting~$p$ the projection of $\mathcal M_*(\widetilde L_1)$ onto the module for the trivial quotient splits, and $x_1/\tau\in J\mathcal M_*(L_1)[1/p]$. The same holds for~$x_2$. Hence $\Omega$ lies in $J\cdot A[1/p,1/\varphi^\alpha(\xi)]\otimes\calO(1)$, whose image in $\mathrm W(\overline\F_p)[1/p]\otimes\calO(1)$ is zero, as $\varphi^\alpha(\xi)$ maps to~$p$. As $\mathrm W(\overline\F_p)$ is $p$-torsion-free, $\Omega\in J\otimes\calO(1)$.

Let $Y_s$ have at each component~$i'$ the element $\varphi^ly_{s,i'-l}$, where $l\ge0$ is least such that $i'-l\in\mathcal B$. Let $Y_1'$ differ from~$Y_1$ only at the $i\in\mathcal B$ with $X=2$, where it is $\varphi^{l_i}y_{1,i-l_i}$. Vectors at different components pair to zero, the four pairs of Lemma~\ref{lem:loc-cochain} commute with~$\varphi$, and $\varphi(\tau J)\subseteq\tau J$, so it suffices to treat $i\in\mathcal B$. Let $X=1$, write $y_s=y_{s,i}$, $y_s^-=\varphi^ly_{s,i-l}$ and $\delta_\gamma=\gamma-1$. The four pairs are $(\delta_\gamma y_1,\gamma\delta_{\gamma'}y_2)$, $0$, $(\delta_\gamma y_1,\gamma(y_2^--y_2))$ and $(y_1^--y_1,\delta_\gamma y_2^-)$. For the first, with the lift~$y_{3,i}$, the orders are at least $D_{1,i}$, $\min(-u_2,O_{2,i})$ and~$P_i$, and~\eqref{eq:loc-J1} with~\eqref{eq:loc-G} applies. For the third, with the lift $\varphi^ry_{3,i-r}$, they are at least $D_{1,i}$, $\min(O_{2,i},\Phi^lO_{2,i-l})$ and $\Phi^rP_{i-r}$, and~\eqref{eq:loc-J2} applies. The fourth pair uses the lift $\varphi^ly_{3,i-l}$. By~\eqref{eq:loc-G} at $i-l$, $\delta_\gamma y_2^-/\tau=(\varphi^l(\tau)/\tau)\,\varphi^l(\delta_\gamma y_{2,i-l}/\tau)$ lies in $J\mathcal M_*$, and $\varphi^l(\tau)/\tau=\prod_{j<l}\varphi^j(\xi)$ has positive order for every $\alpha<l$. So for $\alpha<l$ the three orders are at least $0$, $1$ and~$0$, and for $\alpha\ge l$ they are at least $\min(-u_1,O_{1,i-l}(\alpha-l,u_1))$, $D_{2,i-l}(\alpha-l,u_2)$ and $P_{i-l}(\alpha-l,z)$, so that~\eqref{eq:loc-J1} at $i-l$ applies. If $X=2$ the same argument applies with $Y_1'=y_1^-$ at~$i$, which exchanges the second and third pairs. Lemma~\ref{lem:loc-cochain} concludes.
\end{proof}

\subsection{Measures on $\Z_p$}\label{subsec:loc-measures}
We find products of powers of~$p$ and~$E$ in the ideals~$I_i$ of Lemma~\ref{lem:loc-ideals} (Lemmas~\ref{lem:loc-descent} and~\ref{lem:loc-constants}) and construct lifts whose differences have high order (Lemmas~\ref{lem:loc-raise} and~\ref{lem:loc-taylor}). These constructions use Lemma~\ref{lem:loc-galois}, which describes the action of the Galois group on the cyclotomic prism through dilations.

Let $\mathbb K_0$ be a finite unramified extension of~$\Q_p$ with ring of integers~$W$. The ring $S=W[[X-1]]$ is the convolution algebra of bounded $W$-valued measures on~$\Z_p$, with $X$ the unit mass at~$1$, and we put $z=X-1$. Its Frobenius~$\varphi$ is the Witt Frobenius on~$W$ and $X\mapsto X^p$, the pushforward of measures under $x\mapsto px$. A unit $u\in\Z_p^\times$ acts by the dilation $X\mapsto X^u$, the pushforward under $x\mapsto ux$, which commutes with~$\varphi$. For $J_0\ge0$,
\begin{equation}\label{eq:loc-classes}
 S=\bigoplus_{b=0}^{p^{J_0}-1}X^b\varphi^{J_0}(S)\,,
\end{equation}
the decomposition of a measure into its restrictions to the residue classes modulo~$p^{J_0}$. Put $\omega_c=X^{p^c}-1$ and $\Phi_{p^c}=\omega_c/\omega_{c-1}$. For $u\in\Z_p^\times$, $X^{up^c}-1$ is a unit multiple of~$\omega_c$. A measure~$\mu'$ vanishes to order~$h$ at a root of unity $X=\zeta$ if and only if its twisted moments $\int\zeta^xx^j\,d\mu'(x)$ vanish for $0\le j<h$, and a dilation by~$u$ that fixes~$\zeta$ multiplies the $j$-th of them by~$u^j$.

We use the prism $(S,(E))$ of Section~\ref{subsec:loc-kisin} in two cases. In case (R), $\mathbb K=\mathbb K_0(\mu_{p^a})$ with $a\ge1$, and $a\ge2$ if $p=2$. Here $E=\Phi_{p^a}(X)$, the group $G_{\mathbb K}$ acts on~$S$ through the dilations in $\Gamma=1+p^a\Z_p$, and we put $u=1+p^a$ and $d_\Gamma=1$. In case (U), $\mathbb K=\mathbb K_0$ and $p\ge5$. Here $E=\Phi_p(X)$ and $a=1$. The map $W\to S/E$ makes $(S,(E))$ a prism over~$\mathcal O_{\mathbb K_0}$. The group $G_{\mathbb K_0}$ acts through $\Gamma=\Z_p^\times$. We take $u$ to be a positive integer generating $(\Z/p^2\Z)^\times$, and $d_\Gamma=p-1$. In both cases $E$ is distinguished, as $E(1)=p$. The map to~$A$ is $X\mapsto[\underline\epsilon^{1/p^a}]$. It sends $E$ to a unit multiple of~$\xi$, $\omega_{a-1}$ to~$\tau$, and $z$ into~$J$. We write $E_b=\varphi^b(E)=\Phi_{p^{a+b}}$, $\gamma$ for the dilation by~$u$, $N=N_S(\widetilde L)$ for $\widetilde L$ as in Section~\ref{subsec:loc-kisin}, and $\mathbb K_\alpha=\mathbb K_0(\mu_{p^{a+\alpha}})$. As $v_p(u^s-1)$ is $a+v_p(s)$ if $d_\Gamma\mid s$ and~$0$ otherwise,
\begin{equation}\label{eq:loc-nodes}
 \frac{\gamma^sX-X}{\omega_{a-1}}=\text{unit}\cdot\prod_{\ell=0}^{v_p(s)}E_\ell\quad(d_\Gamma\mid s),\qquad\frac{\gamma^sX-X}{\omega_{a-1}}=\text{unit}\quad(d_\Gamma\nmid s).
\end{equation}

\begin{lemma}\label{lem:loc-galois}
(1) For $g\in G_{\mathbb K}$, $(g-1)N\subseteq\omega_{a-1}N$. In particular, each ideal~$I_i$ of Lemma~\ref{lem:loc-ideals} is stable under $f\mapsto(\gamma f-f)/\omega_{a-1}$. (2) Let $\zeta=\zeta_{p^{a+\alpha}}$. Put $X=\zeta e^{v}$. In~$\widehat A_\alpha$, the parameter is $v=t/p^{a+\alpha}$. For $y\in N_{S,*}(\widetilde L)$ and a functional~$\lambda$, $\lambda(\varphi^{-\alpha}y)$ is a Laurent series in~$v$ with coefficients in~$\mathbb K_\alpha$, on which $g\in G_{\mathbb K}$ acts through the coefficients and $v\mapsto\chi_p(g)v$. In particular, $\gamma^{p^\alpha}$ multiplies the coefficient of~$v^j$ by $u^{p^\alpha j}$.
\end{lemma}
\begin{proof}
(1) The map $X\mapsto1$ is a morphism to the prism $(W,(p))$ that is unchanged by~$g$, so by the crystal property $g$ acts trivially on the fiber of~$N$ at $X=1$. For a root of unity~$\zeta$ of order $p^b$, $1\le b<a$, $E(\zeta)=p$, so the Frobenius of the crystal identifies the rational fiber at~$\zeta$ with a base change of that at~$\zeta^p$, compatibly with~$g$, which fixes~$\zeta$. By induction $g$ acts trivially on the rational fibers at all roots of~$\omega_{a-1}$, a polynomial with simple roots, which therefore divides the coordinates of $(g-1)y$. The dilation~$\gamma$ fixes the constants. (2) Over $\mathbb K_0[[t]]$, with $X=e^t$, the equation $\gamma e=e$ has a unique solution lifting a given basis of $N/zN$, as the step of degree~$s$ divides by $u^s-1\ne0$, and by uniqueness~$e$ is fixed by~$\Gamma$. The map $\varphi^{a+\alpha}$ sends~$t$ to $p^{a+\alpha}v$. The Frobenius of the crystal is invertible over $\mathbb K_\alpha((v))$. Hence $\varphi^{a+\alpha}(e)$ is a basis of $N\otimes\mathbb K_\alpha((v))$. Its image under~$\varphi^{-\alpha}$ is $\varphi^a(e)$, which is fixed by~$G_{\mathbb K}$ in $B_{\rm dR}\otimes\widetilde L$, so functionals take values in~$\mathbb K$ on it, by the invariants of the~$\C_p(j)$ recalled above. The action is as stated because~$\lambda$ is equivariant.
\end{proof}

\begin{lemma}\label{lem:loc-descent}
Let $A_+\ge0$ bound the weights of~$\widetilde L$. Let $h_0\ge0$ bound the weights at the components $i+1,\dots,i+J_0$. Put $D=\lfloor p^{a-1}(A_+/p^{J_0}+h_0)\rfloor$ and $M=\lfloor D/d_\Gamma\rfloor$. Then $p^b\in I_i$ for $b=\lceil(A_+/p^{J_0}+h_0)/(p-1)+M(a+J_0+\log_p(M+1)+3)\rceil$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:loc-ideals}(2) and~(3), applied at $i+J_0,\dots,i+1$, the polynomial $P=\omega_{a-1}^{A_+}\prod_{b<J_0}E_b^{\,h_0}$ lies in $S\varphi^{J_0}(I_i)$, which is $\bigoplus_bX^b\varphi^{J_0}(I_i)$ by~\eqref{eq:loc-classes}. Restricting the measure~$P$ to the residue class of $\deg P$ modulo~$p^{J_0}$ gives $X^b\varphi^{J_0}(Q)$ with $Q\in I_i$ monic of degree at most~$D$.

Let $Q_0=Q$ and $Q_s=(\gamma Q_{s-1}-Q_{s-1})/(\gamma^sX-X)$. These are the divided differences of~$Q$ at the points $X,\gamma X,\gamma^2X,\dots$, so that $Q_{\deg Q}=1$. Let $C_s$ be the product over $1\le s'\le s$ of the factors $\prod_{\ell\le v_p(s')}E_\ell$ of~\eqref{eq:loc-nodes}. If $C$ is a product of the~$E_\ell$, then $\gamma C/C$ is a unit congruent to~$1$ modulo~$\omega_{a-1}$, as $\gamma$ fixes the roots of~$\omega_{a-1}$ and $C$ does not vanish there. So by Lemma~\ref{lem:loc-galois}(1), $C_{s-1}Q_{s-1}\in I_i$ implies $C_{s-1}(\gamma Q_{s-1}-Q_{s-1})/\omega_{a-1}\in I_i$, a unit multiple of~$C_sQ_s$. By induction, with $m_\ell=\lfloor\deg Q/(d_\Gamma p^\ell)\rfloor$, we get $D_0=\prod_{\ell\ge0}E_\ell^{\,m_\ell}\in I_i$.

The polynomials $P$ and $D_*=\varphi^{J_0}(D_0)=\prod_\ell E_{\ell+J_0}^{\,m_\ell}$ both lie in $S\varphi^{J_0}(I_i)$. They have no common root. Let $\zeta$ be a root of~$D_*$, of order $p^{a+J_0+\ell}$ and multiplicity~$m_\ell$, and $D_\zeta=D_*/(X-\zeta)^{m_\ell}$. Then $v_p(P(\zeta))\le(A_+/p^{J_0}+h_0)/(p-1)$. The derivative at~$\zeta$ of the cyclotomic polynomial through~$\zeta$ has valuation at most $a+J_0+\ell$, every other cyclotomic factor of~$D_*$ has valuation at most one at~$\zeta$, $\sum_\ell m_\ell\le2M$, and $\ell\le\log_p(M+1)$ when $m_\ell\ge1$, so $v_p(D_\zeta(\zeta))\le M(a+J_0+\log_p(M+1)+2)$. Two distinct $p$-power roots of unity differ by an element of valuation at most $1/(p-1)$, so the coefficient of $(X-\zeta)^n$ in the Taylor expansion of $1/(PD_\zeta)$ at~$\zeta$ has valuation at least $-v_p(P(\zeta)D_\zeta(\zeta))-n/(p-1)$. Hence $p^b$ times the interpolation polynomial $G=\sum_\zeta D_\zeta\,[1/(PD_\zeta)]_\zeta$ is integral, where $[\,\cdot\,]_\zeta$ is the Taylor polynomial at~$\zeta$ of degree less than~$m_\ell$. It is Galois invariant, and $PG\equiv1$ modulo~$D_*$. Division by the monic~$D_*$ gives $p^b\in(P,D_*)\subseteq S\varphi^{J_0}(I_i)$, and the summand $b=0$ of~\eqref{eq:loc-classes} gives $p^b\in I_i$.
\end{proof}

\begin{lemma}\label{lem:loc-constants}
In case (U), let the weights of~$\widetilde L$ be at most $n_+\ge0$, and $e',e''\ge0$ with $n_+\le(p-3)(e'+e'')$. Then $p^{e'}E^{e''}\in I_i$ for every~$i$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:loc-ideals}(2), $z^{n_+}\in I_i$. As $\gamma z=uz+O(z^2)$, Lemma~\ref{lem:loc-galois}(1) shows that $p^cz^j\in I_i$ implies $p^{c+v_p(u^j-1)}z^{j-1}\in I_i$, and $v_p(u^j-1)$ is $1+v_p(j)$ if $(p-1)\mid j$ and~$0$ otherwise. With $b=\lfloor n_+/(p-1)\rfloor$ this gives $p^{\,b-n+v_p(b!/n!)}z^{(p-1)n}\in I_i$ for $0\le n\le b$, and $b+v_p(b!)\le bp/(p-1)\le e'+e''$. Write $E=z^{p-1}+pU$ with $U\in S$. The $n$-th term of the expansion of $p^{e'}E^{e''}$ is a multiple of $p^{e'+e''-n}z^{(p-1)n}$. It lies in~$I_i$ for $n\le b$ by the above, and for $n>b$ as a multiple of~$z^{n_+}$.
\end{proof}

\paragraph{Differences.} We consider lifts $y\in N_{S,*}(\widetilde L)$ of scalars in~$\Z_p$ such that
\begin{equation}\label{eq:loc-adm}
 (g-1)y\in z\,\omega_{a-1}N_{S,*}(\widetilde L)\qquad(g\in G_{\mathbb K})\,.
\end{equation}
They satisfy~\eqref{eq:loc-G}, as $z\in J$. By Lemma~\ref{lem:loc-galois}(2), if the differences of~$y$ have order at least~$D$ at some~$\alpha$ on a functional, then the coefficients of~$y$ of degree less than~$D$ vanish there, except possibly the constant one, which lies in~$\mathbb K$. So $y$ has order at least $\min(0,D)$ there, and at least~$D$ if its order is known to be positive.

\paragraph{Invariant measures.} In case (U) let $\Delta=\mu_{p-1}\subset\Gamma$. The measure
\[
 y_\Delta=\frac1{p-1}\sum_{\delta\in\Delta}\delta^{-1}(X^\delta-1)
\]
satisfies $y_\Delta=z+O(z^2)$ and $\delta(y_\Delta)=\delta\,y_\Delta$, so $S^\Delta=W[[y_\Delta^{\,p-1}]]$. As $y_\Delta(\zeta_p)^{p-1}\in p\Z_p^\times$, a unit multiple~$v$ of $y_\Delta^{\,p-1}$ has $v(\zeta_p)=-p$, and $v+p$ is a unit multiple of~$\Phi_p(X)$. From now on $E=v+p$ in case (U). Averaging over~$\Delta$ lifts of a basis of $N/zN$ gives a $\Delta$-invariant basis of~$N$, so $N^\Delta$ is free over $W[[v]]$ and $N=S\otimes N^\Delta$. A lift of a scalar in $W[[v]]$ may be averaged over~$\Delta$, and we use lifts in $N^\Delta_*=N^\Delta[1/\varphi^\alpha(E)]$. By Lemma~\ref{lem:loc-galois}(1), $(g-1)N^\Delta_*\subseteq vN^\Delta_*$, and $v$ is a unit multiple of~$z^{p-1}$, so these lifts satisfy~\eqref{eq:loc-adm}. On them $G_{\mathbb K_0}$ acts through $1+p\Z_p$, generated by the dilation~$\gamma_1$ by $u_1=1+p$. Their expansions are taken in a $\Delta$-invariant parameter, $t$ divided by an element of $\mathbb K_0(\mu_p)$ on which $\Delta$ acts through its inclusion in~$\Z_p^\times$. The coefficients at~$\alpha$ then lie in $\mathbb K_{0,\alpha}=\mathbb K_0(\mu_{p^{\alpha+1}})^\Delta$, cyclic of degree~$p^\alpha$ over~$\mathbb K_0$, and $\gamma_1$ multiplies the parameter by~$u_1$.

\begin{lemma}\label{lem:loc-raise}
Let $y$ be a lift of a scalar in~$\Z_p$ satisfying~\eqref{eq:loc-adm}, in $N^\Delta_*$ in case (U), and let $\alpha\ge0$ and $j\in\Z$. There is such a lift~$y'$ of $p^\kappa$ times that scalar with the following two properties. For every $\beta\ge0$ the lower bounds for the orders of~$y$ and its differences at~$\beta$ remain valid for~$y'$. The differences of~$y'$ have order at least $j+1$ at~$\alpha$ on every functional on which those of~$y$ have order at least~$j$. Here $\kappa=\alpha$ if $j=0$, and for $j\ne0$, $\kappa=a+\alpha+v_p(j)$ in case (R), while in case (U) $\kappa=v_p(j)$ if $\alpha=0$ and $\kappa=1+\alpha+v_p(j)$ if $\alpha\ge1$.
Moreover, in case (R), for every lift $y\in N_{S,*}(\widetilde L)$ of a scalar in~$\Z_p$, $(u-\gamma)y$ satisfies~\eqref{eq:loc-adm} and is a lift of $p^a$ times a unit times that scalar.
\end{lemma}
\begin{proof}
Let $\gamma_*,u_*$ be $\gamma,u$ in case (R) and $\gamma_1,u_1$ in case (U). For $j=0$ take $\sum_{b<p^\alpha}\gamma_*^by$, which replaces the constant coefficient at~$\alpha$ by its trace to~$\mathbb K$. For $j\ne0$, in case (R) or for $\alpha\ge1$, take $(u_*^{p^\alpha j}-\gamma_*^{p^\alpha})y$ divided by the unit part of $u_*^{p^\alpha j}-1$, which removes the coefficient of degree~$j$ at~$\alpha$ by Lemma~\ref{lem:loc-galois}(2). Elements of $\Z_p[\Gamma]$ preserve~\eqref{eq:loc-adm} and all lower bounds. In case (U) for $\alpha=0$ and $j\ne0$ put
\[
 y'=p^{v_p(j)}y-\frac{p^{v_p(j)}(-p)}{u_1^j-1}\cdot\frac{(\gamma_1-1)y}{v}\,.
\]
The scalar is a unit, the quotient lies in~$N^\Delta_*$, and $v$ equals~$-p$ at the point corresponding to $\alpha=0$ and is a unit for every $\alpha>0$. If the expansion of~$y$ on a functional is $a_0+a_jx^j+\cdots$ in the parameter~$x$, that of $(\gamma_1-1)y/v$ is $(u_1^j-1)a_jx^j/(-p)+\cdots$, so the term of degree~$j$ cancels, and the lower bounds are kept. For the last assertion, $\gamma$ acts trivially on $N/zN$ and by~$u$ on $zN/z^2N$, so $u-\gamma$ maps $zN$ into~$z^2N$, and $z^2N\cap\omega_{a-1}N=z\omega_{a-1}N$ as $z$ divides~$\omega_{a-1}$ exactly once.
\end{proof}

\begin{lemma}\label{lem:loc-taylor}
In case (U), let $i$ be a component, $l'\ge1$, and $k,a_3,n^\circ\ge0$ and $a_1,\delta\ge1$ integers. Suppose that $p^k\in I_{i-l'}$, $E^{a_3}\in I_i$, the weights at $i,\dots,i-l'+1$ are at most~$n^\circ$, and $n_0:=a_3+n^\circ\sum_{b<l'}p^b<a_1\le p^{l'}\delta$. Then for every quotient vector $c_0\in L_0$ there is a lift $y\in N^\Delta_*$ of $p^{k+12\delta}c_0$ at~$i$ with the following properties. Its differences have order at least~$a_1$ at $\alpha=0$. At $\alpha=0$, $y$ has order at least~$a_1$ on functionals of weight $u<n^\circ-n_0$ and at least zero on the others. For $1\le\alpha<l'$ the orders of~$y$ and of its differences are at least zero, and for $\alpha\ge l'$ at least~$-u$.
\end{lemma}
\begin{proof}
Let $e$ be a basis of $N^\Delta$ at the component $i-l'$ and $eC(v)$, with $C(0)=1$, the basis fixed by~$\gamma_1$ over $\mathbb K_0[[v]]$ (proof of Lemma~\ref{lem:loc-galois}(2)). As $\gamma_1v=u_1^{p-1}v+O(v^2)$, the coefficient of degree~$n$ of $C$ and of~$C^{-1}$ is determined by the earlier ones after division by $u_1^{(p-1)n}-1$, of valuation $1+v_p(n)$, so $p^{\,n+v_p(n!)}$ clears its denominator.

In $W[[v]]$, $\varphi^{l'}(v)$ is a unit multiple of $v\prod_{b<l'}\varphi^b(E)^{p-1}$, and $\varphi^b(E)\equiv E^{p^b}$ modulo~$p$, so $\varphi^{l'}(v)^n\in(p,E^{p^{l'-1}})^{(p-1)n}$. As $a_1\le p^{l'}\delta$, its coefficients below~$E^{a_1}$, in the expansion in powers of~$E$, are divisible by $p^{(p-1)n-p\delta}$. For $n\le3\delta$ the denominator of the $n$-th coefficient of~$C^{\pm1}$ divides~$p^{6\delta}$, and for $n>3\delta$ it divides $p^{(p-1)n-p\delta}$, as $p\ge5$. Hence the truncations of $p^{6\delta}\varphi^{l'}(C)^{\pm1}$ below~$E^{a_1}$ are integral. They give vectors of $W[[v]]\varphi^{l'}(N^\Delta)$ at~$i$ on which every functional is constant modulo~$E^{a_1}$, and whose span contains $p^{12\delta}W[[v]]\varphi^{l'}(N^\Delta)$ modulo~$E^{a_1}$.

Let $y_0\in N^\Delta_*$ be a lift of~$E^{a_3}$ at~$i$ divided by~$E^{a_3}$, and $T=E^{a_3}\prod_{b<l'}P_b^{\,n^\circ}$, where $P_b$ is the Weierstrass polynomial of~$\varphi^b(E)$ in~$v$, monic of degree~$p^b$ in $E=v+p$. By Lemma~\ref{lem:loc-ideals}(3), $Ty_0\in W[[v]]\varphi^{l'}(N^\Delta)$. Expand $p^{12\delta}Ty_0$ in these vectors, with coefficients in $W[[E]]$, and keep the coefficients of~$E^{n_0}$. The result~$y_1$ has values under the functionals that are constant modulo~$E^{a_1}$, and zero on the weights $u<n^\circ-n_0$ because $T\lambda(y_0)$ has order at least $n^\circ-u$ there. Moreover, $y_1$ is a lift of $p^{12\delta}+E^{a_1}s$ with $s\in W[[v]]$, as $T$ is monic of degree $n_0<a_1$. If $y_2\in N^\Delta$ is a lift of~$p^k$ at $i-l'$, then $y=p^ky_1-E^{a_1}s\,\varphi^{l'}(y_2)$ is the required lift.
\end{proof}

\subsection{The crystalline case}\label{subsec:loc-crys}

Here we state Proposition~\ref{prop:loc-crystalline} and show that its parts (a) to~(c), proved in Sections~\ref{subsec:loc-low} and~\ref{subsec:loc-ab} with Lemma~\ref{lem:loc-join}, give the bound~\eqref{eq:loc-crys}. In this section and the next two, $p=\ell$, and $\ell$, $w$ and~$\Lambda$ are as in Proposition~\ref{prop:loc-defect}. We put $\mathcal Q=\mathcal Q_{\rm cris}(U)$, $\mathbb K=E_w$, $L=\Lambda^\vee(1)$, $q_*=kt_r$, $j_*=\lfloor\log_\ell H^3\rfloor$, $c_*=\lfloor2v_\ell(\mathsf F)/q_*\rfloor$ and $m_\Lambda=\lfloor\rank_{\calO}(\Lambda)m/(kx_\Lambda)\rfloor$. Let $I_{\mathcal{S}}$ be the set of components to which some embedding~$\sigma$ with $\tau_\sigma\in\mathcal{S}$ restricts (Section~\ref{subsec:dat-separated}).

\begin{lemma}\label{lem:loc-labels}
Let $x$ be sufficiently large. (1) If $\ell\nmid N_1d$, then $E_w/\Q_\ell$ is unramified, $\ell\ge7$, and $\sigma\mapsto\sigma|_{\mathbb K_0}$ is a bijection onto the components. (2) If $\ell\mid N_1d$, then $\ell<q_*$ and all embeddings~$\sigma$ over~$w$ with $\tau_\sigma\in\mathcal{S}$ have the same sign. (3) If $\ell\le q_*$, no component~$i$ and integers $0<i_1<i_2\le2j_*$ satisfy $i,i+i_1,i+i_2\in I_{\mathcal{S}}$.
\end{lemma}

\begin{proof} (1) holds as $E\subseteq\Q(\zeta_{N_1d})$ and all primes up to~$11$ divide~$M$. For~(2), such~$\ell$ divide~$Md$ and are less than~$q_*$ because $M$ and~$d$ are fixed. If $\ell\mid M$, it splits in $\Q(\sqrt{-d})$ (Section~\ref{subsec:dat-parameters}), so the sign is fixed over~$w$. For $\ell=d$ and $\tau_\sigma,\tau_{\sigma'}\in\mathcal{S}$ over~$w$, the classes $\epsilon_\sigma\tau_\sigma$ and $\epsilon_{\sigma'}\tau_{\sigma'}$ differ by a power of~$d$ modulo~$M$. Since both $\tau_\sigma$ and $\tau_{\sigma'}$ are $-1$ modulo~$M$ and the powers of~$d$ lie in $\{1,M/2-1\}$ modulo~$M$, the signs agree. (3) For embeddings $\sigma$, $\sigma'$, $\sigma''$ over $i$, $i+i_1$, $i+i_2$ with $\tau_\sigma,\tau_{\sigma'},\tau_{\sigma''}\in\mathcal{S}$, the products $\epsilon_{\sigma'}\tau_{\sigma'}$ and $\epsilon_{\sigma''}\tau_{\sigma''}$ differ from $\epsilon_\sigma\tau_\sigma$ by the factors $\ell^{-i_1}$ and $\ell^{-i_2}$ modulo the prime-to-$\ell$ part of~$N_1$. For odd~$\ell$, squaring gives $(\tau_{\sigma'}/\tau_{\sigma})^{2i_2}\equiv(\tau_{\sigma''}/\tau_{\sigma})^{2i_1}\pmod{2^{e_2}}$ with $0<2i_1<2i_2\le324e_2$, so $\tau_{\sigma}=\tau_{\sigma'}$ by Lemma~\ref{lem:separated-classes}(2), and then $2^{e_2}\mid\ell^{2i_1}-1$. As one of $\ell\pm1$ is $\equiv2\pmod4$, the $2$-adic valuation of $\ell^{2i_1}-1$ is that of $(\ell^2-1)\,i_1$. So $2^{e_2}\le2(\ell+1)\,i_1\le4(q_*+1)\,j_*$, which is less than $x^{1/2}r^2$ as $q_*\le5r^2$, $j_*\le24\log_3r$ and $r\le3x^5$ (Lemma~\ref{lem:sizes}(3)). This contradicts Lemma~\ref{lem:sizes}(2). For $\ell=2$, the classes in~$\mathcal{S}$ are $\equiv-1\pmod{3^{e_3+1}}$, which forces $3^{e_3}\mid i_1<81e_2<3^{e_3}$.
\end{proof}

\begin{proposition}\label{prop:loc-crystalline}
There is an absolute constant~$C_{\rm cr}$ such that, for $x$ sufficiently large and every lattice $\Lambda\in\mathcal Q$ over $\calO\supseteq\calO_0$ in either of the two cases of Section~\ref{subsec:loc-bound},
\begin{equation}\label{eq:loc-crys}
 \mathrm{len}\bigl(L;\Ann_\smile(\mathcal Q,L)\bigr)\le C_{\rm cr}\,d_w\bigl(\rank_{\calO}(\Lambda)\,c_*m+m_\Lambda\,v_\ell(\mathsf F)\bigr)\,.
\end{equation}
More precisely:
\begin{enumerate}[label=(\alph*)]
\item If $\ell\le q_*$, then $c_*\ge1$ and $\ell^\kappa Z^1_f(L)\subseteq\Ann_\smile(\mathcal Q,L)$ with $\kappa\le Cc_*(j_*+1)$.
\item If $\ell>q_*$ and $v_\ell(\mathsf F)\ge H^3$, the same holds with $\kappa\le Cc_*(\log_\ell(4\beta_1)+1)$.
\item Suppose $\ell>q_*$ and $v_\ell(\mathsf F)<H^3$. If $x_\Lambda=t_r$ or $v_\ell(\mathsf F)<\lfloor H/5\rfloor$, then $\Ann_\smile(\mathcal Q,L)=Z^1_f(L)$. Under the hypotheses $\ell>q_*$ and $v_\ell(\mathsf F)<H^3$, the left-hand side of~\eqref{eq:loc-crys} is at most $Cd_w(m_\Lambda\,(v_\ell(\mathsf F)+1)+\rank_{\calO}(\Lambda)t_r)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof that (a), (b), (c) give~\eqref{eq:loc-crys}]
In (a) and~(b), Lemma~\ref{lem:loc-length} gives the bound $2d_w\kappa\rank_{\calO}\Lambda$, and $j_*+1$ and $\log_\ell(4\beta_1)+1$ are at most~$m$ by Lemma~\ref{lem:sizes}. In~(c), $E_w$ is unramified, and in the case left open $v_\ell(\mathsf F)\ge\lfloor H/5\rfloor\ge1$ and $c_*\ge2\lfloor H/5\rfloor/q_*-1\ge t_r$.
\end{proof}

Let $\beta^-_1$ and~$\beta^-_2$ be the left ends $\beta_1+(2j_{\mathbf u}+1)H-2t_r$ and $\beta_2+(2j_{\mathbf u}+1)H-2t_r$ of the intervals of Lemma~\ref{lem:loc-windows}(1) for $\tau_\sigma\in\mathcal{S}$ and $\tau_\sigma\notin\mathcal{S}$, respectively. By Lemma~\ref{lem:sizes}, for every fixed $C_0\ge1$ and large~$x$,
\begin{equation}\label{eq:loc-scales}
\begin{gathered}
 C_0(q_*^2+m)\le H\,,\quad C_0\bigl((\nu_0+4t_r)q_*+H\bigr)\le H^3\,,\quad C_0H^3\le\beta_2\,,\\
 C_0\beta_2(H^3+1)\le\beta_1\,,\quad e_{\mathbb K}\le H\,,\quad2\log(4\beta^-_1)<m\,.
\end{gathered}
\end{equation}

\subsection{Proof of Proposition~\ref{prop:loc-crystalline}(c)}\label{subsec:loc-low}
We prove part~(c) with Lemma~\ref{lem:loc-join} in case~(U), counting the lifts with Lemma~\ref{lem:loc-count}. Here $\mathbb K=\mathbb K_0=E_w$ is unramified of degree $d_w$ and $p=\ell\ge7$ (Lemma~\ref{lem:loc-labels}), so components correspond to embeddings, and we are in case (U). Put $R=\rank_{\calO}L$, $\lambda=v_p(\mathsf F)$, $a_2=2(\lambda+1)$, $\eta=\nu_0$, $w=4t_r$ and $\nu_2=2a_2+\eta$. Let $b_i\in\{\beta^-_1,\beta^-_2\}$ and $\epsilon_i$ be the left end and the sign at the component~$i$. By Lemma~\ref{lem:loc-windows}, the weights of~$L$ at~$i$ then lie in $[-\eta,\eta]\cup\epsilon_i[b_i,b_i+w]$, and those of any $L_1\in\mathcal Q$ in $[-\eta,\eta]\cup(-\epsilon_i)[b_i,b_i+w]$. We call the weights in $[-\eta,\eta]$ small and the others large. As $2\beta_1<p(\lambda+1)$, and $p>9\beta_2$ since $\lambda<H^3$,~\eqref{eq:loc-scales} gives
\begin{equation}\label{eq:loc-free}
 b_i+w+\eta\le(p-3)a_2,\qquad b_i>6(a_2+\eta+w),\qquad p\nmid j\ \text{ if }\ 0<\abs{j-j_0}\le6(a_2+\eta+w)
\end{equation}
for $j_0\in\{0,\pm b_i\}$ and $j\ne0$, since a multiple of~$p$ near~$\pm\beta^-_1$ would divide~$\mathsf F$ to the power~$H^3$. We use the extensions $\widetilde L_1,\widetilde L_2,\widetilde L_3$ of Section~\ref{subsec:loc-join} for $L_1\in\mathcal Q$, $L_2=L$ and pairing data~$(\psi,\phi)$. Their weights are at most $b_i+w+\eta$, so $E^{a_2}$ and~$p^{a_2}$ lie in every~$I_i$ by Lemma~\ref{lem:loc-constants}. Let $y^\circ\in N^\Delta_*$ denote a lift of~$E^{a_2}$ divided by~$E^{a_2}$, with its differences at $\alpha=0$ raised to order $\nu_2-u$ on the functionals of weight~$u$ (Lemma~\ref{lem:loc-raise}). The degrees involved lie in the ranges of~\eqref{eq:loc-free}, so $y^\circ$ is a lift of~$1$. At $\alpha=0$ its order is at least $-u-a_2$ and at least $\min(0,\nu_2-u)$, and it is at least~$-u$ unless $-a_2\le u<0$. For $\alpha>0$ its order is at least~$-u$. In~$\widetilde L_3$ we raise to order $a_2+z$ on the functionals of weight~$-z$. The order of this lift $y_3^\circ$ at $\alpha=0$ is then at least
\begin{equation*}
 P(z)=\begin{cases}a_2+z,&z>a_2,\\ \min(0,a_2+z),&z\le a_2,\end{cases}\,,
\end{equation*}
so that $P(z)\ge z-a_2$, $P(z)\ge\min(0,z)$, and $P(z)=a_2+z$ for $\abs z>a_2$.

The \textbf{universal extension} of~$L$ is $\widetilde L=L\oplus Z^1_f(L)$ with $\gamma(y,c')=(\gamma y+c'(\gamma),c')$. Here $L_0=Z^1_f(L)$, so the quotient vectors are the cocycles $c'\in Z^1_f(L)$.

\begin{lemma}\label{lem:loc-count}
Let $\mathcal L\subseteq N^\Delta_*$ be a group of lifts of~$1$ in the universal extension of~$L$ at a component, over arbitrary quotient vectors $c'\in Z^1_f(L)$. Suppose that~$\mathcal L$ is stable under~$\gamma_1$ and under the raising $y\mapsto y'$ of Lemma~\ref{lem:loc-raise} at $\alpha=0$, and let $C\subseteq Z^1_f(L)$ be the group of their images in the quotient. Fix $\alpha\in\{0,1\}$, an integer~$j$ and $r'$ functionals of~$L$ on which the differences of all elements of~$\mathcal L$ have order at least~$j$ at~$\alpha$. Let $\mathcal L^+\subseteq\mathcal L$ consist of the lifts whose differences have order at least $j+1$ there, and denote the group of their images by~$C^+$. Then the $\Z_p$-length of $C/C^+$ is at most $d_wr'v_p(j)$ if $\alpha=0$, with $v_p(0)=0$, at most $d_wr'(2+v_p(j))$ if $\alpha=1$ and $j\ne0$, and at most $2d_wr'$ if $\alpha=1$ and $j=0$.
\end{lemma}
\begin{proof}
Let $M\subseteq \mathbb K_{0,\alpha}^{\,r'}$ be the image of~$\mathcal L$ under the coefficient of degree~$j$ on these functionals. A $\Z_p$-submodule of a $\Q_p$-space of dimension~$n$ has at most~$n$ independent classes modulo~$p$. Let $\alpha=0$. For $j=0$ the coefficient lies in~$\mathbb K_0$ and $\mathcal L^+=\mathcal L$. For $j\ne0$, $\mathcal L^+$ is the kernel of the coefficient map, so $C/C^+$ is a quotient of~$M$, annihilated by $p^{v_p(j)}$ by Lemma~\ref{lem:loc-raise}. Let $\alpha=1$ and $\sigma$ generate $\Gal(\mathbb K_{0,1}/\mathbb K_0)$, so that $\gamma_1$ acts on the coefficient by $u_1^j\sigma$. For $y\in\mathcal L$ the element $(\gamma_1-1)y$ lies in~$\mathcal L$ with zero image in the quotient, so $C/C^+$ is a quotient of $M/(u_1^j\sigma-1)M$, and for $j=0$ of $M/(M^\sigma+(\sigma-1)M)$. Let $M'$ be the kernel of the trace $1+\sigma+\dots+\sigma^{p-1}$ on~$M$. It is a module over $\Z_p[\zeta_p]$, with $\zeta_p$ acting as~$\sigma$, in a space of dimension $d_wr'$ over $\Q_p(\zeta_p)$, on which $u_1^j\zeta_p-1$ is a uniformizer, so it contributes length at most~$d_wr'$. The trace embeds $M/M'$ in~$\mathbb K_0^{r'}$, with $\sigma$ acting trivially. For $j\ne0$ it contributes at most $d_wr'(1+v_p(j))$. For $j=0$ the norm of $m\in M$ lies in~$M^\sigma$ and has class $p$ times that of~$m$, so it contributes at most~$d_wr'$.
\end{proof}

\begin{proof}[Proof of the bound in (c)]
Let $n_i$ be $d_w$ times the number of basis functionals of~$L$ of small weight at~$i$, and $r_i$ be $d_w$ times the number of all its basis functionals at~$i$, so that $\sum_in_i\le d_w[\operatorname{Frac}\calO:\Q_p]m_\Lambda$ and $\sum_ir_i=d_w[\operatorname{Frac}\calO:\Q_p]R$ (Lemma~\ref{lem:loc-windows}(2)). Let $C_i\subseteq Z^1_f(L)$ consist of the quotient vectors that have, in the universal extension, a lift of~$1$ in $N^\Delta_*$ at~$i$ with the following properties, on functionals of weight~$v$.

(i) Order at least~$-v$ for every $\alpha\ge0$, and differences of order at least $\nu_2-v$ at $\alpha=0$. Without the first condition every quotient vector has such a lift, namely~$y^\circ$. The first condition concerns only the weights $-a_2\le v<0$, which are small, and there it says that the constant coefficient vanishes. The quotient is a quotient of the image of these coefficients, which lies in a space of dimension at most~$n_i$ over~$\Q_p$. It is annihilated by~$p^{a_2}$, as a lift of~$p^{a_2}$ in~$N^\Delta$ with its differences raised has both properties. Its length is at most $a_2n_i$.

(ii) If $\epsilon_i=-1$, differences of order at least $B_i=b_i+w+2a_2$ at $\alpha=0$. For large weights $\nu_2-v\ge B_i$ already. For small weights the degrees to be raised are positive and at most $B_i-1\le(p-1)a_2$, so by Lemma~\ref{lem:loc-count} the length grows by at most $v_p((B_i-1)!)\,n_i\le a_2n_i$.

(iii) If $\epsilon_i=-1$, differences of order at least $w+1-v+2a_2\mathbf 1_{\abs v\le\eta}$ at $\alpha=1$, on the functionals at $i-1$. The degrees to be raised start at~$-v$ and are zero or prime to~$p$ by~\eqref{eq:loc-free} at $i-1$, so by Lemma~\ref{lem:loc-count} the length grows by at most $2(w+1)r_{i-1}+4a_2n_{i-1}$.

Hence $Z^1_f(L)/\bigcap_iC_i$ has $\Z_p$-length at most $[\operatorname{Frac}\calO:\Q_p]\,d_w(6a_2m_\Lambda+2(w+1)R)$, and $\mathrm{len}(L;\bigcap_iC_i)\le d_w(12(\lambda+1)m_\Lambda+2(4t_r+1)R)$. It remains to show $\bigcap_iC_i\subseteq\Ann_\smile(\mathcal Q,L)$. We apply Lemma~\ref{lem:loc-join} with $\mathcal B$ the set of all components, so $l=1$. We take the lifts $y^\circ$ in~$\widetilde L_1$ and $y_3^\circ$ in~$\widetilde L_3$, and lifts with the properties (i) to~(iii) in~$\widetilde L_2$, so that $k_1=k_2=k_3=0$. Write $u$ for the weights of~$L_1$ and $v$ for those of~$L$. For $\alpha\ge1$ the orders are at least $-u$, $-v$ and~$z$, and the sums in~\eqref{eq:loc-J1} and~\eqref{eq:loc-J2} are at least~$1$, except in the case treated below.

If $\epsilon_i=1$, take $X=1$ and $r=0$. The order of~$y^\circ$ at $\alpha=0$ is nonnegative, as $u\le\eta<\nu_2$. At $\alpha=0$ the two sums in~\eqref{eq:loc-J1} are at least $(\nu_2-u)+(z-a_2)-v=1+\nu_2-a_2$ and $(\nu_2-v)+(z-a_2)-u-a_2=1+\nu_2-2a_2$, and~\eqref{eq:loc-J2} is at least $(\nu_2-u)+(z-a_2)+\min(-v,0)\ge1+\nu_2-a_2-\eta$, as $v\ge-\eta$.

If $\epsilon_i=-1$, take $X=2$ and $r=1$. The order of the lift in~$\widetilde L_2$ at $\alpha=0$ is nonnegative, as $B_i>0$. At $\alpha=0$~\eqref{eq:loc-J1} gives $1+\nu_2-a_2$ and $B_i+(z-a_2)-u-a_2=1+B_i+v-2a_2\ge1$, and~\eqref{eq:loc-J2} gives $B_i+\min(0,-u)\ge2a_2$, as $u\le b_i+w$. At $\alpha=1$, with the weights at $i-1$,~\eqref{eq:loc-J2} is at least $w+1-v+2a_2\mathbf 1_{\abs v\le\eta}+P(z)+\min(-u,O(u))$, where $O(u)$ bounds the order of~$y^\circ$ at $i-1$ at $\alpha=0$. For small~$v$ use $P(z)\ge z-a_2$ and $O(u)\ge-u-a_2$, which gives $w+2$. For large~$v$ and small~$u$, $\abs z>a_2$ by~\eqref{eq:loc-free}, so $P(z)=a_2+z$ and the sum is again at least $w+2$. If $u$ and~$v$ are both large, then $\abs{z-1}\le w$ and $O(u)\ge-u$, which gives $w+2-z+\min(0,z)\ge1$.
\end{proof}

\begin{proof}[Proof of the vanishing cases in (c)]
If $x_\Lambda=1$ and $\lambda<\lfloor H/5\rfloor$, no weight of~$L$ or of a lattice $L_1\in\mathcal Q$ lies in $[-a_2,0)$ by Lemma~\ref{lem:loc-windows}(2), so the lifts~$y^\circ$ in $\widetilde L_1$ and~$\widetilde L_2$ have order at least minus the weight for every $\alpha\ge0$. Take $\mathcal B$ as above, $r=0$, and for~$X$ the side whose large weights are negative. At $\alpha=0$~\eqref{eq:loc-J1} is at least $1+\nu_2-a_2$ and~\eqref{eq:loc-J2} at least $1+\nu_2-a_2-\eta$.

If $x_\Lambda=t_r$, the weights of~$L$ lie in $[-\eta,0]$, so $1\in I_i$ for its extensions (Lemma~\ref{lem:loc-constants} with $n_+=0$). Take a lift of~$1$ in~$N^\Delta$ at $i-1$, raise its differences at $\alpha=0$ to $\nu_2-v$, apply~$\varphi$, and raise again at $\alpha=0$. The result is a lift of~$1$ at~$i$ with differences of order $\nu_2-v$ for $\alpha=0,1$, of order at least zero at $\alpha=0$ and at least~$-v$ for $\alpha\ge1$. Take $X=2$ with this lift. At $\alpha=0$~\eqref{eq:loc-J1} gives at least $1+\nu_2-a_2-\eta$ and $1+\nu_2-2a_2$. If the large weights of~$L_1$ are negative take $r=1$:~\eqref{eq:loc-J2} is at least $\nu_2-\eta$ at $\alpha=0$ and $1+\nu_2-2a_2$ at $\alpha=1$. Otherwise, take $r=0$:~\eqref{eq:loc-J2} is at least $1+\nu_2-a_2-\eta$ and $1+\nu_2-a_2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:loc-crystalline}(a) and (b)}\label{subsec:loc-ab}
We apply Lemma~\ref{lem:loc-join} with lifts of powers of~$p$ from Lemmas~\ref{lem:loc-descent},~\ref{lem:loc-constants} and~\ref{lem:loc-taylor}, whose differences are raised by Lemma~\ref{lem:loc-raise}. Write $b_1=\beta^-_1$, $b_2=\beta^-_2$, $c=c_*$ and $\lambda=v_p(\mathsf F)$. As $2\beta_1<p(\lambda+1)$, we have $c\ge1$ in~(a) and $c\gg\beta_1/(pq_*)$. We work in case (U) if $p\nmid N_1d$, where $E_w$ is unramified and $p\ge13$, and in case (R) otherwise, as follows. If $p\mid N_1$, then $p$ splits in~$K$ and $E_w=\mathbb K_0(\mu_{p^a})$ with $a=v_p(N_1)$. If $p=d$, then $E_w\subseteq \mathbb K_0(\mu_d)$ with index dividing $d-1$, and restriction to $G_{\mathbb K_0(\mu_d)}$ is injective on $H^2(E_w,(\Z/p^n\Z)(1))$~\cite[Ch.~VII, \S7, Prop.~6]{Serre1979}, so we may replace $E_w$ by $\mathbb K_0(\mu_d)$, with $a=1$.

Let $h\ge\eta+w$ be an integer. We call the weights of absolute value at most~$h$ small and the others large. Let $\mathcal B$ be a set of components, $L_0$ a bound for the~$l_i$, and for $i\in\mathcal B$ let $0\le s_i$ be less than the absolute value of every large weight at~$i$, with $s_i=0$ in case (R). The lifts $y_{s,i}$ are lifts of $p^kE^{s_i}$ divided by~$E^{s_i}$, in $N^\Delta_*$ in case (U). For $s=1,2$ they satisfy~\eqref{eq:loc-adm}, and their differences are raised by Lemma~\ref{lem:loc-raise} to order
\begin{equation}\label{eq:loc-six}
 -u+3h\,\mathbf 1_{\alpha\le2L_0}+s_i\mathbf 1_{\alpha=0}\,.
\end{equation}
Then $P_i(\alpha,z)=z-s_i\mathbf 1_{\alpha=0}$, and $y_{s,i}$ has order at least $-u-h$ at $\alpha=0$ and $-u$ for $\alpha\ge1$. A negative large weight has positive order before raising, a negative small weight reaches order at least zero, and a nonnegative weight at least~$-u$. For each $i\in\mathcal B$, with $l=l_i$, we assume one of the following.

\emph{First case.} One of $L_1,L_2$ has no positive large weight at the components $i,\dots,i-l+1$. We take it for~$X$, with $r=0$. By~\eqref{eq:loc-six} the order of $y_{X,i}$ is nonnegative for $\alpha<l$.

\emph{Second case.} We are in case (U), and there is an integer $0\le t_0<l$ such that one of $L_1,L_2$ has no positive large weight at $i-t_0$ and no negative one at the components $i-\alpha$, $\alpha<l$, $\alpha\ne t_0$. We take it for~$X$, with $r=l$, and suppose $s_{i-l}=0$, and $s_i=0$ or $t_0=0$. Here $y_{X,i}$ is instead the translate by~$\varphi^{t_0}$ of a lift as in Lemma~\ref{lem:loc-taylor} at $i-t_0$, with $l'=l-t_0$, $a_1=2b_1$, and with all negative large weights at $i-t_0$ less than $n^\circ-n_0$. Its differences are raised from~$0$ to~$3h$ for $\alpha<l$ with $\alpha\ne t_0$, and from $-u$ to $-u+3h$ for $l\le\alpha\le2L_0$.

In both cases every lift has order at least $-u-h\mathbf 1_{\alpha<l}$, and $y_{X,i}$ has order at least zero for $\alpha<l$ and~$-u$ for $\alpha\ge l$. We check~\eqref{eq:loc-J1} and~\eqref{eq:loc-J2}, writing $u$ for the weights of~$X$ and $v$ for those of~$Y$. If the first term of~\eqref{eq:loc-J1} comes from a lift with~\eqref{eq:loc-six}, the sum is at least $1+3h\mathbf 1_{\alpha\le2L_0}-h\mathbf 1_{\alpha<l}\ge1$. If it comes from the lift of the second case, for $\alpha<l$ the sum is at least $3h+z-v-h\ge1+h$ for $\alpha\ne t_0$, and at least $2b_1+z-s_i-v-h\ge1+b_1-s_i-2h$ at $\alpha=t_0$. In the first case,~\eqref{eq:loc-J2} for $\alpha<l$ is $1+3h+v+\min(-v-h,0)\ge1$, as $v\ge-h$. In the second case its middle term vanishes for $\alpha<l$, and the sum is at least $3h+\min(-v-h,0)\ge h$ for $\alpha\ne t_0$, as $v\le h$ there, and at least $2b_1-(b_1+2h)$ at~$t_0$. For $\alpha\ge l$, the bound for the translate $\varphi^ly_{Y,i-l}$ is smaller by~$h$ than~$-v$ only for $\alpha\le2L_0$, which the term~$3h$ of~\eqref{eq:loc-six} covers. So Lemma~\ref{lem:loc-join} applies whenever $b_1>s_i+2h$, and $p^\kappa Z^1_f(L)\subseteq\Ann_\smile(\mathcal Q,L)$ for $\kappa$ the largest sum of the three exponents.

\emph{Part (a), $p\nmid N_1d$.} Put $J_0=j_*\ge1$, $h=4(\beta_2+\eta+w+1)$, so that components outside~$I_{\mathcal{S}}$ have only small weights, and $s_i=0$. Let $\mathcal B$ consist of the components whose next~$J_0$ components all lie outside~$I_{\mathcal{S}}$. By Lemma~\ref{lem:loc-labels}(3), for $i_0\in\mathcal B$ either $i_0+1\in\mathcal B$, or $i_0+J_0+1\in I_{\mathcal{S}}\cap\mathcal B$, or $i_0+J_0+1\in I_{\mathcal{S}}$ and one of the next~$J_0$ components belongs to~$I_{\mathcal{S}}\cap\mathcal B$. So $L_0=2J_0+1$, and the first case holds except possibly in the last situation, where the second case holds with $i-t_0$ the first of the two components in~$I_{\mathcal{S}}$ and $l'=J_0+1$. Lemma~\ref{lem:loc-descent} with $A_+=2b_1$ and $h_0=2h$ gives $k=o(c)$, as $p^{J_0}>H^3/p$ and $\beta_2H^3=o(\beta_1)$ by~\eqref{eq:loc-scales}. In Lemma~\ref{lem:loc-taylor} take $a_3=\lfloor3b_1/5\rfloor$, $n^\circ=2h$ and $\delta=c$. Then $E^{a_3}\in I_i$ by Lemma~\ref{lem:loc-constants}, as $b_1+h\le4a_3$, and $a_3+2h\sum_{b<l'}p^b<b_1$ and $2b_1\le p^{l'}c$ by~\eqref{eq:loc-scales}. The raising concerns $O(h)$ degrees for each of $O(J_0)$ values of~$\alpha$, each with exponent $O(J_0+\log_p\beta_1)$, in total $o(c)$. Hence $\kappa\le Cc$.

\emph{Part (a), $p\mid N_1d$.} In case (R) all embeddings~$\sigma$ with $\tau_\sigma\in\mathcal{S}$ have the same sign (Lemma~\ref{lem:loc-labels}(2)). Put $h=4(\beta_2+\eta+w+1)$, so that all weights at embeddings~$\sigma$ with $\tau_\sigma\notin\mathcal{S}$ are small, $J_0=j_*$, and $\mathcal B=\{i\}$ for a component~$i$ whose next~$J_0$ components all lie outside~$I_{\mathcal{S}}$ (Lemma~\ref{lem:loc-labels}(3)). Then $l=L_0$ is the number of components, at most~$r^3$, and the first case holds. Lemma~\ref{lem:loc-descent} with $A_+=8\beta_1$, $h_0=8h$ gives lifts of~$p^b$ with $b=O(\beta_1x^{\eps}/r^{20})$, as $p^{a-1}\le N_1\le r^3$ and $\log\beta_1=O(x^{\eps})$. Applying $u-\gamma$ gives~\eqref{eq:loc-adm} with exponent $b+a$ (Lemma~\ref{lem:loc-raise}), and the raising to~\eqref{eq:loc-six} has exponent $\beta_2x^{O(1)}$. Hence $\kappa=o(c)$.

\emph{Part (b).} Here $p>q_*$, $\lambda\ge H^3$ and we are in case (U). Put $D=\lfloor b_1/p\rfloor$, $c_{\rm b}=c\,(2+\lfloor\log_p(2b_1)\rfloor)$ and $h=4(\eta+w+1)$. By~\eqref{eq:loc-scales}, $h\le c$, $b_1<p^2c$ and $2b_2<pc$. Let $s_i=(D-7c)_+$ if $i+1\in I_{\mathcal{S}}$ and $s_i=0$ otherwise, and let $\mathcal B$ consist of the components at which $s_i$ is less than the absolute values of the large weights. For $i\notin\mathcal B$ we have $i\notin I_{\mathcal{S}}$ and $i+1\in I_{\mathcal{S}}$, so $L_0=2$, and $s_{i-2}=0$ when $l_i=2$. If $i+1\notin I_{\mathcal{S}}$, Lemma~\ref{lem:loc-descent} with $J_0=1$, $A_+\le2b_1$ and $h_0\le2(b_2+h)$ gives $k=O(c_{\rm b})$. If $i+1\in I_{\mathcal{S}}$, put $s_*=D+12c$. Then $b_1+h\le(p-3)s_*$, so $p^{s_*-s_i}E^{s_i}\in I_i$ by Lemma~\ref{lem:loc-constants}, and $k\le19c$. If $l_i=1$ the first case holds. If $l_i=2$, so that $i-1\notin I_{\mathcal{S}}$ and $i\in I_{\mathcal{S}}$, the first case holds or the second with $t_0=0$, $l'=2$, $a_3=s_*$, $n^\circ=b_2+h$ and $\delta=c_{\rm b}$. Indeed, $D\ge b_2+7c$ as $i-1\notin\mathcal B$, hence $pD-s_*-(p+1)(b_2+h)\ge-2b_2+(6p-20)c>0$ and $n_0<b_1$, and $2b_1\le p^2c_{\rm b}$. At $\alpha=0$ the degrees to be raised lie in $O(1)$ intervals of length $O(s_i+h)$, of which $O(c)$ are multiples of~$p$, each with exponent at most $1+\log_p(2b_1)$. For $1\le\alpha\le4$ there are $O(h)$ degrees with exponent $O(1+\log_p\beta_1)$. With the $12c_{\rm b}$ of Lemma~\ref{lem:loc-taylor}, $\kappa\le Cc_{\rm b}\le Cc(\log_p(4\beta_1)+1)$.

\subsection{The tamely potentially crystalline case}\label{subsec:loc-tame}

\begin{proposition}\label{prop:loc-tame}
Let $p$ be a prime, $\mathbb K=\Q_p$, and $r_0\ge1$ and $r_1,\nu,\nu',\beta_*\ge0$ integers with $\beta_*+6(\nu+\nu')+r_0^2(r_1+1)^2+2<p$. Let $\epsilon_0\in\{1,-1\}$, $e=\lcm_{1\le i\le r_0}(p^i-1)$, $\calO$ a coefficient ring, and $\Pi$ a family such that every $\Pi(\varsigma)$ contains $X^{e}-1$ and a monic polynomial in $\Z_p[X]$ of degree at most~$r_1$. For finite sets of integers $U\subseteq[-\nu,\nu]\cup(-\epsilon_0)[\beta_*,\beta_*+\nu']$ and $U'\subseteq[-\nu,\nu]\cup\epsilon_0[\beta_*,\beta_*+\nu']$, let $\mathcal Q=\mathcal Q_{\rm pcris}(U,\Pi)$ and let $L$ be a lattice in $\mathcal Q_{\rm pcris}(U',\Pi^-)$, where $\Pi^-(\varsigma)=\Pi(\varsigma^{-1})$. Then $p^\kappa Z^1_f(L)\subseteq\Ann_\smile(\mathcal Q,L)$ for some integer $\kappa\le C(r_0^2(r_1+1)^2+\nu+\nu'+1)$.
\end{proposition}

\begin{proof}
Put $W=\mathrm W(\F_{p^{r_0!}})$, $\mathbb K_{\rm t}=W[1/p](\pi)$ with $\pi^e=p$, $k_0=r_0^2(r_1+1)^2$ and $n_+=\beta_*+6(\nu+\nu')$, so that $n_++k_0+2<p$ and $p\nmid e$. Let $L_1\in\mathcal Q$, $L_2=L$, pairing data and cocycles be given, with the extensions of Section~\ref{subsec:loc-join}, and let $\widetilde L$ be any of the three. The inertia group acts on the invariant periods over finite extensions through a quotient of exponent dividing~$e$, hence through $\Gal(\mathbb K_{\rm t}/W[1/p])$, so $\widetilde L$ is crystalline over~$\mathbb K_{\rm t}$, with weights at most~$n_+$. As $[\mathbb K_{\rm t}:\Q_p]$ is prime to~$p$, restriction to~$G_{\mathbb K_{\rm t}}$ is injective on $H^2(\Q_p,(\Z/p^n\Z)(1))$~\cite[Ch.~VII, \S7, Prop.~6]{Serre1979}. We work over~$\mathbb K_{\rm t}$, with one component, in the prism $S=W[[s]]$ with $\varphi(s)=s^p$ and $E=p-s^e$, which maps to~$A$ through $s\mapsto[\underline\pi]$ for compatible $p$-power roots of~$\pi$. Then $s\in J$, and $gs=[\underline\epsilon]^{c_g}s$ for $g\in G_{\mathbb K_{\rm t}}$, with $c_{g_1}=1$ for some~$g_1$. Put $N=N_S(\widetilde L)$.

For $y\in N$ and $g\in G_{\mathbb K_{\rm t}}$, $(g-1)y\in\tau J\mathcal M(\widetilde L)$. Indeed, $\tau J$ is stable under $\varphi$ and~$g$, and $\bar A=A/\tau J$ is $p$-torsion-free and $p$-complete, as $A/J$ is $p$-torsion-free and $\tau$ is regular modulo~$p$. In~$\bar A$, $\tau^2=0$ and $\xi$ is $p$ times a unit, so $(\bar A,(p))$ is a prism under $(A,(\xi))$. As $gs-s\in\mu sA\subseteq\tau J$, the maps $S\to A\to\bar A$ and $S\to A\xrightarrow{g}A\to\bar A$ coincide, so by the crystal property $g$ fixes the image of~$N$ in $\mathcal M(\widetilde L)\otimes_A\bar A$. Thus every lift in~$N$ satisfies~\eqref{eq:loc-G}.

Let $\sigma\in G_{W[1/p]}$ multiply the chosen roots of~$\pi$ by the roots of unity of order dividing~$e$ lifting a generator~$\zeta$ of~$\mu_e$. It acts on~$S$ by $s\mapsto\zeta s$, and as $\widetilde L$ is a lattice for~$G_{\Q_p}$, transport of structure along~$\sigma$ and the full faithfulness of the \'etale realization~\cite[Theorem~5.6]{BhattScholze2023} give a $\sigma$-semilinear automorphism of~$N$ compatible with the action on $\mathcal M(\widetilde L)$. On $N/sN$, a lattice in the space on which the polynomials of~$\Pi$ act, it has at most $r_1^2+1$ eigenvalues. We claim $p^{k_0}\in I$, the ideal of Lemma~\ref{lem:loc-ideals}. Let $k=k_0+1$ and $d=e(n_++k-1)/(p-1)<e$. The images of $\tau$ and~$s$ in $\mathcal O^\flat_{\C_p}$ have valuations $1/(p-1)$ and $1/e$, so $s^d$ is a unit multiple of $[\bar\tau]^{n_++k-1}$, and $[\bar\tau]\equiv\tau$ modulo~$p$. Hence $s^d\in(\tau^{n_+},p^k)$, and $s^d\in I+p^kS$ by Lemma~\ref{lem:loc-ideals}(2) and faithful flatness. We lower the degree from~$d$ to~$0$, modulo~$p^k$. If $\zeta^j$ is not an eigenvalue on $N/sN$, the projector $\frac1e\sum_{h<e}\zeta^{-jh}\sigma^h$ maps a lift of $p^cs^j$ into~$sN$, with an error divisible by~$s$, and division by~$s$ gives a lift of $p^cs^{j-1}$. Otherwise, let $R=W[s,\varepsilon]/(s^e,\varepsilon^2)$ with $\varphi(s)=s^p$ and $\varphi(\varepsilon)=ps^{p-1}\varepsilon$. The pair $(R,(p))$ is a prism, and $s\mapsto s$, $s\mapsto s+p\varepsilon$ are two morphisms from $(S,(E))$ to it that agree on~$\mathcal O_{\mathbb K_{\rm t}}$. By the crystal property the two pullbacks of~$N$ are identified, and the coefficient of~$\varepsilon$ in the difference is an additive map $N\to N/s^eN$ that induces $q\mapsto p\,q'(s)$ on the scalars. So a lift of $p^cs^j$ gives one of $p^{c+1}j\,s^{j-1}$ modulo~$s^e$, and the multiple of~$s^e$ is absorbed, as $d<e$. Such a step adds $1+v_p(j)\le r_0^2$ to the exponent, and there are at most $r_1^2+1$ of them. So $p^{k_0}\in I+p^{k_0+1}S$, and $p^{k_0}\in I$ by Nakayama's lemma.

For $y\in N$ and a functional~$\lambda$, $\lambda(y)$ is a Laurent series in~$E$ with coefficients in~$\mathbb K_{\rm t}$. Indeed, let $D_0$ be the $p$-adic completion of $S[E^n/n!]$. For $p^b\ge ep$, $\varphi^b(s)\in pD_0$, so $\varphi^b\colon S\to D_0$ and $S\to W\to D_0$ are two morphisms to the prism $(D_0,(p))$ that agree on~$\mathcal O_{\mathbb K_{\rm t}}$. By the crystal property the pullback of~$N$ by~$\varphi^b$ to~$D_0$ is the base change of $N/sN$, which is fixed by~$G_{\mathbb K_{\rm t}}$ in $B_{\rm cris}\otimes\widetilde L$, so functionals have values in~$\mathbb K_{\rm t}$ on it. The expansions of the elements of~$D_0$ at the point corresponding to $\alpha=0$ have coefficients in~$\mathbb K_{\rm t}$, and $N$ and its pullback by~$\varphi^b$ agree after inverting $\varphi^j(E)$, $j<b$, of which only~$E$ vanishes there.

Put $\omega=g_1E/E$ and $X_j=(\omega^j-1)/\tau$ for $0<\abs j<p$. As $g_1E-E=-s^e([\underline\epsilon]^e-1)$ and $p\nmid e$, $X_j\in A$ and $\theta(X_j)$ is $p$ times a unit. Choose $b_j\in A$ with $\theta(b_jX_j)=p$. Suppose that a functional takes $y\in N$ to $a_0+E^jq$ with $a_0\in\mathbb K_{\rm t}$. Then $\theta(q)\in\mathbb K_{\rm t}$ is fixed by~$g_1$, and $y^\sharp=py-b_j(g_1-1)y/\tau$, an element of $\mathcal M(\widetilde L)$, has the value $pa_0+O(E^{j+1})$ there, while the congruences already present on the other functionals are kept. These conditions, with the scalar of which $y^\sharp$ is a lift, give a linear system over~$S$ in an unknown $y'\in N$: a condition modulo~$E^n$ on expansions with coefficients in~$\mathbb K_{\rm t}$ is a condition in $W[1/p][s]/E^n$, and an element of~$A$ divisible by~$E^n$ in~$B^+_{\rm dR}$ is divisible by it in~$A$. The system has the solution~$y^\sharp$ over~$A$, so by faithful flatness it has a solution $y'\in N$, a lift of $p$ times the scalar of~$y$.

Let $X$ be the side whose weights~$u$ are at most~$\nu$, so that the weights~$v$ of the other side are at least~$-\nu$. Starting from lifts of~$p^{k_0}$ in~$N$ in the three extensions, raise the differences of the lift of~$X$ at $\alpha=0$ through the $O(\nu+\nu'+1)$ nonzero degrees in $\bigcup_u[-u,\nu-u)$, in increasing order. They have absolute value less than~$p$. This lift then has differences of order at least $\nu-u$ and order at least zero at $\alpha=0$. In Lemma~\ref{lem:loc-join}, take $\mathcal B$ to consist of the single component and set $l=1$, $r=0$ and $P=z$. All other orders are those of Lemma~\ref{lem:loc-kisin}(1), so~\eqref{eq:loc-J1} is at least~$1$, and~\eqref{eq:loc-J2} is at least $(\nu-u)+z+\min(-v,0)\ge1$ at $\alpha=0$ and~$1$ for $\alpha\ge1$. Hence the cup product is annihilated by~$p^\kappa$ with $\kappa\le3k_0+O(\nu+\nu'+1)$.
\end{proof}

\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}